\documentclass[11pt,oneside,openany]{book}
\usepackage[paperwidth=7.4in,paperheight=10.4in,margin=.75in,headheight=20pt]{geometry}
\usepackage[LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,german,ngerman,english]{babel}
\usepackage{textalpha}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{array}
\usepackage{ragged2e}
\usepackage{newunicodechar}
\usepackage{environ}
\usepackage{yfonts}
\usepackage{adjustbox}
\makeatletter\@ifpackageloaded{microtype}{\microtypesetup{expansion=false}}{}\makeatother
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=-1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage]{zref}
\makeatletter\newcommand{\DepositEntry}[3]{\par\begingroup\parindent=0pt\rightskip=2.6em plus 1fil\parfillskip=-\rightskip\hangindent=1.6em\hangafter=1\ifnum#1<0 \medskip\leftskip=0pt\textbf{\hyperlink{#3}{#2}}\else\leftskip=1.6em\hyperlink{#3}{#2}\fi\nobreak\leaders\hbox{$\m@th\mkern4.5mu\hbox{.}\mkern4.5mu$}\hfill\nobreak\hb@xt@2.6em{\hss\zref[abspage]{#3}}\par\endgroup}\makeatother
\hypersetup{pdftitle={Carl Friedrich Gauss, Collected Works (Werke), Volume XI, Part 2 (1924–1929): Essays on Gauss’s Scientific Work in Geodesy, Physics and Astronomy, original German text with English AI translation},pdfauthor={Carl Friedrich Gauss}}
\newcommand{\EdPrefix}{}
\makeatletter\NewCommandCopy\Gauss@pdfbookmark*{\pdfbookmark}[3][0]{\begingroup\def\ {-}\def~{-}\let\protect\@empty\edef\x{\endgroup\noexpand\Gauss@pdfbookmark[#1]{\unexpanded{#2}}{#3}}\x}\makeatother
\makeatletter\newcommand{\GaussNewcommand}{\@ifstar{\Gauss@nc{*}}{\Gauss@nc{}}}\def\Gauss@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother

\makeatletter\@ifpackageloaded{graphicx}{}{\usepackage{graphicx}}\@ifpackageloaded{microtype}{}{\usepackage{microtype}}\@ifpackageloaded{adjustbox}{}{\usepackage{adjustbox}}\@ifpackageloaded{environ}{}{\usepackage{environ}}\makeatother
\providecommand{\addfontfeatures}[1]{\lsstyle}\providecommand{\addfontfeature}[1]{\lsstyle}
\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or heirs. It is in our edition on GitHub.}]}
\newif\ifOmitOtherRights\OmitOtherRightstrue
\NewEnviron{OtherRights}[1]{\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par\else\par\BODY\par\fi}
\providecommand{\OtherRightsInput}[2]{\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par\else\input{#2}\fi}
\RequirePackage[normalem]{ulem}
\newsavebox{\GaussFitBox}
\newif\ifGaussFitTables
\NewCommandCopy{\GaussOrigTabular}{\tabular}
\NewCommandCopy{\GaussOrigEndtabular}{\endtabular}
\renewenvironment{tabular}
  {\ifGaussFitTables\begin{lrbox}{\GaussFitBox}\fi\GaussOrigTabular}
  {\GaussOrigEndtabular\ifGaussFitTables\end{lrbox}\GaussPutFit{\linewidth}\fi}
\newcommand{\GaussPutFit}[1]{\ifdim\wd\GaussFitBox>#1\relax\resizebox{#1}{!}{\usebox{\GaussFitBox}}\else\usebox{\GaussFitBox}\fi}
\AtBeginDocument{\NewCommandCopy{\GaussOrigLBr}{\[}\NewCommandCopy{\GaussOrigRBr}{\]}}
\def\GaussFitDisplay#1\]{\GaussOrigLBr\sbox{\GaussFitBox}{$\displaystyle #1$}\GaussPutFit{\displaywidth}\GaussOrigRBr}
\NewCommandCopy{\GaussOrigUnderline}{\underline}
\newcommand{\GaussBreakUnderline}[1]{\ifmmode\GaussOrigUnderline{#1}\else\uline{#1}\fi}
\makeatletter
\newcommand{\GaussContentsRow}[5]{\par\begingroup\leftskip=#1\relax\rightskip=5em plus 1fil\relax\parfillskip=-\rightskip
  \parindent=0pt\hangindent=1.5em\hangafter=1\relax #2\nobreak\hskip.4em\leaders\hbox{$\m@th\mkern4.5mu\hbox{.}\mkern4.5mu$}\hfill
  \nobreak\hb@xt@5em{\hss\mbox{#4\quad #5}}\par\endgroup}
\makeatother
\usepackage{pifont}
\DeclareFontFamily{U}{wasy}{}
\DeclareFontShape{U}{wasy}{m}{n}{<-5.5> wasy5 <5.5-6.5> wasy6 <6.5-7.5> wasy7 <7.5-8.5> wasy8 <8.5-9.5> wasy9 <9.5-> wasy10}{}
\DeclareFontShape{U}{wasy}{b}{n}{<-> ssub * wasy/m/n}{}
\DeclareFontShape{U}{wasy}{bx}{n}{<-> ssub * wasy/m/n}{}
\newcommand{\GaussWasy}[1]{{\usefont{U}{wasy}{m}{n}\char#1\relax}}
\input{glyphtounicode}
\pdfglyphtounicode{tfm:wasy5/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy5/descnode}{260B}
\pdfglyphtounicode{tfm:wasy5/aries}{2648}
\pdfglyphtounicode{tfm:wasy5/female}{2640}
\pdfglyphtounicode{tfm:wasy5/male}{2642}
\pdfglyphtounicode{tfm:wasy5/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy5/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy5/earth}{2641}
\pdfglyphtounicode{tfm:wasy5/mercury}{263F}
\pdfglyphtounicode{tfm:wasy5/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy5/opposition}{260D}
\pdfglyphtounicode{tfm:wasy5/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy5/saturn}{2644}
\pdfglyphtounicode{tfm:wasy5/uranus}{2645}
\pdfglyphtounicode{tfm:wasy6/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy6/descnode}{260B}
\pdfglyphtounicode{tfm:wasy6/aries}{2648}
\pdfglyphtounicode{tfm:wasy6/female}{2640}
\pdfglyphtounicode{tfm:wasy6/male}{2642}
\pdfglyphtounicode{tfm:wasy6/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy6/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy6/earth}{2641}
\pdfglyphtounicode{tfm:wasy6/mercury}{263F}
\pdfglyphtounicode{tfm:wasy6/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy6/opposition}{260D}
\pdfglyphtounicode{tfm:wasy6/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy6/saturn}{2644}
\pdfglyphtounicode{tfm:wasy6/uranus}{2645}
\pdfglyphtounicode{tfm:wasy7/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy7/descnode}{260B}
\pdfglyphtounicode{tfm:wasy7/aries}{2648}
\pdfglyphtounicode{tfm:wasy7/female}{2640}
\pdfglyphtounicode{tfm:wasy7/male}{2642}
\pdfglyphtounicode{tfm:wasy7/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy7/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy7/earth}{2641}
\pdfglyphtounicode{tfm:wasy7/mercury}{263F}
\pdfglyphtounicode{tfm:wasy7/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy7/opposition}{260D}
\pdfglyphtounicode{tfm:wasy7/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy7/saturn}{2644}
\pdfglyphtounicode{tfm:wasy7/uranus}{2645}
\pdfglyphtounicode{tfm:wasy8/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy8/descnode}{260B}
\pdfglyphtounicode{tfm:wasy8/aries}{2648}
\pdfglyphtounicode{tfm:wasy8/female}{2640}
\pdfglyphtounicode{tfm:wasy8/male}{2642}
\pdfglyphtounicode{tfm:wasy8/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy8/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy8/earth}{2641}
\pdfglyphtounicode{tfm:wasy8/mercury}{263F}
\pdfglyphtounicode{tfm:wasy8/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy8/opposition}{260D}
\pdfglyphtounicode{tfm:wasy8/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy8/saturn}{2644}
\pdfglyphtounicode{tfm:wasy8/uranus}{2645}
\pdfglyphtounicode{tfm:wasy9/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy9/descnode}{260B}
\pdfglyphtounicode{tfm:wasy9/aries}{2648}
\pdfglyphtounicode{tfm:wasy9/female}{2640}
\pdfglyphtounicode{tfm:wasy9/male}{2642}
\pdfglyphtounicode{tfm:wasy9/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy9/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy9/earth}{2641}
\pdfglyphtounicode{tfm:wasy9/mercury}{263F}
\pdfglyphtounicode{tfm:wasy9/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy9/opposition}{260D}
\pdfglyphtounicode{tfm:wasy9/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy9/saturn}{2644}
\pdfglyphtounicode{tfm:wasy9/uranus}{2645}
\pdfglyphtounicode{tfm:wasy10/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy10/descnode}{260B}
\pdfglyphtounicode{tfm:wasy10/aries}{2648}
\pdfglyphtounicode{tfm:wasy10/female}{2640}
\pdfglyphtounicode{tfm:wasy10/male}{2642}
\pdfglyphtounicode{tfm:wasy10/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy10/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy10/earth}{2641}
\pdfglyphtounicode{tfm:wasy10/mercury}{263F}
\pdfglyphtounicode{tfm:wasy10/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy10/opposition}{260D}
\pdfglyphtounicode{tfm:wasy10/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy10/saturn}{2644}
\pdfglyphtounicode{tfm:wasy10/uranus}{2645}
\newcommand{\GaussGlyph}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}%
\ifnum\pdfstrcmp{#1}{03D0}=0 \raisebox{-0.0100em}{\includegraphics[height=0.7260em]{#2}}%
\else\raisebox{-0.1255em}{\includegraphics[height=0.8569em]{#2}}\fi\pdfliteral page{EMC}}
\newcommand{\GaussActual}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}#2\pdfliteral page{EMC}}
\newcommand{\GaussLbBar}{\GaussActual{2114}{\mbox{l\kern-.02em b\llap{\rule[.56em]{.42em}{.045em}\kern.35em}}}}
\newcommand{\GaussResponse}{\GaussActual{211F}{\mbox{R\llap{\raisebox{-.2em}{/}\kern.04em}}}}
\makeatletter
\newcommand{\GaussSignCode}[1]{\ifcsname Gauss@sign@#1\endcsname\csname Gauss@sign@#1\endcsname\else\PackageError{hexform}{no pdfLaTeX form for the sign U+#1}{}\fi}
\@namedef{Gauss@sign@2609}{\GaussActual{2609}{\ensuremath{\odot}}}
\@namedef{Gauss@sign@263D}{\GaussWasy{37}}
\@namedef{Gauss@sign@263E}{\GaussWasy{36}}
\@namedef{Gauss@sign@263F}{\GaussWasy{39}}
\@namedef{Gauss@sign@2640}{\raisebox{.2ex}{\GaussWasy{25}}}
\@namedef{Gauss@sign@2641}{\GaussWasy{38}}
\@namedef{Gauss@sign@2642}{\raisebox{-.2ex}{\GaussWasy{26}}}
\@namedef{Gauss@sign@2643}{\GaussWasy{88}}
\@namedef{Gauss@sign@2644}{\GaussWasy{89}}
\@namedef{Gauss@sign@2645}{\GaussWasy{90}}
\@namedef{Gauss@sign@260A}{\GaussWasy{19}}
\@namedef{Gauss@sign@260B}{\GaussWasy{20}}
\@namedef{Gauss@sign@260C}{\GaussWasy{86}}
\@namedef{Gauss@sign@260D}{\GaussWasy{87}}
\@namedef{Gauss@sign@2648}{\GaussWasy{23}}
\@namedef{Gauss@sign@26B3}{\GaussGlyph{26B3}{GaussCeres.pdf}}
\@namedef{Gauss@sign@26B4}{\GaussGlyph{26B4}{GaussPallas.pdf}}
\@namedef{Gauss@sign@26B5}{\GaussGlyph{26B5}{GaussJuno.pdf}}
\@namedef{Gauss@sign@261B}{\GaussActual{261B}{\ding{42}}}
\@namedef{Gauss@sign@261E}{\GaussActual{261E}{\ding{43}}}
\makeatother
\providecommand{\AstroFont}{}\providecommand{\GreekFont}{}\providecommand{\SignSerif}{}
\providecommand{\CyrFont}{\fontencoding{OT2}\fontfamily{wncyr}\selectfont}
\DeclareUnicodeCharacter{2114}{\GaussLbBar}\DeclareUnicodeCharacter{211F}{\GaussResponse}
\DeclareUnicodeCharacter{03D0}{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}
\usetikzlibrary{calc}
\newunicodechar{☉}{\AstroSign{2609}}
\newunicodechar{☽}{\AstroSign{263D}}
\newunicodechar{☾}{\AstroSign{263E}}
\newunicodechar{☿}{\AstroSign{263F}}
\newunicodechar{♀}{\AstroSign{2640}}
\newunicodechar{♁}{\AstroSign{2641}}
\newunicodechar{♂}{\AstroSign{2642}}
\newunicodechar{♃}{\AstroSign{2643}}
\newunicodechar{♄}{\AstroSign{2644}}
\newunicodechar{♅}{\AstroSign{2645}}
\newunicodechar{⚳}{\AstroSign{26B3}}
\newunicodechar{⚴}{\AstroSign{26B4}}
\newunicodechar{⚵}{\AstroSign{26B5}}
\newunicodechar{⚶}{\AstroSign{26B6}}
\newunicodechar{☊}{\AstroSign{260A}}
\newunicodechar{☋}{\AstroSign{260B}}
\newunicodechar{☌}{\AstroSign{260C}}
\newunicodechar{☍}{\AstroSign{260D}}
\newunicodechar{♈}{\AstroSign{2648}}
\newunicodechar{☛}{\AstroSign{261B}}
\newunicodechar{☞}{\AstroSign{261E}}
\begin{document}
\frontmatter
\pdfbookmark[-1]{About this deposit}{deposit-about}
\begin{titlepage}
\centering
\vspace*{2.2cm}
{\Large Carl Friedrich Gauss\par}
\vspace{1.2em}
{\Huge Collected Works\par}
\vspace{0.4em}
{\large (Werke)\par}
\vspace{1.4em}
{\LARGE Volume XI, Part 2\par}
\vspace{0.6em}
{\large G\"ottingen, 1924--1929\par}
\vspace{2em}
{\large Essays on Gauss's scientific work in geodesy, physics and astronomy:\\ Galle on geodesy, Brendel on astronomy\par}
\vspace{2.5em}
{\large \hyperlink{part-orig}{Part I. Original text (German)}\par\medskip \hyperlink{part-en}{Part II. English translation}\par}
\vfill
{\small \textbf{AI-transcribed original; AI-translated English, under the coordination of Floris Alderliefste.}\par\medskip
Original transcription and typesetting: Claude Opus~5.5 (Anthropic), effort high, over the Message Batches API, 8~December 2026; assembly, typesetting and the comparison of single leaves with the scan: Claude Opus~5.5, effort max, 9~December 2026. English translation: Claude Opus~5.5 (Anthropic), effort high (six part files at effort xhigh), 15~December 2026. This one-document form: Claude Opus~5.5 (Anthropic), effort max, 16~December 2026.\par\medskip
The essay of Clemens Schaefer, whose rights are not ours, is left out of this deposit; the complete editions are on GitHub. The other historical texts are in the public domain. Where any rights exist in the AI-produced transcription, translation, corrections and typesetting, they are dedicated to the public domain under CC0~1.0.\par}
\end{titlepage}

\chapter*{Contents}
\markboth{Contents}{Contents}
\noindent\emph{Page numbers here count the pages of this PDF; each part keeps its own page numbers inside.}\par\medskip
\DepositEntry{0}{About this deposit}{deposit-about}
\DepositEntry{-1}{Part I. Original text}{part-orig}
\DepositEntry{0}{ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS VON A. GALLE}{orig-div-8-0}
\DepositEntry{0}{ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS VON MARTIN BRENDEL}{orig-div-398-0}
\DepositEntry{0}{BEMERKUNGEN ZUR ZWEITEN ABTEILUNG DES ELFTEN BANDES.}{orig-div-658-0}
\DepositEntry{0}{INHALT.}{orig-div-659-0}
\DepositEntry{0}{Zur digitalen Ausgabe}{orig-notice}
\DepositEntry{-1}{Part II. English translation}{part-en}
\DepositEntry{0}{ON THE GEODETIC WORK OF GAUSS BY A. GALLE}{en-div-8-0}
\DepositEntry{0}{ON THE ASTRONOMICAL WORKS OF GAUSS BY MARTIN BRENDEL}{en-div-398-0}
\DepositEntry{0}{REMARKS ON THE SECOND PART OF THE ELEVENTH VOLUME.}{en-div-658-0}
\DepositEntry{0}{CONTENTS.}{en-div-659-0}
\DepositEntry{0}{About this translation}{en-translation-notice}

\chapter*{About this deposit}\hypertarget{deposit-about}{}\zlabel{deposit-about}
\markboth{About this deposit}{About this deposit}

\section*{This volume}
The second part of Volume~XI of Gauss's collected works (\emph{Carl Friedrich Gauss Werke, Elften Bandes zweite Abteilung}, Gesellschaft der Wissenschaften zu G\"ottingen, in Kommission bei Julius Springer in Berlin, 1924--1929), headed \emph{Abhandlungen \"uber Gauss' wissenschaftliche T\"atigkeit auf den Gebieten der Geod\"asie, Physik und Astronomie} in its contents, is not an edition of Gauss's own writings but a set of three essays on his work, issued one by one, each with its own page numbers, and collected here as the plan of a scientific biography of Gauss, which the Society adopted about 1910, provided, as the editors' closing remarks say. The essays are: A.~Galle, \emph{\"Uber die geod\"atischen Arbeiten von Gauss} (1924), with its introduction, sections I to XVII, an appendix on the invention of the heliotrope, and its contents; Clemens Schaefer, \emph{\"Uber Gauss' physikalische Arbeiten (Magnetismus, Elektrodynamik, Optik)} (1929), with its index; and Martin Brendel, \emph{\"Uber die astronomischen Arbeiten von Gauss} (1929), on practical and spherical astronomy (an introduction and seven periods, with the plate of the old and the new G\"ottingen observatory) and on theoretical astronomy (introductory remarks and sections I to VII), with its contents. A page on the Gauss medal of the Society follows Galle's essay; the editors' closing remarks and the volume's contents end the volume; the title pages and publisher's lists of the separate issues stand where the volume has them. Schaefer's essay is left out of this deposit (see Rights). This deposit gives the volume twice, in this order:
\begin{itemize}
\item Part I, the original text, German, transcribed from the scan;
\item Part II, an English translation.
\end{itemize}
No modern German translation was made, because the text of this volume is twentieth-century German. Each part keeps its own title pages and page numbers. The contents page links to each part, to each essay in it and to the closing remarks and contents, under that part's own headings, and to its edition notice; the PDF opens with its bookmarks, which lead to the same places. The editions set no bookmarks inside the volume; these were added for this deposit at the title page of each essay. Marks of the form \emph{native-NNN} in the source files record where a page of the scan begins.

\section*{Source}
The text follows the copy of the volume at the G\"ottinger Digitalisierungszentrum, PPN236059505 (\url{https://gdz.sub.uni-goettingen.de/id/PPN236059505}), scan leaves 2, 4, 6, 8, 10--168, 170--172, 174--176, 178, 180--396, 398, 400--542 and 544--660, as the original-language edition's notice lists them; the other leaves are blank.

\section*{Who made it}
The transcription, the translation, the corrections and the typesetting are AI-produced:
\begin{itemize}
\item the original-language transcription of text, formulas, tables and figures: Claude Opus~5.5 (Anthropic) at effort high, over the Anthropic Message Batches API, one request for each scan leaf, 8~December 2026, as the edition's notice gives it (the edition's record of 9~December says that single leaves were read at effort xhigh); 27 leaves were read twice, every difference of content between the two readings was decided on the scan, and where neither reading matched the print, the print was followed (\nolinkurl{READINGS.tsv});
\item the assembly, the typesetting and the comparison of single leaves with the scan (\nolinkurl{CHECKED_PAGES.tsv}): Claude Opus~5.5 (Anthropic) at effort max, 9~December 2026;
\item the English translation: Claude Opus~5.5 (Anthropic), all 53 part files, over the Anthropic Message Batches API on 15~December 2026, 47 at effort high and 6 at effort xhigh (a part translated at effort xhigh is one whose first answer, at effort high, failed a check and was translated again);
\item this one-document form for Hexagon, which accepts pdfLaTeX sources only: Claude Opus~5.5 (Anthropic) at effort max, 16~December 2026. The two editions were typeset as separate books with XeLaTeX; here they are set with pdfLaTeX in Latin Modern, on the editions' own page size, with the editions' words unchanged. The astronomical signs, which the editions take from a system font, come from the fonts of the TeX distribution: the nodes, the opposition and the signs of Venus and Jupiter from the wasy fonts, the signs of Ceres, Pallas and Juno and the curled beta of a formula from one-glyph PDFs whose glyph is text, and the pointing hand from ZapfDingbats.
\end{itemize}
\nolinkurl{TRANSLATED_BY.tsv} in the translated edition names the model and its setting for every part file.

\section*{How the editions were made}
\emph{Transcription.} The original-language edition is editable LaTeX throughout: prose, formulas, tables, notes, the title pages, the publisher's lists and the figures, which are TikZ drawings. The portraits on the title pages, the Gauss medal, the plan of the site of the observatory in 1788 and the two views of the old and the new observatory on the plate are images from the G\"ottingen scan at full resolution (\nolinkurl{ILLUSTRATIONS.tsv}); all printed lettering outside these images, the captions included, is text. Historical spellings, figures and statements are kept, obvious misprints of the original included. Uncertain readings are marked in the source with \texttt{\textbackslash SourceUncertain}: the more likely reading is printed, and each such place is listed with the other readings the scan allows in \nolinkurl{DOUBTS.tsv}.

\emph{Translation.} It follows the original-language edition of 9~December 2026 line for line: every line of every part file has its line, and every formula, table, figure and page mark stands as it stands there. The German text remains the source.

\section*{Check state}
Of the original-language edition's leaves, 27 were read twice and differences decided on the scan, and single leaves were compared with the scan, as described above. This deposit follows the edition as it stood on 9~December 2026. The translation was checked by script: every translated line keeps the LaTeX commands, dollar signs, braces, footnote marks and numbers of its source line (a word, a number or a formula may move to the neighbouring line of the same sentence), no line with words in the source is empty, and no text is replaced by a bracketed note. No second model has read the translation against the source for meaning. The translation is a draft, as its notice says, because the transcription it follows has not yet been read a second time against the scans. Corrections are welcome.

\section*{Human work used}
The authors of the essays keep their authorship: A.~Galle, Clemens Schaefer and Martin Brendel; so do the volume's editors, M.~Brendel and L.~Schlesinger, who sign its closing remarks, and H.~Thiersch, who signs the page on the Gauss medal as the Society's presiding secretary. The writings of Gauss and others that the essays quote keep their authors. Our translation is not attributed to any of them.

\section*{Rights}
The texts of Gauss and of the historical editors and authors who died in 1955 or earlier and whose texts were first published in 1930 or earlier are in the public domain in the European Union and the United States. The AI-produced transcription, translation, corrections and typesetting are dedicated to the public domain under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}).

One essay is the text of a later scholar whose rights belong to him or his heirs, and this deposit leaves it out, in the original and in the translation, with the page of the project's rights notice that the editions set at its head:
\begin{itemize}
\item Clemens Schaefer, \emph{\"Uber Gauss' physikalische Arbeiten (Magnetismus, Elektrodynamik, Optik)}, the second essay of the volume (scan leaves 176--395, its pages 1--217), between Galle's essay and Brendel's, with its title pages, its index and the publisher's list that follows it, as the editions mark them.
\end{itemize}
One line stands in its place. The volume's contents, its closing remarks and the other publisher's lists, which name the essay, are printed as the volume has them. The complete editions, with this essay, are in the repository named below.

\section*{The XeLaTeX editions}
The two editions as separate books with their PDFs, together with the other volumes, are at \url{https://github.com/KokunoYumeto/gauss-collected-works}.

\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{orig-}
\pdfbookmark[-1]{Part I. Original text}{orig-edition}
\hypertarget{part-orig}{}\zlabel{part-orig}
\begingroup
\selectlanguage{german}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\pagestyle{fancy}\fancyhf{}\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{0pt}\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\NoSourceHead}{\fancyhead{}\fancyfoot[L]{}\fancyfoot[R]{}}
\GaussNewcommand{\HistoricalHead}[3]{\NoSourceHead\fancyhead[#2]{\small #1}\fancyhead[C]{\fontsize{7.5}{9}\selectfont #3}}
\GaussNewcommand{\HistoricalFoot}[2]{\fancyfoot[L]{\small #1}\fancyfoot[R]{\small #2}}

\providecommand{\SourceUncertain}[2]{#1}
\providecommand{\AstroFont}{}
\providecommand{\GreekFont}{}
\providecommand{\CyrFont}{}
\providecommand{\SignSerif}{}
\GaussNewcommand{\AstroSign}[1]{\ensuremath{\mathord{\text{\GaussSignCode{#1}}}}}
\providecommand{\Sun}{\AstroSign{2609}}\providecommand{\SunSign}{\AstroSign{2609}}\providecommand{\SignSun}{\AstroSign{2609}}
\providecommand{\Sunsign}{\AstroSign{2609}}\providecommand{\AstroSun}{\AstroSign{2609}}
\providecommand{\MoonSign}{\AstroSign{263E}}\providecommand{\Moon}{\AstroSign{263E}}\providecommand{\SignMoon}{\AstroSign{263E}}
\providecommand{\AstroMoon}{\AstroSign{263E}}
\providecommand{\SignEarth}{\AstroSign{2641}}\providecommand{\AstroEarth}{\AstroSign{2641}}
\providecommand{\Mercury}{\AstroSign{263F}}\providecommand{\PlanetMercury}{\AstroSign{263F}}
\providecommand{\Venus}{\AstroSign{2640}}\providecommand{\PlanetVenus}{\AstroSign{2640}}
\providecommand{\Mars}{\AstroSign{2642}}\providecommand{\PlanetMars}{\AstroSign{2642}}\providecommand{\mars}{\AstroSign{2642}}
\providecommand{\Jupiter}{\AstroSign{2643}}\providecommand{\PlanetJupiter}{\AstroSign{2643}}\providecommand{\jupiter}{\AstroSign{2643}}
\providecommand{\Saturn}{\AstroSign{2644}}\providecommand{\PlanetSaturn}{\AstroSign{2644}}\providecommand{\Saturnsign}{\AstroSign{2644}}
\providecommand{\Uranus}{\AstroSign{2645}}
\providecommand{\Ceres}{\AstroSign{26B3}}\providecommand{\Pallas}{\AstroSign{26B4}}\providecommand{\PallasSign}{\AstroSign{26B4}}
\providecommand{\PlanetPallas}{\AstroSign{26B4}}\providecommand{\Juno}{\AstroSign{26B5}}\providecommand{\Vesta}{\AstroSign{26B6}}
\providecommand{\AscNode}{\AstroSign{260A}}\providecommand{\AscendingNode}{\AstroSign{260A}}\providecommand{\Node}{\AstroSign{260A}}
\providecommand{\Knoten}{\AstroSign{260A}}\providecommand{\DescNode}{\AstroSign{260B}}
\providecommand{\Conjunction}{\AstroSign{260C}}\providecommand{\Opposition}{\AstroSign{260D}}
\providecommand{\VernalEquinox}{\AstroSign{2648}}
\providecommand{\PointingHand}{\AstroSign{261B}}
\providecommand{\Thaler}{{\GaussResponse}}
\providecommand{\Reichsthaler}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\ThalerSign}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\UprightNeq}{\mathrel{\ooalign{$=$\cr\hidewidth$\vert$\hidewidth\cr}}}
\providecommand{\varbeta}{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}
\providecommand{\GreekText}[1]{{\GreekFont #1}}
\providecommand{\CyrText}[1]{{\CyrFont #1}}
\providecommand{\cyrillicfont}{\CyrFont}
\providecommand{\TextFraktur}[1]{\textfrak{#1}}
\providecommand{\SourcePlate}[2]{\begin{center}\includegraphics[width=\linewidth]{#1}\end{center}}

\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or
  heirs. It is in our edition on GitHub.}]}
\ifcsname OtherRights\endcsname\expandafter\RenewEnviron\else\expandafter\NewEnviron\fi{OtherRights}[1]{%
  \ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par
  \else\par\BODY\par\fi}
\GaussNewcommand{\SourceScope}{2, 4, 6, 8, 10--168, 170--172, 174--176, 178, 180--396, 398, 400--542, 544--660}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}
\OmitOtherRightstrue


\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{2}\NoSourceHead
\begin{center}
{\Huge CARL FRIEDRICH GAUSS WERKE}

\vspace{4\baselineskip}

{\Large\textbf{BAND XI\,2.}}
\end{center}
\clearpage\SourceLeaf{4}\NoSourceHead
\begin{center}
{\fontsize{30}{36}\selectfont CARL\ \ FRIEDRICH\ \ GAUSS}\par
\vspace{4.5\baselineskip}
{\fontsize{44}{52}\selectfont\bfseries WERKE}\par
\vspace{5\baselineskip}
{\large\bfseries\textls[120]{ELFTEN BANDES ZWEITE ABTEILUNG.}}\par
\vspace{4\baselineskip}
\includegraphics[width=.34\textwidth]{orig_XI2_s0004_portrait.png}\par
\vspace{5\baselineskip}
{\footnotesize\bfseries HERAUSGEGEBEN}\par
\vspace{.8\baselineskip}
{\scriptsize\bfseries VON\ \ DER}\par
\vspace{.8\baselineskip}
{\large GESELLSCHAFT\ \ DER\ \ WISSENSCHAFTEN}\par
\vspace{.8\baselineskip}
{\scriptsize\bfseries ZU}\par
\vspace{.8\baselineskip}
{\Large\textls[400]{GÖTTINGEN.}}\par
\vspace{.8\baselineskip}
{\large IN\ \ KOMMISSION\ \ BEI\ \ JULIUS\ \ SPRINGER\ \ IN\ \ BERLIN.}\par
\vspace{.8\baselineskip}
{\large\bfseries 1924---1929.}
\end{center}
\clearpage\SourceLeaf{6}\begingroup\NoSourceHead
\begin{center}
\vspace*{3\baselineskip}
{\fontsize{30}{36}\selectfont CARL FRIEDRICH GAUSS}\par
\vspace{2\baselineskip}
{\fontsize{36}{42}\selectfont\textbf{WERKE}}\par
\vspace{4\baselineskip}
{\large\textbf{ELFTEN BANDES ZWEITE ABTEILUNG}}\par
\vspace{.6\baselineskip}
{\normalsize ABHANDLUNG 1}\par
\vspace{4\baselineskip}
{\small HERAUSGEGEBEN}\par
\vspace{1.5\baselineskip}
{\scriptsize VON DER}\par
\vspace{2\baselineskip}
{\Large GESELLSCHAFT DER WISSENSCHAFTEN}\par
\vspace{1.5\baselineskip}
{\tiny ZU}\par
\vspace{1.5\baselineskip}
{\Large\textls[300]{GÖTTINGEN}}\par
\vspace{5\baselineskip}
{\large IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN}\par
\vspace{\baselineskip}
{\large 1924.}\par
\end{center}
\clearpage\endgroup
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS VON A. GALLE}{orig-div-8-0}\hypertarget{orig-div-8-0}{}\zlabel{orig-div-8-0}\SourceLeaf{8}\NoSourceHead\HistoricalFoot{XI 2 Abh. \SourceUncertain{1}{1 or a stray mark}}{1}
\begin{center}
{\LARGE ÜBER DIE\\[2pt]
GEODÄTISCHEN ARBEITEN VON GAUSS\par}
\vspace{6\baselineskip}
{\small VON\par}
\vspace{6\baselineskip}
{\large A. GALLE\par}
\end{center}
\vfill
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{10}\NoSourceHead\HistoricalFoot{}{1*}
\begin{flushright}\begin{minipage}{.5\textwidth}\small Die Wissenschaft soll die Freundin der Praxis sein, aber nicht ihre Sklavin, sie soll ihr schenken, aber nicht ihr dienen.\par
\hfill\textsc{Gauss} nach M. \textsc{Stern}.\hspace*{1.5em}\end{minipage}\end{flushright}

\bigskip
\begin{center}\large\textls[200]{Einleitung}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\noindent\hspace*{2em}\textls[150]{Verzeichnis der Abkürzungen}.\par
\noindent\hangindent=4em\hangafter=1 Werke für C. F. \textsc{Gauss}, Werke, Bd. I—XI.\par
\noindent\hangindent=4em\hangafter=1 G.-\textsc{Sch}. für Briefwechsel zwischen C. F. \textsc{Gauss} und H. C. \textsc{Schumacher}, herausgegeben von C. A. F. \textsc{Peters}. 6 Bände, Altona 1860—65.\par
\noindent\hangindent=4em\hangafter=1 G.\,-\,B. für Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}. Herausgegeben auf Veranlassung der Königlich Preussischen Akademie der Wissenschaften. Leipzig 1880.\par
\noindent\hangindent=4em\hangafter=1 G.-O. für \textsc{Wilhelm Olbers}, sein Leben und seine Werke. Zweiter Band. Briefwechsel zwischen \textsc{Olbers} und \textsc{Gauss}. Erste Abteilung. Berlin 1900. Zweite Abteilung. Berlin 1909.\par
\noindent\hangindent=4em\hangafter=1 G.-G. für Briefe von \textsc{Gauss} an \textsc{Gerling} und von \textsc{Gerling} an \textsc{Gauss}, nicht veröffentlicht.}\endgroup.\end{center}

Als sich \textsc{Gauss} auf dem Collegium Carolinum in Braunschweig für die Universitätsstudien vorbereitete, fand er 1794, also im Alter von siebzehn Jahren die Methode der kleinsten Quadrate. Während die Konstruktion des Siebzehnecks, die ihm zwei Jahre später glückte, nach glaubwürdigen Berichten\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{W. \textsc{Sartorius v. Waltershausen}, \textit{Gauss zum Gedächtnis}, Leipzig 1856.}\endgroup{} die endgültige Entscheidung für das Studium der Mathematik zur Folge hatte, und damit seinem Leben die innere Richtung wies, hat jene frühere Entdeckung dazu beigetragen, seinen äusseren Lebensgang zu beeinflussen.

Zum ersten Mal erwähnt \textsc{Gauss} dieses Verfahren in einem Schreiben an den Freiherrn \textsc{von Zach} in Gotha, mit dem er, vermutlich auf den Rat des Obersten \textsc{von Lecoq} (vgl. weiter unten Nr. 8, S. 16) in einen Briefwechsel getreten war, in dessen Verlaufe er um die Erlaubnis bat, auf der Gothaer Sternwarte einige Zeit zu seiner Ausbildung zu beobachten\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Vergl. M. \textsc{Brendel}, \textit{Über Gauss' praktisch-astronomische Arbeiten}, in diesem Bande.}\endgroup. In den von \textsc{von Zach} begründeten und redigierten »Allgemeinen Geographischen Ephemeriden« war ein Auszug von \textsc{Ulügh Beighs} Zeitgleichungstafel erschienen\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Allg. Geogr. Ephemeriden Band 3, 1799 Februar, S. 182,Werke, Bd. XI 1.}\endgroup, auf den \textsc{Gauss} im Frühjahr
\clearpage\SourceLeaf{11}\HistoricalHead{4}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent 1799 sein Verfahren anwandte und dabei zu »manchen ganz kuriosen Resultaten« gelangte. Er hebt hervor, dass er dabei eine ihm eigentümliche, seit Jahren gebrauchte Methode benutzt habe, Grössen, die zufällige Fehler involvieren, auf eine willkürfreie, konsequente Art zu kombinieren\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{G.-\textsc{Sch}. Nr. 410. Werke VIII, S. 138, vergl. G.-O. Nr. 255, Werke VIII, S. 140.}\endgroup.

Die Methode der kleinsten Quadrate war zugleich für \textsc{Gauss} eine der Brücken, die von der reinen zur angewandten Mathematik hinüberführten und damit die vielseitige Entfaltung seines Geistes ermöglichten, der auch auf allen praktischen Gebieten, denen er sich zuwandte, bahnbrechend wirkte. \textsc{Gauss} hat in der Betätigung in beiden Richtungen sein höchstes Ideal erblickt und dies \textsc{Olbers} gegenüber in die im Ausdruck sich beschränkenden, aber die Sache treffenden Worte gekleidet, die wie eine vorahnend verfasste Überschrift über seinem Leben und Wirken leuchten: »Der feinste Geometer und der vollendete Astronom --- das sind zwei Titel, die ich von ganzem Herzen einzeln hoch schätze, und denen ich mit leidenschaftlicher Wärme huldige, wenn sie vereint sind«\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{G.-O. Nr. 1.}\endgroup.

\begin{center}\rule{6em}{0.4pt}\end{center}

\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-11b}{}\HistoricalHead{4}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begin{center}\textbf{I. Abschnitt.\quad Die Methode der kleinsten Quadrate.}\end{center}

\textbf{1. Entstehungszeit.} \textsc{Gauss} hat nach seinem eigenen Zeugnis auf das von ihm gebrauchte Verfahren, für das er später nach \textsc{Legendres} Vorgang den Namen »Methode der kleinsten Quadrate« einführte, niemals grossen Wert gelegt, und zwar insofern nicht, als ihm vom ersten Anfang an der Gedanke so natürlich, so äusserst naheliegend schien, dass er nicht im geringsten zweifelte, viele Personen, die mit Zahlenrechnungen zu verkehren gehabt, z. B. \textsc{Euler}, \textsc{Lambert}, \textsc{Halley}, müssten von selbst auf einen solchen Kunstgriff gekommen sein und ihn gebraucht haben, ohne deswegen es der Mühe wert zu halten, viel Aufhebens von einer so natürlichen Sache zu machen. Namentlich hat er sich oft geäussert, er wolle die allergrösste Wette eingehen, dass \textsc{Tobias Mayer} bei seinen Rechnungen dieselbe Methode schon angewandt habe. Später musste er sich allerdings aus Papieren von \textsc{Mayer}, die er in die Hände bekam, überzeugen, dass er jene Wette verloren haben würde\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{G.-\textsc{Sch}. Nr. 701, Werke VIII, S. 141.}\endgroup.
\clearpage\SourceLeaf{12}\HistoricalHead{5}{R}{DIE METHODE DER KLEINSTEN QUADRATE.}
Auf der andern Seite betonte er in den Briefen an seine Freunde, dass er früher als \textsc{Legendre}, der ihm mit der Veröffentlichung zuvorgekommen war, die Methode gefunden hatte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. \textsc{v. Lindenau} und \textsc{Bohnenberger}, Zeitschrift für Astronomie, Bd. II, S. 192, Fussnote.}\endgroup. Er erwähnt dabei, dass er sie verschiedenen seiner Mitstudierenden mitgeteilt habe, unter anderm seinem Freunde \textsc{Bolyai}. Auch hatte er sie dem damals sechzigjährigen \textsc{Klügel} gezeigt, den er 1799 in Helmstedt getroffen zu haben scheint.

\textsc{Gauss} hat aber das Verfahren in Bezug auf den grossen Nutzen, den es leistet, durchaus nicht unterschätzt; und es bleibt nur merkwürdig, dass er es in einem Alter entdeckt hat, in dem die für einen erfahrenen Rechner in ihrer Tragweite vielleicht übersehbare Erfindung andern ganz fern gelegen hätte.

\textbf{2. Grundgedanke.}\quad Auf den Grundgedanken kam er zuerst im Herbst 1794, als er in dem Werke von \textsc{Lambert} »\textit{Beiträge zum Gebrauch der Mathematik und deren Anwendung}« die Betrachtungen über die Behandlung einer Überzahl von Beobachtungen las. Es handelt sich offenbar um den Artikel\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Bd. I, Berlin 1765, S. 424.}\endgroup{} »\textit{Theorie der Zuverlässigkeit der Beobachtungen und Versuche}«, in dem \textsc{Lambert} unter andern Beispielen die Länge des tropischen Jahres, wofür zwei Beobachtungen genügen würden, aus \textsc{Cassinis} mehr als ein halbes Jahrhundert umfassenden Beobachtungen der Zeiten der Nachtgleichen und Sonnenwenden berechnet. Das Verfahren, das \textsc{Lambert} geometrisch einkleidet, kommt auf folgendes hinaus:

Die Fehlergleichungen haben in seinem Beispiel die einfache Form
\[
l_i+v_i=t_ix+y,
\]
\noindent so dass die Normalgleichungen
\[
[tl]=[t^2]x+[t]y\quad\text{und}\quad[l\SourceUncertain{]}{\}}=[t].x+ny
\]
\noindent lauten.\quad\textsc{Lambert} teilt nun die \(n\) Beobachtungen in zwei Teile und setzt statt der letzten Normalgleichung für die beiden Teile getrennt
\[
[l_1]=[t_1].x+n_1y\quad\text{und}\quad[l_2]=[t_2].x+n_2y
\]
\noindent oder mit Einführung von Mittelwerten\SourceUncertain{.}{} \(L,\SourceUncertain{{}^{i}}{}\,T\)
\[
L_1=T_1x+y\quad\text{und}\quad L_2=T_2x+y,
\]
\clearpage\SourceLeaf{13}\HistoricalHead{6}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent woraus er
\[
x=\frac{L_1-L_2}{T_1-T_2},\qquad y=L_1-T_1\,\frac{L_1-L_2}{T_1-T_2}
\]
\noindent berechnet. Hierbei beachtet er nicht, dass die Werte \(x\), \(y\) aus zwei verschiedenen Beobachtungsreihen erhalten und daher nicht dieselben in beiden Gleichungen sind, abgesehen davon, dass die Gewichte nicht berücksichtigt werden.

\textsc{Gauss} fühlte, obgleich \textsc{Lambert} ein befriedigendes Resultat erhalten hatte, den Mangel eines festen Prinzips und gelangte von Zweckmässigkeitsrücksichten ausgehend zu seiner Methode.

Möglicherweise haben einige Bemerkungen \textsc{Lamberts}, dessen Schreibweise nicht einer anregenden Wirkung entbehrt, seinen Gedankengang mit beeinflusst. \textsc{Lambert} unterscheidet bereits die regelmässigen und zufälligen Fehler und beschäftigt sich nur mit den letzteren, die er unvermeidliche nennt. Von ihnen sagt er aus, dass gleich grosse Abweichungen nach beiden Seiten gleich möglich sind, dass die geringeren Fehler häufiger, die grösseren seltner sind und dass eine Kurve, welche die Wahrscheinlichkeiten (die er als Möglichkeiten bezeichnet) zu Ordinaten hat, sich selbst auf beiden Seiten ähnlich (symmetrisch) ist; die mittelste Ordinate (im Anfangspunkte) ist die grösste, die Kurve hat auf beiden Seiten einen Wendepunkt, und zu äusserst ist die Abszissenachse ihre Tangente. Wird noch hinzugefügt, dass \textsc{Lambert} die Fehler als Grössen erster Ordnung betrachtet, deren Dignitäten (Potenzen) vernachlässigt werden können, und demnach Differentialformeln für die Beziehungen zwischen verschiedenen Fehlern verwendet, so sind die wesentlichsten Punkte, die in Betracht kommen, zusammengestellt.

In einem nach dem Vortrage von \textsc{Gauss} ausgearbeiteten Vorlesungsheft über die Methode der kleinsten Quadrate aus dem Winterhalbjahr 1852/53 wird der Weg angegeben, auf dem er zu einem Kriterium für die Unvollkommenheit einer Beobachtungsreihe gelangte. Als vollkommen stellte er dabei eine Reihe hin, bei der alle Beobachtungen fehlerfrei sind. Die Summe der absoluten Werte der Fehler verwarf er als Mass der Unvollkommenheit: 1. weil dadurch der mathematischen Einheit und Reinheit widersprochen würde, 2. weil die verschiedene Verteilung der Fehler dabei unberücksichtigt bliebe, 3. weil dieses Prinzip in vielen Fällen keine Entscheidung gäbe, 4. weil die
\clearpage\SourceLeaf{14}\HistoricalHead{7}{R}{DIE METHODE DER KLEINSTEN QUADRATE.}
\noindent Anwendung der Methode mit Schwierigkeiten verbunden wäre und 5. weil die überschüssigen Beobachtungen nur in soweit in Betracht kämen, als sie zur entscheidenden Wahl beitrügen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vgl. \textsc{Dedekind}, \textit{Gauss in seiner Vorlesung über die Methode der kleinsten Quadrate.} Festschrift der Königl. Gesellschaft der Wissenschaften zu Göttingen. Berlin 1901, S. 50. Zu 1. hat sich \textsc{Gauss} öfter geäussert, z. B. in der Anzeige der \textit{Theoria Combinationis} vom 26. Februar 1821 in den Göttingischen gelehrten Anzeigen, Werke IV, S. 97. Zu 2. bemerkt er, es würde z. B. einerlei sein, ob ein Fehler zweimal gemacht ist, oder ob einmal der doppelt so grosse Fehler und das andremal der Fehler 0 gemacht worden wäre, wobei offenbar die letztere Beobachtung schlechter wäre. Bei 3. käme es, wenn nur eine unbekannte Grösse auftritt, darauf an, ob die Zahl der Beobachtungen gerade oder ungerade ist. Im letzteren Falle würde der mittlere der Beobachtungswerte die kleinste Unvollkommenheit darstellen, während im andern Falle sich dieselbe Unvollkommenheit der Beobachtungen ergeben würde, welchen Wert man immer zwischen den beiden mittleren der nach der Grösse geordneten Beobachtungswerte für den wahren oder genauesten annimmt. Zu 4. vgl. Werke VIII, S. 143; die Schwierigkeit würde auch darin bestehen, dass die Fehler ohne Rücksicht auf ihre Vorzeichen in die Rechnung eingeführt werden müssten. Zu 5. vgl. \textit{Theoria motus}, Art. 186.}\endgroup. Keinen dieser Fehler habe das Prinzip der Darstellung der Unvollkommenheit durch die Summe der geraden Potenzen, unter denen die Quadrate als die einfachsten den Vorzug verdienten.

\textsc{Gauss} hat, nach einer Bemerkung in demselben Heft, ausdrücklich gesagt, dass er in der Weise, wie er es vorgetragen habe, auf seine Methode gekommen sei. Mit Ausnahme der Gewichte und deren Anwendung hatte er bereits 1795 alles ausgearbeitet, so dass er für seinen Privatgebrauch die Methode anwenden konnte.

Am 17. Juni 1798 schrieb \textsc{Gauss} in sein \textit{Tagebuch}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vgl. Werke X 1, S. 533 [88].}\endgroup: »Calculus probabilitatis contra Laplace defensus«. Diese Bemerkung bezog sich wahrscheinlich auf den Inhalt einer Abhandlung von \textsc{Laplace} in den Memoiren der französischen Akademie von 1789\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Histoire de l'Académie des Sciences, Année 1789, Paris 1793 avec les Mémoires de Mathématique et de Physique pour la même année, tirés des registres de cette Académie (VIII. \textit{Sur les degrés mesurés des Méridiens et sur les longueurs observées du pendule} etc.)}\endgroup. Das hier angegebene Ausgleichungsverfahren beruht, wie auch \textsc{Gauss} in der \textit{Theoria motus} (Art. 186 Werke VII, S.254) erwähnt, auf einem von \textsc{Boscovich} aufgebrachten Prinzip, die Summe der positiven und negativen Fehler einander gleich und möglichst klein zu machen. \textsc{Boscovich} hat hierüber zuerst in dem von ihm mit Erläuterungen und Anmerkungen versehenen Werke: »\textit{Philosophiae recentioris a Benedicto Stay versibus traditae libri X cum adnotationibus et supplementis P. Rogerii Josephi Boscovich}«
\clearpage\SourceLeaf{15}\HistoricalHead{8}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent geschrieben\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Bd. II, S. 420---425, Rom 1760.}\endgroup. Als dann im Jahre 1770 in Paris eine (von dem Jesuiten P. \textsc{Hugon} verfasste) französische Übersetzung seines Berichtes über die Gradmessung im Kirchenstaate: »\textit{De litteraria expeditione per pontificiam ditionem 1755}« unter dem Titel: »\textit{Voyage astronomique et géographique dans l'état de l'église}« erschien, wurde seine Methode dort (S. 501---512) aufgenommen. Ausser dem an der erstgenannten Stelle fünf ausgewählte Gradmessungsbogen behandelnden Beispiele enthält die französische Ausgabe eine Anwendung auf neun Bogen, und in demselben Jahre veröffentlichte \textsc{Boscovich} eine Kometenbahnbestimmung, bei der das Verfahren zur Ableitung der Bahnelemente diente\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde herausgegeben von \textsc{Fr. von Zach} II, S. 306, 1800.}\endgroup. Es liegt aber kein Anhalt zu der Annahme vor, dass \textsc{Gauss} die Arbeiten von \textsc{Boscovich} gekannt hat. Später ist dieses Ausgleichungsverfahren als letztes und bevorzugtes von drei verschiedenen in die \textit{Mécanique céleste} (tome II, livre III, 1799) von \textsc{Laplace} aufgenommen und daselbst verwendet worden.

\textsc{Gauss} hat später unter Bezugnahme auf die Tagebuchnotiz nochmals \textsc{Olbers} gegenüber erwähnt\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{G.-O. Nr. 255, Werke VIII, S. 140.}\endgroup, dass er im Juni 1798 die Unverträglichkeit von \textsc{Laplaces} Methode mit den Grundsätzen der Wahrscheinlichkeitsrechnung dargetan habe. Zugleich wird man diesen Zeitpunkt als denjenigen annehmen dürfen, in dem \textsc{Gauss} auf die Begründung seiner Methode durch die Wahrscheinlichkeitsrechnung mit der Annahme des arithmetischen Mittels als Axiom kam\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Dies stimmt mit der Angabe eines Vorlesungsheftes überein, in dem (allerdings wohl irrtümlich) der 17. Juni 1797 (statt 1798) als Entstehungstag dieser Begründung bezeichnet ist.}\endgroup.

Hierzu äussert sich auch \textsc{Gauss} in einem Briefe an \textsc{Laplace} vom 30. Januar 1812: »Ich habe von der Methode der kleinsten Quadrate seit dem Jahre 1795 Gebrauch gemacht, und ich finde in meinen Papieren, dass der Monat Juni 1798 der Zeitpunkt ist, wo ich sie den Prinzipien der Wahrscheinlichkeitsrechnung angepasst habe. Eine Bemerkung darüber findet sich in einem Tagebuche, welches ich über meine mathematischen Beschäftigungen seit dem Jahre 1796 geführt und das ich in diesen Tagen Herrn v. \textsc{Lindenau} gezeigt habe. Indessen datieren meine \textls[120]{häufigen} Anwendungen dieser Methode erst vom Jahre
\clearpage\SourceLeaf{16}\HistoricalHead{9}{R}{DIE METHODE DER KLEINSTEN QUADRATE.}\HistoricalFoot{X\,2 Abh. 1.}{2}
\begingroup\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent 1802, von welcher Zeit an ich sie dann, so zu sagen, alle Tage bei meinen astronomischen Rechnungen über die neuen Planeten benützte«\footnote{Der Wortlaut des französisch abgefassten Briefes findet sich Werke X\,1, S. 373.}.

Im Frühjahr 1799 machte \textsc{Gauss} die bereits erwähnte Anwendung seiner Methode auf \textsc{Ulugh Beighs} Zeitgleichungstafel\footnote{Ein Zettel mit den wesentlichen Ergebnissen der hierauf bezüglichen Rechnung, die \textsc{Gauss} verlegt hatte, hat sich später wiedergefunden und ist in seinem Nachlass vorhanden. Vgl. hierüber Werke X\,1, S. 445 und XI\,1.}. Zum ersten Male aber wurde etwas darüber im Druck veröffentlicht in einer Notiz vom 24. August 1799 in \textsc{Zachs} Allgemeinen geographischen Ephemeriden (Bd. IV, S. 378, Werke VIII, S. 136), wo \textsc{Gauss} einen Druckfehler in der von \textsc{Zach} gegebenen Übersicht der Ergebnisse der Breitengradmessung zwischen Dünkirchen und Barcelona berichtigt (a. a. O., S. XXXV). Er benutzte seine Methode, um aus den vier gemessenen Stücken des Meridianbogens die Ellipse zu berechnen\footnote{Vgl. Werke VIII, S. 136---137.}.

Die Entdeckung der Ceres am 1. Januar 1801 hatte \textsc{Gauss} zur Beschäftigung mit der Bahnbestimmung des neuen Himmelskörpers veranlasst, die er mehrmals mit verbesserten Grundlagen wiederholte. Die Ephemeride, die er aus seinen VI. Elementen erhielt, führte zur Wiederauffindung des Planeten. Als sich nun die Beobachtungen mehrten, trat ausser der Aufgabe, die Bahn zu finden, die drei gegebenen Beobachtungen Genüge tut, die andere Forderung an ihn heran, die gefundene Bahn so zu verbessern, dass die Quadratsumme der Differenzen zwischen der Rechnung und dem ganzen Vorrat von Beobachtungen so gering als möglich wird, und dazu dient eben die Methode der kleinsten Quadrate\footnote{Während das V. und VI. Elementensystem wiederum auf drei Beobachtungen beruhten, scheint \textsc{Gauss} zuerst für das VII., sicher für das VIII. (siehe Werke VIII, S. 140), etwa im Februar 1802, die Methode der kleinsten Quadrate angewandt zu haben; \textsc{Zach} schreibt nämlich, dass \textsc{Gauss} jetzt seine Elemente den vorhandenen Beobachtungen möglichst genau anpassen wolle, und \textsc{Gauss} selbst sagt, dass sie die sämtlichen Palermer Beobachtungen möglichst genau darstellen. Vergl. Werke VI, S. 207.}.

\textsc{Gauss} wurde nun vielfach aufgefordert, seine Methode bekannt zu machen; aber nicht um sie geheim zu halten, sondern um zur vollkommenen Klarheit über ihre Begründung zu kommen, zögerte er mit der Veröffentlichung, da er eine Abneigung hatte, vorläufige Ergebnisse in Druck zu geben\footnote{Er bezeichnet es z. B. als sein »Prinzip, einzelne Lehrsätze \textls[120]{nicht} ins Publikum zu werfen, ehe er eine anständige Gelegenheit habe, sie gehörig zu entwickeln« (G.-G. 13. 12. 1837).}.
\clearpage\endgroup
\clearpage\SourceLeaf{17}\HistoricalHead{10}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent Im Jahre 1805 und besonders in dem folgenden Winter begann er aber die \textit{Theorie der Bewegung der Himmelskörper} auszuarbeiten, die er 1806 in deutscher Sprache vollendete. Die politische Lage Deutschlands und seine eigenen Verhältnisse, die nach seiner Verheiratung im Jahre 1805 und vor der Übersiedlung nach Göttingen (1807) wenig gesicherte und unruhige waren, störten vielfach seine Arbeit, und ausserdem verzögerte die Schwierigkeit, einen Verleger zu finden, die Drucklegung, bis 1807 \textsc{Perthes} unter der Bedingung der Abfassung in lateinischer Sprache den Verlag übernahm.

So kam es, dass das von \textsc{Legendre} 1806 herausgegebene Werkchen über die Berechnung der Kometenbahnen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{A. M. \textsc{Legendre}, \textit{Nouvelles méthodes pour la détermination des orbites des comètes avec un supplément contenant divers perfectionnemens de ces méthodes et leur application aux deux comètes de 1805.} Paris 1806.}\endgroup, das die Méthode des moindres carrés enthält, früher erschien, als die erste von \textsc{Gauss} in der \textit{Theoria motus corporum coelestium} (Liber II, Sectio III) gegebene Darstellung der Methode der kleinsten Quadrate (Werke VII, S. 236)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Vergl. über die verschiedenen Gelegenheiten, bei denen \textsc{Gauss} mit \textsc{Legendre} zusammengetroffen ist, \textsc{Stäckel}, \textit{Gauss als Geometer}, Werke X\,2, S. 20, Fussnote 5).}\endgroup. Während aber \textsc{Gauss} zu dieser Zeit bereits die Begründung durch die Wahrscheinlichkeitsrechnung\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{In der Theoria motus ist das nach \textsc{Gauss} benannte Fehlergesetz aufgestellt, das 1808 auch von \textsc{Adrain} aus andrer Annahme entwickelt wurde.}\endgroup, unter Annahme seines Fehlergesetzes und des nun hieraus folgenden arithmetischen Mittels als Grundsatz, gefunden hatte, ging \textsc{Legendre} nur von Zweckmässigkeitsrücksichten unter Hinweis auf statische Analogien aus\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{\textsc{Legendre} fügt der Bestimmung einer parabolischen Kometenbahn aus drei Beobachtungen durch seine Methode der unbestimmten Korrektionen folgende Bemerkung bei:\par »Man muss dann, wenn alle Bedingungen des Problems passend ausgedrückt sind, die Koeffizienten so bestimmen, dass die Fehler möglichst klein gemacht werden. Die Methode, die mir zu diesem Zwecke die einfachste und allgemeinste zu sein scheint, besteht darin, die Summe der Quadrate der Fehler zu einem Minimum zu machen. Man erhält dann ebensoviele Gleichungen, als unbekannte Koeffizienten vorhanden sind, wodurch die Bestimmung aller Bahnelemente erreicht wird. Da die Methode, die ich Methode der kleinsten Quadrate nenne, vielleicht von grossem Nutzen in allen Fragen der Physik und Astronomie sein kann, wo es sich darum handelt, aus der Beobachtung die genauesten Ergebnisse, welche sie liefern kann, zu erhalten, so habe ich im Anhang (S. (74)---(75)) besondere Einzelheiten hinzufügt und eine Anwendung auf die Meridianmessung in Frankreich gegeben«.\par In diesem Anhang macht \textsc{Legendre} folgende Ausführungen:\par »Wenn die Zahl der (linearen) Gleichungen die der Unbekannten übertrifft, tritt notwendig eine Willkür bei der Verteilung der Fehler auf, und man darf nicht erwarten, dass alle Hypothesen zu genau den-}\endgroup.
\clearpage\SourceLeaf{18}\HistoricalHead{11}{R}{DIE METHODE DER KLEINSTEN QUADRATE.}\HistoricalFoot{}{2*}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent selben Resultaten führen werden; aber man muss sie in der Weise vornehmen, dass die extremen Fehler ohne Rücksicht auf ihre Vorzeichen in möglichst enge Grenzen eingeschlossen werden.\par\indent Von allen Prinzipien, die man hierfür vorschlagen kann, ist meiner Meinung nach das allgemeinste, genaueste und am leichtesten anwendbare dasjenige, das die Summe der Quadrate der Fehler zu einem Minimum macht. Hierdurch wird zwischen den Fehlern eine Art Gleichgewicht hergestellt, welches verhindert, dass die extremen vorwiegen, und sehr geeignet ist, das der Wahrheit am nächsten kommende Ergebnis des Gleichungssystems erkennen zu lassen«.\par\indent Nachdem er sodann angegeben hat, in welcher Weise die Gleichungen des Minimums (d.\,h. die Normalgleichungen) gebildet werden, weist er darauf hin, dass das arithmetische Mittel der einfachste Fall der Methode ist. Er fährt dann fort:\par\indent »Bei der Bestimmung eines Punktes \(x\), \(y\), \(z\) im Raume, für dessen Koordinaten durch verschiedene Beobachtungen \(a'\), \(b'\), \(c'\); \(a''\), \(b''\), \(c''\); \(\ldots\) gefunden seien, ist das Quadrat der Entfernung für die erste Beobachtung
\[
(a'-x)^2+(b'-y)^2+(c'-z)^2;
\]
\noindent aus allen \(n\) Beobachtungen erhält man für das Minimum der Summe der Quadrate der Entfernungen
\[
x=\frac{\int a}{n},\quad y=\frac{\int b}{n},\quad z=\frac{\int c}{n},
\]
\noindent woraus man sieht, dass der Schwerpunkt des Systems folgende allgemeine Eigenschaft hat:\par\indent \textls[120]{Teilt man die Masse eines Körpers in gleiche und genügend kleine Moleküle, um sie als Punkte betrachten zu können, so ist die Summe der Quadrate der Entfernungen der Moleküle vom Schwerpunkt ein Minimum.}\par\indent Man sieht also, dass die Methode der kleinsten Quadrate in gewisser Weise das Zentrum erkennen lässt, um das sich alle durch die Erfahrung erlangten Resultate in der Weise ordnen lassen, dass sie sich möglichst wenig davon entfernen.«}\endgroup
Die Erwähnung dieser Schrift in der »Monatlichen Correspondenz« (Bd. XIV, S. 70) hat \textsc{Gauss} nicht veranlasst, sie kennen zu lernen, weil er bei seiner Methode der Bahnbestimmung ganz in der Kette seiner eigenen Ideen bleiben wollte. Er erfuhr aber aus einer Bemerkung von \textsc{Lalande}, dass darin jene Methode enthalten sei und vermutete alsbald, dass sie mit seinem Prinzip übereinstimmte. Wie fern \textsc{Gauss} bei der Priorität von \textsc{Legendres} Veröffentlichung das Empfinden verletzter Eitelkeit lag, wie er vielmehr nach seinen eigenen Worten um der Sache und nicht um seiner selbst willen arbeitete, und dass er, wie \textsc{Zimmermann} von ihm rühmte, ein sehr edeldenkender und uninteressierter junger Mann war, dafür ist die Übertragung der von \textsc{Legendre} angewandten Bezeichnung auf seine eigene Erfindung ein sichtbares Zeugnis.

Am 25. November 1810 überreichte \textsc{Gauss} der Sozietät der Wissenschaften in Göttingen die \textit{Disquisitio de elementis ellipticis Palladis} (Werke VI, S. 1), in der er die reduzierten Normalgleichungen aufstellt und damit zugleich die Bezeichnungen des nach ihm benannten Algorithmus\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. \textsc{Helmert}, \textit{Die Ausgleichsrechnung usw.} 2. Aufl. 1907. S. 120.}\endgroup{} einführt, auch den Wert für das Minimum der Quadratsumme der Fehler angibt.
\clearpage\SourceLeaf{19}\HistoricalHead{12}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent Im Jahre 1816 folgte dann ein Aufsatz: »\textit{Bestimmung der Genauigkeit der Beobachtungen«} in der Zeitschrift für Astronomie und verwandte Wissenschaften von \textsc{Lindenau} und \textsc{Bohnenberger}, Bd. I, S. 185 (Werke IV, S. 109), in dem \textsc{Gauss} den wahrscheinlichen Fehler aus einer hinlänglichen Anzahl wirklicher Beobachtungsfehler finden lehrt und zur Vergleichung auch aus andern Potenzsummen wahrer Beobachtungsfehler ableitet.

\textbf{3. Zweite Begründung.} Inzwischen hatte \textsc{Laplace} in der zum ersten Male 1809 erschienenen \textit{Théorie analytique des Probabilités} nachgewiesen, dass unter allen linearen Kombinationen, die man mit den Fehlergleichungen\footnote{Die besonders durch W.\,\textsc{Jordan} (\textit{Handbuch der Vermessungskunde}, I. Band: \textit{Ausgleichungsrechnung} 4. Aufl. 1895, S. 41) und F. R. \textsc{Helmert} (a. a. O. S. 39) üblich gewordene Bezeichnung »Fehlergleichungen« kommt bereits bei \textsc{Gauss} vor (Werke V, S. 632 und IX, S. 290).} vornehmen kann, diejenige, welche man als Methode der kleinsten Quadrate bezeichnet, in dem Sinne die vorteilhafteste ist, als sie Werte liefert, bei denen kleinstmögliche Fehler\footnote{\textsc{Laplace} versteht darunter den kleinsten durchschnittlichen Fehler, d. h. den durchschnittlichen Wert aller positiv genommenen Fehler.} zu befürchten sind, und zwar ohne Rücksicht auf die Form des Gesetzes, dem der Fehler der einzelnen Beobachtung unterworfen ist. Allerdings beschränkte sich seine Untersuchung auf zwei Unbekannte, auch setzte er voraus, dass positive und negative Fehler gleichen Betrages gleich wahrscheinlich seien und für alle Beobachtungen dasselbe, wenn auch ein beliebiges Fehlergesetz gelte, und nahm ausserdem an, dass die Anzahl der Beobachtungen unendlich gross sei, so dass es ganz im Dunkeln blieb, was bei einer mässigen Anzahl von Beobachtungen zu tun sei.

\textsc{Gauss} erhielt am 23. Januar 1812 mehrere kleine Aufsätze von \textsc{Laplace} über diesen Gegenstand, die ihm viel Interessantes zu enthalten schienen\footnote{G.-O. Nr. 255. Vielleicht ist hier auf den ersten der als »Additions par M. le Cte. \textsc{Laplace}« erschienenen Aufsätze: \textit{Du milieu, qu'il faut choisir entre les résultats d'un grand nombre d'observations} in der Connaissance des Tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs pour l'an 1813; publiée par le bureau des longitudes; Paris, juillet 1811; p. 213---223 Bezug genommen, in dem \textsc{Laplace} auf eine eingehendere Behandlung in seinem zu publizierenden Werke über Wahrscheinlichkeiten hinweist.}. Ob \textsc{Gauss} dadurch mit veranlasst wurde, eine andre Grundlage als die in der \textit{Theoria motus} angewandte zu suchen, muss dahin gestellt bleiben. Er selbst hat sich ausser an den sogleich zu erwähnenden Stellen seiner Veröffentlichungen später in einem Briefe an \textsc{Bessel} vom 28. Februar 1839 (G.-B.
\clearpage\SourceLeaf{20}\HistoricalHead{13}{R}{DIE METHODE DER KLEINSTEN QUADRATE.}
\noindent Nr. 176) in folgender Weise geäussert: »Dass ich die in der \textit{Theoria motus corp. coel.} angewandte Metaphysik für die Methode der kleinsten Quadrate späterhin habe fallen lassen, ist vorzugsweise auch aus einem Grunde geschehen, den ich selbst öffentlich nicht erwähnt habe. Ich muss es nämlich in alle Wege für weniger wichtig halten, denjenigen Wert einer unbekannten Grösse auszumitteln, dessen Wahrscheinlichkeit die grösste ist, die ja doch immer nur unendlich klein bleibt, als vielmehr denjenigen, an welchen sich haltend man das am wenigsten nachteilige Spiel hat; oder wenn \(fa\) die Wahrscheinlichkeit des Wertes \(a\) für die Unbekannte \(x\) bezeichnet, so ist weniger daran gelegen, dass \(fa\) ein Maximum werde, als daran, dass \(\int fx\,.\,F(x-a)\,dx\), ausgedehnt durch alle möglichen Werte des \(x\), ein Minimum werde, indem für \(F\) eine Funktion gewählt wird, die immer positiv und für grössere Argumente auf eine schickliche Art immer grösser wird. Dass man dafür das Quadrat wählt, ist rein willkürlich und diese Willkürlichkeit liegt in der Natur der Sache. Ohne die bekannten, ausserordentlich grossen Vorteile, die die Wahl des Quadrates gewährt, könnte man jede andere jenen Bedingungen entsprechende Funktion wählen«\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VIII, S. 147.\quad Vergl. Werke IV, S. 97.}\endgroup.

\textbf{4. Dritte Begründung.}\quad Als \textsc{Gauss} am 15. Februar 1821 der Königlichen Sozietät die Abhandlung: »\textit{Theoria combinationis observationum erroribus minimis obnoxiae}, \textit{pars prior}« (Werke IV, S. 1), vorlegte, war er zu der dritten Begründungsart gelangt, von der er bei verschiedenen Gelegenheiten ausgesprochen hat, dass sie seiner Überzeugung nach die ausschliesslich einzige zulässige Anknüpfung an die Wahrscheinlichkeitsrechnung sei\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vgl. G.-\textsc{Sch}. Nr. 955, Werke VIII, S. 147.}\endgroup.

In der Selbstanzeige in den Göttingischen gelehrten Anzeigen vom 26. Februar 1821\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Werke IV, S. 95.}\endgroup{} weist \textsc{Gauss} zum Schluss ausdrücklich darauf hin, dass er von einem ähnlichen Gesichtspunkt wie \textsc{Laplace} ausgegangen sei, aber den Begriff des mittleren zu befürchtenden Fehlers\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{\textsc{Laplace} spricht von la valeur moyenne de l'erreur à craindre au plus.}\endgroup{} auf eine andere, und wie ihm schien, schon an und für sich natürlichere Art festgestellt habe, und dass er hoffe, dass die Freunde der Mathematik mit Vergnügen sehen würden, wie die Methode der kleinsten Quadrate in ihrer neuen hier gegebenen Begründung
\clearpage\SourceLeaf{21}\HistoricalHead{14}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent allgemein als die zweckmässigste Kombination der Beobachtungen erscheint, nicht nur näherungsweise, sondern nach mathematischer Schärfe --- die Funktion für die Wahrscheinlichkeit der Fehler sei, wie sie wolle, und die Anzahl der Beobachtungen möge gross oder klein sein.

Am 2. Februar 1823 überreichte \textsc{Gauss} der Sozietät eine Fortsetzung seiner Untersuchungen unter demselben Titel als \textit{pars posterior} (Werke IV, S. 27). Mit ihrem Inhalt machte er die Zeitgenossen durch eine Anzeige in den Göttinger gelehrten Anzeigen vom 24. Februar 1823 (Werke IV, S. 100) bekannt. Ausser dem Verfahren zur Bestimmung der Gewichte sämtlicher Unbekannten werden noch die Aufgaben behandelt, beim Hinzutreten einer noch nicht berücksichtigten Beobachtung, und bei Änderung des Gewichtes einer schon verwendeten Beobachtung, ohne Wiederholung der ganzen Eliminationsarbeit die Veränderungen der Endresultate zu erhalten.

Wenn man vermuten kann, dass \textsc{Gauss} auf diese Aufgaben durch seine geodätische Tätigkeit geführt worden ist, so zeigen die Beispiele in der als \textit{Supplementum theoriae combinationis observationum erroribus minimis obnoxiae} der Sozietät am 16. September 1826 überreichten Vorlesung (Werke IV, S. 104), dass die hier behandelte Theorie der bedingten Beobachtungen eine Frucht seiner Beschäftigung mit der Gradmessung gewesen ist. In den Göttingischen gelehrten Anzeigen vom 25. September 1826 (Werke IV, S. 107) betont er dies noch ausdrücklich: »Die trigonometrischen Messungen gehören ganz besonders in das Feld, wo die Wahrscheinlichkeitsrechnung Anwendung findet, und namentlich in derjenigen Form Anwendung findet, die in der gegenwärtigen Abhandlung entwickelt ist«.

Bei dieser Gelegenheit hat \textsc{Gauss} noch auf eine Eigenschaft der Methode der kleinsten Quadrate hingewiesen, die nicht ihre mathematische Seite berührt, sondern das sittliche Gebiet streift, indem sie das verwerfliche Verfahren des Auswählens und Ausschliessens von Beobachtungen, sei es aus Unbekanntschaft mit den wahren Grundsätzen einer richtigen Theorie, oder aus dem geheimen Wunsche, den Messungen das Ansehen grösserer Genauigkeit zu geben, mit immer wachsendem Erfolge verhindert hat\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup).\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Vgl. \textsc{Gaede}, \textit{Beiträge zur Kenntniss von Gauss’ praktisch-geodätischen Arbeiten}, Zeitschrift für Vermessungswesen 1885, S. 53.}\endgroup
\clearpage\SourceLeaf{22}\HistoricalHead{15}{R}{DIE ANFÄNGE GEODÄTISCHER TÄTIGKEIT SEIT 1796.}
\textbf{5. Ausbreitung.} In erster Linie, namentlich in bezug auf die Mannigfaltigkeit der Anwendungen, hat die Methode der kleinsten Quadrate in der Geodäsie Eingang gefunden. Dies ist ihr zunächst nicht durch die Originalarbeiten von \textsc{Gauss} gelungen, sondern es bedurfte erst der Einführung durch seine Schüler, um das neue Gebiet grösseren Kreisen zugänglich zu machen. \textsc{Johann Franz Enckes} Abhandlungen über die Methode der kleinsten Quadrate in den Berliner Astronomischen Jahrbüchern von 1834, 1835, 1836, die \textit{Grundzüge der Wahrscheinlichkeitsrechnung} von \textsc{Gotthilf Hagen} (1837), sowie \textsc{Christian Ludwig Gerlings} \textit{Ausgleichungsrechnungen der praktischen Geometrie} (1843) haben ihr zur allgemeinen Anwendung verholfen, und für die Geodäsie im Besondern ist später das \textit{Handbuch der Vermessungskunde} von \textsc{Wilhelm Jordan} von förderndem Einfluss geworden\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Die Geschichte der neuen Wissenschaft gehört nicht in den Rahmen des Lebensbildes von \textsc{Gauss}; \textsc{Hansen}, \textsc{Andrae}, \textsc{Schreiber}, \textsc{Thiele}, \textsc{Helmert}, \textsc{Krüger} haben auf \textsc{Gauss}scher Grundlage weiter gebaut. --- Eine deutsche Ausgabe der »Abhandlungen zur Methode der kleinsten Quadrate« von \textsc{Carl Friedrich Gauss} (Berlin 1887) ist von \textsc{Börsch} und \textsc{Simon} besorgt worden, die ausser den erwähnten Abhandlungen und ihren Anzeigen den Aufsatz in den Astronomischen Nachrichten (Bd. V, S. 227): Chronometrische Längenbestimmungen (1826) und die Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona durch Beobachtungen am \textsc{Ramsden}schen Zenitsektor (1828, Werke IX, S. 1) enthält. Früher ist bereits eine französische Übersetzung erschienen: \textsc{Gauss}, \textit{Méthode des moindres carrés;} Mémoires sur la combinaison des observations; traduits par J. \textsc{Bertrand}. Paris 1855.}\endgroup.

\begin{center}\rule{6em}{0.4pt}\end{center}

\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-22b}{}\HistoricalHead{15}{R}{DIE ANFÄNGE GEODÄTISCHER TÄTIGKEIT SEIT 1796.}
\begin{center}\textbf{II. Abschnitt.\quad Die Anfänge geodätischer Tätigkeit seit 1796.}\end{center}

\textbf{6. Eine Aufgabe der praktischen Geometrie.} In die Jahre zwischen 1796 und 1801 fällt nach einer Bemerkung von \textsc{Gauss} gegenüber \textsc{Gerling}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Brief vom 22. November 1841.}\endgroup{} seine Beschäftigung mit einer ganz eigenartigen Frage. Es handelt sich zwar um die sogenannte \textsc{Pothenot}sche Aufgabe der praktischen Geometrie: die Lage eines Punktes aus den an demselben gemessenen Winkeln zwischen drei andern Punkten von genau bekannter Lage zu finden, die auf jugendliche Mathematiker einen besondern Reiz auszuüben pflegt, nicht zum wenigsten durch den Grenzfall des »gefährlichen Kreises«, der die Berechnung unmöglich macht;
\clearpage\SourceLeaf{23}\HistoricalHead{16}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent aber \textsc{Gauss} fasste die davon ganz verschiedene, vor dem Bekanntwerden seiner Untersuchung darüber wahrscheinlich noch niemals betrachtete physische Möglichkeit ins Auge, unter welcher Bedingung die zwischen den drei gegebenen Punkten angesetzten Winkel gemessen sein können oder nicht. Die bei wirklich ausgeführten Messungen garnicht begründete Überlegung kann also etwa bei einem Schreibfehler in den Beobachtungszahlen notwendig werden und würde bei einer häufigen Anwendung dieser Methode der Punktbestimmung, die man aber bei \textsc{Gauss} in jener Zeit nicht annehmen kann, etwa durch ein immerhin seltsames Versehen veranlasst sein können. Wahrscheinlicher ist das Problem als eine zierliche geometrische Aufgabe für \textsc{Gauss} verlockend gewesen, worauf die Symmetrie der Behandlung und die Gegenüberstellung der beiden Figuren, die einer Abbildung durch reziproke Radien entsprechen, hinzuweisen scheinen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vgl. Werke VIII, S. 309---318, und \textsc{Galle}, \textit{Geodäsie,} Sammlung \textsc{Schubert} XXIII, Leipzig 1907, § 54, S. 209. Eine besondere Eleganz erreichte \textsc{Gauss} hierbei später (G.-G. 14. 1. 1842) durch Anwendung komplexer Grössen.}\endgroup.

7. \textbf{Geodätische Notiz.} Die erste Veröffentlichung einer geodätischen Notiz wurde bereits (S. 9) erwähnt; \textsc{Gauss} erhielt durch Anwendung der Methode der kleinsten Quadrate aus den vier Meridianbögen zwischen Dünkirchen-Pantheon-Evaux-Carcassonne-Barcelona des Meridians von Paris allein (ohne Rücksicht auf den Grad in Peru) die Abplattung 1/187 und als Länge des ganzen Quadranten 2565006 Moduln (Doppel-Toisen).

8. \textbf{Arbeiten für Lecoq\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\mdseries Vergl. den Aufsatz über \textsc{Gauss} praktisch-astronomische Arbeiten von M. \textsc{Brendel} in diesem Bande.}\endgroup}. In demselben Jahre 1799 stand \textsc{Gauss} im Briefwechsel mit dem damaligen Obersten \textsc{von Lecoq} in Preussisch-Minden, der für militärische Zwecke eine Vermessung von Westfalen unternommen hatte. Aus einigen Briefen von \textsc{Lecoq} an \textsc{Gauss} und einem z. Z. in der Autographensammlung \textsc{Darmstädter} der Staats-Bibliothek in Berlin aufbewahrten Schreiben von \textsc{Gauss} an \textsc{Lecoq}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Werke X 1, S. 540.}\endgroup{} erfahren wir genaueres über das, worum es sich handelte. Am 3. Februar 1799 schrieb \textsc{Lecoq} aus Minden: »Sollte es mir an Zeit zur Berechnung fehlen oder mir Schwierigkeiten aufstossen, die ich ohne Ihren Rat nicht beseitigen kann, so erlauben Sie mir, dass ich Sie dann an Ihrem gütigen Versprechen erinnere«. Am 3. März folgte dann eine direkte Aufforderung: »Da Ew. Wohlgeboren so gefällig gewesen sind, sich zu astrono-
\clearpage\SourceLeaf{24}\HistoricalHead{17}{R}{DIE ANFÄNGE GEODÄTISCHER TÄTIGKEIT SEIT 1796.}\HistoricalFoot{XI\,2 Abh.\ 1.}{3}
\noindent mischen Rechnungen zu erbieten, so ersuche ich Sie, die von Ein- und Austritt der letzten Sternbedeckung vom 26. Februar, die ich hier beobachtet habe, gef. zu übernehmen und wo möglich daraus die Länge von Minden abzuleiten«. Am 22. März schickte \textsc{Lecoq} mit dem Dank für die Rechnung der Sternbedeckung wieder Beobachtungen von Monddistanzen. In einem folgenden Briefe schreibt er: »Ich habe nun meine ganze Rechnung und so viel ich von der Ihrigen erhalten, dem Herrn v. \textsc{Zach} geschickt und ihn ersucht, zu entscheiden, welche ihm richtiger dünke«. \textsc{Lecoq} erwähnt, \textsc{Gauss} habe offenbar statt \textsc{Bohnenbergers} Formeln für Monddistanzen eigene benutzt. In einem späteren Briefe vom 29. April erbittet er sich von \textsc{Gauss} Meinung und Rat zur Berechnung einiger Azimute.

Der erwähnte Brief von \textsc{Gauss} (datiert Braunschweig, 17. April 1799) enthält zunächst die Ergebnisse seiner Rechnungen für die »wahre Zusammenkunft von Mond und 8 Scorpii in mittlerer Sonnenzeit« aus 3 Beobachtungen in Paris, und je einer in Minden von \textsc{Lecoq}, in Göttingen von \textsc{Seyffer} und in Seeberg von \textsc{Zach}. Er knüpft daran Bemerkungen über die gute Übereinstimmung der in Seeberg und Göttingen beobachteten Ein- und Austritte und der Mittel bei Paris und Seeberg mit den Meridiandifferenzen der Stationen. Er spricht dann über die Abweichungen von den bis dahin angenommenen Längenunterschieden von Göttingen und Seeberg gegen Paris und fährt fort: »Übrigens wird der geringe Unterschied von \(7''\)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Gauss} meint Zeitsekunden.}\endgroup{} bei Paris wahrscheinlich an den Elementen liegen; ich wünschte noch mehrere Beobb. der Bedeckung zu haben, um die Verbesserung der Elemente\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Hierunter dürfte eine Verbesserung des Mondortes zu verstehen sein.}\endgroup{} daraus zu bestimmen; vornehmlich von mehr entlegenen Orten (z. B. v. Wien); Göttingen und Gotha liegen einander zu nahe --- merkwürdig aber ist immer, dass an dem östlichsten Orte Gotha eine spätere [Konjunktion] folgt aus dem Eintritt, als aus dem Austritt, bei dem westlichsten Paris dieser eine spätere gibt, als jener und bei dem mittleren Göttingen der Unterschied 0 ist. Übrigens werde ich die Resultate meiner Rechnung auch gleich an Herrn v. \textsc{Zach} schicken und ihn bitten, im Fall er noch andre korr[espondierende] Beobb. erhält, sie mir sogleich mitzuschicken«. Bei Minden vermutet er einen Fehler von 1 Minute. Dann
\clearpage\SourceLeaf{25}\HistoricalHead{18}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent fügt er einiges über die Berechnung hinzu, worüber die in Werke, Bd. X 1, S. 539 ff. abgedruckte Stelle dieses Briefes Aufschluss gibt. Die dort erwähnten Formeln hat \textsc{Gauss} offenbar selbständig abgeleitet und dabei nicht mehr im Gedächtnis gehabt, was er in Büchern gefunden hatte. Bei dem fehlerlos ausgeführten Rechenbeispiel bemerkt er noch, dass er sich bei den eigenen Rechnungen mancher Kunstgriffe bediene\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vgl. \textsc{Galle}, \textit{Gauss als Zahlenrechner}, Nachrichten der Königl. Gesellschaft der Wissenschaften zu Göttingen, Mathematisch-physikalische Klasse, 1917, S. 5/6.}\endgroup.

\textsc{Lecoq} zollte \textsc{Gauss} öffentlich seinen Dank (Monatliche Correspondenz, Band 8, Seite 139) mit dem Zeugnis: »Im astronomischen Teil ist mir der Doktor \textsc{Gauss} von grossem Nutzen gewesen; seine Ausrechnungen und Briefe haben zu meinem Unterricht viel beigetragen«. In der Tat hatte sich \textsc{Gauss} als der Lehrer erwiesen, der die Aufgaben von der theoretischen Seite vollkommen beherrschte, wenn er auch noch nicht die praktische Erfahrung besass, um die Unsicherheit der Beobachtungen zu beurteilen, auf die er siebenstellige logarithmische Rechnungen anwandte und weitgehende Schlüsse baute.

Wie \textsc{Lecoq} hatte auch Ober-Appellationsrat v. \textsc{Ende} in Celle\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Gest. 1816 in Köln. Er hatte in Celle eine kleine Sternwarte eingerichtet.}\endgroup{} den Vorsatz gefasst, das Land astronomisch zu bereisen, da in dem ganzen Kurfürstentum Hannover nur 5 Punkte (Göttingen, Hannover, Stade, Lilienthal und Celle) astronomisch bestimmt seien. Er beabsichtigte insbesondere in Braunschweig und Wolfenbüttel zu beobachten, da er von \textsc{Lecoqs} Bestimmung der Polhöhe von Braunschweig noch keine Kenntnis hatte. Hier ist \textsc{Gauss}, wie wir sehen werden, mit v. \textsc{Ende} in Berührung gekommen.

\textbf{9. Erste Beobachtungen und praktische Betätigungen}. Über die Anfänge der praktischen Tätigkeit von \textsc{Gauss} sind wir wenig unterrichtet. Aus einer Bemerkung gegenüber \textsc{Olbers} (G.-O. Nr. 46) vom November 1802 geht hervor, dass er während seiner Studienzeit in Göttingen gar keine Anweisung zum Beobachten erhalten hat, obgleich ihn der nach \textsc{Tobias Mayers} Tode mit der Wahrnehmung der Sternwarte beauftragte Professor \textsc{Seyffer}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textsc{Seyffer} wurde 1804 von Göttingen nach München berufen und übernahm 1815 nach Aufhebung der alten Münchener Sternwarte die Direktion des k. topographischen Bureaus. S. a.: \textit{Briefwechsel zwischen C. F. Gauss und W. Bolyai}, Leipzig 1899, S. 178.}\endgroup{} einmal seinen Schüler genannt hatte. Seine eigenen Übungen hatten sich bis dahin auf einige Beobachtungen am Mauerquadranten und Spiegelsextanten
\clearpage\SourceLeaf{26}\HistoricalHead{19}{R}{DIE ANFÄNGE GEODÄTISCHER TÄTIGKEIT SEIT 1796.}\HistoricalFoot{}{3*}
\noindent beschränkt. Dass er aber ein gewisses Interesse für Beobachtungen schon frühzeitig gehabt hat, deutet ein Brief an Hofrat \textsc{Zimmermann}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{L. \textsc{Hänselmann}, \textit{Karl Friedrich Gauss} (1878), S. 36.}\endgroup{} vom 24. Dezember 1797 an, in dem er erwähnt, dass eine Kränklichkeit ihn um die Beobachtung einer Mondfinsternis\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Am 4. Dezember 1797.}\endgroup{} gebracht habe.

Erst die Aussicht auf eine Sternwarte scheint den Anstoss zu einer lebhafteren praktischen Tätigkeit gegeben zu haben; \textsc{Gauss} erkannte mit Bedauern (G.-O. Nr. 46), dass er nicht nur im Beobachten, sondern auch im Zeichnen, der Baukunst und den mechanischen Künsten noch ganz unerfahren sei.

Professor \textsc{Pfaff} hatte gegenüber dem Etatsrat v. \textsc{Fuss} in Petersburg den Wunsch geäussert, dass \textsc{Gauss} eine seinen Verdiensten und Neigungen angemessene Anstellung erhalten möchte und angefragt, ob nicht bei der Akademie eine schickliche Stellung für ihn offen wäre. \textsc{Fuss} hatte ihn darauf 1802 für die vakante Stelle des Astronomen \textsc{Henry}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textsc{Henry} war vorher an der Mannheimer Sternwarte tätig gewesen und ist nach seinem Abgange von Petersburg als Chef de Brigade und Directeur des opérations astronomiques bei der Vermessung von Bayern durch die Ingenieur-Geographen bekannt geworden. Monatl. Corr. VII, S. 358.}\endgroup{} vorgeschlagen, falls sich \textsc{Gauss} entschliessen könne, mit seinen eminenten theoretischen Kenntnissen praktische Astronomie zu verbinden und die Sternwarte in Petersburg zu übernehmen. Er erwähnt noch dabei, dass er die Neigung zum Beobachten bei \textsc{Gauss} voraussetzen dürfe.

Es gelang seinen Freunden, insbesondere \textsc{Olbers}, \textsc{Gauss} von der Auswanderung aus Deutschland abzuhalten. \textsc{Karl Wilhelm Ferdinand}, von dem \textsc{Laplace} rühmte\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{L. \textsc{Hänselmann} a. a. O., S. 52.}\endgroup: »Der Herzog von Braunschweig hat in seinem Lande mehr entdeckt, als einen Planeten: einen überirdischen Geist in menschlichem Körper«, war schon längst mit den mathematischen Kenntnissen und Verdiensten von \textsc{Gauss} durch die Berichte des Geheimen Etatsrats v. \textsc{Zimmermann} (Professor der Mathematik, Physik und Naturgeschichte am Collegium Carolinum in Braunschweig) bekannt geworden und hatte nicht nur \textsc{Gauss} einst die Aufnahme in diese Schule durch Zuwendungen aus der herzoglichen Schatulle ermöglicht, sondern sicherte ihm auch jetzt aus eigener Bewegung eine ansehnliche Verbesserung seiner Lage zu, ohne seine Musse durch bestimmte
\clearpage\SourceLeaf{27}\HistoricalHead{20}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent Dienste zu beschränken (G.-O. Nr. 8). Zunächst bot sich für \textsc{Gauss} die Aussicht auf eine unter v. \textsc{Zachs} Mithilfe in Braunschweig zu errichtende Sternwarte. An diesen hatte sich \textsc{Gauss} schon früher einmal (1799) mit der Bitte gewandt, nach Seeberg kommen zu dürfen, was ihm aber \textsc{Zach} abgeschlagen hatte\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Siehe M. \textsc{Brendel}, \textit{Über Gauss' praktisch-astronomische Arbeiten,} Werke XI\,2.}\endgroup). Auch als \textsc{Gauss} ihn jetzt um Überlassung einiger Instrumente ersucht hatte, riet ihm v. \textsc{Zach} in einem Briefe (vom 21. Februar 1802) von der Beschäftigung mit der praktischen Astronomie in zwar freundlicher, aber energischer Weise ab, indem er \textsc{Gauss}' Kurzsichtigkeit als ein wesentliches Hindernis dabei ansah und auf die Gefährlichkeit von Sextanten- und Sonnenbeobachtungen für die Augen hinwies, wie er selbst erfahren habe. Auch werde \textsc{Gauss} bei der praktischen Astronomie eine kostbare Zeit verlieren, die er tausendmal besser und nützlicher anwenden könne. Er habe ein so überwiegendes talent de calcul, dass er mit diesem allein wuchern müsse. Immerhin erklärte er sich bereit, ihm einen Sextanten, einen künstlichen Horizont, eine Uhr und ein Fernrohr zu borgen.

Mit dem kleinen, zum Sextanten gehörigen Fernrohr machte \textsc{Gauss} dann bereits 1802 zum Vergnügen zuweilen Zeitbestimmungen, vielleicht nach der von \textsc{Olbers} angegebenen Methode (Mon. Corr., Band III, S. 124) durch Sternverschwindungen, die er ganz vorzüglich fand.

Auch beobachtete \textsc{Gauss} am 8. November 1802 in Braunschweig mit seinen geringen Hilfsmitteln den Vorübergang des Merkur vor der Sonnenscheibe an einem zweifüssigen Achromaten von \textsc{Baumann}\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{Monatliche Correspondenz, Band VI, S. 570 und Werke VI, S. 231. An dieser Stelle wird erwähnt, daß \textsc{Gauss}, da ihm kein Passagen-Instrument zur Verfügung stand, sich mit einigen nach 1 Uhr auf einem unbedeckten Öl-Horizont genommenen einzelnen Sonnenhöhen zur Zeitbestimmung für die Beobachtung des Merkurdurchgangs begnügen musste, und dass es seine erste Zeitbestimmung dieser Art war. Ausser zur Beobachtung des Austrittes hat er auch das Fernrohr als Kreismikrometer zu gebrauchen versucht und mehrere Rektaszensionsdifferenzen zwischen Merkur und dem Mittelpunkte der Sonne genommen.}\endgroup).

\textbf{10. Aussicht auf die Göttinger Sternwarte.} Bald eröffnete sich ihm aber durch \textsc{Olbers}' Vermittlung die Aussicht, in Deutschland in einer Weise ganz der Astronomie leben zu können, die seinen Wünschen entsprach und seine Zukunft sicher stellte. Der Umstand, dass die Göttinger Sternwarte, deren Leiter er werden sollte, noch nicht vollendet war, erschien ihm gerade erwünscht, da er sich in der Zwischenzeit erst recht zum praktischen Astronomen ausbilden
\clearpage\SourceLeaf{28}\HistoricalHead{21}{R}{DIE ANFÄNGE GEODÄTISCHER TÄTIGKEIT SEIT 1796.}
\noindent könne. Hierzu hielt er den Beistand v. \textsc{Zachs} für unentbehrlich, der ihm allerdings wegen der erwähnten Abmahnungen des Seeberger Astronomen nicht sicher erschien.

Die Vorbereitungen für seinen künftigen Beruf betrieb \textsc{Gauss} mit der ihm eigenen Beharrlichkeit und Gründlichkeit. Nachdem er im Laufe des Jahres 1802 bereits eine ziemliche Übung in den gewöhnlichen Beobachtungen mit dem Sextanten erlangt hatte, so dass er hoffen konnte, sich durch Autopsie auch in die Behandlung andrer Instrumente wohl zu finden, wünschte er, sich nach und nach mit einem guten Vorrat von optischen Werkzeugen zu versehen. Aus einer Bemerkung, die er mit der Bitte an \textsc{Olbers}, ihm hierbei behülflich zu sein, verband, geht aber zugleich hervor, dass er nicht willens war, seine ganze Zeit praktischen Beschäftigungen zu opfern, dass ihm, wie er sich ein andres Mal ausdrückt\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{G.-O. Nr. 48.}\endgroup), das Beobachten mehr zu einer sehr angenehmen Abwechslung dienen, an theoretischen Arbeiten aber nicht hindern werde, da er diese viel zu lieb habe. »Glauben Sie nicht«, schreibt er\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{G.-O. Nr. 61.}\endgroup), »dass mich solche praktische Beschäftigungen von der Spekulation abbringen werden; es wird mir damit immer gehen, wie einem Reisenden, dem seine Heimat, wenn er eine Zeit lang sich in der Fremde herumgetrieben hat, nur doppelt teuer geworden ist.« Mag es aber aus diesen Äusserungen, besonders beim Beginn seiner Beobachtungstätigkeit, ersichtlich sein, dass \textsc{Gauss} einen andern innern Beruf fühlte, so war ihm das Praktische doch nicht nur eine angenehme Abwechslung, gewissermassen ein Ersatz für andre ihm fremde Zerstreuungen, sondern er hatte bei allem, was er tat, ein starkes sachliches Interesse. Solche Arbeiten, die andre wohl hätten ausführen können, übernahm er selbst auch dann, wenn sie beschwerlich und vielleicht aufreibend für ihn waren, falls er sie für nützlich hielt und überzeugt war, dass sie sonst garnicht zur Ausführung kommen würden. Die Beobachtungen waren ihm das Mittel, zu einer bestimmten Erkenntnis zu gelangen, gerade so wie Rechnungen und Formeln ihm nicht Selbstzweck waren, sondern der Kalkül das Kleid war, in dem er seine Gedanken über eine Sache vorführte. Durch genaue Ausarbeitung der Methode, gründliche Untersuchung des Instrumentes und hohe Anspannung der Aufmerksamkeit suchte er die grösstmögliche Genauigkeit und Sicherheit
\clearpage\SourceLeaf{29}\HistoricalHead{22}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent des Ergebnisses zu gewinnen und er empfand bei der Erreichung des gesteckten Zieles grosse innere Befriedigung. Die Freude am Beobachten an sich oder der Wunsch, Beobachtungen zwecks späterer Verwertung zu sammeln, tritt in der Glanzzeit seines Wirkens zurück, erst später finden sich Anklänge in dieser Richtung, als er magnetische Beobachtungen häufte oder als ihn in vorgeschrittenem Alter die Betrachtung der Mondoberfläche lockte.

\textbf{11. Winkelmessungen bei Braunschweig.} In den folgenden Jahren 1803—1805 sehen wir \textsc{Gauss} wieder mit kleinen Messungen beschäftigt, die er freilich vorerst mehr als Übungen und Veranlassung zu Exkursionen in die Umgebung Braunschweigs ansah. Sie erstreckten sich z. B. bis in die Gegend von Broizen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Wohl übereinstimmend mit der jetzigen Bahnstation Broitzen, 5 km von Braunschweig an der nach Hildesheim führenden Linie gelegen.}\endgroup, wo er auf einer Erhebung alle sichtbaren Punkte einstellte. Er bediente sich bei den Winkelmessungen des ihm von v. \textsc{Zach} überlassenen Sextanten. Er wunderte sich selbst über die grosse dabei erlangte Genauigkeit, ungeachtet er seine Winkel in Ermangelung eines Instrumentes zum Höhenmessen nicht auf den Horizont reduzieren konnte. Bereits damals dachte er schon daran, aus seinen Messungen mehr zu machen: »Ich habe den Plan, einst das ganze Land mit einem Dreiecksnetz zu beziehen. Eine hinlängliche Anzahl trigonometrisch bestimmter Punkte mit seinem Detail verbunden müssen zu einer guten Karte dienen können«\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{G.-O. Nr. 61.}\endgroup, denn die Vermessung des Braunschweigschen Landes durch Major \textsc{Gerlach} mit dem Astrolabium und der Kette oder gar nur mit Messtisch und Schrittmass konnte für eine zuverlässige Karte nicht in Betracht kommen.

\textbf{12. Beobachtungen von Pulverblitzen. Seeberger Basis.} Ein Aufsatz von \textsc{Beigel} über die trigonometrische Vermessung in Bayern in \textsc{Zachs} Monatlicher Correspondenz\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Band VII, Seite 354.}\endgroup{} erregte die Aufmerksamkeit von \textsc{Gauss}. \textsc{Beigel} hoffte, dass Seeberg zum Mittelpunkt einer umfassenden trigonometrischen Messung über einen grossen Teil Deutschlands genommen werden möchte und v. \textsc{Zach} bemerkte dazu, dass dieser Wunsch bereits seiner Erfüllung nahe sei, worüber er bald genaueres bekannt geben werde. Auf eine hierauf bezügliche Anfrage von \textsc{Gauss} antwortete \textsc{Zach} nur in Rätseln, aber \textsc{Olbers} konnte ihm
\clearpage\SourceLeaf{30}\HistoricalHead{23}{R}{DIE ANFÄNGE GEODÄTISCHER TÄTIGKEIT SEIT 1796.}
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Über den Plan für die Königlich Preussische trigonometrische und astronomische Aufnahme von Thüringen und dem Eichsfelde und die Herzogl. Sachsen-Gothaische Gradmessung zur Bestimmung der wahren Gestalt der Erde vergleiche Monatliche Correspondenz Band IX, Seite 3\,ff.}\endgroup
\noindent mitteilen, dass \textsc{Zach} vom König von Preussen zur Vermessung seiner neu akquirierten Länder aufgefordert sei, und dies unter der Bedingung angenommen habe, dass sie wenigstens mit den letzten englischen und französischen Messungen rivalisieren könne. Ferner habe der Herzog von Gotha die Kosten übernommen, um damit eine grosse deutsche Gradmessung von 4 Grad Breite und 6 Grad Länge zu verbinden, und \textsc{Zach} wolle im Sommer 1803 im Meridian von Seeberg eine Basis von 10\,000 Toisen Länge messen. »Mich wundert«, schreibt \textsc{Olbers}, »dass er Ihnen noch nichts Umständliches davon gemeldet hat, da er in dem, was Theoria bei diesen Messungen betreffen wird, auf Ihren Beistand rechnet«.

\textsc{Gauss} kam nun bald durch den Oberappelationsrat v. \textsc{Ende}, der wie schon erwähnt wurde (vergl. S. 18), in Braunschweig und Umgebung Breiten- und Längenbestimmungen machte, mit diesen Arbeiten in Berührung. Über v. \textsc{Ende} hat er sich gelegentlich \textsc{Gerling} gegenüber geäussert\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Brief von 21. Febr. 1822. Vergl. \textsc{Gaede}, \textit{Beiträge} S. 37, Anm. 85. Originalbericht vom 26. 1. 1831.}\endgroup, dass er kein ungeschickter Beobachter wäre. Der Wert von Dilettanten-Beobachtungen mit geringen Werkzeugen sei aber sehr gering für die Geographie verglichen mit dem, was selbst eine mittelmässige Triangulation leisten könne. Fast alle 1803 durch Pulversignale bestimmten Längen wichen von den Resultaten aus \textsc{Müfflings} Dreiecken mehr ab, als man auf die Irregularitäten der Erde schieben könne. Die Polhöhe des Brockens folge aus den Dreiecken auch über \(9''\) kleiner als aus \textsc{Zachs} Beobachtungen: »hier freilich können«, fügt \textsc{Gauss} mit genialer Erkenntnis der wahren Ursache hinzu, »die Harzberge, die nach Süden noch so bedeutende Massen vorlegen, während im Norden nichts mehr ist, wohl viel mitgewirkt haben«.

v. \textsc{Zach} befand sich im August auf dem Brocken und gab von dort fast täglich Signale für die Längenbestimmungen\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Vergl. \textsc{Egen}, \textit{Vorschlag zu einer neuen Methode der Zeitübertragung usw.} Astr. Nachr. Bd. 8, Nr. 171, S. 62\,f.}\endgroup, während die Arbeiten in Braunschweig, Helmstedt und Wolfenbüttel v. \textsc{Ende} und \textsc{Gauss} übertragen waren\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{In Braunschweig beobachtete v. \textsc{Ende} mit einem eigenen \textsc{Arnold}schen Chronometer in seiner in der Steinstrasse gelegenen Wohnung, \textsc{Gauss} im Süden der Stadt im Garten des Kaufmanns \textsc{Köppe} vom 9.}\endgroup.
\clearpage\SourceLeaf{31}\HistoricalHead{24}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{bis 18. August. In Helmstedt nahmen beide korrespondierende Sonnenhöhen im Garten des Hofrat \textsc{Pfaff} am 19. August und abends die Brockensignale auf. Am 21. August wurden die korrespondierenden Höhen im Gasthofe zum Erbprinzen gemessen. In Wolfenbüttel wurden 16 Paar Sonnenhöhen am 25. August im Pavillon des Drosten v. \textsc{Rodenberg} und dann die Feuersignale beobachtet. Mon. Corr. X, S. 302--307, Werke XI\,1, S. 261.}\endgroup
\noindent \textsc{Gauss} bestimmte die Zeit mit einem dem Herzog von Gotha gehörenden Chronometer, das \textsc{Zach} an \textsc{Ende} geschickt hatte, aus Sonnenbeobachtungen; auch beobachtete er in Braunschweig eine Sternbedeckung zur Längenbestimmung. Bevor \textsc{Zach} den Brocken verliess, reiste \textsc{Gauss} am 27. August 1803 von Braunschweig dorthin und begleitete ihn dann nach Gotha, um zugleich mit v. \textsc{Ende} und Professor \textsc{Bürg} aus Wien an der Seeberger Grundlinienmessung teilzunehmen. Es wurde nur ein Teil derselben, ungefähr 2000 Toisen lang, nördlich von der Sternwarte hin und zurück gemessen; bekanntlich wurde die Messung der ganzen Linie nie vollendet und die zur Bezeichnung der Endpunkte gewählten unbrauchbaren Kanonenrohre wurden nach der Schlacht bei Jena, weil es verboten war, Waffen zu vergraben oder zu verbergen, ausgegraben, so dass, wie \textsc{Gauss} sich einmal ausdrückte, die Endpunkte auf eine wahrhaft Schildaische Art verloren gingen (G.-O. Nr. 343).

Damals freute sich \textsc{Gauss} über die Uebereinstimmung der Messungen in beiden Richtungen, die nach allen Reduktionen nur um eine ganz unbedeutende Kleinigkeit von ein paar Linien differierten. Später überzeugte er sich, dass die gemessene Länge, besonders aber der ungenügende Anschluss des Dreiecksnetzes auf zu kleine Dreiecksseiten führte. Er war drei Monate lang Gast der Seeberger Sternwarte, wo mannigfaltige Beschäftigungen seine Zeit zersplitterten und bedeutende theoretische Arbeiten nicht zuliessen. Am 7. Dezember reiste er sodann mit \textsc{Zach} von Gotha ab, der auf 10 Tage mit ihm nach Braunschweig kam, um einen geeigneten Platz für die dort projektierte Sternwarte auszusuchen und einen solchen auch in dem ehemaligen Pulvermagazin fand. Es sollte aber nicht zu dem Bau dieser Sternwarte kommen.

Vielmehr begannen schon die Vorbereitungen für den Bau der Göttinger Sternwarte. Im April 1803 war auch der Observator \textsc{Harding} aus Lilienthal nach der Seeberger Sternwarte gekommen, da er den Auftrag hatte, die Mittagslinie der neuen Sternwarte in Göttingen festzulegen und dazu von \textsc{Zach} ausser einem Chronometer Rat für die Ausführung nach einer von \textsc{Zach}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Mon. Corr. XXV, Seite 544.}\endgroup{} ange-
\clearpage\SourceLeaf{32}\HistoricalHead{25}{R}{DIE ANFÄNGE GEODÄTISCHER TÄTIGKEIT SEIT 1796.}\HistoricalFoot{XI\,2 Abh.\,1.}{4}\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent gebenen Methode erbitten wollte. Vermutlich hat diese Reise das erste persönliche Zusammentreffen von \textsc{Gauss} mit dem 12 Jahre älteren Kollegen herbeigeführt\footnote{G.-Sch. Nr. 459.}, dem (nach der Anstellungsurkunde vom 25. Juli 1807) mit ihm zusammen die Direktion der Göttinger Sternwarte übertragen wurde. Dies eigenartige Verhältnis zu einem Manne, den \textsc{Gauss} von Anfang an als einen geschickten, fleissigen, gefälligen und bescheidenen \textls[120]{Gehilfen}\footnote{G.-O. Nr. 114.} betrachtete und betrachten musste, hat jedenfalls dazu beigetragen, dass Reibungen nicht ausblieben, so freundschaftlich die Stellung beider anfangs war\footnote{Monatliche Correspondenz, Band 28, S. 501. Als \textsc{Harding} im Juli 1804 in Lilienthal den Planeten Juno entdeckt hatte, beobachtete ihn \textsc{Gauss} mit einem Spiegelteleskop von \textsc{Short}.}, und so gerecht ihn auch später \textsc{Gauss} beurteilte. Besonders zur Zeit der Gradmessungsarbeiten verbitterte dies Verhältnis \textsc{Gauss} das Leben, wobei das Gefühl, auch selbst nicht ganz schuldlos zu sein\footnote{Nach Bemerkungen von \textsc{Encke} in Briefen an \textsc{Gerling} vom 3. August und 4. September 1821.}, nicht ohne Einfluss blieb.

Im Jahre 1804 begann v. \textsc{Zach} mit Veröffentlichungen über die Gradmessung, zu der die Seeberger Basis den Anfang gebildet hatte. Er schlug dabei die Anschaffung eines Zenitsektors vor, obgleich zwei vortreffliche \textsc{Borda}sche Multiplikationskreise zur Bestimmung des Breitenunterschiedes der Endpunkte der Meridianmessung vorhanden waren und obgleich ein solcher Kreis, wie sich \textsc{Zach} ausdrückt, »das Senkblei durchaus entbehrt und folglich die Einwirkung der Gebirgsattraktion auf dasselbe ganz wegfällt«\footnote{Monatliche Correspondenz, Band 9, 1804, S. 106.}. Ein Zenitsektor würde ausser andern Verwendungen von einem neuen Nutzen bei der Gradmessung sein, weil man damit in Verbindung mit dem \textsc{Borda}schen Kreise die unmittelbaren Attraktionen der Thüringer und der Harzgebirge ausmitteln könnte. \textsc{Gauss} erkannte sofort den Irrtum dieser Aeusserungen und schrieb an \textsc{Olbers}: »Ich hätte gewünscht, dass die Aeusserung, als würde nur das Lot am Zenitsektor von der Attraktion der Gebirge afficiert (und nicht das Niveau am \textsc{Borda}schen Kreise) nicht geschehen wäre«. (G.-O. Nr. 81).

Auch über die Beobachtungen, an denen er teilgenommen hatte, äusserte sich \textsc{Gauss} zu \textsc{Olbers}. Mit der Genauigkeit der durch die Pulversignale erhaltenen Längenunterschiede gab er sich zufrieden, obgleich Differenzen von
\clearpage\SourceLeaf{33}\HistoricalHead{26}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent 5 Zeitsekunden vorkamen, indem sich aus den Beobachtungsfehlern keine grössere Genauigkeit erwarten liess. Besonders freute es ihn, dass das Ergebnis für den Beobachtungsplatz in Braunschweig mit seiner Berechnung des Längenunterschiedes gegen Brocken aus der genügend bekannten Breitendifferenz und dem von ihm in Braunschweig beobachteten Azimute des Brockens sich bis auf die Sekunde übereinstimmend ergab. Man kann vermuten, dass \textsc{Gauss} hierzu die später bei der Lösung der Hauptaufgabe für die Kugel aufgestellte Formel\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Vergl. \textit{Untersuchungen über Gegenstände der höheren Geodäsie.} Erste Abhandlung. Art. 17. Werke IV, S. 287.}\endgroup{} angewandt hat:\enspace \(\mathrm{tang}\,l=\sin b\,\mathrm{tang}\,T\sec\,(B-b)\), wo \(l\) und \(b\) den Längen- und Breitenunterschied, hier \(T\) das Azimut und \(B\) die Breite in Braunschweig bezeichneten.

Sein Interesse an diesen Arbeiten verrät sich auch dadurch, dass er die meisten der von Leutnant Freiherrn v. \textsc{Müffling} angestellten Beobachtungen zu seinem Vergnügen berechnete. v. \textsc{Müffling}, 2 Jahre älter als \textsc{Gauss}, hatte bereits 1797---1802 an der trigonometrischen Vermessung Westfalens für die \textsc{Lecoq}sche Karte teilgenommen und sich jetzt mit \textsc{Lindenau} zusammen an der Basismessung beteiligt. Mit zwei andern Gehilfen bereiste er dann in \textsc{Zachs} Auftrag ganz Thüringen und mass mit dem Theodolithen die Winkel zwischen allen sichtbaren Kirchtürmen usw. auf einer sehr grossen Anzahl von Standpunkten. Diese Triangulation schloss \textsc{Gauss} mit dem Sextanten an das gemessene Stück der Basis an, und seine Rechnung gab ihm eine Menge von Örtern vom Brocken bis in den fränkischen Kreis, die seiner Meinung nach genau genug für die Bedürfnisse einer Karte bestimmt waren.

Selbst einen kurzen Aufenthalt in dem kleinen »paradiesischen« Badeorte Rehburg, etwa 35 km von Hannover (\textsc{Olbers} gibt nur 3 Meilen an), wo \textsc{Olbers} öfter durch laue Bäder und Driburger Wasser seine Gesundheit zu stärken pflegte, und \textsc{Gauss} ihn im August 1804 auf einige Tage besuchte, benutzten die beiden Freunde zur Messung einiger Winkel zwischen Hannover, Brocken und Minden, aus deren genähert bekannter geographischer Lage \textsc{Gauss} die Länge und Breite des Georgplatzes (einer kleinen Anhöhe\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{Nach Mitteilung von Professor \textsc{Oertel} in Hannover.}\endgroup) in Bad Rehburg) berechnete und die Ungenauigkeit der \textsc{Güssefeld}schen Karte nachwies. Vielleicht hat er damals das eigenartige Rechnungsverfahren in seine Logarithmen-
\clearpage\SourceLeaf{34}\HistoricalHead{27}{R}{DIE ANFÄNGE GEODÄTISCHER TÄTIGKEIT SEIT 1796.}\HistoricalFoot{}{4*}
\noindent tafel eingetragen, das Werke IX, S. 238 abgedruckt ist\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Und vielleicht auch Werke IX, S. 223, Notiz 2.}\endgroup. Diese Messungen waren ihm auch insofern von Interesse, als bis dahin Hameln als der westlichste Punkt betrachtet worden war, von dem aus der Brocken erblickt werden konnte\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Auf die Sichtbarkeit des Brockens bezügliche Mitteilungen scheinen auch später für \textsc{Gauss} von Interesse gewesen zu sein, vergl. G.-\textsc{Sch.} Nr. 318.}\endgroup. \textsc{Zach} nahm die Entdeckung des Brockens in Rehburg mit grossem Interesse auf und lud \textsc{Gauss} ein, bei Wiederholung der Pulversignale auf dem Brocken im Frühjahr 1805 die Bestimmung von Rehburg zu übernehmen, während er selbst auf dem Keulenberge bei Dresden\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Der Keulenberg (Augustusberg), 443 m hoch, befindet sich bei Königsbrück im Pulsnitztal. Dort wurden 1803, obgleich der Brocken selbst nicht sichtbar ist, doch die Pulverblitze wahrgenommen.}\endgroup{} beobachten wollte. \textsc{Gauss} hatte es selbst für wünschenswert gehalten, dass noch auf mehreren entfernteren Punkten, wie Hameln, im Lüneburgschen, in der Alt-Mark usw. korrespondierende Beobachtungen von geübten Beobachtern angestellt werden möchten, wobei der Wirt auf dem Brocken Pulversignale geben sollte. Jedoch scheinen sich diese Pläne nicht verwirklicht zu haben.

\textbf{13. Berührung mit Epailly.} In den Jahren 1803---1805 leitete der französische Oberst \textsc{Epailly} die Vermessungen in dem besetzten Gebiete, und seine Dreiecke, besonders im südlichen Teile des Kurfürstentumes Hannover, sind \textsc{Gauss} später bei der Gradmessung von grossem Nutzen für die Anlage seines eigenen Dreiecksnetzes gewesen, haben allerdings auch manchmal die Konfiguration desselben ungünstig beeinflusst. In welcher Weise \textsc{Epailly}, dem ein starkes Personal an Ingenieuren, berittenen Ordonnanzen, Wagen und Pferden zu Gebote stand, seine Arbeiten durchführte, erhellt aus seinem eigenen Bericht\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Im Besitz der Trigonometrischen Abteilung der Preussischen Landesaufnahme befindet sich ein Aktenstück über diese Triangulation. Den Hauptbestandteil desselben bildet ein 55 Seiten langer Bericht \textsc{Epaillys}: »Compte rendu à Monsieur le Général de Brigade du Génie \textsc{Sanson}, directeur du dépot général de la guerre, par le chef de section, directeur du Bureau Topographique de l'armée d'Hanovre, des travaux faits à ce Bureau pendant l'an douze«; \textsc{Gauss} hat dieses Aktenstück, insbesondere den Compte rendu, in Händen gehabt, vergleiche Werke, Band IV, S. 488 und G.-O. Nr. 427, S. 125.}\endgroup{} \textit{Sur les moyens d'exécution:} »pour faire marcher de front la reconnaissance des triangles, la disposition, l'élévation des signaux et l'observation des angles, il fallait. . . . . malgré les cris et les plaintes des paysans pouvoir impitoyablement abattre leurs bois, percer des fenêtres dans les toîts de leurs clochers, y faire des observatoires; il fallait pouvoir jouir partout du droit
\clearpage\SourceLeaf{35}\HistoricalHead{28}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent de conquête et n'avoir à craindre nulle part ni refus, ni résistance; il fallait que nous pussions en imposer, qu'on respectât jusqu'aux signaux que nous avons élevés dans les déserts, où ils n'ont d'autre sauve-garde que la frayeur.«

1805 kam \textsc{Epailly} auch nach Braunschweig, um mit einem \textsc{Lenoir}schen Kreise auf dem Andreasturme Winkel zu nehmen. \textsc{Gauss} hat offenbar die Gelegenheit benützt, diese Arbeiten und die Instrumente kennen zu lernen, wobei er sich über die grobe Teilung des Kreises wunderte. Er wünschte sich dagegen einen solchen Kreis von \textsc{Troughton}. Sonst erfahren wir über diese Messungen nichts durch \textsc{Gauss}, als dass \textsc{Epailly} in Braunschweig erkrankte.

In den folgenden Jahren scheinen die geodätischen Interessen etwas mehr in den Hintergrund getreten zu sein. Im Jahre 1805 verheiratete sich \textsc{Gauss}, im folgenden wurde sein Sohn Joseph geboren, der später sein Gehilfe bei der Gradmessung werden sollte. Die politischen Vorgänge, die auch das Schicksal der Georgia Augusta berührten, haben sein Gemüt vielfach beschäftigt, und die Entwicklung und die Sorgen seiner eigenen Verhältnisse ihn bedrückt. Doch hat ihn dies alles nicht gehindert, inmitten der Unruhe und der Kriegswirren die bedeutendsten Früchte seines Geistes zu pflücken. Auf astronomischen Gebiete verfasste er in dieser Zeit die \textit{Theoria motus corporum coelestium.}

\vspace{2\baselineskip}
\begin{center}\rule{8em}{0.4pt}\end{center}
\vspace{3\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-35b}{}\HistoricalHead{28}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begin{center}\textbf{III. Abschnitt.\quad Das erste Jahrzehnt in Göttingen: 1807---1816.}\end{center}

\textbf{14. Azimut von Clausberg, Polhöhe von Freytagswerder.} Alsbald nach seinem Eintreffen in Göttingen, im November 1807, scheint \textsc{Gauss} in seinem auch sonst hervortretenden Bestreben, die grundlegenden Bestimmungen an erste Stelle zu setzen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Dieses zeigt sich auch bei seinen astronomischen Arbeiten, bei denen er von vornherein die Bestimmung der Konstanten des Sonnensystems im Auge hatte. Vergleiche C.~\textsc{Bruhns}, \textit{Johann Franz Encke.} Leipzig 1869. S. 31 (Beobachtungen des Solstitiums 1814---15) und G.-Sch. Nr. 98, wo Verabredungen mit}\endgroup, eine Azimutbestimmung auf der Sternwarte gemacht zu
\clearpage\SourceLeaf{36}\HistoricalHead{29}{R}{DAS ERSTE JAHRZEHNT IN GÖTTINGEN: 1807---1816.}
\noindent haben, über die er sich in einem Briefe an \textsc{Olbers} äussert\textsuperscript{1}): »Vor kurzem habe ich von der Methode\textsuperscript{2}), von einem terrestrischen Gegenstande Höhe und Azimut durch Abstände von der wahren und der im Quecksilberhorizont reflektierten Sonne zu bestimmen, eine praktische Anwendung gemacht; ich finde, dass es damit ganz vortrefflich geht, und die Beobachtungen von zwei Tagen geben sehr gut übereinstimmende Resultate. Vom Mittelpunkt der Sternwarte\textsuperscript{3}) gesehen ist das Azimut von Clausberg \(220^0\,24'\,50''\). Die direkte Auflösung jenes Problems beruht auf 3 sphärischen Dreiecken, ich ziehe aber eine Art indirekten Verfahrens vor. Sind zwei Messungen des Abstandes vom wahren und reflektierten Sonnenbilde gleichzeitig (was man leicht durch Inter-

\medskip\noindent\rule{.25\textwidth}{.4pt}\par
\begingroup\small
\noindent\textsc{Nicolai}, \textsc{Soldner} und \textsc{Encke} für korrespondierende Mondbeobachtungen zur Bestimmung der Längenunterschiede zwischen Göttingen und mehreren Sternwarten erwähnt werden, die (1820) bereits 5 Monate im Gange waren. In demselben Briefe werden von \textsc{Gauss} berechnete Aberrations- und Nutationstafeln erwähnt.

\indent 1) G.-O. Nr. 207.

\indent 2) Sind \(OS=d\) und \(OS'=d'\) die gemessenen Abstände zwischen dem Objekte \(O\) und der Sonne \(S\) und der im Quecksilberhorizonte reflektierten Sonne \(S'\), bedeutet ferner \(Z\) das Zenit, so ist im Dreieck \(ZSS'\):
\[
ZS=90^0-h_1,\quad ZS'=90^0+h_2,\quad\text{Winkel }Z=a_2-a_1
\]
\noindent\begin{minipage}[t]{.63\textwidth}\setlength{\parindent}{1.2em}
\noindent wenn \(a_1\,h_1\) Azimut und Höhe der Sonne zur Zeit der ersten Messung, \(a_2\,h_2\) zur Zeit der zweiten Messung sind. Man erhält daraus die andern Stücke des Dreiecks \(SS'=\Delta\), und die Winkel bei \(S\colon S+\alpha\) und bei \(S'\colon\beta-S'\) etwa durch die Gleichungen des art. 54 der \textit{Theoria motus}.

Sodann erhält man die Winkel \(\alpha,\beta,\gamma\) des Dreiecks \(SS'O\) aus den drei Seiten \(d\), \(d'\), \(\Delta\).
\end{minipage}\hfill
\begin{minipage}[t]{.34\textwidth}\vspace{0pt}\centering
\begin{tikzpicture}[line width=0.8pt,scale=0.95]
\coordinate (Z) at (0.3,3.0);
\coordinate (S) at (-0.85,1.05);
\coordinate (O) at (1.55,1.15);
\coordinate (Sp) at (-0.55,0.0);
\coordinate (H) at (1.85,0.55);
\draw (Z) to[bend right=12] (S);
\draw (S) -- (Sp);
\draw (Z) -- (Sp);
\draw (Z) to[bend left=14] (O);
\draw (O) to[bend left=4] (H);
\draw (S) to[bend left=4] (O);
\draw (O) -- (Sp);
\draw[thin] (-1.15,0.55) -- (-0.8,0.55);
\draw[thin,dashed] (-0.8,0.55) -- (2.3,0.55);
\draw[thin] ([shift={(-80:0.25)}]S) arc[start angle=-80,end angle=0,radius=0.25];
\draw[thin] ([shift={(180:0.3)}]O) arc[start angle=180,end angle=215,radius=0.3];
\draw[thin] ([shift={(25:0.3)}]Sp) arc[start angle=25,end angle=100,radius=0.3];
\node[above] at (Z) {\textit{Z}};
\node[above left] at (S) {\textit{S}};
\node[above right] at (O) {\textit{O}};
\node[right] at (1.85,0.8) {\textit{H}};
\node[below] at (Sp) {\textit{S\('\)}};
\node at (-0.55,0.85) {\(\alpha\)};
\node at (1.1,0.95) {\(\gamma\)};
\node at (-0.25,0.5) {\(\beta\)};
\node[left] at (-1.1,0.6) {\textit{Horizont}};
\end{tikzpicture}
\end{minipage}

\indent Damit werden entweder aus Dreieck \(ZSO\), in dem \(SZ=90^0-h_1\), \(SO=d\) und der eingeschlossene Winkel \(S\) bekannt sind, der Winkel bei \(Z\) d.\,h. die Differenz \(A-a_1\), des Azimutes \(A\) des Objektes (und gleichzeitig \(ZO=90^0-H\), die Zenitdistanz des Objekts) und \(a_1\) der Sonne berechnet, oder aus Dreieck \(ZS'O\), in dem \(ZS'=90^0+h_2\), \(ZS'O=S'\), \(S'O=d'\) ist, \(Z=A-a_2\) (und \(ZO=90^0-H\)).

\indent Sind abwechselnd mehrere Abstände von der Sonne und ihrem Bilde nahe nach einander gemessen, so kann man durch Interpolation Abstände \(d\) und \(d'\) erhalten, die zu demselben Sonnenort gehören. Man erhält \(\alpha\) oder \(\beta\) aus den drei Seiten \(2h\), \(d\) und \(d'\) des Dreiecks \(OS'S\) und \(A-a\) (sowie \(H\)) aus \(ZS=90^0-h\), \(OS=d\) und \(S=180^0-\alpha\) des Dreiecks \(ZSO\) oder auch aus \(ZS'=90^0+h\), \(OS'=d'\) und \(S'=\beta\) des Dreiecks \(ZS'O\).

\indent 3) Hier ist die alte Sternwarte gemeint, wo \textsc{Tobias Mayer} beobachtete. Sie lag in der Strasse Klein-Paris (jetzt Turmstrasse) auf einem alten Festungsturm. \textsc{Gauss} wohnte damals in der Nachbarschaft in dem grossen Hause an der Ecke von Klein-Paris und der Kurzen Strasse, wo er auch die \textit{Theoria motus} vollendet hat. Vergl. W. \textsc{Schur}, \textit{Festschrift der K. Ges. d. Wissensch. zu Göttingen}, 1901, S. 128.
\endgroup
\clearpage\SourceLeaf{37}\HistoricalHead{30}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent polation erhält, wenn mehrere Abstände immer wechselsweise gemessen sind), so führt die Auflösung sogleich auf sehr bequeme Formeln«.

\textsc{Harding} trat \textsc{Gauss} einen neuen Sextanten ab, den vormals Dr. \textsc{Heineken} in Bremen besessen und ihm überlassen hatte. Mit diesem 10-zölligen Sextanten von \textsc{Troughton}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Auf diesen neuen, in dem Brief von \textsc{Gauss} an \textsc{Olbers} vom 19. April 1808 (G.-O. Nr. 207) erwähnten Sextanten scheint sich die Bemerkung von \textsc{Gauss} in der Abhandlung \textit{Über eine Aufgabe der sphärischen Astronomie} in der Mon. Corr. vom Oktober 1808, Band XVIII, S. 281, Werke VI, S. 131 zu beziehen: »Ich selbst besitze einen 10 zölligen [Sextanten] von \textsc{Troughton} Nr. 420, der zwar übrigens vortrefflich ist, aber ganz entschieden die Winkel von 100 bis \(120^0\) um 50 bis 60 oder \(70''\) zu klein gibt«.}\endgroup, für den ihm \textsc{Repsold} noch ein Stativ liefern sollte und der in mehreren Rücksichten besser war, als der alte, beabsichtigte \textsc{Gauss} im Sommer 1808 auf gemeinsamen Exkursionen mit \textsc{Harding} die Gegend von Göttingen mit Dreiecken zu überziehen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Die Winkelmessungen bei Göttingen werden 1821 im G.-O. Nr. 399 erwähnt, wobei \textsc{Gauss} sich erinnert, dass er 1812 auf dem Hanstein die Winkel zwischen Göttingen, Brocken und der Boineburg (zwei \textsc{Müffling}schen Punkten) bestimmt hatte.}\endgroup.

Der Mangel an grösseren Instrumenten und guten Uhren vor Vollendung der neuen Sternwarte, die sich bis zum Jahre 1818 verzögert hat, dürfte auch die 1808 erschienene Programmabhandlung: \textit{Methodum peculiarem elevationem poli determinandi explicat D. Carolus Friedericus Gauss} (Werke VI, S. 37), veranlasst haben; bei dieser Methode, welche aus den beobachteten Höhen zweier Sterne und der Zwischenzeit der Beobachtung die Zeit und Breite gibt, konnte der Sextant und eine mittelmässige Uhr gute Resultate liefern. Sie erforderte nicht so viel vorbereitende Rechnungen, als die kurz vorher von ihm in \textsc{Zachs} Mon. Corr. XVIII, S. 277 (Werke VI, S. 129) veröffentlichte: \textit{Über eine Aufgabe der sphärischen Astronomie}, bei der drei gleiche Sternhöhen beobachtet werden.

Im Zusammenhang mit diesen Bestrebungen, durch die ihm zur Verfügung stehenden einfachen Instrumente möglichst genaue Resultate zu erhalten, steht wohl auch eine im August 1810 nach Münden unternommene Fahrt, bei der es sich z. T. darum handelte, den Einfluss des Fahrens auf den Gang eines Chronometers zu finden. Bei dieser Gelegenheit bestimmte \textsc{Gauss} auf dem sogenannten Freytagswerder am Zusammenfluss von Werra und Fulda die Polhöhe und den Längenunterschied gegen Göttingen durch die Sonne (letzteren offenbar durch Chronometerübertragung)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Am 19. und 20. Februar 1812 beobachtete \textsc{Gauss} zur Bestimmung der Länge von Göttingen Sternbedeckungen (G.-\textsc{Sch.} Nr. 192).}\endgroup.
\clearpage\SourceLeaf{38}\HistoricalHead{31}{R}{DAS ERSTE JAHRZEHNT IN GÖTTINGEN: 1807---1816.}
\textbf{15. Schumacher.\quad Aufforderung zur Teilnahme an der Gradmessung.} Im Winter 1808---1809 begann für \textsc{Gauss} durch die Vorlesungen noch eine andere Tätigkeit, der er ein inneres Widerstreben entgegenbrachte (G.-B. Nr.~143, vergl. G.-\textsc{Sch}. Nr.~192 und Nr.~1076), insbesondere weil sie seine Zeit zerstückelte und ihm so die Unabhängigkeit »das grosse Losungswort für Geistesarbeiten in die Tiefe« (G.-O. Nr.~596) raubte.\quad Trotzdem hat er bis in sein Alter mit grosser Gewissenhaftigkeit auch diese akademische Pflicht erfüllt und die Anregung und Belehrung, die seine Schüler dadurch erhalten und dankbar anerkannt haben (\textsc{Winnecke}, \textit{Festschrift zu Gauss' hundertjährigem Geburtstage.} Braunschweig 1877, S.~21), bezeugen den grossen Erfolg gerade auch dieser Tätigkeit.

Mehr Freude hatte \textsc{Gauss} allerdings an der Unterweisung solcher Männer, die seinetwegen nach Göttingen kamen, um mehr privatim ihre Studien zu betreiben oder ihre Ausbildung zu vervollkommnen und dabei seinen Rat und seine Hilfe in Anspruch zu nehmen\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup).\quad Zu ihnen gehörte \textsc{Schumacher}, der sich in demselben Winter 1808/09 in Göttingen einfand.\quad Er war 3 Jahre jünger als \textsc{Gauss}, hatte ursprünglich Rechtswissenschaft studiert, sich aber dann der Mathematik und Astronomie zugewandt und sich bei \textsc{Lalande} in Paris ausbilden wollen, als der Krieg ausbrach und dann \textsc{Lalandes} Tod (4. April 1807) dies verhinderte.\quad Neben dem Arzt und Astronomen \textsc{Olbers} wurde \textsc{Schumacher} bald einer der bevorzugten Männer, die sich \textsc{Gauss}' Freunde nennen durften.\quad Aber nicht der intime und umfangreiche Briefwechsel, der ihr Verhältnis widerspiegelt, in dem \textsc{Gauss} in wissenschaftlicher Beziehung der Gebende war und in praktischer Hinsicht oft den Rat und die Erfahrung des feinfühlenden und geschäftsgewandten Vermittlers in Anspruch nahm, bildet den Anlass zur Erwähnung ihrer Bekanntschaft an dieser Stelle, sondern der entscheidende Einfluss, den \textsc{Schumacher} auf die geodätische Laufbahn von \textsc{Gauss} ausgeübt hat.
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Vergl. G.-\textsc{Sch}. Nr.~77, wo \textsc{Dirksen} gemeint zu sein scheint.}\endgroup

\textsc{Schumacher} wurde im Oktober 1810 als ausserordentlicher Professor der Astronomie nach Kopenhagen berufen, von wo er 1813 als Direktor der Sternwarte nach Mannheim ging.\quad \textsc{Gauss} war sehr erfreut über die Verkürzung des Abstandes ihrer Wohnorte.\quad Auch gedachte er sogleich, Göttingen und Mann-
\clearpage\SourceLeaf{39}\HistoricalHead{32}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent heim durch eine Triangulation zu verbinden, zumal er einen »unübertrefflichen« achtzölligen Theodolithen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Gauss} schreibt darüber an \textsc{Gerling} (2. Mai 1813): »Morgen werde ich eine vorläufige Rekognoszierung auf dem Hohen Hagen vornehmen. Der Theodolith ist ein herrliches Instrument, mit den kleinen Fernrohr von 1 Zoll Öffnung sieht man bei hellem Sonnenglanz den Sirius so schön, dass man darüber in Erstaunen gerät. Ich zweifle nicht, dass man fast alle Sterne erster Grösse am Tage damit beobachten kann«.}\endgroup{} von \textsc{Reichenbach} erhalten hatte, der bei der Messung des Winkels\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Dies gab ihm den Anlass zur Beschäftigung mit der Reduktion schief gemessener Winkel auf den Horizont (vergl. Werke IX, S. 510).}\endgroup{} zwischen Clausberg und Geismar auf der Sternwarte nur einen Unterschied von \(0{,}5''\) gegen die Messung mit dem zwölfzölligen \textsc{Borda}schen Kreise gegeben hatte. Zunächst wollte er, falls \textsc{Gerling} von Cassel aus den Hohehagen sehen könnte, von dort aus Pulversignale geben lassen, um den Längenunterschied zwischen Cassel und Göttingen zu bestimmen. Sollte der Hohehagen aber unsichtbar sein, so schlug \textsc{Gauss} vor, im Herbst 1813 gleichzeitige Sternschnuppenbeobachtungen zu diesem Zwecke auszuführen. Ferner gedachte er im Frühjahr 1814 zunächst Göttingen und Gotha durch Dreiecke mit einander zu verbinden, worüber er sich vielleicht schon im Herbst 1811, als er 14 Tage auf der Seeberger Sternwarte weilte, mit \textsc{Zach} verständigt hatte.

Zur Durchführung aller dieser Pläne kam es nicht, zumal \textsc{Schumacher} bereits 1815 wieder nach Kopenhagen, nunmehr als ordentlicher Professor zurückkehrte. Von dort schrieb er am 8. Juni 1816 an \textsc{Gauss} in einem Briefe, der geschichtliche Bedeutung erlangt hat (G.-\textsc{Sch.} Nr. 68), über eine Sache, die ihm sehr am Herzen lag: »Der König hat mir die nötigen Fonds zu einer Gradmessung von Skagen bis Lauenburg (4\,\({}^{1}\!/_{3}\) Grad der Breite) und eine Längengradmessung von Kopenhagen bis zur Westküste von Jütland (4\,\({}^{2}\!/_{3}\) Längengrade) bewilligt. Ich wäre jetzt schon an der Arbeit, wenn nicht wirklich unverantwortlicher Weise \textsc{Reichenbach} mich mit den Instrumenten im Stich gelassen hätte. . . . Sie können leicht denken, dass ich alles aufbieten werde, etwas so vollkommenes als möglich zu leisten und hier ist es, wo ich mir Ihren Rat erbitte. Zeigen Sie mir doch an, worin Sie Verbesserung der gewöhnlichen Methoden wünschen, und entwerfen Sie mir den Plan der Berechnungen. Wäre es nicht möglich, dass Sie oder \textsc{Lindenau}, oder alle beide, den Meridian durch Hannover fort bis gegen Gotha, oder bis an die
\clearpage\SourceLeaf{40}\HistoricalHead{33}{R}{DAS ERSTE JAHRZEHNT IN GÖTTINGEN: 1807—1816.}\HistoricalFoot{XI\,2 Abh.~1.}{5}
\noindent bayerischen Dreiecke führten, und dass wir dann gemeinschaftlich eine Grundlinie in der Gegend von Hamburg mässen? Die eine Grundlinie bei Gotha ist ja, meine ich, beinahe schon von \textsc{Zach} fertig? Ist das, was Sie mir mitzuteilen haben, zuviel, um schriftlich abgemacht werden zu können, so laden Sie mich nur durch einen ostensibeln Brief, mit dem ich dann gleich zum Könige gehen werde, auf ein Rendezvous in Hamburg diesen Herbst ein, wo wir unsern ganzen Operationsplan verabreden können. Ich zweifle nicht, dass, wenn Sie sonst Lust dazu haben, Ihre Regierung nicht jede Unterstützung dazu geben werde, und gegen diese können Sie auch gerne die Nachricht brauchen, dass der König von Dänemark mir bereits alle Fonds bewilligt habe, sonst bitte ich aber, nichts öffentlich von dieser Gradmessung bekannt zu machen, bis Sie entweder sich zur Teilnahme entschlossen haben, oder bis ich sie allein vollführt habe. Wollen Sie in Ihrem Briefe an mich Ihr Vergnügen darüber bemerken, dass der König sich zu einer solchen wissenschaftlichen Operation entschlossen habe, so würden Sie ihm ein grosses Vergnügen machen (er hat mich express gefragt, was \textls[120]{Sie} wohl dazu sagen würden) und mir zu ähnlichen wissenschaftlichen Operationen ein desto leichteres Gelingen bahnen.«

\textbf{16. Antwort von Gauss.} Mit grosser Begeisterung begrüsste \textsc{Gauss} die von \textsc{Schumacher} geplante Gradmessung, deren von diesem angeregte Fortsetzung nach Süden er nur im Augenblicke nicht zu übernehmen wagte. Er antwortete am 5. Juli 1816\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup):\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{W. IX, 345/6.\quad G.-\textsc{Sch}. Nr.~69.}\endgroup

»Vor allen Dingen, teuerster Freund, meinen herzlichen Glückwunsch zu der herrlichen grossen Unternehmung, welche Sie mir in Ihrem letzten Briefe ankündigen. Diese Gradmessung in den k. dänischen Staaten wird uns, an sich schon, über die Gestalt der Erde schöne Aufschlüsse geben. Ich zweifle indessen garnicht, dass es in Zukunft möglich zu machen sein wird, Ihre Messungen durch das Königreich Hannover südlich fortzusetzen. In diesem Augenblicke kann ich zwar einen solchen Wunsch in H[annover] noch nicht in Anregung bringen, da erst die Astronomie selbst noch so grosser Unterstützung bedarf: allein ich bin überzeugt, dass demnächst unsere Regierung, die auch die Wissenschaften gern unterstützt, dem glorreichen Beispiele Ihres trefflichen
\clearpage\SourceLeaf{41}\HistoricalHead{34}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent Königs folgen werde. Wir würden dann schon einen respektabeln Meridianbogen von 6\,\textsuperscript{1}/\textsubscript{2} Grad haben, und leicht würden sich dann auch noch diese Operationen mit den bayerischen Dreiecken in Verbindung setzen lassen. Letztere sind gewiss mit grösster Sorgfalt gemessen, und es ist nur zu beklagen, dass sie der Publizität entzogen werden.

Über die Art, die gemessenen Dreiecke im Kalkul zu behandeln, habe ich mir eine eigene Methode entworfen, die aber für einen Brief viel zu weitläuftig sein würde. In Zukunft, falls ich bis dahin, wo Sie Ihre Dreiecke gemessen haben, sie nicht schon öffentlich bekannt gemacht haben sollte, werde ich mit Ihnen darüber umständlich konferieren: ja ich erbiete mich, die Berechnung der Hauptdreiecke selbst auf mich zu nehmen.

Bei dem zweiten Teile Ihrer Unternehmung, der Messung des Längengrades, habe ich nur einen kleinen Zweifel. Ich meinte nämlich, dass die Länder der dänischen Monarchie eher \textls[120]{flach} zu nennen sind, wenigstens keine hohen Berge haben. Ist diese Voraussetzung gegründet, und sind Sie dann dadurch genötigt, zur Bestimmung des astronomischen Längenunterschiedes einen Zwischenpunkt oder gar \textls[120]{mehrere} zu nehmen, so wird jener Bestimmung, auch wenn Sie noch so geschickte Gehülfen und Hülfsmittel haben, doch immer eine kleine Ungewissheit ankleben.

Einen grossen Vorteil haben Sie in dem Umstande, dass Dänemark schon einmal trigonometrisch vermessen ist[\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{[Vergl. V. H. O. \textsc{Madsen}, \textit{Le Service géodésique du Danemark 1816--1916.} Den Danske Gradmaaling Ny Raekke, Hefte Nr. 16. Kopenhagen 1916.]}\endgroup], ich meine natürlich nicht in den gemessenen Winkeln selbst, die weit davon entfernt sind, sich zu einer Gradmessung zu qualifizieren, sondern weil jene Operationen Ihnen das Auswählen der Stationspunkte ungemein erleichtern wird. Dies Aufsuchen würde mir bei einer ähnlichen Arbeit gerade das unangenehmste sein, weil dabei so viele Zeit umsonst verloren wird. Ich habe mir viele Mühe gegeben (in ähnlichen Rücksichten auf künftige Operationen) die von \textsc{Epailly} im Hannöverschen gemessenen Winkel zu erhalten, aber ohne Erfolg.«

\textbf{17. Unregelmässigkeit des französischen Meridians.} Die ausserordentliche Teilnahme, die \textsc{Gauss} an \textsc{Schumachers} Unternehmung bekundete, ist erst dann verständlich, wenn sie bis zu den Wurzeln ihrer Entstehung verfolgt wird.
\clearpage\SourceLeaf{42}\HistoricalHead{35}{R}{DAS ERSTE JAHRZEHNT IN GÖTTINGEN: 1807---1816.}\HistoricalFoot{}{5*}
\noindent Sie ruft die Erinnerung an jene kleine Berichtigung wach, die der zweiundzwanzigjährige Jüngling als erstmaligen Beitrag an \textsc{Zachs} Allgemeine Geographische Ephemeriden einsandte (W. VIII, S. 136). Sie bezog sich auf die Einleitung, die v. \textsc{Zach} dem vierten Bande dieser Zeitschrift vorausgeschickt hatte. Es war hierin die grösste damals vorhandene Gradmessung erwähnt, deren 90 Dreiecke den Meridian von Dünkirchen bis Barcelona umspannten. Diese zwecks Einführung des Dezimalsystems bei der Mass- und Gewichtsreform unternommene Neumessung des französischen Meridians war soeben von \textsc{Méchain} und \textsc{Delambre} mit den besten damals zur Verfügung stehenden Hülfsmitteln vollendet worden\begingroup\GaussNewcommand{\thefootnote}{1}\footnote{\textit{Base du Système métrique décimal, ou mesure de l'arc du méridien compris entre les parallèles de Dunkerque et de Barcelone, exécutée en 1792 et années suivantes par M. M. Méchain et Delambre.} Rédigée par M. \textsc{Delambre}. Suite des Mémoires de l'Institut. Paris 1806, 1807 et 1810. 3 vol. in \(4^0\).}\endgroup). Die ungünstige Gestaltung der \textsc{Cassini}schen Dreiecke\begingroup\GaussNewcommand{\thefootnote}{2}\footnote{\textit{La méridienne de l'Observatoire royal de Paris vérifiée dans toute l'étendue du royaume par de nouvelles observations} .\ .\ .\ par M. \textsc{Cassini de Thury}. Paris 1744.}\endgroup) war durch eine vollständig neue Anlage vermieden worden und die innere Übereinstimmung der Ergebnisse befriedigte die damaligen Anforderungen durchaus. Aber die ermittelten Breitengradlängen zeigten wie bei den beiden früheren Messungen\begingroup\GaussNewcommand{\thefootnote}{3}\footnote{\textit{De la Grandeur et de la Figure de la Terre} par J. \textsc{Cassini}. Suite des Mémoires de l'Académie royale des Sciences, année 1718 und die in Anm. 2) erwähnte Messung von \textsc{Cassini de Thury}.}\endgroup) des Pariser Meridians Abweichungen von der regelmässigen Zunahme nach Norden, die man nicht den Beobachtungsfehlern zuschreiben konnte.

Als nun \textsc{Gauss} zur Bestimmung der Meridianellipse auf die in dem Aufsatze von \textsc{Zach} angegebenen vier Stücke des gemessenen Bogens die Methode der kleinsten Quadrate anwandte, erhielt er statt der von \textsc{Lalande} (A. G. E. IV, S. XXXVII) errechneten Abplattung von 1~:~150 den Wert 1~:~50 (vergl. die Berichtigung, die \textsc{Gauss} seiner eigenen Notiz folgen liess, W. VIII, S. 137) und bemerkte hierdurch einen Druckfehler in der Tabelle, nach dessen Verbesserung er die Abplattung 1~:~187 fand, deren Unterschied von dem französischen Ergebnis 1~:~150 er für nicht eben erheblich erachtete, weil die Endpunkte sich zu nahe lagen.

Wenn aber der ganze gemessene Meridianbogen mit jenem in Peru\begingroup\GaussNewcommand{\thefootnote}{4}\footnote{\textit{La Figure de la Terre, déterminée par les observations des M. M. Bouguer et de La Condamine,} par M. \textsc{Bouguer}, Paris 1749. --- \textit{Journal du voyage fait par ordre du Roi, à l'Équateur, servant d'introduction historique à la mesure des trois premiers degrés du méridien.} Par M. \textsc{La Condamine}. Paris 1751.}\endgroup)
\clearpage\SourceLeaf{43}\HistoricalHead{36}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent verglichen wurde, so erhielt man, wie v. \textsc{Zach} (A. G. E. II, S. XXXVI) angibt, 1 : 334 für die Abplattung, ein Resultat, das mit den Pendelbeobachtungen und den astronomischen Ergebnissen weit besser übereinstimmte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{v. \textsc{Zach} fand allerdings mit der zu kleinen Mondmasse 1 : 92 aus der Nutation das Achsenverhältnis 332,8 : 333,9 (M. C. XII, S. 339). Aus Pendellängen wurde 1 : 321, aus Mondsgleichungen 1 : 305 (M. C. XXIII, S. 254) angenommen. Der im Text angegebene Wert weicht von dem jetzt angenommenen 1 : 298 nach der andern Seite ab, wie der aus dem französischen Meridian allein gewonnene.}\endgroup. Man legte daher der Berechnung des Meters als des zehnmillionten Teiles des Erdquadranten diesen Abplattungswert zu Grunde\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Die Kombination der Länge des französischen Meridianbogens mit der auf anderm Wege erhaltenen Abplattung zeigt die Willkür in der Festsetzung der Masseinheit.}\endgroup.

\textbf{18. Unregelmässigkeit der Erdgestalt.} Sicherlich hat \textsc{Gauss} einerseits aus der Ungleichmässigkeit der Gradlängen der französischen Meridianbögen, andererseits aus der Verschiedenheit des Abplattungswertes, je nachdem er aus dem einen kleinen Umfang begreifenden Bogen oder aus der Kombination von Gradmessungen in verschiedenen geographischen Breiten abgeleitet wurde, bereits damals die Erkenntnis gewonnen, dass die Erdfigur unregelmässig ist und dass nur, wie er 1819 in einem Berichte (W. IV, S. 482) auseinandersetzte, die Vervielfältigung solcher Operationen Aufklärung über die noch dunkeln Punkte erbringen könne. Er erkannte zwar, wie aus seiner (S. 23 erwähnten) Äusserung über die Bestimmung der Polhöhe des Brockens im Jahre 1803 hervorgeht, dass durch Gebirgsattraktionen Lotabweichungen hervorgerufen werden, die sich als Unstimmigkeiten der aus Dreiecksberechnungen erhaltenen Breitenunterschiede mit den astronomisch beobachteten Polhöhen bemerkbar machen. Dunkel war ihm vielleicht damals noch das Zustandekommen solcher Unterschiede, wenn keine sichtbaren Gebirgsmassen vorhanden waren. Wenigstens kann man aus der vertraulichen Art der Mitteilung an \textsc{Soldner} [Brief v. 12. 11. 1823, Werke XI 1] über die zwischen Göttingen und Altona von ihm und \textsc{Schumacher} erhaltene relative Lotabweichung von \(5''\) (vgl. G.-\textsc{Sch}. Nr. 195 u. 378) schliessen, dass \textsc{Gauss} 1823/24 noch nicht wagte, mit voller Sicherheit über ihre \textls[120]{Ursache} sich zu äussern. Zu dieser späteren Zeit erblickte er zwar selbst darin einen entscheidenden Beweis für das unregelmässige Fortschreiten der Schwere, auch wenn sich dafür auf der Oberfläche der Erde kein Anhalt ergab\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{G.-\textsc{Sch}. Nr. 192 (20. 12. 1823).}\endgroup, woraus hervorgeht,
\clearpage\SourceLeaf{44}\HistoricalHead{37}{R}{DAS ERSTE JAHRZEHNT IN GÖTTINGEN: 1807---1816.}
\noindent dass nicht ein Misstrauen gegen das Ergebnis der Bestimmung des Breitenunterschiedes bei ihm vorlag. Es war ihm aber eine neue Erkenntnis, deren Bestätigung durch Beobachtungen an andern Orten, wie z. B. in Helgoland ihm willkommen gewesen wäre, um ein Erfahrungsdatum mehr über vermutete Irregularitäten zu erhalten\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{G.-\textsc{Sch.} Nr. 182.}\endgroup. Man wird weiter gehen und annehmen dürfen, dass \textsc{Gauss} bereits jene Definition der Erdgestalt gefunden hatte, die er in der »\textit{Bestimmung des Breitenunterschiedes} usw.« (Werke IX, S. 49) 1828 veröffentlicht hat. Gerade Helgoland musste darum für ihn besondre Bedeutung haben, weil an der Küste ein Wechsel der Dichte in der äussersten Erdrinde stattfindet und daher der Sinn der Abweichung des Lotes von der Ellipsoidnormalen ihm eine Bestätigung seiner Vorstellung zu geben versprach.

\textbf{19. Erddimensionen}. Dass \textsc{Gauss} die dänische Gradmessung ganz besonders aus dem Grunde begrüsste, weil sie über die Gestalt der Erde schöne Aufschlüsse geben würde, stimmt mit seinem erwähnten, besonders seit der Übernahme der Leitung der Göttinger Sternwarte hervorgetretenen Bestreben überein, in erster Linie Fundamentalbestimmungen vorzunehmen. Wie er die Festlegung der Sternwarte nach geographischer Länge und Breite als ein erstes Erfordernis ansah (G.-B. Nr. 74, 75, 93, 102, 113, 115, 118, 122, 143, 160), so lagen ihm auch die grundlegenden astronomischen Konstanten am Herzen. Er beschäftigt sich\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Man vergl. die einschlägigen Stücke W. XI 1.}\endgroup{} mit der Eigenbewegung des Sonnensystems (G.-B. Nr. 135, 140), mit der Schiefe der Ekliptik (G.-B. Nr. 69), mit Fundamentalsternbeobachtungen (G.-B. Nr. 102, 118, 120, 124, 127, 128). Er konstruierte Aberrationstafeln (G.-B. Nr. 105, G.-\textsc{Sch.} Nr. 63, 94, 98) und interessierte sich für die Präzessions- und Nutationskonstante (G.-B. Nr. 95) und so fort. Seine Aberrations- und Nutationstafeln machten auch in den Mailänder Ephemeriden einen stehenden Artikel aus (G.-\textsc{Sch.} Nr. 63). Untersuchungen über die Theorie der Refraktion werden G.-\textsc{Sch.} Nr. 59 erwähnt. Seine Bemühungen trafen hierbei mit denen \textsc{Bessels} zusammen, der in den \textit{Fundamenta astronomiae} (1818) seine Untersuchungen über die Aberrations- und Nutationskonstante, über Refraktion usw. niederlegte und damit einen Teil dieser Arbeiten \textsc{Gauss} abnahm. Sodann hat \textsc{Gauss} die Prüfung und
\clearpage\SourceLeaf{45}\HistoricalHead{38}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent Untersuchung der Instrumente als eine den Beobachtungen voranzustellende Aufgabe mit Umsicht und Ausdauer durchgeführt und hierbei vielfach mit \textsc{Bessel} neue Berührungspunkte gefunden, die ebenfalls in dem Briefwechsel zwischen beiden Männern einen häufigen Gedankenaustausch herbeiführten.

Zu diesen Konstanten gehören nun auch die Erddimensionen, die grosse Achse und die Abplattung. Welchen Wert er auf ihre Bestimmung gelegt hat, geht daraus hervor, dass er den als zuverlässigen Rechner von ihm geschätzten Dr. \textsc{Schmidt} veranlasst hat, an Stelle der von \textsc{Walbeck}\footnote{\textsc{Walbeck}, \textit{De forma et magnitudine telluris, ex dimensis arcibus meridiani, definiendis.} Ăbo 1819.} erhaltenen Werte, die dieser zum ersten Male nach einwandfreien Grundsätzen abgeleitet hatte, eine auf sieben Gradmessungen, worunter sich die hannoversche befand, beruhende neue Herleitung der Dimensionen vorzunehmen (W. IX, S. 56).

Es war aber nicht nur die Bedeutung der Kenntnis der Erdgestalt für die Astronomie, weswegen \textsc{Gauss} auf ihre Erforschung Wert legte, sondern er hatte schon frühzeitig für die Geodäsie selbst ein lebhaftes Interesse gezeigt. Zwar mag der von ihm in der Braunschweiger Zeit geäusserte Plan\footnote{G.-O. Nr. 61.}, das Land mit Dreiecken zu überziehen, zunächst mit dem Wunsche zusammengehangen haben, seinem Fürsten einen Zoll der Dankbarkeit abzutragen, weil er seine Zuwendungen als unverdient betrachtete, so lange er noch nichts für das Land getan hätte. Aber seine Teilnahme an der Seeberger Grundlinienmessung\footnote{G.-O. Nr. 77.}, die Lebhaftigkeit, mit der er sich nach der \textsc{Zach} vom König von Preussen aufgetragenen Vermessung\footnote{G.-O. Nr. 63.} der aquirierten Länder erkundigte, der im Briefwechsel mit v. \textsc{Lindenau} immer wiederkehrende Plan, Göttingen mit Gotha durch Dreiecke zu verbinden\footnote{Vergl. auch G.-\textsc{Sch}. Nr. 52.}, sind Zeichen für seine fortgesetzte Beschäftigung mit dem Gedanken einer Triangulierung und der Herstellung einer Karte\footnote{G.-O. Nr. 81.}.

Er war sich nun klar darüber, dass nur eine ins Grosse gehende Operation (W. IV, S. 482) einen wirklichen Nutzen haben könne, dass isolierte Gradmessungen in Europa, die nur einen kleinen Umfang umfassen, nach den
\endgroup
\clearpage\SourceLeaf{46}\HistoricalHead{39}{R}{DAS ERSTE JAHRZEHNT IN GÖTTINGEN: 1807---1816.}
\noindent grossen Unternehmungen in Frankreich und England\textsuperscript{1}) höchstens einen sehr untergeordneten Wert haben könnten, wogegen noch eine oder ein paar ähnliche Messungen von einer bedeutenden Ausdehnung für die Kenntnis der Erde ungemein wichtig sein würden.

Ausser dem grossen Bogen von den Orkney-Inseln bis zu den Balearen\textsuperscript{2}) waren in ähnlichem Umfang in Europa noch zwei Meridianmessungen möglich: der russische\textsuperscript{3}) und der von Jütland bis zur Insel Elba reichende Meridian. Der letztere umfasst 16 Breitengrade. Dieser Plan hatte, nachdem der Anfang mit einem Bogen von 4\,\textsuperscript{1}/\textsubscript{2} Graden in Dänemark gemacht war, um so mehr Aussicht auf Verwirklichung, als bereits in einigen dazwischen liegenden Ländern, wie Thüringen und Bayern, Vorarbeiten wirklich vorlagen. Die Fortsetzung der dänischen Dreiecke durch Hannover war die erste und notwendige Bedingung dafür. Dadurch wurde bereits eine Verlängerung um \(2^0\) erreicht, und wenn die auch sonst erwünschte Triangulation zwischen den Sternwarten in Göttingen und Gotha zu Stande kam, so war damit ein Bogen von \(7^0\) verwirklicht.

Zudem fasste \textsc{Gauss} auch sogleich den Zweck einer Landesvermessung in Hannover ins Auge, die sich an die Meridianmessung leicht anschliessen liess\SourceUncertain{.}{:}

Dass er nun nicht sofort dieses Unternehmen in Angriff nehmen wollte, ist ganz erklärlich, da die Beschaffung der Instrumente\textsuperscript{4}) für die neue Sternwarte seine Zeit und für die Regierung bedeutende Kosten erforderte.

\par\noindent\rule{.25\textwidth}{.4pt}\par
\begingroup\footnotesize
1) \textit{Exposé des opérations faites en France, en 1787, pour la jonction des Observatoires de Paris et de Greenwich;} par M. M. \textsc{Cassini}, \textsc{Méchain} et \textsc{Le Gendre}, Paris. --- \textit{An account of the operations carried for accomplishing a trigonometrical survey of England and Wales, from the commencement in the year} 1784 \textit{to the end of} 1796. By captain \textsc{William Mudge} and \textsc{Isaac Dalby}. Vol. I. 1799. Vgl. G.-O. Nr. 342.

2) Der Pariser Meridian wurde durch \textsc{Biot} und \textsc{Arago} bis zur Insel Formentera verlängert, zum Teil, um bei der Bestimmung des Meters von der Abplattung unabhängiger zu sein, da die Mitte des Bogens nach dieser Erweiterung nahezu auf den 45. Parallel fiel. Der Meridianbogen, mit dem Krümmungshalbmesser \(R_{45}\) für die Mittelbreite, hat nämlich bis auf Glieder vierter Ordnung die Länge \(m=R_{45}\,\frac{\varphi_2-\varphi_1}{\rho}+a\,(1-e^2)\,\frac{e^2}{8}\left(\frac{\varphi_2-\varphi_1}{\rho}\right)^3\cos\,(\varphi_1+\varphi_2)\). (Vergl. \textsc{Jordan-Eggert}, \textit{Handbuch der Vermessungskunde.} Bd. 3 (6. Aufl.). Stuttgart 1916. S. 221). Für \(\varphi_1+\varphi_2=90^0\) fällt aber das zweite Glied fort.

3) Die russisch-skandinavische Breitengradmessung wurde von F. G. W. \textsc{Struve} 1821---1831 auf dem 44. Meridian von Jakobstadt bis zur Insel Mäki-päälys im Finnischen Meerbusen ausgeführt. Bis 1852 wurde sie nordwärts bis zum Eismeer, südlich bis zur Donaumündung verlängert, so dass sie eine Amplitude von \(25^0\) erreicht.

4) Am 18. April 1816 war \textsc{Gauss}, von seinem Sohne \textsc{Joseph} begleitet, zu einer fünfwöchentlichen Reise nach München und Benediktbeurn aufgebrochen, um mit \textsc{Fraunhofer} und \textsc{Reichenbach} persönliche
\par\endgroup
\clearpage\SourceLeaf{47}\HistoricalHead{40}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent \textbf{20.. Preisaufgabe.} Dass er aber im Ernste mit dem Gedanken umging, an einer solchen Unternehmung mitzuwirken, geht daraus hervor, dass er sich bereits viele Mühe gegeben hatte, in Rücksicht auf eine solche Operation, die von \textsc{Epailly}\textsuperscript{1}) im Hannoverschen gemessenen Winkel zu erhalten\textsuperscript{2}), während \textsc{Schumacher}, worauf er hinwies, den Vorteil hatte, dass Dänemark schon einmal trigonometrisch vermessen war\textsuperscript{3}) und daher die zeitraubende und lästige Auswahl der Dreieckspunkte erleichtert wurde.

\par\vspace{1ex}\noindent\rule{.25\textwidth}{.4pt}\par
{\small
\noindent Besprechungen wegen eines Passage-Instruments und Meridiankreises zu erledigen. Ein mehrtägiger Aufenthalt auf dem Seeberge bei seiner Rückkehr hatte wohl auch den Zweck, sich wegen der Instrumentbeschaffungen zu orientieren. S. Werke X 1, S. 305.

1) \textsc{Epailly} gehörte, wie \textsc{Puissant}, \textsc{Tranchot}, \textsc{Bonne}, \textsc{Henry}, \textsc{Brossier} zu den französischen Ingenieur-Geographen, deren Tätigkeit im Anschluss an die \textsc{Delambre-Méchain}sche Meridianmessung besonders unter dem Konsulat und dem Kaiserreich Bedeutung erlangte, indem sie einen grossen Teil von Europa aufnahmen. Nachdem \textsc{Epailly} bereits an der Karte von Schwaben gearbeitet hatte, wurde 1803 die Karte von Hannover befohlen; in den Jahren 1804---05 machte er nach einer Rekognoszierung des Landes, die durch fast ganz Hannover umfassende, von ihm aufgefundene Pläne unterstützt wurde, die Aufnahmen selbst. Im Herbst 1805 unterbrachen die kriegerischen Ereignisse seine Arbeit. Später wurde die Karte von Hannover mit der Karte des Kaiserreichs vereinigt. Vgl. noch W. IX, S. 365. Die Abschrift der \textsc{Epailly}schen Dreiecke erhielt \textsc{Gauss} 1816 (G.-O. Nr. 448). Ein von \textsc{Gauss} selbst geschriebenes Verzeichnis der geographischen Koordinaten der \textsc{Epailly}schen Punkte befindet sich in dem Seite 27 Anm. 4 erwähnten Aktenstücke,

2) \textsc{v. Lindenau}, an den sich demnach \textsc{Gauss} auch in dieser Angelegenheit gewendet hatte, schreibt am 21. Okt. 1815: »Dass ich noch bis zu diesem Augenblicke von meiner Korrespondenz mit \textsc{Epailly} auch nicht eine Zeile auffinden konnte, macht mich höchst unmutig .\,.\,. Der Ort wo alle hierher gehörigen Notizen in Paris aufbewahrt werden, heisst Dépôt de la Guerre de l’Empire français. Direktor ist General \textsc{Sanson}, Souschef, der das ganze dirigiert, Obrist \textsc{Muriel}, da \textsc{Sanson} ein arger Ignorant ist; unter diesen arbeiten zunächst \textsc{Puissant} und \textsc{Henry}.« (Nr. 143), und am 31. Dez. 1816: »Bei Durchsuchung meiner älteren Briefschaften sind mir auch drei Briefe von \textsc{Epailly} an \textsc{Zach} und mich in die Hände gefallen, die ich hier beilege, wiewohl eben nicht viel erhebliches daraus zu ersehen ist. Wohin mein mitgeteiltes Dreiecktableau hingeraten ist, wird der Himmel wissen. Ich glaube, dass es in den Händen des \textsc{Gr.} [?] \textsc{Thümmel} ist, da ich diesem 1812 alle Papiere, die auf meine Verbindung mit dem Bureau général de la guerre Bezug hatten, ausgehändigt habe« (Nr. 180).

3) Die ersten ausgedehnteren Triangulationen in Dänemark wurden durch die geographischen Karten veranlasst, welche die Königliche Akademie der Wissenschaften in Dänemark im Verlaufe der zweiten Hälfte des 18. und im Anfange des 19. Jahrhunderts ausführen liess. Um die zur Konstruktion der Karten nötigen Anhaltspunkte zu bekommen, begann man schon 1765 eine Reihe von Dreiecken bei Kopenhagen zu messen und führte diese Arbeiten ohne Unterbrechung fort, indem man verschiedene Dreiecksketten von Seeland mit den umliegenden Inseln durch Fünen und Langeland nach der Halbinsel führte, wo sie sich nach Süden und Norden erweiterten, so dass sie am Ende des Jahrhunderts von Skagen bis zur Elbe reichten. Da man ebenso einen Bogen von nahe \(4^0\) auf dem Meridian von Skagen gemessen hatte, lag es nahe ihn zu einer Gradmessung zu benützen, für die Bugge 1787 einen Vorschlag einreichte, der selbst an den topographischen Arbeiten beteiligt gewesen war. Indessen sollte diese erst 30 Jahre später von \textsc{Schumacher} ins Leben gerufen werden (V. H. O. \textsc{Madsen}, Le Service géodésique du Danemark 1816---19. Den Danske Gradmaaling. Ny \textsc{Raekke}, Hefte Nr. 16. Kopenhagen 1916).
\par}
\clearpage\SourceLeaf{48}\HistoricalHead{41}{R}{DAS ERSTE JAHRZEHNT IN GÖTTINGEN: 1807—1816.}\HistoricalFoot{XI\,2 Abh. 1.}{6}
Aber nicht nur für die Anlage der Dreiecke hatte \textsc{Gauss} sich vorzubereiten gesucht, er hatte auch die rechnerische Behandlung der Dreiecksmessungen zum eingehenden Studium gemacht. Hierauf wirft der Schluss des oben im Auszug mitgeteilten Briefes an \textsc{Schumacher} einiges Licht. \textsc{Gauss} schreibt (vgl. W. IX, S. 346): »Das Programm mit der Preisfrage Ihrer Sozietät ist mir noch nicht zu Gesichte gekommen. Mit \textsc{Lindenau} habe ich auch über eine Preisfrage konferiert, die in der neuen Zeitschrift\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Lindenau} setzte \textsc{Zachs} Monatliche Korrespondenz der Erd- und Himmelskunde (1807—14) fort und gab mit \textsc{Bohnenberger} zusammen die Zeitschrift für Astronomie (6 Bände, Tübingen 1816—18) heraus, die \textsc{Gauss} mit der neuen Zeitschrift meint.}\endgroup{} mit dem Preise von 100 Dukaten aufgegeben werden soll. Mir war eine interessante Aufgabe eingefallen, nämlich: »»\textls[120]{allgemein} eine gegebene Fläche so auf einer anderen (gegebenen) zu projizieren (abzubilden), dass das Bild dem Original in den kleinsten Teilen ähnlich werde.«« Ein spezieller Fall ist, wenn die erste Fläche eine Kugel, die zweite eine Ebene ist. Hier sind die stereographische und die merkatorsche Projektion partikuläre Auflösungen. Man will aber die \textls[120]{allgemeine} Auflösung, worunter alle partikulären begriffen sind, für jede Art von Flächen. Es soll hierüber in dem Journal philomathique\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergl. P. \textsc{Stäckel}, \textit{Gauss als Geometer.} W. X\,2, Abh. 4, S. 90, Fussnote 1.}\endgroup{} bereits von \textsc{Monge} und \textsc{Poinsot} gearbeitet sein (wie \textsc{Burckhardt} an \textsc{Lindenau} geschrieben hat), allein da ich nicht genau weiss, wo, so habe ich noch nicht nachsuchen können, und weiss daher nicht, ob jener Herren Auflösungen ganz meiner Idee entsprechen und die Sache erschöpfen. Im entgegengesetzten Falle schien mir dies einmal eine schickliche Preisfrage für eine Sozietät zu sein. Bei der hiesigen kommt die Reihe des Aufgebens nur alle 12 Jahre an mich.«

\textbf{21. Die Entstehungszeit der Projektionsmethode.} Am deutlichsten spricht sich \textsc{Gauss} später (13. Januar 1821) an \textsc{Olbers}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{G.-O. Nr. 399.}\endgroup{} darüber aus (vergl. W. IX, S. 368): »Ich habe mir schon seit Jahren\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{\textsc{Krüger} gibt als Entstehungszeit der Artikel [1] bis [15], [21] und [22] in W. IX, S. 143\,ff. die Jahre 1816—20 an, in denen bereits die Projektion der hannoverschen Landesvermessung entstanden sein dürfte. In dieselbe Zeit wird die Beschäftigung mit der konformen Projektion des Sphäroids auf die Kugel verlegt (W. IX, S. 115). Gleichzeitig dürfte sich \textsc{Gauss} auch mit der Theorie der geodätischen Linie (Artikel [1] und [3] in W. IX, S. 72 und 78) beschäftigt haben. Vergl. W. IX, S. 96. 204.}\endgroup{} eine eigene Methode entworfen, wie solche Messungen am zweckmässigsten behandelt werden können, denn alles, was ich darüber gelesen habe, finde ich herzlich wertlos. So haben sich
\clearpage\SourceLeaf{49}\HistoricalHead{42}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\tolerance=9999\emergencystretch=6em
\noindent z. B. viele Mathematiker grosse Mühe mit der Aufgabe gegeben, aus Abständen vom Meridian und Perpendikel die Längen und Breiten zu berechnen, mit Rücksicht auf die elliptische Gestalt der Erde, während, so viel ich weiss, niemand vorher gefragt hat, 1) wie denn jene Abstände, so verstanden, wie man sie gewöhnlich versteht, aus den Messungen mit ebenso grosser Schärfe gefunden werden können, denn es scheint, dass die meisten diese Rechnung wie in der Ebene führen; oder doch ganz unrichtige oder unbrauchbare Vorschriften dafür geben; 2) ob es denn überhaupt nur zweckmässig sei, die \textls[120]{so} \penalty0 \textls[120]{verstandenen} \penalty0 \textls[120]{Abstände} zu gebrauchen, da es entschieden ist, dass, wenn man sie hinlänglich scharf aus den Dreiecken ableiten will, dies nur durch höchst beschwerliche Rechnungen geschehen kann, so wie man aus ihnen nur mit vieler Mühe wieder zu den Längen und Breiten herabsteigt. Das Ganze würde nur ein »die Pferde hinter den Wagen spannen« sein. \PointingHand\ »»»Soll etwas Brauchbares \textls[120]{zwischen} die Dreiecke und die Längen und Breiten gesetzt werden, so muss es etwas ganz Anderes wie jene so wie gewöhnlich verstandenen Koordinaten sein.««« Wie dies bei meiner Theorie geschieht, kann ich hier freilich nicht umständlich ausführen; nur soviel bemerke ich, dass das, was ich zwischen die Dreiecke und die Längen und Breiten setze, \textls[120]{diejenigen} \penalty0 \textls[120]{Koordinaten} \penalty0 \textls[120]{sind,} \penalty0 \textls[120]{mit} \penalty0 \textls[120]{denen} \penalty0 \textls[120]{am} \penalty0 \textls[120]{zweckmässigsten} \penalty0 \textls[120]{jeder} \penalty0 \textls[120]{Punkt} \penalty0 \textls[120]{in} \penalty0 \textls[120]{einer} \penalty0 \textls[120]{Ebene} \penalty0 \textls[120]{dargestellt} \penalty0 \textls[120]{werden} \penalty0 \textls[120]{kann.} \penalty0 \textls[120]{Diese} Koordinaten folgen höchst bequem und leicht aus den gemessenen Dreiecken, und ohne eine sehr genaue Kenntnis der Abplattung der Erde vorauszusetzen; und zweitens aus ihnen folgt wieder ebenso leicht die Länge und Breite, natürlich indem man die Abplattung kennen muss. Ich habe die Absicht, diese Theorie, wo nicht früher, doch mit meinen künftigen Messungen bekannt zu machen, und bitte vorher diese angedeuteten Ideen noch für sich zu behalten. Sehr gern würde ich sie nicht blos auf die hannoverschen Dreiecke, sondern auf alle andern damit in Verbindung kommenden anwenden und so eine Description géométrique eines grossen Teils von Europa geben, wenn ich durch Mitteilungen gehörig unterstützt würde. \SourceUncertain{\textls[120]{Aber}!}{Aber!}«

Es geht aus diesen Briefstellen mit Deutlichkeit hervor, dass \textsc{Gauss} die konforme Projektion für die Darstellung der Koordinaten der Dreieckspunkte in der Ebene bereits vor dem Vorschlage der Preisaufgabe besessen hat. Durch die Briefe von \textsc{Lindenau} wird es wahrscheinlich, dass die erste Idee der kon-
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{50}\HistoricalHead{43}{R}{DAS ERSTE JAHRZEHNT IN GÖTTINGEN: 1807—1816.}\HistoricalFoot{}{6*}
\noindent formen Projektion im allgemeinen nicht lange vor Beginn des Jahres 1815 entstanden ist. Leider scheinen die Briefe von \textsc{Gauss} an v. \textsc{Lindenau} verloren zu sein (W. VI, S. 654) und man ist auf \textsc{Lindenaus} Briefe angewiesen, die immerhin einen Anhalt geben.

\textbf{22. Besuch in Seeberg. Briefwechsel mit Lindenau}\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup). Bei dem etwa vierzehntägigen Besuch auf dem Seeberg, der, wie es scheint, am 18. September 1812 begann, hatte ein Gespräch über den Unterschied im Niveau des roten und des mittelländischen Meeres \textsc{Gauss} den ersten Anstoss zur Bearbeitung der Attraktion der Sphäroide gegeben\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup), die ihm als eine für die Gestalt der Erde besonders interessante Untersuchung erschien\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup) (W. V, S. 281).

Es scheint aber auch dort eine Triangulation zur Verbindung der Sternwarten Seeberg und Göttingen zur Sprache gekommen zu sein. \textsc{Lindenau} schreibt im Anschluss an diese Unterredung am 24. Januar 1813: »Einen Theodolit werde ich vielleicht früher erhalten und dann können wir die geodätische Verbindung unserer Sternwarten sogleich in Ausführung bringen. Was
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{v. \textsc{Lindenau} hatte an der S. 23 erwähnten Vermessung Thüringens teilgenommen. In einem Briefe an \textsc{Gauss} vom 3. 7. 1808 klagt er, dass ihn die trigonometrischen Arbeiten dieses Jahres sieben Wochen statt drei Wochen aufgehalten hätten; er erwähnt noch einen ihm von Seiten des französischen Gouvernements wegen Triangulierung der Flussgebiete der Werra und Weser gemachten Antrag und setzt hinzu: »Gehen diese Operationen wirklich vor sich, so komme ich in Ihre Nähe und werde dann das Vergnügen haben, Sie in Göttingen zu besuchen«. In einem Schreiben vom 2. 11. 1808 bedauert er wieder seine lange Abwesenheit von der Sternwarte, während der er sich auf höheren Befehl mit einer trigonometrischen Verbindung des Ochsenkopfes mit dem Seeberg beschäftigen musste. Am 8. 9. 1809 dankt er \textsc{Gauss} für »die so angenehmen und lehrreichen Stunden, die er in \textsc{Gauss}' Gesellschaft während seines nur leider zu kurzen Aufenthaltes in Göttingen« zugebracht hatte, und am 4. 10. 1810 schreibt er an \textsc{Gauss}: »Nicht frohen Mutes schied ich in Langensalza von Ihnen, mein teuerster Freund, und oft wünschte ich mich den Abend nach Mühlhausen, um dort noch ein paar Stunden in Ihrer Gesellschaft zu sein. Aber doch ist es mir sehr lieb, Sie jetzt nicht nach Göttingen begleitet zu haben«. Am 18. 4. 1811 erwähnt \textsc{Lindenau} wiederum einen fünftägigen Aufenthalt in Göttingen, worauf dann im folgenden Jahre der Besuch von \textsc{Gauss} in Seeberg ein Wiedersehen brachte.}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{\textsc{Gauss} schrieb in sein Tagebuch: »Theoriam attractionis sphaeroidis elliptici in puncta extra solidum sita prorsus novam invenimus. 1812 Sept. 26. Seebergae“ und etwas später: »Etiam partes reliquas ejusdem theoriae per methodum novam mirae simplicitatis absolvimus. 1812 Oct. 15 Gott[ingae]«. W. X 1, S. 570, [142] und [143]. Im folgenden Jahre erschien die Abhandlung: \textit{Theoria attractionis corporum sphaeridicorum ellipticorum homogeneorum methodo nova tractata societati regiae scientiarum tradita} 18. Mart. 1813. W. V, S. 3. Anzeige darüber in den Göttingischen gelehrten Anzeigen: 1813 April 5. W. V, S. 279. Schon \textsc{Maclaurin} hatte sich mit diesem Gegenstande in der Preisschrift über Ebbe und Flut beschäftigt.}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{\textsc{Lindenau} erwähnt in einem Briefe (19. 10. 1812), dass \textsc{Gauss} untersuchen wollte, inwiefern es möglich sei, dass sich vielleicht das Meer in einer Spirale erheben könne.}\endgroup
\clearpage\SourceLeaf{51}\HistoricalHead{44}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent für Punkte dazu zu benutzen sind, darüber müssen wir beide einmal auf Rekognition ausgehen.« Am 5. Februar 1813 kommt \textsc{Lindenau} wieder darauf zurück: »Meinen Theodolit erwarte ich in den nächsten Tagen und notwendig müssen wir im Laufe des nächsten Sommers unsere trigonometrische Verbindung zu Stande bringen. Aus meinen Dreiecken habe ich die Seite Hörselberg-Wartburg und auf diese, glaube ich, werden sich die andern Dreiecke am besten gründen lassen.«

Ein Brief vom 28. Mai 1813 scheint eine vorausgegangene Anfrage von \textsc{Gauss} über die Art der von \textsc{Lindenau} verwendeten Signale anzudeuten: »Ich gedenke bald einmal eine kleine Rekognoszierungs-Expedition zum Behufe unserer trigonometrischen Verbindung zu machen. Meine Signale waren vierkantige 10---12 Fuss hohe Pyramiden . . . Sehr weit und deutlich waren diese Signale sichtbar.«

Am 13. Juni 1813 kündigt \textsc{Lindenau} seinen Besuch an: »Ich denke dann meine Wanderung zu Fuss und über den Meissner zu machen und mich da zugleich mit nach Dreieckspunkten umzuschauen.«

Die Verbindungstriangulation kam nicht zu Stande, indessen scheint \textsc{Gauss} aus diesem Anlass im Laufe des Jahres 1814 begonnen zu haben, sich mit der rechnerischen Behandlung der Messungen zu beschäftigen. Am 24. November 1814 nimmt \textsc{Lindenau} auf eine einschlägige Äusserung von ihm Bezug: »Zu Ihrer Bemerkung über das Irrige, die Koordinaten aus terrestrischen Messungen herzuleiten\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Gauss} dürfte sich ähnlich wie an der oben angeführten Stelle aus dem Briefe an \textsc{Olbers} auch \textsc{Lindenau} gegenüber geäussert haben.}\endgroup, so wie dies früher geschah, erlaube ich mir eine Einwendung. Dass das Verfahren, wie es z.\,B. \textsc{Soldner}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Monatliche Correspondenz, Band XI, Seite 1. Über die kürzeste Linie auf dem Sphäroide, und insbesondere S. 11: Perpendiculaire à la méridienne, und Methoden, vermittelst derselben die geographischen Längen und Breiten aus einem Triangelnetze zu berechnen und Seite 17: Nähere Bestimmung der Methode, aus Perpendikel und Abstand die Länge und Breite zu finden. [Im Register zu \textsc{Zachs} Mon. Corr. fehlt dieser Aufsatz unter \textsc{Soldner}.]}\endgroup{} in der Mon. Corr. vorgeschlagen und wie es \textsc{Zach} und andere in Anwendung gebracht haben, irrig ist, darüber bin ich ganz einverstanden\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textsc{Soldner} vernachlässigt bei seiner Theorie der kürzesten Linie das Quadrat von
\[
\varepsilon=\frac{a^2-b^2}{a^2+b^2}=\omega+\frac{\omega^2}{2}-\frac{\omega^4}{4}-\frac{\omega^5}{4}\cdots
\]}\endgroup. Allein wenn die Koordinaten so berechnet werden,
\clearpage\SourceLeaf{52}\HistoricalHead{45}{R}{DAS ERSTE JAHRZEHNT IN GÖTTINGEN: 1807—1816.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{(wenn wir mit \textsc{Gauss} die Abplattung mit \(\omega\) bezeichnen), also auch das Quadrat der Abplattung. Er erhält in etwas andrer Form damit aus der gegebenen Breite, Länge und dem Azimut im Anfangspunkte dieselben Ausdrücke für den Längenunterschied des Endpunktes und die lineare Länge der geodätischen Linie wie \textsc{Euler} (Mémoires de l'Académie de Berlin 1753, S. 258) und fügt noch die Breite des Endpunktes durch Umkehrung der durch Integration der Differentialgleichung der geodätischen Linie erhaltenen Reihe hinzu, die \textsc{Euler} aus Unkenntnis des \textsc{Lagrange}schen Satzes noch nicht anwenden konnte. Bei der dann folgenden Anwendung auf die Berechnung der Breite und Länge aus Perpendikel und Abstand werden die letzteren durch Projektion der Dreiecksseiten wie in der Ebene abgeleitet und darauf die gefundenen Ausdrücke durch Einsetzung des Azimutes \(=90^0\) am Fusspunkt des Perpendikels angewendet. \textsc{Zach} hat »\textit{Über die Vortrefflichkeit der k.\,k. österreichischen und der k. bayerischen Landesvermessung und ihre genaue Übereinstimmung}« (M.\,C. Bd. XXVIII, S. 135) Untersuchungen angestellt. Er scheint nur die \textsc{Soldner}schen Resultate, aber nicht seine Formeln unmittelbar benutzt zu haben, sondern behandelt dieselbe Aufgabe (M.\,C. Bd. XXVIII, S. 135) auf Grund der Methode von \textsc{Buzengeiger} (M.\,C. Bd. XXV, S. 478) und vergleicht sie mit der von \textsc{Oriani} (M.\,C. Bd. XI, S. 557).}\endgroup
\noindent wie es \textsc{Puissant} (\textit{Géodésie}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Diese Angabe bezieht sich auf die erste Auflage von L. \textsc{Puissant}, \textit{Traité de Géodésie,} Paris 1805.}\endgroup, p. 122) tut, oder wenn die gemessenen Dreiecksstücke auf Chorden und Chorden-Winkel reduziert werden, oder wenn das berücksichtigt wird, was \textsc{Legendre} (Mémoires de l'institut 1806) darüber gesagt, so scheint es mir, als werde man die Abstände vom Meridian und Perpendikel richtig erhalten. Sehr neugierig bin ich auf Ihre neue zu diesem Behuf entwickelte Methode und auf die Art, wie Sie dadurch Kontrollen für überzählige Winkel erhalten\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Man könnte etwa an die Notizen [1] und [2] in Werke IX, S. 245—249 denken; jedenfalls sind es wohl Seitenbedingungsgleichungen, auf die von \textsc{Gauss} angespielt war.}\endgroup. Die aus \textsc{Zachs} Messungen sich ergebenden Differenzen sind arg und ich kann Ihre Vermutung, dass Mangel an Genauigkeit im Zentrieren die Ursache davon sei, aus eigener Erfahrung bestätigen. . . Beiläufig bemerke ich, dass die von Ihnen selbst als die einzig gut anerkannte Methode für Bestimmung von Längen und Breiten aus geodätischen Messungen von \textsc{Delambre} ist.«

Hierauf scheint \textsc{Gauss} mit einigen Widerlegungen geantwortet zu haben, denn \textsc{Lindenau} kommt am 6. Dezember 1814 darauf zurück: »\textsc{Puissants} angezogene Stelle spricht nicht von \textsc{Delambres} Methode, sondern gibt eine Art an, die Koordinaten zu berechnen, die mir strenge Resultate zu gewähren scheint. Resultate von Landesvermessungen, wo Koordinaten berechnet wurden, kommen in der Mon. Corr. mehrere vor. In diesem Augenblicke fallen mir nur zwei: die österreichische und die \textsc{Bohnenberger}sche ein«\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Vergleiche: \textsc{Bohnenberger} »\textit{Berechnung der Länge und Breite der trigonometrischen Vermessungen}«}\endgroup.
\clearpage\SourceLeaf{53}\HistoricalHead{46}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent und „\textit{trigonometrische Vermessung in Süddeutschland}«, insbesondere: \textsc{Zach}. Monatliche Correspondenz, Band VII, Seite 43, 354, 384, 520 und »\textit{trigonometrische Vermessung von Österreich}«, besonders Band VIII, S. 18 und Band XXVIII, S. 135 in derselben Zeitschrift.\par
\indent Band XXVIII, S. 141 gibt der Herausgeber in dem S. 44, Fussnote 3 genannten Aufsatze eine Übersicht über das Verfahren: »Man pflegt ein trigonometrisches Netz gemeiniglich auf den Meridian eines Ortes zu beziehen. Erstens, um bei einer Länder-Aufnahme und Karten-Entwurf alle Stationen und Dreieckspunkte unabhängig von einander auf das Papier bringen zu können. Dies geschieht, indem man die Abszissen und Ordinaten dieser Punkte von einem angenommenen Meridian und dessen Perpendikel berechnet und so diese Punkte viel bequemer und genauer, senkrecht von diesen beiden Linien nach einem Massstab auf die Papier-Sektionen bringt, als wenn man die nach verschiedenen Winkeln geneigten Dreiecks-Seiten selbst auftrüge. Hierzu wird gerade keine Meridian-Linie unbedingt erfordert, jede willkürliche Linie und ihre Senkrechte würden dieselben Dienste leisten\SourceUncertain{,}{.} sobald man nur einen Winkel kennt oder voraussetzt, den eine Seite des Dreiecksnetzes mit dieser willkürlichen Linie macht. Allein man will bei geographischen und topographischen Karten nicht nur allein die richtige respektive Lage aller Ortschaften . . . haben, sondern man fordert, dass diese Karten auch genau nach den vier Weltgegenden orientiert sein sollen . . ., man will die geographische Länge und Breite aller Punkte kennen, dazu wird eine richtige und genaue Orientierung des ganzen Dreiecks-Netzes nach dem wahren Meridian erfordert. Man bewirkt dieses durch die Beobachtung des Azimuts einer Dreiecks-Seite, das heisst, man bestimmt den Winkel, den eine dieser Seiten mit dem Meridian eines Ortes macht, und wenn man diesen hat, so hat man auch die Richtungswinkel mit dem Meridian aller übrigen zusammenhängenden Seiten eines Dreiecksnetzes. Damit berechnet man die Abszissen und Ordinaten, das ist die senkrechten Abstände vom Perpendikel und vom Meridian aller Punkte, und daraus ferner ihre Längen- und Breitenunterschiede mit dem Hauptorte, durch welchen man, so zu sagen, den ersten Meridian gelegt hat.\par
\indent Um sich zu überzeugen, dass ein Dreiecksnetz am äussersten Ende der Messung keine falsche Richtung gegen den Meridian genommen hat, so pflegt man an den beiden äussersten Enden einer langen Dreiecksreihe den Richtungswinkel einer Seite mit dem Meridian zu bestimmen. Ist der durch die Dreieckswinkel und vom ersten Richtungswinkel abgeleitete letzte Richtungswinkel dem unmittelbar astronomisch beobachteten gleich, so ist dies eine Probe, dass das Netz keine Schwenkung gelitten hat. Allein diese Probe prüft keineswegs des Geodäten Arbeit, sondern blos die des Astronomen, uud beweist nur, dass dieser in seinen Beobachtungen der beiden Richtungswinkel nicht gefehlt hat«.}\endgroup
Auf eine freie Seite dieses Briefes hat \SourceUncertain{\textsc{Gauss}}{\textsc{Gaüss}} eine kleine Berechnung geschrieben, der er als Überschrift vorsetzte: »Beweis dass \SourceUncertain{\textsc{Puissant}}{\textsc{Püissant}} nichts taugt«.

Dieser Brief zeigt, dass \textsc{Gauss} am Ende des Jahres 1814 sich mit der Darstellung der Dreieckspunkte durch Koordinaten beschäftigte. Der Hinweis \textsc{Lindenaus} auf Landesvermessungen, für die Kooordinaten berechnet waren, klingt wie eine Antwort auf eine sich darauf beziehende Anfrage von \textsc{Gauss}, der literarischen Nachforschungen abgeneigt war\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup) und daher öfter seine Freunde um
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{G.-\textsc{Sch}. Nr. 624: »Belesenheit und Nachsuchen ist nicht meine Stärke. Vielleicht können Sie aber etwas auffinden«. --- G.-\textsc{Sch}. Nr. 701: »Ich müsste, wenn meine Mitteilungen Autoritätsrang haben sollten, erst selbst literarische Recherchen machen, wozu es mir an Zeit --- ich gestehe auch an Neigung fehlt, da derartige Forschungen nicht gerade mein Geschmack sind«.}\endgroup
\clearpage\SourceLeaf{54}\HistoricalHead{47}{R}{DAS ERSTE JAHRZEHNT IN GÖTTINGEN: 1807---1816.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent Mitteilung solcher Angaben bat. Er wollte sich vielleicht überzeugen, ob andre in ähnlicher Weise wie er sich die Sache zurechtgelegt hätten, was dann darauf hindeuten würde, dass er bereits diejenigen Koordinaten, die er in dem Briefe an \textsc{Olbers} als Zwischenglied zwischen Dreiecksmessungen und den geographischen Koordinaten erwähnt (vergl. Seite 42), ins Auge gefasst hatte.

Seine eigene Aufzeichnung auf dem Briefe von \textsc{Lindenau} verbessert das Verfahren von \textsc{Puissant}, der die Rechnung wie in der Ebene führte, durch Berücksichtigung der sphärischen Exzesse und kennzeichnet es zugleich als eine Koordinatendarstellung in Bezug auf den Meridian und das dazu senkrechte Perpendikel im Anfangspunkte. Dass diese Art der Berechnung »nichts taugt«, liegt wesentlich daran, dass für die grossen dabei vorkommenden Dreiecke die einfache Berechnung der Exzesse nicht ausreicht. Dem gegenüber stellt \textsc{Gauss} die Berechnung rechtwinklicher sphärischer Koordinaten durch Reihenentwicklung als Muster auf. Er gelangt dabei, teilweise sogar genau, zu denselben Ergebnissen, die \textsc{Soldner} einige Jahre früher\footnotemark\ gefunden hatte. Diese Untersuchungen \textsc{Soldners} konnten ihm aber nicht bekannt sein\SourceUncertain{,}{;} da sie viel später veröffentlicht worden sind und erst durch die Verwendung bei der Bayerischen Landesvermessung Anerkennung und eine grosse praktische Bedeutung erlangt haben\footnotemark. Auch ist bei denjenigen Formeln, die bei \textsc{Gauss}
\addtocounter{footnote}{-1}\footnotetext{\textsc{Soldner} übergab der Kgl. Steuervermessungskommission am 5. Mai 1810 im Manuskript eine Abhandlung: »\textit{Über die Berechnung eines geodätischen Dreiecksnetzes und die Ermittlung der sphärischen Koordinaten der Dreieckspunkte}«, welche diese Behörde als ein nicht für die Öffentlichkeit bestimmtes Aktenstück behandelte, und die erst auf Veranlassung von \textsc{v. Bauernfeind} zum ersten Male in dem 1873 erschienenen Werke: »\textit{Die bayerische Landesvermessung}« abgedruckt wurde, vergl. F. J. \textsc{Müller}, \textit{Studien zur Geschichte der theoretischen Geodäsie.} Augsburg 1918, Seite 26. An dieser Stelle ist noch auf \textsc{Bauernfeind}: \textit{J. G. v. Soldner,} Seite 21, verwiesen.\par\indent Die Abhandlung von \textsc{Soldner} ist auch in \textsc{Ostwalds} Klassikern der exakten Wissenschaften Nr. 184, herausgegeben von J. \textsc{Frischauf}, Leipzig 1911 erschienen. Dort ist noch S. 61 angegeben: In Bayern hatte der Kurfürst \textsc{Maximilian Joseph} bereits 1801 ein topographisches Bureau errichtet, das von einer »Steuervermessungskommission« besorgt wurde; dieses wurde mit einer zweiten Behörde »Steuerrektifikationskommission« 1804 zu einer Behörde »Unmittelbare Königliche Steuerkatasterkommission« vereinigt, dessen Vorstand \textsc{Joseph v. Utzscheider} für die topographischen Arbeiten \textsc{Ulrich Schiegg} und 1808 \textsc{Soldner} berief.}\stepcounter{footnote}\footnotetext{Eine Besprechung von \textsc{Soldners} Theorie findet sich in einem Aufsatze: \textit{Geschichtliche Nachrichten über die ältere Topographie und die neueren Institute für die Landesvermessung in Bayern} von J.N. \textsc{Aulitscheck} in den Militärischen Mitteilungen, herausgegeben von J. v. \textsc{Xylander} und L. \textsc{Kretschmer}. 1829. Vergl. F. J. \textsc{Müller}, \textit{Johann Georg von Soldner, der Geodät.} Dissertation. München 1914. Seite 78. Vergl. ferner E. \textsc{v. Hammer}, \textit{Die Berechnungen der trigonometrischen Vermessungen mit Rücksicht auf die}}
\clearpage\SourceLeaf{55}\HistoricalHead{48}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent und \textsc{Soldner} nicht übereinstimmen, die Gestalt, die ihnen \textsc{Soldner} gegeben hat, vorteilhafter, so dass man auch hieraus entnehmen kann, dass \textsc{Gauss} ganz selbständig dazu gelangt ist. \textsc{Gauss} hätte wahrscheinlich nicht \textsc{Olbers} gegenüber (in dem Briefe vom 13. Januar 1821) den Ausspruch getan: »Ich habe mir seit Jahren eine eigene Methode entworfen, wie solche Messungen (Dreiecksmessungen I. Ordnung) am zweckmässigsten behandelt werden können; denn alles, was ich darüber gelesen habe, finde ich herzlich wertlos«, wenn er \textsc{Soldners} Arbeiten gekannt hätte.

Nebenbei ist bei der kleinen Rechnung erwähnenswert, dass der von \textsc{Gauss} verwendete Erdradius der Radius des Äquators ist. Wir wissen leider nicht, wie er auf die naheliegende und berechtigte Frage \textsc{Lindenaus}, für welche Breite das Beispiel gerechnet sei, geantwortet hat. Man wird aber den Schluss ziehen dürfen, dass \textsc{Gauss} den mittleren Krümmungsradius für eine bestimmte Breite deshalb nicht verwendet hat, weil ihm damals noch der Begriff des Krümmungsmasses einer Fläche fehlte\textsuperscript{1}).

Endlich sei noch darauf hingewiesen, dass die Werte des Erdradius, die \textsc{Gauss} bei seinen Rechnungen verwendet hat, einen Anhalt für die Zeit geben können, in der sie enstanden sind. In manchen Fällen erhält man eine Bestätigung für diese Zeitfeststellung durch die Werte der benutzten geographischen Breite von Göttingen, für die ebenfalls immer neue verbesserte Werte eingeführt wurden\textsuperscript{2}).

\par\vspace{1ex}\noindent\rule{.25\textwidth}{.4pt}\par
{\footnotesize
\noindent\textit{sphäroidische Gestalt der Erde} von J. G. F. \textsc{Bohnenberger}. Stuttgart 1885. Einleitung, F. J. \textsc{Müller}, \textit{Studien} usw., Seite 32.

\textsc{Frischauf} sagt a. a. O., Seite 63: Bedeutend war die Anregung, die durch die Landesaufnahme von Bayern an die Nachbarstaaten ausging. Württemberg, Baden, Hessen wurden fast genau nach \textsc{Soldners} Muster aufgenommen. Ihm und seinen hervorragenden Nachfolgern ist der hohe Stand des Vermessungswesens in Bayern zu danken. Die wenigen Stellen, wo allgemein Bekanntes des Zusammenhanges wegen mitgeteilt wird, abgerechnet, geht \textsc{Soldner} seine eigenen Wege. Originalität, Gründlichkeit und überaus klare Darstellung zeichnen die \ldots\ Abhandlung aus.

1) Siehe P. \textsc{Stäckel}, \textit{Gauss als Geometer}. W. X2, Abh. 4, Seite 96, 103.

2) Wir geben hier eine Zusammenstellung der von \textsc{Gauss} für die Dimensionen der Erde und für die Polhöhe von Göttingen verwendeten Zahlenwerte.

Zuerst benutzte \textsc{Gauss} den Abplattungswert 1\,:\,310.

Für diesen Wert erklärte sich Freiherr v. \textsc{Zach} (Bibl. Britannique Août 1810; Mon. Corr. XXIII, S. 254/255, vergl. S. 156). Derselben Abplattung bediente sich v. \textsc{Müffling} bei allen Formeln und Hülfstafeln für die topographischen Arbeiten des Preussischen Generalstabs (Instruktion für die topographischen Arbeiten des Kgl. Preuss. Generalstabs vom 15. Januar 1821) und bei der Längengradmessung zwischen
\par}
\clearpage\SourceLeaf{56}\HistoricalHead{49}{R}{DAS ERSTE JAHRZEHNT IN GÖTTINGEN: 1807—1816.}\HistoricalFoot{XI\,2 Abh.\ 1.}{7}
Am 6. Februar 1816 erinnert \textsc{Lindenau} von neuem an den Triangulierungsplan: »Im Laufe dieses Jahres müssen wir doch auch ernstlich an die trigonometrische Verbindung unserer Sternwarten denken und solche bewerk-

\noindent\rule{.25\linewidth}{.4pt}

{\footnotesize\noindent Dünkirchen und dem Seeberg bei Gotha (1826, Seite 19\,ff.), aus der er aber folgerte, dass sie zu gross sei und nur 1\,:\,315,2 betrage (Seite 20/21 und Astr. Nachr., Band 2, Nr. 27, Seite 37). Für den Äquatorradius nahm v. \textsc{Müffling} bei den topographischen Arbeiten 1\,693\,183,15 Pr. Ruthen an, welchem Wert \(\log a=\) 6,8046121 in Metern entsprechen würde.

\textsc{Gauss} berechnete dagegen mit der Abplattung 1\,:\,310, unter Annahme des Meridian-Quadranten \(Q=10\,000\,000\) m \(\log a=6{,}8045809\) (Werke IX, Seite 68, 119). Denselben Wert hat er bei der Rechnung auf dem oben (Seite 46) erwähnten Briefe von \textsc{Lindenau} vom 6. Dezember 1814 verwendet. Mit dem Verwandlungslogarithmus 9,7101800 (genauer ist er 9,71018007) erhält er daraus \(\log a=6{,}5147609\) (Werke IX, S. 118).

Im Jahre 1819 erschien die \textit{Dissertatio de forma et magnitudine telluris} von \textsc{Walbeck} (Werke IX, S. 71, Zeitschrift für Vermessungswesen 1893, S. 426—434), nach der die Abplattung 1\,:\,302,78, die Länge des Meridian-Quadranten 5\,130\,878,22 Toisen ist. \textsc{Gauss} nimmt \(Q=5130878{,}3\) Toisen an (Werke IX, S. 69). Spätestens im August 1820 (wo \textsc{Walbeck} sich 8 Tage in Göttingen aufhielt) wird \textsc{Gauss} die Abhandlung von \textsc{Walbeck} kennen gelernt haben. Beim Beginn der Gradmessungsarbeiten hat er dann die Zahlen benutzt (G.-O. Nr. 448)
\[
a=3\,271\,821\qquad b=3\,261\,011\qquad \omega=1:302{,}68,
\]
\noindent wobei er infolge eines Schreibfehlers 302,68 an Stelle von 302,78 verwendete und bis 1824 beibehielt.

Für \(Q=5130878{,}3\) Toisen erhielt er \(\log a\) (in Toisen) \(=6{,}5147893106\) und für \(Q=10\,000\,000\) m \(\log a=6{,}8045978348\) (Werke IX, S. 69). Mit der Abplattung 1\,:\,302,68 sind die Rechnungen und Tabellen in Werke IX, S. 83, 87, 114, 125, 126, 149, 160—162, 172, 173 ausgeführt, sodass ihre Entstehungszeit vor 1824 anzunehmen ist.

Von 1824 an benutzte \textsc{Gauss} (G.-O. Nr. 523) die Abplattung 1\,:\,302,78. Für \(Q=10\,000\,000\) berechnete er \(\log a=6{,}804597596978\). Werke 1X, S. 69. Dieser Abplattungswert, bezw. der genauere 1\,:\,302,7827, ist in Werke IX verwendet: S. 82, 139, 182, 184, 192, vergl. 197 (vergl. auch Werke X\,1, S. 230).

Auf Veranlassung von \textsc{Gauss} berechnete Dr. \textsc{Schmidt} (vergl. Astronomische Nachrichten Bd. 7, und J. C. \textsc{Eduard Schmidt}, Lehrbuch der mathematischen und physischen Geographie. Teil I. Göttingen 1829) neue Elemente und erhielt die Abplattung 1\,:\,298,39 und den Meridiangrad 57010,35 Toisen. Nach einer neuen Rechnung erhielt \textsc{Schmidt} die Abplattung 1\,:\,297,732 und 57008,551 Toisen für den Meridiangrad (G.-\textsc{Sch}. Nr. 362,378); diese Werte legte \textsc{Gauss} seinen neuen Hilfstafeln zu Grunde (Werke IX, S. 213). Die Länge des Meters ist darnach 443,29849 Linien (Werke IX, S. 207). Diese Werte sind ungefähr 1830 in Gebrauch genommen. (Im Koordinatenverzeichnis hatte \textsc{Gauss} nach einem Briefe von Dezember 1827 (Werke IX, S. 281) an \textsc{Schumacher} als Einheit 443,307885 Par. Linien angewendet, was dem früheren Werte von \textsc{Schmidt}s Meridiangrad entsprechen würde.)

In den »\textit{Untersuchungen über Gegenstände der höheren Geodäsie}« verwendete \textsc{Gauss} die von \textsc{Bessel} 1841 abgeleiteten Erddimensionen (Astronom. Nachr., Band 19, Nr. 438, Seite 116): \(\log a=6{,}5148235337\) (in Toisen), \(\log\cos\varphi=\log\sqrt{1-e^2}=9{,}9985458202\) (die Abplattung ist nach \textsc{Bessel} a.\,a.\,O. 1\,:\,299,1528). Wird \(a\) blos von der Abplattung abhängig angesehen, d.\,h. \(Q=10\,000\,000\) m gesetzt, so findet \textsc{Gauss} \(\log a=6{,}8046062999\) und \(a=6376851{,}447\) (Werke IV, S. 330).\par}
\clearpage\SourceLeaf{57}\HistoricalHead{50}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent stelligen.« In dem Briefe an \textsc{Schumacher} (S. 41) hatte \textsc{Gauss} erwähnt, dass er mit \textsc{Lindenau} über eine Preisfrage konferiert hatte, die in der neuen Zeitschrift bekannt gegeben werden sollte. Hierauf antwortet \textsc{Lindenau} in einem (nicht datierten) Briefe: »Ihre Aufgabe über allgemeine Theorie der Projektionen spricht mich sehr an und mein Wunsch entscheidet für diese; nur frage ich an, ob Sie meinen, dass man die ganzen (von \textsc{Cotta} ausgesetzten) 100 Dukaten darauf setze oder nur 50 und die andern auf zwei der besten

\par\medskip\noindent\rule{.25\textwidth}{.4pt}\par\smallskip
{\small
\indent Gelegentlich erwähnt, aber nicht verwendet wird noch die Abplattung nach Sabine 1\,:\,289 (Werke IX, S. 378).

Ebenso wie die Zahlenwerte der Erddimensionen kommen diejenigen der Polhöhe von Göttingen in Betracht, die sich bis 1816 auf die alte Sternwarte, von 1817 ab auf die neue Sternwarte beziehen. Da es sich hier nur um Feststellung der Entstehungszeit von Rechnungen und Rechnungsbeispielen handelt, erübrigt sich ein Eingehen auf die Gründe der Verschiedenheit der Polhöhenwerte und es wird auf die Abhandlung von M. \textsc{Brendel} \textit{über die astronomischen Arbeiten} (Werke XI\,2) verwiesen.

Die erste Angabe scheint \(51^0\,31'\,55\overset{\prime\prime}{,}61\) in dem Briefe vom 8. April 1813 an \textsc{Olbers} zu sein (G.-O. Nr. 266).

In dem Briefe vom 13. Dezember 1814 wird die Länge \(30^0\,23'\), die Breite \(51^0\,31'\,55''\) (G.-\textsc{Sch}. Nr. 64) angegeben. In Briefen an \textsc{Olbers} aus demselben Jahre werden als Ergebnisse aus Beobachtungen von Südsternen \(52\overset{\prime\prime}{,}5\), aus Polarsternbeobachtungen \(55\overset{\prime\prime}{,}5\), aus Sonnenbeobachtungen im Sommer \(49''\), im Winter \(51''\) erwähnt (G.-O. Nr. 278). Im Dezember 1814 gaben die Polarsternbeobachtungen \(51^0\,31'\,55\overset{\prime\prime}{,}44\) (G.-O. Nr. 287, vergl. G.-\textsc{Sch}. Nr. 64). Im Januar 1815 wird \(55\overset{\prime\prime}{,}31\) aus Polarsternbeobachtungen, \(50\overset{\prime\prime}{,}47\) aus Sonnenbeobachtungen angegeben (G.-O. Nr. 289). Auf den Polarsternergebnissen scheint die Angabe in dem Schreiben an \textsc{Schumacher} zu beruhen.

Im Jahre 1817 wird \(51^0\,31'\,49\overset{\prime\prime}{,}3\) in einem Briefe an \textsc{Olbers} (G.-O. Nr. 335) angeführt mit der Bemerkung: Ebenso viel gibt die Übertragung von der alten Sternwarte. In den folgenden Jahren sind folgende Werte angegeben:

\par\smallskip
\noindent\begin{tabular}{@{}l@{\quad}l@{\qquad}r@{\enspace}p{.56\textwidth}@{}}
1820 & Febr. & \(51^0\,31'\,50''\) & (G.-\textsc{Sch}. Nr. 98).\\
\begin{tabular}{@{}l@{}}1820\\1822/3\end{tabular} & \begin{tabular}{@{}l@{}}Okt. 4.\\ \strut\end{tabular} & \begin{tabular}{@{}r@{}}48,7\\48,7\end{tabular} & \(\left.\begin{tabular}{@{}l@{}}(G.-O. Nr. 394)\\(G.-O. Nr. 523)\end{tabular}\right\}\) (G.-B. 143).\\
1824 & Febr. & 46,84 & (G.-O. Nr. 491).\\
 & & \begin{tabular}{@{}r@{}}47,92\\48,03\end{tabular} & 48,0 aus Zirkumpolarsternen im Jahre 1820 (G.-O. Nr. 493).\\
 & & 47,92 & stimmt mit der Zahl für den Platz des Zenitsektors im »Breitenunterschied« überein.\\
1824 & Mai & 51\enspace31\enspace47,638 & (G.-O. Nr. 502).\\
 & & 48,00 & (G.-O. Nr. 523).\\
 & & 48,10 & (G.-\textsc{Sch}. 215).\\
1828 & Juli & 51\enspace31\enspace47,85 & wurde aus den Beobachtungen zur Bestimmung des Breitenunterschiedes, die 1827 ausgeführt waren, als Polhöhe des \textsc{Reichenbach}schen Meridiankreises erhalten.\\
\end{tabular}
\par}
\clearpage\SourceLeaf{58}\HistoricalHead{51}{R}{DAS ERSTE JAHRZEHNT IN GÖTTINGEN: 1807---1816.}\HistoricalFoot{}{7*}
\tolerance=9999\emergencystretch=6em
\noindent Abhandlungen, die über Kometen und Mondtheorie eingingen, bestimmte. In den Mémoires de l'Institut kommt nichts hierher gehöriges vor, allein ob nicht vielleicht \textsc{Monge} den Gegenstand in dem Journal de l'école polytechnique abgehandelt haben könnte, dies lasse ich unentschieden, da ich diese Sammlung nicht vollständig besitze. Eine Abhandlung von \textsc{Euler} über einen verwandten Gegenstand erinnere ich mich früherhin einmal gelesen zu haben.«

Nachdem an einigen Stellen des Briefwechsels von der Reise\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup), die \textsc{Gauss} wegen Bestellung von Instrumenten nach München und Benediktbeuern unternehmen wollte und an der nach \textsc{Gauss} Wunsch \textsc{Lindenau} teilnehmen sollte, die Rede war, kommt \textsc{Lindenau} am 31. Mai 1816 wieder auf die Triangulation zurück: »Käme unsre längst projektierte Verbindung noch im Laufe dieses Sommers oder Herbsts zu Stande, so könnten wir einander wohl noch einmal auf einer Bergkuppe treffen. Ich habe Herrn \textsc{von Studtnitz}, der jetzt eine Reise ins Hessische macht, aufgegeben, behufige Dreieckspunkte für uns ausfindig zu machen.«\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Vergleiche Seite 39, Anmerkung 4.}\endgroup

Am 18. Juni 1816 teilt \textsc{Lindenau} bezüglich des Themas der Preisfrage mit: »\textsc{Burckhardt}, an den ich vor einiger Zeit geschrieben und befragt hatte, ob wohl Ihre mir mitgeteilte Aufgabe über Projektionen schon irgend in Paris behandelt worden sei, schreibt mir, dass dies im wesentlichen im Journal polytechnique von \textsc{Monge} und \textsc{Poinsot} geschehen. Ist dies nun wirklich der Fall, so hätte ich dann wohl Lust, für die Preisfrage die Sonnenparallaxe und den Kometen von 1680 mit Berücksichtigung der Störungen zu wählen.«

Diese, wie bereits (Seite 41) bemerkt, irrige Bemerkung \textsc{Burckhardts} veranlasste \textsc{Gauss} wohl zu einer Rückfrage, auf die \textsc{Lindenau} am 28. Juni 1816 antwortete: »\textsc{Burckhardts} Brief enthält kein ganz genaues Zitat, indem es nur heisst, die Arbeiten stünden im Journal polytechnique; leider existiert dies in Gotha nicht, so dass ich mich noch nicht näher von der Sache unterrichten konnte.«

Nachdem \textsc{Gauss} den Brief von \textsc{Schumacher} mitgeteilt hatte, erwiderte \textsc{Lindenau} am 6. Juli 1816: »Das wesentliche in \textsc{Schumachers} Briefe ist für mich die darinnen angekündigte Gradmessung, von der ich günstige Resultate wünsche und hoffe. Hinsichtlich meiner Teilnahme daran werde ich sehr
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{59}\HistoricalHead{52}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent laxif oder richtiger verneinend antworten, denn, im Vertrauen gesagt, finde ich, dass es eine etwas sonderbare Zumutung ist, eine Reise von circa 200 Meilen auf eigene Kosten zu machen, um eine Rakete platzen zu sehen. Daran aber, dass ich in meiner Antwort an \textsc{Schumacher} den Nutzen einer solchen Expedition auf das beste lobe und preise, will ich es nicht fehlen lassen. Auch spreche ich da ganz meiner Überzeugung gemäss, indem es mir sehr wünschenswert erscheint, dass eine anderweite nordische Gradmessung befriedigender als seither über die Differenzen von \textsc{Maupertuis} und \textsc{Svanberg} entscheiden möge.«

Am 17. Juli 1816 folgte ein anderer Brief aus Seeberg, in dem es heisst: »\textsc{Schumacher} habe ich nun geantwortet: ich wünsche auf das lebhafteste, dass seine Operation, die für Topographie und höhere Geodäsie von grosser Wichtigkeit werden kann, zu Stande kommen möge, und ich glaube, dass \textsc{Schumacher} die Sorgfalt und Emsigkeit besitzt, um eine solche Unternehmung mit Erfolg auszuführen. Sehr interessant wäre, wenn Sie die Hannöverschen Dreiecke mit den \textsc{Schumacher}schen in Verbindung bringen und dadurch die Länge und Breitendifferenz von Göttingen-Copenhagen trigonometrisch bestimmen könnten. Sobald das Wetter schön wird, werde ich auf den Schneekopf gehen, um Jena-Seeberg zu verbinden. Die Signale sind gesetzt und vier Dreiecke werden zu dieser Verbindung hinreichen. Könnten wir doch nur auch einmal unsre Verbindung zu Stande bringen.«

Sodann sei eine Äusserung \textsc{Lindenaus} vom 7. September 1816 erwähnt: »Ich habe jetzt jemanden mit der Gegend von hier nach Göttingen bekannten ausgeschickt, um uns Dreieckspunkte auszusuchen; wären diese erhalten, und das Wetter dann noch günstig, so hätte ich gar nicht übel Lust, noch im Laufe dieses Herbstes eine kleine Exkursion deshalb zu machen. Mit \textsc{Nicolai} versuche ich jetzt die Methode der Längenbestimmungen durch Mondkulminationen .\ .\ .; wenn Sie die Sternwarte bewohnen, wollen wir diesen Versuch für unsere Längendifferenz doch auch machen.«

Endlich schreibt \textsc{Lindenaü} am 27. September 1816: »Unsere doch sicher im nächsten Sommer auszuführende trigonometrische Verbindung wird wenig Schwierigkeiten haben: 1. Dreieck: Seeberg-Inselsberg-Struth. 2. Dreieck: Inselsberg-Struth-Meissner. 3. Dreieck: Struth-Meissner-Gleichen. Von Meissner und Gleichen sieht man ja wohl den Göttinger Turm und so wäre die Ver-
\clearpage\SourceLeaf{60}\HistoricalHead{53}{R}{DAS ERSTE JAHRZEHNT IN GÖTTINGEN: 1807---1816.}
\noindent bindung gemacht. Unsere Längendifferenz würde sich vielleicht sogleich durch die auf der Struth zu gebenden Pulver-Signale bestimmen lassen.«

\textsc{Lindenau} hat, wie aus seinen Briefen hervorgeht, das Interesse von \textsc{Gauss} für Triangulationen wach zu halten verstanden. Nicht weniger mögen die gegenseitigen Besuche beiden Männern Gelegenheit gegeben haben, geodätische Fragen zu besprechen. Von dem Aufenthalt auf dem Seeberge im Herbst 1812 wissen wir, wie bereits erwähnt, dass solche Themata zur Sprache kamen, und die 1813 erschienene Arbeit von \textsc{Gauss} über die Theorie der Anziehung homogener Ellipsoide war eine Frucht dieses Besuches. Leider erwähnt \textsc{Encke}, der zwei Jahre später \textsc{Gauss} am 25. September 1814 nach Seeberg begleitete, nichts von dem Inhalt der damals zwischen \textsc{Gauss} und \textsc{Lindenau} geführten Gespräche, die er mit dem grössten Interesse verfolgte. Die Fülle der Gedanken, die \textsc{Gauss} in dem zweiten Jahrzehnt hervorbrachte, ist nur vergleichbar derjenigen in seiner Jugendzeit, etwa dem letzten Jahrzehnt des vorangegangenen Jahrhunderts. Dieses gewaltige Wehen seines Geistes offenbarte sich damals dem jungen \textsc{Encke}, der seinen Eindruck in Worte kleidet, die sonst wohl nur einem Dichter oder Künstler gegenüber angebracht erscheinen: er sei von den herrlichen Ansichten, die \textsc{Gauss} Abends nach Tische aufstellte, wie berauscht gewesen.

\textbf{23. Abbildungsaufgabe.} Von den Gedankengängen, die \textsc{Gauss} damals im Hinblick auf die Geodäsie und in engem Zusammenhang damit auf die Flächentheorie beschäftigten, ist vieles erst später und manches erst nach 30 Jahren in die Erscheinung getreten. Nur wenige Anhaltspunkte für die Zeit der Entstehung der einzelnen Gedanken lassen sich finden. In der \textit{Theoria attractionis} kommen hierfür zwei Stellen in Betracht. Wenn im Artikel 6 um den angezogenen Punkt eine Kugel mit dem Einheitsradius beschrieben wird und durch einen Strahlenkegel kleine Flächenstücke auf ihr und der Fläche ausgeschnitten, auf einander projiziert und über die Fläche integriert werden, so liegt es nicht fern, damit die Notiz 2 (Werke VIII, S. 367) zu vergleichen, in der das Element der Oberfläche eines Ellipsoids durch das entsprechende auf der Himmelskugel ausgedrückt wird. Die an derselben Stelle und wohl nahezu gleichzeitig entstandene Bemerkung [1] (Werke VIII, S. 367), bei der ein Flächenelement und ein Kugelflächenelement in der Weise mit einander korrespondieren, dass der Kugelradius und die Flächennormale in den
\clearpage\SourceLeaf{61}\HistoricalHead{54}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent entsprechenden Punkten einander parallel sind, enthält zum ersten Male das Krümmungsmass, das aber noch nicht als solches bezeichnet wird. (Vergleiche P. \textsc{Stäckel}, \textit{Gauss als Geometer}, Werke X\,2, Abh. 4, S. 86).

Den mittleren Krümmungsradius scheint \textsc{Gauss} damals auch noch nicht gekannt zu haben. Es wäre denkbar, dass \textsc{Lindenaus} Frage (vergl. Seite 48) für welche Breite die von \textsc{Gauss} angestellte Rechnung gelte, ihn zu diesem Begriff hingeführt hätte; jedoch ist es wahrscheinlicher, dass er hierzu erst nach der Veröffentlichung der Preisarbeit (im Jahre 1822) gelangt ist. Denn die Preisarbeit benutzt bei der Abbildung des Ellipsoids auf die Kugel den Querkrümmungsradius als Kugelhalbmesser und nicht den mittleren Krümmungsradius, wie bei der Abbildung in den »Untersuchungen«.

Auf eine andere Stelle der \textit{Theoria attractionis} hat bereits P. \textsc{Stäckel} aufmerksam gemacht (\textit{Gauss als Geometer}, a. a. O. S. 87). Sie betrifft eine neue Auffassung der Gleichung einer Fläche, indem in \(W(x, y, z) = 0\) die Koordinaten als Funktionen von zwei unabhängigen Variabeln angesehen werden. So vorteilhaft sich dieses Hilfsmittel für die Flächentheorie im allgemeinen erweist, so tritt der Nutzen doch ganz besonders bei der Abbildungsaufgabe hervor. Denn es ist auf diese Weise ohne weiteres möglich, die Punkte von zwei verschiedenen Flächen zu einander in Beziehung zu setzen, indem denselben Werten \(t\), \(u\) der unabhängigen Variabeln auf der einen Fläche \(x\), \(y\), \(z\), auf der andern \(X\), \(Y\), \(Z\) entsprechen (vergl. Werke IV, S. 194).

Es wird sich kaum ermitteln lassen, in wie weit vor dem Beginn der dänischen Gradmessung bereits die theoretischen Grundlagen von \textsc{Gauss} ausgearbeitet waren. Dass er verschiedene Arten der Abbildung ausgeprobt hat, geht aus den Zusammenstellungen in Werke IX, S. 107---140 hervor, jedoch ist sicher ein Teil derselben erst in der Mitte des dritten Jahrzehnts des vorigen Jahrhunderts entstanden. Zweifellos hat er von Anfang an eine winkeltreue Abbildung ins Auge gefasst, bei der die Ähnlichkeit des Bildes mit dem Urbilde in den kleinsten Teilen stattfindet.

\medskip
\textbf{23. Verschiedene Abbildungsarten.} Die Notizen [1] Werke IX, S. 107, [6] S. 112, [10] S. 115, [1] S. 117, [1] S. 123 folgen in demselben Handbuch unmittelbar auf einander (Werke IX, S. 115). Unter ihnen betreffen die drei
\clearpage\SourceLeaf{62}\HistoricalHead{55}{R}{DAS ERSTE JAHRZEHNT IN GÖTTINGEN: 1807—1816.}
\noindent ersten die Übertragung des Ellipsoids auf die Kugelfläche\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Hierbei wählt \textsc{Gauss} als Kugelhalbmesser den Querkrümmungshalbmesser für einen gegebenen Parallelkreis.}\endgroup, die vierte und fünfte die Abbildung der Kugel auf die Ebene durch stereographische und \textsc{Merkators} Projektion. Hiernach scheint \textsc{Gauss} zunächst eine konforme Doppelprojektion beabsichtigt zu haben.

Bezüglich der Notiz [1] Werke IX, S. 117 kann man vermuten, dass sie ungefähr zur Zeit des Briefes von \textsc{Lindenau} am 6. Dezember 1814 entstanden ist. Denn die Wahl des Beispiels, das sich auf Marseille und die Insel Planier\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Die Zahlenwerte (Koordinaten der Insel Planier) sind dem Werke von \textsc{Zach} \textit{Attraction des montagnes} etc. Avignon 1814 entnommen, über das \textsc{Gauss} eine Besprechung in den Gött. gel. Anzeigen vom 31. Dezember 1814 verfasst hat (Werke VI, S. 569). Diese Rezensionsarbeit gab ihm das oben erwähnte Beispiel an die Hand, das also auch hiernach im Dezember 1814 entstanden sein dürfte.}\endgroup{} bezieht, deutet auf eine Zeit, in der eigene Messungen von \textsc{Gauss} noch nicht vorlagen. Und in dem Beispiel von Brocken und Göttingen wird die Breite von Göttingen verwendet, die in einem Briefe an \textsc{Schumacher} (G.-\textsc{Sch.} Nr. 64) vom 13. Dezember 1814 vorkommt (vergl. Seite 50, Fussnote). Die Breite von Brocken stimmt mit der Angabe in der Monatlichen Correspondenz Band IX, S. 503 (1804) überein. Ferner ist die Abplattung 1 : 310 auch bei der Rechnung auf dem erwähnten Briefe von \textsc{Lindenau} (1814) verwendet und jedenfalls von 1820 an nicht mehr benutzt worden. Ebenso ist der Logarithmus der grossen Halbachse in beiden Beispielen derselbe, der in jener Briefnotiz (1814) und Werke IX, Seite 68 vorkommt (vergl. Seite 48, Fussnote).

Unter den im Nachlasse aufgefundenen Aufzeichnungen (Werke IX) sind die genannten hiernach die frühesten. Die Notiz Werke IX, S. 117 \textit{(Stereographische Projektion der Kugel auf die Ebene)} kann man mit ziemlicher Sicherheit in das Jahr 1814 verlegen, von den andern wird man annehmen können, dass sie erst im Winter 1820/21 entstanden sind, als sich \textsc{Gauss} mit der Ausarbeitung der Preisaufgabe zu beschäftigen begann.

Bei der Projektion des Sphäroids auf die Kugel wird, wie in der Preisaufgabe als Radius der Kugel der Querkrümmungsradius in einem Hauptparallelkreis gewählt. \textsc{Gauss} untersucht die Veränderung des Vergrösserungsverhältnisses mit der Breite (Werke IX, S. 108). Er gibt sodann Formeln zur Berechnung der Breite \(\psi\) auf der Kugel aus der Breite \(\varphi\) auf dem Sphäroid
\clearpage\SourceLeaf{63}\HistoricalHead{56}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent und umgekehrt, wobei die Reihenentwicklungen nach Potenzen von \(\varphi-P\) bezw. \(\psi-P\) fortschreiten; \(P\) ist hierin die für Sphäroid und Kugel gemeinsame Breite des Hauptparallelkreises (Werke IX, S. 112). Sodann gibt er auch die Korrektionen der auf der Kugel berechneten Azimute an, die mit umgekehrtem Vorzeichen an den beobachteten Azimuten anzubringen sind (Werke IX, S. 115).

Bei der Verwendung der stereographischen Projektion für die Abbildung der Kugel auf die Ebene werden Formeln für die Berechnung sowohl der Breite auf der Kugel aus den rechtwinkligen Koordinaten, als auch von \(x\) und \(y\) aus der sphärischen Länge und Breite abgeleitet. Bemerkenswert ist bei dieser Notiz (Werke IX, S. 117), dass irgendwelche Anklänge an die Darstellung von \textsc{Lagrange} (vergl. \textsc{Ostwalds} Klassiker Nr. 55) fehlen. Ferner gibt das Beispiel für Göttingen und Brocken (wo die Breite von Göttingen auf das Jahr 1814 oder 1815 hinweist, wozu auch der Abplattungswert passt) die einzige durchgeführte Rechnung für die konforme Doppelprojektion. Vervollständigt ist die Untersuchung noch durch die Angabe der Korrektion des Azimutes der geradlinigen Verbindung der beiden projizierten Örter, um auf das sphärische Azimut übergehen zu können.

Bei \textsc{Merkators} Projektion (Werke IX, S. 123) werden ebenfalls Länge und Breite aus den ebenen Koordinaten und umgekehrt diese aus den sphärischen geographischen Koordinaten mit Berechnung der Meridiankonvergenz abgeleitet. Ferner wird die Verbesserung des Azimuts der Richtungslinie und die Längenreduktion angegeben. Diese Notizen sind nach dem Gesagten in gewisser Weise in sich abgeschlossen; die in Werke IX darauf folgenden, z. T. vielleicht etwas später entstandenen, enthalten dann Ausarbeitungen zur bequemeren Durchführung der Rechnung und Tabellen (bei Notiz [2], Seite 124 sind sie weggelassen) und Hilfstafeln. Man wird auch bemerken, dass von der Abbildungsfunktion noch nicht die Rede ist, die in der nach 1825 entstandenen Notiz über die stereographische Abbildung des Sphäroids in der Ebene an die Spitze gestellt wird, wenn auch z. T. die komplexen Grössen verwendet werden. Insbesondere bei der frühesten Notiz lassen sich die Formeln auf elementarem Wege ableiten, wie ja auch die Konformität sich in dieser Weise bei der stereographischen Projektion zeigen lässt.

Kurz zusammengefasst kann gesagt werden, dass \textsc{Gauss}, vielleicht durch
\clearpage\SourceLeaf{64}\HistoricalHead{57}{R}{1816---1820.\quad BEGINN DER DÄNISCHEN GRADMESSUNG.}\HistoricalFoot{XI\,2 Abh.\ 1.}{8}
\noindent Unterredungen mit \textsc{Lindenau} angeregt, im Jahre 1814 die konforme Abbildung der Dreieckspunkte als Ersatz für die Berechnung der Abstände vom Meridian und Perpendikel ins Auge fasste und wahrscheinlich zunächst an eine Abbildung des Sphäroids auf die Kugel und darauf nochmalige Projektion der Kugel auf die Ebene, letztere durch die stereographische Projektion, gedacht hat. Erst 1820 scheint er dann zur eingehenderen Beschäftigung mit dem Gegenstande und zur Erprobung verschiedener Projektionen gekommen zu sein.

\bigskip
\begin{center}\rule{.18\textwidth}{.4pt}\end{center}
\vspace{3\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-64b}{}\HistoricalHead{57}{R}{1816---1820.\quad BEGINN DER DÄNISCHEN GRADMESSUNG.}
\begin{center}\textbf{IV. Abschnitt.\quad 1816---1820.\quad Beginn der Dänischen Gradmessung.}\end{center}

\textbf{25. Vorbesprechung wegen der Gradmessung.}\quad Im Sommer 1816 hatte \textsc{Gauss} die bereits erwähnte Reise nach Benediktbeuern unternommen, im Herbst desselben Jahres bezog er die Amtswohnung in der neuen Sternwarte. Hier konnte er die Einrichtung der Beobachtungsräume betreiben und die Aufstellung der Instrumente bewerkstelligen. Mit Ungeduld erwartete er die Ankunft der bei \textsc{Reichenbach} und \textsc{Repsold} bestellten Instrumente, um die praktische Tätigkeit beginnen zu können\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Von den Instrumenten der alten Sternwarte waren nach der neuen der sechsfüssige Mauerquadrant von \textsc{Bird} und das zehnfüssige Spiegelteleskop von \textsc{Wilhelm Herschel} gekommen. An einem \textsc{Borda}schen Kreise, den er gleichzeitig mit einem achtzölligen \textsc{Reichenbach}schen Theodoliten 1813 erwarb (G.-\textsc{Sch.} Nr.~52), hat er von 1813 bis 1817 oder 1818 namentlich den Nordstern auf der alten und neuen Sternwarte eifrig beobachtet (G.-\textsc{Sch.} Nr.~920). 1814 hatte sodann \textsc{Gauss} das \textsc{Fraunhofer}sche Heliometer angekauft, mit dem er aber nicht viel beobachtet hat. Im April 1818 konnte er den auf Vorschlag von \textsc{Schumacher} gekauften \textsc{Repsold}schen Meridiankreis, den dieser auf seiner inzwischen eingegangenen Privatsternwarte benutzt hatte, aufstellen. 1818 und 1819 langten dann noch das \textsc{Reichenbach}sche Passageninstrument und der \textsc{Reichenbach}sche Meridiankreis in Göttingen an. Vergl. M. \textsc{Brendel} Werke XI\,2.}\endgroup. Die Zeit, die ihm neben der dienstlichen Beanspruchung und den astronomischen Beobachtungen für theoretische Arbeiten blieb, benutzte er, um die begonnenen Untersuchungen abzuschliessen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Es sind hier insbesondere die Abhandlungen zu nennen: \textit{Theorematis fundamentalis in doctrina de residuis quadraticis demonstrationes et ampliationes novae} (Werke II, S.~47) und \textit{Theoria attractionis, quam in punctum quodvis positionis datae exerceret planeta} etc. (Werke III, S.~331), ferner die \textit{Bestimmung der Genauigkeit der Beobachtungen} (Werke IV, S.~109).}\endgroup. Andererseits beschäftigte ihn die nichteuklidische Geometrie
\clearpage\SourceLeaf{65}\HistoricalHead{58}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent und er bildete die transzendente Trigonometrie aus (vergl. \textsc{Stäckel}, \textit{Gauss als Geometer}, Werke X\,2 Abh. 4, S. 30); die Abbildungsaufgabe, die Flächentheorie und die Theorie des Erdmagnetismus nahmen seinen Geist bereits lebhaft in Anspruch. Der Zeitpunkt, in dem die Aufforderung von \textsc{Schumacher} zur Teilnahme an einem ganz neuen, grossen Unternehmen eintraf, war daher ein sehr ungünstiger und es ist ganz verständlich, dass \textsc{Gauss} sich nicht sofort zu einer Zusage entschloss, zu der ihn sein wissenschaftlicher Eifer gern fortgerissen hätte. Es kamen noch andre Bedenken hinzu. Ihm fehlte in praktischer Hinsicht die Erfahrung und für die Verhandlungen mit den Behörden und den in Betracht kommenden Stellen die Unterstützung von Sachverständigen, auch zur Teilnahme an den Beobachtungen und zu ihrer Vorbereitung hatte er geschickte Hilfskräfte nicht zur Hand. Dann waren es auch die hohen Kosten der geplanten Vermessung, deren Bewilligung zu beantragen ihm peinlich war. Er hatte, als er den \textsc{Repsold}schen Kreis für die Sternwarte erwerben wollte (G.-\textsc{Sch}. Nr. 59), auf ein zweites Passageninstrument verzichtet, weil die Regierung trotz besten Willens die notwendigen Gelder für den Bau der Sternwarte, ja selbst für die Besoldungen nicht immer hatte rechtzeitig flüssig machen können. Soeben erst, im Juni 1816 hatte \textsc{Gauss} ein Promemoria eingereicht (Werke XI\,1, S. 294), um auf die Bestellung eines Durchgangsinstrumentes und Meridiankreises von \textsc{Reichenbach} anzutragen. Sogleich von neuem um Bewilligungen für die Gradmessung und die dazu nötigen Instrumente bei der Regierung einzukommen, erschien ihm untunlich. \textsc{Schumacher} half ihm über diese Schwierigkeiten hinweg, indem er sich persönlich an den Minister, den Geheimen Kammerrat v. \textsc{Arnswaldt} in Hannover wandte\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup), der sehr entgegenkommend war und sogleich nach allen Einzelheiten fragte, unter anderm auch, ob nicht Gehilfen nötig wären. Als im September v. \textsc{Arnswaldt} auf der Rückreise von einer Kur in Wiesbaden durch Göttingen hindurchkam, trug er \textsc{Gauss} die Abfassung einer schriftlichen Eingabe auf. Da \textsc{Gauss} dazu mehrere Notizen von \textsc{Schumacher} benötigte, und dessen Antwort auf seine Anfrage verloren gegangen war, so verzögerte das Hin- und Herschreiben die Sache, und er erhielt erst Anfang Dezember von \textsc{Schumacher} die verlangten Angaben über die Ökonomie der Operationen in Dänemark, insbesondere über
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{\textsc{v. Arnswaldt} (\textsc{Schumacher} schreibt \textsc{Arnswald}) war zugleich Kurator der Universität Göttingen.}\endgroup
\clearpage\SourceLeaf{66}\HistoricalHead{59}{R}{1816---1820. BEGINN DER DÄNISCHEN GRADMESSUNG.}\HistoricalFoot{}{8*}
\noindent die Dauer der Messungen, über das Personal und über die Kosten im einzelnen. In der Antwort schlug \textsc{Schumacher} zugleich vor, das südlichste Dreieck der dänischen Triangulation und eine Grundlinie bei Hamburg gemeinschaftlich zu messen. Eine zweite Basis wollte er bei Kopenhagen anlegen, während \textsc{Gauss} am südlichsten Punkte seiner Dreiecke ebenfalls noch eine Grundlinie ins Auge fassen sollte. Zu Gehilfen schlug er Offiziere vor, die am leichtesten mit der Landbevölkerung zu verhandeln verständen.

\textbf{26. Teilnahme an der Messung des Verbindungsdreiecks, an den Sektorbeobachtungen und der Basismessung.} Ende Juli 1817 hatten die eigentlichen Operationen in Dänemark begonnen, und im November waren 1\,\textsuperscript{1}/\textsubscript{2} Grade des Meridianbogens von Hamburg bis zur Insel Alsen trianguliert. Als nun \textsc{Schumacher} 1818 daran gehen konnte, seine südlichsten Dreiecke zu messen, forderte er \textsc{Gauss} nochmals auf, möglichst im September an den Anschlussmessungen teilzunehmen und sandte ihm eine Skizze der gemessenen Dreiecke und der projektierten Verbindung. \textsc{Gauss} hatte den Brief etwas zu spät erhalten, um mit dem Kurator über diesen Plan sprechen zu können. Durch eine schriftliche Eingabe fürchtete er aber lästig zu werden, bevor seine Denkschrift über die Teilnahme an der Gradmessung einer Antwort gewürdigt wäre. Indessen wollte er die Anschlussmessungen gern übernehmen, falls \textsc{Schumacher} mit dem Minister verhandeln wollte. Dieser tat auch alsbald die nötigen Schritte, die zu einem günstigen Erfolge führten, und konnte zugleich melden, dass die Fortsetzung der Gradmessung durch Hannover zwar noch nicht beschlossen sei, dass aber v.~\textsc{Arnswaldt} keineswegs bezweifle, dass dies für die Wissenschaft wichtige Unternehmen demnächst ausgeführt werde, und dass er es sich angelegen sein lassen werde, es zu befördern. Am 10. September 1818 konnte \textsc{Gauss} melden, dass er selbst vom Minister den Auftrag zur Vornahme der Messungen in Lüneburg erhalten habe. Er bat daher \textsc{Schumacher}, ihm die Beschreibung der einzustellenden Signale zu senden und womöglich die genäherten Winkel in Lüneburg anzugeben, um Verwechslungen der Objekte zu verhüten. Auch wegen der Auswahl des zur Aufstellung geeignetsten Turmes in Lüneburg fragte er um Rat (Werke IX, S. 347, G.-\textsc{Sch}. Nr. 79). \textsc{Gauss} hatte sich nicht wohl befunden; als sich aber seine Gesundheit besserte, freute er sich recht herzlich auf die Reise. Er kaufte einen Wagen und nahm ausser dem zwölfzölligen \textsc{Borda}schen Kreise noch den achtzölligen Theodoliten mit,
\clearpage\SourceLeaf{67}\HistoricalHead{60}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent um zu sehen, wie die Resultate passen würden. Als Gehilfen hatte ihm \textsc{Albers}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{H. C. \textsc{Albers} hat sich durch eine nach ihm benannte flächentreue Kegelprojektion bekannt gemacht. Der Empfehlungsbrief von H. C. \textsc{Albers} an \textsc{Gauss} lautet: »Durch den Herrn Prof. \textsc{Schumacher} habe ich . . . erfahren, dass Euer Hochwohlgeboren den Auftrag bekommen haben, hierher zu kommen, um den Punkt Lüneburg an die Dreiecksmessung anzuschliessen, die Herr Prof. \textsc{Schumacher} jetzt im speziellen Auftrag seines Königs vollzieht. Vielleicht fehlt es Ihnen an einem tüchtigen Gehilfen und in dieser Absicht wage ich es, Ihnen einen Freund, den jetzigen Artillerie-Kapitän, Herrn Dr. \textsc{Müller} (nicht den Ingenieur-Kapitän und Aide General-Quartiermeister gleichen Namens) in Hannover vorzuschlagen, der einer Ihrer würdigsten Schüler ist und das Wenige, was an seiner Brauchbarkeit vielleicht noch fehlen möchte, sicher bald erwerben und durch Fleiss ersetzen wird. Auch \textsc{Schumachers} Freund ist er, da er vor dessen Rufe nach Mannheim mit ihm eine zeitlang in Hamburg sich aufgehalten hat«.}\endgroup{} den Artillerie-Kapitän \textsc{Müller} (seinen späteren langjährigen Mitarbeiter) vorgeschlagen, er nahm aber für dieses Mal \textsc{Schumachers} Anerbieten an, der ihm seinen Gehilfen Kapitän \textsc{Caroc} zur Verfügung stellen wollte. Da aber \textsc{Caroc} zunächst noch in Lauenburg mit der Winkelmessung beschäftigt war, wurde \textsc{Ursin} (\textsc{Georg Frederik Krüger}) damit beauftragt, \textsc{Gauss} an die Hand zu gehen. Nachher kam noch \textsc{Schumacher} selbst mit einem \textsc{Repsold}schen achtzölligen Theodolithen nach Lüneburg. Die Messungen der beiden Winkel Hamburg-Hohenhorn und Hohenhorn-Lauenburg fanden auf dem Michaelisturm in Lüneburg statt. Die grosse schöne Laterne desselben war aus ganz solidem Stein und die Zentrierung leicht und sicher\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Gauss} wohnte auf \textsc{Albers}' Rat im Schütting, einem vom Michaelisturm etwas entfernten Gasthof am Markte.}\endgroup. Bei diesen Beobachtungen erhielt \textsc{Gauss} durch ein die Sonne spiegelndes Fenster des Michaelisturmes in Hamburg, das ihn beim Beobachten störte, die erste Anregung zu der im Herbst 1820 gemachten Erfindung des Heliotrops. Die beiden am 8. und 9. Oktober 1818 gemessenen Hauptwinkel teilte \textsc{Gauss} Ende des Monats \textsc{Schumacher} mit (G.-\textsc{Sch.} Nr. 84). Auch die Zenitdistanzen der drei Punkte hatte er gemessen. Eine Anzahl von Richtungen nach Nebenpunkten hatte er bereits am 3. Oktober beobachtet, wobei er auch Wilsede hatte mitnehmen wollen, das in dem \textsc{Epailly}schen Dreiecke Hamburg-Wilsede-Lüneburg vorkam, aber wohl nicht zu sehen war. Am 9. Oktober bestimmte er noch auf der Bastei vor einem Tore von Lüneburg zum Zwecke der Zentrierung mit dem Theodoliten die Winkel zwischen den verschiedenen Türmen und dem Standpunkte von \textsc{Schumachers} Theodolit. Über die Lüneburger Messungen sandte \textsc{Gauss} einen Bericht nach Hannover und beantragte die Bewilligung eines grösseren Theo-
\clearpage\SourceLeaf{68}\HistoricalHead{61}{R}{1816---1820. BEGINN DER DÄNISCHEN GRADMESSUNG.}
\noindent doliten. Aber er bekam hierauf, wie auf seine Denkschrift lange keine Antwort. Da benutzte \textsc{Schumacher}, der im April 1819 nach England reiste, um den \textsc{Ramsden}schen Zenitsektor\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Der Zenitsektor war das letzte Werk von \textsc{Ramsden}, das er selbst nicht mehr vollenden konnte. Eine Beschreibung des Instrumentes findet sich in: »\textit{An Account of the Trigonometrical Survey carried in he Years} 1791, 1792, 1793 and 1794 by W. \textsc{Mudge} and J. \textsc{Dalby}, woraus ein Auszug in \textsc{Bigourdan}, \textit{Grandeur et figure de la Terre}, Paris 1912, Seite 353---356 gegeben ist. --- 1802 hatte General \textsc{Mudge} bei der englischen Gradmessung mit diesem Sektor beobachtet, 1818 wurden von englischen und französischen Gelehrten gemeinschaftlich in Dünkirchen, als dem nördlichsten Endpunkt der französischen Gradmessung eine Reihe von Beobachtungen damit gemacht. Sodann wurde er von der englischen Regierung zu der dänischen Gradmessung auf zwei Jahre geliehen, und \textsc{Schumacher} wollte ihn anfangs von Dünkirchen abholen. Der Sektor gehörte dem Board of Ordnance, die Verfügung darüber hatte der Herzog \textsc{von Wellington} als Great Master of the Ordnance, die besondere Aufsicht lag nach dem Tode von \textsc{Mudge} in den Händen des Oberstleutnant \textsc{Colby}.\par \textsc{Gauss} legte Wert darauf mit diesem selben Instrument, das zu den Bestimmungen in Lauenburg, Lysabbel (auf Alsen) und Skagen, auch in Kopenhagen 1819 und 1820 verwendet worden war, in Göttingen, vielleicht auch in Celle oder Hannover die astronomischen Beobachtungen für die Gradmessung anzustellen. Schliesslich diente der Sektor zur Bestimmung des Breitenunterschiedes zwischen den Sternwarten in Altona und Göttingen. 1827 wurde er durch Hauptmann \textsc{Müller} nach London zurückgebracht.}\endgroup{} persönlich auf dem Woolwich Observatory in Empfang zu nehmen, die Gelegenheit, in London Sir \textsc{Joseph Banks} »der beinahe allmächtig war« die Hannoversche Gradmessung ans Herz zu legen. Er veranlasste ferner den dänischen Gesandten in England, Geheimrat v. \textsc{Bourke} mit dem Grafen \textsc{Münster}, dem Minister für die hannoverschen Angelegenheiten in London, über die Gradmessungsangelegenheit zu verhandeln. Dieser war ein wenig stutzig, dass \textsc{Gauss} nicht selbst sich an ihn gewandt hatte, und wünschte sobald als möglich eine Mitteilung über die Kosten; wenn diese 1500 Pfund Sterling nicht überschritten, würde die Sache schnell entschieden werden. \textsc{Gauss} legte infolgedessen in einem Schriftstück dem Grafen \textsc{Münster} die Bedeutung und den Nutzen der hannoverschen Gradmessung dar (Werke IV, S. 482/483) und unterrichtete auf \textsc{Schumachers} Rat\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{In etwas weitgehender Bevormundung legte \textsc{Schumacher} einen Entwurf des Briefes \textsc{Gauss} vor.}\endgroup{} auch v. \textsc{Arnswaldt} von diesem Schreiben, indem er zugleich nahelegte, ihm die Teilnahme an den Beobachtungen in Lauenburg zu ermöglichen (Werke IV, S. 484/5). Anfang Juni sprach \textsc{Schumacher} auch noch persönlich mit \textsc{Arnswaldt} und es gelang ihm, eine Ministerialverfügung zu erwirken, nach der sich \textsc{Gauss} nach Lauenburg begeben und alle nötigen Vorschüsse erhalten solle. Ende Juni wurde der Sektor in Lauenburg aufgestellt und \textsc{Gauss} nahm
\clearpage\SourceLeaf{69}\HistoricalHead{62}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent an den Beobachtungen teil, von denen er durch die Hitze des Sommers ermattet am 18. Juli etwas überstürzt heimkehrte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Darauf deuten die in der Eile zurückgelassenen Kleidungsstücke (G.-\textsc{Sch}. Nr. 93/4).}\endgroup. Fast überraschen muss es, dass er im Anfang 1820 aus freien Stücken an \textsc{Schumacher} schrieb, es würde ihm grosse Freude machen, in diesem Jahre nochmals einige Wochen in \textsc{Schumachers} Gesellschaft zuzubringen und an seinen Arbeiten teilzunehmen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Die Gründe, die ihn hierbei leiteten, erhellen aus dem Berichte vom 27. Februar 1820, hier genüge der Hinweis auf folgende Stelle: Da die ganze Gradmessung in extenso in einem eigenen Werke der gelehrten Welt bekannt gemacht werden soll, wird die Anwesenheit eines Zeugen bei einigen der wichtigsten Operationen dazu dienen, die Authentizität zu verstärken (Werke IV, S. 487). --- Bei der Basismessung waren ausserdem noch, wie es scheint, \textsc{Struve} (vgl. \textsc{Struve}, \textit{Arc du méridien}), \textsc{Walbeck} und \textsc{Olbers} zugegen, und als Mitarbeiter von \textsc{Schumacher} u. a. \textsc{Hansen}, der dann 1825 Leiter der Sternwarte auf dem Seeberge bei Gotha wurde.}\endgroup. Nur dass die hannoversche Gradmessung trotz eines freundlichen Schreibens des Grafen \textsc{Münster} noch immer nicht bewilligt war, rief in \textsc{Gauss} das Gefühl der Besorgnis hervor, durch einen Antrag auf eine dritte mit der Gradmessung nur in loser Verbindung stehende Unternehmung, nämlich die Basismessung, lästig zu werden. Wohl nicht ohne die Absicht, seinen Plan von dänischer Seite gefördert zu sehen, sprach er zugleich seine Bereitwilligkeit aus, auf einen von \textsc{Schumacher} geäusserten Wunsch (G.-\textsc{Sch}. Nr. 95) einzugehen, in den Göttinger Anzeigen einen Aufsatz über die dänische Gradmessung zu veröffentlichen und darin ihrer Förderung durch König \textsc{Friedrich} VI. zu gedenken. Freilich wollte er eine blosse Huldigung um so mehr vermeiden, als darin ein verblümter Druck auf seine Regierung erblickt werden könnte. Die Bereitstellung der Mittel für die Fortführung der Dreiecksmessungen sollte freiwillig geschehen, nur dann, aber dann auch recht gern wolle er im wissenschaftlichen Interesse das persönliche Opfer bringen, als das er die ihm bevorstehende Tätigkeit ansah. Bereits nach wenigen Wochen konnte \textsc{Schumacher} melden, der König habe an seinen Gesandten in London Ordre geschickt, von der Hannoverschen Regierung die Gegenwart von \textsc{Gauss} bei der Grundlinienmessung zu erbitten, woran sich noch seine Teilnahme an den Beobachtungen in Lauenburg schliessen sollte. --- In einer formellen, wohl zugleich an die Adresse des Königs gerichteten Antwort gab \textsc{Gauss} seine Bereitwilligkeit kund: »Vor allen Dingen muss ich Ihnen zu erkennen geben, wie sehr ich mich dadurch geehrt fühle, dass Ihr vortrefflicher König meine Gegenwart bei Ihrer
\clearpage\SourceLeaf{70}\HistoricalHead{63}{R}{1816---1820. BEGINN DER DÄNISCHEN GRADMESSUNG.}
\noindent bevorstehenden Standlinienmessung verlangt und sogar geruhet hat, mir den Urlaub dazu zu erwirken. Wenn ich, wie nicht zu bezweifeln ist, diesen erhalte, wird es mir die angenehmste Pflicht sein, Sr. Majestät Befehlen nachzukommen« (G.-\textsc{Sch}. Nr. 98). Endlich konnte \textsc{Gauss} in einem Briefe vom 20. Mai 1820 anzeigen, dass infolge eines Schreibens vom Grafen \textsc{Münster} aus London als Antwort auf den ein Jahr zuvor durch \textsc{Schumacher} besorgten Brief der König die Fortsetzung der Gradmessung durch das Königreich Hannover genehmigt habe (G.-\textsc{Sch}. Nr. 100). Die hierauf bezügliche Kabinetsordre \textsc{Georgs} IV., Königs von Grossbritannien und Hannover an das Ministerium war am 9. Mai 1820 ergangen, die Mitteilung des Ministeriums an \textsc{Gauss} erfolgte unter dem 30. Juni 1820 (Werke IX, S. 431). --- Über seine Teilnahme an der Braaker Grundlinienmessung\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Braak liegt etwa 12 km nordöstlich von Hamburg.}\endgroup, die einschliesslich der Reise vom 12. September bis 25. Oktober 1820 währte, hat \textsc{Gauss} am 1. November 1820 an das Ministerium berichtet. Über den dabei verwendeten \textsc{Repsold}schen Apparat urteilt er, dass er an Genauigkeit, Solidität und Zweckmässigkeit alle bei andern Gelegenheiten gebrauchten übertreffe\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Eine definitive Bestimmung der Stangen ist nie erfolgt, so dass die von \textsc{Caroc} angegebene Entfernung Hamburg-Hohenhorn, auf der die absolute Länge der dänischen und der \textsc{Gauss}schen Triangulation, so wie von \textsc{Gerlings} Dreiecken in Kurhessen beruht, ebenfalls nur als vorläufiger Wert angesehen werden kann. (Vergleiche: Schreiben an den Herrn Doctor W. \textsc{Olbers} in Bremen von H. C. \textsc{Schumacher}, enthaltend eine Nachricht über den Apparat, dessen er sich zur Messung der Basis bei Braak im Jahre 1820 bedient hat, mit 2 von Herrn Ingenieur-Kapitän v. \textsc{Caroc} gestochenen Steindrucken. Altona 1821.)}\endgroup. Die Beendigung der Messung hatte \textsc{Gauss} nicht abgewartet; er bat \textsc{Schumacher}, ihn über den Fortgang bis ins einzelne zu unterrichten. Auf der Rückreise erfuhr \textsc{Gauss} durch v. \textsc{Arnswaldt}, dass Graf \textsc{Münster} mit dem Herzoge v. \textsc{Wellington} wegen Überlassung des Sektors das Nötige vereinbaren wollte. Vor der Reise hatten \textsc{Gauss} und \textsc{Schumacher} verabredet dieselben Sterne in Skagen, wohin letzterer im Mai 1820 gehen wollte, und in Göttingen gleichzeitig zu beobachten. Später wurde Skagen durch Altona ersetzt. Die dänische Gradmessung ist \SourceUncertain{in.}{in} der beabsichtigten Weise nicht vollständig zu \textsc{Schumachers} Lebzeiten vollendet worden, die Messungen zur Verbindung der Basis und der Dreiecke nahm die folgenden Jahre in Anspruch und 1824 trat eine Unterbrechung ein. 1838 wurde dann noch eine Basis bei Amager bei Kopenhagen gemessen (vergl.
\clearpage\SourceLeaf{71}\HistoricalHead{64}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent Den Danske Gradmaaling, Ny Raekke, Hefte 16: \textit{Le Service Géodésique du Danemark} 1816—1916 par V. H. O. \textsc{Madsen}. Kopenhagen 1916).

\bigskip
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-71b}{}\HistoricalHead{64}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begin{center}\textbf{V. Abschnitt.\quad Vorbereitungen für die hannoversche Gradmessung.}\end{center}

\textbf{27. Meridianzeichen.} Am Schlusse des Jahres 1820 begann \textsc{Gauss} mit mancherlei Vorbereitungen für die Gradmessung. Sie brachten ihm viele Widerwärtigkeiten und machten ihn oft unmutig (G.-\textsc{Sch}. Nr. 106). Eine wichtige Vorbereitung war ihm mit einiger Mühe gelungen. Er hatte nach Aufgeben des Planes, von Hamburg anzufangen (G.-\textsc{Sch}. N\textsc{r}. 113), die Sternwarte in Göttingen als Ausgangspunkt für die Vermessungen ausersehen und musste für die Beobachtung eines Anfangsazimutes die notwendigen Einrichtungen herstellen. Er hatte zu diesem Zwecke anfangs zwei Meridianzeichen, ein nördliches und ein südliches, ins Auge gefasst. Es gelang ihm indes nur auf der Nordseite die Schwierigkeiten zu überwinden und sich die Aussicht auf einen Hügel jenseits des Dorfes Weende zu verschaffen, der etwa 5 km entfernt war. Das Gelände eignete sich sehr zu einem Meridianzeichen, das in \(42'\) Höhe sich gegen den Horizont projizierte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Schade, sagt \textsc{Gauss}, »dass \(\alpha\) Lyrae bei der untern Kulmination noch mehrere Minuten tiefer durchgehen wird; nach etwa 150 Jahren, wenn dann hier noch observiert wird, muss der Stern aber herausleuchten«.}\endgroup. Am 14. Dezember war der Meridianschnitt frei, und es konnte zunächst ein Interimszeichen gesetzt werden.

\textbf{28. Auswahl der Dreieckspunkte.} Welche Schwierigkeiten \textsc{Gauss} hatte, um die von \textsc{Epailly} 1804—05 gemessenen 94 Dreiecke zu erhalten, die den südlichen Teil von Hannover mit Hamburg auf einem grossen Umwege verbanden, wurde bereits erwähnt (S. 40)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{»Die Fragmente, die ich von \textsc{Epaillys} Messungen auf verschiedenen Wegen erhalten habe, setzen mich in den Stand, eine Kette von Dreiecken von Herkules bis Bentheim so ziemlich zu restituieren und meine eigenen damit zu verbinden. Bei Bentheim schliessen sich wieder die \textsc{Krayenhoff}schen und an diese bei Dünkirchen die französischen an«. (G.-G. 21. Februar 1822. Vergl. G.-O. Nr. 447. 448 und G.-\textsc{Sch}. Nr. 113.)}\endgroup. Auch \textsc{Laplace} konnte ihm kein vollständiges
\clearpage\SourceLeaf{72}\HistoricalHead{65}{R}{VORBEREITUNGEN FÜR DIE HANNOVERSCHE GRADMESSUNG.}\HistoricalFoot{XI\,2\textperiodcentered\ Abh.\ 1.}{9}
\noindent Winkelverzeichnis, sondern nur eine Übersichtskarte verschaffen. Das Aussuchen der Dreieckspunkte wurde dadurch sehr behindert, dass im Lüneburgschen eine grosse Lücke vorhanden war. Nur für den südlichen Teil erhielt \textsc{Gauss} auf verschiedenen Wegen einzelne Resultate und kannte alle \textsc{Epailly}schen Punkte. Dies war mitbestimmend für ihn, die Triangulation von Süden zu beginnen, wobei noch die Nähe von Göttingen wegen der leichteren Abhilfe bei Verlegenheiten im Anfange der Operationen in Betracht kam.

Als sehr wesentlich sah er den Anschluss an diejenigen fremden Triangulationen an, die Hannover im Süden berührten, wodurch die Gradmessung einer Ausdehnung in dieser Richtung fähig würde. Seit 1816 hatte der preussische Generalstab die Vermessungen für eine Karte übernommen und v.~\textsc{Müffling} hatte mit einer Dreieckskette begonnen, die durch Hessen, Thüringen und Brandenburg führte, das französische, bayerische und österreichische Netz verbinden sollte und Ende der zwanziger Jahre vollendet wurde. Die bereits vorliegenden Ergebnisse wurden \textsc{Gauss} bereitwillig mitgeteilt.

\textbf{29. Instrumente.} Eine wesentliche Vorbereitung betraf die Bestellung der zur Gradmessung nötigen Instrumente. Der Bemühungen um den \textsc{Ramsden}schen Sektor wurde schon gedacht (S. 61, Fussnote); als transportables Instrument war er notwendig, falls noch ein Zwischenpunkt, an dem die Breite bestimmt werden sollte, eingeschaltet wurde; sodann war es wünschenswert, mit demselben Instrumente am südlichen Endpunkte der Gradmessung zu beobachten, das am andern Endpunkte verwendet worden war; endlich erschien es wichtig und lehrreich, die Güte des Instrumentes, mit dem so viele wichtige Bestimmungen ausgeführt waren, durch vergleichende Beobachtungen an diesem Instrument mit dem \textsc{Reichenbach}schen Meridiankreise zu prüfen; die hierbei gemachten Erfahrungen liessen sich dann bei den Meridianbeobachtungen der Sternwarte verwerten.

Ebenso traf \textsc{Gauss} bereits im Sommer 1820 angemessene Einleitungen, um die unmittelbar auf den geodätischen Teil der Gradmessung bezüglichen Instrumente zu beschaffen. Für die eigentlichen Winkelmessungen bestellte er bei \textsc{Reichenbach}, dessen Werkstatt gerade sein ehemaliger Werkmeister \textsc{Ertel} übernommen hatte, einen 12-zölligen Theodoliten und ein Universalinstrument\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Das vorzüglich wegen der Azimutmessungen bestellte Universalinstrument hat \textsc{Gauss} im November 1822 erhalten (G.-B. Nr. 135).}\endgroup, die im Mai und Juli 1821 abgeliefert werden sollten. Auch
\clearpage\SourceLeaf{73}\HistoricalHead{66}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent bei diesen Verhandlungen hatte er vielfach Verdruss, indem er keine Antwort erhielt, obwohl er deshalb noch an \textsc{Soldner} in München geschrieben hatte (G.-\textsc{Sch.} Nr. 106). Ein Trost war es nur, dass er für Rekognoszierungszwecke einen kleinen (5-zölligen) Theodoliten von \textsc{Troughton} durch \textsc{Schumachers} Besorgung im März 1821 in Händen hätte, und dass ihm dieser auch ein Universalinstrument mit gebrochenem Fernrohr, den sogenannten Stutzschwanz, anbieten konnte, auf den \textsc{Gauss} aber nachher verzichtete.

Viel Not bereitete ihm noch die Saumseligkeit von \textsc{Repsold}, von dem er eine Reverberenlampe wünschte, um damit Versuche anzustellen. Auch dieser gab ihm keine Antwort und \textsc{Gauss} erhielt die Lampe erst im Mai 1821. Über die Absichten, die \textsc{Gauss} hierbei hatte, wird im Folgenden im Zusammenhange gesprochen werden.

\textbf{30. Gehilfen.}\quad Als Gehilfen hatte \textsc{Olbers} einen Schüler von \textsc{Reichenbach}, \textsc{Treviranus}, vorgeschlagen, doch führten die Verhandlungen nicht zum Ziele. Als zweiten Mitarbeiter wollte \textsc{Gauss} aus verschiedenen Gründen einen Offizier wählen. Auch nahm er noch einen dritten in Aussicht, wobei er an G. K. \textsc{Chr.} v. \textsc{Staudt} dachte. Ferner wollte er noch Volontäre teilnehmen lassen. Anfangs hatte er darauf gerechnet, dass \textsc{Schumacher} ihm \textsc{Caroc}, »das Muster aller Gehilfen«\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{»Die erforderlichen Eigenschaften für solche Gehilfen sind nicht sowohl besonders tiefe mathematische oder astronomische Einsichten, als vielmehr reger Eifer für die Sache, die grösste Pünktlichkeit und Sinn für die grösste Genauigkeit, eine gewisse praktische Anstelligkeit, einige Kenntnisse vom Bauwesen, einige Bekanntschaft mit dem Geschäftsgange in unserm Lande bei denjenigen Behörden, mit welchen in solchen Angelegenheiten Berührungen vorkommen« (Werke IV, S. 483).}\endgroup{} zur Einübung seiner Mitarbeiter überlassen würde, doch verzichtete er bei den leichten Arbeiten des ersten Jahres auf diese Unterstützung. Er gewann schliesslich als Gehilfen zwei Offiziere der Artillerie, Hauptmann \textsc{Müller}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Siehe S. 60.}\endgroup{} und Leutnant \textsc{Hartmann} aus Hannover (\textsc{Gaede} a. a. O., S. 28 Anm.).

\bigskip
\begin{center}\rule{8em}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{74}\HistoricalHead{67}{R}{DIE ERKUNDUNG DER DREIECKSPUNKTE UND DIE ERFINDUNG DES HELIOTROPS.}\HistoricalFoot{}{9*}
\begin{center}\textbf{VI. Abschnitt.}\\[2pt]\textbf{Die Erkundung der Dreieckspunkte\footnotemark[1]) (1821) und die Erfindung des Heliotrops.}\end{center}

\textbf{31. Errichtung von Signalen.} Nach diesen Vorbereitungen begann \textsc{Gauss} um Mitte April 1821 die ersten Erkundungen und vorläufigen Messungen in der Umgebung Göttingens. Auf dem etwa 15 km entfernten Hohehagen bei Dransfeld hatte in 508 m Meereshöhe ehemals ein französischer Signalturm gestanden und die noch erkennbare Stelle erwies sich wegen der sehr ausgedehnten Aussicht überaus schicklich zu einem Hauptdreieckspunkte\footnotemark[2]). Auf Grund von vorläufigen, hier vorgenommenen Messungen wies \textsc{Gauss} seine beiden Gehilfen an, sogleich bei ihrer Herreise von Hannover, das sie Mitte Mai verliessen, die höchsten Bergspitzen im Hildesheimschen zu erkunden, um einen Punkt ausfindig zu machen, der mit dem Hohehagen und dem von ihm sichtbaren Kötersberge\footnotemark[3]) im Amte Polle ein Dreieck bilden könnte. Dies gelang jedoch nicht, und der Kötersberg selbst erwies sich für die Gradmessung als ungeeignet. Es kamen aber noch der Hils bei Ammensen und der Kahlberg unweit Gandersheim, der ein französischer Punkt gewesen war, zur Berücksichtigung und die Erkundung durch Hauptmann \textsc{Müller} und Leutnant \textsc{Hartmann} ergab, dass der Kahlberg infolge der seinem Namen widersprechenden starken Bewaldung nur mit grossen Schwierigkeiten als Dreieckspunkt benutzt werden konnte, während der Hils sich sehr gut eignete, zumal auf ihm nach Norden bis Hannover, ja wie sich später zeigte, bis zum Brelinger Berge freie Aussicht vorhanden war.

Nach der Ankunft der beiden Mitarbeiter in Göttingen wurde dem Leutnant \textsc{Hartmann}\footnotemark[4]) der Bau des Signals auf dem Hohehagen übertragen, während Hauptmann \textsc{Müller} nach einem nochmaligen vergeblichen Besuche des Köters-
\footnotetext[1]{Eine Übersichtskarte der gemessenen Dreieckssysteme findet sich Werke IX, zwischen S. 434 u. 435.}
\footnotetext[2]{Nahezu an dieser Stelle ist in den Jahren 1909---11 ein 35 m hoher Gaussturm vom Verschönerungsverein Dransfeld aus Basalt errichtet worden, in dem sich eine Gaussbüste von \textsc{Eberleins} Hand befindet. Die Aussicht umfasst 9000 qkm.}
\footnotetext[3]{Vom Kötersberge war auch der Herkules bei Kassel sichtbar, der bei einer Verbindung mit den hessischen Dreiecken in Betracht kam.}
\footnotetext[4]{\textsc{Hartmann} wurde auch damit beauftragt, eine Schneise für das südliche Meridianzeichen auszulichten. Davon ist aber später nicht mehr die Rede.}
\clearpage\SourceLeaf{75}\HistoricalHead{68}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent berges den Bau des Signals auf dem Hils einleitete\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Den ein Angestellter der Karlshütte weiter überwachte.}\endgroup{} und den von \textsc{Gauss} ausersehenen, bereits im Braunschweigschen gelegenen Kruksberg bei Lichtenberg rekognoszierte. Die Genehmigung zur Abholzung des dort befindlichen Hochwalds konnte leicht erlangt werden.

Eine einheitliche Erkundung des ganzen Gebietes der Gradmessung hat nicht stattgefunden und ist offenbar auch nicht beabsichtigt gewesen. Diese Unterlassung, die sich später in mancher Beziehung fühlbar gemacht und \textsc{Gauss} manche trübe Stunde verursacht hat, ist zunächst in den damals bestehenden Schwierigkeiten begründet: Die schlechten Reiseverbindungen, die langsame Nachrichtenvermittlung, die Mangelhaftigkeit der Karten, die schwierige Unterkunft in kleinen Ortschaften, die Kostspieligkeit und die technischen Schwierigkeiten des Baues von Erkundungsgerüsten u.\ a.\ m. bildeten grosse Erschwernisse. Die Gehilfen waren mit den ihnen obliegenden Aufgaben wenig vertraut, \textsc{Gauss} musste sie im Gebrauch der wissenschaftlichen Hilfsmittel erst unterrichten\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{»Während Sie an \textsc{Caroc} einen Gehilfen haben, auf den Sie sich ganz verlassen, und dem Sie alle Details überlassen können, muss ich meine Gehilfen erst selbst dressieren, und wenigstens anfangs mich in viele, mir zum Teil selbst fremde Details einlassen« (G.-\textsc{Sch}. Nr. 116).}\endgroup{} und übernahm manches selbst, was er ihnen nicht zutraute. Immerhin würde, wenn diese Gründe den Ausschlag gegeben hätten, \textsc{Gauss} wahrscheinlich in Briefen an seine Freunde sein Bedauern über die Unmöglichkeit falls solchen systematischen Vorarbeit ausgesprochen haben. Es waren jeden-einer auch innere Gründe, die ihn davon abhielten. Nicht so sehr, weil er den Anstrengungen einer mehrere Monate dauernden derartigen Tätigkeit sich körperlich und seelisch nicht gewachsen fühlte, sondern mehr noch wird der Wunsch, bald Resultate der Gradmessung zu sehen und vorlegen zu können, in ihm rege gewesen sein. Auch war es seine Arbeitsmethode, keinen Schritt weiter vorzuschreiten, bevor der vorangehende vollständig gesichert war. Diese bei theoretischen Untersuchungen vorbildliche Art übertrug er, wohl nicht immer zum Vorteile, auch auf die praktischen geodätischen Arbeiten. Im letzten Grunde war es indessen ein neuer Gedanke, der wie ein Funke in seinem Geiste erglühte, und der zur leuchtenden Flamme entfacht das ganze Verfahren der Erkundung, ja die Anlage der Dreieckskette durchaus umzugestalten versprach. Es war die Erfindung eines neuen Apparats, des Helio-
\clearpage\SourceLeaf{76}\HistoricalHead{69}{R}{DIE ERKUNDUNG DER DREIECKSPUNKTE UND DIE ERFINDUNG DES HELIOTROPS.}
\noindent tropen, die er erst lange in sich trug, ehe er sie auch nur den nächsten seiner Freunde mitteilte.

32. \textbf{Heliotrop.} Wie lange ihn bereits die Sichtbarmachung der Dreieckspunkte beschäftigt hatte, zeigten die Briefe von \textsc{Lindenau} (vergl. S. 44). Er hoffte, im Frühjahr 1821 mündlich mit \textsc{Schumacher} über diese Dinge sprechen zu können, wenn dieser zur Vornahme von Pendelbeobachtungen auf der Sternwarte nach Göttingen gekommen sein würde. Durch Krankheit und wegen der Fortsetzung der Basismessung zerschlug sich diese Aussicht. Es handelte sich für \textsc{Gauss} besonders um die Frage der Bauart der Signale, ob dieselbe Form auf allen Stationen angewendet werden sollte, ob die bei den Franzosen übliche Verbindung der vier Pfeiler am Erdboden durch ein Kreuz zweckmässig sei, kurz, er wollte \textsc{Schumachers} Erfahrungen kennen lernen, ob sich seine Signale in Rücksicht auf gute Sichtbarkeit, wie auf Stabilität gut bewährt hätten.

Signaltürme schienen ihm überhaupt in manchen Fällen unzweckmässig, namentlich wenn die Objekte tiefer als der Standpunkt liegen und sich gegen die Erde projizieren, wie es z. B. vom Brocken aus der Fall sein würde. Ja selbst die vollkommensten Signaltürme, geschwärzte, die sich gegen den Himmel projizieren, wären in sehr grossen Entfernungen, wenn man eine von der Sonne beleuchtete und eine im Schatten befindliche Seitenfläche sieht, nicht gänzlich von einer beschwerlichen Phase frei. Deshalb schwankte er eine Zeit lang zwischen der Wahl von Tag- und Nachtbeobachtungen. Die Nachtbeobachtungen schienen ihm allerdings grosse Unbequemlichkeiten zu bringen, besonders wenn die Stationen auf schwer zugänglichen, vom Quartier weit entfernten Bergen lägen. Doch riet v. \textsc{Müffling} sehr dringend zu ihnen und empfahl die Anwendung von Reverberen. \textsc{Repsold} wollte ihm seinerseits white-fires schicken\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Es handelt sich um bengalische Flammen, vielleicht durch Verwendung von Magnesiumpulver.}\endgroup. Bei mässigen Entfernungen entsprachen die mit den Lampen angestellten Versuche seinen Erwartungen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Beim Beinberg, den \textsc{Gauss} vor der Erkundung des Hils als den einzig möglichen Punkt in Betracht zog, von dem aus der Hohehagen, Hannover, Braunschweig und der Brocken zugleich gesehen werden konnten, hätte ein im Theodolit sichtbares Signal nach seinen Versuchen sehr grosse Dimensionen haben müssen. Deshalb wollte er mit den von \textsc{Repsold} im Mai 1821 erhaltenen Reverberen (Lampen mit Reflektoren) und mit zwei kleineren bei \textsc{Körner} in Jena bestellten, Versuche anstellen, den Beinberg auf dem}\endgroup. Indem ihm aber alle
\clearpage\SourceLeaf{77}\HistoricalHead{70.}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\hspace*{-\parindent}70 km entfernten Hohehagen sichtbar zu machen. Für die Entfernung Brocken-Inselsberg glaubte er aber, mit diesem Hilfsmittel nicht auszureichen. S. a. Anhang.}\endgroup erwähnten Schwierigkeiten bei Bildung grosser Dreiecke nach fremden Erfahrungen, bevor er eigene gemacht hatte, vorschwebten, war er auf ein ganz neues Mittel bedacht, ihnen abzuhelfen. Bei der Messung des Winkels Hamburg-Hohenhorn in Lüneburg hatte er in seinem Beobachtungsjournal vermerkt: »Hamburg schlecht zu sehen, das westliche von der Sonne beleuchtete Fenster geniert das Pointieren« und später hinzugefügt: »N.\,B. Diese Erfahrung ist die erste Veranlassung zu der im Herbst 1820 gemachten Erfindung des Heliotrops gewesen«\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Nach \textsc{Gauss} heisst das Instrument der (nicht das) Heliotrop. Dieser Name erschien ihm besonders schicklich trotz seiner Verwendung in der Botanik und in der Mineralogie.}\endgroup.

Die Art, wie er bei dieser Erfindung vorging, ist kennzeichnend für seine Arbeitsweise. Zunächst überzeugte er sich durch theoretische Untersuchungen, die auf photometrischen Grundlagen beruhten, davon, dass selbst von ganz kleinen Planspiegeln reflektiertes Sonnenlicht hinreichende Kraft hat, um in den grössten Entfernungen sichtbar zu sein\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Im Astronomischen Jahrbuch für 1825 schreibt \textsc{Gauss}: »Bei einem nur einigermassen günstigen Zustande der Luft gibt es jetzt für die Grösse der Dreiecksseiten keine Grenzen mehr, als die die Krümmung der Erde setzt (Werke IX, S. 466). Nach dem Göttinger Almanach soll er die Bemerkung gemacht haben, diese Entdeckung wäre grösser als die von Amerika, wenn wir mit diesem Instrument mit unsern Nachbarn auf dem Monde verkehren könnten. Hierzu passt die Äusserung: »Mit 100 Spiegeln, jeden zu 16 Quadratfuss Fläche, vereint gebraucht würde man gutes Heliotrop-Licht nach dem Monde schicken können. Schade, dass wir nicht einen solchen Apparat mit einem Detachement von 100 Leuten und ein paar Astronomen dahin senden können, uns zu Längenbestimmungen Zei[ch]en zu geben (G.-O. Nr. 446).}\endgroup{} und sich viel leichter und besser beobachten lässt, als alle Türme und Signale, ja selbst besser als mehrere \textsc{Argand}sche\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textsc{Aimé Argand} erfand 1783 in London Brenner mit doppeltem Luftzug, worüber er die Schrift verfasste: \textit{Découverte des lampes à courant d'air et à cylindre,} Genf 1785. Die in Frage kommenden Lampen waren mit sehr genauen parabolischen Spiegeln versehen.}\endgroup{} Lampen bei Nacht. Um sodann diese Idee brauchbar zu machen, bedurfte es eines besonderen Instrumentes, wodurch man das reflektierte Sonnenlicht mit grösster Genauigkeit und Sicherheit ununterbrochen nach jedem beliebigen noch so weit entfernten Punkte richten kann. Er versuchte zunächst einen Spiegel am Deckel des Fernrohrs eines Theodoliten zu befestigen und ihm durch vorher mühsam berechnete Azimute und Höhen die richtige Lage zu geben, um das Licht nach einer bestimmten Richtung zu werfen, kam aber damit nicht zum Ziel.
\clearpage\SourceLeaf{78}\HistoricalHead{71}{R}{DIE ERKUNDUNG DER DREIECKSPUNKTE UND DIE ERFINDUNG DES HELIOTROPS.}
Um dann seinen im wesentlichen fertigen Entwurf des Heliotrops zu verwirklichen, bedurfte er eines Mechanikers, dessen Arbeiten er fortlaufend überwachen konnte und fand ihn in der Person des Inspektors \textsc{Rumpf} in Göttingen, der im Frühjahr 1821 die Arbeit begann\footnotemark[1]). Das weitere Nachdenken über diesen Gegenstand führte ihn auf eine zweite ganz verschiedene Einrichtung des Instruments, an deren Herstellung \textsc{Rumpf} sogleich nach Vollendung eines Apparates der ersten Art ging. An diese zweite Konstruktion denkt man gewöhnlich, wenn man vom \textsc{Gauss}schen Heliotrop spricht\footnotemark[2]). (Siehe Anhang.)
\footnotetext[1]{\textsc{Philipp Rumpf} wurde 1819 als Mechanikus bei der Sternwarte angestellt.}
\footnotetext[2]{Göttinger gelehrte Anzeigen 9. August 1821 (Werke IX, S. 462).}

Noch vor der Vollendung kam \textsc{Gauss} auf einen dritten Gedanken, in allerdings unvollkommnerer Weise, aber mit wesentlicher Kostenersparnis einen Ersatz, einen Vizeheliotrop, wie er ihn nannte, zu schaffen, indem er einen Spiegelsextanten dazu einrichtete. Diese Vorrichtung war fast über seine Erwartung auf 2 Meilen Entfernung brauchbar und machte den beabsichtigten Signalbau in Lichtenberg entbehrlich. Die zur Reflexion benützten Spiegel waren 2 Zoll in Breite und 1\,\({}^{1}\!/_{4}\) Zoll in Höhe (5,5 mal 4 cm), bei dem Heliotrop zweiter Konstruktion, »der eigentlich ein vom ersten ganz verschiedenes Instrument ist«, (G.-G. 21. 2. 22) konnten grössere Spiegel angebracht werden (Spiegelgrösse 6\,\({}^{1}\!/_{4}\) Quadratzoll).

Bei den ersten Versuchen mit dem Heliotropen zwischen der Sternwarte und dem Hohehagen (15 km) gab selbst das Licht einer beleuchteten Wolke den schönsten Zielpunkt\footnotemark[3]). Zwischen Hils und dem Meridianzeichen der Sternwarte (etwa 40 km Entfernung) war das Licht mit blossem Auge zu sehen. \textsc{Encke}, seit Januar 1820 Vizedirektor der Seeberger Sternwarte\footnotemark[4]), kam nun auf \textsc{Gauss} Einladung im Sommer nach Göttingen, um sich mit dem Vizeheliotrop einzuüben. Während \textsc{Gauss} sich mit dem eigentlichen Heliotropen auf dem Hohehagen aufstellte, begab sich \textsc{Encke} nach dem 85 km davon entfernten Inselsberge. Die Beobachtungen und Versuche, die vom 19. bis 29. Juli dauerten, hatten den allerwünschenswertesten Erfolg und die gemessenen
\footnotetext[3]{Im November 1821 machte \textsc{Gauss} auch einen geglückten Versuch mit Mondlicht (G.-\textsc{Sch}. Nr. 130, Werke IX, S. 70). Über die ersten Versuche berichtete \textsc{Gauss} an \textsc{Olbers} (G.-O. Nr. 422, Werke IX, S. 467).}
\footnotetext[4]{C. \textsc{Bruhns}, \textit{Johann Franz Encke}. Leipzig 1869. S. 94.}
\clearpage\SourceLeaf{79}\HistoricalHead{72}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent Winkel gaben solche Übereinstimmung, wie sie bei andrer Signalisierung kaum zu erwarten war.

\textsc{Gauss} hat, was nach solchen Erfolgen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup{} nicht Wunder nimmt, auf seine Erfindung hohen Wert gelegt, und in der Tat hat er ein Hilfsmittel geschaffen, das seitdem für alle Tagesmessungen ersten Ranges unentbehrlich geworden ist, indem es gleichzeitig die Arbeit erleichtert und die Genauigkeit erhöht. Es ist auch natürlich, dass den grossen Theoretiker die erste Erfindung auf praktischem Gebiete mit Stolz erfüllte, sogar mit grösserem Stolze, als die später mit \textsc{Wilhelm Weber} gemeinsam verwirklichte erste Anlage eines elektrischen Telegraphen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\endgroup, deren Bedeutung unvergleichlich grösser für die Nachwelt geworden ist.\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Am 15. Juli 1821 schreibt \textsc{Gauss} an \textsc{Lindenau}: »Gestern Nachmittag fing ich, da der Amtmannshau im Schatten lag und das dortige Signal noch nicht vollendet erschien, wieder mit Messung des Winkels zwischen Sternwarte und Hohehagen an; während ich damit beschäftigt war, erhob sich auf einmal unter meinen Kanonieren ein lauter Jubel, und ein zartes glänzendes Sternchen zeigte sich auf dem 37000 m entfernten Bergrücken dem blossen Auge. Die Sichtbarkeit wurde nachher öfters unterbrochen. . . Doch erhielt ich 30 Winkelmessungen zwischen Hohehagen, Signal und Amtmannshau, Heliotrop, unter denen gerade die sich am schönsten machen liessen, wo das Licht mit den blossen Augen garnicht gesehen werden konnte. Noch \textsuperscript{1}/\textsubscript{4} Stunde vor Sonnenuntergang war das herrliche Sternchen mit blossem Auge zu sehen. Etwas schöneres wie diesen Zielpunkt in der späten Abendstunde, wo die Luft ruhig und alle Gegenstände scharf begrenzt waren, kann Ihre Einbildungskraft sich nicht denken.«\par An \textsc{Bessel} berichtet \textsc{Gauss} über die günstigen Erfahrungen mit dem Heliotropen am 26. Dezember 1821 und bemerkt dabei: »Einen sehr wesentlichen Vorzug hat das Heliotroplicht vor jedem andern Signale, worüber ich oft artige Erfahrungen gemacht habe; nämlich das Heliotroplicht sieht man desto besser, je stärker man vergrössert, irdische Signale hingegen (bei grossen Entfernungen) desto schlechter, denn bei letzteren ist es vorzüglich die Blässe, die das Sehen hindert; . . . Die Sache erklärt sich leicht; auch bei der stärksten Vergrösserung bleibt das Heliotroplicht ein Punkt und dessen Licht ist immer dasselbe, aber der Grund ist desto düsterer, je stärker man vergrössert« (G.-B. Nr. 131).}\endgroup\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{\textsc{Gauss} hat auch beim Heliotropen bereits auf den »vielleicht noch wichtigeren Gebrauch eines den Raum so kräftig durchdringenden Mittels zu telegraphischen Signalisierungen im Krieg und Frieden« hingewiesen (Werke IX, S. 465) und zur Verständigung zwischen Beobachter und Heliotropisten eine Zeichensprache verabredet und benutzt (G.-G. 11. 8. 23, Werke IX, S. 382 ff., 395).}\endgroup

Wenn heutzutage der \textsc{Gauss}sche Heliotrop nicht mehr in seiner ursprünglichen Gestalt, sondern in einer einfacheren Konstruktion verwendet wird, so ist doch das Grundprinzip geblieben. Die Vereinfachung wäre zur Zeit, als \textsc{Gauss} dic Gradmessung vornahm, kaum angängig gewesen, hauptsächlich wegen der Schwierigkeit, gutes Spiegelglas zu erhalten, über die er selbst klagt\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\endgroup.\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{G.-G. 19. 5. 1822.}\endgroup

\begin{center}\rule{6em}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{80}\HistoricalHead{73}{R}{DIE EIGENTLICHEN WINKELMESSUNGEN 1821---1823.}\HistoricalFoot{XI\,2 Abh.\ 1.}{10}
\begin{center}\large\textbf{VII. Abschnitt.\quad Die eigentlichen Winkelmessungen (1821---1823).}\end{center}

\textbf{33. (1821) Sternwarte, Meridianzeichen, Hohehagen, Hils, Brocken.} Nachdem das Signal auf dem Hohehagen fertig war, konnten am 24. Juni 1821 die wirklichen Messungen zunächst auf der Sternwarte ihren Anfang nehmen. Da der \textsc{Reichenbach}sche Theodolit noch nicht angekommen war, beobachtete \textsc{Gauss} mit dem von \textsc{Schumacher} entliehenen Theodoliten. Die zweite Station war das nördliche Meridianzeichen, wo vom 13. bis 17. Juli gemessen wurde. Da inzwischen \textsc{Rumpf} den Heliotropen fertig gestellt hatte, konnte er zum ersten Male zu einer Winkelmessung im Grossen verwendet werden. \textsc{Müller} wurde mit ihm nach dem Hils entsandt. Der Versuch fiel günstig aus und es bestand kein Zweifel mehr, dass auch für die Entfernung von 85 km zwischen dem Hohehagen und dem Inselsberg der Heliotrop verwendbar wäre. Den Inselsberg und zwar den Dreieckspunkt der preussischen Vermessung besetzte, wie schon erwähnt wurde, \textsc{Encke} mit dem Vizeheliotropen, während \textsc{Gauss} sich mit dem eigentlichen Heliotropen auf dem Hohehagen aufstellte. Vom 19.---29. Juli wurden auf dem Hohehagen die Richtungen nach dem Inselsberg, der Sternwarte, dem Meridianzeichen und einer grossen Zahl anderer Punkte festgelegt. Auf dem Inselsberge war \textsc{Encke} angewiesen, den Winkel zwischen Hohehagen und einem gut sichtbaren Hilfspunkte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{G.-G. 3. 10. 1823. Werke IX, S. 390.}\endgroup{} zu messen, der später an den Brocken angeschlossen werden sollte.

Die vierte Station war der Hils. Da nur \textls[120]{ein} eigentlicher Heliotrop zur Verfügung stand, musste \textsc{Müller} mit ihm nach einander den Lichtenberg, das Meridianzeichen, den Brelingerberg\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Brelingerberg ist kein Punkt der Gradmessung, sondern nur von Hils und Deister eingeschnitten. Siehe das Folgende.}\endgroup{} und Deister besetzen. \textsc{Gauss} benutzte seinerseits den Vizeheliotropen zu telegraphischen Zeichen, wenn die Station gewechselt werden sollte und zu ähnlichen Zwecken. Vor Beginn der Messungen musste über die Fortsetzung der Arbeiten nach Norden entschieden werden, da zwar vom Hils aus alle Türme der Stadt Hannover sichtbar waren, es aber zweifelhaft blieb, ob einer derselben sich zur weiteren Fortsetzung gut gelegener Dreiecke eignen würde. Zu diesem Behufe reiste \textsc{Gauss} selbst nach Hannover
\clearpage\SourceLeaf{81}\HistoricalHead{74}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent und liess \textsc{Müller} noch weiter nördlich nach der höchsten Erhebung dieser Gegend, dem bei Meinersen gelegenen Wohlenberge gehen. Da von hier aus nur die äusserste Spitze des Marktturmes in Hannover erblickt werden konnte, wurde Hannover als Hauptdreieckspunkt aufgegeben\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{»Ich bemerke hierbei, dass dessen ungeachtet die Lage von Hannover ebenso genau mit bestimmt werden wird, als wenn es ein Hauptdreieckspunkt wäre, sowie ich überhaupt mit den unmittelbar zur Gradmessung gehörenden Beobachtungen auf jedem Standpunkt allezeit, soweit es ohne erheblichen Zeitverlust geschehen kann, alle diejenigen gern verbinde, die für die Geographie des Königreichs nützlich sein können« (Bericht an das Kabinetsministerium 7. Januar 1822).\par
»Der oberste Zweck der Triangulierung als Teil der Gradmessung ist, die Göttinger Sternwarte mit den dänischen Dreiecken zu verbinden, und dazu war es am vorteilhaftesten, die Dreiecke so gross wie möglich einzurichten, und daher die Dreieckspunkte im Allgemeinen auf den höchsten Stellen, die die weiteste Aussicht darbieten, zu wählen. Diese Punkte haben aber grösstenteils kein unmittelbares Interesse für die Geographie des Königreichs. Neben dem Hauptzwecke habe ich jedoch auch für diese meine Operationen überall nach Möglichkeit nützlich zu machen gesucht. Ich habe die Lage der Ortschaften, die in dem Bereich der Hauptdreiecke sich befinden, mit Sorgfalt bestimmt; einige derselben mit einer Schärfe, die der der Hauptdreieckspunkte kaum nachsteht, alle aber mit solcher Genauigkeit, wie nur zu einer Landesvermessung gefordert werden kann. Von Städten nenne ich Hannover, Braunschweig, Celle, Lüneburg, Neustadt am Rübenberge, Burgdorf. Die Anzahl der Dorfkirchtürme, deren Lage genau bestimmt wurde, ist sehr gross. Die Bahn ist gebrochen, diese Ernte, wenn es gewünscht wird, über einen grösseren Teil des Königreichs oder über das ganze auszudehnen« (Arbeitsbericht für 1822).\par
»Ich schnitt überdies auch alle sichtbaren Objekte bei Gelegenheit und ich muss sagen, dass ich dieses Geschäft mit seinen täglichen Ausgleichungen so lieb gewann, dass mir das Bemerken, Ausmitteln und Berechnen eines neuen Kirchturms wohl ebensoviel Vergnügen macht, wie das Beobachten eines neuen Gestirns. Vor Gott ists am Ende auch wohl einerlei, ob wir die Lage eines Kirchturms auf einen Fuss oder die eines Sternes auf eine Sekunde bestimmt haben« (G.-B. Nr. 135).}\endgroup. Die hierauf begonnenen Messungen auf dem Hils unterbrach \textsc{Gauss}, indem er einen Tag nach Göttingen zurückkehrte, um mit \textsc{Müller} wegen der Fortführung nach Norden Rücksprache zu nehmen und um den inzwischen von \textsc{Reichenbach} gesandten Theodoliten zu besichtigen. Dann beendete er die Messungen auf dem Hils, die die Zeit vom 7. bis 27. August in Anspruch genommen hatten.

Am 2. September begab er sich in Begleitung von \textsc{Hartmann} nach dem Brocken, dem letzten Dreieckspunkte dieses Jahres, von wo die Richtungen nach Lichtenberg, Hils, Hohehagen und Inselsberg genommen werden sollten. Zwar hatten Hils und Hohehagen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Das Signal auf dem Hohehagen wurde am Ende des Jahres in Brand gesteckt, wozu \textsc{Gauss} bemerkt: »Glücklich, dass die Heliotrope es entbehrlich machen« (G.-G. 15. 11. 21. \textsc{Gaede} S. 82. G.-B. Nr. 131).}\endgroup{} Signale, aber der weiten Entfernungen wegen sollte auch hier Heliotroplicht verwendet werden, und \textsc{Müller} alle vier Punkte nach einander bereisen. Indessen war das Wetter in der sonst
\clearpage\SourceLeaf{82}\HistoricalHead{75}{R}{DIE EIGENTLICHEN WINKELMESSUNGEN 1821---1823.}\HistoricalFoot{}{10*}
\noindent in dieser Gegend besonders günstigen Jahreszeit so schlecht, dass vom Hohehagen nur selten Licht kam und der Inselsberg innerhalb 14 Tagen nur einmal eine Viertelstunde Sonnenschein hatte. Da für Oktober kein besseres Wetter erwartet werden konnte, kehrte \textsc{Gauss} am 3. Oktober auch wegen des erwarteten Eintreffens des Königs nach Göttingen zurück\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Nach dem ursprünglichen Programm wollte der König die Bibliothek, die Reitbahn und die Sternwarte besichtigen (Brief von \textsc{Müller} 19. 8. 1821).}\endgroup. Die Feldarbeiten hatten mit geringen Unterbrechungen \(5\,{}^{1}\!/_{2}\) Monate in Anspruch genommen und waren bei der verhältnismässig kühlen Witterung des Sommers der Gesundheit von \textsc{Gauss} förderlich gewesen.

Am Schlusse des Jahres (22. November bis 14. Dezember) fuhr \textsc{Gauss} nach Altona, um den \textsc{Ramsden}schen Zenitsektor abzuholen, wobei ihn \textsc{Rumpf} begleitete, um die Verpackung zu besorgen.

\medskip
\textbf{34. (1822) Anwendung der Wahrscheinlichkeitsrechnung.} Dass \textsc{Gauss} sich bei aller Unruhe und Vielseitigkeit seiner Tätigkeit noch mit theoretischen Arbeiten beschäftigt hatte, wobei ihm als einzige Erleichterung eine zufällige Unterbrechung der Vorlesungen im Anfang des Jahres (G.-B. Nr. 127) zu statten kam, ersieht man aus der Veröffentlichung des Aufsatzes: \textit{Anwendung der Wahrscheinlichkeitsrechnung auf eine Aufgabe der praktischen Geometrie} (Werke IX, S. 231). Er ist, worauf die Wahl des Beispiels\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Das die Messungen von \textsc{Caroc} benützte (Werke IX, S. 233).}\endgroup{} schliessen lässt, zunächst für \textsc{Schumacher} bestimmt gewesen und vielleicht durch eine Anfrage von ihm veranlasst werden. Es macht den Eindruck, dass ihm \textsc{Gauss} in dem Begleitschreiben bei der Übersendung seine Herablassung zeigen wollte, wenn er in etwas schroffer Form bemerkt, dass er bei dem Niederschreiben so trivialer Sachen dasselbe unangenehme Gefühl habe, das ihn bei dem Kolleglesen oft begleitet habe\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Im Juni 1821 waren die Astronomischen Nachrichten von \textsc{Schumacher} begründet worden. \textsc{Gauss} zur Mitarbeit aufgefordert antwortet: »Wenn Ihre astronomische Wochenschrift zu Stande kommt, werde ich sie gern nach Vermögen unterstützen. Aber freilich können Sie nie von mir Beiträge erwarten, die viel Raum füllen« (G.-Sch. Nr. 119). Dies war der äussere Anlass zu der Abhandlung von \textsc{Gauss}.}\endgroup.

\medskip
\textbf{35. Lüneburger Heide.} Die Gradmessung war an ihre schwierigste Stelle gelangt, wo sie sich der Lüneburger Heide näherte. Hier fehlt es fast ganz an Höhen, und Waldungen verhinderten weite Sichten. Wie im vor-
\clearpage\SourceLeaf{83}\HistoricalHead{76}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent hergehenden Jahre brach \textsc{Gauss} wieder frühzeitig (28. April) zur Erkundung auf. In Hannover entdeckte er zwar, dass dort Celle sichtbar war, wo \textsc{Müller} im vorigen Jahre von Wohlenberg aus einen falschen Turm eingeschnitten hatte. Aber die Türme in Celle waren völlig unbrauchbar; hingegen fand er \(1\,{}^{1}\!/_{2}\) Stunden nordöstlich von Celle auf einem Plateau bei Garssen, wo ein französischer Signalturm gestanden hatte, einen brauchbaren Punkt, der sich nicht nur mit dem Deister, sondern auch mit Lichtenberg verknüpfen liess. Inzwischen hatte Hauptmann \textsc{Müller} den Brelingerberg von neuem besucht und sich davon überzeugt, dass Lichtenberg von ihm nicht zu erreichen war, so dass er ganz aufgegeben werden musste. Auf dem Falkenberg, wohin sich \textsc{Gauss} dann wandte, war nicht bloss Deister und Garssen zu sehen, sondern auch der Lichtenberg als schmaler Saum über dem zwischenliegenden Gelände erkennbar. Damit wurde nun auch der 1821 von Lichtenberg aus eingestellte Wohlenberg überflüssig, den \textsc{Gauss} als \textsc{Epailly}schen Punkt ausgewählt hatte, wie überhaupt die Verfolgung von \textsc{Epaillys} Spuren seine Entschlüsse oft ungünstig beeinflusste\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Epailly}sche Punkte waren Wohlenberg, Braunschweig, Hannover, Hils, Hohehagen, Deister, Hauselberg, Garssen, Lüneburg, Wilsede, Falkenberg.}\endgroup.

Soweit war alles vortrefflich gegangen, aber die weitere Fortsetzung nach Norden von Garssen und Falkenberg aus machte »unsägliche Schwierigkeiten«. \textsc{Gauss} liess \textsc{Müller} die Gegend westlich von Falkenberg und nördlich davon rekognoszieren, und ging selbst zunächst nach Lüneburg. Während die Erkundung von \textsc{Müller} gar kein Resultat hatte, ergab auch seine eigene, dass es, wenn überhaupt möglich, ungeheuer schwer sein würde, von Lüneburg nach Süden durchzudringen, weil der Süsing\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Nach \textsc{Andrees} Handatlas und der topographischen Übersichtskarte des deutschen Reiches (1\,:\,200\,000) Blatt 58 (Lüneburg) 1904 muss es Süsing heissen, die verschiedentlich vorkommende Bezeichnung Lüsing beruht vielleicht auf unrichtiger Lesung.}\endgroup{} eine undurchdringliche Mauer entgegenstellte. Dagegen hatte er die Genugtuung, die Möglichkeit zweier Dreiecke recht im Herzen der Heide festzustellen: Wulfsode-Hauselberg-Wilsede und Wulfsode-Hauselberg-Falkenberg. Aber er sah weder eine Möglichkeit einer Verbindung mit seinen südlichen Dreiecken, noch fand er eine solche Verknüpfung mit den nördlichen Punkten, bei der er sich beruhigen
\clearpage\SourceLeaf{84}\HistoricalHead{77}{R}{DIE EIGENTLICHEN WINKELMESSUNGEN 1821---1823.}
\noindent mochte. Es war gerade diejenige Stelle, an der \textsc{Epailly} es aufgegeben hatte, ein zusammenhängendes Dreiecksnetz durch die Heide zu legen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\textsc{Epailly}, bei dem Hauselberg und Garssen unverbunden blieben, sagt: »j'eus le désagrément de perdre quinze jours pour reconnaître l'impossibilité de conduire dans cette partie un canevas trigonométrique.« »N'ayant pu pénétrer d'Hanovre vers Ulsen, je sentis que ma seule ressource était de descendre le Weser pour remonter l'Elbe.«}\endgroup.

Am 1. Juni kehrte \textsc{Gauss} durch die Anstrengungen der Reise und die Hitze in seiner Gesundheit angegriffen nach Göttingen zurück, um das Weitere auf eine Zeit zu verschieben, wenn er ein grösseres Personal und vollständigere Instrumente besässe. Er verwandte 14 Tage dazu, um alles für die wirkliche Messung vorzubereiten, zu der er seinen sechzehnjährigen Sohn \textsc{Joseph} als dritten Gehilfen heranzuziehen beschloss\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Werke IX, S. 411.}\endgroup.

Am 17. Juni traf \textsc{Gauss} bereits in Lichtenberg ein, um am folgenden Tage mit den Messungen zu beginnen, die am 8. Juli beendet wurden. Die Richtung nach Falkenberg war sehr durch den eine Woche anhaltenden Moorbrand gestört worden\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Im Arbeitsbericht für 1824 klagt \textsc{Gauss} über die habituell dunstige Beschaffenheit der Atmosphäre, eine Folge des allgemein verbreiteten Moorbrennens. In dem Briefe an \textsc{Gerling} vom 7. 11. 1822, dem ein grosser Teil des obigen Berichtes über die Messungen des Jahres 1822 entnommen ist, erwähnt \textsc{Gauss} noch: »Mein grosser Spiegel, 1 Quadratfuss, war sogar durch den dichten Moorbrandsqualm, der mehrere Quadratmeilen bedeckte, von Lichtenberg bis Falkenberg fast 12 Meilen durchgedrungen, welcher Qualm freilich für die winzigen Heliotropspiegel zu dicht gewesen war«.}\endgroup.

Vom 6. bis 16. Juli wurde die Station Deister bezogen. \SourceUncertain{„}{‚}Hier wurde der älteste Heliotrop benutzt, dessen Rektifikation vermutlich durch unsanften Transport gelitten hatte, um dem Heliotropisten ein Zeichen zu geben, wenn die Richtung gut war. Es wurden in diesem Sommer immer drei Heliotrope gebraucht und noch ein heliotropartig montierter Spiegel zum Telegraphieren. Von Garssen aus leuchtete \textsc{Joseph}, die andern Stationen machte \textsc{Hartmann} sichtbar. Während dieser Zeit hatte \textsc{Müller} die Richtung von Falkenberg nach Wilsede vermittels eines grossen Durchhaus\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{»Wenn ich alle grösseren und kleineren Durchhaue aus den Jahren 1821---1824 zusammen zähle, von solchen, wo vielleicht ein Dutzend Bäume gefällt sind, bis zu den grössten, so mögen etwa 16 oder 17 Durchhaue vorgekommen sein. Der allergrösste, nach der Ausdehnung, war im Becklinger Holz unweit der Strasse von Bergen nach Soltau« (G.-\textsc{Sch}. Nr. 233).}\endgroup{} geöffnet, dessen herrliches Gelingen \textsc{Gauss} um so mehr zur Satisfaktion gereichte, als er die Richtung auf künstliche Art aus seinen Frühjahrsmessungen hatte ableiten müssen. Einen
\clearpage\SourceLeaf{85}\HistoricalHead{78}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}%
\noindent auf dem Wilsederberg gesetzten Signalbaum sah er mitten im Spalt, als er nachher selbst nach Falkenberg kam. Am 18. Juli kam er nach Garssen, wo die Beobachtungen durch das weisse Zelt in Scharnhorst\footnote{G.-G. 5. 9. 1823.\quad Werke IX, S. 389.}, das ihm seine Südseite zukehrte und dadurch das Heliotroplicht sehr schwächte, einen ganzen Tag lang unbrauchbar gemacht wurden. Ehe er Garssen verliess, musste die Verbindung mit Hauselberg ernstlich bedacht werden. Die Richtung ging durch dichtes Holz, zum Teil Buchen und Eichen, und ein Durchhau hätte gewiss mehrere tausend Taler gekostet und dazu war es nicht einmal wahrscheinlich, dass er zum Ziel führen würde, weil das Land dazwischen vermutlich zu hoch oder vielmehr nicht tief genug gewesen wäre. Denn der Hauselberg ist kein eigentlicher Berg, sondern nur ein etwas hohes Plateau und wenn auch alles, was zwischen diesem Punkt und Garssen ist, weniger hoch liegt als diese beiden Punkte, so ist doch in diesen flachen Gegenden die Krümmung der Erde schon ein Hindernis der Verbindung. Es war daher unerlässlich, noch einen Zwischenpunkt zu finden. Nach langem Suchen und als schon fast alle Hoffnung aufgegeben war, fand sich der Punkt bei Scharnhorst, der etwa 40 Fuss höher liegt als Garssen, und von wo der Falkenberg unmittelbar zu sehen war, während Garssen vermittels ein Paar Durchhaue sichtbar gemacht werden konnte; auch war nun wegen der grösseren Nähe und Höhe mehr Hoffnung vorhanden, dass die Richtung Hauselberg-Scharnhorst vermittels eines Durchhaues geöffnet werden könnte (durch das Haassel, das wie eine Mauer auf der Nordseite jede Aussicht abschneidet). Nachdem \textsc{Gauss} nun noch in Garssen die Richtung nach Scharnhorst festgelegt hatte, ging er am 4. August nach Falkenberg ab, und wohnte in Bergen. Die Menge der hier zu machenden Messungen, das im Ganzen nicht sehr günstige Wetter und die Notwendigkeit, ehe er Falkenberg verliess, noch die weitere Fortsetzung nach Nordosten zu sichern, machte, dass er hier fünf Wochen zubringen musste\footnote{Der Aufenthalt zog sich auch länger hin, weil \textsc{Gauss} alle Hauptwinkel gern wenigstens an zwei verschiedenen Tagen mass. Die Stimmung, in der er sich befand, spiegelt sich in dem Briefe vom 23. August 1822 an \textsc{Schumacher} wieder, an den er schreibt: »Noch ist gar kein Definitivplan zu machen, wovon \textls[120]{gewiss} wäre, dass die dabei vorkommenden Schwierigkeiten sich überwinden lassen, wenigstens kein solcher, zu welchem ich mich jetzt schon entschliessen könnte. Möchte doch das ganze Geschäft erst zu Ende sein!« (G.-\textsc{Sch}. Nr. 151).}. Bei der Ungewissheit, ob Hauselberg-Scharnhorst sich durch einen
\endgroup
\clearpage\SourceLeaf{86}\HistoricalHead{79}{R}{DIE EIGENTLICHEN WINKELMESSUNGEN 1821—1823.}
\noindent Durchhau öffnen lassen werde, brauchte er die Vorsicht, auch gleich noch eine Richtung Falkenberg-Breithorn festzulegen, nämlich, nach einem inzwischen aufgefundenen Punkte, von dem Wilsede (aber nicht Wulfsode, was aber nach der Öffnung von Falkenberg-Wilsede nicht sehr wesentlich war) sichtbar war; die Hoffnung einer Verbindung mit Scharnhorst vermittels Durchhau erschien grösser als bei Hauselberg.

Am 7. September verliess \textsc{Gauss} Falkenberg und wandte sich nach Hauselberg\textsuperscript{1}). Leider fand er hier gleich in der ersten Minute, dass das Terrain, auf dem der Haasselwald steht, nicht genug Depression hatte\textsuperscript{2}) und die Zuziehung von Breithorn unerlässlich wurde. Doch wollte er die auf Hauselberg bezüglichen Messungen nicht verlieren und entschloss sich daher, beide Punkte beizubehalten\textsuperscript{3}). Allein um dies zu können, musste auch die durch einen Wald versperrte Linie Hauselberg-Breithorn geöffnet werden. Unter günstigem Wetter und angestrengtester Arbeit wurden indessen in 6 Tagen nicht bloss alle Messungen auf dem Hauselberg absolviert\textsuperscript{4}), sondern es wurde

\vspace{1ex}\noindent\rule{.25\textwidth}{.4pt}\par\vspace{.5ex}
{\footnotesize
1) Auf dem Hauselberge konnte \textsc{Gauss} überhaupt keine Briefe bekommen. Das Quartier schildert er von Barlhof, seinem Wohnort bei Wilsede aus mit Humor: »Ganz so schlecht, wie ich gefürchtet hatte, ist der Aufenthalt hier doch nicht, ohne Vergleich besser, wie in Ober Ohe, von wo ich den Hauselberg und Breithorn bestritt. Dort lebte eine Familie, deren Haupt »\textsc{Peter Hinrich von der Ohe zur Ohe}« sich schreibt (falls er schreiben kann), dessen Eigentum vielleicht 1 Quadratmeile gross ist, dessen Kinder aber die Schweine hüten. Manche Bequemlichkeiten kennt man dort garnicht, z.\,B. einen Spiegel, einen Abort und dergleichen. Gott sei Dank, dass ich den 10tägigen Aufenthalt daselbst überstanden habe, und bei der kühlen meinem Körper zusagenden Witterung recht gut überstanden habe« (G.-\textsc{Sch}. Nr. 157).

2) \textsc{Gauss} bemerkt dazu: »Sie sehen, dass ich immer Calcul und Messung gleichen Schritt halten lasse, und mir die Mittel verschafft hatte, Richtung und Depression von Scharnhorst auf Hauselberg \textls[120]{genau} vorauszuwissen. Ohne diese Verfahrungsart, die mich selten vor Mitternacht zur Ruhe kommen liess, wäre ich bestimmt nicht durchgekommen« (G.-G. 7. 11. 1822).

3) \textsc{Gauss} tröstete sich durch die Erkenntnis: »Dies gibt so vielfältige unschätzbare Kontrollen und am Ende muss jeder gemessene Winkel pro rata beitragen« (G.-G. 7. 11. 1822). »Es wäre zu wünschen, dass man bei jeder Messung \textls[120]{solche} Prüfungen hätte. Es gibt Messungen, wobei die Summen der drei Winkel um \(2''\) bis \(3''\) gewiss unrichtig sind. In der Tat ist die Prüfung vermittelst der Summe der Winkel à la portée von jedermann; die durch Diagonalen ist es weniger, so leicht sie auch für einen Mathematiker ist, und man kann sich der Vermutung nicht erwehren, dass die erstere Prüfung zuweilen dazu gedient haben mag, wenn auch nicht die Beobachtungen zu verfälschen, doch etwas zu \textls[120]{wählen} (man bemerkt eine Tendenz dazu selbst bei \textsc{Delambre})« (G.-B. Nr. 135).

4) Auf dem Hauselberge mass \textsc{Gauss} nur Winkel zwischen Falkenberg, Wilsede (woher \textsc{Hartmann} ihm Heliotroplicht schickte) und Wulfsode und das, was zur Beurteilung der Möglichkeit des Durchhaus nach Eschede (Station Scharnhorst) erforderlich war.\par}
\clearpage\SourceLeaf{87}\HistoricalHead{80}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent auch während dieser Zeit ein steinernes Postament auf Breithorn gesetzt\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Bei der Seltenheit der Steine in der Heide mussten dazu Grabsteine einige Meilen weit hergeholt werden. Auf allen Dreieckspunkten diente ein etwa 3\textsuperscript{1}/\textsubscript{2}—4 Fuss hohes aufgemauertes steinernes Postament zur Aufstellung des Heliotropen und des Theodoliten. Auf der Station Garssen musste wegen der zu kleinen Dimensionen des Postaments der Theodolit etwas verschieden vom Heliotropplatz aufgestellt werden.}\endgroup{} und zugleich der Durchhau von Breithorn nach Scharnhorst durch den Haassel grösstenteils vollendet\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Die beiden Durchhaue von Breithorn nach Hauselberg und von Breithorn nach Scharnhorst hatte Hauptmann \textsc{Müller} mit so viel Präzision durchgeführt, dass, sowie der letzte Baum fiel, die schon aufgemauerten Postamente in der Mitte der schmalen Spalte erschienen (G.-\textsc{Sch}. Nr. 155)\SourceUncertain{.}{,}}\endgroup. Er begab sich daher gleich nach Breithorn, stellte seine Instrumente auf und fing unmittelbar, nachdem der letzte Baum gefallen war, die Beobachtung an. »Dieser Durchhau ist wirklich eine Art von mathematischem Triumph geworden; als der letzte Baum fiel, hatte ich das Scharnhorstpostament zwischen den beiden Vertikalfäden« schrieb \textsc{Gauss} an \textsc{Gerling}. Der eine und grössere Teil der Schwierigkeit war also glücklich überwunden\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Vergl. G.-G. 7. 11. 1822.}\endgroup. Für die weitere Fortsetzung im Norden war schon früher der Timpenberg aufgefunden, der sich mit Wulfsode, Wilsede und Hamburg verbinden liess, so dass hierdurch die Verbindung mit Hamburg schon vollständig möglich war, doch hätte \textsc{Gauss} gern wegen des in Hamburg etwas spitzen Winkels noch die Verbindung Timpenberg-Lüneburg (die durch das Ende des Süsing geht) mitgenommen. Nun konnte zwar vom 18.—21. September in Wulfsode beobachtet werden, aber leider war Lüneburg nicht zu sehen. Deshalb ging \SourceUncertain{\textsc{Gauss}}{\textsc{Gaüss}} am 22. September nach dem Zwischenpunkte Timpenberg, wo er sich überzeugte, dass ein schon begonnener Durchhau nach Lüneburg nicht zum Ziele führte und daher aufgegeben werden musste. Es musste also für dieses Jahr von der Einschaltung eines weiteren Zwischenpunktes abgesehen werden; am 23. und 24. September wurden noch die Messungen in Wulfsode vollendet. Vom 26. September bis 7. Oktober wurden die obgleich sehr zahlreichen Messungen in Wilsede schnell absolviert, wo noch zwei \textsc{Schumacher}sche Punkte Syk und Hohenhorn gesehen und festgelegt werden konnten. Nach Hohenhorn konnte auch von da aus Licht gesendet werden. In Wilsede hat \textsc{Gauss} an einem Tage bei sehr schöner Luft 150 Winkel ohne Heliotroplicht gemessen, was ihm in gleichem Umfange nur noch zweimal während seiner ganzen Beobachtungstätigkeit gelungen ist. Als neunte und letzte Station des Jahres 1822 folgte
\clearpage\SourceLeaf{88}\HistoricalHead{81}{R}{DIE EIGENTLICHEN WINKELMESSUNGEN 1821---1823.}\HistoricalFoot{XI2 Abh. 1.}{11}
\noindent noch Scharnhorst, wo er die Messung des Winkels zwischen Deister und Lichtenberg, da die Tage schon kürzer waren und Vormittags gewöhnlich garnichts scharf zu messen war, auf das nächste Jahr verschob und am 13. Oktober nach dreitägigem Aufenthalt die Arbeiten dieses Jahres abbrach\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Zur Messung dieses Winkels ist es auch später nicht mehr gekommen. Über die Arbeiten dieses Jahres bemerkt \textsc{Gauss} noch zu \textsc{Gerling} in dem Briefe vom 7. 11. 1822, dem die obige Darstellung zum grossen Teile und vielfach wörtlich entnommen ist: »Etwas einfacher hätte sich mein Netz einrichten lassen, wenn ich, was ich jetzt weiss, schon im vorigen Frühjahr gewusst hätte. Es liesse sich nämlich Scharnhorst vermittelst ein paar leichter Durchhaue unmittelbar mit Deister und Lichtenberg verbinden. Auf diese Art hätte also Garssen und Hauselberg ganz wegbleiben können. Aber was jetzt möglich wäre, war damals so gut wie unmöglich. Denn wie hätten diese ganz unscheinbaren Plätze bei Scharnhorst und Breithorn aufgefunden, ihre Brauchbarkeit erkannt und ihre genaue Lage behuf der Durchhaue ausgemittelt werden können, wenn nicht die erzählten Messungen schon vorausgegangen wären? Erlaubt es Zeit und Umstände, so möchte ich sehr gern die Winkel des Dreiecks Lichtenberg---Deister---Scharnhorst noch messen« (siehe vorher). »Die ganze Linie Scharnhorst-Breithorn (11218 Meter) hat keine unübersteigliche Hindernissen um als Basis gemessen zu werden. \textsc{Schumachers} Basis (in anliegender Zeichnung die Linie von Hamburg-Syk kreuzend) hält nicht viel über die halbe Länge«.}\endgroup.

\textbf{36. Preisaufgabe, Theoria combinationis, Pars II.}\quad Nach den Anstrengungen und der Unruhe der beinahe halbjährigen Abwesenheit von Göttingen fand \textsc{Gauss} einen Haufen sehr widerwärtiger Geschäfte zu Hause vor, die seine Zeit zerstückelten und eine freie Geistesstimmung verhinderten.

Um so bewundernswerter ist es, dass er die Preisaufgabe, mit der er sich im vorhergehenden Winter erst ernstlich zu befassen angefangen hatte, bereits im Dezember an \textsc{Schumacher} absenden konnte. Allerdings beschränkte er die astronomischen Beobachtungen in diesem Winter, auch um seine angegriffene Gesundheit nicht durch die Kälte zu gefährden.

Infolge eines eigentümlichen Missverständnisses einer Notiz in der Leipziger Literaturzeitung, wonach von zwei der Kopenhagener Sozietät eingereichten Arbeiten keine des Preises würdig befunden wäre, erbat \textsc{Gauss} am Beginn des Jahres 1823 die umgehende Rücksendung seiner Abhandlung über die Umformung der Flächen, wie er seine Bewerbungsschrift kurz benannte, zumal er keine Abschrift (die \textsc{Schumacher} aber sofort durch \textsc{Nehus} hatte anfertigen lassen) genommen hätte. \textsc{Schumacher} konnte ihn aufklären, dass es sich um eine ganz andre Preisaufgabe gehandelt hatte.

\textsc{Gauss} nahm noch andre theoretische Untersuchungen wieder mit Erfolg auf und konnte im Februar den zweiten Teil der \textit{Theoria combinationis} nach
\clearpage\SourceLeaf{89}\HistoricalHead{82}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent zweijähriger Zwischenzeit dem ersten folgen lassen. Zwei darin enthaltene Aufgaben sind vielleicht mit durch die praktischen geodätischen Arbeiten veranlasst worden. Die eine betrifft die Hinzuziehung einer neuen Beobachtung (Art. 35), die andre eine nachträgliche Gewichtsänderung einer Beobachtung (Art. 36) und zeigt, wie ohne Wiederholung der ganzen Rechnung das Ergebnis verbessert wird.

\textbf{37.} (\textbf{1823}) \textbf{Pläne für Erweiterung der Gradmessung}. Für die Feldarbeiten\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Am 30. März schrieb \textsc{Gauss} an \textsc{Olbers} (G.-O. Nr. 469): »Gar wenig hat gefehlt, dass es mit meinen Gradmessungsarbeiten und allem Ähnlichen auf einmal ganz vorbei gewesen wäre, durch einen Sturz, den ich vor acht Tagen von einem nicht zugerittenen Pferde auf das Pflaster tat. Diesmal bin ich aber buchstäblich noch mit einem blauen Auge davon gekommen, d. i. mit einigen Fleischwunden am Arme, an der Nase und einer Quetschung hart unter \textls[120]{dem} Auge, welches ich allein zum Observieren brauchen kann. Jetzt sind meine Wunden schon ganz wieder geheilt und blos noch einige Regenbogenfarben unter dem Auge übrig. Das Auge selbst ist garnicht affiziert gewesen«.}\endgroup{} standen in diesem Jahr zwei notwendige Ergänzungen im Vordergrunde: der Anschluss an die dänische Gradmessung und die Verknüpfung mit den hessischen Dreiecken. Dass die Messungen im vergangnen Jahre rascher vorgerückt und besser geworden waren, glaubte \textsc{Gauss} der Hilfe seines Sohnes neben der seiner älteren Mitarbeiter zu verdanken\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{»Die wirklichen Messungsarbeiten haben in diesem Jahre vier Monate gedauert, nämlich bis Mitte Oktobers, und während dieser Zeit sind neun Hauptdreieckspunkte absolviert: im Jahre 1821 konnten in einer nicht viel kürzeren Zeit nur fünf vorgenommen werden; dies so viel raschere Fortschreiten ist hauptsächlich der Vermehrung der Zahl der Gehilfen und der Heliotrope zuzuschreiben; allein noch wichtiger ist der daraus erhaltene Gewinn in der Vergrösserung der Genauigkeit der Messungen selbst.« Werke IX, S. 411. »Mein ältester Sohn hat in diesem wie in den beiden vorhergehenden Jahren an den Geschäften teilgenommen und an praktischen Arbeiten so viel Neigung gewonnen, dass er seinen früheren Entschluss, die Rechte zu studieren, aufgegeben hat und als Kadet in unser Artilleriekorps eingetreten ist. Er hat viel Geschick zu praktischen Arbeiten, aber nicht so feurige Liebe zur abstrakten Spekulation, dass ich es hätte gern sehen können, wenn er sich der Mathematik ex professo gewidmet hätte. Jetzt, denke ich, ist er am rechten Platz«. G.-B. Nr. 146.}\endgroup. Mit einem vierten Gehilfen und einem weiteren Heliotrop wäre er seiner Meinung nach noch weiter gekommen, aber man hatte ihm wiederholt die möglichste Kostenersparnis ans Herz gelegt. Immerhin dachte er daran, einen Neffen von \textsc{Olbers}, \textsc{Adolf Kulenkamp}, der bei \textsc{Bessel} studiert hatte, für den Fall anzunehmen, dass sich seine Messungen weiter ausdehnen sollten. In der Tat trug er sich mit dem Plane, seine Triangulation nach Westen zu erweitern, um an die \textsc{Krayenhoff}schen Dreiecke anzuschliessen und auf diese Weise eine Verbindung mit dem englisch-franzö-
\clearpage\SourceLeaf{90}\HistoricalHead{83}{R}{DIE EIGENTLICHEN WINKELMESSUNGEN 1821---1823.}\HistoricalFoot{}{11\textsuperscript{*}}
\noindent sischen Meridianbogen herbeizuführen. Er hielt diese Messungen in Verbindung mit Azimutalbestimmungen in Bentheim oder einem andern westlichen Orte für ebenso wichtig hinsichtlich des obersten Zweckes, nämlich in Rücksicht auf die Gestalt der Erde, als die Breitengradmessung. Nicht geringer wäre der Nutzen für die Geographie des Königreichs Hannover anzuschlagen, wenn die Messungen einen soviel grösseren Teil desselben umfassten. Er legte aber Wert darauf, zu dieser Erweiterung seiner Gradmessung aufgefordert zu werden und bat \textsc{Olbers}, durch seine Beziehungen zu den Bremer Behörden einen solchen Vorschlag in Anregung zu bringen. Eine Beschleunigung dieser Angelegenheit war ihm um so mehr erwünscht, als er fürchtete, dass seine Dreieckspunkte, bei denen fast kein Steinpostament unbeschädigt geblieben war, verloren gehen könnten\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Eine Festlegung oder Sicherung seiner Dreieckspunkte hat \textsc{Gauss} nirgends vorgesehen. Auch auf den Postamenten waren die eigentlichen Dreieckspunkte nicht fixiert. Die Zielpunkte waren zuweilen durch die Kreise, die \textsc{Gauss} durch die drei Fussspitzen des Heliotrops beschrieb, als Zentrum des Kreises erkennbar. Vergl. G.-\textsc{Sch}. Nr. 252.}\endgroup).

\textsc{Olbers} ging darauf ein und erreichte, dass der Bremer Senat durch den Bürgermeister \textsc{Schmidt} bei der Hannoverschen Regierung diese Vermessung beantragte, da sie insbesondere auch für die Stadt Bremen von praktischer Bedeutung war. Bremen erklärte sich bereit, einen Gehilfen zu stellen und da \textsc{Kulenkamps} Bewerbung zurückgezogen wurde, nahm \textsc{Gauss} den ebenfalls von \textsc{Olbers} genannten Studiosus \textsc{Klüver} in Aussicht, der schon in Göttingen bei \textsc{Gauss} gewesen war und vom Bremer Senat begünstigt wurde. Zur Erprobung seiner Brauchbarkeit schlug \textsc{Gauss} vor, ihm die Erkundung des \textsc{Epailly}schen Punktes Haverloh bei Verden zu übertragen. Es handelte sich darum zu entscheiden, ob das Dreieck Haverloh-Wilsede-Falkenberg möglich sei. Dass Bremen, Asendorf und Wilstädt dort sichtbar seien, nahm \textsc{Gauss} ohne weiteres an. Diese Rekognoszierung, an der sich noch der Wasserbauinspektor \textsc{Blohm} aus Bremen mit seinem Bruder beteiligte, blieb zunächst ungenügend. Da wegen \textsc{Schumachers} erst Ende Mai bevorstehender Rückkehr von Kopenhagen nach Altona die Anschlussmessungen bei Hamburg aufgeschoben werden mussten, so entschloss sich \textsc{Gauss}, selbst am 15. Mai nach Bremen zu fahren. Auf dem Wege dahin erfuhr er in Hannover, dass das Ministerium seinen Plänen nichts
\clearpage\SourceLeaf{91}\HistoricalHead{84}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent in den Weg legte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{»Aus den Ausserungen des Geh. Kab.-Rat \textsc{Hoppenstedt} und des Herrn Ministers v. \textsc{Arnswaldt}, die ich heute gesprochen habe, geht hervor, dass die Ausdehnung meiner Messungen nach Westen wohl meinem Gutbefinden überlassen bleibt. Obwohl mir lieber sein würde, ein wirkliches Interesse für die Sache zu finden als bloss, dass man mich machen lässt, so werde ich mich doch einem so nützlichen Unternehmen nicht entziehen«. G.-O. Nr. 476.}\endgroup. Er wollte von einem Turme in Hannover eine grosse Menge von Punkten festlegen, die von Deister aus eingeschnitten waren, was er aber erst später ausführte. Er ging dabei von der Ansicht aus, dass es im allgemeinen viel kürzer, wohlfeiler und schärfer sei, die Türme, die im Innern eines Dreiecks ersten Ranges liegen, durch Schnitte von den Hauptpunkten mit einem »superieuren« Instrument zu bestimmen, als durch ein System von sogenannten Dreiecken zweiten und dritten Ranges mit einem untergeordneten Werkzeuge (G.-O. Nr. 474). Am 19. Mai brach er von dort nach Bremen und Rothenburg\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Beim Butlerberge.}\endgroup\ auf, wo er bis zum 28. blieb. Er durchmusterte besonders die Horizonte der Bremer Türme, während \textsc{Müller} hieran eine längere Erkundungsreise zwischen Bremen und Wilsede anschloss.

\textbf{38. Timpenberg, Niendorf, Lüneburg, Hamburg, Altona, Hannover, Göttingen, Brocken, Hohehagen.} Am 30. Mai 1823 begann \textsc{Gauss} die eigentlichen Arbeiten dieses Sommers und zwar auf dem Timpenberge. In Niendorf, der folgenden Station, die von seinem Aufenthaltsorte Bäzendorf nur durch eine beschwerliche Fusswanderung zu erreichen war, musste die Verbindung mit Timpenberg erst durch einen Durchhau geschaffen werden. Es waren dort 7 Hauptdreieckspunkte zu sehen, die entfernteren darunter, wie Hamburg und Syk aber schwer erkennbar. Am 11. Juni konnte er jedoch nach Lüneburg abgehen, wohin \textsc{Caroc} von Lauenburg aus Heliotroplicht sandte. Es wurde Wilsede, Hamburg, Hohenhorn\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Der Turm in Hohenhorn war nach 1818 umgebaut; alle darauf bezüglichen Messungen mussten deshalb wiederholt werden, da keine feste Marke am Turme bestimmt war. \textsc{Gaede} S. 44, Anm. 108.}\endgroup, Niendorf eingestellt. Bei Gelegenheit dieser Beobachtungen wird erwähnt, dass bei den Heliotropen in den späten Nachmittagsstunden ein Hülfsspiegel verwendet wurde, wie er auch heutzutage benutzt wird. Am 24. Juni wurden die Beobachtungen in Lüneburg abgeschlossen und \textsc{Gauss} konnte nun mit \textsc{Schumacher} in Altona zusammentreffen. Der Michaelisturm in Hamburg\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{»Der in Nindorf, Timpenberg und Lüneburg fast immer bei dem heerrauchigen Zustand der Luft}\endgroup\ erwies sich als eine sehr ungeeignete Station
\clearpage\SourceLeaf{92}\HistoricalHead{85}{R}{DIE EIGENTLICHEN WINKELMESSUNGEN 1821---1823.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{sehr blass aussehende Hamburger Turm hat mich sehr geplagt, ebenso wie der Lüneburger in Hamburg, und im allgemeinen sind die Messungen in jenen Gegenden nicht ganz so scharf wie die früheren, wozu übrigens auch das ewige Schwanken der Türme mit beigetragen hat. Der Michaelisturm in Hamburg ist, so lange ich dagewesen bin, nie ruhig gewesen; die horizontalen pendelartigen Schwankungen gehen oft über \textsuperscript{1}/\textsubscript{2} Minute. Dieser Turm ist von allen meinen Dreieckspunkten als Standpunkt und (den Brocken abgerechnet) auch als Zielpunkt der allerschlechteste gewesen«. G.-G. 27. 7. 1823. Werke IX, S. 382.}\endgroup
\noindent wegen der unsichern und unbequemen Aufstellung, sodass \textsc{Gauss} noch auf einen Tag (27. Juni) nach Blankenese ging und hier 27 Punkte einstellte.

Am 21. Juli rief ihn eine gefährliche Erkrankung seiner Frau nach Göttingen zurück, unterwegs blieb er am 19. Juli in Hannover und machte an diesem einen Tage über 100 Einstellungen von Kirchtürmen und andern Punkten im Hildesheimschen. In der letzten Zeit hatte er verschiedentlich mit \textsc{Olbers} wegen der Rekognoszierungen im Westen korrespondiert, und mit \textsc{Schumacher} verhandelt, dem er sehr dringend riet, von Hohenhorn aus, das \textsc{Schumacher} so wie so noch einmal beziehen musste\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup, Niendorf und Wilsede mit Heliotropen besetzen zu lassen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\endgroup. In Göttingen machte \textsc{Gauss} vom 22. August bis 3. September Messungen, vermutlich zur Bestimmung des Azimutes der Seite Sternwarte (Theodolitplatz 1823) --- Nördliches Meridianzeichen (Werke IX, S. 318. G.-G. 26. 12. 1823).
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Seite 84, Fussnote 3.}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{»Auf den Steinen [in Wilsede und Niendorf] werden die eigentlichen Dreieckspunkte noch recht gut zu erkennen sein und zugleich die Kreise, in welche die Heliotropspitzen zu stehen kommen. Sollte dies aber nicht der Fall sein, so ist in Wilsede das Zentrum des Steinquadrats als Dreieckspunkt anzunehmen; in Niendorf hingegen ist der Dreieckspunkt 10,5 mm östlich, 6,0 mm südlich vom Zentrum zu setzen, wenn man die Seitenflächen von N nach S oder von O nach W gehend betrachtet (was eigentlich nicht genau ist, da die Orientierung 20 Grad abweicht)«. G.-\textsc{Sch}. Nr. 182.}\endgroup

\textbf{39. Endpunkt der Gradmessung.} \textsc{Schumacher} hatte mit seinem Könige eine eingehende Unterredung gehabt, bei der der König viel von Lokalanziehungen sprach und Bedenken gegen Skagen als Endpunkt der Gradmessung äusserte. Ihm schien vielmehr Helgoland geeigneter und eine vortreffliche astronomische Station zu sein. Hierauf nimmt \textsc{Gauss} Bezug, wenn er an \textsc{Schumacher} schreibt: »Wenn gleich Helgoland ein an sich guter Punkt für astronomische Beobachtungen sein würde, so sehe ich doch nicht recht ein, dass ein erheblicher Nutzen für die Gestalt der Erde davon gezogen werden könnte, wenigstens nicht, dass er Skagen entbehrlich macht. Denn die Polhöhe wird nur etwa 54 Grad 12 Minuten sein, also die Amplitude zwischen Göttingen und Helgo-
\clearpage\SourceLeaf{93}\HistoricalHead{86}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent land 2\textsuperscript{1}/\textsubscript{2} Grad, viel zu gering um etwas über die Gestalt der Erde entscheiden zu können, und noch weniger würde in dieser Beziehung die Vergleichung mit Lauenburg, Altona und Lysabbel zu etwas führen, nicht zu gedenken, dass er gar zu weit von den Meridianen dieser Örter abliegt; ebenso wenig aber würde er eine brauchbare Parallelgradmessung geben, weil in dieser Rücksicht der Längenunterschied wieder zu klein ist. Dass aber astronomische Beobachtungen an diesem Platze, nachdem er an die Dreiecke\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{»Was die Verbindung Helgolands mit dem Kontinente betrifft, so glaube ich fast, Ihnen die Untersuchung der Möglichkeit ersparen zu können. Es lässt sich nicht nur mit Wangeroog und Neuwerk verbinden, sondern ist wirklich durch \textsc{Epailly} bereits verbunden, obwohl seine Messungen selbst nicht zu erhalten stehen, also so gut wie nicht vorhanden sind. Auch mit St. Peter, auf der Schleswigschen Küste, hat er die Verbindung als möglich bezeichnet, ebenso wie zwischen St. Peter und Neuwerk«. G.-\textsc{Sch}. Nr. 182.}\endgroup{} geknüpft wäre, als accessorium zu den übrigen, und um über vermutete Irregularitäten ein Erfahrungsdatum mehr zu bekommen, allerdings seinen Wert hätte, gebe ich gerne zu.«

Am 13. September begab sich \textsc{Gauss} nochmals nach dem Brocken\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{»Ihr Ausdruck, wenn ich vom Brocken aus auf Heliotroplicht pointieren wolle und nicht das Häuschen vorzöge etc., scheint auf einiges Missverständnis der Motive, um deren willen ich zum zweiten Male auf den Brocken gehen könnte, hinzudeuten. Die scharfe Bestimmung der Richtung zum Inselsberg ist in der Tat ein Hauptzweck. . . . Dieser eine Grund allein würde mich allein noch nicht wegen des abermaligen Besuches rechtfertigen. Meine Winkelmessungen 1821 nach meinen eigenen Hauptpunkten waren bei dem ambulierenden Heliotrop und ungünstigen Wetter zu dürftig und des Ganzen nicht völlig würdig ausgefallen, daher ich diese durch gleichzeitige Besetzung mit Heliotropen zu wiederholen, sowie nachher auch noch einmal zum Hohehagen und Hils zurückzukehren wünschte«. G.-G. 11. 8. 1823. Werke IX, S. 382.}\endgroup, um die mangelhaften Messungen von 1821 zu wiederholen, obgleich der Widerspruch des Dreiecks Hohehagen-Hils-Brocken von \(3\overset{\prime\prime}{,}7\) zum grossen Teil auf die Messungen auf dem Hils zurückzuführen war. Zugleich konnten die Anschlussmessungen an die hessische Triangulation erfolgen\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textsc{Gerling} an \textsc{Gauss}, 4. August 1823. »Durch die Punkte Inselsberg, Meissner, Herkules wäre dann die Verbindung der hessischen Dreiecke mit Ihrer Gradmessung und der letzteren mit der bayerischen Seite Taufstein-Oberreisig bewirkt, wozu noch der Feldberg kommt, den, wenn ich nicht sehr irre, die Bayern auch in ihrem System haben«.\par »Inzwischen war in dem benachbarten Kurfürstentum Hessen eine trigonometrische Landesvermessung unter der Leitung des Herrn Professor \textsc{Gerling} angefangen, bei welcher die Hauptdreiecke mit ausgezeichnet guten Hilfsmitteln und mit aller erreichbaren Genauigkeit gemessen werden sollten. Eine Verbindung derselben mit den hannoverschen Dreiecken war daher um so wichtiger, weil dadurch diese mit den bayerischen Dreiecken in Zusammenhang kommen mussten, und die in verschiedenen Teilen von Europa}\endgroup, wozu sich \textsc{Gerling} nach
\clearpage\SourceLeaf{94}\HistoricalHead{87}{R}{DIE EIGENTLICHEN WINKELMESSUNGEN 1821---1823.}
\noindent dem Inselsberg begab. Das Wetter war aber sehr ungünstig und \textsc{Gauss} sass gleich zu Anfang 3 Tage im Nebel. Am 27. September verliess er den Brocken und beobachtete nur noch vom 5. bis 16. Oktober auf dem Hohehagen, womit er seine Arbeiten schloss, die ihn in diesem Jahre 2\,\({}^{1}\!/_{2}\) Monat von Göttingen fern gehalten hatten. Nachher wurde das Wetter wieder günstiger; da er aber \textsc{Hartmann} bereits verabschiedet hatte, konnte er nicht mehr die Messungen auf dem Hils wiederholen. Um diese Zeit war auch \textsc{Schumacher} erst zur Absolvierung der Station Hohenhorn gekommen, wo er aber Wilsede und Niendorf nicht beobachtete, weil er niemand dorthin zur Bedienung des Heliotrops senden konnte.

Die Absicht, die \textsc{Gauss} am Beginne der Gradmessung gehabt hatte, Göttingen mit Hamburg durch eine Kette möglichst grosser Dreiecke zu verbinden, hatte sich nicht verwirklichen lassen. Im Gegenteil war das Bild seines Dreiecksnetzes ziemlich verwickelt. Die Kontrolle durch Diagonalen, die zunächst aus Not entstanden waren, brachte allerdings Abwechslung in die Ausgleichung und Befriedigung durch die Sicherheit und die Übereinstimmung der Resultate. Sie war in einer Zeit, wo die Beobachter die Messungen, wenn auch nicht fälschten, so doch im Hinblick auf die Übereinstimmung auswählten, ein nachahmenswertes Vorbild und zeigte eine neue Anwendung der Methode der kleinsten Quadrate. Aber hierdurch wurde die Arbeit vermehrt, die \textsc{Gauss} allein auf sich genommen hatte. Auf den Stationen war er bis Mitternacht am Schreibtisch tätig\textsuperscript{1}), und noch im November beschäftigte ihn die Ausgleichung, die er schon einmal infolge der Aufnahme eines fehlerhaften Stationstableaus vergeblich gemacht hatte\textsuperscript{2}).

\par\vspace{1ex}\noindent\rule{.3\textwidth}{.4pt}\par\vspace{.5ex}
{\small
\noindent ausgeführten Dreiecksmessungen durch ihre Verknüpfung zu einem Ganzen in höherer wissenschaftlicher Beziehung einen vielfach erhöhten Wert erhalten. Jene Verbindung der hannoverschen und kurhessischen Messungen wurde noch im Spätjahr 1823 ausgeführt; letztere sind aber seitdem unvollendet geblieben, obwohl soviel als zu einer notdürftigen Verbindung der hannoverschen mit den bayerischen Dreiecken erforderlich war, nämlich die Messung von wenigstens zwei Winkeln in allen zu der Verbindung nötigen Dreiecken, im Jahre 1823 vollendet ist«. (\textsc{Gauss}, \textit{Die trigonometrischen Messungen im Königreich Hannover, um} 1830, Werke IX, S. 402.)

1) »Fast jeden Abend mache ich eine neue Auflage des Tableaus [bei der indirekten Stationsausgleichung], wo immer leicht nachzuhelfen ist. Bei der Einförmigkeit des Messungsgeschäfts gibt dies immer eine angenehme Unterhaltung« (Werke IX, S. 280, G.-G. 26. 12. 1823).

2) »Ich habe das System meiner Hauptdreiecke in diesen Tagen sorgfältig ausgeglichen, so dass nicht nur die Summe der Winkel jedes einzelnen Dreiecks, sondern auch die Verhältnisse der Seiten in den ge-\par}
\clearpage\SourceLeaf{95}\HistoricalHead{88}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\hspace*{-\parindent}kreuzten Vierecken und Fünfecken genau harmonieren, und zwar ohne alle Willkür, ohne Auswählen, ohne Ausschliessen, alles nach der Strenge der Probabilitätsrechnung. Es sind zusammen 26 Dreiecke, worin alle Winkel von mir selbst beobachtet sind. Die grösste Summe der Fehler ist \(2\overset{\prime\prime}{,}2\) in einem Dreiecke, wo bei einer Seite das Pointieren sehr schwierig war; die nächst grösste ist \(1\overset{\prime\prime}{,}8\). Keine der 76 vorkommenden Richtungen ist bei der Ausgleichung um eine ganze Sekunde geändert; die grösste Änderung beträgt \(0\overset{\prime\prime}{,}813\) bei der oben erwähnten Seite von Nindorf nach Hamburg. Was ich nach meiner neuen Probabilitätstheorie den mittleren Fehler nenne, bei den Richtungen, ist \(0\overset{\prime\prime}{,}48\)« (G.-B. Nr. 140. Werke IX, S. 359). Vergleiche den Brief an \textsc{Bohnenberger}, Werke IX, S. 366. »Ich habe nunmehro die mühsame Ausgleichung meiner sämtlichen Messungen von 1821—1823, so weit sie die Hauptdreiecke betrifft, vollendet, so dass nun nicht nur die Summen der Winkel der einzelnen Dreiecke, sondern auch die Verhältnisse der Seiten in den gekreuzten Vierecken und Fünfecken genau zu einander passen, und zwar nach den strengen Prinzipien der Wahrscheinlichkeitsrechnung, sine ira et studio, und ohne alle Willkürlichkeit« (G.-O. Nr. 484. Werke IX, S. 319).}\endgroup
\textbf{40. Relative Lotabweichung von Altona gegen Göttingen.}\quad \textsc{Gauss} hatte nach Vollendung seiner Ausgleichung die geodätische Breite von Altona von Göttingen übertragen und den erhaltenen Wert \textsc{Schumacher} mitgeteilt. \textsc{Schumacher} stellte nun seine Polhöhenbeobachtungen am \textsc{Reichenbach}schen Kreise in Altona und zum Vergleiche auch vereinzelte am Stutzschwanz und mit dem von \textsc{Lindenau} geliehenen Meridiankreise erhaltene zusammen und fand dadurch, dass die Polhöhe \(5\overset{\prime\prime}{,}2\) kleiner als durch die Übertragung folgte; \textsc{Gauss} äussert sich hierzu am 20. Dezember 1823 (G.-\textsc{Sch}. Nr. 192): »Die Differenz Ihrer mit dem Meridiankreise gefundenen Polhöhe ist sehr merkwürdig. Bestätigt sie sich\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{In der \textit{Bestimmung des Breitenunterschiedes zwischen Göttingen und Altona} (1828) ergab sich der Unterschied \(5\overset{\prime\prime}{,}52\). Werke IX, S. 49.}\endgroup{} demnächst nach oftmaligem Umlegen, wie ich nicht zweifle, so gibt sie einen für mich entscheidenden Beweis des unregelmässigen Fortschreitens der Richtung der Schwere, ohne dass wir dafür einen Grund in der sichtbaren Oberfläche der Erde nachweisen können. Anders aber, däucht mir dürfen wir dies Phänomen nicht aussprechen, und ich kann Ihrem vorigen Briefe\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Schumacher} hatte geschrieben: »Ich habe Ihnen, mein vielverehrter Freund, ein Resultat mitzuteilen, das Sie interessieren wird. Nemlich, dass meine bisherigen Beobachtungen mit dem \textsc{Reichenbach}schen Meridiankreise zeigen, dass das von Ihnen angewandte Aplatissement (ich glaube von Walbeck hergeleitet) nicht auf den Bogen zwischen Göttingen und Altona passt«. G.-\textsc{Sch}. Nr. 190.}\endgroup{} nicht ganz beistimmen, wenn Sie sagen, dass man die Ursache nirgends anders als in der von mir gebrauchten Abplattung suchen könne. Das Ensemble aller Beobachtungen erfordert diese oder eine wenig davon verschiedene Abplattung gebieterisch, und wenn, wie die Erfahrung zeigt, überall
\clearpage\SourceLeaf{96}\HistoricalHead{89}{R}{DIE EIGENTLICHEN WINKELMESSUNGEN 1821---1823.}\HistoricalFoot{XI\,2 Abh. 1.}{12}
\noindent in mässigen Strecken andere Krümmungen sich zeigen, so beweiset dies nur, dass im Kleinen die Erde gar kein Ellipsoid ist, sondern gleichsam wellenförmig von dem die Erde im Grossen darstellenden Ellipsoid abweicht. Es ist dann, wenn man kleine Stücke durch ein individuelles Ellipsoid darstellen will, einerlei, ob man eine andere Abplattung oder andere Hauptachse annimmt, da dies immer nur eine Art von Interpolationsbehelf ist«. Im Anschluss hieran schlug \textsc{Gauss} vor, im Spätsommer 1824 mit dem \textsc{Ramsden}schen Zenitsektor die Breiten der beiden Sternwarten in Altona und Göttingen zu bestimmen. Ausserdem empfahl er, im bevorstehenden Winter gleichzeitige Beobachtungen derselben Sterne an den beiden \textsc{Reichenbach}schen Kreisen anzustellen.

Diese Reihe, die auf eine Stunde Sternzeit beschränkt und auf eine passende Beobachtungszeit gelegt werden sollte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{»Bei dieser Gelegenheit bemerke ich, dass ich im Allgemeinen ungern in den Frühstunden vor Tage beobachte; ich finde meine Augen dann immer viel schwächer, und mag allenfalls lieber bis zwei Uhr aufbleiben, als um 5 oder 6 Uhr aufstehen«. G.-\textsc{Sch}. Nr. 192.}\endgroup, konnte \textsc{Gauss} wegen der Krankheit seiner Gattin und der durch zwei Kollegia ohnehin für die übrigen Arbeiten zerstückelten Zeit nicht sogleich zu Stande bringen. Erst im Januar und Februar des folgenden Jahres, 1824, gelang es ihm, den Plan durchzuführen, und eine Bestätigung des bestehenden Unterschiedes der astronomischen und geodätischen Verbindung der beiden Sternwarten zu erhalten. Die Vergleichung der Göttinger mit der von \textsc{Zach} auf dem Brocken mit einem freilich minderwertigen \textsc{Lenoir}schen Instrumente beobachteten Polhöhe gab eine Abweichung von \(15''\) im entgegengesetzten Sinne für den Bogen Göttingen-Brocken und \textsc{Gauss} konnte nun nicht mehr an dem unregelmässigen Fortschreiten der Schwererichtung zweifeln; er hielt es sogar für möglich, dass bereits eine Entfernung von ein paar hundert Schritten Anomalien zeigen könnte\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Eine etwas undeutliche Frage von \textsc{Schumacher} veranlasste \textsc{Gauss} zu einer allgemeineren Klarstellung: »Ihre Frage, wenn mehrere Punkte eines Netzes astronomisch bestimmt sind, und Amplituden geben, die mit der Rechnung nicht harmonieren, welche dann gelten soll, da Lokalattraktionen sowohl in A als B etc. möglich wären? verstehe ich nicht ganz. Für \textls[120]{jeden} Punkt gilt \textls[120]{die} Polhöhe, die astronomisch gefunden ist, insofern die Beobachtungen alle Vertrauen verdienen. Das Phänomen besteht ja bloss darin, dass die Polhöhen mit den terrestrischen Entfernungen nicht Schritt halten. Durch den Ausdruck \textls[120]{Lokal}-Anziehungen wird däucht mir schon alles in einen falschen Gesichtspunkt gestellt. Das gleichmässige Fortschreiten der Polhöhen setzt voraus, dass die Erde in ihrem Innern regelmässig gebildet sei, und fällt weg, wenn diese Voraussetzung unrichtig ist. Ich finde darin garnichts auffallendes und sehe nicht, warum man}\endgroup. Ausser den zum grossen Teil von \textsc{Hansen} angestellten Zenitstern-
\clearpage\SourceLeaf{97}\HistoricalHead{90}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{blos \textls[120]{örtliche} Störungen annehmen wollte. Meinen Sie aber mit Ihrer Frage, wie man die Polhöhe \textls[120]{anderer} Punkte, d.\,i. solcher, wo \textls[120]{keine} astronomischen Beobachtungen gemacht sind, ansetzen solle, so ist die Antwort leicht: \textls[120]{Es fehlt uns dann durchaus an den nötigen Datis dazu, und wir können nichts weiter tun als eine schickliche Interpolation anwenden.} Eigentlich aber interessiert die genaue astronomische Polhöhe keinen Menschen, als den Astronomen, der wieder an einem solchen Orte Observationen von adäquater Feinheit anstellen will oder angestellt hat. Für jeden bloss menschlichen Gebrauch, wo die grösste Genauigkeit erfordert wird, d.\,i. eine grössere als die astronomischen Anomalien komportieren, soll man die geodätische wahre Lage der Örter gegen einander anwenden». G.-\textsc{Sch.} Nr. 197.}\endgroup
\noindent Beobachtungen in Altona teilte \textsc{Schumacher} auch die Breite von Lauenburg mit, die er aus Beobachtungen am \textsc{Troughton}schen(?) Sektor erhalten hatte. Auch hatte \textsc{Nehus} die Wintermonate benutzt, um mit der Sonne Azimutbestimmungen dort zu machen. \textsc{Gauss} konnte daraus einen Azimutunterschied gegen den geodätischen Wert von \(2\overset{\prime\prime}{,}4\) berechnen.

\textbf{41. Beschäftigung mit Krayenhoffs und anderen Triangulationen.} Im Winter 1823/24 beschäftigte sich \textsc{Gauss}, obgleich er noch keine Entscheidung seiner Regierung über die Fortsetzung der Messungen nach Westen in Händen hatte, eingehend mit den \textsc{Krayenhoff}schen Dreiecken, die er zu seinem Bedauern lange nicht so genau fand, wie er angenommen hatte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{»Entweder muss \textsc{Hr. Krayenhoff} seine Ausgleichungen nicht gehörig gemacht haben, oder seine Winkelmessungen involvieren versteckter Weise viel grössere Fehler als man nach der Prüfung durch die drei Dreiecks- und die Gyruswinkel erwarten sollte, und im letzten Fall ist man berechtigt zu glauben, dass die angegebenen Beobachtungswinkel wenigstens parteiisch gewählt sind, um diese Schliessungen der einzelnen Dreiecke und Tours d'horizon zu erzwingen. Wahrlich, es ist bei geodätischen Beobachtungen noch viel notwendiger, dass uns die Originalmessungen vorgelegt werden, als bei astronomischen, wo so leicht manche Bände voll Beobachtungen gedruckt werden, aus deren Spreu man nie ein Weizenkorn benutzen wird« (G.-\textsc{Sch.} Nr. 192).\par »Selbst \textsc{Krayenhoffs} Messungen sind mir noch nicht detailliert genug bekannt gemacht. Das Tableau von p. 55 bis 86 sollte umständlicher sein und sollte alle Beobachtungen enthalten, denn es ist mir fast zur Gewissheit geworden, dass \textsc{Krayenhoff} ausgewählt hat, um guten Schluss der Winkel zu \(180^0\) und \(360^0\) zu erhalten. Nach diesem Schluss sollte man die Messungen für viel genauer halten, als sie wirklich sind, denn um die Polygone in Übereinstimmung zu bringen, hat \textsc{Krayenhoff} viel grössere Änderungen anbringen müssen, zum Teil im nordöstlichen Teil ganz barbarische Änderungen. Vergleichen Sie z.\,B. die beobachteten Winkel pg. 83 mit denen, die er in seinen Definitiv-Tableaus zu Grunde legt .\ .\ .\ .\ Freilich hat er im NW-Teil mit einem kleinen Kreise observiert, aber woher immer die guten Schlüsse der einzelnen Dreiecke und des Gyrus horizontis. Und \textls[120]{solche} Fehler sind doch auch an einem kleinen Kreise, den er noch dazu parfaitement exécuté nennt, nicht zu verzeihen; und höchst befremdend ist die Parallaxe, worüber er pag. 17 klagt; warum stellte er denn die Fäden nicht in den Brennpunkt, oder wenn keine Stellung der Fäden bei dem Instrument möglich war, warum liess er denn keine Vorrichtung dazu machen? Dies ist, deucht mir, ganz unverzeihlich. Im südlichen Teil \textls[120]{scheinen} zwar so grosse}\endgroup. Er hatte sich sodann
\clearpage\SourceLeaf{98}\HistoricalHead{91}{R}{DIE EIGENTLICHEN WINKELMESSUNGEN 1821---1823.}\HistoricalFoot{}{12\textsuperscript{*}}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent Fehler nicht vorzukommen, doch auch grössere, als man nach Schluss der Dreiecke und des Gyrus erwarten sollte. Es ist wenigstens ein Glück, dass \textsc{Krayenhoffs} Netz in sich selbst so viele verräterische Prüfungen darbietet. Aber was soll man von Messungen denken, wo ohne Polygone und ohne Diagonalen bloss eine Reihe Dreiecke fortläuft, wenn man Ursache hat, die Aufrichtigkeit und Unparteilichkeit der Beobachter in Zweifel zu ziehen. Der Kalkul des sphärischen Exzesses ist gar zu leicht und es daher zu verführerisch, wenn auch nicht zu verfälschen, doch \textls[120]{auszulesen}, was in den Kram passt. Die Verbindung meiner Dreiecke mit den französisch-englischen \textls[120]{blos} über Ostfriesland scheint mir nach obigem sehr bedenklich, am besten wäre es wohl, zugleich bei Bentheim und Jever anzuschliessen« (G.-O. Nr. 486).}\endgroup
\noindent auch um die Dreieckmessungen von \textsc{Eckhardt}, \textsc{Bohnenberger}, \textsc{Soldner} und \textsc{Littrow} bemüht, um eine zusammenhängende Kette von Lysabbel bis Mailand oder Wien, oder gar bis an die türkische Grenze berechnen zu können. Aber alle waren sehr zurückhaltend mit der Mitteilung ihrer Resultate (selbst \textsc{Gerling} war in dieser Beziehung sehr vorsichtig\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{»Selbst \textsc{Gerling} hat mir zwar alle seine Messungen mitgeteilt, aber mit grosser Ängstlichkeit und mit der Bitte, ja keine Zahl öffentlich bekannt zu machen, oder mir merken zu lassen, dass er sie geschickt, weil man das in Cassel sehr übel auslegen würde« (G.-.O Nr. 486).}\endgroup). Nur der Regierungsrat \textsc{Eckhardt} schickte ihm die Darmstädter Hauptdreiecke, die \textsc{Gauss} sogleich zu berechnen begann. Er erhielt dabei ein merkwürdiges Resultat, über das er an \textsc{Schumacher} noch nichts schreiben wollte, während er \textsc{Olbers} zwei Tage später einige Angaben im Vertrauen kommunizierte\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{»Die Darmstädtischen Dreiecke habe ich an die Punkte Feldberg-Dünsberg, wie sie ohne alle Interrogation \textsc{Müffling}scher Messungen bloss aus den \textsc{Gerling}schen (immer zuletzt nach \textsc{Schumachers} Basis) bestimmt sind, angeschlossen und bis Mannheim berechnet. Hier weicht nun die Darmstädter von \textsc{Eckhardt} gemessene Basis von meiner Rechnung im Logarithmen nur 2 Einheiten ab, während \textsc{Müffling} durch seine Dreiecke einen ganz enormen Unterschied von der Seeberger Basis fand.\par Die Seite Amöneburg-Dünsberg, aus \textsc{Eckhardts} Winkeln berechnet, weicht 391 Einh. im Log. von dem Werte ab, den sie nach \textsc{Müfflings} Dreiecken erhält (das Absolute immer auf einerlei Basis gegründet). Schon bei der Lage des Herkules findet sich ein in geodätischer (wenn gleich nicht in astronomischer) Rücksicht merklicher Unterschied, ob ich ihn bloss auf \textsc{Gerlings} und meine Messungen oder auf die \textsc{Müffling}schen gründe, ungefähr 2 m. (Die vorstehenden Notizen bitte ich als im Vertrauen kommuniziert zu betrachten.)« (G.-O. Nr. 487.)}\endgroup.

Einen Bericht und ein Gutachten, das er im Januar nach Hannover schickte, begleitete \textsc{Gauss} mit einer Karte, die alle bisherigen dänischen, hannoverschen, hessischen, einen Teil der preussischen und sämtliche \textsc{Krayenhoff}schen Punkte enthielt. 200 Punkte waren darin nach genau berechneten Koordinaten eingetragen. \textsc{Gauss} erwartete von dieser Eingabe einen Erfolg für die Genehmigung seiner weiteren Arbeiten, an deren Übernahme ihm offenbar viel lag (G.-O. Nr. 487).
\clearpage\SourceLeaf{99}\HistoricalHead{92}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
Im Juli 1823 hatte er (durch \textsc{Hornemann}) die offizielle Anzeige erhalten, dass ihm der Preis der Kopenhagener Sozietät zuerkannt sei. Die Krankheit seiner Frau, die dadurch bedingten Veränderungen in seinem Hausstande und einige bedeutende Verluste hatten seine Finanzen so derangiert, dass er den Luxus, eine Medaille aufzubewahren, sich nicht verstatten durfte, sondern \textsc{Schumacher} bat, sie in bares Geld zu verwandeln (G.-\textsc{Sch.} Nr. 180). Er hatte damals Aussicht gehabt, einen Ruf nach Berlin zu erhalten, der eine Verbesserung seiner Lage gebracht hätte. So hat auch bei der Erweiterung des Gradmessungsunternehmens der Grund eines kleinen pekuniären Vorteils ihm das Opfer erleichtert, als das er immer wieder die Beschäftigung mit Arbeiten ansah, die ihn aus der ungestörten Geistesverfassung herausrissen, deren er für theoretische Untersuchungen bedurfte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{»Wie die Sachen einmal liegen, darf ich eine Unternehmung nicht abweisen, die obwohl mit tausend Beschwerden verbunden und vielleicht aufreibend auf meine Kräfte wirkend, doch reell nützlich ist, die freilich auch von andern ausgeführt werden könnte, während ich selbst unter günstigeren Verhältnissen etwas besseres täte, allein die bestimmt, wenn ich sie nicht auf mich nehme, gar nicht zur Ausführung kommen würde; endlich, auch das darf ich Ihnen nicht verhehlen, eine Sache, die in etwas das Missverhältnis ausgleicht, welches zwischen meiner Diensteinnahme — derselben anno 1824, wie sie 1810 unter \textsc{Jérome} festgesetzt wurde — und den Bedürfnissen einer zahlreichen Familie stattfindet« (G.-B. Nr. 143).}\endgroup.

\bigskip
\begin{center}\rule{8em}{.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-99b}{}\HistoricalHead{92}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begin{center}\textbf{VIII. Abschnitt.\quad Ausdehnung der Gradmessung nach Westen.}\end{center}
\textbf{42.} (\textbf{1824}) \textbf{Falkenberg, Elmhorst, Bullerberg, Bottel, Brüttendorf, Bremen, Garlste, Brillit, Zeven, Steinberg, Bottel, Litberg, Wilsede.} Am 15. Februar ging das Reskript des Grafen \textsc{Münster} ein, und am 8. März wurde \textsc{Gauss} durch das Kabinetsministerium mit der Fortsetzung der Gradmessung betraut. Da \textsc{Müller} und \textsc{Hartmann} vor Beendigung des Militärschulkursus Hannover nicht verlassen konnten, wurde der Beginn der Messungen bis nach Ostern\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{18. April.}\endgroup{} verschoben. Auch auf \textsc{Olbers} Rat sollte eine sorgfältigere Erkundung vorangehen, die \textsc{Gauss} anfangs einem Manne, der viel Eifer und Geschicklichkeit gezeigt hatte, dem Konrektor \textsc{Köhler} in Ilfeld übertragen wollte, zu der aber schliesslich \textsc{Klüver}, der in Bremen zur Vorbereitung des künftigen Katasters
\clearpage\SourceLeaf{100}\HistoricalHead{93}{R}{AUSDEHNUNG DER GRADMESSUNG NACH WESTEN.}
\noindent in Aussicht genommen war, bestimmt wurde. Durch seine bewundernswerte Beweglichkeit und viele Anstelligkeit ist er dann \textsc{Gauss} auch nützlich gewesen.

Am 18. Mai brach \textsc{Gauss} nach Visselhövede auf, um auf dem Falkenberge, wo er bereits 1822 beobachtet hatte, an die Seite Falkenberg-Wilsede seiner Meridianmessung anzuschliessen. Er liess Wilsede durch Leutnant \textsc{Hartmann} mit einem Heliotrop besetzen, um zugleich für \textsc{Schumacher}, falls dieser in Hohenhorn die beabsichtigten Messungen ausführte, Licht zu senden. Da in diesem Jahre 4 Heliotrope zur Verfügung standen, konnten die Arbeiten rascher fortschreiten. In den 3 Tagen vom 21.---23. Mai wurde Falkenberg fertig und \textsc{Gauss} konnte auf dem neuen Punkt Elmhorst beginnen, der der einzige war, auf dem Falkenberg und Wilsede gleichzeitig sichtbar waren. Da der verwünschte Moordampf ihm die Aussicht behinderte, nahmen die Beobachtungen die Zeit vom 24. Mai bis 5. Juni in Anspruch. Ein hochstämmiges Gehölz, von dem Elmhorst eingeschlossen war und auch den Namen hatte, machte für alle übrigen Richtungen Durchhaue erforderlich. Besonders lag es \textsc{Gauss} an der Freilegung des Litberges; er hatte \textsc{Müller} die Richtung von dort nach Elmhorst genau angeben können. Indessen hinderte unerwarteter Weise hernach eine Baumgruppe in 3 Meilen Entfernung die Sicht, aber \textsc{Klüver} fand durch seine Geschicklichkeit im Klettern und sein scharfes Auge schnell die störenden Bäume heraus. Auch nach dem Bullerberge, den \textsc{Gauss} als dritten Standpunkt gewählt hatte, war die Anlage einer Schneise notwendig. Auf dieser Erhebung beobachtete \textsc{Gauss} vom 7.---18. Juni. Er entwarf nun eine Skizze, die noch die Punkte Litberg, Brüttendorf und Bottel enthielt, von denen die beiden letzteren mit Bremen ein Dreieck bilden konnten. Es kam aber dabei noch auf einen grossen Durchhau an, --- den grössten, der bei seinen Messungen bis dahin vorgekommen war, --- der die 27 km von einander entfernten Punkte Brüttendorf und Litberg verbinden sollte. Durch seine Ausführung wurde allerdings der Bullerberg überflüssig; da er aber einmal verwendet war, sollte er auch beibehalten werden. Durch die Seite Litberg-Elmhorst war ein neuer Übergang von der Seite Falkenberg-Breithorn auf die Seite Hamburg-Hohenhorn gewonnen, indem dadurch die kleinen Dreiecke der früheren Messung im Westen umgangen wurden\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Das 2. Stück des X. Bandes der Corr. astr. enthielt in einem anonymen M. U. A. d. l. G. ge-}\endgroup).
\clearpage\SourceLeaf{101}\HistoricalHead{94}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent Durch die drei Seiten Bremen-Brüttendorf, Bremen-Eversen und Brüttendorf-Litberg hoffte \textsc{Gauss}, im Falle noch die Verbindung Brüttendorf-Eversen möglich wäre, weiter zu kommen. Eine Erkundung, ob auf dem Brüttendorfer Felde Bremen und Wilsede an einem und demselben Punkte gesehen werden könnten, liess sich bei dem stets herrschenden Moorrauch nicht ermöglichen und \textsc{Gauss} beabsichtigte, Schritte zu tun, um Verbote des Moorbrennens zu erwirken\textsuperscript{1)}. Er bedauerte, an Stelle des Bullerbergers nicht Höperhoven ge-

\medskip\noindent\rule{.3\textwidth}{.4pt}\par
\begingroup\small
\noindent zeichneten Briefe eine Stelle (p. 164): Les points trigonométriques entre Hambourg et Celle sont très-mal choisis, quoiqu'il faille convenir, que ce terrain est très-chicaneur; on aurait dû ériger des tours d'observation de 80 à 100 pieds de hauteur, comme on en a construit sur l'Ettersberg près Weimar. Selon mon avis la triangulation du général \textsc{Krayenhoff} me semble sous tous les rapports la plus parfaite etc. (G.-O. Nr. 508). \textsc{Gauss} konnte sich nicht entschliessen, einem so arroganten Menschen zu antworten, »dessen ganze Weisheit darin zu bestehen scheint, den Wert eines Dreieckssystems nach dem Vorkommen von spitzen Winkeln zu beurteilen in der Art wie die einfältige Bemerkung eines gewissen \textsc{Beigel} in der Monatlichen Correspondenz VIII, pag. 114« (G.-B. Nr. 147). \textsc{Beigel}s Bemerkung war: »Die Möglichkeit eines beträchtlichen Fehlers lag schon in dem schlechten Dreiecke, das zur Verbindung der gemessenen Basis mit der Triangelreihe diente [bei \textsc{Maupertuis}] und aus folgenden Winkeln bestand: \(9^0\,22'\,0''\), \(77^0\,31'\,50''\), \(93^0\,6'\,10''\)«.

»Es bedurfte nur geringen Nachdenkens, um einzusehen, dass dieser Vorwurf ganz abgeschmackt ist. Nur dann ist ein solches Dreieck geradezu verwerflich, wenn man dasselbe gebrauchen \textls[120]{muss}, um von der kleinen Seite auf eine der grossen überzugehen oder umgekehrt, obwohl das letzte auch wieder nur dann zu tadeln ist, wenn von dieser kleinen Seite nachher wieder zu grossen fortgeschritten wird. --- In allen anderen Fällen ist ein solches Dreieck nur darum von geringerem Wert, weil man damit auf einmal nicht viel weiter kommt. Der Nachteil hat aber nicht viel zu bedeuten, und jeder wird ja von selbst so klug sein, da, wo er gleich einen grossen Schritt machen kann, nicht erst ohne wichtige Gründe einen kleinen zu machen. Auf die Art erklären sich die zum Teil kleinen Winkel in meinem System leicht. . . . Allemal ist die Genauigkeit eines Übergangssystems leicht zu berechnen. Z. B. wenn durch 3 Dreiecke von \(AB\) auf \(AC\) überzugehen ist, so setze man \((\mathrm{ctg}\,a^2+\mathrm{ctg}\,b^2)+(\mathrm{ctg}\,c^2+\mathrm{ctg}\,d^2)+(\mathrm{ctg}\,e^2+\mathrm{ctg}\,f^2)=S\). Alsdann ist das Gewicht, welches der Differenz der Logarithmen von \(AB\) und \(AC\) beizulegen ist, umgekehrt dem \(S\), oder die Genauigkeit dem \(\sqrt{\dfrac{1}{S}}\) proportional. . . . . Sie sehen also, dass die eingeschobenen kleinen Dreiecke die Genauigkeit vergrössern. Werden \textls[120]{alle} Messungen zugleich benutzt, so wird die Genauigkeit sehr viel grösser, aber ihre Bestimmung ist dann altioris indaginis« (G.-O. Nr. 511). »Die starken Linien [in einer Zeichnung] zeigen, wie nunmehr der Übergang von meiner Seite Falkenberg - Breithorn zu der dänischen Hamburg-Hohenhorn gemacht werden kann, die schwachen östlichen, wie er 1822 und 1823 gemacht ist; die Genauigkeit des letzteren ist zwar wegen der vielfach kontrollierenden Verknüpfung etwas grösser als bei dem neuen, der, ohne dass der alte schon vorhergegangen wäre, gar nicht hätte ausgemittelt werden können; indessen wird der Unterschied der Genauigkeit nicht bedeutend sein, und da natürlich der neue \textls[120]{nicht} für den alten substituiert wird, sondern \textls[120]{alle} Messungen pro rata zu den Endresultaten kontribuieren müssen, so wird die Genauigkeit etwa verdoppelt werden« (G.-O. Nr. 511).

1) \textsc{Gauss} ging mit dem Gedanken um, sich an die Landdrostei in Stade zu wenden und bat \textsc{Olbers} um ein Gutachten über die Schädlichkeit des Moorrauchs, an der aber \textsc{Olbers} zweifelte (G.-O. Nr.509. 510).
\par\endgroup
\clearpage\SourceLeaf{102}\HistoricalHead{95}{R}{AUSDEHNUNG DER GRADMESSUNG NACH WESTEN.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{»Die Stelle, wo ich als erklärter Anhänger der Meinung, der gewöhnlich mit Heerrauch bezeichnete Nebel sei nichts anderes als Moordampf, genannt bin, steht in \textsc{Okens} Isis 1829 S. 343. Ich will gern zugeben, dass auch aus andern Ursachen Nebel entstehen können, die stinken; allein der Moorrauch hat einen so eigenen Geruch, dass, wer lange am Herd desselben gewesen ist und einen feinen Geruchssinn hat (was \textls[120]{leider} mein Fall ist, da gewöhnlich mehr widerliches als angenehmes vorkommt) ihn auch in grösserer Verdünnung wiedererkennt: mit Gewissheit kann ich übrigens hinzusetzen, dass \textls[120]{ich} keine Erfahrungen eines anderen riechenden Nebels gemacht habe, sondern dass jeder riechende Nebel, den \textls[120]{ich} gerochen habe, diesen spezifischen Geruch hatte und stets mit Umständen begleitet war, die jener Voraussetznng nicht nur nicht widersprachen, sondern meistens die Wahrscheinlichkeit sehr erhöhten, oft kaum einen Zweifel übrig liessen« (G.-G. 6. 5. 1831).}\endgroup
\noindent wählt zu haben, da der Höpenhovener Berg ihm auf dem Bullerberge Bremen verdeckte, andrerseits dort auch Wilsede entgegen der Versicherung von \textsc{Müller} und \textsc{Klüver} wahrscheinlich sichtbar war.

Endlich wurde ein Punkt bei Brüttendorf gefunden, wo Bremen, Bullerberg und Wilsede zugleich sichtbar gemacht werden konnten, und ebenso ein Punkt auf dem Everser Felde\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Bottel, im folgenden mit Eversen bezeichnet, s.~a.~u.}\endgroup, von wo die Richtungen nach Wilsede, Bullerberg, Brüttendorf und Bremen genommen werden konnten. Die Verbindung mit Bremen sollte sich auf die Seite Wilsede-Elmhorst stützen. Aus dieser folgte Wilsede-Bullerberg, von dieser war der Übergang zu Eversen-Brüttendorf entweder vermittelst Wilsede-Eversen oder Bullerberg-Eversen oder Bullerberg-Brüttendorf gedacht, oder vielmehr nicht auf einem einzelnen dieser vier Wege, sondern aus der Verbindung aller Messungen in dem vollständigen Viereck. Von Brüttendorf-Eversen sollte dann Bremen erreicht werden. Wenn aber --- was auch eintrat --- der Durchhau von Brüttendorf nach Litberg gelang, so ergab sich eine noch viel einfachere Verbindung: Hamburg-Wilsede, Wilsede-Litberg, Wilsede-Brüttendorf, Wilsede-Eversen, Brüttendorf-Eversen usw. Durch die Messungen von 1822, 1823, 1824 war \textsc{Gauss} im Stande, die Richtung des Durchhaus auf einige Sekunden genau anzugeben\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{G.-O. Nr. 511.\quad G.-\textsc{Sch}. Nr. 215.}\endgroup.

\textsc{Gauss} blieb in Rotenburg wohnen, als er die Messungen auf dem Bullerberge beendet hatte und begann auf dem \(1\,{}^{1}\!/\!_{2}\) Meilen von Rotenburg entfernten Everser Plateau oder richtiger Ahauser Feld und offiziell sogenannten Bottel zu beobachten. Er hätte schon damals den weit höheren Steinberg vorgezogen, wenn er die später durchgeführte Freilegung der Richtung nach Wilsede für möglich gehalten hätte.
\clearpage\SourceLeaf{103}\HistoricalHead{96}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
Auf dem Bottel hielt er sich vom 19. bis 24. Juni auf; \textsc{Müller} befand sich gleichzeitig in Brüttendorf, um den Wald nach dem Litberg hin zu durchbrechen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{»Ohne dass solche Messungen vorangegangen wären, würde ein solcher Durchhau ganz unmöglich gewesen sein, oder er hätte an Zeit und Geld wenigstens beinahe so viel gekostet, wie jene Messungen zusammen; auch abgesehen davon, dass man ohne die vorgängigen Arbeiten garnicht darauf hätte kommen können, gerade diese Plätze zu wählen, da namentlich das Brüttendorfer Feld eine unscheinbare zur Erbauung von 100 Fuss hohen Türmen gar nicht besonders einladende Gegend ist. \textsc{Epailly} war von Bremen aus mit seinen Messungen nach O und NO nicht weiter gekommen als \textsc{Wilstedt} und \textsc{Haverloh} und erklärte die gerade Verbindung mit Hamburg für unmöglich, obgleich er den Vorteil hatte, dass er sich keine Bedenken machte, in der Luft auf hohen Signaltürmen zu beobachten, während ich von Anfang an mir zum Prinzip gemacht habe, dies \textls[120]{nicht} zu tun, oder höchstens für einen Notfall aufzusparen, wo durchaus auf andre Weise nicht durchzukommen wäre. In der Tat ist der Modus, den \textsc{Zach} [oder eigentlich der Anonymus in \textsc{Zachs} Journal, siehe oben] mir anrät, insofern der leichteste, als dabei gar keine Geistestätigkeit erfordert wird, sondern nur, dass man Zeit, Geld, viel Geld, oft ganz vergeblich aufgewandtes Geld nicht achtet und auf Genauigkeit Verzicht tut. Hätte ich von 1822 an nach seinem Rat agiert, so würde ich die doppelte Zeit und die dreifachen Kosten verbraucht haben, um am Ende die halbe Genauigkeit zu erreichen« (G.-O. Nr. 511).}\endgroup, \textsc{Klüver} sollte ihn unterstüzen und gleichzeitig Heliotroplicht nach dem Bottel senden. Als \textsc{Gauss} am 27. Juni nach Zeven kam, fand er den Durchhau schon offen, dessen Richtung nur \(2''\) von der Vorausberechnung differierte. Aber nach Westen bot sich schlechte Aussicht, weiter zu kommen und \textsc{Joseph Gauss} musste mit \textsc{Müller} die Gegend von Bremervörde bis Hambergen und dann nach Worpswede und Wilstadt hin rekognoszieren. \textsc{Gauss} hätte am liebsten Bremen als Hauptdreieckspunkt ganz aufgegeben, da der Ansgariusturm ein schlechter Zielpunkt und noch schlechterer Standpunkt sein würde\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{»Vermutlich werden auf dem Turm selbst erst mehrere Vorkehrungen gemacht werden müssen, eine Art Befriedigung in der Laterne, eine Art Kreuz zwischen den Pfeilern der Laterne, unabhängig vom Fussboden, um den Heliotrop und demnächst den Theodolithen darauf zu stellen. Da die Laterne, so viel ich mich erinnere, nur sehr eng ist, so wird der Heliotrop selbst oft und lange im Schatten sein, und daher fast immer doppelte Reflexion angewandt werden müssen. Wie unendlich grosse Vorzüge haben die Plätze zu ebener Erde!« (G.-O. Nr. 512.)}\endgroup. Aber trotz ungünstiger Sicht schnitt er sogleich von Brüttendorf aus Neugierde ein paar mal Bremen ein, das er vorher vom Bottel aus beobachtet hatte, und fand dadurch aus einer vorläufigen Rechnung seine Lage um etwa 7 m nördlich und ebenso viel westlich von der Stelle, die er aus seinen eigenen, \textsc{Epaillys} und \textsc{Krayenhoffs} und wieder \textsc{Epaillys} Messungen geschlossen hatte. Er war davon nicht sehr befriedigt; als aber \textsc{Olbers} irrtümlich \(7''\) statt 7 m gelesen hatte, wurde \textsc{Gauss} zu einer ausführlichen Darlegung
\clearpage\SourceLeaf{104}\HistoricalHead{97}{R}{AUSDEHNUNG DER GRADMESSUNG NACH WESTEN.}\HistoricalFoot{XI2 Abh. 1.}{13}
\noindent seiner Ansichten über die Genauigkeit astronomischer und geodätischer Messungen veranlasst (G.-O. Nr. 521):

»Durch meine Prüfung der \textsc{Krayenhoff}schen Dreiecke in NO von Holland von deren Schlechtigkeit überzeugt und die Genauigkeit der \textsc{Epailly}schen Messungen nicht kennend, hatte ich mich allenfalls auf einen Unterschied von 30 m—40 m gefasst gemacht. Auch die 7 m würden mir, wenn ich die ganze Kette selbst gemessen hätte, noch viel zu viel sein; wäre aber wirklich ein Unterschied von \(7''\) N und W gewesen, also die Lage über 250 m unrichtig, so würde ich nicht anstehen zu erklären, dass entweder \textsc{Krayenhoffs} oder \textsc{Epaillys} Messungen oder beide keinen Dreier wert wären. Es ist mir nicht recht klar, wie Sie jenen vermeinten Unterschied von \(7''\) mit dem von \(6''\) bei Altona in Vergleich stellen; bei letzterem Orte war die \textls[120]{astronomische} Lage von Altona (\(\ast\) Lage der Vertikalen daselbst gegen die Erdachse und eine bestimmte Anfangs-Meridianebene) um \(5''\) oder \(6''\) abweichend von dem, was aus der astronomischen Lage von Göttingen gefolgert war. Bei Bremen hingegen war die Lage gegen Göttingen bloss geodätisch zweimal bestimmt, einmal auf einem ungeheuer langen Wege und einmal auf einem kurzen. Grösserer Klarheit wegen könnte man 3 Arten, die Lage eines Ortes anzugeben, unterscheiden:

1) Die geodätische, indem ich z. B. sage, dass Bremen auf dem langen Wege 173065,8 m nördlich und 76342,5 m westlich von Göttingen gefunden, auf dem kürzeren aber einstweilen 173073,6 m und 76348,5 m. Da die Erde kein Planum ist, so ist eigentlich erst noch zu erklären, wie dies nördl. und westl. zu verstehen ist. Man kennt den gewöhnlichen (unrichtigen) Sprachgebrauch: Abstand vom Meridian und Perpendikel. Meine Zahlen sind eigentlich etwas anderes, nur Analoges, allein eine gründliche Erklärung ist in der Kürze nicht möglich.

2) Die geodätisch-astronomische oder pseudo-astronomische Lage, wenn man die geodätischen Messungen auf ein regelmässiges Ellipsoid appliziert und danach die Breiten- und Längen-Unterschiede angibt. Ich kann hier Bremen nicht als Beispiel anführen, da ich die in dieser Form sich darauf beziehenden Zahlen gar nicht bei mir habe. . . .

Man kann diese beiden Arten nur wie \textls[120]{eine} betrachten, wobei gleichsam nur die Form verschieden ist, aber wesentlich verschieden ist.
\clearpage\SourceLeaf{105}\HistoricalHead{98}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
3) Die wirklich astronomische Lage, die ich oben (bei \(*\)) definiert habe. Nach allen neueren Erfahrungen hält diese garnicht Schritt mit 2) und es gibt kein Mittel, sie zu finden als wirkliche astronomische Beobb. Meiner Ansicht nach aber hat sie en récompense bloss für den Astronomen Interesse, insofern an einem Orte auch wirklich astronomische Beobb. angestellt werden, die bis auf eine Bogensekunde genau sind. In jeder andern Beziehung, wo man die gegenseitige Lage von Punkten vergleichen will, kommt es nicht auf 3), sondern auf 1) oder 2) an.

Ich weiss nicht, ob ich mich nicht irre, aber mir däucht, dass man bisher noch nicht recht gewusst hat, was eigentlich die besten geodätischen Messungen im Grossen leisten können, ungefähr wie man vor Entdeckung der neuen Planeten eine ganz falsche Vorstellung von dem hatte, was man von guten astron. Beobb. zu fordern berechtigt ist. Ich gestehe, dass es mir ein selbständiges hohes Interesse zu haben scheint, die gegenseitige Lage von einigen 1000 Punkten über ganz Europa mit aller Schärfe zu bestimmen, deren die Kunst und Wissenschaft des 19. Jahrhunderts fähig ist. Dadurch, dass man bei grossen geodätischen Messungen immer sein Auge nur auf 3) richtete, hat man einen ganz falschen Gesichtspunkt und Masstab erhalten. Denn da die höchste Kunst der Astronomie kaum \(1''\) der Breite und das 3-fache (oder mehr) in der Länge erreichen kann, so meinte man, geodätische Messungen schon genug gerechtfertigt und in Glanz gesetzt zu haben, wenn man zuletzt nur Unterschiede von einigen Sekunden fand. Mehr ist auch nicht möglich, wenn man von der astronomischen Lage 3) mehrerer Punkte ausgehend zu einem Vereinigungspunkte kam. Aber ganz barbarisch und unverantwortlich wäre ein solcher Unterschied bei rein geodätischen Verbindungen 1) oder bei 2), wenn man nur einen Punkt astronomisch zu Grunde legt, insofern solche Messungen nicht schon einen halben Weltteil umfasst haben. . . . Nur bei der hier ausgelegten Ansicht kann ich an meinen Arbeiten ein wahres Interesse haben, und ohne sie würde ich beklagen, meine Zeit 4 Jahre hindurch auf einen ganz unwürdigen Gegenstand gewandt zu haben.«

Vom Bottel aus hatte \textsc{Gauss} einen entfernten Turm gesehen, den er für Ganderkesee hielt. Die Hoffnung, ein Dreieck Bottel-Worpswede-Ganderkesee zu erhalten, liess sich aber nicht verwirklichen, da sich gar kein Punkt im
\clearpage\SourceLeaf{106}\HistoricalHead{99}{R}{AUSDEHNUNG DER GRADMESSUNG NACH WESTEN.}\HistoricalFoot{}{13*}
\noindent Nordwesten mit Brüttendorf verbinden liess. Es musste daher Bremen als Hauptdreieckspunkt beibehalten werden.

In Zeven mit seiner reizenden Naturumgebung (G.-B. Nr. 151) fühlte sich \textsc{Gauss} anfangs bei kühlem Wetter und der elektrizitätsfreien Luft wohler, wozu auch das gute Quartier im Posthause beitrug, und er konnte den 4 km weiten Weg nach der Beobachtungsstation in Brüttendorf oft zu Fuss zurücklegen (G.-O. Nr. 523). Bald klagte er aber wieder über schwüle Hitze (G.-O. Nr. 524), und als er am 10. Juli die Beobachtungen in Brüttendorf beendet hatte und nach Bremen kam, brachten ihn die Fatiguen der Messungsarbeiten und die ihm hier nicht zuträgliche Lebensweise so herunter, dass er an der Möglichkeit zweifelte, mit seinen Arbeiten fortfahren zu können (G.-B. Nr. 146). Er hatte bei den Dreiecken dieses Jahres die dritten Dreieckspunkte vorläufig liegenlassen, um erst einmal nach Westen vorzudringen. Für die Seite Bremen-Brüttendorf fand er nun aber überhaupt keinen dritten Punkt, so dass es um die Fortsetzung der Messungen sehr misslich stand\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Arbeitsbericht für 1824.}\endgroup. Da trat ein glücklicher Umstand ein, indem \textsc{Gauss} von dem Ansgariusturm gerade noch die Spitze des Turmes in Zeven erblickte, während er von Zeven aus infolge des Höhenrauchs Bremen nicht bemerkt hatte\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergl. G.-O. Nr. 525.}\endgroup. Nun erfuhr freilich sein Dreiecksnetz wieder eine Umgestaltung, indem zunächst Brüttendorf als Beobachtungspunkt überflüssig wurde.

Sechs Wochen weilte \textsc{Gauss} in Bremen. Er fand seinen damals im 66. Lebensjahre stehenden Freund heiter und wohler, als im vorhergehenden Jahre und schied von ihm in der Hoffnung, ihn bald in Zeven wiederzusehen. Er ging aber zunächst nicht dahin, sondern nach dem westlichsten Punkte dieses Jahres auf der Garlster Heide bei Vegesack und erreichte somit die Weser. Offenbar leitete ihn der Wunsch, erst einmal den Anschluss an \textsc{Krayenhoff} zu erlangen und in der Tat konnte er hier den äussersten von \textsc{Krayenhoffs} Punkten, Varel, bereits sehen. Seinen Aufenthalt nahm er in Osterholz, das eine Meile südöstlich von seinem Dreieckspunkt lag. Am Sonntag, den 22. August hatte er nur einen offenen Wagen erhalten\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Später hat er den Weg von Gnarrenburg nach Brillit einige Male zu Fuss zurücklegen können.}\endgroup, mit dem er unter anscheinend günstigen Auspizien um 1 Uhr nach dem Garlster Platze fuhr,
\clearpage\SourceLeaf{107}\HistoricalHead{100}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent allein schon auf halbem Wege stellte sich Regen ein, der den ganzen Tag nicht wieder aufhörte. Bis auf die Haut durchnässt kehrte er ohne etwas gesehen zu haben, um 8\,\(^{1}\!/_{2}\) Uhr zurück. Doch konnte er bereits am 26. August nach dem Punkte Brillit bei Gnarrenburg weitergehen, wo er ebenfalls schneller, als er gedacht, am 30. August 1824 fertig wurde. Während seines dortigen Aufenthaltes war die Luft für das Sehen terrestrischer Gegenstände immer höchst ungünstig, so dass er mehrere entfernte Punkte, die \textsc{Müller} früher bemerkt hatte, nie erkennen konnte. Besser ging es dagegen mit den Heliotroplichtern, die täglich 1 oder 1\,\(^{1}\!/_{2}\) Stunden lang sehr gut zu sehen waren, vorher und nachher aber sehr stark wallten. Weil sich Brillit nicht mit Brüttendorf verbinden liess, wurde Zeven als Beobachtungspunkt gewählt. Hier dauerte es mehrere Stunden, ehe \textsc{Gauss} eine Stelle auf dem Turm finden konnte, wo alle Hauptrichtungen zugleich offen waren oder sich öffnen liessen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Brillit und Litberg wurden durch Öffnung von zwei Schneisen erhalten.}\endgroup{} und es liess sich nicht ändern, dass einige nur in genierter Lage beobachtet werden konnten. Von Bremen, wo sein Gehilfe \textsc{Baumann}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Baumann} war als Gehilfe (ohne Diäten) angenommen, er war fleissig und hatte guten Willen, aber es fehlte ihm ganz an iudicium, so dass die Dienste, die er leisten konnte, nach \textsc{Gauss} Urteil ebenso gut ein Unteroffizier hätte leisten können (G.-O. Nr. 548).}\endgroup{} heliotropierte, erhielt er zunächst gar kein Licht, obgleich Sonnenschein dort zu sein schien. Die enge Lokalität auf dem Ansgariusturm mochte Schuld sein, und \textsc{Baumann} kam mit der doppelten Reflexion nicht zu Stande. Auch das Moorbrennen nahm wieder überhand, so dass \textsc{Gauss} auch die andern Richtungen nicht erhielt. Er sandte daher seinen Sohn nach dem Steinberge, um wenigstens den einen Winkel Steinberg-Wilsede messen zu können. Dazu kam die grässliche Hitze, die auf sein Befinden nachteilig wirkte, während der Landaufenthalt in Osterholz es wieder gebessert hatte. Er reduzierte hier die Beobachtungen in Bremen, wobei die Nebenpunkte, die er durch die zwischen ihnen und den Hauptpunkten gemessenen Winkel festlegte, schlechter stimmten, als die Messungen zwischen den Hauptpunkten\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Es waren 6 Hauptpunkte: Steinberg, Bottel, Brüttendorf, Zeven, Brillit, Garlste und 6 Nebenpunkte: Twistringen, Oldenburg, Hude, Neuenkirchen, Verden, Asendorf (G.-O. Nr. 529).}\endgroup. Es kam sogar ein Winkel vor, der durch die Ausgleichung eine Verbesserung von \(3''\) erhielt\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Neuenkirchen-Garlste.}\endgroup. Ausser der schlechten Sichtbarkeit der irdischen Punkte schrieb er diese Misstimmigkeit dem Um-
\clearpage\SourceLeaf{108}\HistoricalHead{101}{R}{AUSDEHNUNG DER GRADMESSUNG NACH WESTEN.}
\noindent stande zu, dass die Hauptpunkte unter sich bei unveränderter Körperstellung beobachtet wurden, bei den Nebenpunkten aber meistens die Vergleichung nicht möglich war, ohne für beide Objekte verschiedene Sitzplätze zu nehmen. Dies brachte höchst wahrscheinlich eine erhebliche Reaktion auf das Instrument hervor, wenn auf Türmen observiert wurde, so dass neben den schwankenden auch noch konstante Fehler entstanden. Ähnliches hatte er auch schon auf dem Brocken, in Lüneburg und Hamburg bemerkt, ebenso wie \textsc{Caroc} in Hohenhorn die gleiche Erfahrung gemacht hatte. Auch in Zeven fürchtete er ähnliche Einflüsse. Obgleich übrigens die Stationsausgleichungen keine schlechtere Übereinstimmung zeigten als anderwärts\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke IX, S. 263\,ff. sind die Stationsausgleichungen für Zeven und Brillit abgedruckt.}\endgroup, gab die Winkelsumme in dem Dreieck Zeven-Bremen-Brillit einen Fehler von mehr als \(4''\). \textsc{Gauss} glaubte, dass das harte Wegstreichen der Lichtstrahlen über zwischenliegende Waldungen Lateral-Refraktionen hervorgebracht habe, die gewöhnlich in einem Sinne wirkten, und hat aus diesem Grund dieselben Stationen 1825 noch einmal besucht (G.-G. 27. 1. 25).

In Zeven empfing \textsc{Gauss} den gleichzeitigen Besuch von \textsc{Olbers}, \textsc{Schumacher} und \textsc{Repsold}; er sah \textsc{Olbers} nie froher, als in den paar Tagen an diesem freundlichen Orte (G.-B. Nr. 146). Am 5. September 1824 waren die Messungen beendet. Da vom Bottel aus Zeven nicht erreicht werden konnte, trat der von den vorigen Stationen bereits eingeschnittene Steinberg an seine Stelle. Die Beobachtungen erstreckten sich vom 17. bis 24. September, dann ging \textsc{Gauss} noch einen Tag (25. September) auf den Bottel, offenbar um die Verbindung mit dem Steinberg herzustellen, da er ja die überflüssig gewordenen Beobachtungen in Brüttendorf, Bottel und Bullerberg nicht verwarf, sondern in die Ausgleichung mit einbezog. Am darauf folgenden Tage begab sich \textsc{Gauss} nach Apensen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{»Wenn Ihr Gehilfe einen schlechteren aber näheren Aufenthalt einem etwas besseren aber entfernteren vorzieht, so liegt Sauensiek nur etwa 15 Minuten (zu gehen) vom Litberg. Ich selbst bin noch nicht in Sauensiek gewesen, aber \textsc{Müller} hat da logiert, wie auch \textsc{Klüver} und \textsc{Baumann}. Ich weiss nicht, ob der Name daher kommt, dass die Säue dort krank werden. Aber 2 Bierbrauereien sind da, die auch mein Quartier mit ihrem Gebräu versehen« (G.-\textsc{Sch}. Nr. 221).}\endgroup{} eine Meile südwestlich von Buxtehude (wo er bei einem Kaufmann \textsc{Köster} wohnte). Er war dort etwa 5,3 km von seinem Beobachtungspunkte Litberg entfernt. Dort konnte man die Häuser von Altona erblicken und umgekehrt konnte man vom Stadtkirchturm das Zelt auf dem
\clearpage\SourceLeaf{109}\HistoricalHead{102}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent Litberge erkennen.\enspace Am 3. Oktober wurden die Messungen auf dem Litberge beendet und \textsc{Gauss} musste nun noch einmal auf seinen schon 1822 besetzten Punkt Wilsede zurückkehren, um die neu gewählten Punkte von hier einzustellen.\enspace Er wohnte in Barl, wo er sich trotz mancher kleinen Entbehrung sehr wohl befand\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Schumacher} versorgte ihn mit Bier und Wein, wovon besonders der letztere ihm sehr willkommen war (G.-\textsc{Sch.} Nr. 225).}\endgroup.\enspace Ja er konnte \textsc{Schumacher} schreiben, was er auch nach Schluss der Arbeiten noch wiederholt hat\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{G.-O. Nr. 146.}\endgroup, dass er sich seit Jahren nicht so gesund gefühlt habe, wie in den letzten drei bis vier Wochen (G.-\textsc{Sch.} Nr. 225. 17. 10. 24).\enspace Daran änderte auch nichts das abscheuliche Wetter, das in den ersten 10 Tagen fast garnichts auszurichten gestattete.\enspace Er war aber mit den Beobachtungen, als dann bessere Tage kamen, zufrieden, indem das Dreieck Wilsede-Hamburg-Litberg bis auf \(1{,}5''\) schloss.\enspace Die Richtung zwischen Litberg und Elmhorst und umgekehrt schien ihm allerdings mit einem Fehler behaftet zu sein, indem sie hart über Bäume hinwegging und dadurch etwas »biassed« war.\enspace \textsc{Schumacher} hatte für \textsc{Gauss} zwei Sergeanten zum Heliotropieren beordert\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Das Signal, das \textsc{Gauss} bei seinem Weggang von der Station sandte, scheint unbemerkt geblieben zu sein, so dass \textsc{Schumacher} über den Verbleib der Leute eine Zeitlang im Ungewissen war.}\endgroup, ausserdem erwähnt \textsc{Gauss} noch 3 Artilleristen, die bei ihm beschäftigt waren\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Die Namen zweier Unteroffiziere \textsc{Biester} und \textsc{Querfeld} werden genannt.}\endgroup.\enspace In Barl lernte er \textsc{Thomas Clausen} kennen, der ihm einen Brief von \textsc{Schumacher} überbrachte.\enspace \textsc{Clausen} scheint dann auch beim Lesen der Korrektur der Preisaufgabe, die jetzt gedruckt wurde, mitgewirkt zu haben.

\bigskip
\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-109b}{}\HistoricalHead{102}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begin{center}\textbf{IX. Abschnitt.\quad Zenitdistanzmessungen.}\end{center}

\textbf{43. Gegenseitige Zenitdistanzen.}\enspace Bisher ist nur der Messung der Dreieckswinkel Erwähnung geschehen.\enspace Aber gleich bei Beginn der Gradmessung hat \textsc{Gauss} auch die Bestimmung der Höhen der Dreieckspunkte ins Auge gefasst und zu diesem Zwecke mit dem zwölfzölligen Multiplikationskreise\begingroup\GaussNewcommand{\thefootnote}{5)}\footnote{Ausnahmsweise hat er auch den Theodoliten benützt, vom Bottel nach Steinberg und von Wilsede nach Bullerberg.}\endgroup{} gegen-
\clearpage\SourceLeaf{110}\HistoricalHead{103}{R}{ZENITDISTANZMESSUNGEN.}
\noindent seitige Zenitdistanzen zwischen ihnen bestimmt, und nur in einigen Ausnahmefällen sich mit einseitigen Zenitdistanzen begnügt\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Bremen nach Bottel und Brüttendorf nach Zeven (1824).}\endgroup. Wenn er namentlich wegen der schlechten Beschaffenheit der \textsc{Krayenhoff}schen Messungen in ihrem nordöstlichen Teile zwischen einem Anschluss an diese Triangulation bei Bentheim oder bei Jever schwankte, so hat vermutlich ausser noch andern Gründen der Wunsch den Ausschlag gegeben, durch die Verbindung im Norden seine Dreieckskette an die Nordsee zu führen, um auf diese Weise die Höhenbestimmungen auf die Meeresfläche beziehen zu können (Werke IX, S. 438---439).

Nachdem er bereits im Januar 1823 eine Berechnung der in den Jahren 1821 und 1822 durchgeführten Triangulation vollendet hatte, wobei ihm der Anschluss an die \textsc{Zach}sche Basis\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Durch die Seite Brocken-Inselsberg, die der preussischen Vermessung von \textsc{Müffling} angehörte.}\endgroup\ einen vorläufigen, aber genügend genauen Wert der Längeneinheit lieferte, erhielt er die geographischen Koordinaten der Dreieckspunkte mit aller für die Höhenberechnung gewünschten Genauigkeit. Es wäre ihm aber zunächst nur möglich gewesen, die relativen Höhen anzugeben und er beschränkte sich daher zunächst darauf, die terrestrische Refraktion zu bestimmen, worunter er die Verschiedenheit der Richtungen des Lichtstrahls an den beiden Endpunkten verstanden wissen wollte\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Die meisten damaligen Schriftsteller und Astronomen bezeichneten die Hälfte davon als Refraktion.}\endgroup. In einem im Astronomischen Jahrbuch für das Jahr 1826 (Berlin 1823, Seite 89 bis 92) veröffentlichten Aufsatz stellte er für die einzelnen Linien die Krümmung des terrestrischen Bogens mit der beobachteten Refraktion zusammen. Das Verhältnis gab ihm dann den Refraktionskoeffizienten im Mittel aus allen Bestimmungen der beiden ersten Jahre zu 0,1306. Er erkannte zugleich, dass bei kleinen Entfernungen sich die grösseren Abweichungen von diesem Werte zeigten. Sodann hatte er die Erfahrung gemacht, dass in den Vormittags- und frühen Nachmittagsstunden die Refraktion des Lichts, solange es nahe über der Erdfläche wegstreicht, gewöhnlich negativ war und die Luft so stark wallte, dass sich keine scharfen Messungen machen liessen, indem das Helioplicht oft einer kometenartigen Scheibe von zuweilen einer Minute Durchmesser glich (Werke IX, S. 440). Er hatte deswegen in den Jahren 1821---1823, um für die Theodolitmessungen die Zeiten der guten und ruhigen Bilder benutzen zu können, die Zenitdistanzmessungen, die er als etwas mehr Unter-
\clearpage\SourceLeaf{111}\HistoricalHead{104}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent geordnetes betrachtete, auf die Vormittagsstunden und die Zeit um Mittag herum verlegt. Im Jahre 1824 aber, wo die Richtungen vielfach ganz knapp über den Erdboden hinstrichen, gab er die Verwendung der Vormittagsstunden überhaupt auf und die Zenitdistanzen sind daher in diesem Jahre sämtlich in den Nachmittagsstunden, meist zwischen 3 und 4 Uhr, mit fortschreitender Jahreszeit früher gemessen, im Oktober wallte die Luft schon um 1\,\({}^{1}\!/_{2}\) oder 2 Uhr nicht mehr merklich. Auch bestrebte er sich, bei jeder Linie die Messung an beiden Endpunkten ungefähr bei gleicher Luftbeschaffenheit zu machen. Die der früheren Rechnung entsprechende Rechnung für 1824 (unter Mitnahme der beiden 1822/23 beobachteten Linien Falkenberg-Wilsede und Wilsede-Hamburg) gab ihm im Mittel aus 22 Linien, die mit 20\,maliger Repetition am 12\,zölligen Kreise gegenseitig beobachtet waren, 0,14778\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Hierbei waren 7 Linien ausgeschlossen, bei denen die Messung nicht vorschriftsmässig ausgeführt war, insbesondere die nur einseitig bestimmten.}\endgroup). Die Zahlenwerte der einzelnen Jahre haben bei einer späteren Zusammenstellung eine stete Zunahme gezeigt und \textsc{Gauss} hat die Ursache in der Beobachtungszeit erkannt\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{Die Ergebnisse waren (Werke IX, S. 444):\par\begin{center}\begin{tabular}{@{}lll@{}}
1821/22 & 0,12981 & \\
1823 & 0,12643 & bis Wilsede-Niendorf\\
 & 0,14126 & bis Hamburg\\
1824 & 0,14778 & \\
1825 & 0,15826. & \\
\end{tabular}\end{center}
\indent Ein Aufsatz von \textsc{Gauss} im \textit{Astronomischen Jahrbuch für 1826} und die Briefstellen, die sich auf den Refraktionskoeffizienten beziehen, sind Werke IX, S. 434---444 abgedruckt. Daran schliesst sich (S. 445---455) eine theoretische Abhandlung über die terrestrische Refraktion und die Ausgleichung der Höhenmessungen.}\endgroup). Während die Refraktion am Mittag am kleinsten ist, nimmt sie in den späteren Nachmittagsstunden mit ausserordentlicher Regelmässigkeit zu, schrieb er im Jahre 1846 an \textsc{Schumacher} (G.-\textsc{Sch}. \textsc{Nr}. 1130).

\textbf{44. Rückkehr nach Göttingen}. Als \textsc{Gauss} Ende Oktober wieder in Göttingen eintraf, erfuhr er erst, wie ernstlich die Erkrankung seiner Frau in den Sommermonaten gewesen war. Und bald war wieder sein Haus der Schauplatz von Unruhe und Sorge, als drei seiner Kinder von den Masern befallen wurden und dann seine durch zweijährige Krankheit geschwächte Frau sich ansteckte und eine Zeitlang in grösster Gefahr schwebte.
\clearpage\SourceLeaf{112}\HistoricalHead{105}{R}{ZENITDISTANZMESSUNGEN.}\HistoricalFoot{\SourceUncertain{XI 2}{XI,2} Abh.\ 1.}{14}
Eine weitere Beunruhigung seiner Gemütsverfassung brachte noch die Berliner Berufungsangelegenheit, die zur Entscheidung drängte. Gleich nach seiner Rückkehr hatte er ein Schreiben von \textsc{Hoppenstädt} erhalten, mit dem Anerbieten einer bedeutenden Gehaltszulage, wenn er die Berufung nach Berlin ablehnen würde. Um sich nicht die Hoffnung auf eine gründliche Verbesserung seiner Lage zu verderben, ging er auf das Anerbieten nicht ein. Aber als sich die Angelegenheit weiter verzögerte und er vertraulich erfuhr, dass man trotz seiner Absage den Vorschlag zu einer wahrhaft liberalen Verbesserung seiner Lage nach London an den König abgesandt habe und bald darauf auch die Genehmigung des Königs eintraf, entschied sich \textsc{Gauss}, die fremden Anträge nach einem solchen Beweise von Wohlwollen durch seine Regierung nicht anzunehmen, und blieb dabei, obgleich ihm von verschiedenen Seiten eine Zurücknahme seiner Absage an Berlin nahe gelegt wurde. Dass die Erhöhung seines Gehaltes auf 2500 Taler letzten Endes auf die erfolgreiche Durchführung der Gradmessung sich gründete, und die Wichtigkeit dieses kurz vor seiner Vollendung stehenden Unternehmens für den hannoverschen Staat anerkannte, rechtfertigt seine Erwähnung im Zusammenhange mit den geodätischen Arbeiten.

Andrerseits blieb auch der Einfluss innerer Erregung nie ganz bei der wissenschaftlichen Tätigkeit unbemerkt. Sie spiegelt sich in der Unzufriedenheit mit dem Erreichten und einer Unlust, die dann wieder dem Bestreben wich, den Arbeiten die möglichste Vollkommenheit zu sichern.

Eine vorläufige Diskussion der Messungen des Jahres 1824 zeigte \textsc{Gauss}, dass noch viel zu wünschen übrig blieb. --- Von 15 Hauptdreiecken hatten drei eine Winkelsumme, die über \(2''\) fehlerhaft war, und er fasste den Entschluss, falls er überhaupt die Messungen fortsetzen sollte (G.-O. Nr.~540), das am wenigsten stimmende Dreieck Zeven-Brillit-Bremen im folgenden Jahre nochmals zu messen. Dann glich er alsbald die Zenitdistanzmessungen nach der Methode der kleinsten Quadrate aus, um die Ergebnisse den Berichten an das Hannoversche Ministerium und den Senat von Bremen einfügen zu können. Allerdings mussten für die Ableitung absoluter Höhen einige Zahlen verwertet werden, die aus fremden Messungen stammten. Der mittlere Fehler der relativen Höhen von 4,8 Fuss wäre nach seiner Schätzung um 50~\% grösser ausgefallen, wenn er nicht die gegenseitigen Zenitdistanzen genau gleich-
\clearpage\SourceLeaf{113}\HistoricalHead{106}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent zeitig\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Gauss} versteht hierunter offenbar die gleiche Tageszeit, während ein wirklich gleichzeitiges Beobachten nur bei zwei Beobachtern möglich ist.}\endgroup{} und dabei möglichst unter ähnlichen atmosphärischen Umständen gemessen hätte.

\bigskip
\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip\Needspace{6\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-113b}{}\HistoricalHead{106}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begin{center}\textbf{X. Abschnitt.\quad Beendigung der Gradmessung.}\end{center}

45. (1825) \textbf{Brüttendorf, Zeven, Bremen, Garlste, Bremerlehe, Varel, Langwarden, Jever, Brillit, Zeven.} Die Unlust, die Beobachtungen fortzusetzen, hatte \textsc{Gauss} bald überwunden. Er kaufte an Stelle des verbrauchten Wagens im März 1825 einen neuen in Hannover und beschloss, die Triangulierung sehr früh im Jahre zu beginnen.

\textsc{Schumacher}, der im vergangnen Jahre durch die Chronometerexpedition zur Bestimmung der Länge von Altona und Helgoland gegen Greenwich in Anspruch genommen war, plante nun, Schweremessungen an verschiedenen bedeutenden Orten zu machen. Es war für ihn sehr günstig, dass er Aussicht hatte, mit \textsc{Bessel} persönlich über diese Beobachtungen sprechen zu können, da dieser seinen Pendelapparat von \textsc{Repsold} in Hamburg selbst abholen wollte. Leider konnte \textsc{Bessel} einen Besuch in Göttingen damit nicht verbinden, und auch eine Zusammenkunft von \textsc{Gauss} und \textsc{Bessel} in Hamburg liess sich nicht verwirklichen. \textsc{Gauss} lud vielmehr \textsc{Schumacher} und \textsc{Bessel} zu einem Besuche seiner Station Zeven ein, wo er auch \textsc{Olbers} erwartete. Indessen kam keine feste Verabredung zu Stande und \textsc{Gauss} brach um die Mitte des Monats (wohl am 18. oder 19.) über Hannover, Walsrode, Rothenburg nach Zeven auf, das er am Mittag des 25. April erreichen wollte. In Hannover, wo er sich verschiedener Geschäfte wegen aufhielt, traf er im Gasthofe\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{In der Hasenschenke.\quad G.-\textsc{Sch}. Nr. 1192.}\endgroup{} mit \textsc{Encke} zusammen, der von Hamburg nach Seeberg zurückkehrte. In jenen Tagen begaben sich \textsc{Schumacher}, Professor \textsc{Thune}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textsc{Thune} war Professor der Astronomie in Kopenhagen, nachdem \textsc{Schumacher} sein Lehramt aufgegeben und in Altona eine Sternwarte erhalten hatte.}\endgroup, der längere Zeit bei \textsc{Schumacher} als Gast weilte, \textsc{Bessel}, \textsc{Hansen} und \textsc{Repsold} nach Bremen, wobei \textsc{Schumacher} mehrere
\clearpage\SourceLeaf{114}\HistoricalHead{107}{R}{BEENDIGUNG DER GRADMESSUNG.}\HistoricalFoot{}{14*}
\noindent Chronometer und den Repetitionskreis, \textsc{Bessel} ebenfalls ein Chronometer mit sich führte, um die Länge von Bremen zu bestimmen, wo dann \textsc{Hansen} die Zeit und Zirkum-Meridianhöhen für die Breite beobachtete. Dabei trafen sie zufällig am Sonntag, den 24. April mit \textsc{Gauss} in Rothenburg zusammen. \textsc{Gauss} war mehr überrascht als erfreut, als er bei der Ankunft in \textsc{Ellermanns} Gasthof zunächst des Professors \textsc{Thune} ansichtig wurde und dann die unerwartet grosse Reisegesellschaft erblickte. Die letzten Tage in Göttingen, wo er wegen Erkrankung des Inspektors \textsc{Rumpf} das Auseinandernehmen und die Reinigung der Instrumente hatte selbst vornehmen müssen, die Strapazen der Reise und der Besorgungen in Hannover hatten ihn so mitgenommen, dass er die nur kurze Zeit nicht ausnutzen konnte. Er war daher unbefriedigt von dieser Begegnung, bei der er nicht einmal mit \textsc{Bessel} über die Berliner Angelegenheit, auch mit Rücksicht auf die Gegenwart ihm ferner stehender Menschen hatte sprechen können. Auch \textsc{Bessel} bedauerte das Misslingen dieses ersten Wiedersehens nach langer Zeit\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\textsc{Gauss} hatte \textsc{Bessel} zuerst 1807 in Lilienthal persönlich kennen gelernt. (\textsc{Gauss} an \textsc{Joh. von Müller} 15. 7. 1808, Journal für reine und angewandte Mathematik, Band 131. G.-B. Nr. 28. 29.)}\endgroup, nur den Eindruck behielt er davon in angenehmer Erinnerung, dass \textsc{Gauss} ein sehr kräftiges Äussere besitze, wie er es nicht erwartet hatte (G.-B. Nr. 152).

Gleich am 25. wurde \textsc{Gauss} durch zwei bis in sein Zimmer geleitete Zwischentelegraphen benachrichtigt, dass auf dem Brüttendorfer Berge das Heliotroplicht des Bremer Turmes erschienen sei. Trotzdem er noch ganz erschöpft war, fuhr er sogleich dahin und erhielt einige gute Winkel. Auf dem Rückwege wurde er auf der Strasse von Ottersberg nach Zeven, 500 Schritt von der Stelle, wo sie dicht bei seinem Brüttendorfer Postament vorbeiführte, infolge eines tief ausgefahrenen Geleises mit seinem Wagen umgeworfen. Der Kasten mit dem Theodoliten fiel auf seinen Schenkel, der Kreis auf seine rechte Seite, am Schenkel erhielt er eine leichte Kontusion, in der Seite fühlte er Schmerzen. Der Unfall hatte infolge der langsamen Bewegung des Wagens keine schlimmeren Folgen gehabt, und die Schmerzen verloren sich schon am nächsten Tage. Auch die Instrumente waren nicht beschädigt, aber \textsc{Gauss} fühlte eine Mutlosigkeit, die er sonst garnicht an sich kannte (G.-O. Nr. 564). Er lud \textsc{Olbers} sehr dringend ein, ihn zu be-
\clearpage\SourceLeaf{115}\HistoricalHead{108}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent suchen und wollte sogar nötigenfalls seinen Aufenthalt in Zeven verlängern, wo er übrigens noch den Durchhau zwischen Bremerlehe und Brillit, den \textsc{Müller} und sein Sohn besorgten, abwarten wollte. Ungefähr vom 6. bis 8. Mai führte \textsc{Olbers} seinen Besuch in Zeven zur grossen Freude von \textsc{Gauss} wirklich aus. Am 10. Mai verliess auch \textsc{Gauss} dann Zeven und begab sich nach Bremen, was sich erst im letzten Augenblick entschied. Er teilte noch vorher \textsc{Olbers} die telegraphischen Zeichen mit, durch die er \textsc{Hartmann}, der von Bremen aus leuchten sollte, und \textsc{Klüver}, der den Heliotropen in Garlste zu bedienen bestimmt war, von seinen Absichten verständigen wollte. Hauptmann \textsc{Müller} wurde nach Langwarden und Jever gesandt, um diese Stationen vorzubereiten. Zehn Tage bis zum 22. Mai nahmen die Beobachtungen in Bremen in Anspruch. \textsc{Gauss} ging nun nochmals nach Osterholz, um in Garlste zu beobachten. Bis zum 28. erhielt er nichts wegen des dicken Moorrauchs und der unaufhörlich auf einander folgenden Gewitterschauer und benutzte die ersten Tage zur Berechnung der Stationsbeobachtungen. Die Winkel wurden durch die neuen Messungen verschlechtert\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Die Beobachtungen in Garlste litten auch dadurch, dass die Lichter von Varel und Lehe vor 5 Uhr gewöhnlich garnicht über die vorliegenden Holzsäume kamen und dann auch noch so wallend waren, dass in der Regel vor 6 oder \(6^{1}/_{2}\) Uhr keine gescheiten Messungen gemacht werden konnten (G.-O. Nr. 577).}\endgroup. Über die Ursache äusserte sich \textsc{Gauss} zunächst noch nicht, er scheint aber mit \textsc{Olbers} in Bremen über die merkwürdigen Erfahrungen, die er gemacht hatte, gesprochen zu haben (G.-\textsc{Sch}. Nr. 257)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Vergl. G.-\textsc{Sch}. Nr. 259 und G.-O. Nr. 570.}\endgroup.

Am 6. Juni reiste er nach Bremerlehe (Lehe) ab, wo er in einer Woche (7. bis 13. Juni) die Messungen vollendete. Schlechtes Quartier\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Er wohnte bei Madame \textsc{Muhl}.}\endgroup{} hatte wieder seinem Befinden geschadet, und er sehnte sich nach Varel, wo der Aufenthalt sehr gut sein sollte.

In Varel war jedoch das Wetter nicht sehr günstig, auch das Befinden hob sich nur langsam trotz der eingetretenen Kälte und des Gebrauchs einiger Seebäder in dem eine Stunde entfernten Dangart\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{Es scheinen warme Seebäder gewesen zu sein. G.-\textsc{Sch}. Nr. 252.}\endgroup. Am 26. konnten die Arbeiten dort beendet werden, und es kam nun zunächst Langwarden an die Reihe, weil Neuwerk eingemessen werden sollte, das \textsc{Schumacher} mit einem
\clearpage\SourceLeaf{116}\HistoricalHead{109}{R}{BEENDIGUNG DER GRADMESSUNG.}
\noindent Heliotropen hatte besetzen lassen; es sollte der Anschluss an die dänischen Dreiecke dadurch hergestellt werden. \textsc{Gauss} kam am 27. Mittags an und blieb bis zum 12. Juli. Die Messungen quälten ihn lange unbeschreiblich, Diskordanzen wie sonst nirgends machten ihn ganz irre (G.-\textsc{Sch}. Nr. 256). Endlich kam er einer wichtigen Fehlerquelle auf die Spur\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{»Die hiesigen Messungen« (in Langwarden) »haben mir unbeschreibliche Qual gemacht. Diskordanzen so gross, wie ich sie nie und nirgends gehabt habe, liessen mich wegen ihrer Quellen in Ungewissheit und machten mich ganz irre, so dass ich keiner einzigen Messung mehr trauen konnte. Was hatte Schuld? Lateral-Refraktionen, das Instrument, Wind, der auf die Objektivhälfte öfter überwiegend wirkte, Seiten-Refraktionen« (\textsc{Gauss} hat übersehen, dass er sie eben genannt hatte) »genierte Körperstellung in dem sehr engen Turm, Reaktion des Körpergewichts, wenn während der Messung immer der Platz wechselweise verändert werden muss pp.? Längst war ich überzeugt, dass das Instrument seiner Natur nach strikte alle Messungen zu klein zu geben eine Tendenz hat; allein immer hatten die Versuche gezeigt, dass der Unterschied zwischen direkter und Supplement-Messung kaum merklich war, höchstens ein paar Zehntel-Sekunden, und höchstens aus einer sehr grossen Anzahl Messungen ausgemittelt werden konnte. Hier zeigten sich nun Fälle, wo der Gyrus horizontis über \(6''\) oder \(7''\) betrug und immer zu klein war. Das Instrument ist dasselbe, was 1822—24 (nicht 1821) gebraucht ist, immer von mir selbst sorgfältig gereinigt und zusammengesetzt. Hatte es sich dieses Jahr so verschlechtert? Durchgreifende Versuche wurden durch ungünstiges Wetter, Windsturm und dergl. fast unmöglich gemacht, da dazu natürlich immer viele und gute Messungen erfordert werden. Bei den nicht zahlreichen Versuchen wollte aber immer weder ein bedeutender Einfluss des Zukleinmessens, wenn es durch Supplementmessung geprüft wurde, noch von dem Körpergewicht sich ergeben; ich nahm das Instrument ganz auseinander, ohne irgend etwas Fehlerhaftes, Loses pp. zu finden, liess abwechselnd meinen Sohn pointieren und mehr dergl., die Ungewissheit wurde nur immer grösser und dunkler. Endlich habe ich aber doch einige Hoffnung, einem Umstande auf der Spur zu sein, den ich zwar längst gekannt, aber seinen Einfluss nicht für so gross gehalten habe, wie er zu sein scheint. Ich fand nämlich, dass sämmtliche hiesige Messungen, insofern sie nicht sonst unter verdächtigen Umständen gemacht waren, z. B. [bei] starkem Wind, unruhiger Luft, die hier oft oder gewöhnlich sogar in den anderwärts fast immer besseren späten Nachmittagsstunden Statt hat, sich ganz gut unter einander vertrugen, wenn ich nur die Messungen auf das Bremerleher Heliotroplicht (die freilich gerade die zahlreichsten waren) ausschloss; allein diese, obwohl gewöhnlich unter sich in den einzelnen Reihen harmonierend, passten nicht zu dem Ganzen und differierten auch zuweilen unter sich sehr stark, wenn ich allein oder mit meinem Sohne zusammen versuchsweise gemessen hatte. Dies führte auf die Vermutung, dass (wenn nicht sonst quid pro quo’s dort vorgefallen) das Pointieren auf das Heliotroplicht in der noch nicht 3 Meilen entfernten Laterne, die gewöhnlich deutlich miterscheint, fehlerhaft ist, indem das Auge das nicht reine Fadenintervall nicht unbefangen biseziert. Es wäre jetzt zu weitläufig, Ihnen zu schreiben, was mich noch in dieser Vermutung mehr bestärkte. Gestern habe ich nun das Bremerleher Licht auf andre Weise, nämlich immer \textls[120]{auf} einen Faden pointiert, und die sehr zahlreichen so gemachten Messungen stimmen nun unter sich und mit den übrigen, wo die Richtung nicht entriert, sehr gut, aber nicht mit den früheren. Der Unterschied scheint im Pointieren auf mehr als \(2''\) bis \(3''\) gehen zu können und zwar gerade in dem Sinn, wie ich es nicht erwartete, obgleich es auch so psychologisch sehr natürlich sein mag. Das Licht erscheint nicht im Zentrum der etwa \(30''\) breiten Laterne; es sollte nach der dortigen Abmessung etwa \(1{}^{1}\!/\!{}_{2}{}''\) rechts erscheinen, aber das Ensemble aller Messungen zeigt, dass ich immer wohl \(4''\) rechts}\endgroup. Von Langwarden
\clearpage\SourceLeaf{117}\HistoricalHead{110}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent pointiert haben muss. Man ist sich also wohl, wenn auch nicht deutlich bewusst, dass das Licht seitwärts von der Mitte ist, und tut, um dies gewiss zu berücksichtigen, mehr als man sollte. Wenn ich übrigens oben sagte, dass die Laterne gewöhnlich deutlich erscheint, so ist dies doch nicht so zu verstehen, dass diese Deutlichkeit immer so gross ist, wie zu einem ganz scharfen Sehen erfordert wird. Allein die Erfahrung zeigt nun, wie es scheint, dass es gewöhnlich auf eine nachteilige Weise geniert. Bei dem Pointieren von Brillit auf Zeven tritt ein ganz ähnlicher Fall ein, und ich bin nun sehr neugierig, ob auch dort die künftigen Messungen bei der anderen (übrigens für das Auge viel beschwerlicheren und ermüdenderen) Methode eine günstige Änderung erleiden werden«. G.-O. Nr. 587.\par
»Ich habe bei meinen trigonometrischen Winkelmessungen unzählige Male die Erfahrung gemacht, dass ich die Bisektion des Fadenintervalls bedeutend unrichtig beurteilte, wenn die Symmetrie fehlte, bei Heliotroplicht z.\,B. auf einem Turme in mässiger Entfernung; ich musste in solchen Fällen immer, um richtige Messungen zu machen, das Licht \textls[120]{auf} einen Faden bringen«. G.-O. Nr. 631.}\endgroup
\noindent aus nahm \textsc{Gauss} noch Zenitdistanzen der Meeresfläche zur Zeit der Ebbe und von verschiedenen Punkten auf den Deichen, die er durch eine kleine Triangulation festlegte; er tat dies, um die Meereshöhe der Göttinger Sternwarte ableiten zu können.

In Jever, wo an dem Turm ein kanzelartiger Anbau hatte angebracht werden müssen, um alle Richtungen zu erhalten, erreichte \textsc{Gauss} den anderen Endpunkt der Anschlussseite Jever-Varel der \textsc{Krayenhoff}schen Vermessung. Er dachte daran, die Triangulation auf einer Seite Varel-Wangeroog fortzubauen und begab sich für zwei Tage nach Wangeroog, wo er aber weder Langwaarden, noch Neuwerk erblickte. Da es ferner sehr schwierig schien, eine feste Aufstellung auf dem dortigen Turm zu erhalten, gab er auch in Rücksicht auf seine unter der Hitze wieder sehr angegriffene Gesundheit den Plan ganz auf. Die von ihm in Varel erhaltenen Winkel zeigten grosse Verschiedenheiten (von \(15''\)) gegen die \textsc{Krayenhoff}schen, die möglichenfalls in einem Zentrierungsunterschied zu suchen waren. Doch war eine Anfrage bei \textsc{Krayenhoff} zur Zeit unmöglich, da dieser sich in Surinam befand\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Holländische Kolonie in Guayana in Südamerika.}\endgroup.

Nachdem er am 19. Juli fertig geworden war, blieb \textsc{Gauss} auf der Durchreise die Nacht vom 23. zum 24. in Bremen. An diesem Abende kam auch der unsichere Anschluss durch die \textsc{Krayenhoff}schen Dreiecke an den englisch-französischen Bogen zur Besprechung. \textsc{Olbers} schlug vor, da die südlichen \textsc{Krayenhoff}schen Dreiecke genauer als die nördlichen waren, eine neue Reihe von Dreiecken anzufangen, die von Bremen in südwestlicher Richtung durch das Osnabrücker Gebiet sich zögen und bei Bentheim eine neue Ver-
\clearpage\SourceLeaf{118}\HistoricalHead{111}{R}{BEENDIGUNG DER GRADMESSUNG.}
\noindent bindung bringen könnten. Er fügte die Versicherung hinzu, dass der Senat von Bremen aus Interesse für das wissenschaftliche Unternehmen die Beihülfe von \textsc{Klüver} während der noch übrigen Zeit des Jahres gern bewilligen würde. \textsc{Gauss} trug aber doppeltes Bedenken, einmal wegen Überschreitung seines Auftrages, dann wegen seiner gänzlichen Unbekanntschaft mit dem Gelände zwischen Bremen und Bentheim, auf diesen Plan einzugehen.

\textsc{Gauss} ging nun nach Gnarrenburg bei Brillit, wo er sich vom 29. Juli bis 2. August aufhielt; er hatte diesen Platz im Frühjahr des Moorrauchs wegen im Rücken gelassen, hatte aber auch jetzt wieder mit diesem Hindernis zu kämpfen. Durch die von neuem eingetretene Hitze, fühlte er sich gänzlich ausser Stande, noch weitere Messungen vorzunehmen, holte nur noch einige Richtungen in Zeven am 4. und 5. August nach, wollte dann von Wilsede aus noch nach dem Kötersberge, gab aber auch diesen auf und kehrte direkt nach Göttingen zurück. Er hat zwar später noch eine Fortsetzung seiner Arbeiten ins Auge gefasst, stand aber tatsächlich am Ende seiner Gradmessung.

\textbf{46. Erholungsreise nach Süddeutschland.} Gegen den Herbst machte \textsc{Gauss} mit seiner Frau, der eine Badekur verordnet war, eine Reise in das südliche Deutschland über Marburg und Mannheim nach Baden-Baden und zurück über den Schwarzwald, das Murgtal, Tübingen, Stuttgart, Würzburg und Gotha\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{G.-O. Nr. 591.}\endgroup), bei welcher Gelegenheit er \textsc{Gerling}, \textsc{Nicolai} und \textsc{Lindenau} wiedersah und \textsc{Eckhardt}, \textsc{Bohnenberger} und \textsc{Wurm} persönlich kennen lernte. Mit Befriedigung sah er, dass bei den Darmstädtischen, Badischen und Württembergischen Messungen sehr viele Heliotrope in Gebrauch waren, wobei die für \textsc{Bohnenberger}, der ihre Einrichtung nur nach den wesentlichsten Angaben von \textsc{Gauss} kannte, von \textsc{Baumann} konstruierten in Beziehung auf Dimensionen und Gestalt kompendiöser, transportabler und wohlfeiler als die von \textsc{Rumpf} hergestellten waren.

\begin{center}\rule{.27\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{119}\HistoricalHead{112}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}\textbf{XI. Abschnitt.\quad Flächentheorie.}\end{center}

\textbf{47. Angestrengte theoretische Arbeiten.} Die Reise wirkte infolge des übermässig heissen Spätsommers nicht wohltätig auf die Gesundheit von \textsc{Gauss}, und er kränkelte während des ganzen folgenden Winters\footnote{G.-E. 12. 3. 26., G.-B. Nr. 153.}. Nachdem die Preisschrift im Herbst 1825 im Druck erschienen war, fing \textsc{Gauss} im Oktober an, einen Teil der allgemeinen Untersuchungen über die krummen Flächen wieder vorzunehmen, die die \SourceUncertain{Grundlage}{Gründlage} seines projektierten Werkes über höhere Geodäsie bilden sollten. Dieser so reichhaltige, wie schwierige Gegenstand\footnote{»Man muss den Baum zu allen seinen Wurzelfäden verfolgen und manches davon kostet mir wochenlanges angestrengtes Nachdenken« (G.-\textsc{Sch}. Nr. 262).} liess ihn zu anderen Arbeiten zunächst garnicht kommen, und es war ihm sehr angreifend, wenn Vormittags die Stunde des Kollegs kam, sich mit Frische in die Sachen hineinzudenken, die er seinen Zuhörern vorzutragen hatte, und dann wieder mit Lebendigkeit bei seinen Meditationen heimisch zu sein. Es kam hinzu, dass die Nächte meist bis auf eine oder zwei Stunden schlaflos waren, aber \textsc{Olbers} hatte wohl nicht Unrecht, wenn er die Beschwerden, die \textsc{Gauss} empfand, mit den Wehen verglich, die so unangenehm und schmerzhaft sie auch seien, die Geburt eines stattlichen Heros ankündigten. \textsc{Gauss} glaubte, bei seinen Untersuchungen sehr weit ausholen zu müssen, indem er sogar seine Ansicht über die Krümmungshalbmesser bei ebenen Kurven vorauszuschicken beabsichtigte. Es war ihm zweifelhaft, ob er die rein geometrischen Teile von dem Werke abtrennen und in den Abhandlungen der Gesellschaft der Wissenschaften veröffentlichen sollte, beschloss aber vorerst die Form der Bekanntmachung auf sich beruhen zu lassen und zunächst alles zu Papier zu bringen\footnote{G.-O. Nr. 591.}. \textsc{Gauss} bekennt, kaum während einer Periode seines Lebens so angestrengt gearbeitet zu haben, wie in diesem Winter, und er glaubte, vergleichsweise auch nie so wenig reinen Ertrag geerntet zu haben. Bei mathematischen Anstrengungen, wo nicht das Arbeiten, wie das Verfertigen eines Schuhs über einen gegebenen Leisten vollendet werden könne, war dies nicht anders zu erwarten. Wochen ja Monate lang beschäftigte er
\clearpage\SourceLeaf{120}\HistoricalHead{113}{R}{FLÄCHENTHEORIE.}\HistoricalFoot{XI2 Abh. 1.}{15}
\noindent sich mit einer Aufgabe, ohne sie zu seiner Zufriedenheit lösen zu können\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{P. \textsc{Stäckel} bemerkt hierzu (\textit{Gauss als Geometer}, Werke X2, Abh. 4, S. 104): »Wie wir sahen [a.\,a.\,O., S. 95], hatte \textsc{Gauss} bei zwei besondern Formen des Linienelementes [\(ds^2=m(dp^2+dq^2)\) bei der konformen Abbildung, und \(ds^2=dp^2+G\,dq^2\) bei der Darstellung durch geodätische Polarkoordinaten] das Krümmungsmass durch den darin auftretenden Koeffizienten und dessen erste und zweite partiellen Ableitungen ausdrücken können. Er wusste, dass das Krümmungsmass bei den Biegungen erhalten bleibt, folglich musste bei der allgemeinen Form des Linienelementes [\(ds^2=E\,dp^2+2F\,dp\,dq+G\,dq^2\)] das Krümmungsmass ebenfalls durch die darin auftretenden Koeffizienten und deren partielle Ableitungen darstellbar sein. Allein die Rechnungen, die dort zum Ziel geführt hatten, liessen sich nicht ohne weiteres auf den Fall beliebiger bestimmender Grössen übertragen; hierauf beziehen sich wohl die Klagen über die Unfruchtbarkeit langer Bemühungen in dem Briefe an \textsc{Olbers} vom 19. Februar 1826.«\par In der angeführten Abhandlung von P. \textsc{Stäckel} ist die Entstehung der \textit{Disquisitiones circa superficies curvas} eingehend behandelt; es konnte daher hier um so mehr auf eine Wiederholung verzichtet werden, als direkte Beziehungen zur Geodäsie dabei nicht in Frage kommen.}\endgroup. \textsc{Schumacher}, dem gegenüber er sich in dieser Weise äusserte, bat ihn, nicht zu strenge an dem Grundsatz, ut nihil amplius desiderari possit, festzuhalten, da ihm die Materie weit wichtiger, als die möglichst vollendete Form erschien. Aber \textsc{Gauss}, der nur in Bezug auf einen für die Astronomischen Nachrichten in Aussicht gestellten Beitrag gesagt hatte, dass er etwas ganz Unbedeutendes sehr ungern gäbe, erwidert auf diesen Rat etwas erregt: »So werden Sie es doch nicht verstehen, als ob ich mehr für die Wissenschaft leisten würde, wenn ich mich mehr damit begnügte, einzelne Mauersteine, Ziegel etc. zu liefern, anstatt eines Gebäudes, sei es nun ein Tempel oder eine Hütte, da gewissermassen doch das Gebäude auch nur Form der Backsteine ist. Aber ungern stelle ich ein Gebäude auf, worin Hauptteile fehlen, wenn gleich ich wenig auf den äussern Aufputz gebe. Auf keinen Fall aber, wenn Sie sonst mit Ihrem Vorwurf auch Recht hätten, passt er auf meine Klagen über die gegenwärtigen Arbeiten, wo es nur das gilt, was ich Materie nenne; und ebenso kann ich Ihnen bestimmt versichern, dass wenn ich gern auch eine gefällige Form gebe, diese vergleichsweise nur sehr wenig Zeit und Kraft in Anspruch nimmt oder bei früheren Arbeiten genommen hat. Höchst drückend aber fühle ich bei schleunigen Arbeiten meine äusseren Verhältnisse«\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Er prägte das für ihn bezeichnende Wort: »Unabhängigkeit ist das grosse Losungswort für Geistesarbeiten in die Tiefe.«}\endgroup.

Solche trübe Stimmungen wurden abgelöst durch frohlockende Ausrufe\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{G.-O. Nr. 596.}\endgroup: »Ich habe viel, viel Schönes herausgebracht!« So gelang ihm als ein glück-
\clearpage\SourceLeaf{121}\HistoricalHead{114}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent licher Fund die Generalisierung des \textsc{Legendre}schen Theorems, dass auf der Kugel die Seiten proxime den Sinus der um ein Drittel des sphärischen Excesses verminderten Winkel proportional sind\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. \textsc{Legendre}, \textit{Éléments de géométrie}, 14. édition.\quad Bruxelles 1832, Seite 411.}\endgroup, auf krumme Flächen \textls[120]{jeder} Art auszudehnen, wo die Verteilung ungleich geschehen muss\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textit{Disquisitiones c.\,s.\,c.} art. 29, Werke IV, S. 285; G.-O. Nr. 593.}\endgroup.

\textbf{48. Ausgleichung, Krayenhoffsche Triangulation, Theoria combinationis Pars III.}\par
\noindent Da \textsc{Gauss} damals hoffte, die Beobachtungen am Zenitsektor gleichzeitig mit \textsc{Schumacher} noch im Spätsommer vornehmen zu können, beschäftigte er sich im Sommer 1826 bereits mit Vorbereitungen dazu.

Im Frühjahr 1827 begann \textsc{Gauss} die scharfe Ausgleichung seines Dreiecksnetzes, das 32 Punkte, 51 Dreiecke und 146 Richtungen enthielt.\quad Die Ausgleichung der Höhen hatte er als ein viel leichteres Geschäft bereits im April beendet.\quad Aber die Ausgleichung des Winkelsystems, bei der alle Willkür ausgeschlossen werden sollte, war ein sehr beschwerliches Geschäft.\quad Insbesondere war es langweilig, bei allen Messungen vorher die kleinen Reduktionen anzubringen.\quad Es handelte sich um die von \textsc{Gauss} gefundene Reduktion wegen der Höhe des Objekts über der Erdoberfläche, die daher rührt, dass die Punkte, die in einer Vertikallinie liegen, nicht in einer Vertikalebene erscheinen, während \textsc{Bessel} die weniger erhebliche wegen des Winkels der geodätischen Linie mit dem Vertikalschnitt angebracht hatte\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{G.-O. Nr. 602.\quad Vergl. \textsc{Galle}, \textit{Über die Gauss-Besselschen Azimutreduktionen.\quad Lotabweichungen im Harz.}\quad Veröffentl. des Preuss. Geodätischen Instituts. N.\,F. Nr. 36.\quad Anhang.\quad Berlin 1908.}\endgroup.\quad Den grössten Betrag (\(-\,0\overset{\prime\prime}{,}041\)) hatte die \textsc{Gauss}sche Reduktion bei der Richtung von Lichtenberg zum Brocken.

Sodann nahm \textsc{Gauss} von neuem eine Prüfung der \textsc{Krayenhoff}schen Messungen im Innern von Holland vor, die ihn über seine eigenen Richtungsfehler (in maximo \(1\overset{\prime\prime}{,}3\)) beruhigten.\quad Denn wenn auch die Schlussfehler der Dreiecke stimmten, so zeigte sich durch Prüfung der Seitenverhältnisse, dass z.\,B. in einem von \textsc{Krayenhoff} gemessenen Fünfeck die Winkel an der Peripherie im Durchschnitt \(3\overset{\prime\prime}{,}0\) geändert werden müssten, so dass Fehler der Winkelsumme im Dreieck von \(10''\) zu erwarten waren.\quad Diese Anomalien konnten aber in Holland bei kurzen Sichten und hochgelegenen Stationen nicht den Wirkungen der Seitenrefraktion, sondern mussten den Messungen
\clearpage\SourceLeaf{122}\HistoricalHead{115}{R}{VORBEREITUNG ZU DEN SEKTORBEOBACHTUNGEN.}\HistoricalFoot{}{15*}
\noindent selbst zur Last gelegt werden. \textsc{Krayenhoffs} \textit{Précis historique des opérations trigonométriques faites en Hollande} (La Haye 1815) hatte er sich für diese Untersuchungen von \textsc{Olbers} zugleich mit \textsc{Müllers} Karte geliehen.

Die Beschäftigung mit den Bedingungen, denen die Messungen in einem Dreiecksnetze zu genügen haben, gab \textsc{Gauss} den Anstoss, in einem Supplementum oder dritten Teil seiner Theorie der Kombination der Beobachtungen\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Dieser dritte Teil betrifft den Fall »wo die data der Aufgabe nicht in \textls[120]{der} Form vorliegen, die im 1. Teil vorausgesetzt wird. Ob man sie gleich immer in diese Form bringen \textls[120]{kann}, so ist es doch oft vorteilhaft, es nicht zu tun, sondern die Aufgabe auf eine ganz eigene Art zu behandeln«. G.-E. 9. 7. 26.}\endgroup) die Ausgleichung nach der Methode der kleinsten Quadrate nach bedingten Beobachtungen niederzulegen. Er illustrierte sie durch zwei Beispiele, von denen das erste der \textsc{Krayenhoff}schen Triangulation\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{»Beiläufig ist daraus indirekt auch ersichtlich, wie weit die \textsc{Krayenhoff}schen Messungen von derjenigen Genauigkeit entfernt sind, die man ihnen mit Unrecht beigelegt hat.« G.-B. Nr. 154.}\endgroup) entnommen ist und 9 Punkte derselben umfasst, während das zweite das Netz zwischen den 5 Punkten Falkenberg, Breithorn, Hauselberg, Wulfsode, Wilsede seiner eigenen Triangulation entnommen ist. Diese Dreiecke benutzte er dann auch, um die Genauigkeit zu ermitteln, mit welcher eine Seite (Falkenberg-Breithorn) aus einer andern (Wilsede-Wulfsode) mit Hilfe der ausgeglichenen Beobachtungen bestimmt werden kann. In kurzer Zeit war diese Arbeit vollendet\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\GaussNewcommand{\thefootnote}{3)}\footnotetext{Bei der Ausarbeitung machte ihm vorzüglich die Wahl der Bezeichnungen viel Plage. G.-E. 9.7.26. »Keine meiner Schriften hat mich in dieser Beziehung mehr Zeit gekostet, als das \textit{Suppl. theor. comb.}; worin so viele Sachen zu bezeichnen waren; blos aus diesem Grunde (und weil man beim ersten Ausarbeiten sich gleichsam festfährt) hat sie wohl 3 oder 4 mal umgearbeitet werden müssen.« G.-G. 29. 12. 1839.}\endgroup), die er als einen Teil des projektierten Werkes über höhere Geodäsie ansah, den er aber als eine selbständige Abhandlung herauszugeben vorzog. Am 16. September 1826 legte er sie der Göttinger Sozietät vor.

\bigskip
\begin{center}\rule{.17\textwidth}{.4pt}\end{center}
\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-122b}{}\HistoricalHead{115}{R}{VORBEREITUNG ZU DEN SEKTORBEOBACHTUNGEN.}
\begin{center}\textbf{XII. Abschnitt.\quad Vorbereitung zu den Sektorbeobachtungen.}\end{center}

\textbf{49. Bestimmung der Instrumentalfehler.} Im Beginn des Jahres 1827 wusste \textsc{Gauss} selbst noch nicht, ob er seine Messungsarbeiten als vollendet ansehen sollte oder nicht\begingroup\GaussNewcommand{\thefootnote}{4}\footnotemark\GaussNewcommand{\thefootnote}{4)}\footnotetext{G.-\textsc{Sch}. Nr. 265.}\endgroup). Er wollte eine zweite Verbindung über Bentheim nur
\clearpage\SourceLeaf{123}\HistoricalHead{116}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent dann herstellen, wenn es verlangt würde, aber sich nicht dazu drängen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Um Anfang April sandte er ein Schreiben an \textsc{Münster}, in dem er schrieb, dass er auch künftig seine Kräfte den trigonometrischen Messungen zur Verfügung stellen wolle, wenn es von ihm gefordert würde.}\endgroup. Dagegen sah er die Bestimmung des Breitenunterschiedes zwischen Altona und Göttingen als ein dringendes Erfordernis an\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{G.-\textsc{Sch.} Nr. 285. Wie \textsc{Cato} seine Reden mit ceterum censeo, so schloss \textsc{Gauss} seine Briefe an \textsc{Schumacher} mit einer Mahnung, den Breitenunterschied nicht zu vergessen.}\endgroup. Sehr erwünscht kam es ihm, dass der Herzog \textsc{von Sussex} der Sternwarte eine gute Pendeluhr von \textsc{Hardy} zum Geschenk machte.

Es gereichte \textsc{Gauss}, wie er an \textsc{Olbers} schreibt\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{G.-O. Nr. 596.}\endgroup, zum Vergnügen, eine Idee zuerst ins Leben gerufen zu haben, die für die gesamte praktische Astronomie von unendlicher Wichtigkeit sei\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{Vergl. F. A. L. \textsc{Ambronn}, \textit{Instrumentenkunde,} Teil I, Berlin 1899, Seite 296.}\endgroup. Die Idee, die in ähnlicher Weise schon \textsc{Rittenhouse}\begingroup\GaussNewcommand{\thefootnote}{5)}\footnotemark\footnotetext{Vergl. die Bemerkung von \textsc{Kater} in den Astronomischen Nachrichten, Band 4 (1826), S. 225.}\endgroup{} und \textsc{Lambert}\begingroup\GaussNewcommand{\thefootnote}{6)}\footnotemark\footnotetext{J. H. \textsc{Lambert}, \textit{Deutscher gelehrter Briefwechsel,} Augsburg 1782---84, Band 3, S. 199, vergl. Band 4, S. 209.}\endgroup{} gehabt hatten, war bis dahin noch eine tote, jetzt war sie lebend: »Es scheint, dass sie in den Köpfen der praktischen Astronomen erst recht zur Klarheit bringt, für jede Aufgabe der praktischen Astronomie das direkte Mittel sofort aufzuspüren und dadurch gewissermassen erst dieses Feld der Geistestätigkeit zu einer Wissenschaft zu machen, das bisher nur ein dunkles Herumtappen war. Die Anwendbarkeit jener Idee ist von unerschöpflicher Mannigfaltigkeit; ich habe zuerst nur ein paar Fälle angedeutet, viele andre sind mir ausserdem zum Teil gleich anfangs, zum Teil nachher eingefallen«\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\endgroup. \textsc{Gauss} hat nun nichts über diesen Gedanken, der ihn damals beschäftigte, veröffentlicht und es scheint auch in seinem Nachlasse nichts darüber vorhanden zu sein. Wenn daher auch über die ursprüngliche allgemeinste Idee\begingroup\GaussNewcommand{\thefootnote}{7)}\footnotemark\footnotetext{Die allgemeine Idee dürfte darin bestanden haben, dass ohne mechanische Eingriffe am Instrument mit Hilfe rein optischer Methoden Instrumentalfehler bestimmt oder eliminiert werden. Sie beruhen einmal darauf, dass die von einem durch Beleuchtung sichtbar gemachten Punkte der Brennebene eines Fernrohrs ausgehenden Lichtstrahlen das Objektiv desselben parallel verlassen und dann in das Objektiv des mit dem Beobachtungsinstrument verbundenen Fernrohrs eintretend sich wieder in der Brennebene dieses Fernrohrs vereinigen; sodann dass die aus dem vertikal gestellten Beobachtungsrohr parallel austretenden Lichtstrahlen durch einen horizontalen Spiegel in dasselbe Fernrohr zurückgeworfen werden, endlich dass ein Stern direkt}\endgroup{} nichts vorliegt, so sind doch verschiedene Formen, in denen
\clearpage\SourceLeaf{124}\HistoricalHead{117}{R}{VORBEREITUNG ZU DEN SEKTORBEOBACHTUNGEN.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{und sein Spiegelbild im horizontalen Spiegel eingestellt werden. Auf diesen Wegen können der Zenitpunkt bezw. Nadir- oder Horizontpunkt des Kreises, der Kollimationsfehler, die Biegung, die Fadendistanzen, der Fokus usw. bestimmt werden.}\endgroup
\noindent sie in die Erscheinung getreten ist, dadurch bekannt geworden, dass andere ihm, wie das öfter geschehen ist, in der Veröffentlichung zuvorgekommen sind. Zuerst war es \textsc{Bessel}, der die Methode, die Biegung astronomischer Fernrohre zu bestimmen, in den Astronomischen Nachrichten\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Band 3, Altona 1825, Nr. 61. Briefwechsel \textsc{Olbers-Bessel}, Nr. 382.}\endgroup{} veröffentlichte, die mit derjenigen von \textsc{Gauss} übereinstimmte, von der \textsc{Bessel} im Juli 1824 \textsc{Olbers} Mitteilung gemacht hatte. Sodann schrieb \textsc{Bohnenberger} über eine neue Methode, den Indexfehler eines Höhenkreises zu bestimmen und die Horizontalachse eines Mittagsfernrohres ohne Lot oder Libelle zu berichtigen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Astronomische Nachrichten, Band 4, 1826, Nr. 89.}\endgroup. \textsc{Gauss} hatte dieselbe Idee zur Bestimmung des Kollimationsfehlers gleich anfangs gehabt, aber die Ausführbarkeit war ihm noch schwierig erschienen\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{»Ich wusste nicht recht, wo ich die Illumination anbringen sollte; \textsc{Bohnenberger} hat nun die praktische Ausführbarkeit bewährt, obgleich ich wünschte, dass er in seiner Beschreibung etwas deutlicher gewesen wäre. Er bringt bei doppeltem Okular sie zwischen beiden an; aber bei einfachem zwischen dem Netz und dem Augendeckel. Zwischen beiden sitzt ja aber das Glas beinahe in der Mitte der Theorie nach; ist nun sein Illuminateur zwischen Netz und Okular, oder zwischen Okular und Augendeckel? Welche Form hat der Illuminateur und welche Grösse ungefähr die Öffnung? Ich werde nun darüber, da \textsc{Bohnenberger} so unvollständig sich ausdrückt, Versuche machen, obwohl es unangenehm ist, dazu ein Okular gleichsam erst aufopfern zu müssen, da hier niemand auf solche Glasarbeiten eingerichtet ist. Es wäre vielleicht gut, die ganze letzte Okularröhre von Glas zu machen.« G.-O. Nr. 596.}\endgroup. Erst jetzt gelang es ihm, wie er an \textsc{Olbers} am 14. Juli 1826 schrieb, den Nadirpunkt nach dieser Methode zu bestimmen\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{G.-O. Nr. 604.}\endgroup, wobei er nicht die Fäden im Quecksilberhorizont mit ihrem Spiegelbild zur Deckung brachte, sondern zwei symmetrische Einstellungen in die Mitte der Fäden machte\begingroup\GaussNewcommand{\thefootnote}{5)}\footnotemark\footnotetext{G.-\textsc{Sch.} Nr. 274.}\endgroup.

Eine andere Messung, die mit den Vorbereitungen der Breitenbestimmung zusammenhing, war die Bestimmung der Teilungsfehler des \textsc{Reichenbach}schen Meridiankreises. An diesem war 1824 durch 89 Beobachtungen des Polarsterns die absolute Polhöhe von Göttingen erhalten worden. Andrerseits sind dann auch die Zenitdistanzen der 43 Sterne, die am Zenitsektor zur relativen Polhöhenbestimmung von Göttingen gegen Altona verwendet sind, zur Kontrolle noch am \textsc{Reichenbach}schen Meridiankreise gemessen worden\begingroup\GaussNewcommand{\thefootnote}{6)}\footnotemark\footnotetext{\textit{Breitenunterschied,} Art. 11, 21, Werke IX, S. 39. 50.}\endgroup, was \textsc{Gauss}
\clearpage\SourceLeaf{125}\HistoricalHead{118}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent sicherlich von vornherein ins Auge gefasst hatte. Es wurden mit vier von \textsc{Repsold} gelieferten Mikroskopen 30 Teilstriche von 12 zu 12 Grad je fast 200 Mal in abgeänderten Kombinationen eingestellt. Anfangs hatte sich \textsc{Gauss} vorgenommen, die Untersuchung auf die doppelte Anzahl der Teilstriche auszudehnen, gab aber des grossen dazu erforderlichen Zeitaufwands wegen angesichts der Geringfügigkeit der erhaltenen Verbesserungen diese Absicht auf. Von diesem Zeitpunkt ab hat er immer zwei \textsc{Repsold}sche Mikroskope zur Ablesung des Kreises benutzt.

\textbf{50. Zwei Veröffentlichungen. Katalog der Koordinaten.} \textsc{Schumacher} sandte \textsc{Gauss} die Ergebnisse der vorjährigen Chronometer-Expedition, die eine gute Übereinstimmung zeigten\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Die Chronometerbeobachtungen sind 1824 bei Gelegenheit der von der englischen Admiralität veranstalteten Expedition zur chronometrischen Bestimmung der Längenunterschiede zwischen Altona, Bremen, Helgoland und Greenwich ausgeführt worden. Astronomische Nachrichten, Band 5, 1827, S. 225. Die Übereinstimmung des Längenunterschieds zwischen Altona und Helgoland bezeichnet \textsc{Gauss} als bewundernswert. G.-\textsc{Sch}. Nr. 279.}\endgroup, da \textsc{Tiarks} um Rat gebeten hatte, wie er die Längendifferenzen aus diesen Elementen ableiten solle. Diese Anregung gab \textsc{Gauss} Veranlassung einen Artikel über chronometrische Längenbestimmungen für die Astronomischen Nachrichten zu verfassen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Astronomische Nachrichten, Band 5, 1827, S. 227.}\endgroup. Er weist in dieser Abhandlung, in der die Fehlergleichungen aufgestellt und die Gewichte den Längendifferenzen umgekehrt proportional gesetzt werden, noch besonders darauf hin, bei der Auflösung der Gleichungen nach der Methode der kleinsten Quadrate Näherungswerte der Unbekannten einzuführen und deren Verbesserungen als neue Unbekannte zu betrachten.

Im Oktober erhielt \textsc{Gauss} den Besuch von \textsc{Schumacher}, der auf der Hin- und Rückreise von München bei ihm einkehrte. \textsc{Gauss} hatte bei dieser Gelegenheit \textsc{Schumacher} einige Belehrung über die Berichtigung des Heliotropen der zweiten Konstruktion gegeben. Auf Wunsch von \textsc{Schumacher} schickte er ihm noch einen Aufsatz über diese Berichtigungsmethoden, der, nachdem ihn \textsc{Clausen} ins Reine geschrieben, im Anfang 1827 dann auch im Druck mit erläuternden Figuren erschienen ist\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Astronomische Nachrichten, Band 5, 1827, Nr. 116.}\endgroup.

Eine sehr ermüdende und zeitraubende Beschäftigung bestand in der Berechnung der Koordinaten der Nebenpunkte; \textsc{Gauss} konnte einen Katalog
\clearpage\SourceLeaf{126}\HistoricalHead{119}{R}{BESTIMMUNG DES BREITENUNTERSCHIEDES.}\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent aufstellen, der fast 400 Punkte enthielt, schliesslich legte er aber diese Arbeit bei Seite, obgleich noch der südliche Teil seines Messungsgebietes fehlte, und widmete sich bei Beginn des neuen Jahres der eigentlichen Ausarbeitung der dritten geodätischen Abhandlung, wie er die \textit{Disquisitiones} anfänglich bezeichnete. Unter den Theoremen, die er bereits gefunden hatte, befand sich der Lehrsatz, dass die Verbindungslinie der Endpunkte der von einem Punkte ausgehenden geodätischen Linien gleicher Länge auf ihnen allen senkrecht stehen\footnotemark[1]. \textsc{Gauss} erwähnt dann die höchst zierliche Relation zwischen der Summe der Winkel eines durch kürzeste Linien begrenzten Polygons und der Fläche, die die Normalen auf der krummen Fläche an der Himmelskugel ausfüllen\footnotemark[2]. Er gedachte auch die allgemeine Theorie der Reduktion der beobachteten Winkel auf die Winkel, die bei der konformen Projektion zwischen den geradlinigen Verbindungen stattfinden, in diese Abhandlung aufzunehmen\footnotemark[3], hat dann aber tatsächlich die Abbildungsaufgaben zurückgestellt\footnotemark[4].

\begin{center}\rule{6em}{0.4pt}\end{center}

\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-126b}{}\HistoricalHead{119}{R}{BESTIMMUNG DES BREITENUNTERSCHIEDES.}
\begin{center}\textbf{XIII. Abschnitt.\quad Bestimmung des Breitenunterschiedes.}\end{center}

\textbf{51. Die Beobachtungen am Sektor.}\quad\textsc{Schumacher} hatte Sir \textsc{Edward Sabine} gebeten, ein unveränderliches Pendel für ihn zu bestellen und damit an dem Platze, wo \textsc{Kater} eine Schweremessung gemacht hatte, zu beobachten. \textsc{Sabine} stellte darauf seinen Besuch in Altona in Aussicht, wohin er das Pendel selbst bringen wollte. Dies schien \textsc{Schumacher} eine günstige Gelegenheit, den
\footnotetext[1]{\textit{Disquisitiones circa superficies curvas} Art. 15. Werke IV, S. 239.}
\footnotetext[2]{Hierauf bezieht sich vermutlich eine Bemerkung, die auf demselben Blatte steht, dem die Notiz [8] in Werke IX, S. 113 entnommen ist. Sie lautet:\par »Dieses Theorem integriert und mit \(dr\cdot\mathrm{tang}\,i-d\varphi=0\) verbunden, welches die charakteristische Bedingung für die Darstellung der kürzesten Linie enthält, indem \(90^0-i\) die Neigung eines Elements der Darstellung gegen die Linie konstanter \(n\) enthält, dient zum einfachen Beweise des schönen Lehrsatzes, dass der Überschuss der Winkel eines durch kürzeste Linien begrenzten Polygons über \(360^0\) allemal dem Flächeninhalt der korrespondierenden Figur auf der Himmelskugel, Radius \(=1\), gleich ist.«\par Für das Dreieck ist der Satz im Art. 20, Werke IV, S. 244, der Abhandlung gegeben.}
\footnotetext[3]{Also etwa dasjenige, was in Art. 12 der ersten Abhandlung der \textit{Untersuchungen über Gegenstände der höheren Geodäsie}, Werke IV, S. 275, enthalten ist.}
\footnotetext[4]{G.-O. Nr. 607.}
\clearpage\SourceLeaf{127}\HistoricalHead{120}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent \textsc{Ramsden}schen Sektor nach seiner Verwendung in Göttingen und Altona wieder nach England zurück zu befördern. Er schlug deshalb \textsc{Gauss} vor, die Breitenbeobachtungen im März und April vorzunehmen, an denen er dann allerdings selbst in vollem Umfange teilzunehmen durch eine notwendige Reise nach Kopenhagen verhindert war, und empfahl, den Ingenierleutnant v. \textsc{Nehus} auf Kosten der dänischen Regierung als Gehilfen bei diesen Beobachtungen zu verwenden, den er als tüchtigen Beobachter und angenehmen Gesellschafter rühmte. Obgleich \textsc{Gauss} lieber gesehen hätte, wenn \textsc{Schumacher} selbst nach Göttingen gekommen wäre, erklärte er sich doch auch mit der Assistenz von \textsc{Nehus} einverstanden. Er rechnete darauf, dass \textsc{Schumacher} bei Zeiten die nötigen Vorkehrungen für die Aufstellung des Sektors in seinem Garten in Altona, in dem auch die Sternwarte lag, treffen würde, wo unter demselben Beobachtungszelte, das \textsc{Mudge} in England gebraucht hatte, die Beobachtungen vorgenommen werden sollten. \textsc{Gauss} ging nun an die Auswahl der Sterne, bei der er den Rat von \textsc{Schumacher} erbitten musste, da er über die Lichtstärke des Sektors nicht unterrichtet war, während \textsc{Schumacher} ihn schon durch die Beobachtungen in Kopenhagen kannte. Nachdem \textsc{Nehus} im März nach Göttingen gekommen war, wo ihm \textsc{Gauss} eine Unterkunft in der Nähe der Sternwarte besorgt hatte, begannen in den ersten Tagen des April die Beobachtungen, bei denen \textsc{Gauss} die Einstellungen machte und die Antritte an die Meridianfäden beobachtete, während \textsc{Nehus} die Ablesung der Mikrometerschrauben und die Einstellung des Lotfadens besorgte, auch darauf achtete, dass das Wassergefäss, worin das Lot eintauchte, immer gehörig gefüllt war. Am 16. Mai konnte der Sektor von Göttingen nach Altona abgehen, wohin ihn \textsc{Rumpf} transportierte, und \textsc{Gauss} begann dort wieder dieselben 43 Sterne, die in Göttingen benutzt waren, zu beobachten. Anfangs war das Wetter so ungünstig, dass er fürchtete, zu einem Teile der Göttinger Beobachtungen die korrespondierenden nicht bekommen zu können, dazu fehlte ihm bis Ende des Monats die Hülfe von \textsc{Nehus}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Das Befinden von \textsc{Gauss} war noch durch Unannehmlichkeiten, »bei denen er sich nur leidend verhalten konnte«, affiziert; zu diesen gehörten Schwierigkeiten, die man seinem Sohne \textsc{Joseph} beim Eintritt in die Offizierslaufbahn wegen geringer Kurzsichtigkeit machte. \textsc{Joseph} hatte nach der Teilnahme an den Gradmessungsarbeiten alle Neigung zur Jurisprudenz verloren und sich bei der Artillerie beworben.}\endgroup. Um den 20. Juli wurden auch die Messungen in Altona beendet, wo \textsc{Gauss} die Gastfreundschaft von \textsc{Schu}-
\clearpage\SourceLeaf{128}\HistoricalHead{121}{R}{BESTIMMUNG DES BREITENUNTERSCHIEDES.}\HistoricalFoot{XI 2 Abh. 1.}{16}
\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote})}%
\noindent \textsc{macher} genossen hatte. In Göttingen und Altona zusammen hatte \textsc{Gauss} gegen 900 Beobachtungen gemacht, wobei jeder Stern möglichst 12\,mal eingestellt wurde. Der mittlere Fehler einer Beobachtung war annähernd derselbe, wie an dem Meridiankreise. Die Beobachtungen waren besonders auch dadurch anstrengend gewesen, das sie oft bis 4 oder 5 Uhr morgens gedauert hatten\footnote{G.-O. Nr. 164.}.

Da die Ankunft von \textsc{Sabine}, der sich auf eine Anfrage von \textsc{Gauss} bereit erklärt hatte, den Transport des Sektors zu übernehmen, sich hinzögerte, so beauftragte \textsc{Gauss} damit den Hauptmann \textsc{Müller}, der die Überführung nach England erledigen konnte, ohne Schwierigkeiten zu begegnen.

\textsc{Gauss} hatte noch \textsc{Hansen} aufgefordert; die in Göttingen und Altona beobachteten Sterne auch am \textsc{Ertel}schen zweifüssigen Meridiankreise der Seeberger Sternwarte zu beobachten, da der Breitenunterschied zwischen Göttingen und Seeberg durch die trigonometrische Verbindung beider Sternwarten auf Grund der \textsc{Gauss}schen und \textsc{Müffling}schen Dreiecke ein noch erhöhtes Interesse beanspruchte. Auch \textsc{Hansen} ermittelte täglich meistens zweimal den Kollimationsfehler durch Einstellung auf den Nadirpunkt, nachdem er im Herbst 1826 dieses Verfahren in Göttingen praktisch kennen gelernt hatte. Der Breitenunterschied ergab sich zwischen Seeberg und Göttingen \(0\overset{\prime\prime}{,}73\) kleiner als aus der Dreiecksverbindung, während, wie bereits erwähnt\footnote{Seite 88.}, die Polhöhe von Altona um \(5\overset{\prime\prime}{,}52\) kleiner aus den astronomischen Beobachtungen folgte, als aus dem gemessenen Meridianbogen, für dessen Berechnung allerdings der vorläufige Wert der Braaker Basis angenommen werden musste.

\textsc{Gauss} hatte die Abhandlung über die krummen Flächen zwar schon im März vollendet, sie aber noch nicht der Sozietät überreicht, weil zur Ostermesse kein Band der Denkschriften herauskam. Erst im Oktober übergab er sie der Gesellschaft\footnote{Werke IX, S. 377.} und liess am 5. November eine Selbstanzeige derselben erscheinen\footnote{Werke IV, S. 341.\quad Göttingische gelehrte Anzeigen, Stück 177, Seite 1761---1768.\quad 1827 Nov. 5.}.

Nachdem sich die Lotabweichung zwischen Göttingen und Altona durch die Sektorbeobachtungen bestätigt hatte, dachte \textsc{Gauss} daran, noch einen Zwischen-
\clearpage\SourceLeaf{129}\HistoricalHead{122}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent punkt einzuschalten. Mit dem Sektor war dies unter den obwaltenden Umständen nicht möglich; \textsc{Schumacher} sollte daher mit einem im Ersten Vertikal aufzustellenden Passageninstrumente zunächst in Altona beginnen, dann wollte \textsc{Gauss} mit ihm gemeinsam in Celle\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Er fasste wohl auch Celle deshalb ins Auge, weil sich sein Sohn \textsc{Eugen} dort aufhielt.}\endgroup{} beobachten; zum Schlusse wollte \textsc{Gauss} selbst noch in Göttingen eine neue Polhöhenbestimmung machen. Indessen konnte sich \textsc{Schumacher}, wenigstens im laufenden Jahre nicht, auf diese Beobachtungen einlassen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{G.-\textsc{Sch.} Nr. 305.}\endgroup.

Am Ende des Jahres konnte der Druck des \textit{Supplementum theoriae combinationis} beginnen, nachdem die Vorlesung über die quadratischen Reste herausgekommen war.

Der \textit{Breitenunterschied} erschien erst im folgenden Jahre (1828) im Verlage von Vandenhoek \& Rupprecht in Göttingen; anfangs war an eine Veröffentlichung in den von \textsc{Schumacher} als Ergänzungshefte der Astronomischen Nachrichten herausgegebenen astronomischen Abhandlungen gedacht. \textsc{Gauss} hatte nämlich eine Abhandlung über die mathematische Theorie der Refraktion von Dr. J. C. \textsc{Eduard Schmidt}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{I. C. E. \textsc{Schmidt} hatte sich bereits mit Kometenrechnungen beschäftigt (Komet von 1823, Nr. 165 in J. G. \textsc{Galle}s Verzeichnis, Astr. Jahrbuch 1827, 129). Durch \textsc{Gauss} wurde er veranlasst, eine erweiterte und verbesserte Ausgleichung der Gradmessungen zur Bestimmung der Erddimensionen vorzunehmen, wobei die in den Zwischenpunkten beobachteten Polhöhen mit berücksichtigt wurden und insbesondere auch die hannoversche Gradmessung zugezogen wurde. In seinem Lehrbuche der mathematischen und physischen Geographie, Göttingen 1829---30 sind die Ergebnisse noch weiter fortgesetzter Berechnungen mitgeteilt. Vergl. \textsc{Jordan}, \textit{Handbuch der Vermessungskunde}, Band III (1916), S. 8.}\endgroup, dessen Talente er sehr hoch hielt\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{G.-\textsc{Sch.} Nr. 316.}\endgroup, für das vierte Heft der Astronomischen Abhandlungen in Vorschlag gebracht, weil es \textsc{Schmidt} bis dahin nicht gelungen war, einen Verleger zu finden. Als ihm dies aber doch gelang, was seiner bedrängten Lage durch ein kleines Honorar nachhelfen sollte, bot \textsc{Gauss} die Zenitsektormessungen, die nahezu denselben Raum einnehmen würden, \textsc{Schumacher} zur Veröffentlichung an derselben Stelle an, da er der Einverleibung in die \textit{Commentationes} der Göttinger Sozietät deshalb abgeneigt war, weil er ungern etwas in fremder Sprache erscheinen liess\begingroup\GaussNewcommand{\thefootnote}{5)}\footnote{Erst am 27. Juni 1837 stellte O. \textsc{Müller} den Antrag auf Zulassung der deutschen Sprache in den Verhandlungen und Schriften der Gesellschaft der Wissenschaften in Göttingen. Unter den sämtlich zustimmenden Voten befand sich auch das von \textsc{Gauss}. Göttinger Festschrift, Berlin 1901, S. 210 Anm.}\endgroup.
\clearpage\SourceLeaf{130}\HistoricalHead{123}{R}{DIE ERDGESTALT.}\HistoricalFoot{}{16*}
\noindent\textsc{Schumacher} rechnete sich dies Anerbieten zu grosser Ehre an und liess ein Porträt von \textsc{Gauss} lithographieren, das dann, als \textsc{Gauss} zurücktrat\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{G.-\textsc{Sch}. Nr. 332, 333. \textsc{Gauss} gab fünf Gründe an, die Schrift einem Buchhändler in Verlag zu geben: »1) dass ich dadurch den Vorteil erreiche, dass die Schrift unter meinen Augen gedruckt werden kann, also, da mir immer in der Handschrift vieles entgeht, was gedruckt mir sogleich auffällt, viel korrekter; 2) dass der Druck des Anfangs dann schon beginnen kann, ehe das Ganze vollendet ist; 3) dass es wohl allerdings schicklicher ist, dass die Resultate einer auf öffentliche Autorität und Kosten ausgeführten Arbeit nicht als ein Artikel in einem Heft einer periodischen Sammlung, sondern wie eine selbständige Schrift erscheint; 4) dass der buchhändlerische Vertrieb gewöhnlich sich eine leichtere Zirkulation zu verschaffen weiss; 5) dass Sie [\textsc{Schumacher}] selbst dabei gar kein weiteres Interesse haben, sondern dass, so wie Ihr König zum Besten der Wissenschaft Kosten, Sie Ihrerseits Zeit und Mühe lediglich opfern, um das Erscheinen von Arbeiten zu befördern, die sonst vielleicht ungedruckt bleiben müssten«.}\endgroup, als Beilage der Astronomischen Nachrichten erschienen ist.

\bigskip
\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-130b}{}\HistoricalHead{123}{R}{DIE ERDGESTALT.}
\begin{center}\textbf{XIV. Abschnitt.\quad Die Erdgestalt.}\end{center}
\textbf{52. Definition der Erdfigur, Laplacesche Gleichung.} Die im IX. Bande der Werke abgedruckte \textit{Bestimmung des Breitenunterschiedes} usw. kann als ein Muster gedrängter Darstellung der Beobachtungen und umfassender Berücksichtigung aller Fehlerquellen bei der Behandlung nach der Methode der kleinsten Quadrate gelten. Sie enthält ausser den Ergebnissen der Beobachtungen und der Vergleichung mit dem terrestrischen Bogen und Zusätzen über den Breitenunterschied zwischen Göttingen und Seeberg und über die Erddimensionen im Artikel 20 zum ersten Male die deutliche Definition der Erdgestalt, die zur Grundlage für die weitere Entwicklung der Geodäsie geworden ist\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Von den Definitionen von \textsc{Gauss} und \textsc{Bessel} (Astronomische Nachrichten 14, S. 269) ist \textsc{Heinrich Bruns} in seiner Abhandlung »\textit{Die Figur der Erde}« (Publikation des Kgl. Preussischen Geodätischen Instituts, Berlin 1878) ausgegangen. Er hat jedoch an die Stelle der Entwicklung einer besonderen durch die Bezeichnung »mathematische Figur der Erde« von den übrigen ausgezeichneten Niveaufläche die Ermittlung der Kräftefunktion als Aufgabe der Geodäsie hingestellt. Seite 4: »Nach der \textsc{Gauss}-\textsc{Bessel}schen Definition ist die mathematische Figur der Erde eine von den Niveauflächen und zwar diejenige, von der die Oberfläche der Weltmeere einen Teil bildet. Hierbei wird stillschweigend vorausgesetzt, dass die Meeresoberfläche eine Niveaufläche sei, eine Annahme, welche offenbar nicht in aller Strenge richtig ist«. Seite 5: »Erstlich ist, ganz abgesehen von den rascheren und vorübergehenden Barometerschwankungen, der mittlere}\endgroup:
\clearpage\SourceLeaf{131}\HistoricalHead{124}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
»Was wir im geometrischen Sinn Oberfläche der Erde nennen, ist nichts anderes als diejenige Fläche, welche überall die Richtung der Schwere senkrecht schneidet, und von der die Oberfläche des Weltmeers einen Teil ausmacht. Die Richtung der Schwere an jedem Punkte wird aber durch die Gestalt des festen Teils der Erde und seine ungleiche Dichtigkeit bestimmt, und an der äussern Rinde der Erde, von der allein wir etwas wissen, zeigt sich diese Gestalt und Dichtigkeit als höchst unregelmässig\,: die Unregelmässigkeit der Dichtigkeit mag sich leicht noch ziemlich tief unter die äussere Rinde erstrecken, und entzieht sich ganz unsern Berechnungen, zu welchen fast alle Data fehlen. Die geometrische Oberfläche ist das Produkt der Gesammtwirkung dieser ungleich verteilten Elemente, und anstatt vorkommende unzweideutige Beweise der Unregelmässigkeit befremdend zu finden, scheint es eher zu bewundern, dass sie nicht noch grösser ist. .\ .\ .\ .\ Bei dieser Sachlage hindert aber noch nichts, die Erde im Ganzen als ein elliptisches Revolutionssphäroid zu betrachten, von dem die wirkliche (geometrische) Oberfläche überall bald in stärkern, bald in schwächern, bald in kürzern, bald in längern Undulationen abweicht.«

Des Zusammenhanges wegen soll an dieser Stelle auf eine 1830 in den Göttinger gelehrten Anzeigen (Werke IV, S. 370) erschienene Besprechung eingegangen werden. \textsc{Gauss} hatte mit lebhafter Anteilnahme den Plan für die Fortsetzung der Längengradmessung Brest-Wien bis zur österreichischen Grenze und darüber hinaus durch Russland bis zum Ural verfolgt. Die noch ältere, von \textsc{Laplace} angeregte Gradmessung längs des 45. Breitengrades war 1821---23\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent jährliche Luftdruck im Meeresniveau nicht konstant. Zweitens lässt sich zeigen, dass die von Sonne und Mond hervorgerufenen Oszillationen des Meeres sich in dem mittleren Meeresspiegel im Allgemeinen nicht zu dem Betrage Null ausgleichen«. Seite 6\,: »Drittens lehrt die Existenz der beständigen Meeresströmungen, dass der mittlere Meeresspiegel keine Niveaufläche sein kann«. »Man hat also bei der \textsc{Gauss-Bessel}schen Definition die Bedingung fallen zu lassen, durch welche eine der Niveauflächen als mathematische Figur der Erde charakterisiert wird«. Seite 7\,: »Will man jedoch, um von einer bestimmten mathematischen Figur der Erde im Sinne der \textsc{Gauss-Bessel}schen Definition reden zu können, die im Vergleich zu den Dimensionen des Erdkörpers geringfügigen Unterschiede zwischen den einzelnen Geoiden vernachlässigen, so ist offenbar mit dem aus dem Vorangehenden sich ergebenden Vorbehalt nichts dagegen einzuwenden«. \textsc{Gauss} legte auf die Ausdrucksweise nicht immer besonderen Wert, sondern nur darauf, dass der Mathematiker sich der Sachen bewusst bleibe (G.-\textsc{Sch}. Nr. 381), und wenn es selbstverständlich ist, dass er eine mittlere Niveaufläche ins Auge gefasst hat, so darf man mit gleichem Rechte annehmen, dass er zeitliche Änderungen ebenso ausgeschlossen hat.}\endgroup
\clearpage\SourceLeaf{132}\HistoricalHead{125}{R}{DIE ERDGESTALT.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent durch die astronomisch-geodätischen Arbeiten von \textsc{Carlini} und \textsc{Plana} im Königreich Sardinien ergänzt worden, die 1825 und 1827 in zwei Bänden niedergelegt sind\footnotemark[1].

Das Referat von \textsc{Gauss} über dieses Werk zeichnet sich durch das genaue Eingehen auf die Beobachtungsmethoden und die dabei auftretenden Fehler aus, wobei bisweilen noch zwischen den Zeilen Bedenken angedeutet sind, noch vielmehr aber durch die weitschauenden geodätischen Gesichtspunkte, die darin zum Ausdruck gebracht werden. Er weist auf die von \textsc{Laplace} 1799\footnotemark[2] aufgestellte Kontrollgleichung hin: »Nach einem von \textsc{Laplace} zwar untèr speziellen Beschränkungen\footnotemark[3] aufgestellten, aber einer grossen Generalisierung fähigen Theorem\footnotemark[4] steht die Konvergenz der Meridiane in einem notwendigen und von der Gestalt der Erde unabhängigen\footnotemark[5] Zusammenhange mit dem Längenunterschiede\footnotemark[6], so dass die Ungleichförmigkeit der einen\footnotemark[7] sich aus denen der andern\footnotemark[8] beim Fortschreiten in einer Kette von geodätischen Linien a priori abnehmen lassen«\footnotemark[9]. Er wendet dies auf die Beobachtungen an, wobei er folgende Zahlen erhält:

\begin{center}
\begin{tabular}{@{}l@{\qquad\quad}r@{\qquad\quad}c@{\qquad\quad}c@{}}
 & & Berechnete & Unterschied von der\\
 & & Anomalie & beobachteten Anomalie\\[2pt]
Turin & \(-\ \ 5\overset{\prime\prime}{,}5\) & \(+0\overset{\prime\prime}{,}52\) & \(+2\overset{\prime\prime}{,}60\)\\
Mont Cénis & \(-51{,}2\) & \(+4{,}81\) & \(+4{,}11\)\\
Colombier & \(-25{,}2\) & \(+2{,}34\) & \(+1{,}95.\)
\end{tabular}
\end{center}
\footnotetext[1]{\textit{Opérations géodésiques et astronomiques pour la mesu\SourceUncertain{re}{e} d'un arc du parallèle moyen exécutées en Piémont et en Savoie par une commission composée d'officiers de l'état major général et d'astronomes Piémontais et Autrichiens en} 1821, 1822, 1823. Milan. Tome I, 1825, tome II, 1827.}
\footnotetext[2]{\textsc{Laplace}, \textit{Mécanique céleste} T. II, L. III, 1799, p. 117.}
\footnotetext[3]{\textsc{Laplace} stellte die Gleichung zunächst nur für die Endpunkte eines Meridianbogens auf.}
\footnotetext[4]{Die erweiterte Kontrollgleichung findet jetzt bei der Berechnung von Lotabweichungssystemen nach \textsc{Helmerts} Vorgang ausgedehnte Anwendung.}
\footnotetext[5]{Zunächst denkt \textsc{Gauss} hierbei wohl an die Unregelmässigkeiten der Erde, wie an der weiter unten zitierten Stelle, aber auch die erweiterte Gleichung ist fast unabhängig von der Grösse der Achse und der Abplattung der Erde.}
\footnotetext[6]{Die Gleichung gilt, so lange man die Quadrate des Längen- und Breitenunterschiedes der Endpunkte vernachlässigen darf, auch für endliche Linien.}
\footnotetext[7]{Der Meridiankonvergenz.}
\footnotetext[8]{Aus den Ungleichförmigkeiten der Längenunterschiede.}
\footnotetext[9]{Wenn die Lotabweichungen im Azimut längs einer Kette gegeben sind, lassen sich daraus die Lotabweichungen in Länge berechnen.}
\endgroup
\clearpage\SourceLeaf{133}\HistoricalHead{126}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent Die dritte Kolumne müsste null ergeben\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Die drei Kolumnen entsprechen den Werten: \(T'-T\), \(-\dfrac{T'-T}{\sin B}\), \(\lambda-\dfrac{T'-T}{\sin B}\). Die Zahlen der zweiten und dritten Kolumne sind in Zeitsekunden zu verstehen, also mit \(15.\sin B\) im Nenner erhalten. Für \(B\) ist die Breite von Mailand verwendet.}\endgroup. \textsc{Gauss} äussert sich darüber in folgender Weise (Werke IV, S. 377): »Nach unserer Ansicht sind diese 3 Zahlen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Der dritten Kolumne. In der Tat ist die \textsc{Laplace}sche Gleichung von den eben erwähnten unbedeutenden Einflüssen abgesehen nicht von der Länge der geodätischen Linie, sondern nur von den Lotabweichungen im Anfangspunkte, den Azimuten im Anfangs- und Endpunkt und den Winkeln der Brechungspunkte der Kette abhängig. \textsc{Gauss} hat also diese aus den Differentialgleichungen der geodätischen Linie sich ergebenden Tatsachen vollständig überblickt.}\endgroup{} von grösster Wichtigkeit, als sie uns einen nicht zurückweisbaren Masstab für die Genauigkeit der Operation selbst geben, da sie (Rechnungsfehler bei Seite gesetzt) nichts anderes sein können, als die Aggregate der Fehler, die bei den astronomischen Längenbestimmungen, den Azimutalbestimmungen und den Messungen der Winkel im Dreiecksnetze begangen sind. Man kann freilich diese Einflüsse nicht trennen, allein das Dasein des Gesamtfehlers, unabhängig von den Irregularitäten der Erdfigur, ist eine unleugbare Tatsache, wenn auch die Meinung, die man sonst wohl von der absoluten, bei allen drei Geschäften erreichten Genauigkeit gehabt hat, merklich herabgestimmt werden muss. Vermutlich hat jedes seinen Anteil beigetragen, obwohl wir geneigt sind, die grössere Hälfte den gemessenen Dreieckswinkeln zuzuschreiben«\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Dies ist im vorliegenden Falle vielleicht nicht so sicher begründet, wie \textsc{Gauss} annimmt, weil die Längenbestimmungen durch Zeitsignale und dazu noch durch Chronometerübertragung erhalten sind und wenig Vertrauen verdienen. In jetziger Zeit, wo die telegraphischen Längenbestimmungen den Breitenbestimmungen nahezu ebenbürtig sind, wird man in der Tat das Auftreten eines absoluten Gliedes in der \textsc{Laplace}schen Gleichung in erster Linie auf Fehler der Winkelmessungen zurückführen.}\endgroup.

Das Hauptinteresse erregte bei \textsc{Gauss} der von ihm abgeleitete Unterschied des terrestrischen Bogens von dem astronomischen Längenunterschied, der mit nahezu 48\(''\) die merkwürdigste Tatsache dieser Art darstellte, die bis dahin in den Annalen der höheren Geodäsie vorgekommen war. \textsc{Gauss} führte sie auf die Attraktion der im Norden und Süden das Gebiet der Messung begrenzenden Alpenketten zurück; allein für ebenso wahrscheinlich hielt er es, dass die ungleiche Dichtigkeit der untern Erdschichten, vielleicht bis zu grosser Tiefe hinab, nicht minder Anteil daran habe. Wenigstens liessen sich ähnliche, bei ganz in der Ebene liegenden Punkten vorgekommene Unterschiede von
\clearpage\SourceLeaf{134}\HistoricalHead{127}{R}{DIE ZEIT DER HANNOVERSCHEN LANDESVERMESSUNG.}
\noindent sehr bedeutender Grösse (z. B. eine Anomalie von \(21\overset{\prime\prime}{,}9\) zwischen Mailand und Parma) nicht wohl anders erklären\textperiodcentered{} »Wir setzen hinzu«, fährt er fort, »dass je mehr die sorgfältig ausgeführten Gradmessungen vervielfältigt werden, desto mehr die Überzeugung Platz gewinnt, dass solche Abweichungen nur in Rücksicht auf ihre Grösse, aber nicht an sich als Ausnahmen betrachtet werden dürfen, und dass sich solche nach grösserem oder kleinerem Massstabe überall zeigen«\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Werke IV, S. 379.}\endgroup).

Am Schlusse der ausführlichen Besprechung erwähnt \textsc{Gauss} die von den Verfassern benutzten Näherungsformeln zur Übertragung der geographischen Koordinaten längs einer Dreiecksseite und setzt hinzu, dass sich bei einer andern Form der Rechnung eine Berücksichtigung der Glieder bis zur vierten Ordnung durch sehr geschmeidige Methoden erreichen lasse, ein Zeugnis dafür, dass er damals die in der zweiten Abhandlung der \textit{Untersuchungen über Gegenstände der höheren Geodäsie} gegebene Methode, vielleicht in der Form, wie sie Werke IX, S. 80/81 mitgeteilt ist, bereits aufgestellt hatte.

\bigskip
\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-134b}{}\HistoricalHead{127}{R}{DIE ZEIT DER HANNOVERSCHEN LANDESVERMESSUNG.}
\begin{center}\textbf{XV. Abschnitt.\quad Die Zeit der hannoverschen Landesvermessung.}\end{center}

\textbf{53. Plan.}\enskip Da das Seite 114 Fussn. 4 erwähnte Schreiben von \textsc{Gauss} an den Grafen \textsc{Münster} (G.-O. Nr. 599) noch nicht beantwortet war, benutzte der Hauptmann \textsc{Müller} die Gelegenheit der Rücklieferung des Zenitsektors zur Überreichung eines Promemoria, in dem die Erweiterung der Triangulation über das ganze Königreich vorgeschlagen wurde\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{\textsc{Müller} schreibt aus Hannover am 13. November 1827 : »Der Graf \textsc{Münster} hat mir aufgetragen, ihn angelegentlichst wegen Nichtbeantwortung eines Briefes von Ihnen zu entschuldigen, er habe denselben wegen der darin enthaltenen interessanten Mitteilungen an den Lord \textsc{Fitzroy Sommerset} als damaligen Secretary des Master General gegeben; dieser sei bald darauf bei der bekannten Ministerialveränderung aus dem Board of Ordnance ausgetreten und er, der Graf \textsc{Münster}, habe den Brief nicht wieder zurückbekommen können. In Beziehung auf Ihre Autorisation übergab ich dem Graf M. einige Zeilen, die den Zweck hatten, die Nützlichkeit einer ferneren Ausdehnung der Gradmessungsarbeiten, insoweit es zur Vervollständigung der Geographie des Landes erforderlich sei und als Basis für topographische Aufnahmen zu dienen, darzustellen und ich fügte dann die Versicherung hinzu, dass Sie bereitwillig sein würden, soweit es die Gesundheit erlaubte, sich ferner damit zu befassen«.}\endgroup).
\clearpage\SourceLeaf{135}\HistoricalHead{128}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
In welcher Weise sich \textsc{Gauss} diese Ausdehnung der Gradmessungsarbeiten gedacht hat, geht aus seinem Bericht vom 21. November 1827 (Werke IX, S. 413) hervor. Er stellt zunächst die Kosten der Gradmessung zusammen, die in den Jahren 1821—23 für die Meridianmessung rund 11000 Taler, 1824—25 für den Parallelbogen etwa 7000 Taler erfordert hatten\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Als persönliche »Defrayierung« hatte \textsc{Gauss} täglich 5 Rtlr., ferner als Diäten Hauptmann \textsc{Müller} 4 Rtlr., Leutn. \textsc{Hartmann} und \textsc{Joseph Gauss} je 3 Rtlr. erhalten, ferner bekamen der Unteroffizier Bombardier \textsc{Max} (ein junger kräftiger, resoluter Mann), der Kanonier \textsc{Luwes} (ein junger, anstelliger und dienstfertiger Mensch), der Kanonier \textsc{Landers} (zugleich Tischler und Rademacher) und der Aufwärter \textsc{Teipel} je 16 Ggr. Nach Beendigung der Gradmessungsarbeiten hat \textsc{Gauss} noch eine persönliche Gratifikation von 1000 Taler in Gold erhalten. \textsc{Gaede}, \textit{Beiträge} usw., S. 29, Brief von \textsc{Müller} vom 1. Mai 1821.}\endgroup. Davon waren etwa 2500—3000 Taler zur Anschaffung von Instrumenten und für die Abholung des englischen Zenitsektors verausgabt. Hiernach glaubte \textsc{Gauss}, die Kosten für die bevorstehenden Operationen, die hauptsächlich der Vervollkommnung der Landesgeographie dienen sollten, auf 12000 Taler veranschlagen zu dürfen, indem sie nicht denselben Grad von äusserster Schärfe wie die Gradmessung erfordern würden. — Es waren noch drei getrennte, von den Dreiecksmessungen nicht berührte Stücke des Königreichs übrig: A. der nördliche Teil des Lüneburgschen, B. der nördlichste Teil des Bremischen und C. der westlich von der grossen Dreieckskette liegende Landesteil, enthaltend besonders das Hoyesche, Diepholz, Osnabrück bis Bentheim, Lingen und Meppen.

Bei der Triangulierung würde man sich nicht beschränken, blos Netze von Hauptdreiecken erster Ordnung über diese Landesteile zu legen, sondern damit die Bestimmung der Lage einer möglichst grossen Zahl sekundärer Punkte verbinden, besonders von Kirchtürmen, wie auch bereits bei der Gradmessung über 500 derartige Punkte bestimmt waren. Die Angabe dieser Punkte in Zahlen bilde dann eine sichere Grundlage\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Gauss} hatte schon im Frühjahr 1821 dem Oberstleutnant \textsc{Prott} mehr als 50 scharf bestimmte Punkte für seine Detailaufnahme mitgeteilt.}\endgroup{} für alle Detailaufnahmen. Jede Messtischplatte würde dann unabhängig von den andern bearbeitet und eine Fehlerfortpflanzung auf andere Blätter falle fort. Diese Blätter liessen sich dann zu einem genau orientierten und überall zusammenpassenden Ganzen vereinigen\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{In einem späteren Bericht (vom 22. April 1828) äussert sich \textsc{Gauss}: »Bei den älteren unvoll-}\endgroup. Gleichzeitig wurde auch die Herstellung einer
\clearpage\SourceLeaf{136}\HistoricalHead{129}{R}{DIE ZEIT DER HANNOVERSCHEN LANDESVERMESSUNG.}\HistoricalFoot{XI\,2 Abh. 1.}{17}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent kommenen und nicht auf eine vorgängige scharfe Triangulierung basierten Methoden der Detailaufnahme war die Zusammensetzung der einzelnen Blätter zu Einer Karte immer ein ebenso langwieriges, als schlüpfriges Geschäft, womit die Ingenieurs während eines grossen Teils des Winters vollauf zu tun hatten. Es blieb dabei unvermeidlich, dass bald hier, bald da etwas nicht zusammenpasste; man musste dann willkürliche, unsichere Ausgleichungen versuchen, überall abzwicken oder zerren und verrenken, um so, auf einem Prokrustesbett, die Blätter taliter qualiter zum Zusammenhang zu bringen. Auch von unserer älteren Landesvermessung ist mir manches der Art erzählt, was jedoch weniger den Arbeitern, als der Methode zur Last fällt«. \textsc{Gaede}, \textit{Beiträge} usw., S. 61.}\endgroup
\noindent Karte ins Auge gefasst\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Kabinetsordre \textsc{Georgs} IV. vom 25. 3. 1828. Vergl. das Folgende.}\endgroup. Die Zeitdauer schätzte \textsc{Gauss} für die Landesvermessung\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Nach dem Berichte vom 26. 6. 1828.}\endgroup{} auf etwa 10 Jahre, tatsächlich hat sie 17 Jahre erfordert und erst 1844 ihren Abschluss gefunden.

Bereits im Sommer 1827 hatte auf Grund eines Entschlusses des Kabinettsministeriums eine Detailvermessung begonnen, bei der Offiziere der Generalstabsakademie sich im Aufnehmen übten. Von den meisten Gegenden waren Karten vorhanden, die in England aufbewahrt wurden. Auf Hauptmann \textsc{Müllers} Vorschlag wurde zunächst die Gegend um Hildesheim gewählt, um die Vorteile zu zeigen, die das Vorhandensein der durch die Gradmessung erhaltenen Koordinaten böte. \textsc{Hartmann} berichtete dann ausführlich über die ausgeführten Arbeiten und erwähnte dabei, dass Verwerfungen der Messtische vorgekommen seien, und dass er an Stelle der zuerst benutzten hölzernen Lineale starke Lineale aus Glas habe anwenden lassen Diese Bemerkung veranlasste \textsc{Gauss} zu einer Anfrage bei \textsc{Schumacher}, ob in Dänemark sich auch Einflüsse des Sonnenscheins auf die Messtischplatten gezeigt hätten; \textsc{Schumacher}, bei dessen Messtischen Messinglineale und Fernrohre gebraucht wurden, hatte aber keine ungünstigen Erfahrungen gemacht.

Es waren nämlich für die Karte von Dänemark Aufnahmen im Gange, und es fanden Ergänzungsmessungen statt, die \textsc{Peters} auf den Elbinseln und bei Hamburg (G.-\textsc{Sch.} Nr. 318) mit einem 8-zölligen Theodoliten vornahm. Hierzu erbat \textsc{Schumacher} die Mitteilung der Koordinaten der Punkte, die \textsc{Gauss} eingemessen hatte, und es lag ihm besonders daran, die von \textsc{Peters} gemessenen Azimute mit den berechneten vergleichen zu können. Dieser Bitte entsprach \textsc{Gauss}, indem er ihm die ebenen Koordinaten von mehr als 50 Punkten (G.-\textsc{Sch.} Nr. 321) mitteilte und in mehreren auf einander folgenden Briefen ausführliche Rechnungsvorschriften hinzufügte, die besonders dadurch
\clearpage\SourceLeaf{137}\HistoricalHead{130}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent von Bedeutung sind, dass sie die von \textsc{Gauss} tatsächlich verwendeten Formeln erkennen lassen. Als Muster gab er ein vollständig ausgeglichenes Tableau der Azimute für eine Station mit 93 Richtungen. Zugleich erbot er sich, die Detailaufnahme zu bearbeiten und leitete aus den Messungen von \textsc{Nehus} und \textsc{Peters} die Koordinaten von 76 Punkten ab (G.-\textsc{Sch}. Nr. 334). Es hätte ihm auch viel daran gelegen, den Zusammenhang seiner und der dänischen Dreiecke noch inniger zu gestalten, und er schlug vor, in einem Polygon um Hamburg die Winkel scharf zu messen. Indessen scheint \textsc{Schumacher}, der solche Arbeiten wegen seiner andern Beschäftigungen hinauszögerte, dazu nicht Zeit gefunden zu haben.

Am 25. März 1828 kam die Kabinettsordre König \textsc{Georgs} IV. heraus, die eine Ausdehnung der Triangulation über das ganze Königreich Hannover unter Leitung von \textsc{Gauss} befahl. Gleichzeitig sollte eine auf diese Triangulation zu stützende Spezialaufnahme und die Herausgabe einer Karte stattfinden. Dabei wurde die Verwendung von Generalstabsoffizieren empfohlen, um zugleich Ersparnisse zu erzielen. Die Gesamtkosten sollten jährlich 5000 Taler nicht übersteigen.

\textsc{Gauss} hat dann alljährlich im Frühjahr einen Arbeitsplan für die im Sommer auszuführenden Arbeiten vorgelegt und im Herbst einen Bericht über die stattgehabten Fortschritte erstattet. Für das erste Jahr 1828 schlug er einige trigonometrische Vorarbeiten für die Detailaufnahme des Hildesheimschen und des Eichsfeldes vor (G.-O. Nr. 629), die auch im Spätsommer begonnen wurden.

Er hatte von \textsc{Schumacher} einen Kostenanschlag für die Aufnahme einer Quadratmeile erbeten und hielt es für angebracht, in den ersten Jahren auf die Triangulation etwa zwei Drittel, auf die Detailaufnahme ein Drittel der zur Verfügung stehenden Gelder zu verwenden, um Stockungen bei letzterer zu vermeiden. Er selbst wollte sich nicht an den Messungen beteiligen, hatte aber vor, zum Beginn einige Tage nach Hannover zu kommen, wohin ihn auch andre Geschäfte riefen.

Die Leitung der Operationen erforderte, namentlich im Anfang, eine fast tägliche, weitläufige Korrespondenz. Nach Beendigung der Feldarbeiten widmete sich \textsc{Gauss} dann sofort der Berechnung, bei der er keine Hilfe hatte, und die ihn mehrere Wochen ganz in Anspruch nahm. Die Koordinaten
\clearpage\SourceLeaf{138}\HistoricalHead{131}{R}{DIE ZEIT DER HANNOVERSCHEN LANDESVERMESSUNG.}\HistoricalFoot{}{17*}
\noindent wurden in Verzeichnisse gebracht, deren im Ganzen 16 vorhanden sind, die zusammengenommen über 3000 Bestimmungen enthalten. Diese Koordinaten bildeten die Grundlage der Detailaufnahmen und der Karten des \textsc{Papen}schen Atlas. Zum Schlusse hat sie \textsc{Gauss} zu einem allgemeinen Verzeichnis verschmolzen, das etwa 2600 Punkte umfasst, indem ein Teil mehrfach in den partiellen Verzeichnissen vorhanden war\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Der Abschluss der rechnerischen Bearbeitung der Landesvermessung hat sich bis 1848 verzögert. Ein Teil der Beobachtungsjournale und das allgemeine Koordinaten-Verzeichnis wurden von dem Wärter der Sternwarte \textsc{Schlüter} abgeschrieben und von Professor \textsc{Goldschmidt} kollationiert. Im Jahre 1859 wünschte das Ministerium des Innern die Herausgabe durch den Druck, was aber von dem Chef des Hannoverschen Generalstabes, Generalmajor v. \textsc{Sichart}, abgelehnt wurde. Er begründete das damit, dass die in dem Verzeichnis enthaltenen Koordinaten nicht nur einen ausserordentlich relativen Wert hätten, sondern auch viele derselben, ausser den ausdrücklich als unsicher bezeichneten, unzuverlässig und gar falsch seien. Von solchen müsste es also zuvor gesäubert werden. Später ist das allgemeine Koordinaten-Verzeichnis, so wie es vorlag, zweimal abgedruckt: 1868 von \textsc{Wittstein} zum Gebrauch bei der Katastervermessung, 1873 in Band IV der Werke. An der letzteren Stelle sind auch die Abrisse der Gradmessung vollständig, die übrigen auszugsweise veröffentlicht. \textsc{Gaede}, \textit{Beiträge} usw., S. 72---74.}\endgroup.

\textbf{54. Beobachter. Instrumente.} Die Triangulierungsarbeiten lagen in den Händen seiner drei Mitarbeiter, \textsc{Gauss} selbst hat nur ein einziges Mal, am 7. September 1828, auf dem Hohehagen, eine Station besucht. Als Instrumente wurden drei andere Theodolite als bei der Gradmessung gebraucht. \textsc{Hartmann} beobachtete mit dem 8-zölligen \textsc{Reichenbach}schen Instrumente, das seit 1812 der Sternwarte gehörte; der 12-zöllige \textsc{Ertel}sche Theodolit, den \textsc{Müller} verwendete, gehörte dem hannoverschen Generalstab und war dem vorigen ähnlich, besass aber keinen Höhenkreis und kein Versicherungsfernrohr; \textsc{Joseph Gauss} benutzte einen 8-zölligen \textsc{Ertel}schen Theodoliten, auch ohne Höhenkreis und Versicherungsfernrohr, optisch aber von derselben Güte, wie der 12-Zöller. Die Beobachter konnten aber nicht ihre ganze Zeit dem Vermessungsgeschäft widmen. Ein näheres Eingehen auf die jährlichen Fortschritte der Arbeiten wird entbehrt werden können, weil sie nur in einem äusseren Zusammenhang mit der geodätischen Tätigkeit von \textsc{Gauss} stehen. Immerhin wird sich Gelegenheit bieten, Einzelheiten im Anschluss an den Bericht über die Tätigkeit von \textsc{Gauss} zu erwähnen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Gaede} hat in den \textit{Beiträgen} usw., S. 56---78 einen besondern Abschnitt \textsc{Gauss}' Anteil an der Hannoverschen Landesvermessung gewidmet, wobei er einige vierzig ungedruckte Originalberichte von \textsc{Gauss} zu Grunde legte. Ein mehrere Bogen langer historischer Bericht über alle von ihm teils ausgeführten, teils geleiteten Messungen im Königreich Hannover, aus Anlass der Trennung von England und Hannover nach}\endgroup.
\clearpage\SourceLeaf{139}\HistoricalHead{132}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent dem 1837 erfolgten Tode \textsc{Georgs} IV. ist vom 8. Februar 1838 datiert (Werke IX, S. 418---425). --- Eine Übersicht der jährlichen Arbeiten lässt sich aus der Übersichtskarte des \textsc{Papen}schen Atlas entnehmen, die auch in Werke IX nach Seite 434 Aufnahme gefunden hat.}\endgroup
Im Frühjahr 1828 hatte \textsc{Gauss} noch eine neue umfangreiche Reihe von Beobachtungen zur Bestimmung der absoluten Polhöhe von Göttingen angestellt, die sich auf mikroskopische Ablesungen von nur 8 verschiedenen Teilstrichen des Kreises gründete und eine vortreffliche Übereinstimmung zeigte. Im Sommer besuchte ihn auf einige Tage \textsc{Sch\SourceUncertain{u}{ü}macher}, der nach Königsberg unterwegs war, um \textsc{Bessels} Pendelapparat in Empfang zu nehmen. Am 14. August 1828 reichte \textsc{Gauss} ein Urlaubsgesuch mit der Begründung ein, dass seine Gesundheit nach den anhaltenden Anstrengungen einer Stärkung bedürftig sei und reiste gleich nach der erwähnten Besteigung des Hohehagen nach Berlin zur Naturforscherversammlung, wo er drei Wochen als Gast bei \textsc{Alexander v. Humboldt} verweilte. Dort lernte er \textsc{Wilhelm Weber} kennen, der damals ausserordentlicher Professor in Halle war und 1831 als Ordinarius der Physik nach Göttingen berufen wurde.

Diese Reise war ein Wendepunkt im Leben von \textsc{Gauss}, insofern von da ab die physikalischen Interessen bei ihm in den Vordergrund traten. Im Verein mit \textsc{Wilhelm Weber} widmete er sich den Untersuchungen des Erdmagnetismus, die den dritten Höhepunkt\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Die erste Epoche kann von 1791---1805 gerechnet werden, die zweite etwa von 1815---1825. Für \textsc{Gauss} gilt, was \textsc{Goethe} zu \textsc{Eckermann} (Gespräche, III. Teil, Abschnitt 1828) von genialen Naturen, mit denen es eine eigene Bewandtnis habe, sagt: »sie erleben eine wiederholte Pubertät, während andere Leute nur einmal jung sind.«\quad»Wir nehmen bei vorzüglich begabten Menschen auch während ihres Alters immer noch frische Epochen besonderer Produktivität wahr.«}\endgroup{} in seiner wissenschaftlichen Tätigkeit bezeichnen dürften.

Auch noch eine andre Arbeit hatte \textsc{Gauss} sich aufbürden lassen, indem er zum Mitgliede einer Masskommission ernannt war, die das Mass- und Gewichtswesen für Hannover neu ordnen sollte. Im März 1829 begab er sich nach Hannover zur Teilnahme an einer Konferenz dieser Kommission, und im Mai fuhr er nochmals dahin, um die in diesem Jahre auszuführenden Triangulationen zu besprechen. Die drei Offiziere sollten darnach ein Dreiecksnetz erster und zweiter Ordnung in den westfälischen Landesteilen anlegen und zwar sollte \textsc{Müller} zunächst das Land bereisen und Vorbereitungen treffen, \textsc{Hartmann} im Hildesheimschen und \textsc{Joseph Gauss} im Eichsfelde noch einige
\clearpage\SourceLeaf{140}\HistoricalHead{133}{R}{DIE ZEIT DER HANNOVERSCHEN LANDESVERMESSUNG.}
\noindent Detailaufnahmen ausfüllen und erst dann alle drei gleichzeitig in Westfalen operieren. \textsc{Gauss} gedachte damals, im September selbst noch einen Monat ins Feld zu gehen und die Nähe Bremens zu einem Besuch bei \textsc{Olbers} zu benutzen. Allein wegen vielfacher Hindernisse fügte sich alles anders. \textsc{Joseph Gauss} konnte seine Aufgabe in vierzehn Tagen vollenden. Er reiste \textsc{Müller} nach, konnte ihn aber nicht mehr erreichen. Er begann nun auf eigene Faust auf dem Dörnberge, einem \textsc{Epailly}schen Platze und Hauptdreieckspunkte zu messen, wurde aber durch \textsc{Müller} nach Twistingen abberufen, wo beide gemeinschaftlich beobachteten. Inzwischen erhielt \textsc{Müller} einen andern Auftrag vom Ministerium und konnte an den Messungen in diesem Jahre nicht mehr teilnehmen. Da \textsc{Hartmann} mit seiner Aufgabe im Hildesheimschen noch lange nicht fertig war, blieb mithin \textsc{Joseph Gauss} als einziger für die Triangulierungsarbeiten übrig. Das Wetter war sehr schlecht, und er hatte in selbständigen Arbeiten mit einem \textsc{Reichenbach}schen Theodoliten fast gar keine Übung. Trotzdem absolvierte er 8 Hauptpunkte und 6 Punkte II. Ordnung abgesehen von verschiedenen Nebenpunkten. Das ganze an die Seite Bremen-Steinberg anschliessende Netz mit Ausnahme des Knickberges bei Üchte, den \textsc{Hartmann} noch im August übernehmen konnte, war sein Werk, und sein Vater war sehr erfreut darüber, da die Messungen sich als sehr sorgfältig ausgeführt und die ganze Anlage als zweckmässig erwies.

\textsc{Gauss} selbst gab seine Reise auf und widmete sich der Verarbeitung der sowohl bei seinem Sohne als bei \textsc{Hartmann} je 200 Seiten umfassenden Messungen mit grosser Aufopferung; am liebsten hätte er das ganze Messungsgeschäft mit seinen Verdriesslichkeiten und Verhandlungen Knall und Fall aufgegeben.

Zu Beginn des Jahres 1830 erschien ausser der bereits (Seite 124) angeführten Besprechung, die ein Zeugnis \textsc{Gauss}scher Genialität ist, eine andere über das \textit{Mémorial du dépôt général de la guerre}, bei der man zunächst stutzig sein kann, was \textsc{Gauss} veranlasst haben mochte, über den Inhalt dieser Schrift zu schreiben (Werke IV, S. 381). Vielleicht lag ihm daran, hervorzuheben, welche ansehnlichen Summen den Ingenieur-Geographen bei der Herstellung der Karte von Frankreich zur Verfügung standen im Gegensatz zu den geringen Mitteln, die in Hannover für diesen Zweck beansprucht wurden. Denn die historischen Notizen, z.\,B. die Unterredung des Grafen \textsc{de Gisors} mit \textsc{Friedrich} dem Grossen
\clearpage\SourceLeaf{141}\HistoricalHead{134}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent und Briefe \textsc{Ludwigs} XIV., die er zwar offenbar mit viel Interesse gelesen hatte, und bei deren Erwähnung er Gelegenheit nimmt, französischer Anmassung entgegen zu treten, sind kaum ein Anlass zu diesem Bericht gewesen. Vielmehr werden ihm die Erwägungen über den Kartenmasstab von Bedeutung gewesen sein; man kann annehmen, dass ihn diese Fragen damals beschäftigten\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Gaüss} hat sich, wie an dieser Stelle erwähnt werden möge, nach einer eigenen Methode mit der Berechnung des Flächeninhaltes auf der Erdoberfläche beschäftigt und z. B. die Grösse des grossen Ozeans und der wichtigsten Länder Australiens auf Grundlage von Karten ermittelt. Vergl. E. A. W. v. \textsc{Zimmermann}, \textit{Australien in Hinsicht der Erd-, Menschen- und Produktenkunde nebst einer allgemeine Darstellung des grossen Ozeans}, Hamburg 1810, Vorrede S. XV: »Der Herr Professor \textsc{Gaüss}, dessen Name jede weitere Anpreisung unnütz macht, übernahm, aus vieljähriger Freundschaft, die Berechnung der Grösse mehrerer der wichtigsten Länder Australiens nach einigen der neuesten Karten. Er schuf sich hierzu eigene Methoden, worüber er gelegentlich etwas Bestimmtes bekannt machen wird«. Bereits in einem 1814 abgefassten Referat über \textsc{Fr. Kries}, \textit{Lehrbuch der mathematischen Geographie} legt \textsc{Gauss} Wert auf derartige Berechmungen (Werke IV, S. 363).}\endgroup, die im Jahre 1832 für ihn wichtig wurden, als der Ingenieur-Leutnant \textsc{Papen} es unternahm, unter \textsc{Gauss}' Mitwirkung eine Karte von Hannover im Masstab 1\,:\,100000 herauszugeben. Am Schlusse fügte \textsc{Gauss} die oft von ihm erhobene Forderung hinzu, die Dreiecksmessungen ausführlich zu veröffentlichen, wobei es dahingestellt bleiben muss, ob das Erscheinen von \textsc{Puissant}, \textit{Nouvelle description géométrique de la France} (Paris 1832) dadurch beschleunigt worden ist.

Am Ende dieses Jahres erwirkte \textsc{Gaüss} seinem Sohne einen Urlaub von 6 Wochen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Das Schreiben vom 1. Oktober 1830 ist ausführlicher von \textsc{Gaede}, \textit{Beiträge}, S. 69 abgedruckt. Hier mögen einige Stellen wiedergegeben werden: »In andern Ländern, wo ähnliche Operationen ausgeführt sind oder werden, wie in Bayern, Frankreich, Preussen, Österreich, Dänemark etc., sind eigene topographische Bureaus errichtet, wo sich die rohen Materialien konzentrieren, und wo behufs des zweiten Geschäfts (deren Verarbeitung zu Resultaten) eigene Verifikatoren, Kalkulatoren etc. angestellt sind, oder auch das Personale, welches in den Sommermonaten den Messungen obgelegen hat, so weit es dazu tüchtig ist, in den Wintermonaten zu diesen Geschäften mit verwandt wird. Bei der hiesigen trigonometrischen Vermessung habe ich bisher diesen Teil des Geschäfts ganz allein auf mich selbst genommen. . . Ohne hier in umständliche Details einzugehen, darf ich doch nicht unbemerkt lassen, dass mir diese Verarbeitung nur dadurch möglich gewesen ist, dass ich ihr meine ganze, mir von meinen unmittelbaren Dienstgeschäften gebliebene Zeit gewidmet habe.\par\indent Wie gerne ich auch zu der Verarbeitung der im verflossenen Sommer gewonnenen rohen Materialien abermals meine Zeit und Kräfte opfern werde, da es einen so nützlichen Zweck gilt, so lässt sich doch schon mit Bestimmtheit voraussehen, dass, ohne wenigstens einige Hilfe dabei benutzen zu können, es nicht möglich sein wird, mit dieser Verarbeitung im Laufe des Winters fertig zu werden. . . Bei der fast in jeder Beziehung}\endgroup{} bis zum 20. Dezember, damit er manches, was zur Verarbeitung
\clearpage\SourceLeaf{142}\HistoricalHead{135}{R}{DIE ZEIT DER HANNOVERSCHEN LANDESVERMESSUNG.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{mir eigentümlichen Behandlung des ganzen Geschäfts, welche hier zu entwickeln, unpassend sein würde, kann ich eine reelle Hilfe bei dieser Verarbeitung nur von solchen Personen erwarten, die mit jener Eigentümlichkeit schon in gewissem Grade vertraut sind: jeder andre, selbst schon sehr fertige Rechner, würde doch erst eines längeren Unterrichts bedürfen, und dadurch die für mich intendierte Zeitersparnis absorbiert werden. Unter den drei erwähnten Artillerieoffizieren, welche mit diesem Geiste bekannt sind, ist mein Sohn, der Leutnant \textsc{Gauss}, der einzige gegenwärtig disponible, da die beiden anderen, wegen des von ihnen bei der Militärschule und Generalstabsakademie zu erteilenden Unterrichts, nicht abkommen können.\par\hspace*{\parindent}Unter diesen Umständen bin ich daher zu der untertänigsten Bitte genötigt: Königliches Kabinettsministerium wolle veranlassen, dass der Artillerieleutnant \textsc{Gauss} behufs Hilfeleistung bei Verarbeitung der Messungen vorerst noch auf zwei Monate zu meiner Disposition gestellt werde.«}\endgroup
\noindent der Messungen diente, ihm abnehmen konnte. Einer der Offiziere hatte die im vorhergehenden Jahre von seinem Sohne bis Bentheim geführten Dreiecke bis nach Ostfriesland hinein fortgesetzt, der Kapitän \textsc{Müller} und sein Sohn hatten den östlich von der Gradmessung liegenden Teil zu bearbeiten angefangen; deshalb war ihm die Hilfe --- die ihm nur in diesem einen Jahre zu Teil wurde --- sehr erwünscht.

Die häuslichen Verhältnisse waren in dieser Zeit sehr betrübende, \textsc{Eugen Gauss} hatte sich mit seinem Vater überworfen und war nach Amerika ausgewandert, nach qualvoller Krankheit starb am 13. September 1831 \textsc{Gauss}' zweite Gattin, und die Klage drang aus seinem Herzen: »Von unsern Handlungen sind wir Herr, aber nicht von den Wirkungen, welche Lebensverhältnisse auf unser Gemüt machen« (G.-O. Nr. 666). Die Energie seines Willens suchte einen Ausweg in der Beschäftigung mit der Kristallographie, bis ihn das Eintreffen von \textsc{Wilhelm Weber} in neue Bahnen lenkte.

\textbf{55. Fortsetzung der hannoverschen Landesvermessung}. Die Landesvermessungsarbeiten waren in mehreren aufeinander folgenden Jahren durch anderweite Inanspruchnahme der Offiziere behindert; auch beschränkte die Choleragefahr die Wahl des Vermessungsgebietes. \textsc{Müller} vertrat 1831 den Oberstleutnant \textsc{Prott} und gebrauchte im nächsten Jahre eine Kur in Karlsbad; \textsc{Hartmann} musste Lektionen an der polytechnischen Schule halten, es gelang ihm jedoch, das von \textsc{Joseph Gauss} 1829 bis zu den Seiten Mordkuhlenberg-Queckenberg-Kirchhesepe geführte, von ihm selbst 1830 fortgesetzte Polygon um Oldenburg bei der Seite Varel zu schliessen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergleiche die Übersichtskarte im \textsc{Papen}schen Atlas oder Werke IX, S. 434: Messungen in Westphalen, ferner die Ausgleichung des Dreieckskranzes, der das Oldenburgsche umgibt: Werke IX, S. 331--342.}\endgroup. Leutnant \textsc{Gauss} konnte eine Nachlese zu seinen Beobachtungen in Lüneburg halten.
\clearpage\SourceLeaf{143}\HistoricalHead{136}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\textbf{56. Gausssche Koordinaten-Rechnung.} In den Briefen an \textsc{Schumacher} setzte \textsc{Gauss} die Erläuterung seiner Methoden fort, indem er die Berechnung der Koordinaten aus den Längen und Breiten (G.-\textsc{Sch}. Nr. 391), den Weg, aus der wirklichen (linearen) Länge die Entfernung in der Darstellung zu erhalten (G.-\textsc{Sch}. Nr. 394), ferner die Aufgabe, aus einem gemessenen Winkel den ihm in der Abbildung korrespondierenden zu finden (G.-\textsc{Sch}. Nr. 394) nach und nach behandelte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Gauss} hat über die von ihm benutzten Formeln nichts veröffentlicht. In einer Nachschrift der Vorlesung über höhere Geodäsie, die \textsc{Goldschmidt} ausgearbeitet hat, sind die Gebrauchsformeln angegeben, aber nicht entwickelt. Durch die Briefe an \textsc{Schumacher} sind sie erst zu allgemeinerer Kenntnis gelangt. Hieraus hat sie der Wasserbauinspektor \textsc{Taaks}, der auch mehrere Druck- oder Schreibfehler berichtigte, übersichtlich zusammengestellt in: \textit{Geodätische Tafeln für die Nord- und Ostseeküste berechnet nach Gaussschen Formeln.} Aurich 1865. Eine Ableitung und auch Weiterentwicklung der \textsc{Gauss}schen Formeln hat zuerst O. \textsc{Schreiber} in: \textit{Theorie der Projektionsmethode der Hannoverschen Landesvermessung.} Hannover 1866 gegeben. Näherungsformeln für die \textsc{Gauss}sche Projektion der Hannoverschen Landesvermessung veröffentlichte F. R. \textsc{Helmert} in der Zeitschrift für Vermessungswesen, Band 5 (1876), S. 238—253. Eine ausführliche Darstellung der \textsc{Gauss}schen Methode, mit Berücksichtigung der im Nachlass aufgefundenen Formeln und eine Erweiterung zum Zwecke der Verwendung bei Darstellung grösserer Gebiete ist in der Veröffentlichung des Kgl. preuss. Geodätischen Instituts. N. F. Nr. 52: L. \textsc{Krüger}, \textit{Konforme Abbildung des Erdellipsoids in der Ebene}, Potsdam 1912, enthalten. Es ist darin die Abbildungsgleichung Werke IX, S. 144 als Grundlage der \textsc{Gauss}schen Methode angesehen.}\endgroup.

\textbf{57. Verbesserung der Erddimensionen.} \textsc{Gauss} regte sodann den Dr. \textsc{Schmidt} zu einer weiteren Verbesserung der Erddimensionen an, indem er ihn auf das schon 1815 von \textsc{Lambton} gemessene Stück des ostindischen Bogens von Namthabad bis Dasmerjidda und auf die \textsc{Everest}sche Fortsetzung bis Kullianpoor aufmerksam machte.

\textbf{58. Vermessung von Braunschweig.} Auf Veranlassung von \textsc{Gauss} oder wenigstens unter seiner Mitwirkung kam 1833 eine Vermessung von Braunschweig zu Stande, mit der Professor \textsc{Spohr} vom Collegium Carolinum beauftragt war\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Gauss} schreibt an den Gatten einer Freundin seiner ersten Frau, \textsc{Gerhard Schneider} am 6. März 1829: »Wahrscheinlich wissen Sie bereits, dass das Herzogtum Braunschweig nun auch trigonometrisch vermessen wird. Ich freue mich sehr darüber, dass so eine den heutigen Anforderungen angemessene Karte meines Vaterlandes zur Ausführung kommen wird, und werde in Gemässheit der deshalb an mich ergangenen Aufforderung sehr gern demnächst alle Mitteilungen aus meinen eigenen Messungen machen, die dazu beförderlich sein können. Einen zwölfzölligen Theodolithen habe ich bereits, auf spezielles Verlangen, in München für diese Messungen bestellt«. L. \textsc{Hänselmann}, \textit{Karl Friedrich Gauss}, \textit{Zwölf Kapitel aus seinem Leben}, Leipzig 1878, S. 98.}\endgroup. Aber auch die von ihm geleiteten Arbeiten nahmen einen
\clearpage\SourceLeaf{144}\HistoricalHead{137}{R}{DIE ZEIT DER HANNOVERSCHEN LANDESVERMESSUNG.}\HistoricalFoot{XI2 Abh. 1.}{18}
\noindent neuen Aufschwung, insofern \textsc{Hartmann} mit der Vermessung des Harzes beauftragt wurde. \textsc{Müller} war bei der Anlage der Linie Köln-Berlin des optischen Telegraphen auf der Strecke Hornburg bis Höxter dem Major \textsc{O'Etzel} von der Regierung beigeordnet, konnte aber auch noch mit \textsc{Joseph Gauss} an der Mittelweser in Tätigkeit treten.

59. \textbf{Bearbeitung der Landesvermessung}. Mit der Berechnung der Harzbeobachtungen beschäftigte sich \textsc{Gauss} 1834 in viermonatlicher angestrengter Arbeit, ohne ganz fertig zu werden; sein Sohn konnte allerdings am Ende des Jahres nach Göttingen kommen, scheint aber nur an den magnetischen Beobachtungen teilgenommen zu haben.

Übrigens verfuhr \textsc{Gauss} bei der Bearbeitung der Landesvermessung in Westfalen, dem Lüneburgschen, dem Harz, der Wesergegend und bei den Dreiecksmessungen des Jahres 1836, nicht mit derselben Strenge, wie bei den 40 Dreiecken zwischen den 33 Punkten seiner Gradmessung, sondern in der Weise, dass er zunächst die Winkelmessungen allein in Betracht zog und scharf ausglich, dann zu diesen ausgeglichenen Zahlen die neue Ausgleichung hinzufügte, welche die Seitenverhältnisse erfordern. Eine alternative Wiederholung, bis stehende Resultate erscheinen, die zu demselben Ergebnis wie die Ausgleichung in einem Gusse führen, unterliess er dagegen für diese Zwecke.

Nachdem am 31. August 1834 \textsc{Harding} gestorben war, wurde \textsc{Goldschmidt}, der im Jahre 1831 die von \textsc{Gauss} gestellte Preisaufgabe gelöst hatte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Die Preisaufgabe, die \textsc{Gauss} 1830 gestellt hat, lautete: »Determinetur inter lineas duo puncta data jungentes ea, quae circa axem datum revoluta gignat superficiem minimam«. H. A. \textsc{Schwarz} spricht sich darüber wie folgt aus: »Infolge eines von \textsc{Gauss} ausgegangenen Vorschlages wurde von der philosophischen Fakultät der hiesigen Universität für das Jahr 1831 eine die Rotationsfläche kleinsten Flächeninhalts betreffende Preisaufgabe gestellt, für deren Bearbeitung \textsc{Goldschmidt} den ausgesetzten Preis erhielt. In der gekrönten Preisschrift wird die durch Rotation einer \textls[120]{Kettenlinie} um ihre Direktrix als Achse entstehende Minimalfläche, welche nach einem von \textsc{Plateau} ausgegangenen Vorschlage den Namen \textls[120]{Katenoid} erhalten hat, genauer untersucht. Insbesondere wird die Frage erledigt, welche Bedingung erfüllt sein muss, damit es möglich sei, durch zwei Parallelkreise einer Rotationsfläche \textls[120]{zwei} von einander verschiedene Katenoide zu legen, unter welchen Bedingungen durch beide Kreise nur \textls[120]{ein} Katenoid oder überhaupt \textls[120]{kein} Katenoid gelegt werden kann. Auf diejenigen Fragen, deren Erörterung mit der Untersuchung des Vorzeichens der Werte zusammenhängt, welche die \textls[120]{zweite} Variation des Flächeninhalts einer von zwei Parallelkreisen begrenzten Zone eines Katenoids annehmen kann, geht \textsc{Goldschmidt} nicht ein.« (H. A. \textsc{Schwarz}, \textit{Gesammelte mathematische Abhandlungen}, Bd. 1 (Berlin 1890), S. 271--272.)}\endgroup, Ostern 1835 Observator an der Sternwarte und ging im Sommer nach Osnabrück, um \textsc{Joseph Gauss} bei den Messungen Hilfe zu leisten.
\clearpage\SourceLeaf{145}\HistoricalHead{138}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
In einem Briefe des folgenden Jahres (G.-\textsc{Sch}. Nr. 521) erwähnt \textsc{Gauss} eine bereits von \textsc{Tobias Mayer}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. Astronomische Nachrichten, Band 13, 1836, S. 354.}\endgroup{} behandelte Aufgabe, aus den geographischen Breiten zweier Orte und ihren gegenseitigen Azimuten die Abplattung zu finden, die bei dem damaligen Stande der Beobachtungskunst keine brauchbaren Ergebnisse hätte liefern können. Er macht darauf aufmerksam, dass die Aufgabe unbestimmt wird, wenn beide Punkte entweder gleiche Längen oder gleiche Polhöhen haben.

Im Jahre 1836 ruhten die Messungen nicht ganz; allerdings war \textsc{Joseph Gauss} nach Amerika gegangen, um die dortigen Eisenbahnen kennen zu lernen, aber Hauptmann \textsc{Müller} widmete sich der Triangulierung des Landstrichs an der Oberweser zwischen Uslar, Göttingen und Münden und traf im folgenden Jahre (1837) weitere Vorbereitungen zur Detailaufnahme im Osnabrückschen. Auch rekognoszierte er die Allergegend für künftige trigonometrische Messungen. Für seine Arbeiten erhoffte \textsc{Gauss} ein Zusammenwirken mit \textsc{Gerling}, der im Jahre 1835 nach elfjähriger Unterbrechung die hessische Landesvermessung von neuem wieder aufgenommen hatte, und es gelang auch \textsc{Müller} und \textsc{Gerling}, ihre Punkte gegenseitig zu verbinden. \textsc{Goldschmidt} beteiligte sich gleichfalls durch Heliotropieren von Göttingen nach dem Hohehagen.

\begin{center}\rule{6em}{0.4pt}\end{center}

\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-145b}{}\HistoricalHead{138}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begin{center}\textbf{XVI. Abschnitt.\quad Längenbestimmung zwischen Göttingen und Mannheim.}\end{center}

\textbf{60. Beobachtung der Pulverblitze und Heliotropsignale.\ \ Beendigung der Landesvermessung.}\ \ \textsc{Gerling} frug noch bei \textsc{Gauss} an, ob er eine Längenbestimmung zwischen Göttingen und Mannheim für wichtig halte und \textsc{Gauss} stellte gern seine Mitwirkung durch Beobachtung der Pulverblitze in Aussicht\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Bei dieser Gelegenheit gab \textsc{Gauss} \textsc{Gerling} Ratschläge, wie man die Libelle am Instrument zu füllen habe, wenn die Blase zu lang geworden sei. Er selbst habe dazu nur immer \({}^{1}\!/\!{}_{4}\) bis \({}^{1}\!/\!{}_{2}\) Stunde Zeit gebraucht.}\endgroup.

Diese Längenbestimmung kam 1837 zu Stande, nachdem \textsc{Gerling} die hessische Landesvermessung beendet hatte. Es gelang noch vorher die wegen
\clearpage\SourceLeaf{146}\HistoricalHead{139}{R}{LÄNGENBESTIMMUNG ZWISCHEN GÖTTINGEN UND MANNHEIM.}\HistoricalFoot{}{18*}
\noindent des Göttinger Universitätsjubiläums\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Das Jubiläum der Georgia Augusta wurde vom 17. bis 19. September 1837 gefeiert, \textsc{A. v. Humboldt} nahm daran teil und hielt sich neun Tage in Göttingen auf.}\endgroup{} notwendig gewordene Renovierung der Sternwartenräume rechtzeitig fertig zu stellen. Die Signale mussten nämlich vom Saale aus beobachtet werden, weil das vorhandene Chronometer für die Zeitübertragung nach dem Dache zu unzuverlässig war und es fand sich glücklicherweise eine Stelle in der Sternwarte, wo die Kuppe des Meissner noch eben sichtbar war. Am 22. August 1837 nahmen die Signale ihren Anfang und am 9. September wurden die letzten gegeben. Ausser Pulverblitzen wurden auch Signale durch vereinfachte Heliotropen verwendet, die vom Meissner und Feldberg gegeben und in Göttingen, Frauenberg und Mannheim aufgenommen wurden\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Vom Meissner wurden 179 Heliotropsignale und 92 Pulverblitze gesandt, vom Feldberg 58 Heliotrop- und 83 Pulversignale.\par\indent Auf eine Frage von \textsc{Gerling} wegen der Ausgleichung der Signale antwortet \textsc{Gauss} am 29. Dezember 1839:\par\indent »Ich komme nun auf Ihre Frage wegen der geodätischen Aufgabe, wo die Länge von Linien in überzähliger Zahl gemessen sind und gefragt wird, wie man die Methode der kleinsten Quadrate darauf anwendbar machen könne. Solche Fragen lassen sich zwar mit wenigen Worten stellen, während eine gründliche Beantwortung eine kleine Abhandlung erfordert. Ich habe den Kopf jetzt voll von vielerlei häklichen Dingen, so dass ich zu meiner grossen Betrübnis z.\,B. zu einer wissenschaftlichen Arbeit, die ich seit Mai d.\,J. habe bei Seite legen müssen, da sie einen auf längere Zeit freien Geist erfordert, noch garnicht wieder zurückkehren kann. Um Ihnen aber meinen guten Willen zu beweisen, will ich einen Versuch machen, mich auf einige Stunden zu Ihrer Frage zusammenzunehmen, und bitte daher im Voraus um Entschuldigung, wenn mein Versuch Ihnen nicht vollkommen Genüge leistet.\par\indent [\textit{Aufgabe, wo die Länge von Linien in überzähliger Art gemessen sind und gefragt wird, wie man die Methode der kleinsten Quadrate darauf anwendbar machen könne.}] Die Sache, aus höherem allgemeinen Standpunkte betrachtet, läuft immer zuerst darauf hinaus, dass gewisse Grössen \(\ldots P,\ Q,\ R\ldots\) durch einen in der Natur der Sache liegenden Zusammenhang verknüpft sind, so dass, wenn alle bis auf Eine gegeben sind, diese Eine sich a priori aus den übrigen berechnen lässt. Ein solcher Zusammenhang lässt sich auf eine Gleichung \(V=0\) reduzieren, wo \(V\) eine gegebene Funktion von \(\ldots P,\ Q,\ R\ldots\) ist. Nehmen wir an, das vollständige Differential von \(V\) sei
\[
\cdots p\,.\,dP+q\,.\,dQ+r\,.\,dR+\cdots
\]
\noindent und bezeichnen dieses Polynomium Kürze halber mit \(\omega\). Es ist klar, dass wenn anstatt desjenigen Systems von Werten, welches das wahre ist, ein anderes \(\ldots P+dP,\ Q+dQ,\ R+dR\ldots\) betrachtet werde, so bleibt noch unentschieden, ob diese unter einander verträglich sind. Sind sie es, so muss notwendig \(\omega=0\) werden; sind sie es nicht, so erhält \(\omega\) einen von \(0\) verschiedenen Wert, der aber immer sehr klein sein wird, wenn die neuen Werte z.\,B. \textls[120]{beobachtete}, also mit kleinen Fehlern behaftete Werte, allgemein, wenn sie von \textls[120]{unter sich verträglichen} Werten alle nur sehr wenig verschieden sind. Ihre Substitution in \(V\) wird nicht \(V=0\), sondern \(V=u\) geben, wo \(u\) nichts anderes ist, als der Wert von \(\omega\), wenn statt}\endgroup.
\clearpage\SourceLeaf{147}\HistoricalHead{140}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
Ende 1838 war \textsc{Gauss} mit der Reduktion von \textsc{Müllers} Messungen an der Aller beschäftigt. 1839 hat dann \textsc{Müller} noch den westlichen Teil des Gebietes um Bremen bearbeitet und 1841 das Netz in Ostfriesland angelegt, das die Nordseeinseln mit dem Festlande verband. Nach \textsc{Müllers} Tode (1843)

\par\vspace{1ex}\noindent\rule{.25\textwidth}{.4pt}\par\vspace{.5ex}
\begingroup\small
\noindent\(\ldots dP,\ dQ,\ dR\ldots\) die Fehler der Beobachtungen oder die erforderlichen Korrektionen mit entgegengesetzten Zeichen substituiert würden (oder substituiert werden könnten). In \textls[120]{praktischer Rücksicht} ist es ferner einerlei, ob man zur Berechnung der Koeffizienten von \(\ldots dP,\ dQ,\ dR\ldots\) d.\,i. der Grössen \(\ldots p,\ q,\ r\ldots\), die an sich Funktionen von \(\ldots P,\ Q,\ R\ldots\) sind, die wahren Werte dieser Grössen oder die beobachteten \(\ldots P+dP,\ \ Q+dQ,\ \ R+dR\ldots\) zum Grunde legt.

Zur Anwendung der Methode der kleinsten Quadrate ist offenbar nichts weiter erforderlich, als die Werte von \(\ldots p,\ q,\ r\ldots u\) zu kennen, man gelange nun zu ihnen, wie man wolle. Es kann nämlich in einzelnen Fällen unbequem sein, erst die endliche Gleichung \(V=0\) auszuarbeiten und zu differentiieren; kann man auf anderem Wege zu jenen Grössen oder »\textls[120]{zu solchen, die ihnen respektive proportional sind}«, gelangen, so ist dies ebenso gut. In der Tat sind auch ihre absoluten Werte ganz indifferent, da anstatt der Gleichung \(V=0\) unzählige andere, mit derselben gleichbedeutende aufgestellt werden könnten, die andere Werte von \(\ldots p,\ q,\ r,\ldots u\) geben würden, aber notwendig solche, die jenen proportional bleiben.

Dies wohl verstanden, kommt es nun jedesmal auf zwei Dinge an

\hspace*{\parindent}1) das Verhältnis der \textls[120]{Koeffizienten} \(\ldots p,\ q,\ r\ldots\) \textls[120]{unter einander} auszumitteln,

\hspace*{\parindent}2) das Verhältnis der Grösse \(u\) zu Einem dieser Koeffizienten,

\noindent und zwar beides, \textls[120]{ohne die endliche Gleichung} \(V=0\) zu besitzen.

Was die erste Aufgabe betrifft, so lassen sich darüber zwar keine allgemeine Regeln geben, aber in einzelnen Fällen wird man sich gewöhnlich leicht helfen können. (Richtiger sollte ich mich wohl so ausdrücken, dass ich jetzt nicht Zeit habe, das dem einzelnen Fall zum Grunde liegende Prinzip ganz generalisiert in Worte einzukleiden.) Betrachten wir z.\,B. den Fall eines Polygons, worin \textls[120]{alle} Linien gemessen sind, also eine überzählige vorhanden ist. Hier muss die Gleichung \(\cdots+p\cdot dP+q\cdot dQ+r\cdot dR\cdots=0\) auf jedes System von Änderungen \(\ldots dP,\ dQ,\ dR\ldots\) passen, die unter sich verträglich sind, also auf das System, wo \textls[120]{nur} zwei Linien, z.\,B. nur \(P\) und \(Q\) geändert werden. Hier kann man also sämtliche Punkte mit Ausnahme von \(*\) als fest annehmen und darf blos solche Abänderung der Lage von \(*\) zulassen, wo \(R\) ungeändert bleibt. Da finden Sie dann, dass \(dP:dQ=\sin PR:\sin QR\) sein muss, folglich muss notwendig \(p\,.\sin PR+q\,.\sin Qr=0\) sein oder \(p:q=\sin QR:-\sin PR\). Auf gleiche Weise findet sich das Verhältnis von \(q:r=-\sin PR:\sin PQ\) und indem Sie so durch die ganze Figur fortschreiten,\vadjust{\smallskip\hbox{\begin{tikzpicture}[x=0.7cm,y=0.7cm,line width=1pt]
\coordinate (T) at (1.75,3.0);
\coordinate (UR) at (3.2,2.7);
\coordinate (LR) at (3.2,1.1);
\coordinate (B) at (1.6,0);
\coordinate (LL) at (0.1,0.7);
\coordinate (UL) at (0,2.3);
\coordinate (C) at (1.6,1.65);
\draw (T)--(UR)--(LR)--(B)--(LL)--(UL)--cycle;
\draw (C)--(T); \draw (C)--(UR); \draw (C)--(LR); \draw (C)--(B); \draw (C)--(LL); \draw (C)--(UL);
\node at (1.75,3.35) {\large$*$};
\node at (0.55,2.85) {\sffamily P};
\node at (2.55,3.1) {\sffamily R};
\node at (1.35,2.35) {\sffamily Q};
\end{tikzpicture}}\smallskip} ergibt sich das Verhältnis sämtlicher Koeffizienten zu einander. Ja wenn Sie nach Vollendung wieder vom letzten zum ersten fortschritten, so bekämen Sie blos die \textls[120]{Bestätigung} dessen, was Sie schon haben, insofern Sie die \textls[120]{wahren} Werte von den Winkeln zum Grunde legten (indem dies Bestätigen nichts anderes ist als die triviale Bedingungsgleichung der Seitenverhältnisse). Numerisch ausführen können Sie freilich die Rechnung nur, indem Sie nach den gewöhnlichen Regeln der Trigonometrie die einzelnen Dreiecke nach den beobachteten Seiten berechnen, so dass Sie am Ende einen kleinen Unterschied finden würden, der aber insofern es sich hier nur erst von dem Verhältnis der Koeffizienten \(\ldots p,\ q,\ r,\ldots\) handelt, infolge der oben gemachten Bemerkung für 0 zu achten ist.

Was dann die zweite Aufgabe betrifft, so bedenken Sie, dass der Gleichung
\[
\cdots+p\cdot dP+q\cdot dQ+r\cdot dR+\cdots=u
\]
\endgroup
\clearpage\SourceLeaf{148}\HistoricalHead{141}{R}{UNTERSUCHUNGEN ÜBER GEGENSTÄNDE DER HÖHEREN GEODÄSIE.}
\noindent blieb \textsc{Joseph Gauss} als einziger zurück, dem die Vollendung des Werkes zufiel, indem er von der Seite Hamburg-Litberg bis zur Seite Silberberg-Bardahl gelangte.

\bigskip
\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-148b}{}\HistoricalHead{141}{R}{UNTERSUCHUNGEN ÜBER GEGENSTÄNDE DER HÖHEREN GEODÄSIE.}
\begin{center}\textbf{XVII. Abschnitt.\quad Untersuchungen über Gegenstände der höheren Geodäsie.}\end{center}

\textbf{61. Erste Abhandlung.}\quad Als \textsc{Wilhelm Weber} 1843 nach Leipzig berufen wurde, ging der Hauptreiz, sich mit dem Magnetismus zu beschäftigen, für \textsc{Gauss} verloren und er veröffentlichte noch in demselben Jahre die erste Abhandlung der \textit{Untersuchungen über Gegenstände der höheren Geodäsie} (Werke IV, S. 259---300).\quad Er behandelt darin einen Spezialfall der in seiner Preisschrift gegebenen Abbildungen, die er jetzt zum ersten Male als konforme bezeichnete, in grösserer Ausführlichkeit, nämlich die konforme Abbildung des Ellipsoids auf die Kugel. Während die Annahme \(f(v)=v\) für die Abbildungsfunktion bei der Projektion der ganzen Oberfläche des Ellipsoids am geeignetsten ist, legte er für die Abbildung eines kleineren Gebietes die Funktion \(f(v)=av-i.\log k\) zu Grunde,
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent Genüge geleistet wird, wenn \(\cdots-dP,\ -dQ,\ -dR\cdots\) nur solche Korrektionen der Beobachtungen bedeuten, die dieselben unter einander verträglich machen, wenn es gleich nicht die Reduktionen auf die im konkreten Fall \textls[120]{wahren} Werte sind. Das einfachste System solcher Korrektionen ist dasjenige, wo alle bis auf Eine gleich 0 gesetzt werden, und auch diesem System muss also obige Gleichung genügen. Das ist aber ganz leicht, wenn Sie im gegenwärtigen Beispiel nach den gewöhnlichen Regeln der Trigonometrie aus den beobachteten Werten der übrigen diese Eine z.\,B. das \(R\) berechnen und mit dem beobachteten Werte vergleichen; die Differenz, wenn vom letzteren der erstere subtrahiert wird, ist das jetzt in Frage kommende \(dR\), bei welcher ganzen Rechnung natürlich \textls[120]{alle} Schärfe angewandt werden muss, während bei den Operationen, die sich auf obige erste Aufgabe beziehen (insofern sie nicht selbst Teile der jetzigen Operation sind) eine viel geringere Schärfe zureicht. Da nun aus 1) das \textls[120]{Verhältnis} aller \(\ldots p\)\SourceUncertain{,}{.}\(\,q,\ r\ldots\) bekannt war, eine von ihnen ganz willkürlich angenommen werden konnte, und mithin \textls[120]{alle} bekannt sind, so haben Sie jetzt \(u=r.dR\), \(dR\) in der oben angeführten Bedeutung genommen.\par
Ich hoffe, dass dieses Ihnen genügen wird. Hätte ich mehr Zeit darauf wenden können, so würde alles zierlicher ausgedrückt werden können, besonders in der Anordnung der Bezeichnungen. Aber [um] in dieser Beziehung zierlich zu schreiben, ist es gewöhnlich nötig, \textls[120]{wenigstens} die Sachen \textls[120]{zweimal} auszuarbeiten, da man erst, wenn alles schon einmal auf dem Papier steht, beurteilen kann, wie es etwa klarer hätte dargestellt werden können. Keine meiner Schriften hat mich in dieser Beziehung mehr Zeit gekostet, als das \textit{Suppl. Theor. Comb.}, worin so viele Sachen zu bezeichnen waren; blos aus diesem Grunde (und weil man beim ersten Ausarbeiten sich gleichsam festfährt) hat sie wohl 3 oder 4 mal umgearbeitet werden müssen.}\endgroup
\clearpage\SourceLeaf{149}\HistoricalHead{142}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent in der also zwei Konstanten \(a\) und \(k\) zur Verfügung standen, um die Abweichung des Vergrösserungsverhältnisses von dem Werte 1 im mittleren Parallelkreis auf eine Grösse dritter Ordnung (abgesehen von dem Faktor \(e^2\)) herabzudrücken. Ausser einem Beispiel ist noch eine Tafel hinzugefügt\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{In der Ausgabe in \textsc{Ostwalds} Klassikern Nr. 177 hat der Herausgeber, J. \textsc{Frischauf}, aus den dort Seite 89 angegebenen Gründen bei beiden Abhandlungen die Tafeln weggelassen.}\endgroup{} (Werke IV, S. 293).

\textbf{62. Zweite Abhandlung.} Die zweite Abhandlung folgte 1846 (Werke IV, S. 301—340). Die in der ersten sphärisch behandelte Aufgabe der Übertragung der geographischen Koordinaten durch eine Dreiecksseite wird hier auf dem Ellipsoid behandelt. Der wichtigste Fortschritt ist dabei die Einführung der Mittelwerte der Breiten und der Azimute der beiden Endpunkte der geodätischen Linie, und es entstanden jene Formeln zur indirekten Lösung der Aufgabe, mit sechs aus Hilfstafeln zu entnehmenden Koeffizienten, die mit geringen Abänderungen noch jetzt, namentlich für die andere Aufgabe, aus den Koordinaten der Endpunkte die lineare Länge und die Azimute zu berechnen, Anwendung finden.

Ob \textsc{Gauss}, als er am 30. Dezember \textsc{Gerling} gegenüber erwähnte, dass ihm zur Ausführung einer grösseren Arbeit, die er vorhätte, Möglichkeit und Mut fehle, sein geplantes Werk über die trigonometrischen Messungen in Hannover im Auge gehabt hat, bleibt zweifelhaft\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Möglicher Weise handelte es sich um die Untersuchungen des Planeten Pallas.}\endgroup. In seinem Nachlasse hat sich nur ein Plan dazu (Werke IX, S. 401), die Einleitung und der Anfang des ersten Abschnittes gefunden.

Mit jener Ausdauer, die nach seinen eigenen Worten das untrügliche Zeichen des Genies sind, einen Gegenstand nicht eher zu verlassen, bis er ihn ergrübelt habe, kam er immer wieder auf Untersuchungen zurück, die aufklären sollten, welche Ursache den Winkelfehlern, die namentlich zuletzt seine Beobachtungen in störender Weise beeinflusst hatten, zu Grunde lag. In ausführlicher Weise hat er darüber an \textsc{Gerling} Bericht erstattet\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textsc{Gauss} an \textsc{Gerling}, 15. Januar 1844: »An dem Theodoliten, womit mein Sohn vorigen Sommer (nach \textsc{Müllers} Tode) gemessen hat, und der den ärgerlichen Fehler, alle Winkel zu klein zu geben, in einem unverschämten Grade angenommen hatte, habe ich jetzt durch \textsc{Meyerstein} Abänderungen machen lassen, auf deren Wirksamkeit ich sehr neugierig bin. Sie bestehen hauptsächlich in Vorrichtungen, durch}\endgroup).
\clearpage\SourceLeaf{150}\HistoricalHead{143}{R}{UNTERSUCHUNGEN ÜBER GEGENSTÄNDE DER HÖHEREN GEODÄSIE.}
\textbf{63. Änderung der Polhöhe mit der Höhe.} Die letzte Bemerkung von Bedeutung, die eine geodätische Frage betrifft, findet sich in einem Briefe an General \textsc{Baeyer} vom 22. Juni 1853 (Werke IX, S. 99). Sie betrifft die\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent die man die Federn, welche unten die Zapfen unterstützen, nach Gefallen stark, schwach oder garnicht wirken lassen und damit schnell und leicht wechseln kann«.\par
8. April 1844: »Ich komme nun zu dem Theodoliten. Sie finden die Fälle besonders rätselhaft, wo die gemessenen Winkel die Tendenz eines positiven Fehlers zeigen, (während meine Erfahrungen immer negative Fehler d. i. zu kleine Resultate ergeben) und reden von 3 solchen Fällen. . . . Glück aber muss ich Ihnen wünschen, dass Sie so schnell [die] Quelle des Fehlers entdeckten. Mir ist es nicht so gut geworden; mit dem Fehler der 3 Theodoliten, in kleinerem oder grösserem Masse die Winkel zu klein zu geben, quäle ich mich schon seit fast 20 Jahren und kann bis diese Stunde noch nicht Herr davon werden. So nahe liegende Ursachen, wie eine lose Schraube oder Mangel an Fett, sind gewiss nicht Schuld. Ich will Ihnen jetzt einen kleinen Bericht von meinen bisherigen Erfahrungen und den in den letzten Monaten gemachten Versuchen geben.\par
Ich entdeckte das Dasein dieses Fehlers zuerst an meinem 12-zölligen Theodoliten im Jahr 1825. Die in den vorhergehenden Jahren gemachten Messungen hatten keine Spur davon gezeigt. An der letzten Station von 1825 half ich mir so, dass ich, wenn der Winkel gleich \(A\) gesetzt wird, eine Reihe Messungen wie gewöhnlich, die andere in etwa ebenso vielen Repetitionen so machte, dass die Alhidade von rechts nach links, also durch den Bogen \(-(360^0-A)\) gedreht wurde; die zweite Art gab dann das \(A\) natürlich zu gross und das Mittel aus beiden nahm ich für den richtigen Winkel. Von der Grösse des Winkels schien der Fehler garnicht oder nicht merklich abzuhängen; der mittlere Wert des Fehlers war etwa \textsuperscript{3}/\textsubscript{4} Sekunde.\par
\textsc{Müller} gebrauchte einen andern Theodoliten, aber von gleichen Dimensionen. Auch hier zeigte sich der Fehler nicht gleich, aber unverkennbar in den späteren Jahren. Ich gab ihm auf, dasselbe Palliativ anzuwenden, was jedoch nicht ganz konsequent befolgt sein mag, da die grossen Alhidadenbewegungen immer etwas länger aufhalten. Einen numerischen mittleren Wert des Fehlers kann ich jetzt nicht angeben, jedenfalls war er wenigstens doppelt so gross als bei meinem Theodoliten.\par
Mein Sohn gebrauchte einen 8-zölligen Theodoliten, aber mit ebenso starkem Fernrohr wie das des 12-zölligen. In den früheren Jahren war der Fehler nicht, aber im letzten Sommer, wo mein Sohn nach fast 10-jähriger Zwischenzeit wieder mit diesem Theodoliten operierte (den \textsc{Meyerstein} vorher gereinigt und sorgfältig untersucht hatte) erschien er auch, nur anfangs zugleich mit grosser Unregelmässigkeit der Resultate verbunden. Er erkannte aber bald, dass hievon die Ursache in dem Umstande lag, dass er bloss ziemlich die letzten Gänge der untern Stellschraube angewandt, die wie gewöhnlich stark ausgenutzt waren. Später schraubte er diese Schraube viel weiter durch die Mutter, und die grosse Unregelmässigkeit hörte fast auf, aber alle Winkel [wurden] wieder zu klein. Ich veranlasste ihn, die Winkel alle auf zwei Arten zu messen 1) die gewöhnliche, wo von dem Objekt links angefangen, die Alhidade also durch \(+A\), und dann der ganze Kreis durch \(-A\) bewegt wird, 2) anfangend von dem Objekt rechts und die Alhidade durch \(+(360^0-A)\), Kreis durch \(-(360^0-A)\) drehend. Die Mittel geben dann in der Generalausgleichung eine leidliche Übereinstimmung, aber die Fehler der einseitigen Messung gingen auf \(3''\), \(4''\), auch wohl \(5''\).\par
Ich habe nun, nachdem der Theodolit zurückgekommen war, folgende Schlüsse und Abänderungen gemacht.\par
I. Da bei allen drei Theodoliten der Fehler anfangs garnicht oder nicht merklich vorhanden war, so müsste jedenfalls Abnutzung mit im Spiele sein. Ich habe daher für die obere und untere Stellschraube nebst den Muttern ganz neue machen lassen. Die alten fand \textsc{Meyerstein} stark und ungleich ausgenutzt. Die neuen haben einen sehr schönen leichten, gleichen Gang.}\endgroup
\clearpage\SourceLeaf{151}\HistoricalHead{144}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent Änderung der Polhöhe mit der Meereshöhe. Aus der Formel, die \textsc{Gauss} dafür angibt und deren bedingten Wert wegen der Nichtberücksichtigung der Lokalattraktion er hervorhebt, geht mit Wahrscheinlichkeit hervor, dass er einen
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\hspace*{\parindent}II. Von Fehlern, die in konstantem Sinn wirken, kann ich mir nur die einzige Erklärung denken, dass entweder\par
A) der Kreis nicht ganz unbeweglich bleibt während eines Zeitintervalles, wo seine Unbeweglichkeit vorausgesetzt wird, oder\par
B) die Alhidade ihre relative Stellung gegen den Kreis nicht beibehält während einer Zeit, wo diese unveränderte Stellung stattfinden sollte.\par
Biegung der Speichen könnten hierunter begriffen gedacht werden. Ich ziehe aber vor, diese Biegung aus folgendem Gesichtspunkte zu betrachten. Bei dem 8-zölligen Theodoliten, wo die Fernrohrträger nicht auf dem Rande der Alhidade, sondern auf dem Herzen derselben aufstehen (eine Einrichtung, die übrigens einiges gegen sich hat) ist eigentlich eine Biegung der Speichen fast ganz irrelevant. Nachteilig wirkt sie eigentlich nur, insofern bei der Anfangsablesung und bei der Endablesung eine ungleiche Biegung der Speichen stattfindet, und der Betrag dieser Ungleichheit wird dann mit der Anzahl aller Repetitionen dividiert, ist also jedenfalls um so mehr unmerklich, da, wie Versuche mich gelehrt haben, (indem ich das Objekt einmal blos durch Schrauben in einem Sinne, und nachher durch Schrauben von der andern Seite her auf den Faden bringe und beidemal ablese) der ganze Betrag so klein ist, dass er sich in der Ungewissheit der Ablesung verliert. Es bleibt also nur A und B zu betrachten.\par
Was B betrifft, so kann eine solche Änderung während der Drehung des ganzen Kreises (insofern diese nicht unvernünftig schleudernd, sondern sehr langsam geschieht) nur in der Reibung des Zapfens auf der Tragfeder eine Erklärung finden. Dieses fällt aber jetzt weg, nachdem ich diese Feder ganz anders habe einrichten lassen, wie ich weiterhin erklären werde.\par
Dann kann aber eine solche schädliche Änderung auch stattfinden, während man abliest, ich meine, während man den Lupenträger um \(90^0\) dreht, um ihn über die beiden andern Verniers zu bringen. Dieser Fehler hat gewiss stattgefunden, da der Lupenträger wirklich etwas schwer ging; ich habe ihn aber jetzt so leicht gehend gemacht, dass nicht mehr an einen merklichen Einfluss zu denken ist. Überdies kann daraus kein konstanter Fehler entstehen, sondern höchstens wechselweise eine Messung zu gross, die folgende zu klein pp. Ich lese nämlich immer so ab: anfangs I, III; Drehung; II, IV; dann die folgende Ablesung II, IV; Drehung; I, III, u.\ s.\ f.\par
Es scheint also, dass wir es nur noch mit A zu tun haben. Ich hatte mir gedacht, dass, indem die Alhidade gedreht wird, infolge der Reibung des Zapfens in der Büchse diese und damit der Kreis sich immer in demselben Sinne etwas mitdrehen wird, wenn irgendwo einiger Spielraum dazu da ist; die Alhidade durchläuft also relativ gegen den Kreis einen kleinern Bogen als im Raume und so erklärt sich, dass alle Winkel zu klein ausfallen.\par
Es sind also immer zwei Dinge zu betrachten, die Kraft, welche die Alhidadenbewegung zum Bewegen des Kreises ausübt, und die Empfänglichkeit des letztern, dem Impuls der Kraft zu folgen. Ich trachtete daher beides wo nicht zu heben, doch zu vermindern. \textls[120]{Ein} Mittel zu dem letztern Zweck waren die neuen tadellosen Schrauben. Das zweite Mittel ist die neue Einrichtung der Tragfedern. Diese sind jetzt so eingerichtet, dass sie nach Gefallen das ganze Gewicht, einen beliebigen Teil oder garnicht tragen, und dass man damit leicht und schnell nach Gefallen wechseln kann. Die Beschreibung der dazu angewandten, sehr gut exekutierten Einrichtung übergehe ich für jetzt. Der Gebrauch ist folgender: Während der Abesung trägt die Alhidadenfeder garnicht, oder die Alhidade liegt mit ihrem ganzen Gewicht in der Büchse;}\endgroup
\clearpage\SourceLeaf{152}\HistoricalHead{145}{R}{UNTERSUCHUNGEN ÜBER GEGENSTÄNDE DER HÖHEREN GEODÄSIE.}\HistoricalFoot{XI2 Abh. 1.}{19}
\noindent Ausdruck für die Niveaufläche, das von \textsc{Listing} so genannte Geoid (also eine Formel für das Erdpotential) abgeleitet hatte, aus dem dann auch das \textsc{Clairaut}sche Theorem gefolgert wird.

\par\noindent\rule{.25\textwidth}{.4pt}
{\footnotesize
\noindent die Kreisfeder hingegen trägt vollkommen, so dass ich den Kreis mit grosser Leichtigkeit drehe, um jeden Index in einerlei Beleuchtung abzulesen. Nun wird bei demselben Zustand der Federn durch Kreisdrehen das erste Objekt sehr nahe auf den Faden gebracht, dann die Klemmschraube festgesetzt\,*), die Kreisfeder abgespannt und die Freistellung gemacht, für welche die Stellschraube dann selten mehr als etwa \(15''\) in Anspruch genommen zu werden braucht. Nun wird die Alhidadenklemme leicht gelöst, die Tragfeder abgespannt, die Klemme völlig und \textbf{\textsf{recht ordentlich}} (*) gelöst und dann das Fernrohr sehr nahe auf das zweite Objekt geführt; dann die Tragfeder wieder angespannt (d.\,i. zum Tragen gebracht), die Klemme ein wenig befestigt, die Tragfeder wieder abgespannt, die Klemme ganz befestigt, die Stellung feiner d.\,i. bis auf etwa \(10''\) genau gemacht, die Feder wieder angespannt und die Stellung ganz fein vollendet. Jetzt wird wieder die Kreisfeder abgespannt, die Klemme gelöst und entweder abgelesen oder zu einer zweiten Messung geschritten. Das ganze anfangs verwickelt scheinende (und wohl einiges Lehrgeld kostende) Spiel wird einem in kurzer Zeit ganz mechanisch.

Ich habe nun hiemit eine bedeutende Anzahl Winkelmessungen gemacht; gross muss die Zahl immer sein, um die Ablesungsfehler unschädlich zu machen, da diese ziemlich gross sind. Die Teilstriche sind nicht so edel, wie an den andern Theodoliten, und ich bleibe bei der Schätzung öfters \(5''\)---\(10''\) ungewiss. Ich habe daher zu \SourceUncertain{jedem}{jedein} Winkel 50 oder mehr Repetitionen gebraucht. Die Gegenstände waren 1) Geismar 2) Rosdorf 3) Hohehagen Signal 4) Sesebühl, die ich an Einem Platze in der Sternwarte sehe. Es liegt daselbst ein grosser fundierter Stein, bestimmt dem 6-füssigen Merz für Mikrom[eter]messungen eine feste Lage zu geben; ich sehe durch das Fenster etwa \(90^0\) im Azimuth; Geismar wird durch die zugleich geöffnete Tür sichtbar. Der Theodolit bleibt hier fortwährend stehen und ist wegen des Nivellierens immer nur eine \textls[120]{sehr} kleine Nachhülfe erforderlich gefunden. Freilich steht der Theodolit zunächst auf einem hölzernen Stativ; aber es liess sich für jetzt eine andere Aufstellung durchaus nicht erreichen. Im Freien hätte ich eine Aufstellung auf einem Steine haben können, wo aber nicht so viele gute Objekte sichtbar gewesen wären und wo die Notwendigkeit, das Instrument jedesmal erst neu aufzustellen, die Gewinnung von vielen Repetitionen in der ungünstigen Jahreszeit ganz unmöglich gemacht hätte. Die folgenden 650 Repetitionen haben 5 Wochen gekostet; in günstigerer Jahreszeit hätten sie in Einer erhalten werden können.

Unter I verstehe ich hier die Messung \(A\), \(-A\), d.\,i. wo die Alhidade von der Linken nach der Rechten um \(A\), der Kreis [um] ebensoviel von der Rechten nach der Linken gedreht wird, unter II hingegen \(360-A\), \(-(360-A)\), wo beide durch das Supplement gedreht werden. Bei I wird also mit den links liegenden, bei II mit den rechts liegenden angefangen; bei I bilden die Ablesungen wachsende, bei II abnehmende Zahlen. In der letzten Kolumne setze ich die Ausgleichung der Mittel hin, um sie in Übereinstimmung zu bringen.

\begin{center}\begin{tabular}{@{}c@{\qquad}r@{\qquad}r@{\ }r@{\ }r@{\qquad}r@{\ }r@{\ }r@{\quad}r@{\qquad}r@{\ }r@{\ }r@{\quad}l@{}}
 & jedes & \multicolumn{3}{c}{I} & \multicolumn{3}{c}{II} & & \multicolumn{3}{c}{Mittel} & \\
1.2 & 50 & \(72^0\) & \(51'\) & \(42\overset{\prime\prime}{,}800\) & \(72^0\) & \(51'\) & \(46\overset{\prime\prime}{,}100\) & 100 & \(72^0\) & \(51'\) & \(44\overset{\prime\prime}{,}450\) & \(+\,0\overset{\prime\prime}{,}136\)\\
1.3 & 60 & 89 & 23 & 24,292 & 89 & 23 & 26,646 & 120 & 89 & 23 & 25,469 & \(+\,0{,}014\)\\
1.4 & 50 & 98 & 31 & 21,850 & 98 & 31 & 24,225 & 100 & 98 & 31 & 23,037 & \(-\,0{,}154\)\\
2.3 & 55 & 16 & 31 & 40,000 & 16 & 31 & 41,787 & 110 & 16 & 31 & 40,864 & \(+\,0{,}033\)\\
2.4 & 55 & 25 & 39 & 37,841 & 25 & 39 & 38,568 & 110 & 25 & 39 & 38,205 & \(+\,0{,}092\)\\
3.4 & 55 & 9 & 7 & 56,386 & 9 & 7 & 58,318 & 110 & 9 & 7 & 57,352 & \(+\,0{,}048.\)\\
\end{tabular}\end{center}
}
\par\noindent\rule{.25\textwidth}{.4pt}
{\footnotesize
*) D.\,i. heruntergedrückt, so dass sie garnicht trägt; genau genommen ist dies eigentlich eine stärkere Anspannung. Das Abspannen bezieht sich also auf die Büchse, gegen die die Feder vorher drückte.
}
\clearpage\SourceLeaf{153}\HistoricalHead{146}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent\hspace*{\parindent}\textbf{64. Zusammenfassung.}\quad Bei einem Rückblicke auf die geodätische Tätigkeit von \textsc{Gauss} denkt man in erster Linie an seine Gradmessung. Sie hatte ein
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent Die ausgeglichenen Azimute sind (natürlich salva correctione \textls[120]{communi})
\begin{center}\begin{tabular}{l@{\qquad}r@{\ }r@{\ }r}
1 & $334^0$ & $37'$ & $50\overset{\prime\prime}{,}817$\\
2 & $47$ & $29$ & $35{,}403$\\
3 & $64$ & $1$ & $16{,}300$\\
4 & $73$ & $9$ & $13{,}700$\rlap{.}
\end{tabular}\end{center}
\noindent Es erhellet also, dass trotz der angebrachten Änderungen die Winkel noch immer zu klein ausfallen, im Mittel um \(1\overset{\prime\prime}{,}194\), dass aber die Mittel aus I und II sich so schon vereinigen lassen, wie man nur wünschen kann, und besser als jemals mit dem 12-zölligen erreicht ist. In Ihren Bezeichnungen finde ich \(m=\sqrt{\frac{\Sigma pvv}{3}}=1\overset{\prime\prime}{,}360\) Wenn auch etwas hiebei zufällig sein mag, so kann man doch mit vieler Sicherheit schliessen, dass jeder Winkel, wo die Alhidade von \(L\) nach \(R\), der Kreis von \(R\) nach \(L\) bewegt wird, erscheint zu klein, durchschnittlich \(1\overset{\prime\prime}{,}194\) und wenn man so auf gleiche Art vom ersten Objekt zum zweiten und vom zweiten zum ersten (immer Alhidade von \(L\) nach \(R\), und Kreis von \(R\) nach \(L\) drehend) misst, so ist die Summe beider Resultate \(360^0-2\overset{\prime\prime}{,}388\) und das Mittel zwischen dem ersten Winkel und dem Supplement des zweiten sehr nahe der richtige Wert. 1) Nach den von mir gebrauchten Vorsichten war mir nicht wahrscheinlich, dass Reibung des Alhidadenzapfens in der Büchse allein noch durchschnittlich \(1''\) hervorbringen könnte. Ich überlegte zuvörderst, dass es noch eine zweite ganz auf dieselbe Weise wirkende Ursache gibt, nämlich die Reibung der am Limbuskreise herumschleppenden Alhidadenklemme. 2) Es ist möglich, dass diese zweite Ursache auch etwas weniges beigetragen hat, da vor dieser Reflexion nicht immer gleich sorgfältig darauf geachtet ist, die Alhidadenklemme vor der freien Alhidadenbewegung \textsf{\textbf{recht ordentlich}} (s. o. [S 145]) zu öffnen. 3) Allein die weitere Überlegung lehrte mich, dass noch eine dritte Ursache existiert, die wohl reichlich ebensoviel wirken kann, wie die beiden ersten. Das ist die Kraft, die man mit den Fingern ausübt, indem man die Alhidade festklemmt. Man drehet dadurch gewiss auch etwas den Limbuskreis in dem Sinn \(\nearrow\!\bigcirc\), falls nur einiger Spielraum zu drehen da ist. Man überzeugt sich leicht, dass diese dritte Ursache in demselben Sinne wirkt, wie die beiden ersten, so oft man die Alhidadenbewegung von der Linken nach der Rechten ausführt, aber im entgegengesetzten, wenn man die Alhidade rückwärts dreht. Das letzte war bei obiger Messung nicht vorgekommen. Ich habe daher versucht, den Winkel 3.4 auch auf die Art \(-A\), \(+A\) zu messen, d. i. ich drehe von Sesebühl anfangend die Alhidade von rechts nach links, und nachher den Kreis von links nach rechts, dies gab mir
\begin{center}3.4\qquad 60\qquad \(9^0\,7'\,57\overset{\prime\prime}{,}292\)\end{center}
\noindent also fast genau dem Mittel aus I und II gleich, so dass man schliessen möchte, die Ursache 3) wirke nahe ebensoviel, wie 1) und 2) zusammen, und während bei den Messungen I und II die Ursachen konspirieren, destruieren sie einander bei III. Hier entsteht nun das Bedauern, dass die Zeit nicht erlaubt, alle Kombinationen durchzuprobieren. Ich würde sie symbolisch so vorstellen.
\begin{center}\begin{tabular}{l@{\qquad\qquad\qquad}c}
1. & \(+A,\ -A\)\\
2. & \(+A,\ 360^0-A\)\\
3. & \(-A,\ +A\)\\
4. & \(-A,\ -(360^0-A)\)\\
5. & \(360^0-A,\ +A\)\\
6. & \(360^0-A,\ -(360^0-A)\)\\
7. & \(-(360^0-A),\ -A\)\\
8. & \(-(360^0-A),\ +(360^0-A).\)
\end{tabular}\end{center}}\endgroup
\clearpage\SourceLeaf{154}\HistoricalHead{147}{R}{UNTERSUCHUNGEN ÜBER GEGENSTÄNDE DER HÖHEREN GEODÄSIE.}\HistoricalFoot{}{19*}
\noindent Teil einer grossen Meridianmessung werden sollen. Die anderen Teile waren nicht vollendet und die Anschlüsse waren nicht genügend. Die Grundlinien
{\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent Es steht hier immer voran die Bewegung der Alhidade und nachher die Bewegung des Kreises. \(+\) bedeutet immer von links nach rechts. Die obigen Bezeichnungen waren also
\begin{center}
I\ .\ .\ .\ .\ .\ .\ 1\\
II\ .\ .\ .\ .\ .\ .\ 6\\
III\ .\ .\ .\ .\ .\ .\ 3.
\end{center}
\noindent Aber die Zeit hat nur diese drei bisher durchzumachen verstattet und III~\(=\)~3 auch nur an Einem der Winkel. Die übrige Zeit ist mit Versuchen an den \textls[120]{alten} Schrauben und mit allerlei andern Abänderungen zugebracht. Letztere haben sich nicht alle bewährt. Namentlich habe ich Spannfedern an der untern und obern Stellschraube anbringen lassen, um den toten Gang aufzuheben, habe sie aber wieder verwerfen müssen, da sehr schlechte Resultate damit hervorgingen. Die Ursache ist, dass durch diese Spannfedern immer auch die offene Klemme auf eine solche Art sich an den Limbus stemmt, dass die freie Drehung (der Alhidade oder des ganzes Kreises) die (besonders die erstere nach (*) [oben S. 145] \textls[120]{sehr leicht} gehen sollten, \textls[120]{sehr schwer} gehend werden. Ich habe daher die obere Spannfeder \textls[120]{ganz} in Untätigkeit gesetzt und lasse die untere nur schwach wirken.\par
\indent Man könnte fragen, in wie fern möglicherweise ein Unterschied zwischen 1. und 2. oder zwischen 3. und 4. u.\,s.\,f. entstehen kann aus dem Sinn der Bewegung des Kreises? Ich antworte, eine solche Wirkung ist allerdings denkbar, obwohl von mir faktisch nur bei 5. und 6. und zwar mit den \textls[120]{alten} Schrauben und während an der untern Schraube die eben erwähnte Spannfeder noch wirkte. Aus 6. fand sich der Wert von \((360^0-A)\) erheblich kleiner als aus 5., oder mit andern Worten: aus 6. folgt der Wert von \(A\) erheblich (mehrere Sekunden) grösser als aus 5., während sowohl 5. als 6. das \(A\) wirklich zu gross geben (ich fand aus 5. \(A=9^0\,7'\,58\overset{\prime\prime}{,}542\) mit 60 Repet[itionen], aus 6. \(A=9^0\,8'\,2\overset{\prime\prime}{,}000\) aus 15 Repet[itionen]). Ich erkläre dies so, dass beidemale (5. und 6.) der zu grosse Wert von \(A\) aus dem unzeitigen Vorwärtsgehen des Kreises entsteht, aber bei 6. ist der ganze Kreis durch das vorherige (zumal ziemlich stete) Rückwärtsdrehen viel mehr disponibel gemacht, nachher wieder schädlichen Spielraum zur Vorwärtsbewegung zu besitzen, als bei 5. Ich beklage, dass die Zeit nicht verstattet, alle Kombinationen recht gründlich durchzumachen. Am schwierigsten ist immer zu entscheiden, \textls[120]{wo} eigentlich der Spielraum ist. Vermutlich ist hier ein Zusammenwirken vieler Ursachen, etwas wenn auch noch so wenig toter Gang der Stellschraube, einige Bosheit in den Fusschrauben, obwohl natürlich immer nach dem Nivellieren (oder während der letzten Nivellierungsnachhilfe) die Fusschrauben tüchtig festgebremst werden, vielleicht selbst die Spitzen in den Telleröffnungen, oder auch etwas das hölzerne Stativ. Wer vermag es zu [ent]scheiden? Die Tatsache steht fest genug, dass noch immer, wenn die obigen Ursachen 1., 2., 3. in Einem Sinne wirken, die Winkel zu klein ausfallen. Bei verschiedenen Instrumenten und bei verschiedenen Beobachtern mag der Effekt von 1. \SourceUncertain{2,}{2.} 3. sehr ungleich sein. Klemmt man die Alhidade nur schwach an, so scheint die Wirkung von 3. sich sehr zu vermindern; ich habe aber nur wenige Versuche darüber gemacht, da es immer ängstlich ist, ob man nicht \textls[120]{zu} wenig tue? ich habe im Gegenteil gewöhnlich die Klemme ziemlich scharf angezogen. Hat \textsc{Brandt} sich vielleicht bei allen seinen Winkeln auf dem Knill der obigen Art 3. bedient, und überwiegt an seinem Instrument der Effekt der Ursache 3. die Ursachen 1., 2. bedeutend, so wäre daraus erklärt, warum alle seine Winkel zu gross ausfielen. . . . Es ist aber wohl Zeit, diesen langen Brief zu schliessen. Um ihn nicht noch länger zu machen, habe ich manches abkürzen und für manches die Motive weglassen müssen, was Sie hoffentlich leicht selbst supplieren werden, wenn Sie den Gegenstand Ihres eigenen weiteren Nachdenkens würdigen wollen.«}}
\clearpage\SourceLeaf{155}\HistoricalHead{148}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent waren nicht endgültig bestimmt und unter einander nicht ausgeglichen. Da

\noindent\rule{.3\textwidth}{.4pt}

{\small
\textsc{Gauss} an \textsc{Gerling}, 14. 7. 1844. »Ich beschränke mich heute darauf, in Beziehung auf den einen Passus [Ihres Briefes]: »»Was Ihre neue Federeinrichtung betrifft, so muss ich gestehen, dass ich mir die Manöver damit bis jetzt [nicht] ganz klar habe machen können, sondern vielmehr glaube, dass ich \textls[120]{entweder} Sie missverstehe, \textit{wenn ich Tragfeder sowohl die eine Feder nenne, die den Limbuskreis trägt, als die, welche den Alhidadenkreis trägt, und mir vorstelle, dass beide \textls[120]{unabhängig} von einander angespannt} (zum Tragen gebracht) \textit{und abgespannt} (ausser Wirksamkeit gesetzt) \textit{werden können,} und mir dann die Manöver so denke, wie unten näher angegeben; \textls[120]{oder}, dass in Ihrem Briefe eine Anspannung anzumerken vergessen sei etc., worauf dann eine symbolische Bezeichnung der Operationen folgt«« zu erwidern, dass ich mit Vergnügen bereit bin, zu versuchen, aufzuklären, was Ihnen unklar ist, sobald Sie mir nur anzeigen, \textls[120]{was} Ihnen denn eigentlich unklar ist, was ich in der Tat aus obigem Passus nicht erraten kann. Ich meinerseits verstehe nicht, wie Sie das Vorhandensein zweier Tragfedern, einer für die Alhidade, der anderen für den Limbuskreis, und die Unabhängigkeit des Spiels der einen von dem Spiel der andern in der rot unterstrichenen [hier kursiv gedruckten] Stelle noch gleichsam als \textls[120]{hypothetisch} hinstellen, da ich geglaubt habe, beides in meinem letzten Briefe oder schon in einem früheren expressis verbis selbst gesagt zu haben. Es war also darin ein Missverständnis nicht möglich, und ebenso finde ich nachher Ihre Übertragung der Operationsvorschriften in eine symbolische Form im Wesentlichen (d. i. mit einigen ganz unwesentlichen Abänderungen) ganz übereinstimmend mit der Instruktion, welche ich an meinen Sohn geschickt habe. Ich bitte daher recht sehr, mir anzugeben, \textls[120]{was} Ihnen dabei dunkel geblieben. Ich sollte nicht glauben, dass die drei Operationen
\begin{center}\begin{tabular}{l}
\(+\) l[imbus] \(+\;a\)\\
\hspace*{1.6em}\(a\) etwas geklemmt\\
\(+\) l[imbus] \(\;-\;a\)
\end{tabular}\end{center}
\noindent Ihnen Anstoss gegeben haben können, die offenbar zu \textls[120]{dem} Zweck hineingesetzt sind, damit nicht bei äusserst beweglicher Alhidade das Anklemmen das vorher erhaltene nahe Zielen wieder bedeutend verstelle, und also (was ich immer vermeide) der Stellschraube nachher zu viel zugemutet werden müsse. Dass aber vorher bei der Kreisbewegung nicht ähnliche 3 Operationen eingeschoben sind, hat offenbar seinen Grund darin, weil es da \textls[120]{nicht nötig} ist; auch bei \(-\)l verrückt das Anklemmen die Fernrohrrichtung nicht erheblich. Ich habe den Passus Ihres Briefes wohl 8 mal durchgelesen, finde mich aber durchaus ausser Stande, den Gegenstand ihres Zweifels zu erraten.«

\textsc{Gauss} an \textsc{Gerling} 30. Juli 1844: »Nach den von Ihnen jetzt gegebenen Erläuterungen scheint das Missverständnis in Beziehung auf das Spiel der Tragfedern nur daher gekommen zu sein, dass ich einmal \textls[120]{abgespannt} (nun wird die Tragfeder leicht gelöst, die Tragfeder abgespannt etc.) anstatt angespannt geschrieben habe; solch eine Verwechslung kann leicht begegnen bei Anwendung einer Terminologie, die von einem Gesichtspunkt aus vollkommen passend ist, während ein anderer Gesichtspunkt gerade das Widerspiel erfordert, solange man sich eine solche Terminologie noch nicht ganz mechanisch gemacht hat. In jener Stelle soll die Feder \textls[120]{an}gespannt werden, an oder gegen den Alhidadenzapfen, \SourceUncertain{nämlich}{nàmlich} sie soll in den Zustand gebracht werden, wo ihre Spannung gegen den Alhidadenzapfen wirkt; dies ist aber gegen den vorhergehenden Zustand insofern eine Abspannung, als man die Spannung \textls[120]{vermindert} hat. In der meinem Sohn gegebenen Instruktion sind die Wörter anspannen und abspannen garnicht gebraucht, sondern Kreis leicht \(=\) Kreistragfeder tragend, und Kreis schwer, Alhidade leicht, Alhidade schwer, und mein Sohn hat nirgends Anstoss gefunden; auch ist der Erfolg seiner Messungen mit dem Theodoliten fortwährend ein sehr befriedigender.«

Vgl. \textsc{Ambronn}, \textit{Der zwölfzöllige Theodolit, welchen Gauss bei seinen Messungen zur hannoverschen Triangulation in den Jahren} 1822 \textit{und} 1823 \textit{benutzt hat.} Zeitschr. f. Vermessungswesen, Bd. 29, S. 177—180.
\par}
\clearpage\SourceLeaf{156}\HistoricalHead{149}{R}{UNTERSUCHUNGEN ÜBER GEGENSTÄNDE DER HÖHEREN GEODÄSIE.}
\noindent auch die hannoversche Gradmessung auf dem vorläufigen Ergebnis der Braaker Basis beruht, kann sie nicht als vollwertiger Beitrag zur Bestimmung der Grösse der Erde betrachtet werden. Die Gestaltung der \textsc{Gauss}schen Dreiecke ist ungünstig und verwickelt. Als Grundlage der Katastervermessung hat sie nicht verwendet werden können, noch weniger ihre Erweiterung, die Landesvermessung, deren Genauigkeit geringer war. Ein Hauptgrund lag darin, dass bereits ein Menschenalter nach dem Tode von \textsc{Gauss} die trigonometrischen Punkte, von einigen Kirchtürmen und dergleichen abgesehen, in der Natur nicht mehr vorhanden waren. Die Landesaufnahme konnte daher beim hannoverschen Dreiecksnetz von diesen Punkten auch keinen Gebrauch machen. Die grosse Sorgfalt bei den Messungen und die gewaltige Rechenarbeit, die nach \textsc{Gauss}' eigener Schätzung mehr als eine Million von Zahlen bewältigte, sind also nicht in dem Umfange ausgenutzt worden, wie sie verdient hätten.

Während so die Koordinaten der \textsc{Gauss}schen Dreieckspunkte nur zur Topographie ausreichten, liegt die wesentliche Bedeutung der praktischen Tätigkeit von \textsc{Gauss} in der Umgestaltung der Methoden. die durch die Erfindung des Heliotrops und das Verfahren der Winkelmessung hervorgerufen ist. In letzterer Beziehung hat \textsc{Gauss}, der die Winkel durch Repetition mass, keine Gewichtsgleichungen aufgestellt, sondern die hervorgehenden Richtungswerte als gleichgewichtig und von einander unabhängig in die Systemausgleichung eingeführt. Er hat auf jeder Station so lange gemessen, »bis jeder Winkel sein Recht bekommen hatte«. Als Ideal hat er die Methode der Winkelbeobachtung in allen Kombinationen betrachtet (Werke IX, S. 288, 289), die dann bei der preussischen Landesaufnahme (und bei dem Reichsamt für Landesaufnahme) ausgebildet und streng durchgeführt worden ist.

Ausser durch diese Verbesserungen der Beobachtungsweise beginnt mit \textsc{Gauss} eine neue Zeit für die Berechnung der Dreiecksmessungen. Die Methode der kleinsten Quadrate ist zwar auf vielen Gebieten angewandt worden, aber in der Geodäsie hat sie eine besondere Pflegestätte gefunden. Gerade das verwickelte hannoversche Dreieckssystem hat ihrem Urheber zu ihrer vielseitigen Ausbildung Anlass gegeben.

Im engen Zusammenhang mit der Gradmessung stehen theoretische Arbeiten von \textsc{Gauss}, die wiederum nicht nur der Geodäsie zugute kamen, sondern auch die Mathematik befruchteten. Die Lehre von den konformen Abbil-
\clearpage\SourceLeaf{157}\HistoricalHead{150}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent dungen bildet den Anfang der durch die Gradmessung angeregten schöpferischen Tätigkeit von \textsc{Gauss}, ihren Abschluss und ihre Krönung findet diese Tätigkeit in der Flächentheorie. Auf dem Wege dahin sind bereits damals in den Grundzügen die erst später veröffentlichten Untersuchungen über die höhere Geodäsie entstanden.

Die Feldarbeit und die Bearbeitung der Messungen haben durch die Beanspruchung kostbarer Zeit eine zusammenhängende Darstellung der theoretischen Grundlagen der Gradmessung nicht zu Stande kommen lassen. Aber \textsc{Gauss} hat als einer der ersten der Geodäsie ihr eigentliches Ziel gezeigt, indem er die Gestalt der Erde definierte und die Ursachen ihrer Unregelmässigkeiten klarlegte. Die Internationale Erdmessung hat in einer Weise, wie \textsc{Gauss} es kaum hoffen konnte, die Theorie der Lotabweichungen zur Erforschung der Erdgestalt weitergeführt.

Schliesslich ist auch der Lebensabschnitt von \textsc{Gauss}, in dem er sich von der Geodäsie abwandte und den Erdmagnetismus als Arbeitsfeld erkor, durch die einflussreichste seiner praktischen Erfindungen, den elektro-magnetischen Telegraphen, den astronomisch-geodätischen Arbeiten förderlich geworden. Durch die Anwendung der Telegraphie ist die Genauigkeit der Bestimmung von Längenunterschieden erheblich der Genauigkeit der Breitenbestimmungen genähert worden.

\begin{center}\rule{0.18\textwidth}{0.4pt}\end{center}

\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-157b}{}\HistoricalHead{150}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\begin{center}\textbf{Anhang.}\\\textbf{Zur Erfindung des Heliotrops.}\end{center}
Nachdem \textsc{Gauss} zu \textsc{Repsold} in Beziehungen getreten war, wurde er durch \textsc{Repsold} und \textsc{Schumacher} aufgefordert (Werke XI 1, S. 142, G.-\textsc{Sch}. Nr. 19) sich mit dioptrischen Untersuchungen zu beschäftigen, zu denen er schon früher den Grund gelegt hatte; ein weiterer Anlass zu solchen Untersuchungen ergab sich, als \textsc{Gauss} die Instrumente für die neue Sternwarte erhalten hatte. Er erfand aber auch kleinere Einrichtungen auf dem Gebiete der Katoptrik. Am \textsc{Repsold}schen Kreise verbesserte er die Beleuchtungsvorrichtung, um die äusserst feinen Fäden erkennen zu können (G.-O. Nr. 380). Beim Mittagsfernrohr hatte er von vorn herein, um die Beleuchtung zu verstärken, polierte Messing-
\clearpage\SourceLeaf{158}\HistoricalHead{151}{R}{ZUR ERFINDUNG DES HELIOTROPS.}
\noindent röhren angebracht (G.-B. Nr. 127). Mit dem \textsc{Reichenbach}schen Kreise beobachtete er den Nordstern aus einem Wasserspiegel und konnte ihn auf diese Weise bei Tage in oberer Kulmination recht gut beobachten, ja selbst Sterne dritter Grösse am Tage sehen, wenn dies nicht die zitternde Bewegung des Wassers vereitelte (Werke V, S. 432, G.-O. Nr. 386). Über den neuen Gedanken, das reflektierte Licht zum Erkennen der trigonometrischen Punkte zu verwenden, schreibt er an \textsc{Olbers} (G.-O. Nr. 396): »Erste Veranlassung gab dazu die Erinnerung an eine Erfahrung, die ich 1818 in Lüneburg machte, wo ich in der Entfernung von 6 Meilen das zufällig von einem [Sonnenstrahl getroffene] Fenster des obersten Kabinets im Michaelisturm in Hamburg als einen überaus glänzenden Lichtpunkt sah«. \textsc{Bessel} machte zu dieser originellen Idee die Bemerkung: »Wie oft hat jeder die Fenster meilenweit entfernter Häuser durch den Widerschein der Abendsonne bemerkt, ohne an die Anwendung desselben Prinzips zu denken, wodurch Sie jetzt den geodätischen Vermessungen eine neue Vollkommenheit aneignen« (G.-B. Nr. 130). Aber \textsc{Gauss} hat (wie wir einem Heft von G. \textsc{Stisser} über die von \textsc{Gauss} im Sommerhalbjahr 1848 gehaltene Vorlesung »Höhere Geodäsie« entnehmen, auf die sich auch die folgenden Bemerkungen gründen) auf diesen Gedanken selbst gar kein bedeutendes Gewicht gelegt, sondern nur auf die Ausführung des Instrumentes. Bevor er an die Konstruktion ging, berechnete er nach photometrischen Grundsätzen, wie sie besonders in dem Werke von \textsc{Bouguer}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Bouguer}, \textit{Essai d'optique sur la gradation de la lumière.} Paris 1729. \(12^0\). \textit{Traité d'optique sur la gradation de la lumière}, ouvrage posthume de M. \textsc{Bouguer}, publié par \textsc{De la Caille}, Paris 1760. \(4^0\). \textsc{Bouguer} gibt an, dass ein Spiegel von 1 Linie Dicke das Licht bei einem Einfallswinkel von \(15^0\) im Verhältnis von \(1000:628\) schwächt, und dass eine Luftschicht von 200 Toisen den 100. Teil des Lichts absorbiert.}\endgroup{} behandelt sind, wie gross der Spiegel sein müsse, damit das Licht bei der grössten Entfernung, die bei seinen Messungen vorkommen würde, und die er auf 15 Meilen schätzte, gut sichtbar, aber auch nicht zu blendend sei. Er fand, dass ein Spiegel etwa von der Grösse einer Visitenkarte\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Die zur Reflexion verwendeten Spiegel hatten eine Breite von 2 Zoll und eine Höhe von 1\(^1\!/_2\) Zoll.}\endgroup{} genügen würde, um das Sonnenbild mit der Helligkeit der Sterne erster Grösse bei Tage erscheinen zu lassen, wenn eine mittlere Absorption der Luft vorausgesetzt werde. Abgesehen von der Berücksichtigung dieser Absorption würde die Rechnung sehr einfach sein. Aber indem jene wirke, und zwar bei arithmetischem Fortschritt der Entfernung in geome-
\clearpage\SourceLeaf{159}\HistoricalHead{152}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent trischem Verhältnisse zunähme, sei sie sehr zu berücksichtigen. Bei verschiedenem Zustande der Luft sei der Koeffizient selbst sehr verschieden und die Helligkeit davon abhängig; übrigens könne der Spiegel durch vorgesetzte Scheiben mehr oder weniger verkleinert werden, wenn das allzu helle Licht dem Beobachter unangenehm wäre. »Andrerseits«, sagt \textsc{Gauss}, »hindert nichts, die Spiegel, wenn es nötig ist, noch grösser zu nehmen. Ein Fehler von \(5'\) in der Richtung, oder genau genommen einer, der nicht grösser ist als \textsuperscript{1}/\textsubscript{4} Sonnendurchmesser, hindert die Brauchbarkeit nicht« (G.-O. Nr. 396).

Die photometrische Berechnung erwähnt \textsc{Gauss} noch in einem Briefe an \textsc{Olbers} (G.-O. Nr. 420): »Nach einem Rechnungsüberschlage, der sich grossen Teils auf Ihre Angaben[\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\GaussNewcommand{\thefootnote}{[1)}\footnotetext{Wahrscheinlich in der Abhandlung von \textsc{Olbers}, \textit{Mars und Aldebaran am 23. Februar 1801} (\textit{Wilhelm Olbers, Sein Leben und seine Werke,} Band I, S. 122. Berlin 1894).]}\endgroup] gründet, wird die Helligkeit in der Distanz \(\Delta\) Meter\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Bei den Dimensionen, die \textsc{Rumpf} den Spiegeln gibt.}\endgroup
\[
=\Bigl(\frac{620\,000}{\Delta}\Bigr)^{2}\cdot\Bigl(\frac{1}{2}\Bigr)^{\frac{\Delta}{25457}}
\]
\noindent sein, die des Aldebaran bei Tage, wenn er so hoch stände, wie eben die Sonne steht, wenn sie den Heliostat beleuchtet, als Einheit betrachtet. Die Höhe der Sonne wird aber hiebei wenig influieren, da, wenn sie niedrig steht, auch das Auge für schwächeres Licht empfänglicher ist. In der Distanz 50\,000 Meter (etwa der grössten, die bei der französischen und schwedischen Gradmessung angewendet ist) hätten wir also die Helligkeit noch etwa \(=36\); in der Distanz 105\,000, ungefähr die allergrösste, die bei \textls[120]{meinen} Operationen vorkommen könnte, Brocken-Inselsberg, noch etwa \(=2\); die Helligkeit 1 ist aber für die Theodoliten-Fernrohre noch ganz bedeutend.«

\textsc{Olbers} bemerkte hierzu, dass noch ein Faktor in der Formel fehle wegen der scheinbaren Winkel-Entfernung der Sonne von dem Ort, wohin das Licht zurückgeworfen wird. Darauf antwortete \textsc{Gauss} (G.-O. Nr. 424): »Den Faktor Kosinus der halben Elongation habe ich deshalb nicht beigesetzt, weil ich nur das Maximum des zu erhaltenden Effekts abschätzen wollte, wobei man die Stunde auswählen kann, wo die Sonne im Vertikal des Punktes steht, wohin man das Licht schicken will, und wodurch jener Kosinus nicht so sehr viel kleiner als 1 wird. Sonst versteht sich, dass bei sehr schiefem Auffallen
\clearpage\SourceLeaf{160}\HistoricalHead{153}{R}{ZUR ERFINDUNG DES HELIOTROPS.}\HistoricalFoot{XI 2 Abh. 1.}{20}
\noindent der Effekt viel schwächer wird. Die konstante Zahl 25427 m\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Olbers} hat bei Wiederholung der Formel für die Helligkeit (G.-O. Nr. 243) 25\,427 statt 25\,457 geschrieben. Diesen Wert hat \textsc{Gauss} bei der Antwort offenbar vor Augen gehabt.}\endgroup{} habe ich nach \textsc{Bouguer} angenommen, sie ist aber gewiss bei verschiedenem Luftzustande sehr verschieden und vielleicht \textls[120]{zuweilen} noch viel grösser. Denn sonst würde ich die Möglichkeit, dass die Franzosen in der Distanz 160\,000 m noch ihre Reverberes auf Formentera erkannten, kaum begreifen.«

Die geringe Grösse, die sich für den Spiegel ergeben hatte, überraschte \textsc{Gauss} anfangs, bestätigte sich aber dann als völlig genügend, ja die Erwartungen wurden noch übertroffen (Werke VI, S. 462).

Der Herbst 1820 brachte \textsc{Gauss} die Gelegenheit, bei der Braaker Grundlinienmessung mit \textsc{Repsold}, \textsc{Schumacher}, \textsc{Struve} u. a. über die verschiedenen Hilfsmittel zur Sichtbarmachung seiner Dreieckspunkte zu sprechen. Am 4. Oktober erwähnt \textsc{Gauss} von Altona aus die Versuche, die mit angezündeten \textsc{Argand}schen Lampen mit Reflektoren gemacht wurden und bei Tage in einer Entfernung von 3\,\(^1\!/_2\) Meilen sehr gute Sichtbarkeit ergaben. Am nächsten Tage sollte eine Lampe in Lübeck aufgestellt und vom Michaelisturm in Hamburg in mehr als 8 Meilen Entfernung beobachtet werden. Wenn dies gelang (was nicht der Fall gewesen zu sein scheint), wollte \textsc{Gauss} bei seiner ganzen künftigen Triangulation keine anderen Signale als solche Lampen gebrauchen (G.-O. Nr. 390).

Der Anfang der Basismessung verzögerte sich, und die unfreiwillige Musse hat \textsc{Gauss} vermutlich gestattet, über die Einrichtung eines Heliostaten nachzusinnen. Diese Annahme liegt nahe, weil er den Herbst 1820 als Zeitpunkt seiner Erfindung angibt (Werke IX, S. 483).

Am 25. Oktober kehrte er nach Göttingen zurück; am 3. Dezember schreibt er an \textsc{Olbers} (G.-O. Nr. 396): »Ich habe über eine Maschine nachgesonnen, wodurch die Stellung des Spiegels überall leicht erhalten und bei gehöriger Achtsamkeit auch unterhalten werden kann, ohne Uhrwerk und Weltachse, kurz eine Art von portativem Heliostat\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Gauss} hat also nicht an einen Heliostaten gedacht, wie ihn zuerst \textsc{Fahrenheit} oder \textsc{S'Gravesande} (\textsc{Poggendorff} Annalen, 17, S. 572) erfunden haben. Vielmehr passt die nachfolgende Beschreibung auf die erste Form des von ihm konstruierten Heliotrops.}\endgroup. Mir däucht, die Gestalt, auf die ich nach mehreren Umänderungen gekommen bin, ist wohl die einfachste.
\clearpage\SourceLeaf{161}\HistoricalHead{154}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent Sie gründet sich darauf, dass, wenn ein Spiegel die Sonnenstrahlen nach einer vorgeschriebenen Richtung reflektieren soll, seine Fläche auf der Basis eines gleichschenkligen Dreiecks senkrecht sein muss, während die Richtung der einen Seite nach der Sonne, die der andern nach dem zu erleuchtenden Objekt gekehrt ist (die beiden Seiten in entgegengesetzter Richtung verstanden, d.\,i. die eine von der Spitze des Dreiecks nach der Basis, die andere von der Basis nach der Spitze). . . . Haben Sie doch die Güte, mir Ihre Meinung darüber zu sagen und auch Hrn. \textsc{Treviranus}\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup) zu befragen, der vielleicht noch vorteilhaftere Abänderungen ersinnt, ihn auch zu fragen, für welchen Preis \textls[120]{ungefähr} eine solche Maschine geliefert werden könnte. Ich möchte wohl erst eine zur Probe machen lassen; zeigte sie sich brauchbar, so würde ich aber wenigstens 2 oder 3 haben müssen. Die Dimensionen brauchten nicht gross zu sein, wenn die Arbeit recht akkurat wäre. Ich meine, ein Fernrohr von etwa 9 Zoll wäre hinreichend. Der Spiegel und das Fadenkreuz des Fernrohrs müssten wohl jedes 2 Korrektionen haben, damit man nicht zu sehr von der vollkommenen Ausführung des Künstlers abhinge.«\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{\textsc{Treviranus}, ein Schüler \textsc{Reichenbach}s, war Mechaniker in Bremen.}\endgroup

\textsc{Treviranus} schlug kleine Abänderungen vor, die \textsc{Gauss} zum Teil berücksichtigt zu haben scheint. \textsc{Gauss} schrieb aber auch noch an \textsc{Repsold}, den er an die Sendung der Lampen erinnerte: »Ob Sie doch noch neue Versuche gemacht haben, in wiefern das Lampenlicht bei Tage in grosser Entfernung sichtbar ist, hat mir \textsc{Schumacher} nicht geschrieben. Sollte dies vielleicht doch nicht so gelingen, wie zu wünschen wäre, so habe ich noch eine andere Idee, wovon man, wie ich glaube, wenn auch nur für einzelne Fälle, einen vorteilhaften Gebrauch machen könnte. Ich glaube nämlich, dass man das reflektierte Sonnenlicht selbst gebrauchen kann, und dass, wenn der Spiegel gut poliert und plan, auch hinreichend \textls[120]{genau gerichtet} ist, man selbst in einer Entfernung von zehn und mehreren Meilen einen sehr glänzenden Punkt sehen wird, wenn gleich der Spiegel nur 1---2 Zoll im Durchmesser hielte. Alles kommt darauf an, durch eine Maschine den Spiegel bei dem beständigen Vorrücken der Sonne immer leicht und genau in der gehörigen Richtung zu erhalten. Ich habe eine solche Maschine ausgesonnen, wodurch, wie ich glaube, dies leicht bewerkstelligt wird, wenn sie mit Akkuratesse gearbeitet ist und mit
\clearpage\SourceLeaf{162}\HistoricalHead{155}{R}{ZUR ERFINDUNG DES HELIOTROPS.}\HistoricalFoot{}{20*}
\noindent Achtsamkeit gebraucht wird. Ich lege davon eine Zeichnung bei[\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\GaussNewcommand{\thefootnote}{[1)}\footnotetext{Nicht mehr vorhanden.]}\endgroup], die das Wesentliche vorstellt und die ich Ihrer Prüfung unterwerfe. Gewiss werden Sie noch manches dabei vorteilhafter einzurichten wissen. Aber für einen sehr grossen Freundschaftsdienst würde ich es ansehen, wenn Sie selbst die Anfertigung eines solchen Apparats auf sich nehmen wollten. . . Wenn der Gebrauch auch nur auf die Fälle beschränkt ist, wo sehr grosse Dreiecksseiten vorkommen, so würde dies doch schon viel wert sein«.

Erst im Mai 1821 erhielt \textsc{Gauss} durch einen reisenden Hamburger darauf den Bescheid, dass eines der bestellten Instrumente fertig sei und das andere sofort in Arbeit genommen werde. \textsc{Gauss} antwortete, dass ihm dies sehr erwünscht sei, wenn mit dem zweiten Instrument der transportable Heliostat gemeint sei, und behielt sich vor, noch umständlicher darüber zu schreiben.

Es hätte ihm daran gelegen, beim Aussuchen der Stationen für die südliche Hälfte seiner Triangulation im April und Mai bereits einen Apparat zur Verfügung zu haben, worauf sich die Bemerkung in einem Briefe an \textsc{Bessel} bezieht: »Ich denke daran, hiebei noch ein besonderes Experiment zu machen, wovon ich Ihnen, wenn der Erfolg die Anwendbarkeit meiner Idee bestätigt, nähere Nachricht geben werde« (G.-B. Nr. 127).

\textsc{Gauss} hatte inzwischen den Inspektor \textsc{Rumpf} in Göttingen mit der Herstellung eines Apparates beauftragt, der im Juli fertig wurde. Ein Heliotrop von dieser Form befindet sich im geophysikalischen Institut der Göttinger Universität. Die Beschreibungen dieser Form des Heliotrops in \textsc{Poggendorffs} Annalen, Band 17, S. 83, Fussnote und in Werke IX, S. 483 erwähnen eine Kreisscheibe, die aber bei dem Göttinger Instrumente nicht vorhanden ist. Der in der Figur a.\,a.\,O. gezeichnete Kreis ist jedoch zur Versinnlichung der geometrischen Beziehungen geeignet. Eine andere Darstellung hat \textsc{Helmert} in dem \textit{Berichte über die wissenschaftlichen Apparate auf der Londoner internationalen Ausstellung im Jahre 1876} (herausgegeben von A. W. \textsc{Hofmann}, Braunschweig 1878, S. 169) gegeben, die genau, aber nicht ganz übersichtlich ist.

Auf einem Dreifuss mit Fussschrauben erhebt sich eine Säule (siehe die Figur Werke IX, S. 483), die in \(C\) eine zu ihr. normale, also angenähert hori-
\clearpage\SourceLeaf{163}\HistoricalHead{156}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent zontale Achse \(AB\) trägt, die um ihren Mittelpunkt \(C\) und in ihren Lagern drehbar ist. Ein Fernrohr \(HD\) ist an ihr so befestigt, dass es sich um eine in \(C\) zu \(AB\) normale Achse dreht, also mit \(AB\) jeden Winkel bilden, insbesondere auch mit der Richtung dieser Achse zusammenfallen kann, was dazu dient, diese auf einen entfernten Punkt zu richten. Die Drehung der Achse \(AB\) in ihren Lagern ermöglicht es, die Ebene, in der sich das Fernrohr bewegt, zu kippen, so dass das Fernrohr in jede Richtung gebracht und auf die Sonne eingestellt werden kann. Am Ende \(A\) der Achse \(AB\) befindet sich bei \(F\) ein Spiegel, der um eine Achse drehbar ist, die selbst wiederum bei Drehung von \(AB\) in ihren Lagern eine zu \(AB\) normale Ebene beschreibt. An der Rückseite des Spiegels ist ein Stiel \(FG\) normal zur Spiegelfläche angebracht, der sich in einer mit dem Fernrohr fest verbundenen Hülse \(E\) verschiebt, wobei die Entfernung \(EC=EA\) unveränderlich bleibt. \(ACE\) ist daher ein gleichschenkliges Dreieck, auf dessen Ebene die Spiegelachse senkrecht steht. Ein parallel zur Fernrohrrichtung \(DC\) auf den Spiegel fallender Sonnenstrahl, dessen Einfallswinkel \(=CEA\) ist, wird daher in der Richtung \(CA\), die den Winkel \(DCA=2CEA\) mit \(DC\) bildet, reflektiert. Der Spiegel \(F\) ist etwas seitlich an einem an der Achse \(AB\) befestigten Ringe angebracht, um die Sicht frei zu lassen.

Noch vor Vollendung des Apparates benutzte \textsc{Gauss} auch einen einfachen Sextanten zum Heliotropieren. Wird er auf einem festen Stativ angebracht, und der Winkel Sonne-Objekt eingestellt, so ist es nur nötig, die Alhidade um den doppelten Schärfungswinkel vorwärts zu drehen, um das Licht nach dem Objekte hinzuwerfen. Eine Vereinfachung wurde dadurch erzielt, dass ein dritter Spiegel (wie die andern senkrecht zur Sextantenebene), um den Schärfungswinkel gegen den grossen Spiegel gedreht, angebracht wurde. Über die Versuche, die damit gemacht wurden, gibt der Werke IX, S. 467 abgedruckte Brief Auskunft.

Inzwischen war \textsc{Gauss} noch auf eine ganz andere, sehr viel einfachere Einrichtung verfallen, die er \textsc{Repsold} mitteilte, nachdem er die Lampen bekommen hatte: »Was die Heliostate betrifft, so hat die weitere Überlegung mir die Überzeugung gegeben, dass, wenn ein solcher Apparat zuverlässige Wirkung tun soll, die verschiedenen Drehungsachsen mit sehr grosser Akkuratesse und Stabilität gearbeitet sein, und dass dabei die verschiedenen Be-
\clearpage\SourceLeaf{164}\HistoricalHead{157}{R}{ZUR ERFINDUNG DES HELIOTROPS.}
\noindent dingungen des Parallelismus und der Rechtwinkligkeit in grösserer Genauigkeit ausgeführt sein müssen, als von dem Künstler allein erwartet werden kann, so dass dazu noch die nötigen Korrektionsschrauben hinzukommen müssen. Dieser Überlegung zufolge hat die Konstruktion des Instrumentes die Einrichtung erhalten, die beiliegende [nicht mehr vorhandene] Zeichnung zeigt . . . . und Herr \textsc{Rumpf} hatte, noch ehe ich von Ihnen wusste, dass Sie zur Ausführung erbötig sein wollten, ein soches Instrument angefangen, welches jetzt beinahe vollendet ist. Ich zweifle jedoch keineswegs, dass Ihr Nachdenken noch mancherlei Verbesserungen an die Hand geben würde. --- Inzwischen bin ich in diesen Tagen noch auf eine ganz andere Idee gekommen, die bei weitem einfacher ist, so dass ich es für besser halten möchte, künftig die Heliostate nur nach dieser Idee einzurichten, wo die Konstruktion und Berichtigung viel leichter ist, und wo auch nötigenfalls ein grösserer Spiegel und ein stärkeres Fernrohr angewandt werden kann. Diese Idee ist indessen noch nicht ganz in Rücksicht der mechanischen Einrichtung zur Reife gebracht; allein bei Ihnen bedarf es nur eines Winkes, so dass Sie die letztere viel vollkommner werden ausführen können, als ich im Stande wäre.

\noindent\begin{minipage}[t]{.44\textwidth}\hspace*{\parindent}Die Hauptsache ist diese: Zwei Spiegel \(A\), \(B\) sind so mit einer Achse \(CC\) verbunden, dass ihre Flächen mit dieser Achse parallel und unter sich senkrecht sind. Die Pfannen der Achse \(CC\) sind mit dem Fernrohr \(E\) verbunden und alles dies zusammen dreht sich um\end{minipage}\hfill\begin{minipage}[t]{.54\textwidth}\vspace{0pt}\centering
\begin{tikzpicture}[x=0.0085cm,y=-0.0085cm,line width=0.8pt]
\draw (1000,1243) -- (1535,1243) -- (1535,1275) -- (1555,1275) -- (1555,1320) -- (1535,1320) -- (1535,1350) -- (1000,1350);
\draw[densely dotted] (1000,1243) .. controls (984,1260) and (984,1333) .. (1000,1350);
\draw (1000,1243) .. controls (1016,1260) and (1016,1333) .. (1000,1350);
\fill (1565,1298) circle (5);
\draw (1560,1268) -- (1560,1280); \draw (1560,1316) -- (1560,1328);
\draw (870,1228) -- (1105,1228) -- (1105,1243);
\draw (860,1235) .. controls (865,1226) and (880,1226) .. (890,1235);
\draw (1045,1222) -- (1045,1252); \draw (1036,1222) -- (1054,1222);
\draw (1085,1220) -- (1085,1252); \draw (1076,1220) -- (1094,1220); \draw (1076,1252) -- (1094,1252);
\draw[densely dotted,line width=1.2pt] (880,1240) -- (880,1418);
\draw (870,1415) -- (990,1415) -- (990,1358) -- (1012,1358);
\draw (870,1425) -- (1000,1425) -- (1000,1368) -- (1012,1368);
\draw (835,1255) -- (940,1215) -- (940,1300) -- (835,1335) -- cycle;
\draw[dashed] (840,1300) -- (885,1305);
\draw (835,1295) -- (815,1295) -- (815,1375) -- (960,1415) -- (965,1330) -- (885,1305);
\draw (1015,1358) -- (1080,1358) -- (1080,1345) -- (1135,1345) -- (1135,1355);
\draw (1015,1372) -- (1085,1372) -- (1085,1360);
\draw (1045,1362) rectangle (1062,1370);
\draw (1100,1335) -- (1100,1362); \draw (1118,1335) -- (1118,1362);
\draw (1280,1350) -- (1340,1350) -- (1340,1372) -- (1440,1372);
\draw (1280,1360) -- (1330,1360) -- (1330,1380) -- (1440,1380);
\draw (1380,1362) rectangle (1398,1370);
\draw (1295,1338) -- (1295,1362); \draw (1325,1338) -- (1325,1368);
\draw (1010,1365) .. controls (1050,1450) and (1150,1520) .. (1190,1560) -- (1185,1585);
\draw (1440,1365) .. controls (1400,1460) and (1260,1520) .. (1235,1560) -- (1245,1585);
\draw (1040,1385) .. controls (1100,1470) and (1170,1525) .. (1210,1525) .. controls (1260,1525) and (1350,1460) .. (1395,1392);
\draw (1185,1585) -- (1245,1585);
\foreach \x in {1192,1202,1212,1222,1232} {\draw (\x,1580) -- (\x,1590);}
\draw (1205,1352) -- (1205,1475); \draw (1215,1352) -- (1215,1475);
\draw (1160,1422) rectangle (1255,1475);
\node at (880,1192) {\(C\)};
\node at (885,1455) {\(C\)};
\node at (803,1250) {\(A\)};
\node at (783,1355) {\(B\)};
\node at (1258,1280) {\(E\)};
\node at (1095,1392) {\(D\)};
\node at (1455,1392) {\(D\)};
\node at (1280,1440) {\(F\)};
\end{tikzpicture}
\end{minipage}

\noindent die Achse \(DD\), die mit \(CC\) einen rechten Winkel macht, und mit der die optische Achse des Fernrohrs parallel ist. Das System der Spiegel \(A\), \(B\) kann mit Leichtigkeit aus den Pfannen genommen und sicher und genau wieder eingesetzt werden. Die Fortsetzung der Achse \(DD\) geht durch die Mitte des Spiegels \(B\). --- \(F\) ist ein Gegengewicht. Das Ganze steht auf einem Fuss, wodurch das Fernrohr in jede Richtung, die aber nie sehr stark von der horizontalen abweicht, gebracht werden kann.

Der Gebrauch ist folgender: Indem die Spiegel fortgenommen sind, wird das Fernrohr genau nach dem Ort gerichtet, wohin man Sonnenlicht reflek-
\clearpage\SourceLeaf{165}\HistoricalHead{158}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent tieren will, und in dieser Lage sicher befestigt. Dann werden die Spiegel eingesetzt und (durch Drehung um die Achse \(DD\)) die Achse \(CC\) ungefähr in eine Richtung gebracht, die senkrecht zu der Linie nach der Sonne ist. Man erkennt dies beiläufig schon an dem Schatten der Spiegel, indem die Sonne in der Ebene sein muss, die durch die untere Kante des Spiegels \(A\) und durch die obere des Spiegels \(B\) geht.

Hierauf wird das Spiegelsystem um \(CC\) so gedreht, dass das von \(A\) reflektierte Sonnenlicht in die Gesichtslinie des Fernrohrs kommt. (Ungefähr erhält man dies auch schon leicht, indem man nur so lange dreht, bis das Objektiv von dem reflektierten Sonnenlicht am besten erleuchtet ist.) Man hilft nun nach durch Verbindung der Drehung um die Achsen \(CC\) und \(DD\), bis das Zentrum der Sonne (oder eigentlich nur ein Punkt der Sonnenscheibe) \textls[120]{genau} auf der Gesichtslinie ist. Dann ist man sicher, dass der Spiegel \(B\) das Sonnenlicht in der gewünschten Richtung reflektiert.

Es würde mir sehr angenehm sein, wenn Sie dieser Idee weiter nachdenken und auf die bequemste mechanische Anordnung der Teile denken wollten. Mittlerweile hoffe ich, dass ich bald über die Kraft des Sonnenlichts bei der ersten Einrichtung, nach \textsc{Rumpfs} Spezimen, werde Erfahrungen anstellen können, die bei dieser neuen Einrichtung mit Vorteil benutzt werden mögen. --- Sobald das reflektierte Sonnenlicht einmal in der optischen Achse des Fernrohrs ist, werde ich es leicht in derselben erhalten, und ich glaube aus freier Hand, wenigstens ohne feine Schrauben«\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Der Brief ist abgedruckt in dem Aufsatz: \textit{Über J. G. Repsolds Heliotropen} von J. A. \textsc{Repsold}, Zeitschrift für Instrumentenkunde XVII, 1897, S. 1 ff.}\endgroup).

Der hier beschriebene Apparat unterscheidet sich nicht wesentlich von der endgiltigen zweiten Gestalt des Heliotrops (Werke IX, S. 477, Figur 2), bei der ein Spiegel in zwei Teile zerlegt ist, so dass sich die Spiegel durchdringen.

Anfang Juli vollendete \textsc{Rumpf} in der Hauptsache den Heliotrop erster Konstruktion, bei dem allerdings das provisorische Fernrohr und auch der Spiegel sehr schlecht waren, wodurch die Benutzung ausserordentlich erschwert wurde. Doch gelangen einige Versuche und als Hauptmann \textsc{Müller} den Spiegel einmal auf eine helle Wolke richtete, gab dies auf 1800 m Distanz ein überaus schönes Bild, so dass \textsc{Gauss} nicht zweifelte, bei Wahl einer recht glänzenden
\clearpage\SourceLeaf{166}\HistoricalHead{159}{R}{ZUR ERFINDUNG DES HELIOTROPS.}
\noindent Wolke noch auf eine Meile weit mit einem guten Fernrohr das Licht pointieren zu können (G.-O. Nr. 424). Um diese Zeit entschied sich auch \textsc{Gauss} für die Bezeichnung Heliotrop, nachdem er noch am 1. Juli in einem Briefe an \textsc{Olbers} von dem »Heliostat oder Heliotrop oder Sonnenspiegel« gesprochen hatte.

Den Heliotrop zweiter Konstruktion zog \textsc{Gauss} vor, da sein Gebrauch bequemer, die Berichtigung etwas einfacher und die grössere Spiegelfläche in manchen Fällen angenehmer und schliesslich die Herstellungskosten etwas geringer wären (G.-\textsc{Sch}. Nr. 171). Doch ist auch dieser zweite Heliotrop ein ziemlich kompliziertes Instrument, zu dessen Berichtigung 8 Operationen erforderlich sind (Werke IX, S. 472, 479). \textsc{Helmert} hat ausserdem gezeigt (\textsc{Hofmann}, Bericht S. 165), dass Abweichungen von der geforderten Rechtwinkligkeit der Spiegelachse gegen die Visierlinie des Fernrohrs und der gegenseitigen normalen Lage der Ebenen der beiden Spiegel als Fehler erster Ordnung auftreten.

Merkwürdig erscheint es, dass \textsc{Gauss} diejenige Form der Heliotrope kaum beachtet hat, die als Erfindung des Ingenieur-Geographen \textsc{Bertram} bezeichnet wird (vergl. C. \textsc{Hoffmann} und G. \textsc{Salzenberg}, \textit{Trigonometrisches Nivellement der Oder.} Berlin 1841, S. 11), und durch \textsc{Bessels} \textit{Gradmessung in Ostpreussen} (1838) und durch \textsc{Baeyers} \textit{Küstenvermessung} (1849) in die geodätische Praxis eingeführt, tatsächlich die \textsc{Gauss}schen Konstruktionen verdrängt hat.

Ob \textsc{Bertram} selbständig zu seiner Heliotropform gekommen ist, mag dahingestellt bleiben, jedenfalls hat \textsc{Repsold}, alsbald nach der Aufforderung von \textsc{Gauss}, über Verbesserungen des Heliotrops nachzudenken, dieselbe einfache Konstruktion mit dem Blicke des praktischen Mechanikers gefunden, wie die in Kopenhagen bei der dänischen Gradmessung aufbewahrten \textsc{Repsold}schen Apparate zeigen. \textsc{Schumacher} erwähnt am 16. November 1821 kurz, dass er bei der Alignierung und Verbindung seiner Basis kleine Heliotrope mit dem grössten Vorteil gebraucht habe (G.-\textsc{Sch}. Nr. 131). \textsc{Gauss} selbst äussert sich über sie gegenüber \textsc{Olbers} und fügt eine Zeichnung bei, so dass er sie vielleicht auch gesehen hat. Er schreibt (G.-O. Nr. 434): »\textsc{Schumacher} hat beim Alignieren seiner Basis eine ganz rohe Art von Heliotrop angewandt. Auf einem etwa 2\,\(^{1}\!/_{2}\) Fuss langen Brett steht ein Spiegelgestell, welches den Spiegel in jede Lage zu bringen erlaubt. Das Bild des Spiegels wird auf
\clearpage\SourceLeaf{167}\HistoricalHead{160}{L}{A. GALLE, ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.}
\noindent einem zweiten senkrechten kleinen Brett aufgefangen, so dass das Zentrum von jenem mit dem Zentrum eines Loches zusammenfällt, welches mit dem (ruhenden) Zentrum des Spiegels zuvor in die Richtung gebracht ist, wohin man das Licht zu reflektieren wünscht. Eine sichere und ununterbrochene Lichtlenkung ist zwar auf diese Art nicht wohl zu erhalten, doch zeigt \textsc{Schumachers} Erfahrung, dass sie doch nicht unbrauchbar ist, und ich werde daher eine ähnliche, etwas abgeänderte Einrichtung für einen grossen Spiegel von wenigstens 1 oder 2 Quadratfuss Fläche machen lassen, welcher für das Rekognoszieren oder für das erste tägliche Einstellen von vielem Nutzen sein wird«.

Ob eine spätere Bemerkung (G.-O. Nr. 439) am 22. Januar 1822 sich auf die hier angedeutete Absicht bezieht, ist nicht sicher: »Der Apparat zu meinem grossen Heliotrop wird bald fertig sein, und ich bin sehr neugierig auf die ersten Versuche damit. Der Spiegel hat 145 Quadratzoll Par. Fläche, also 58 mal so viel wie der älteste oder 23 mal so viel wie der zweite. Die Berichtigungen werden sehr einfach sein.«

Auf die einfache \textsc{Repsold}sche Konstruktion bezieht sich wohl auch eine Notiz von \textsc{Schubach}. Hierüber schreibt \textsc{Gauss} an \textsc{Schumacher} (G.-\textsc{Sch}. Nr. 159): »Für Sie ist die Bemerkung überflüssig, dass die von Hrn. \textsc{Schubach} im Astronom. Jahrbuch von 1825 gegebene Nachricht über die Einrichtung der Heliotrope ganz auf einem Irrtum beruht und mit \textls[120]{meinem} Heliotrop gar nichts gemein hat«.

Dass \textsc{Repsold} sich über die Vorteile seiner Heliotrope den \textsc{Gauss}schen gegenüber klar war, zeigt die Antwort, die er 1825 dem General \textsc{Baeyer} gab, als dieser darüber klagte, dass die Spiegel der \textsc{Gauss}schen Heliotrope sich bei jedem Transporte derangierten und dass die mit dem Heliotropieren beauftragten Leute sie nicht zu korrigieren verstünden: »Mein Gott! nehmen Sie doch ein Brettchen und stellen an dem einen Ende einen Spiegel auf, der um eine vertikale und eine horizontale Achse drehbar ist, so dass er in eine jede Ebene gebracht werden kann. In der Mitte des Spiegels machen Sie ein kleines Loch und stellen am andern Ende des Brettchens ein Fadenkreuz auf. Richten Sie nun durch das Loch im Spiegel das Fadenkreuz auf ein Objekt und drehen den Spiegel so, dass der Schatten von dem Loch im Spiegel auf das Fadenkreuz fällt, so hat das Objekt Licht«. (Die Mitteilungen von \textsc{Repsold} sind dem S. 158 genannten Aufsatz von J. A. \textsc{Repsold} entnommen.)
\clearpage\SourceLeaf{168}\HistoricalHead{161}{R}{ZUR ERFINDUNG DES HELIOTROPS.}
Jedenfalls hätte \textsc{Repsold} eine ähnliche Äusserung \textsc{Gauss} gegenüber nicht zu tun gewagt und die Zurückhaltung von \textsc{Gauss}' Freunden und Bekannten in Bezug auf schriftliche Mitteilungen über die Verwendung der einfachen Heliotrope ist unverkennbar.

Die \textsc{Gauss}sche Erfindung hat, obwohl sie gegenwärtig nicht mehr in ihrer ursprünglichen Form verwendet wird, der Geodäsie einen unvergänglichen Nutzen gebracht. Die in wissenschaftlicher, aber auch in mechanischer Hinsicht bis ins Einzelne durchdachten Instrumente sind ein bleibendes Denkmal der schöpferischen Kraft und der Geistesschärfe ihres Urhebers. Wollte man die Erfindung des Heliotrops bei Seite lassen, so wäre es nicht möglich, ein vollständiges Bild von der vielseitigen Begabung von \textsc{Gauss} zu gewinnen.

\vspace{18\baselineskip}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{170}\NoSourceHead\HistoricalFoot{}{21\(^{*}\)}
\begin{center}{\Large\textbf{Inhaltsverzeichnis.}}\end{center}

\noindent\hspace*{2em}Einleitung\dotfill\makebox[2.6em][c]{Seite}\makebox[1.6em][r]{3}\par
\noindent\textit{I. Abschnitt.\quad Die Methode der kleinsten Quadrate}\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{4}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{1.}\ Entstehungszeit\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{4}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{2.}\ Grundgedanke\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{5}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{3.}\ Zweite Begründung\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{12}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{4.}\ Dritte Begründung\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{13}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{5.}\ Ausbreitung\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{15}\par
\noindent\textit{II. Abschnitt.\quad Die Anfänge geodätischer Tätigkeit seit 1796}\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{15}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{6.}\ Eine Aufgabe der praktischen Geometrie\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{15}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{7.}\ Geodätische Notiz\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{16}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{8.}\ Arbeiten für \textsc{Lecoq}\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{16}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{9.}\ Erste Beobachtungen und praktische Betätigungen\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{18}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{10.}\ Aussicht auf die Göttinger Sternwarte\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{20}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{11.}\ Winkelmessungen bei Braunschweig\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{22}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{12.}\ Beobachtungen von Pulverblitzen.\quad Seeberger Basis\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{22}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{13.}\ Berührung mit \textsc{Epailly}\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{27}\par
\noindent\textit{III. Abschnitt.\quad Das erste Jahrzehnt in Göttingen; 1807---1816}\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{28}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{14.}\ Azimut von Clausberg, Polhöhe von Freytagswerder\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{28}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{15.}\ \textsc{Schumacher}.\quad Aufforderung zur Teilnahme an der Gradmessung\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{31}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{16.}\ Antwort von \textsc{Gauss}\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{33}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{17.}\ Unregelmässigkeit des französischen Meridians\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{34}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{18.}\ Unregelmässigkeit der Erdgestalt\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{36}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{19.}\ Erddimensionen\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{37}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{20.}\ Preisaufgabe\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{40}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{21.}\ Die Entstehungszeit der Projektionsmethode\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{41}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{22.}\ Besuch in Seeberg.\quad Briefwechsel mit Lindenau\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{43}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{23.}\ Abbildungsaufgabe\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{53}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{24.}\ Verschiedene Abbildungsarten\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{54}\par
\noindent\textit{IV. Abschnitt.\quad 1816---1820.\quad Beginn der Dänischen Gradmessung}\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{57}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{25.}\ Vorbesprechung wegen der Gradmessung\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{57}\par
\noindent\hangindent=4.1em\hangafter=1\hspace*{2em}\makebox[1.6em][r]{26.}\ Teilnahme an der Messung des Verbindungsdreiecks, an den Sektorbeobachtungen und der Basismessung\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{59}
\clearpage\SourceLeaf{171}\HistoricalHead{164}{L}{INHALTSVERZEICHNIS.}
\noindent\adjustbox{max totalheight=.97\textheight}{\begin{tabular}{@{}p{0.80\textwidth}@{\ }c@{\ \ }r@{}}
\textit{V. Abschnitt.\quad Vorbereitung für die hannoversche Gradmessung} \dotfill & Seite & 64\\
\hspace*{2.2em}27. Meridianzeichen \dotfill & --- & 64\\
\hspace*{2.2em}28. Auswahl der Dreieckspunkte \dotfill & --- & 64\\
\hspace*{2.2em}29. Instrumente \dotfill & --- & 65\\
\hspace*{2.2em}30. Gehilfen \dotfill & --- & 66\\[3pt]
\textit{VI. Abschnitt.\quad Die Erkundung der Dreieckspunkte (1821) und die Erfindung des Heliotrops} \dotfill & --- & 67\\
\hspace*{2.2em}31. Errichtung von Signalen \dotfill & --- & 67\\
\hspace*{2.2em}32. Heliotrop \dotfill & --- & 69\\[3pt]
\textit{VII. Abschnitt.\quad Die eigentlichen Winkelmessungen (1821---1823)} \dotfill & --- & 73\\
\hspace*{2.2em}33. (1821) Sternwarte, Meridianzeichen, Hohehagen, Hils, Brocken \dotfill & --- & 73\\
\hspace*{2.2em}34. (1822) Anwendung der Wahrscheinlichkeitsrechnung \dotfill & --- & 75\\
\hspace*{2.2em}35. Lüneburger Heide \dotfill & --- & 75\\
\hspace*{2.2em}36. Preisaufgabe, Theoria combinationis, Pars II \dotfill & --- & 81\\
\hspace*{2.2em}37. (1823) Pläne für Erweiterung der Gradmessung \dotfill & --- & 82\\
\hspace*{2.2em}38. Timpenberg,\,\allowbreak Niendorf,\,\allowbreak Lüneburg,\,\allowbreak Hamburg,\,\allowbreak Altona,\,\allowbreak Hannover,\,\allowbreak Göttingen,\,\allowbreak Brocken,\,\allowbreak Hohehagen & --- & 84\\
\hspace*{2.2em}39. Endpunkt der Gradmessung \dotfill & --- & 85\\
\hspace*{2.2em}40. Relative Lotabweichung von Altona gegen Göttingen \dotfill & --- & 88\\
\hspace*{2.2em}41. Beschäftigung mit \textsc{Krayenhoff}s und anderen Triangulationen \dotfill & --- & 90\\[3pt]
\textit{VIII. Abschnitt.\quad Ausdehnung der Gradmessung nach Westen} \dotfill & --- & 92\\
\hspace*{2.2em}42. (1824) Falkenberg, Elmhorst, Bullerberg, Bottel, Brüttendorf, Bremen, Garlste, Brillit, & & \\
\hspace*{4.2em}Zeven, Steinberg, Bottel, Litberg, Wilsede \dotfill & --- & 92\\[3pt]
\textit{IX. Abschnitt.\quad Zenitdistanzmessungen} \dotfill & --- & 102\\
\hspace*{2.2em}43. Gegenseitige Zenitdistanzen \dotfill & --- & 102\\
\hspace*{2.2em}44. Rückkehr nach Göttingen \dotfill & --- & 104\\[3pt]
\textit{X. Abschnitt.\quad Beendigung der Gradmessung} \dotfill & --- & 106\\
\hspace*{2.2em}45. (1825) Brüttendorf, Zeven, Bremen, Garlste, Bremerlehe, Varel, Landwarden, Jever, Brillit, & & \\
\hspace*{4.2em}Zeven \dotfill & --- & 106\\
\hspace*{2.2em}46. Erholungsreise nach Süddeutschland \dotfill & --- & 111\\[3pt]
\textit{XI. Abschnitt.\quad Flächentheorie} \dotfill & --- & 112\\
\hspace*{2.2em}47. Angestrengte theoretische Arbeiten \dotfill & --- & 112\\
\hspace*{2.2em}48. Ausgleichung, \textsc{Krayenhoff}sche Triangulation, Theoria combinationis Pars III \dotfill & --- & 114\\[3pt]
\textit{XII. Abschnitt.\quad Vorbereitung zu den Sektorbeobachtungen} \dotfill & --- & 115\\
\hspace*{2.2em}49. Bestimmung der Instrumentalfehler \dotfill & --- & 115\\
\hspace*{2.2em}50. Zwei Veröffentlichungen.\quad Katalog der Koordinaten \dotfill & --- & 118\\[3pt]
\textit{XIII. Abschnitt.\quad Bestimmung des Breitenunterschiedes} \dotfill & --- & 119\\
\hspace*{2.2em}51. Die Beobachtungen am Sektor \dotfill & --- & 119\\[3pt]
\textit{XIV. Abschnitt.\quad Die Erdgestalt} \dotfill & --- & 123\\
\hspace*{2.2em}52. Definition der Erdfigur, \textsc{Laplace}sche Gleichung \dotfill & --- & 123\\[3pt]
\textit{XV. Abschnitt.\quad Die Zeit der hannoverschen Landesvermessung} \dotfill & --- & 127\\
\hspace*{2.2em}53. Plan \dotfill & --- & 127\\
\hspace*{2.2em}54. Beobachter.\quad Instrumente \dotfill & --- & 131\\
\hspace*{2.2em}55. Fortsetzung der hannoverschen Landesvermessung \dotfill & --- & 135\\
\hspace*{2.2em}56. \textsc{Gauss}sche Koordinaten-Rechnung \dotfill & --- & 136\\
\end{tabular}}
\clearpage\SourceLeaf{172}\HistoricalHead{165}{R}{INHALTSVERZEICHNIS.}
\noindent\hspace*{2.5em}57.\ Verbesserung der Erddimensionen\dotfill Seite\ \ 136\par
\noindent\hspace*{2.5em}58.\ Vermessung von Braunschweig\dotfill ---\ \ \ 136\par
\noindent\hspace*{2.5em}59.\ Bearbeitung der Landesvermessung\dotfill ---\ \ \ 137\par
\smallskip
\noindent\textit{XVI. Abschnitt. Längenbestimmung zwischen Göttingen und Mannheim}\dotfill ---\ \ \ 138\par
\noindent\hspace*{2.5em}60.\ Beobachtung der Pulverblitze und Heliotropsignale. Beendigung der Landesvermessung\hfill ---\ \ \ 138\par
\smallskip
\noindent\textit{XVII. Abschnitt. Untersuchungen über Gegenstände der höheren Geodäsie}\dotfill ---\ \ \ 141\par
\noindent\hspace*{2.5em}61.\ Erste Abhandlung\dotfill ---\ \ \ 141\par
\noindent\hspace*{2.5em}62.\ Zweite Abhandlung\dotfill ---\ \ \ 142\par
\noindent\hspace*{2.5em}63.\ Änderung der Polhöhe mit der Höhe\dotfill ---\ \ \ 143\par
\noindent\hspace*{2.5em}64.\ Zusammenfassung\dotfill ---\ \ \ 146\par
\smallskip
\noindent\textit{Anhang. Zur Erfindung des Heliotrops}\dotfill ---\ \ \ 150\par

\bigskip
\begin{center}\rule{8em}{0.4pt}\end{center}

\vspace{3\baselineskip}
\begin{center}{\Large\bfseries Berichtigungen.}\end{center}
\begin{center}
\begin{tabular}{@{}l r l l l l l l@{}}
Seite & 9, & \multicolumn{2}{l}{Norm} & lies & XI\,2 & statt & X\,2.\\
» & 54, & Zeile & 3 v.\,u. & » & 24 & » & 23.\\
» & 68, & » & 18 & » & einer & » & falls.\\
» & 68, & » & 19 & » & falls & » & einer.\\
» & 72, & » & 15 & » & die & » & dic.\\
\end{tabular}
\end{center}

\vspace{5\baselineskip}
\begin{center}\rule{10em}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{174}\NoSourceHead
\begin{center}
\includegraphics[width=.42\textwidth]{orig_XI2_s0174_gauss_medaille.png}
\end{center}

\bigskip
\begin{center}{\LARGE GAUSS-MEDAILLE.}\end{center}

Die Göttinger Gesellschaft der Wissenschaften besitzt von der Bronzemedaille, die sie 1877 anlässlich der 100-jährigen Wiederkehr von \textsc{Gauss}' Geburtstag hat prägen lassen, noch 12 Stück (Dm. 7 cm). Sie möchte diese allerletzten Exemplare nicht im Handel verschwinden sehen, sondern sie am liebsten in den Händen solcher wissen, die ein inneres und wissenschaftliches Verhältnis zu unserm grossen Mathematiker haben. Sie gibt daher die Gelegenheit hier an dieser Stelle bekannt und bittet diejenigen, die gegen Einsendung von 25 Rentenmark ein Exemplar zu erhalten wünschen, sich baldigst an den Unterzeichneten zu wenden.

\medskip
\textls[120]{Göttingen}, im September 1924.

\medskip
\begin{flushright}Der vorsitzende Sekretär:\hspace*{2em}\\
H. \textls[120]{Thiersch}.\hspace*{5em}\end{flushright}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{175}\NoSourceHead
\begin{center}
{\Large\bfseries C. F. GAUSS WERKE}\\[.6ex]
HERAUSGEGEBEN VON DER KGL. GESELLSCHAFT DER WISSENSCHAFTEN\\
ZU GÖTTINGEN.\\[.6ex]
{\small IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN.}\\[.4ex]
\rule[.5ex]{6em}{.4pt}\\[1ex]
{\large A.\enspace AUSGABE AUF DRUCKPAPIER.}
\end{center}
{\small\noindent\begin{tabular}{@{}l@{\ }r@{\quad}p{0.78\textwidth}@{}}
Band & I & DISQUISITIONES ARITHMETICAE\quad Zweiter Abdruck.\enspace 1870.\\
 & II & HÖHERE ARITHMETIK.\enspace Zweiter Abdruck.\enspace 1876.\\
 & & NACHTRAG zum ersten Abdruck des zweiten Bandes.\enspace 1876.\\
 & III. & ANALYSIS.\enspace Zweiter Abdruck\enspace 1876.\\
 & IV & WAHRSCHEINLICHKEITSRECHNUNG UND GEOMETRIE.\enspace Zweiter Abdruck.\enspace 1880.\\
 & V & MATHEMATISCHE PHYSIK\quad Zweiter Abdruck.\enspace 1877.\\
 & VI & ASTRONOMISCHE ABHANDLUNGEN UND AUFSÄTZE.\enspace 1874.\\
 & VII & THEORIA MOTUS UND THEORETISCH-ASTRONOMISCHER NACHLASS.\enspace (Parabolische Bewegung, \SourceUncertain{Störungen}{Storungen} der Ceres und der Pallas, Theorie des Mondes.)\enspace 1906.\\
 & VIII & ARITHMETIK, ANALYSIS, WAHRSCHEINLICHKEITSRECHNUNG, GEOMETRIE. (Nachträge zu Band I---IV.)\enspace 1900.\\
 & IX. & \SourceUncertain{GEODASIE}{GEODÄSIE}\enspace (Fortsetzung von Band IV.)\enspace 1903.\\
 & X & Abteilung 1\quad NACHLASS UND BRIEFWECHSEL ZUR REINEN MATHEMATIK. Nachträge zu Bd. I---IV und VIII.\enspace TAGEBUCH.\enspace 1917.\\
 & X & Abteilung 2\enspace ABHANDLUNGEN \SourceUncertain{UBER}{ÜBER} GAUSS' WISSENSCHAFTLICHE TÄTIGKEIT AUF DEN GEBIETEN DER REINEN MATHEMATIK.\enspace 1. und 5. Abhandlung.\enspace 1922.\\
 & X. & Abteilung 2, 4. Abhandlung.\enspace 1923.\\
 & XI & Abteilung 1.\enspace NACHLASS UND BRIEFWECHSEL ZUR PHYSIK, ASTRONOMIE UND CHRONOLOGIE (Nachträge zu Bd. V---VII).\enspace VARIA\quad Unter der Presse.\\
 & XI. & Abteilung 2\enspace ABHANDLUNGEN \SourceUncertain{UBER}{ÜBER} GAUSS' WISSENSCHAFTLICHE TÄTIGKEIT AUF DEN GEBIETEN DER ANGEWANDTEN MATHEMATIK (Geodäsie, Physik, \SourceUncertain{Astronomie).}{Astronomie .}\enspace 1. Abhandlung\enspace 1924.\enspace 2. Abhandlung u. f. in Vorbereitung.\\
 & & {\leftskip=1.5em\relax\noindent Die Bände X\,2 und XI\,2 bestehen aus einzelnen Abhandlungen (Essays), die besonders paginiert sind und in der Reihenfolge ihrer Fertigstellung auch gesondert ausgegeben werden.\enspace Mit der letzten Abhandlung eines jeden Bandes wird Titelblatt und Inhaltsverzeichnis geliefert.\par}\\
 & XII & BIOGRAPHISCHES NEBST EINEM GENERALREGISTER.\enspace In Vorbereitung.\\
\end{tabular}}
\begin{center}
{\large B.\enspace AUSGABE AUF SCHREIBPAPIER.}\\[.6ex]
{\small Band I---VI (nur vollständig abzugeben).}\\[1ex]
\rule[.5ex]{6em}{.4pt}
\end{center}
Berichte über den Stand der Herausgabe von \textsc{Gauss}' Werken werden, von 1898 beginnend, regelmäßig in den Nachrichten der Kgl. Gesellschaft der Wissenschaften zu- Göttingen (geschäftliche Mitteilungen) veröffentlicht.

\noindent\rule{\textwidth}{.4pt}\\[-.8ex]
\rule{\textwidth}{.4pt}
\begin{center}
{\small GÖTTINGEN, \textsc{gedruckt in der dieterichschen univ.-buchdruckerei (w. fr. kaestner).}}
\end{center}
\clearpage\endgroup


\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{Clemens Schaefer}\par\else\input{parts/title_II_176.tex}\fi
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{396}\NoSourceHead
\begin{center}
\vspace*{3\baselineskip}
{\fontsize{30}{36}\selectfont\bfseries CARL FRIEDRICH GAUSS}\par
\vspace{2\baselineskip}
{\fontsize{40}{48}\selectfont\bfseries WERKE}\par
\vspace{4\baselineskip}
{\Large\bfseries ELFTEN BANDES ZWEITE ABTEILUNG}\par
\medskip
{\large ABHANDLUNG 3}\par
\vspace{3\baselineskip}
{\small\bfseries HERAUSGEGEBEN}\par
\vspace{1.5\baselineskip}
{\scriptsize\bfseries VON DER}\par
\vspace{1.5\baselineskip}
{\LARGE\bfseries GESELLSCHAFT DER WISSENSCHAFTEN}\par
\vspace{1.5\baselineskip}
{\scriptsize\bfseries ZU}\par
\vspace{1.5\baselineskip}
{\LARGE\bfseries\textls[400]{GÖTTINGEN}}\par
\vspace{5\baselineskip}
{\large IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN}\par
\medskip
{\large 1929}\par
\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS VON MARTIN BRENDEL}{orig-div-398-0}\hypertarget{orig-div-398-0}{}\zlabel{orig-div-398-0}\SourceLeaf{398}\NoSourceHead\HistoricalFoot{XI2 Abh.\ 3.}{1}
\begin{center}
{\LARGE\bfseries ÜBER DIE\par ASTRONOMISCHEN ARBEITEN VON GAUSS\par}
\vspace{6\baselineskip}
{\small VON\par}
\vspace{6\baselineskip}
{\large MARTIN BRENDEL\par}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{400}\NoSourceHead\HistoricalFoot{}{1*}
\begingroup\makeatletter\GaussNewcommand\@makefntext[1]{\noindent\hspace*{2.4em}\@thefnmark)\ #1}\makeatother\setcounter{footnote}{0}
\vspace*{6\baselineskip}
\begin{center}{\large\textbf{Erster Abschnitt.}}\\[.6ex]{\large\textbf{Praktische und sphärische Astronomie.}}\end{center}
\begin{center}\large\textls[200]{Einleitung.}\end{center}

Aus den Gebieten der praktischen und der sphärischen Astronomie hat \textsc{Gauss} keine so umfassenden Werke veröffentlicht wie auf anderen Gebieten. Er hat ausser den beiden im Jahre 1808 erschienenen Abhandlungen »\textit{Methodus peculiaris elevationem poli determinandi}«\footnote{Werke VI, S. 37---49.}) und »\textit{Über eine Aufgabe der sphärischen Astronomie}«\footnote{Ebendort, S. 129---140.}) eine Reihe von Hilfstafeln herausgegeben, nämlich »\textit{Allgemeine Tafeln für Aberration und Nutation}« (1808)\footnote{Ebendort, S. 123---128.}), \textit{Tafeln für die Mittags-Verbesserung}« (1811)\footnote{Ebendort, S. 166---171.}), »\textit{Tafel für die Sonnen-Coordinaten}« (1812)\footnote{Ebendort, S. 172---180.}), \textit{Refractionstafeln} (1822)\footnote{Ebendort, S. 185---190.}). Hierzu gesellen sich viele kleinere Aufsätze und Mitteilungen, sowie Beobachtungen und Berechnungen von Planeten, Kometen, Sternbedeckungen u. a. m.

Fertig durchgeführte Untersuchungen mit seinen Fundamentalinstrumenten, im besonderen dem \textsc{Reichenbach}schen Borda-Kreise, dem \textsc{Repsold}schen Meridiankreise, dem \textsc{Reichenbach}schen Passageninstrument und dem \textsc{Reichenbach}schen Meridiankreise, wie er sie anfangs geplant hatte, besitzen wir nicht, wohl aber sehr eingehende Beschreibungen dieser Instrumente und Berichte über die bei ihnen angewandten Beobachtungsmethoden\footnote{Vergl. insbesondere Werke VI, S. 404 (\textsc{Borda}ischer Kreis), S. 410 (\textsc{Repsold}scher Meridiankreis), S. 422 f. (\textsc{Reichenbach}sches Passageninstrument), S. 429 f. (\textsc{Reichenbach}scher Meridiankreis), S. 472 (Nadirbeobachtungen).}). Dass die Unter-
\clearpage\endgroup
\clearpage\SourceLeaf{401}\HistoricalHead{4}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN \SourceUncertain{ABBEITEN}{ARBEITEN} VON GAUSS.}
\noindent suchungen nicht zum Abschluss gelangten, erklärt sich aus der vielseitigen und häufig zersplitterten Tätigkeit nach Übernahme der Leitung der Göttinger Sternwarte, über die \textsc{Gauss} selbst so häufig klagte und die so viele seiner wissenschaftlichen Pläne nicht zur Durchführung gelangen liess.

Man wird den Wert der \textsc{Gauss}schen Arbeiten besonders auf diesen Gebieten nach dem bekannten von ihm selbst aufgestellten Grundsatz »Pauca sed matura« nicht nach der absoluten Anzahl der veröffentlichten Beobachtungen einschätzen. Wie überall, so sehen wir auch hier den Schöpfer neuer Methoden, ebenso wie den tiefeindringenden Kritiker, der allem die grösstmögliche Schärfe und Vollendung zu geben bestrebt ist.

Die Anzahl der tatsächlich von \textsc{Gauss} angestellten Beobachtungen ist keineswegs gering; sie dienten aber in erster Linie den genannten Zwecken, neue Methoden zu schaffen und grösste Schärfe zu erreichen, und sind zum weitaus grössten Teile nicht zur Veröffentlichung gelangt. Er traf hier mit \textsc{Bessel} zusammen. In jener Zeit, wo sich das Bedürfnis nach Fundamentalbeobachtungen zur genaueren Bestimmung der Konstanten der Präzession, Nutation, Aberration und anderer Grössen stark fühlbar machte, setzte man grosse Hoffnungen auf die gleichzeitigen Arbeiten von \textsc{Gauss} und \textsc{Bessel}. Der letztere hatte in seiner Bearbeitung der \textsc{Bradley}schen Beobachtungen zuerst gezeigt, wie die astronomische Beobachtungskunst verfeinert und vervollkommnet werden könne, und man sah besonders im Zusammentreffen beider Gelehrten eine neue Zeit für die beobachtende Astronomie herannahen. Indessen blieb es doch \textsc{Bessel} fast allein vorbehalten, die Grundlagen für eine auf höherer Stufe stehende Beobachtungskunst zu schaffen. \textsc{Gauss}' Teilnahme daran wurde kurz nach ihrem Beginn durch die Übernahme anderer grosser Arbeiten fast plötzlich abgebrochen und seine nicht unbeträchtlichen bis dahin geleisteten Beiträge gelangten nicht zur Weiterführung und noch weniger zur Veröffentlichung. Ein Teil dieser von \textsc{Gauss} angestellten Beobachtungen ist aus dem Nachlass im Band XI, 1 der Werke abgedruckt. Andererseits liegt der Schwerpunkt von \textsc{Gauss}' praktischer und Beobachtungstätigkeit nicht auf astronomischem, sondern auf verwandten Gebieten; man braucht nur an seine dioptrischen Untersuchungen, an die Erfindung des Heliotrops, an seine ausgedehnten geodätischen Messungen und seine magnetischen Untersuchungen und Beobachtungen zu denken. Es darf nicht verwundern, dass praktische Beschäftigungen dieser Art, durch
\clearpage\SourceLeaf{402}\HistoricalHead{5}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. EINLEITUNG.}
\noindent die der Wissenschaft neue Wege eröffnet wurden, mehr Anziehungskraft auf ihn ausübten als das Sammeln langer Beobachtungsreihen; auch blieb bei der gewaltigen Fruchtbarkeit an neuen Gedanken für dieses Sammeln keine Gelegenheit übrig. Dass \textsc{Gauss} an sich vor langen mühsamen praktischen Arbeiten nicht zurückschreckte, wird schon dadurch bewiesen, dass er einen fast zu grossen Teil seiner Zeit auf die Ausgleichungen zur Hannoverschen Landesvermessung, auf die Prüfung der Hannoverschen Normalmasse und -gewichte und andere ähnliche Aufgaben verwandte.

Man wird nach dem Grunde fragen, warum \textsc{Gauss}, dessen Hauptneigung doch zunächst den tiefsten Problemen der reinen Mathematik galt, schliesslich in seiner öffentlichen Stellung Astronom geworden ist. Die Antwort wird in Anbetracht der äusseren Umstände nicht eben schwer fallen. Er war mittellos und musste an die Zukunft denken. Dem reinen Mathematiker stand nur der Beruf eines Lehrers entweder an der Schule oder an der Universität offen, und es ist sehr bekannt, dass \textsc{Gauss} von Jugend auf bis in sein hohes Alter einen Widerwillen gegen das Unterrichten empfand, den er nicht überwinden konnte, und den zu verbergen er sich niemals Mühe gegeben hat. Als er die Universität Göttingen im Herbst 1795 bezog, soll er noch unschlüssig gewesen sein, ob er Philologie oder Mathematik studieren solle. Wenn er auch als Schüler schon eine hohe Begabung beim Studium der alten Sprachen zeigte und sich sein ganzes Leben lang gern mit den lebenden Sprachen beschäftigte, so darf man doch wohl annehmen, dass der Gedanke, Philologie zu studieren, nur mit Rücksicht auf seine spätere Versorgung von ihm gefasst worden war. Sicher dachte er daran, sich eine auskömmliche Lebensstellung zu verschaffen, in der er auch seine mathematischen Untersuchungen entsprechend seinen Neigungen ausführen konnte. Nun führte ihn die Mathematik an sich zu den angewandten Gebieten, im besonderen zur Astronomie, und es mag damals die Aussicht auf ein Vorwärtskommen als Astronom, ohne gleichzeitig unterrichten zu müssen, nicht ungünstig gewesen sein.

In dem Briefwechsel mit v. \textsc{Zach}\textsuperscript{1})\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{\textsc{Franz Xaver Freiherr} v. \textsc{Zach}, der bekannte und einflussreiche Direktor der Seeberger Sternwarte, Herausgeber der Allgemeinen Geographischen Ephemeriden, der Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde und der Correspondance astronomique. --- Von dem Briefwechsel sind nur die Briefe von \textsc{Zach} an \textsc{Gauss} im \textsc{Gauss}archiv erhalten.}\endgroup{} aus \textsc{Gauss}' Braunschweiger Zeit\textsuperscript{2})\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Siehe weiter unten, im besonderen S. 15.}\endgroup{} 1799
\clearpage\SourceLeaf{403}\HistoricalHead{6}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent bis 1804 und in gleichzeitigen Briefen an \textsc{Olbers} spiegeln sich die Überlegungen und Gedanken über die Ergreifung der astronomischen Laufbahn deutlich wieder, bis durch \textsc{Gauss}' Berufung nach Göttingen 1807 die Entscheidung fiel. Dass er so die Leitung einer Sternwarte übernahm, bei der er doch nicht ganz frei davon war, unterrichten zu müssen, brachten die Umstände mit sich.

Es waren, besonders in \textsc{Gauss}' späterem Alter, freilich nicht die Unterrichtspflichten allein, die ihm die Musse zum wissenschaftlichen Arbeiten raubten, obwohl er sich über diese Pflichten ständig beklagte. Vielmehr wurde seine Zeit eben durch die oben erwähnten anderen Beschäftigungen in Anspruch genommen, die freilich wegen ihrer wissenschaftlichen Eigenart für ihn anziehender waren als das Abhalten elementarer Vorlesungen. Durch die Briefwechsel mit \textsc{Olbers}, \textsc{Bessel} und \textsc{Schumacher} ziehen sich häufige Klagen über die Art seiner Beschäftigung und über die Last der ihm auferlegten Geschäfte.

Die mehrfach an ihn herangetretenen Anerbietungen, im besonderen aus Petersburg 1802---1804, aus Hamburg 1821 und aus Berlin 1822---1825, betrachtete er wohl immer aus dem Gesichtspunkt, möglichste Freiheit für wissenschaftliche Arbeiten zu erlangen. Noch in späterer Zeit\footnote{Brief an \textsc{Olbers} vom 14. Mai 1839.} klagt der 62jährige über die Beschränkung seiner Zeit, die ihn fast garnicht an wissenschaftliche Arbeiten denken lässt. Es finden sich auch Andeutungen\footnote{Brief an \textsc{Olbers} vom 16. Januar 1838.}, dass er, allerdings wohl hauptsächlich durch die Amtsentsetzung der Göttinger sieben Professoren und den bevorstehenden Fortgang \textsc{Wilhelm Webers} veranlasst, mit dem Gedanken umging, »für den letzten Teil seines Lebens eine \textls[120]{unabhängige} Stellung zu suchen und zu dem Zweck seinen Aufenthalt in einem Lande zu nehmen, wo man dieselbe mit mässigen Vermögensmitteln behaupten kann.« Zeitungsnotizen hatten berichtet, dass \textsc{Gauss} beabsichtige, nach Paris überzusiedeln; indessen war das Gerücht nur daraus entstanden, dass er einen vorübergehenden Aufenthalt dort plante\footnote{Vergl. den Brief von \textsc{Olbers} an \textsc{Gauss} vom 8. Januar 1838 und den vorerwähnten, sowie den an \textsc{Olbers} vom 4. März 1838.}.

Im Rahmen dieses Aufsatzes ergeben sich mehrere Perioden von \textsc{Gauss}'
\clearpage\SourceLeaf{404}\HistoricalHead{7}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad 1. PERIODE, BRAUNSCHWEIG.}
\noindent praktisch-astronomischer Tätigkeit, die sich freilich nicht immer scharf von einander scheiden lassen.

1. Braunschweiger Periode bis zur Übersiedelung nach Göttingen (1807); einzelne Beobachtungen von Planeten, Kometen u. a.

2. Göttinger Periode bis zum Eintreffen des \textsc{Reichenbach}schen \textsc{Borda}kreises (1813); Beobachtungen am Mauerquadranten und Kreismikrometerbeobachtungen auf der alten Sternwarte.

3. Beobachtungen mit dem \textsc{Borda}kreise bis zur Fertigstellung der neuen Sternwarte (1813---1816); Untersuchungen über die Polhöhe und über die Schiefe der Ekliptik; erste Beobachtungen mit dem Heliometer.

4. Beobachtungen auf der neuen Sternwarte, insbesondere Fortsetzung der Beobachtungen mit dem \textsc{Borda}kreise bis zum Eintreffen des \textsc{Repsold}schen Meridiankreises (1817---1818).

5. Beobachtungen am \textsc{Repsold}schen Kreise bis zum Eintreffen des \textsc{Reichenbach}schen Passageninstruments und des \textsc{Reichenbach}schen Meridiankreises (1818).

6. Untersuchungen mit den \textsc{Reichenbach}schen Instrumenten; Beobachtungen von Fundamentalsternen u. a. (1818---1820).

7. Periode mit geringerer astronomischer Tätigkeit; Hannoversche Landesvermessung, erdmagnetische und andere physikalische Untersuchungen (seit 1820).

\bigskip
\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-404b}{}\HistoricalHead{7}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad 1. PERIODE, BRAUNSCHWEIG.}
\begin{center}1.\ \textls[200]{Die Braunschweiger Periode} (\textls[200]{bis 1807}).\end{center}

Während seiner Göttinger Studienzeit (1795---1798) begann \textsc{Gauss} sich mit dem Studium der Astronomie zu beschäftigen, wozu er bei \textsc{Seyffer} Vorlesungen gehört zu haben scheint; die mathematischen Vorlesungen von \textsc{Kästner} zogen ihn wenig an, und wenn auch \textsc{Seyffer} ihm hierfür keinen Ersatz bieten konnte, so trat er doch mit diesem in engere persönliche Beziehung\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{In dem Briefwechsel zwischen \textsc{Gauss} und \textsc{Wolfgang Bolyai} aus der Zeit (1798---1799), als \textsc{Gauss} bereits wieder in Braunschweig, \textsc{Bolyai} aber noch in Göttingen war, kehrt der Name \textsc{Seyffers} öfter wieder, teils indem \textsc{Bolyai} an \textsc{Gauss} über ihn berichtet, teils dadurch, dass \textsc{Gauss} Grüsse an \textsc{Seyffer} bestellen lässt. So heisst es z.\,B. in einem Briefe von \textsc{Gauss} an \textsc{Bolyai} vom 22. April 1799 (\textit{Briefwechsel Gauss-Bolyai}, Leipzig 1899, S. 22): »Einliegenden Brief (er ist bloss astronomischen Inhalts) wirst Du die Güte haben, an Hrn. \textsc{Seyffer} zu besorgen und mich ihm zu empfehlen«.}\endgroup. In dem Briefe an \textsc{Olbers} vom 18. November 1802 schreibt er:
\clearpage\SourceLeaf{405}\HistoricalHead{8}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent »Mündliche Anweisung zum Beobachten habe ich bisher \textls[120]{gar keine} gehabt, obgleich Herr \textsc{Seyffer} mich einmal seinen Schüler genannt hat; alle meine bisherigen Übungen schränken sich auf einige Beobachtungen am Mauerquadranten und mit dem Spiegelsextanten ein. Mein Gesicht ist ziemlich scharf, aber \textls[120]{sehr} kurzsichtig.« Dass \textsc{Gauss} in Göttingen sich an astronomischen Beobachtungen beteiligte, geht auch aus einem Brief an \textsc{Zimmermann} vom 24. Dezember 1797, der sich nebst anderen Briefen im Braunschweiger Landeshauptarchiv befindet, hervor, in dem er sagt, dass er in Folge einer Erkrankung die Beobachtung der letzten Mondfinsternis habe versäumen müssen. Aus den Akten der Göttinger Universitäts-Bibliothek hat sich, wenigstens teilweise, feststellen lassen, welche Bücher er während seiner Studienzeit aus der Bibliothek entliehen hat. Darunter befinden sich ausser verschiedenen akademischen Schriften:

\begin{list}{}{\setlength{\leftmargin}{4em}\setlength{\topsep}{2pt}}\item[]
\textsc{Lalande}, \textit{Astronomie} (im November 1795);\\
\textsc{Séjour}, \textit{Traité analytique des mouvements célestes};\\
\textit{Sammlung astronomischer Tafeln der Berliner Akademie};\\
\textsc{Hell}, \textit{Ephemeriden für 1796};\\
\textsc{Cousin}, \textit{Introduction à l'Astronomie physique};\\
\textit{Berliner Astronomisches Jahrbuch für 1788---89}, \textit{1791---94}, \textit{1799}.
\end{list}

In den Jahren 1798---1801 unternahm der Kgl. Preuss. Oberst und Generalquartiermeister bei der Neutralitätsarmee \textsc{von Lecoq} eine trigonometrische Aufnahme in Westfalen, über die er in der Monatlichen Correspondenz\textsuperscript{1})\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{M.\,C. VIII (1803), Seite 136\,ff. und ebendort an anderen Stellen.}\endgroup{} berichtet. Er sagt dort (Seite 139): »Im astronomischen Teil ist mir der Dr. \textsc{Gauss} von grossem Nutzen gewesen. Seine Ausrechnungen und Briefe haben zu meinem Unterricht viel beigetragen und ich zolle ihm gern hier meinen Dank\textsuperscript{2})\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Von den Briefen von \textsc{Gauss} an \textsc{Lecoq} haben sich bisher vier auffinden lassen, nämlich\\
\hspace*{2em}Brief vom 17. April 1799 (Autographensammlung \textsc{Darmstädter} der Staatsbibliothek in Berlin)\\
\hspace*{2em}Brief vom 24.---27. April 1799 (Professor Dr. \textsc{Steinacker}, Braunschweig)\\
\hspace*{2em}Brief vom 4. September 1800 (Reichsamt für Landesaufnahme)\\
\hspace*{2em}Brief vom 25. September 1800 (Reichsamt für Landesaufnahme).\par\noindent Von diesen befinden sich photographische Nachbildungen im \textsc{Gauss}archiv; der erste ist Werke X, 1, Seite 540, 541 im Auszug wiedergegeben. Die Briefe von \textsc{Lecoq} an \textsc{Gauss} sind im \textsc{Gauss}archiv vorhanden und scheinen vollständig zu sein.}\endgroup.« \textsc{Lecoq} hat sich auf \textsc{Zachs} Rat vornehmlich des Spiegelsextanten bedient und
\clearpage\SourceLeaf{406}\HistoricalHead{9}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad 1. PERIODE, BRAUNSCHWEIG.}\HistoricalFoot{XI2 Abh.\ 3.}{2}
\noindent damit ausser den Dreieckswinkeln auch die Polhöhe mehrerer Orte astronomisch bestimmt, sowie einige Monddistanzen und Sternbedeckungen zur Bestimmung von Längendifferenzen beobachtet\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. v. \textsc{Zach}, \textit{Allgemeine Geographische Ephemeriden}, Band III (1799), Seite 201\,f., an welcher Stelle \textsc{Lecoq} in einem Briefe aus Braunschweig über seine ersten Beobachtungen mit dem Sextanten an \textsc{Zach} berichtet; diese betrafen die Bestimmung der Polhohe von Minden.}\endgroup. Im Dezember 1798 beobachtete er in Braunschweig, »mehr um Gelegenheit zu haben, sich in diesen Berechnungen zu üben, als in der Meinung, Braunschweig besser zu bestimmen als es schon ist«, wie er an \textsc{Gauss} am 3. Februar 1799 aus Minden schrieb. Bei dieser Gelegenheit wurde er wahrscheinlich durch \textsc{Zimmermann} mit \textsc{Gauss} bekannt gemacht, von dem er sich in manchen Fragen helfen und raten liess. Auch schrieb \textsc{Gauss} an \textsc{Seyffer}, um sich die nötigen Daten aus dem Nautical Almanach zur Berechnung der \textsc{Lecoq}schen Beobachtungen schicken zu lassen und vermittelte so die Verbindung zwischen \textsc{Lecoq} und Jenem. \textsc{Seyffer} beteiligte sich ebenfalls an den Berechnungen und zog seine Göttinger Beobachtungen von Sternbedeckungen zu den Längenbestimmungen hinzu. Da \textsc{Gauss} versprochen hatte, \textsc{Lecoq} bei den weiteren Berechnungen der Beobachtungen zu helfen, so fand er hier Gelegenheit, mit der praktischen Astronomie, wenn auch nur mit elementaren Aufgaben, in Verbindung zu bleiben, ohne jedoch selbst beobachten zu können, da er keine Instrumente hatte. Er fand hierbei Gelegenheit, sich die strengen Formeln für die Mondparallaxe abzuleiten, die er in der Tagebuchnotiz Nr. 97 (vergl. Werke XI,\,1, S. 539) erwähnt.

\textsc{Lecoq} scheint es gewesen zu sein, der \textsc{Gauss}' Bekanntschaft mit \textsc{Zach} vermittelte. Er schreibt an \textsc{Gauss} am 13. April 1799: »sowohl für Euer Wohlgeboren als für den Herrn v. \textsc{Zach} freut es mich, dass ich etwas beigetragen habe, Ihre Bekanntschaft zu befördern. Hätten Sie nur einen guten Sextanten und eine Pendeluhr, so würden Sie in Braunschweig Beobachtungen machen können, da meines Wissens ein schönes Teleskop auf dem Carolino vorhanden ist, mit dem Sie den Übergang des Merkur beobachten könnten« (vergl. unten\SourceUncertain{,}{} Seite 31).

Am 29. April 1799 schreibt \textsc{Lecoq} sodann an \textsc{Gauss}: »Ich freue mich, dass Sie den Vorsatz gefasst und dazu die Erlaubnis Ihres Landesherrn schon haben, nach Gotha zu reisen«. \textsc{Gauss} hatte in dieser Zeit bei \textsc{Zach} ange-
\clearpage\SourceLeaf{407}\HistoricalHead{10}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent fragt, ob er bei ihm sich in der praktischen Astronomie üben könne, und \textsc{Lecoq} scheint sich auch hierin, wie aus seinen Briefen an \textsc{Gauss} hervorgeht, bei \textsc{Zach} für ihn verwandt zu haben. \textsc{Gauss} wartete lange auf Antwort von \textsc{Zach}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Zur Charakteristik dieses Mannes mag folgende Stelle aus dem Briefe von \textsc{Lecoq} an \textsc{Gauss} vom 17. Mai 1799 angeführt werden: »Wundern Sie sich nicht über Herrn v. \textsc{Zach}s Stillschweigen; dieser äusserst dienstfertige Mann, mit der Delicatesse des feinsten Gefühls versehen, ist mit Geschäften überhäuft und hat, wie Sie wissen, eine ausgebreitete Korrespondenz. Er schreibt daher nicht oft, aber dann auch desto längere Briefe. Ich schreibe ihm gewiss 3 oder 4 mal für eine Antwort von ihm, die aber dann meistens 3 Bogen stark ist und oft eine Abhandlung enthält.»}\endgroup; endlich am 24. September 1799 antwortete dieser:

»Recht inständigst muss ich Ew. Wohlgebohren um Vergebung bitten, dass ich auf mehrere Ihrer verehrtesten Briefe nicht geantwortet und für die mir gütigst kommunizierten Schriften meinen ergebensten Dank nicht abgestattet habe. Allein wenn Sie, bester Herr Doktor, meine Lage kennten, gewiss, Sie würden mir mehr als verzeihen, --- mich recht sehr beklagen ---. Meine ganz zerrüttete und zerstörte Gesundheit, die ich seit meiner letzten schweren Krankheit nicht wieder hergestellt habe, der Umstand, dass ich Ihnen eine weitläufige detaillierte Antwort auf alle Ihre Briefe schreiben wollte, waren die Ursachen, dass ich dieses von einem Tag zum anderen verschob. Notgedrungen kann ich jetzo nur in Eile die Ehre haben, Ihnen auf den vorzüglichsten Punkt Ihres Schreibens zu antworten. --- Es tut mir herzlich leid, dass ich Ewr. Wohlgeboren erklären muss, dass ich aus mehr als einer Ursache, welche alle herzusetzen zu weitläufig wäre, Ihrem Gesuche, sich bei mir auf der Seeberger Sternwarte aufzuhalten, \textls[120]{unmöglich} willfahren kann. Ich kann und darf künftighin \textls[120]{niemanden} mehr zu mir auf die Sternwarte nehmen. Teils erlaubt mir meine stets kränkelnde Gesundheit diese Unbequemlichkeit nicht mehr; ich habe sie mehrere Jahre lang nur zu sehr und zu drückend gefühlt; meine Denkungsart erlaubt mir nicht, Kostgänger bei mir aufzunehmen, ich kann unmöglich einen Gasthof aus meinem Hause machen; \textsc{Nieuwland}, \textsc{Calkoen}, \textsc{Bohnenberger}, \textsc{Camerer}, \textsc{Burckhardt}, \textsc{Horner} u. a. m. haben alle gratis bei mir gewohnt und alle meine Bequemlichkeiten des Lebens unentgeltlich mit mir geteilt. Meine jetzige Lebensart und Einrichtung meines Hauswesens ist nun so, dass ich niemanden mehr bei mir aufnehmen kann. Allein diese ist nicht die einzige und bei weitem nicht
\clearpage\SourceLeaf{408}\HistoricalHead{11}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad 1.\ PERIODE, BRAUNSCHWEIG.}\HistoricalFoot{}{2*}
\noindent die Hauptursache dieser Verfügung. Seitdem meine zu grosse Gefälligkeit zu sehr gemissbraucht worden, einige Unglücksfälle vorgefallen, Instrumente beschädigt und erst kürzlich ein namhafter und unersetzlicher Schaden durch das Ungeschick eines Ungeübten verursacht worden, sehen es Se. Durchlaucht unser Herzog nicht gern, dass sich Anfänger Ihrer zu Ihrem eigenen Vergnügen mit grossen Kosten angeschafften Instrumente zur Übung bedienen sollen. Die hiesige astronomische Anstalt ist keine öffentliche, keine Landesanstalt, gehört zu keiner Akademie, Universität etc., sie ist bloss eine eigene Privatliebhaberei unseres Herzogs, die aus seiner Schatulle bestritten wird; Se. Durchlaucht haben es nie gern gesehen, nie erlaubt, dass Fremde mit Ihren eigenen Instrumenten Übungen machen, und diese dadurch allen Gefahren der Ungeschicklichkeit und Abnutzung ausgesetzt werden sollten. Was ich bisher tat, war nur immer per nefas getan, die Güte des Herzogs ignorierte dieses. Allein einige neuerliche Vorfallenheiten reizten die Langmut des Herzogs, zogen mir Verdruss zu, so dass es mir glatterdings unmöglich wird, jemanden, sei es wer er wolle, auf der herzoglichen Sternwarte aufzunehmen und den Gebrauch der herzoglichen Privatinstrumente, die nur meiner Aufsicht anvertraut sind, zu gestatten. Dieses, Hochgeehrtester Herr Doktor, habe ich also die Ehre Ihnen bekannt zu machen. Ich behalte mir vor, Ihnen auf andere Punkte Ihrer Briefe ein andermal umständlicher zu antworten, insonderheit Ihnen einiges von Dr. \textsc{Burckhardt} aus Paris als Antwort über Ihre Bemerkungen \textsc{Ulugh-Beighs} Tafeln betreffend, mitzuteilen.«

In demselben Briefe, in dem \textsc{Gauss} \textsc{Zach} bittet, nach Gotha kommen zu dürfen, teilte er, wie aus der vorstehenden im \textsc{Gauss}archiv erhaltenen Antwort hervorgeht, diesem einige Bemerkungen über \textsc{Ulugh Beighs} Sonnentafeln mit, die \textsc{Burckhardt}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Joh. Karl Burckhardt}, geboren 1773 in Leipzig, Schüler von \textsc{Zach} und von diesem nach Paris empfohlen, wo er Freund und Gehilfe von \textsc{La Lande} und \textsc{La Place} wurde und 1825 als Direktor der Sternwarte auf der Ecole militaire starb.}\endgroup{} in den von \textsc{Zach} herausgegebenen »Allgemeinen geographischen Ephemeriden« (Bd. III, 1799, Seite 179) abgedruckt und besprochen hatte. Diese Mitteilung von \textsc{Gauss} ist deswegen bemerkenswert, weil er dabei die von ihm schon längere Zeit vorher gefundene Methode der kleinsten Quadrate\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergl. darüber auch A. \textsc{Galle}, \textit{Über die geodätischen Arbeiten von Gauss,} Abh. I dieses Bandes, Einleitung und I. Abschnitt.}\endgroup{} anwandte;
\clearpage\SourceLeaf{409}\HistoricalHead{12}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent man vergleiche hierzu die Werke XII, S. 64 abgedruckte Notiz: \textit{Mittelpunktsgleichung nach Ulughbe in Zeittertien}«.

Die Beteiligung an den Berechnungen der \textsc{Lecoq}schen Beobachtungen dauerte bis Mai 1799; in der Folgezeit scheint \textsc{Gauss} keine Gelegenheit zur Beschäftigung mit der beobachtenden Astronomie gehabt zu haben. Er förderte seine rein mathematischen Untersuchungen und war später von 1801 an durch die Berechnung der Bahnen der neu entdeckten Planeten in Anspruch genommen. Im Februar 1802 scheint er aber von neuem \textsc{Zach}, mit dem er anlässlich der Entdeckung der Ceres in lebhaften Briefwechsel getreten war, um Rat gebeten zu haben, wie er sich auf dem Gebiete der praktischen Astronomie betätigen könne.

\textsc{Zach} antwortet hierauf am 21. Februar 1802:

»Ich komme jetzt auf den Artikel der Instrumente. Aber so ein kurzes Gesicht haben Sie, mein teuerster Herr Doktor! Das ist sehr schlimm für einen praktischen Astronomen. Meine Erfahrung, die ich bei vielen Astronomen und Liebhabern dieser Wissenschaft gemacht habe, gibt mir, dass ein so kurzes Gesicht grosse und fast unüberwindliche Schwierigkeiten in der praktischen Astronomie macht. Bei der Beschaffenheit Ihrer Augen, wie Sie mir solche beschrieben haben, können Sie des Nachts kein Instrument scharf ablesen. Welche grosse optische Parallaxe müssen Sie nicht haben! Werden Sie bei einer solchen Anstrengung Ihre Augen nicht angreifen, sie noch kurzsichtiger machen und ganz verderben, besonders wenn Sie sich vor der Hand auf den Gebrauch eines Sextanten einschränken müssen. Nehmen Sie ein Beispiel an mir, was ich für fürchterliche Augenkrankheiten mache; ich schreibe sie alle dem Spiegelsextanten und den häufigen Sonnenbeobachtungen zu, an die man bei diesem Werkzeuge beschränkt ist. Lesen Sie nur, was ich im Mai-Heft 1801, S. 500 davon gesagt habe. \textsc{Herschel} und \textsc{Schröter} haben Falkenaugen. Sie sind ein vortrefflicher Analyste, Sie haben ein so überwiegendes \textls[120]{Talent de Calcul}, dass Sie mit diesem allein wuchern müssen. Sie werden bei praktischer Astronomie eine kostbare Zeit verlieren, die Sie tausendmal besser und nützlicher anwenden können. Wie würde mich mein alter Freund \textsc{La Lande} schmälen, der nur praktische Astronomie will, wenn er wüsste, dass ich Ihnen eine solche Vorlesung halte und von praktischer Sternkunde abrate! Allein mein Prinzip ist, ein Mensch, der etwas besseres
\clearpage\SourceLeaf{410}\HistoricalHead{13}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad 1. PERIODE, BRAUNSCHWEIG.}
\noindent machen kann, und was nur wenige Menschen machen können, muss nicht machen wollen, was so viele Menschen machen können. Es wäre ebenso schlimm, als wenn ich meine 30\,jährigen Erfahrungen, Übungen und Gewohnheiten in der praktischen Astronomie jetzt aufgeben und nur im Kabinett, wie ein \textsc{Hennert}, an \textls[120]{Exercices de Collège} arbeiten wollte. Sie haben, Hochgeehrtester Herr Doktor, ein kostbares Pfund; damit können Sie so viel nützen, dass es unverantwortlich wäre, es schwächen oder teilen zu wollen. Aber verstehen Sie mich auch recht. Es ist nicht, dass ich Ihnen das Beobachtungstalent absprechen will. Wie kann ich das; ich habe ja nicht die Ehre, Sie persönlich zu kennen, und ich kenne Ihre mechanische Dexterität gar nicht. Meine Sorge ist nur, praktische Astronomie würde Sie zu sehr zerstreuen und von Studien ableiten, von welchen es erwiesen ist, dass Sie \textls[120]{entschiedenes} Talent haben. Was für ein praktischer Astronom aus Ihnen werden wird, das wissen Sie ja selbst noch nicht und müssen es erst erfahren. Indessen, damit Sie sehen, dass es nicht an meinem guten Willen fehlt, dass ich nicht Ursache sein will, ein Pfund in Ihnen verschlummern zu lassen, das Sie wecken wollen, so mache ich Ihnen folgenden Vorschlag.

Ich will Ihnen für diesen Sommer einen Sextanten, einen künstlichen Horizont, eine Uhr und ein Fernrohr borgen. Damit können Sie nun Polhöhen und Längen bestimmen. Der Sextant dient Ihnen auch zu korrespondierenden Sonnenhöhen, damit können Sie die Uhr berichtigen; das Fernrohr soll hinreichend sein, um Sternbedeckungen zu beobachten. Ich will trachten, Ihnen diese Instrumente sobald als möglich zu schicken, damit Sie noch im künftigen Monat die Bedeckung des Jupiters, den 16. März, beobachten können; aber sicher sollen Sie jene vom 13. April, so wie die Bedeckung der Plejaden, den 5. April, damit vornehmen können. Ich erwarte täglich eine gute \textsc{Auch}sche Uhr aus Weimar; diese und der künstliche Horizont fehlt nur noch, sonst hätte ich alles beisammen.

Sehen Sie nun zu, wie weit Sie mit Ihren ersten Übungen kommen, ob Sie ihnen zur Erholung dienen. Sie können damit mehrere Ortsbestimmungen im Braunschweigischen machen; Helmstedt, eine Universität, verdiente es vorzüglich. Terrestrische Messungen werden Ihnen wegen des kurzen Gesichts noch mehr Schwierigkeiten machen; halten Sie sich indessen an die astronomischen. Finden Sie, dass Sie damit gut fortkommen, und dass Ihnen das
\clearpage\SourceLeaf{411}\HistoricalHead{14}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Beobachten eine angenehme Zerstreuung macht, so will ich Ihnen alsdann andere Vorschläge wegen Acquisition eigener Instrumente machen. Sollte dann Ihr Herzog nichts für praktische Sternkunde in Helmstedt tun wollen? Wenn er, oder die Universität, nur alle Jahre 500 Rtlr. dazu hergeben, so ist in 6 Jahren eine brave Sternwarte in Helmstedt, oder in Braunschweig. Das würde gewiss viele anziehen. Dann, auf welcher deutschen Universität wird denn praktische Sternkunde und Schiffahrtskunde gelehrt? Selbst in Holland geschieht es nicht. Die Holländer, Hamburger, Bremer, Lübecker kämen alle nach Helmstedt, wenn sie wissen, dass da praktischer Unterricht in Handhabung des Spiegelsextanten, in Beobachtungen mit demselben, in der Methode der Monddistanzen und überhaupt in astronomischer Navigation Unterricht zu erhalten wäre. Helmstedt bekäme dadurch einen grossen Ruf und einen ungeteilten glänzenden Vorzug vor allen anderen deutschen Universitäten. Kam doch der seel. Prof. \textsc{Nieuwland}, der Navigationslehrer in Amsterdam war und über den Sextanten schon geschrieben hatte, doch hauptsächlich deswegen nach Gotha, um den Gebrauch dieses Werkzeuges recht zu lernen; er konnte damit gar nicht umgehen. So war es mit seinem Nachfolger \textsc{van Beek Calkoen}. Ich kann am besten aus Erfahrung darüber sprechen, wie gross der Zulauf in Helmstedt sein würde, wenn eine solche Anstalt da existierte. Denn niemand erfährt es leider zudringlicher als ich, wie sehr und wie viele diesen Unterricht bei mir wünschen; aber ich bin aus mehr als einer Ursache jetzt gezwungen, ihn überall abzuweisen. Ich habe erst kürzlich dem Kurfürsten von Bayern und dem Fürsten von Würzburg ähnliche Ansinnen refusieren müssen. Meine Geschäfte, meine Lage erlaubt dies durchaus nicht mehr. Ich kann solche Liebhaber nur \textls[120]{ab}weisen; wie vortrefflich wäre es nicht, wenn ich sie künftig nach Helmstedt \textls[120]{hin}weisen könnte.

Finden Sie, dass Ihnen praktische Astronomie zu viel Zeit wegnimmt, Ihren Augen schädlich wird, Ihnen nur undankbare Mühe und wenig Vergnügen macht: nun dann schicken Sie mir meine Instrumente wieder zurück, und somit haben Sie keine unnötigen Auslagen gemacht.«

Mit Rücksicht auf diese Äusserungen \textsc{Zachs} schrieb \textsc{Gauss}, nachdem er den Ruf nach Petersburg\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup) erhalten hatte, und als \textsc{Olbers} versuchte, ihn für die Göttinger Professur vorzuschlagen, am 3. Dezember 1802 an \textsc{Olbers}:\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Vergleiche unten Seite 20.}\endgroup
\clearpage\SourceLeaf{412}\HistoricalHead{15}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad 1. PERIODE, BRAUNSCHWEIG.}
»Wenn es sich künftig zeigen wird, dass sonst keine unvorhergesehenen Hindernisse\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Nämlich für die Berufung nach Göttingen. --- \textsc{Brdl.}}\endgroup{} obwalten, so würde mir der Umstand, dass das Observatorium noch nicht vollendet ist, gerade erwünscht sein, da ich dann in der Zwischenzeit mich erst recht zum praktischen Astronomen vorbereiten könnte. Sehr beunruhigend ist in dieser Hinsicht für mich die Ungewissheit, in der ich bin, wie v.~\textsc{Zach} darüber denkt, und ob es ganz nach seinem Herzen sein würde, die Stelle durch mich besetzt zu wissen, da mir sein Beistand dabei so sehr unentbehrlich sein würde. Von meiner grossen Neigung zu praktischen Beschäftigungen ist er schon seit lange unterrichtet. Sogleich nach der Verbesserung meiner äusseren Lage durch unseren Herzog ersuchte ich Herrn v.~\textsc{Zach}, mir zur Erlangung eines Sextanten von bester Güte behilflich zu sein, ich fände ungemein viel Gefallen am Beobachten und hätte den Wunsch, einen Sextanten zu besitzen, schon lange gehegt, hoffte auch, mich in der Folge mit mehreren Instrumenten versehen zu können; zugleich meldete ich ihm, dass mein Gesicht gut, obwohl sehr myopisch sei. In seiner Antwort auf diesen Brief widerriet er mir zwar die Praxis, teils weil er meinte, dass ich mich mit mehrerem Nutzen mit theoretischen Untersuchungen beschäftigen könne, teils weil zumal die Sonnenbeobachtungen meinen Augen nachteilig sein und sie vielleicht noch kurzsichtiger machen könnten, erbot sich aber zugleich auf das gefälligste, mir einen Sextanten, Pendeluhr und künstlichen Horizont zu borgen, damit ich vorerst ohne die Gefahr einer unnötigen Ausgabe mich versuchen könne. Was nun jene beiden Gründe betrifft, so habe ich in Ansehung des ersteren geglaubt, dass das Beobachten mir zu einer sehr angenehmen Abwechslung dienen und mich an theoretischen Arbeiten eben nicht hindern würde, weil ich diese viel zu lieb habe; dass es selbst für den Theoretiker oft von grosser Wichtigkeit ist, wenn er in der Ausübung auch bewandert ist; und endlich, wenn die Rede davon ist, ex officio und nicht bloss als Dilettant Praktiker zu sein (woran ich freilich damals noch eben nicht dachte), scheint es mir sehr in Betracht zu kommen, dass es in ganz Europa vielleicht kaum ein halb Dutzend besoldete \textls[120]{reine} Mathematiker gibt. In Ansehung des zweiten Punktes habe ich bisher nicht gefunden, dass meine doch oft sehr fleissigen Sonnenbeobachtungen irgend nachteilige Wirkung auf meine Augen gehabt hätten, und ein Astronom auf einer wohlbestellten Sternwarte braucht doch die Sonne viel weniger zu be-
\clearpage\SourceLeaf{413}\HistoricalHead{16}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent obachten, als ein blosser Sextantenbeobachter. Auch finde ich nicht, dass die Kurzsichtigkeit das Beobachten eben erschwerte, ausser etwa, wenn am Himmel mit einem Fernrohr etwas Teleskopisches aus freier Hand aufzusuchen ist, und auch dagegen würde es wohl mancherlei Hilfsmittel geben. In den gewöhnlichen Beobachtungen mit dem Sextanten habe ich mich nun ziemlich geübt, und so hoffe ich, dass ich durch Autopsie mich auch in die Behandlung anderer Instrumente wohl finden werde.

Von dem Rufe nach Petersburg habe ich v. \textsc{Zach} gleichfalls Nachricht gegeben, ihm die Gründe gemeldet, warum ich ihn auf die angebotenen Bedingungen anzunehmen Bedenken getragen habe, ihn um seinen Rat gebeten, falls man geneigt sei, die Bedingungen vorteilhafter zu machen, und zugleich die Hoffnung geäussert, dass er mir bei eintretender Notwendigkeit es nicht abschlagen würde, mich eine Zeitlang zum Schüler anzunehmen. Auf diesen Brief, der am 26. Oktober abgegangen ist, habe ich nun bis heute keine Antwort. \textsc{Zachs} letzter Brief ist vom 25. Oktober. Auch von der M. C., welche er sonst immer mir selbst zuzuschicken die Güte hatte, habe ich das letzte Stück durch eine fremde Hand erhalten. Ob nun v. \textsc{Zach} verreist oder krank ist, oder ob er mir vielleicht selbst irgend eine Proposition machen will, worüber er selbst erst Nachrichten einziehen will, darüber erwarte ich posttäglich mit Ungeduld Auskunft.«

Es mag auffallend erscheinen, dass v. \textsc{Zach} \textsc{Gauss} so dringlich von der beobachtenden Astronomie abrät und ihm wegen seiner Kurzsichtigkeit Schwierigkeiten schildert, die man als unbegründet bezeichnen muss. Möglicherweise haben hierzu die folgenden Umstände beigetragen. In Göttingen wurde der Bau der neuen Sternwarte geplant und \textsc{Zach} war mit dem Entwurf der Pläne beauftragt worden. Es schien sein Wunsch zu sein, dass die Leitung dieser Sternwarte seinem Schüler \textsc{Burckhardt} übertragen werde und daher fürchtete er vielleicht schon, dass sich diese Hoffnung durch die Berufung von \textsc{Gauss} zerschlagen würde\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. auch \textsc{Gauss} an \textsc{Olbers} vom 18. November 1802.}\endgroup. Man kann diese Vermutung vielleicht auch aus dem folgenden Briefe herauslesen.

In der Antwort auf die Mitteilung der ersten von \textsc{Gauss} berechneten Cereselemente hatte \textsc{Zach} im Brief an \textsc{Gauss} am 10. November 1801 sich folgendermassen ausgesprochen:
\clearpage\SourceLeaf{414}\HistoricalHead{17}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 1. PERIODE, BRAUNSCHWEIG.}\HistoricalFoot{XI2 Abh.\ 3.}{3}
»Inzwischen werden Ewr. Wohlgeboren von selbst einsehen, dass in den Bestimmungsstücken Ihrer Ellipse noch sehr viel hypothetisches liegt, und dass sich z. B. das Aphelium und die Exzentrizität noch sehr von der Wahrheit entfernen können. Dr. \textsc{Burckhardt} hätte seine Ellipse ebenso genau den Beobachtungen anpassen können, wenn er gewollt hätte; er hielt es nicht der Mühe wert, und es dürfte nicht schwer halten, eine ebenso gut stimmende Ellipse für den Fall zu finden, wo man das Perihelium auf den 11. Febr. verlegen wollte. Behutsamkeit ist daher immer zu empfehlen, und man muss, um niemanden irre zu leiten, die Möglichkeit nicht leugnen, dass man mehr als eine Ellipse durch die \textsc{Piazzi}schen Punkte legen könne. Z. B. Ewr. Wohlgeboren finden darin einen grossen Beweis oder wenigstens ein grosses Gewicht und Vertrauen in Ihre Elemente, dass Sie den von Dr. \textsc{Olbers} vermuteten enormen Observationsfehler von \(20''\) nicht zulassen, allein Dr. \textsc{Piazzi} gesteht selbst einen Fehler von \(15''\) in seiner Beobachtung vom 11. Februar (November-Stück, p. 572\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{M. C. IV (1801). --- \textsc{Brdl.}}\endgroup). Da Sie aber diese fehlerhaften Beobachtungen selbst bei Ihren Berechnungen zu Grunde gelegt haben, so war es natürlich, dass Sie diesen Fehler \(0''\) fanden; Ihr Raisonnement war in diesem Falle eine Petitio Principii. Diese Kleinigkeit ändert Ihre Ellipse nicht sehr und ist kaum der Mühe wert, davon zu reden; Ihre Arbeit bleibt immer schön und verdienstlich, erstens weil Ihre Elemente die \textsc{Piazzi}schen Beobachtungen so schön darstellen, zweitens weil Sie eine \textls[120]{mögliche} Bahn zeigt, in welcher der neue Gast eben so gut, als in der \textsc{Burckhardt}schen oder einer anderen Bahn wandeln kann, folglich dem Beobachter zum Leitfaden dienen kann, um so mehr, da alle unsere vorhergehenden Raisonnements uns gewissermassen (freilich mit Unrecht) sicher gestellt haben und es vielleicht ohne Ihre Berechnung keinem Astronomen beigekommen wäre, den Himmelsraum bei seiner Untersuchung weiter nach Osten auszudehnen.«

Indessen ginge man zu weit, wenn man daraus schliessen wollte, dass \textsc{Zach} etwa \textsc{Gauss} nicht wohlgesinnt gewesen sei. Als \textsc{Olbers} bald darauf auf Grund von \textsc{Gauss}' Vorausberechnung die Ceres sogleich wieder aufgefunden hatte, schrieb er an \textsc{Zach}\,:

»Mit Vergnügen werden Sie bemerkt haben, wie genau Dr. \textsc{Gauss}' Ellipse mit den Beobachtungen der Ceres stimmt. Melden Sie doch dies diesem
\clearpage\SourceLeaf{415}\HistoricalHead{18}{L}{MARTIN \SourceUncertain{BRENDEL}{BRBNDEL}, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent würdigen Gelehrten unter Bezeugung meiner ganz besonderen Hochachtung. Ohne seine mühsamen Untersuchungen über die elliptischen Elemente dieses Planeten würden wir diesen vielleicht gar nicht wiedergefunden haben. Ich wenigstens hätte ihn nicht so weit ostwärts gesucht.« \textsc{Zachs} Stimmung scheint sich hiernach mehr zu \textsc{Gauss}' Gunsten gewendet zu haben; er druckte diese Briefstelle in der Monatlichen Correspondenz, Bd. V, S. 181 ab und fügte hinzu: »Wir wollen demnach die gänzliche Berichtigung dieser Ellipse dem geschickten Dr. \textsc{Gauss} allein überlassen; denn es wäre sehr unartig, das mit leichter Mühe in Ordnung bringen zu wollen, was dieser verdienstvolle Gelehrte mit so vieler Mühe entworfen hat. Ihm gebührt Ehre und Dank, dass er uns bis jetzt so gut geleitet hat; wir wollen ihm daher auch noch diesen Dank schuldig bleiben, dass er uns bis ans letzte Ziel führen soll, welches, wie wir hoffen, vielleicht schon im nächsten Hefte der M. C. geschehen wird.« Nach diesem Erfolge von \textsc{Gauss}, der bekanntlich überall Aufsehen erregte, erhöhte der Herzog die ihm gewährte Unterstützung, worüber \textsc{Gauss} an \textsc{Olbers} am 23. Februar 1802 schreibt:

»Ich hoffe, in Zukunft mich meinen Lieblingswissenschaften bald mit mehr Energie ergeben zu können. Bisher war ich in einer sehr dürftigen Lage, aller literarischen Hilfsmittel fast ganz beraubt. Unser edler Fürst, dem ich ohnehin alles, was ich bin, zu verdanken habe, hat, nachdem er die neuesten Nachrichten über unsere Ceres im Februarheft der M. C. gesehen, mir aus eigener Bewegung eine ansehnliche Verbesserung meiner Lage zugesichert, ohne meine Musse durch bestimmte Dienste zu beschränken. Ich fühle lebhaft, wieviel ich von dieser glücklichen Wendung auf Rechnung Ihrer grossmütigen Äusserungen zu setzen habe, und diese Wirkung wird Ihnen bei Ihren freundschaftlichen Gesinnungen für mich gewiss Freude machen.«

Gleichzeitig schrieb \textsc{Zach} an \textsc{Gauss} in dem oben schon teilweise abgedruckten Brief vom 21. Februar 1802:

»Wie sehr es mich gefreut hat, dass Ihr edler Herzog Sie nun so gesetzt hat, dass Sie sorgenfrei sich nun der erhabensten Wissenschaft ganz widmen können, brauche ich Ihnen nicht erst mit vielen Worten zu sagen. Der Herzog hat nicht nur Ihnen, sondern auch den Wissenschaften eine wahre Wohltat erzeigt. Die mathematischen Wissenschaften werden überhaupt jetzt in Deutschland wenig encouragiert. Man sieht aber auch die Früchte davon.
\clearpage\SourceLeaf{416}\HistoricalHead{19}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad 1. PERIODE, BRAUNSCHWEIG.}\HistoricalFoot{}{3*}
\noindent Die berühmte Universität Göttingen hat seit \textsc{Kästners} Tode keinen Mathematiker mehr. Lassen Sie \textsc{Klügel} in Halle, \textsc{Hindenburg} in Leipzig mit Tode abgehen, so sind unsere deutschen Mathematiker sonst nirgends als im Braunschweigischen zu Hause. \textsc{Stahl}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Konrad Dietrich Martin Stahl} (1771---1833) war später Professor in Würzburg, Landshut und München. --- \textsc{Brdl.}}\endgroup{} in Jena zeigt sich gut, er will aber Hungers sterben; ich habe es noch nicht \textls[120]{mit aller Mühe} dahin bringen können, ihm das zu verschaffen, was Ihr vortrefflicher Herzog \textls[120]{aus eigener Bewegung} für Sie getan hat. Unser wackerer \textsc{Burckhardt} musste expatriieren, um sein Glück zu machen, in Leipzig wäre er auf einem Dachstübchen verfault. \textsc{Töpfer}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Heinrich August Töpfer} (1758---1833) war Professor an der Landesschule zu Grimma. --- \textsc{Brdl.}}\endgroup{} versauert in Grimma, dieser vortreffliche Kopf muss solchen Jungen katechesieren. Im jetzigen Frankreich sind die Mathematiker Sénateurs und Conseillers d'Etat. In England bekleiden sie die ersten Finanzstellen. Nur in Deutschland verhungern sie. Dies verdiente wirklich einmal öffentlich gesagt zu werden, dass der Herzog von Braunschweig die mathematischen Wissenschaften so sehr in Schutz und Protektion nimmt. Er hat uns \textsc{Klügel} gegeben, er erhält uns \textsc{Pfaff}, und nun schenkt er uns \textsc{Gauss}. Wüsste es der Herr, wie innigst ich ihm in meinem Herzen dafür danke. Dass er diese Wissenschaft seiner vorzüglichen Huld würdigt, das macht, weil er ein grosser Feldherr ist und einsieht, zu was diese Wissenschaften im Krieg, beim Ingenieur, beim Artilleur, beim Pionier und beim Generalstab nutz sind. Der grosse \textsc{Friedrich} verstand nichts von Mathematik und doch sorgte er sozusagen ängstlich dafür, tüchtige Mathematiker bei seiner Akademie zu haben. Er hatte aber auch die besten Köpfe, die in dieser Art in ganz Europa existierten. Er hatte einen \textsc{Euler}, einen \textsc{La Grange}, einen \textsc{Lambert}. Man findet in des grossen Königs Schriften, dass er bisweilen über Mathematik spottete! Doch nein, nicht über Mathematik spottete er, sondern über die Mathematiker; aber das wars auch nicht, nicht über Mathematiker sondern über \textsc{Euler} spottete er, weil er im Grunde piquiert war und es ihn verdross, dass dieser ihn verliess und nach Russland ging. Daher die ewigen Sarkasmen, dass \textsc{Euler} la grande Ourse du Nord wäre observieren gegangen. Wie gut behandelte der König dagegen \textsc{Maupertuis} und \textsc{La Grange}. Man lese nur seine Briefe an \textsc{d'Alembert}, wie angelegentlich er um \textsc{La Grange} handelt,
\clearpage\SourceLeaf{417}\HistoricalHead{20}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent wie sehr es ihm darum zu tun war, diesen grossen Geometer an seine Akademie zu fesseln. Nach dem Tode dieses grossen Königs haben Seine Exzellenz der Corporal Prof. \textsc{Hertzberg}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Ewald Friedrich Graf v. Hertzberg} (1725---1795), Staatsmann und Historiker, wurde 1763 Minister und nach \textsc{Friedrichs} des Grossen Tode (1786) »Kurator« der Berliner Akademie; über seine Reorganisation der Akademie siehe A. \textsc{Harnack}, \textit{Geschichte der Königlich Preussischen Akademie der Wissenschaften}, Ausgabe in einem Bande, Berlin 1901, S. 361---381. --- \textsc{Brdl.}}\endgroup, qui voulait mener l’Académie comme un Régiment, diesen grossen Mann nach Frankreich vertrieben, wo ihn \textsc{Bonaparte}, der die mathematischen und besonders astronomischen Wissenschaften auch sehr beschützt, zum Sénateur gemacht hat. \textsc{La Grange} und \textsc{La Place} sind jetzt des grands Seigneurs, halten Equipagen in Paris und haben Revenuen von beinahe 8000 Rtlr. Die deutschen Mathematiker schätzten sich glücklich, wenn sie nur das Zehntel davon hätten. Doch genug von dieser Jeremiade! Indessen: Es lebe der Herzog von Braunschweig!«

\textsc{Zach} schickte \textsc{Gauss}, wie er versprochen, im März 1802 einen 10zölligen \textsc{Throughton}schen Sextanten, einen künstlichen steinernen Horizont mit Niveau und eine \textsc{Auch}sche 10 Taler-Uhr und versprach ihm eine bessere Pendeluhr, sobald er sie von \textsc{Auch} erhalten haben würde. Mit diesen einfachen Mitteln übte sich \textsc{Gauss} im Beobachten und führte mit dem Sextanten eine Reihe von Ortsbestimmungen in der Umgebung von Braunschweig aus, machte auch regelmässige Zeitbestimmungen.

Im September 1802 erhielt \textsc{Gauss} den bereits erwähnten Ruf nach Petersburg als Astronom der Akademie der Wissenschaften und Direktor der Sternwarte. Der Staatsrat v. \textsc{Fuss} hatte mehrere deutsche Gelehrte darunter \textsc{Zach} wegen Besetzung der Stelle um Rat gefragt; auch hier hatte Zach nicht gleich \textsc{Gauss} vorgeschlagen, sondern \textsc{Fuss} scheint auf diesen durch \textsc{Pfaff} aufmerksam gemacht worden zu sein, wie man aus den Briefen von \textsc{Fuss} an \textsc{Gauss} schliessen kann\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Diese Briefe befinden sich im \textsc{Gauss}archiv.}\endgroup. \textsc{Fuss} hatte im April oder Mai \textsc{Pfaff} daraufhin gebeten, \textsc{Gauss}’ Ansichten über eine etwaige Berufung nach Petersburg in Erfahrung zu bringen. Doch erhielt er hierauf keine Antwort, sodass er am 5. September 1802 direkt an \textsc{Gauss} schreibt und ihn fragt, ob er wohl bereit wäre, einen Ruf anzunehmen. Hiervon machte \textsc{Gauss} in dem Brief vom 12. Oktober 1802 \textsc{Olbers} vertrauliche Mitteilung und bittet um seinen Rat; er meint, dass er seinerseits wenig Aussicht habe, in Deutschland eine ihm zusagende
\clearpage\SourceLeaf{418}\HistoricalHead{21}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad 1. PERIODE, BRAUNSCHWEIG.}
\noindent Stellung zu erhalten, da er zu einem Lehramt nicht die geringste Neigung habe; andererseits aber deutet er an, dass er Deutschland sehr ungern verlassen würde, besonders da die ihm von Petersburg aus gemachten Bedingungen keine sehr günstigen waren. \textsc{Olbers} beschliesst sogleich sein Möglichstes zu tun, um \textsc{Gauss} in Deutschland zu halten, und erbittet sich von \textsc{Gauss} die Erlaubniss, an \textsc{Zach} und nach Göttingen vertraulich zu schreiben. \textsc{Olbers} dachte sich, dass man \textsc{Gauss} vielleicht die Leitung der neuen Sternwarte in Göttingen übertragen könne, während der Professor der Astronomie \textsc{Seyffer} die Professur behalten würde. In diesem Sinne schrieb er dem Göttinger Professor der Geschichte \textsc{Heeren}, auch wohl an den ständigen Sekretär der Sozietät der Wissenschaften, Professor der klassischen Philologie \textsc{Heyne}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{\textsc{Olbers} an \textsc{Gauss}, 25. Dezember 1802.}\endgroup. In Göttingen wurde \textsc{Olbers} Anregung sehr freundlich aufgenommen, sodass dieser zu erwarten schien, dass von der Regierung in Hannover bald ein Antrag an \textsc{Gauss} herantreten würde. \textsc{Gauss} hatte inzwischen den Petersburger Ruf abgelehnt, erwartete aber eine Erneuerung unter verbesserten Bedingungen. Hierin hatte er sich auch nicht getäuscht, denn v. \textsc{Zimmermann} erhielt im Dezember 1802 von \textsc{Fuss} einen Brief\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{\textsc{Gauss} an \textsc{Olbers}, 21. Dezember 1802.}\endgroup, in dem dieser schreibt, dass man weitere Versuche machen werde, um \textsc{Gauss} für Petersburg zu gewinnen. In ähnlichem Sinne schrieb auch \textsc{Schubert}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\GaussNewcommand{\thefootnote}{3)}\footnotetext{Die Briefe von \textsc{Schubert} an \textsc{Gauss} befinden sich im \textsc{Gauss}archiv.}\endgroup{} an \textsc{Gauss}. Die Verhältnisse in Göttingen lagen nun so, dass sich augenblicklich für \textsc{Gauss} nichts Positives erreichen liess, obwohl man den Gedanken, ihn später dorthin zu berufen, offenbar verfolgte. Dies brachte \textsc{Gauss} in eine unangenehme Lage des Schwankens, und er scheint nahe daran gewesen zu sein, den Petersburger Ruf anzunehmen, besonders in dem Gedanken, dass er ja von dort aus auch nach Göttingen zurückkehren könne. Aber noch ein Hindernis stand der Annahme des Petersburger Rufes entgegen: der Gedanke, seinen Herzog zu verlassen, der so viel für ihn getan hatte, und dem er sich nicht undankbar erweisen wollte. Wie zu erwarten war, wollte ihn auch der Herzog nicht gehen lassen, sondern verbesserte im Januar 1803 seine Lage nochmals wesentlich, sodass \textsc{Gauss} den Petersburger Ruf jetzt endgültig ablehnte. Auf eine Anregung von \textsc{Gauss}, in Braunschweig einige astronomische Instrumente
\clearpage\SourceLeaf{419}\HistoricalHead{22}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent anzuschaffen, verspricht ihm der Herzog auch den Bau einer kleinen Sternwarte. \textsc{Gauss} schreibt darüber an \textsc{Olbers} am 1. März 1803:

»Dass ich nun hier bleibe, hier in völliger Unabhängigkeit à mon aise leben werde (unser Fürst hat meine Pension auf 600 Rthl. erhöht und dabei freie Wohnung zugesichert), diese Nachricht hätte ich Ihnen zwar schon vor ein paar Wochen schreiben können; allein ich wünschte Ihnen noch mehr schreiben zu können, und dies kann ich jetzt. Unser edler Fürst hat sich nämlich geneigt gezeigt, hier etwas für die ausübende Astronomie zu tun. Ich hatte ihm vorgestellt, dass ein Vorrat von zweckmässigen Instrumenten, ein astronomischer Salon oder eine Art von kleiner Sternwarte eine Zierde der Stadt, ein Mittel, den Geschmack an Astronomie mehr zu verbreitern, ein Mittel, der Wissenschaft selbst nützlich zu sein, abgeben würde, und dieser Gedanke erhielt seinen Beifall. Unser Freund \textsc{Zach} hat bereits durch einen kleinen Überschlag gezeigt, wie sich mit mässigen Kosten eine zweckmässige Sammlung machen liesse, und sich selbst erboten, auf den Sommer selbst hierher zu kommen, ein passendes Lokal aufzusuchen und uns mit seinem Rate behilflich zu sein; und eben gestern hat der Herzog in einem Billet an v. \textsc{Zimmermann} seinen Wunsch zu erkennen gegeben, dass dieses Anerbieten zur Wirklichkeit kommen möchte. Wenn also der Himmel meinen Aussichten günstig ist und sonst keine Hindernisse eintreten, so kommt \textsc{Zach} nach Johannis, wenn die Frühlingsreisen unseres Herzogs geendigt sind, zu uns; ich gehe eine Zeit lang nach Gotha, um mich in der praktischen Astronomie zu üben, und in kurzem haben wir hier eine kleine Sternwarte, wodurch alle meine Wünsche erfüllt sein werden.«

Zu gleicher Zeit schrieb \textsc{Gauss} an \textsc{Zach}; jedoch ist dieser Brief nicht mehr vorhanden. In seiner Antwort sagt \textsc{Zach} am 27. Januar 1803: »Ich kann Ewr. Wohlgeboren nicht genugsam ausdrücken, wie sehr mich der Inhalt Ihres letzten Schreibens erfreut hat. Nun sind Sie geborgen und auch meine Wünsche sind erfüllt. Nun kann weder von St. Petersburg noch von Dorpat mehr die Rede sein. An beiden Orten wären Sie nicht independent und frei gewesen, so wenig wie in Helmstedt; überall hätten Sie nur zu \textls[120]{kämpfen} aber nicht zu \textls[120]{wirken} gehabt. \textls[120]{Sum Passer antiquus}; ich kenne die Lage solcher Dinge. Was ist denn bei den Sternwarten von Leipzig und Halle am Ende herausgekommen? Auch da waren zu viele Köche! Und eben
\clearpage\SourceLeaf{420}\HistoricalHead{23}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\ \ 1. PERIODE, BRAUNSCHWEIG.}
\noindent deswegen habe ich mich bei Helmstedt so lau bewiesen, weil auch da sich Leute einmengen wollten, die nicht dazu gehören. Wo ist etwas für Astronomie geschehen? Wo \textls[120]{ein} Mann allein wirken konnte. In Seeberg, in Palermo, in Neapel, in Lilienthal, in Slough; nun sind Sie, mein Verehrungswürdigster, auf den Punkt gebracht, wo ich Sie hinwünschte; nun schlagen Sie S. 83 meines Januar-Heftes nach\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{M.~C. VII (18), wo von der Errichtung von Sternwarten durch Gönner der Astronomie die Rede st. --- \textsc{Brdl}.}\endgroup; als ich dieses niederschrieb, hatte ich Sie und Ihren edlen grossen Fürsten im Sinne. Ich hoffte damals noch nicht, dass meine Anspielung so bald in Erfüllung gehen würde, lassen Sie uns daher alle Kräfte aufbieten, auch diese Wahrheit in Braunschweig zu bestätigen. Zeigen Sie der Welt, dass Ihr Herzog und Sie das wahre Geheimnis verstanden haben, wie man Wissenschaften tätig befördern kann. In welch glückliche Lage versetzt Sie nicht Ihr grossmütiger Herzog? Gewiss er wird die grösste Ehre und den grössten Ruhm davon einernten. Sie werden schon dafür Sorge tragen, dass sein grosser Name auch an den Himmel geschrieben werde. Nun können Sie, mein Teuerster, ungehindert und daher zweckmässig und ruhig zum Besten der Wissenschaft wirken. Der Herzog baut Ihnen eine kleine Sternwarte in Braunschweig nach den Bedürfnissen, die der neueste Zustand dieser Wissenschaft erfordert; ganz dieser gewidmet, arbeiten Sie nach Willkür, wozu Sie Ihr Genius antreibt. Mit meinem Rate und mit meinen gesammelten Erfahrungen in der praktischen Sternkunde will ich, so weit meine Fähigkeiten reichen, treulich beistehen. Sie fordern mir im Namen Sr. Durchlaucht des Herzogs einen Plan und Kostenanschlag einer kleinen Sternwarte ab. Hier ist er. Legen Sie mich mit denselben ihm untertänigst zu Füssen.

Euer Wohlgeboren haben ganz recht, wenn Sie sagen, dass Sie keine grosse und stattliche Sternwarte bedürfen, um viel zum Gewinn der Wissenschaft beizutragen. Darin bin ich ganz mit Ihnen einverstanden; daher glaube ich auch, dass es nicht nötig sein wird, ein eigenes Gebäude dazu aufzuführen. Gewiss \textls[120]{lässt} sich in Braunschweig irgend ein Gebäude finden, vielleicht das Schloss, ein alter Turm, welches man sehr zweckmässig und mit wenigen Kosten zu einer niedlichen Sternwarte würde einrichten können, so wie ich eine auf dem Gothaischen Schlosse und eine andere im Garten I. Durchlaucht der
\clearpage\SourceLeaf{421}\HistoricalHead{24}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Frau Herzogin allhier erbaut habe. Sollte Seine Durchlaucht der Herzog zu einem Entschlusse kommen, so würde ich mir die grösste Gnade daraus machen, diesem Herrn meine untertänigste Cour in Braunschweig selbst zu machen, das Lokal auszusuchen und den Bau zu überschlagen. Dies könnte kommendes Frühjahr geschehen, wo ich Sie alsdann zugleich abholen und mit mir nach Gotha bringen würde.

\hspace*{2.5em}Was die Instrumente betrifft, so würde ich folgende Vorschläge machen.
\begin{list}{}{\setlength{\leftmargin}{5.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.6em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] Ein vierfüssiges Passageninstrument, von unserem \textsc{Schröder} hier in Gotha, nach dem Muster des grossen \textsc{Ramsden}schen auf der Seeberger Sternwarte gearbeitet und desgleichen dieser Künstler unter meiner Aufsicht für den Oberappelationsgerichtsrat v.~\textsc{Ende} verfertigt hat .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\hfill 500 Rtlr.\ (800)
\item[2)] Ein ganzer Kreis von 3 Fuss, wie der \textsc{Piazzi}sche in Palermo v.~\textsc{Baumann} in Stuttgart verfertigt, dürfte etwa zu stehen kommen\newline\hspace*{\fill}1000 Rtlr.\ (1500)
\item[3)] Ein \textsc{Borda}scher Cercle-Repetiteur zu geodätischen Vermessungen\newline\hspace*{\fill}300 Rtlr.\ (600)
\item[4)] Eine astronomische Pendeluhr, nach der \textsc{Arnold}schen verfertigt, mit Zink und Eisen-Pendel von \textsc{Auch} .\ .\ .\ .\ .\ .\hfill 400 Rtlr.\ (700)
\item[5)] Einen Achromaten von 3 Fuss, parallaktrisch montiert, mit Mikrometer v.~\textsc{Schröder} .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\hfill 400 Rtlr.\ (600)
\item[6)] Einen Reflektor von 7 Fuss von \textsc{Lilienthal}, ganz montiert, Mahagoni\newline\hspace*{\fill}300 Rtlr.\ (600)
\item[7)] Kometensucher, Barometer, Thermometer etc.\ .\ .\hfill 50 Rtlr.\ (150)
\end{list}

Man kann demnach vor der Hand den ersten Kostenanschlag der Instrumente auf 3000 Rtlr. ansetzen. Die roten Zahlen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Hier in Klammern gesetzt. --- \textsc{Brdl}.}\endgroup\ deuten an, was diese Instrumente in England kosten würden. Ausserdem, dass solche gegen 2000 Rtlr. höher zu stehen kommen dürften, ist die Zeit nicht abzusehen, wann solche geliefert werden würden.

Mit \textsc{Schröder}, mit \textsc{Baumann} ist mehr Hoffnung, und diese Künstler liefern gewiss in kurzer Zeit eben so gute Werkzeuge wie die englischen. \textsc{Schröder} hat bereits ein 4\,zölliges Passageninstrument in Arbeit, das ziemlich avanciert ist. Will der Herzog dem Künstler 200 Rtlr. Vorschuss geben,
\clearpage\SourceLeaf{422}\HistoricalHead{25}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 1. PERIODE, BRAUNSCHWEIG.}\HistoricalFoot{XI2 Abh.\ 3.}{4}
\noindent welche er begehrt, und für die ich so wie für die Güte des Instruments repondiere, so ist das Instrument sogleich für Ihre Sternwarte bestimmt, und Sie können dessen Vollendung selbst in Gotha betreiben.«

Auf \textsc{Olbers} Anfrage, im März 1803, ob \textsc{Gauss} sich nun für immer an Braunschweig gefesselt fühle, und ob Göttingen nicht mehr auf ihn rechnen könne, antwortet \textsc{Gauss}, dass es vor allem sein Fürst sei, durch den er sich an Braunschweig gebunden fühle, und der einen hohen Sinn für die Kultur der Wissenschaft habe. Er fügt jedoch hinzu »aber derer, die diesen Sinn haben, gibt es nicht viele; nicht alle sind warm für die Begünstigung solcher Wissenschaften. Verhältnisse dieser Art eignen sich mehr für eine mündliche Unterredung als für die Feder.« Es scheint, als ob manche Einflüsse in Braunschweig merkbar geworden sind, die die Fesselung \textsc{Gauss}' an seine Vaterstadt und die damit der Wissenschaft gebrachten finanziellen Opfer als weniger wünschenswert ansahen\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Siehe im folgenden S.~29 und 31.}\endgroup).

\textsc{Gauss}' Wunsch, sich weiter im Beobachten zu üben und dies im besonderen unter \textsc{Zachs} Leitung zu tun, erfüllte sich endlich im Sommer 1803. \textsc{Zach} erhielt vom König von Preussen den Auftrag zu einer Gradmessung, die von der bayrischen Grenze über den Seeberg bei Gotha bis nach Westfalen gehen sollte. Anfang August 1803 ging er auf den Brocken, von wo er fast täglich Pulversignale gab, die von anderen Punkten zum Zwecke von Längenbestimmungen beobachtet wurden, und noch im gleichen Jahre begann er mit der Messung einer Basis von 10000 Toisen im Meridian der Sternwarte auf dem Seeberg. In einem Brief vom 29. Juli 1803 bittet er \textsc{Gauss}, an der Basismessung teilzunehmen. \textsc{Gauss} sollte gemeinsam mit dem Oberappellationsrat Freiherrn v. \textsc{Ende}\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{Dieser hatte sich in Celle eine kleine Privatsternwarte eingerichtet, über die \textsc{Zach} in der M.~C. XXXIII, S.~29 ausführlich berichtet.}\endgroup) von Braunschweig aus die Pulversignale beobachten, zu welchem Zweck \textsc{Zach} ihm einen \textsc{Arnold}schen Chronometer zuschickte; sodann sollte er ihn auf dem Brocken besuchen und mit ihm nach Gotha gehen. \textsc{Zach} berichtet über die Gradmessung in der M.~C. 1804 und im besonderen über die Längen- und Breitenbestimmungen in den Heften Juli bis November, über die Basismessung im Dezemberheft. Im Septemberheft Seite 201 heisst es »der Geheimrat und Vizeregierungspräsident Freiherr v. \textsc{Ende}
\clearpage\SourceLeaf{423}\HistoricalHead{26}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent und Dr. \textsc{Gauss} »beobachteten« in Braunschweig, Wolfenbüttel und Helmstedt«. Näheres darüber findet sich im Oktoberheft 1804 der M. C. (abgedruckt Werke XI, 1, S. 261\,f.); auch schreibt \textsc{Gauss} an \textsc{Olbers} am 12. August 1803: »Meine Zeit ist besonders in den letzten acht Tagen so zersplittert gewesen, dass ich fast nie einiger zusammenhängender Stunden mächtig gewesen bin. Die Hauptursache davon sind meine jetzigen praktisch astronomischen Beschäftigungen. Von \textsc{Zach} befindet sich nämlich jetzt auf dem Brocken und gibt dort fast täglich Signale zu Längenbestimmungen; er hat Herrn \textsc{von Ende} und mir die hiesigen Beobachtungen übertragen und mir zu dieser Absicht einen besonderen \textsc{Arnold}schen Chronometer geschickt. Das sehr ungünstige Wetter und der Umstand, dass ich Sonnenhöhen nicht in meiner Wohnung beobachten kann, erschweren mir die Zeitbestimmung sehr. Aus den am 9. und 10. beobachteten Signalen, die sich nachts (von 9 bis 10 Uhr, von \(10^{\mathrm{m}}\) zu \(10^{\mathrm{m}}\)) äusserst gut mit blossen Augen sehen lassen, kann ich für unsere Länge keinen Schluss ziehen; nach einer gedruckten Disposition der Signale sollten sie \(9^{\mathrm{h}}\,0^{\mathrm{m}}\,0^{\mathrm{s}}\), \(10^{\mathrm{m}}\,0^{\mathrm{s}}\) etc. mittlere Brockenzeit oder nach v. \textsc{Zachs} Angabe \(8^{\mathrm{h}}\,59^{\mathrm{m}}\,32^{\mathrm{s}}\), \(9^{\mathrm{h}}\,9^{\mathrm{m}}\,32^{\mathrm{s}}\) u. s. w. (nach meiner Schätzung vielleicht genauer \(8^{\mathrm{h}}\,59^{\mathrm{m}}\,37^{\mathrm{s}}\)) mittlere Braunschweiger Zeit fallen; allein ich habe sie am 9. um \(9^{\mathrm{h}}\,0^{\mathrm{m}}\,12^{\mathrm{s}}\) etc. und am 10. um \(9^{\mathrm{h}}\,0^{\mathrm{m}}\,8^{\mathrm{s}}{,}5\) beobachtet (von \textsc{Ende} noch \(1\tfrac{1}{2}^{\mathrm{s}}\) später). --- Am 9. habe ich auch Austritt von \(\varepsilon\) Arietis beobachtet\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .

Heute Nachmittag um 9 Uhr haben wir die ersten Tagsignale, allein eben jetzt regnet es in Strömen, und ich zweifle, dass wir etwas davon werden sehen können. Die Nachtsignale werden in Allem 12 mal, die Tagsignale 6 mal gegeben, beide jedesmal 7 Stück, mit \(\tfrac{1}{2}\) Pfund entzündetem Pulver. Wahrscheinlich wird auch noch v. \textsc{Ende} oder wir beide nach Helmstedt gehen, um die Länge und Breite davon festzusetzen. Gegen die Zeit der Abreise \textsc{Zachs} vom Brocken werde ich zu ihm und mit ihm nach Gotha reisen, um der Basismessung mit beizuwohnen.«

Auf dem Brocken machte \textsc{Gauss} die persönliche Bekanntschaft \textsc{Zachs}. Über seine Tätigkeit in Gotha, von wo er erst im Dezember 1803 nach Braunschweig zurückkehrte, ist kaum etwas in Erfahrung zu bringen. Er gibt darüber nur kurze Andeutungen in seinen Briefen an \textsc{Olbers} und \textsc{Harding} vom Dezember 1803 bis Februar 1804 und erwähnt, dass er sich mit dem
\clearpage\SourceLeaf{424}\HistoricalHead{27}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad 1. PERIODE, \SourceUncertain{BRAUNSCHWEIG}{BRAUNS[..]WEIG}.}\HistoricalFoot{}{4*}
\noindent Problem der Zodiake\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. Werke VII, S. 313 f.}\endgroup{} der kleinen Planeten beschäftigt, sonst aber nicht zu theoretischen Arbeiten käme. Anfang Dezember reiste \textsc{Gauss} in Begleitung von \textsc{Zach} von Gotha zurück nach Braunschweig, wo »ein massives Gebäude, das ehedem zum Pulvermagazin gebraucht« war, als »ein vortrefflicher Platz zu einer Sternwarte ausgefunden« wurde. \textsc{Zach} versprach »bald einen detaillierten Plan zur Einrichtung der Sternwarte zu entwerfen«. (Brief an \textsc{Olbers} vom 18. Dezember 1803.)

Inzwischen hatte man in Petersburg noch nicht alle Hoffnung aufgegeben, \textsc{Gauss} doch noch zu gewinnen; er schreibt an \textsc{Olbers} am 17. Juni 1804: »Von Petersburg aus habe ich übrigens wiederholt die freundschaftlichsten Anerbietungen; aber es ist mir gegenwärtig aus mehr als einem Grunde eigentlich selbst recht, dass vor der Hand noch keine Entscheidung nötig ist. Dies alles im engen Vertrauen. Ich freue mich, dass der Bau der Göttingischen Sternwarte, der unglücklichen Zeitumstände ungeachtet, doch noch allgemach fortgeht.«

Dagegen geschah nichts für die Einrichtung der geplanten kleinen Sternwarte in Braunschweig, und auch \textsc{Zach} liess nichts von sich hören; endlich am 15. September 1804 schrieb dieser an \textsc{Gauss}, dass er im nächsten Jahre seine Messungen wiederholen wolle und dabei auf \textsc{Gauss} »Güte und Hilfeleistung rechnet«; er will ihn »reichlich mit Instrumenten, Chronometern, Sextanten, astronomischen Fernrohren u. s. w. versehen«. Vgl. jedoch S. 29 unten.

Für \textsc{Gauss} blieb die Ungewissheit über seine Zukunft bestehen. Auf der einen Seite bestand für ihn die Hoffnung, in Braunschweig eine kleine Sternwarte und eine dauernde und auskömmliche Stellung zu erhalten, in der er von Verpflichtungen, insbesondere von einer Lehrtätigkeit frei war und seinen rein wissenschaftlichen Arbeiten leben konnte. Auf der anderen Seite boten sich ihm mehrere Rufe nach einer angeseheneren, aber weniger Musse lassenden auswärtigen Tätigkeit; denn auch von Petersburg wurden die Versuche, ihn zu gewinnen, fortgesetzt, und ausserdem hatte er einen Ruf nach Landshut erhalten, der allerdings kaum in Betracht kam. Die Ungewissheit über seine Zukunft, die bis in das Jahr 1807 hinein dauerte, verbunden mit dem Wunsche, vor allem der Forschung sich widmen zu können, mag ihn oft bedrückt und
\clearpage\SourceLeaf{425}\HistoricalHead{28}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent beunruhigt haben, umsomehr als er sich im Oktober 1805 mit \textsc{Johanne Osthoff} verheiratet hatte.

Am 29. September 1804, also nur 14 Tage nach dem oben angeführten Briefe, in dem \textsc{Zach} ihn zur Teilnahme an den Vermessungen aufgefordert hatte, schrieb dieser:

»Von der Braunschweiger Sternwarte kann zwischen Ihrem Herzog und mir nicht wieder die Rede sein; denn:

1. Hat mir der Herzog nie einen \textls[120]{bestimmten} und \textls[120]{formellen} Auftrag dazu gegeben; also was geschehen ist, ist per indirectum geschehen.

2. Weiss ich von sicherer Hand, dass mein Besuch in Braunschweig dem Herzog sehr unangenehm war.

Ich weiss auch noch mehrere Sachen, welche hier anzuführen unnötig sind. Soviel ist aber gewiss, dass Ihr Herzog mich ebenso wenig als ich ihn gesucht habe, und dass ich nur aus Missverstand \textls[120]{damals} nach Braunschweig gekommen bin. Ihnen, liebster Freund, muss ich es sub rosa eröffnen, dass ich mich, \textls[120]{rebus sic stantibus}, unmöglich um Ihre Sternwarte bekümmern kann, noch darf. Meine Sache ist es nicht, mich den Grossen, besonders in Dingen, die ihnen unangenehm sind, aufzudringen, mein Prinzip ist vielmehr, mich von ihnen entfernt zu halten. Anderer Leute Absichten formuliere ich aber nie. Ich glaubte, Ihnen, verehrungswürdigster Freund, dies Geständnis schuldig zu sein; ich hielt zehn Monate damit zurück und glaubte schon, wir hätten uns gegenseitig erraten und verstanden. Da Sie mir aber in Ihrem letzten Brief davon Meldung machen, so glaubte ich, Ihnen als Freund und tibi soli diese Erklärung geben zu müssen. Vielleicht befremdet Sie diese ebenso sehr als mich die Entdeckung, dass ich nach Braunschweig ungerufen und \textls[120]{comme un chien dans un jeu de quilles} kam. So was passiert nur einmal. Das zweite Mal ist man schon behutsamer!!«

Hierauf schrieb \textsc{Gauss} an \textsc{Olbers} am 16. Oktober 1804:

»Unser Herzog hat in einer neulich mit Herrn v. \textsc{Zimmermann} gehabten Unterredung ganz aus eigener Bewegung den Vorsatz und Wunsch, hier eine Sternwarte zu errichten, noch sehr bestimmt und fest geäussert und sich über das gänzliche Stillschweigen des Herrn v. \textsc{Zach} sehr empfindlich bezeugt und kaum der Versicherung des Herrn v. \textsc{Zimmermann} glauben können, dass ich
\clearpage\SourceLeaf{426}\HistoricalHead{29}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 1. PERIODE, BRAUNSCHWEIG.}
\tolerance=9999\emergencystretch=6em
\noindent den Herrn v. \textsc{Zach} noch zu wiederholten Malen erinnert habe. Ich selbst befinde mich hierbei in einem wunderlichen Verhältnisse, denn Herr v. \textsc{Zach} seinerseits hat mir nicht undeutlich zu verstehen gegeben, als hege er den Argwohn, ohne Veranlassung des Herzogs hierhergekommen zu sein. Ich bin fast gezwungen anzunehmen, \textls[120]{dass} \penalty0 \textls[120]{ein} \penalty0 \textls[120]{unberufener} \penalty0 \textls[120]{homme} \penalty0 \textls[120]{double} \penalty0 \textls[120]{aus} \penalty0 \textls[120]{unlauteren} \penalty0 \textls[120]{Motiven} \penalty0 \textls[120]{diese} \penalty0 \textls[120]{Insinuation} \penalty0 \textls[120]{gemacht} \penalty0 \textls[120]{habe.} Sie wenigstens, mein teurer Freund, werden mir bloss aufs Wort glauben, dass jene Einbildung durchaus grundlos ist, dass im Grunde ich an der ganzen Angelegenheit durchaus weiter keinen tätigen Anteil genommen habe, als die erste Idee angegeben zu haben, und dass alles, was geschehen ist, \textls[120]{lediglich} vom Herrn v. \textsc{Zach} selbst und vom Herzog herrührt. Mit Gewissheit kann ich nun freilich noch nicht vorhersehen, was für einen Ausgang diese verdriessliche Sache nimmt.

Das Beste scheint mir zu sein, wenn sie sich noch so lange tränierte, bis etwas Bestimmtes von Göttingen aus angetragen werden kann, aber Herrn v. \textsc{Zach} muss ich wegen seines Verdachts notwendig detrompieren, dies bin ich meiner eigenen Ehre schuldig. Ich hoffe indes doch, dass unser Herzog bei rechter Vorstellung der Sache endlich seine Einwilligung geben und mich nicht nötigen werde, einer weit opulentern, sichereren und mit einem grösseren und nützlichern Wirkungskreise verbundenen Lage zu entsagen, als ich möglicherweise hier haben könnte.«

\textsc{Gauss} schien demnach nun das Interesse an dem Bau der Sternwarte verloren zu haben und auf den Ruf nach Göttingen seine Hoffnung zu setzen. Im Juni 1804 war \textsc{Seyffer} nach Landshut berufen worden; man wollte darum \textsc{Harding} als ausserordentlichen Professor und als Inspektor der Sternwarte nach Göttingen berufen, was auch im Herbst 1805 geschah. Die Leitung der Sternwarte dachte man \textsc{Gauss} zu übertragen; ihr Bau jedoch wurde durch die politischen Verhältnisse, wenn auch nicht ganz abgebrochen, so doch ungebührlich in die Länge gezogen.

Der Briefwechsel mit \textsc{Zach} ruhte bis Ende 1805 gänzlich; \textsc{Zachs} Messungen wurden zwar fortgesetzt, jedoch gab er keine Pulversignale auf dem Brocken und \textsc{Gauss} nahm nicht an den Messungen teil. Ein grosser Teil seiner Zeit wurde durch die langwierigen Rechnungen zu den Störungen der Ceres in Anspruch genommen (Werke VII, S. 402 f.).
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{427}\HistoricalHead{30}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
Nachdem in einem neuen Gespräch des Herzogs mit \textsc{Zimmermann} sich in der Tat herausgestellt hatte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. Brief von \textsc{Gauss} an \textsc{Olbers} vom 21. Dezember 1804.}\endgroup, dass ein Unberufener, dessen Name nicht genannt wird, sich eingemischt und \textsc{Zach} mistrauisch gemacht hatte, kam die Frage des Baues der Braunschweiger Sternwarte nochmals in Fluss, wie sich aus einem Briefe \textsc{Zachs} an \textsc{Gauss} vom 28. Mai 1806 ergibt, in dem es heisst: »Wahrscheinlich werden nun alle meine Risse und Vorschläge zu Ihrer neuen Sternwarte in Ihren Händen sein. Ich wünsche nur, dass alles Ihren Beifall erhalten möge. Die Hauptsache scheint mir gegenwärtig diese zu sein, dass Ihr Durchlauchtiger Herzog nur vorerst den Bau bewillige und die nötigen Fonds dazu anweise. Sind die Bauanschläge nach meinen überschickten Rissen nun einmal gemacht und der Bau wirklich dekretiert, so kann man immer noch, selbst während des Baues, diejenigen Modifikationen anbringen, welche Sie etwa dabei vorzuschlagen hätten. Zur Einrichtung des Erdgeschosses und zur Anlegung der Treppe muss ohnehin ein eigner Riss gefertigt werden, welcher ganz von den Bequemlichkeiten abhängt, welche Sie darin angebracht wissen wollen; daher ich mich auch in dieses Detail garnicht eingelassen habe, so wie ich auch den Punkt wegen Ihrer Wohnung ganz übergangen habe, welche man Ihnen doch in der Nähe der Sternwarte entweder erbauen oder irgend ein Privathaus, das in der Nähe steht, dazu einrichten und bestimmen muss, damit der Observator seine \textls[120]{beständige} annexe Wohnung habe und nicht von der Caprice seines Mietherrn abhänge, welcher ihm diese Wohnung nach Gutdünken aufkündigen kann. Meines Erachtens müsste diese Wohnung ein fürstliches, zur Sternwarte gehöriges Eigentum sein, welches zum permanenten Quartier des Observators bestimmt sein müsse: so wie es z.\,B. in Berlin ist, wo Herr \textsc{Bernoulli}, nachher Herr \textsc{Bode} ein königliches Haus der Sternwarte gegenüber bewohnen. Vielleicht hat Ihr Herzog auf dem Gänsewinkel ein Haus, das sich dazu schickt; wo nicht, so kauft oder baut dieser reiche Herzog eines. Es trägt zur Verschönerung der Stadt bei und er stiftet seines grossen Namens ewiges Gedächtnis im Himmel so wie auch auf Erden. Amen, so wird es auch sein!«

Über die wirkliche Sachlage gibt folgende Stelle aus einem Briefe an \textsc{Harding} vom 30. Juli 1806, der wohl unter dem Eindruck der Aussicht auf die Göttinger Berufung geschrieben ist, Aufschluss:
\clearpage\SourceLeaf{428}\HistoricalHead{31}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad 1. PERIODE, BRAUNSCHWEIG.}
»Was unsere neue Sternwarte betrifft, so haben Sie davon eine nicht richtige Vorstellung. Ihnen darüber eine vollständige Aufklärung zu geben, würde sich eher für eine mündliche Unterredung als für einen Brief eignen. Hier will ich also nur zwei Fakta berühren:

1) Was den \textls[120]{Bau} betrifft, den Sie für dekretiert und vielleicht schon angefangen halten, so ist dieses keineswegs der Fall. Es ist allerdings ein \textls[120]{Plan} gezeichnet, dieser dem Baumeister übergeben, von ihm in architektonischer Hinsicht abgeändert und die Kosten angeschlagen. Was aber \textls[120]{ausserdem} geschehen ist, ist bloss etwas negatives, nämlich die Äusserung, \textls[120]{dass} der Bau wegen vieler anderer nötiger Bauten wohl \textls[120]{nicht} vor künftigem Frühjahre würde anfangen können (ohne deswegen zu versprechen, \textls[120]{dass} er alsdann anfangen werde; diejenigen, die einen solchen Bau nicht wünschen, werden im künftigen Frühjahre leicht auch wieder andere nötige Bauten wissen).

2) Was die \textls[120]{Instrumente} betrifft, so ist allerdings Befehl gegeben, mit den Erben des Grafen \textsc{Hahn}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Über die im Juli 1806 zum Verkauf stehende wertvolle Sammlung des Grafen \textsc{Friedrich Hahn} siehe Monatl. Corr. 1806, S. 285. --- Die Königsberger Sternwarte erhielt daraus bei \textsc{Bessel}s Berufung (1810) den 25-zölligen Kreis von \textsc{Cary} und andere Instrumente; vgl. \textsc{Joh. A. Repsold}, \textit{Zur Geschichte der astronomischen Messwerkzeuge}, I. Band, Leipzig 1908, S. 118. --- \textsc{Brdl.}}\endgroup{} in Unterhandlung zu treten; allein dies wird, wie ich mit höchster Wahrscheinlichkeit versichern kann, zu \textls[120]{Nichts} führen. Denn \textls[120]{erstens} sollen alle Instrumente zusammen verkauft werden und sogar alle physikalischen und chemischen mit dabei bleiben. Mit allem diesen Wesen ist aber garnichts gedient, und es sind eigentlich nur ein paar Nummern darunter, die ich haben möchte; \textls[120]{zweitens} das einzige Instrument, an dessen Besitz mir wirklich viel gelegen wäre, nämlich der 3\,füssige Dollond, soll \textls[120]{garnicht} mit verkauft werden; \textls[120]{drittens} hat Herr v. \textsc{Zach} auch sehr dagegen geraten. --- Von der Absicht, neue Instrumente in England zu bestellen, ist aber noch garnicht die Rede gewesen; ich habe zwar durch Herrn v. \textsc{Zach} ein 5\,füssiges Achromat bestellt, aber für meine eigene Rechnung.

Überhaupt werde ich diese ganze Angelegenheit, an deren Veranlassung ich ganz und gar keinen Anteil habe, ihren Gang gehen lassen, ohne sie weder zu hindern noch zu urgieren; denn dass das Ganze das würde, was \textls[120]{ganz} meinen Wünschen entspräche, dazu habe ich wenig Hoffnung; ich meine, dass die Sternwarte mit \textls[120]{allen} zur heutigen Astronomie nötigen Instrumenten
\clearpage\SourceLeaf{429}\HistoricalHead{32}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent von der \textls[120]{ersten} Güte versehen und dem Direktor eine anständige perennierende Wohnung unmittelbar an der Sternwarte gebaut würde, kurz, dass es so würde, wie der Plan war, es in Göttingen zu machen. Lassen Sie indess alles obige, was ich Ihnen nur im engsten Vertrauen schrieb, ganz unter uns beiden bleiben; nur \textsc{Heyne} können Sie gelegentlich sub rosa einen Wink davon geben.

Der, den Sie mir als Gehülfen schon beigeordnet glaubten, ist Herr \textsc{Bartels}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Der frühere Hilfslehrer an der von \textsc{Gauss} besuchten \textsc{Büttner}schen Schule, der \textsc{Gauss} bei seinen ersten mathematischen Studien unterstützte. Vergl. \textsc{Hänselmann}, \textit{K. F. Gauss, Zwölf Kapitel aus seinem Leben,} Leipzig 1878, S. 18. L. \textsc{Schlesinger}, \textit{Der junge Gauss,} Nachrichten der Giessener Hochschulgesellschaft, Bd. 5, Heft 3, 1927, S. 30. --- \textsc{Brdl}.}\endgroup, ein geborener Braunschweiger, der einen Ruf nach Kasan hatte.«

Im weiteren Verlaufe des Unglücksjahrs 1806 ruhten alle Verhandlungen; der Herzog erlag im Oktober 1806 seinen im Felde erhaltenen Verwundungen.

Zu Anfang des Jahres 1807 erneuerte man von Petersburg aus nochmals den Versuch, \textsc{Gauss} zu gewinnen, und im April dieses Jahres erhielt er von \textsc{Heyne} die Anfrage\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Brief von \textsc{Heyne} an \textsc{Gauss} vom 12. April 1807, vorhanden im \textsc{Gauss}archiv.}\endgroup, ob er »Göttingen als einen Zufluchtsort betrachten wolle, so lange bis die schrecklichen und noch mehr Schrecklicheres drohenden Zeiten«, die eine regelrechte Berufung unmöglich machten, vorüber wären. Er stellt ihm eine Anstellung und Besoldung von etwa 600 Rtl. in Aussicht, so lange bis er entweder einen vorteilhafteren Ruf erhalten oder in Hannover die Ordnung wiederhergestellt sei, so dass das Gehalt auf 1000 Rtl. erhöht werden könne. \textsc{Gauss} zog darüber \textsc{Olbers} ins Vertrauen in einem Brief, der verloren ist, und \textsc{Olbers} antwortet ihm in einem Briefe vom 21./22. April, dass er nicht mit einem Gehalte unter 1000 Taler annehmen dürfe. Endlich im August 1807 trat die Entscheidung ein, indem \textsc{Gauss} den endgiltigen Ruf nach Göttingen erhielt, den er annahm.

\begin{center}\rule{6em}{0.4pt}\end{center}

Im einzelnen ist über \textsc{Gauss}' Beobachtungstätigkeit in Braunschweig und die von ihm benutzten Instrumente folgendes zu berichten: Am 10. August 1802 schrieb \textsc{Zach} an \textsc{Gauss}, dem er im März dieses Jahres einen Sextanten geliehen hatte (siehe Seite 20): »Im nächsten Heft wünschte ich einiges aus Ihren Briefen von Ihren Beobachtungen mit dem Sextanten, Vergleichung der Uhren etc. im Auszug mitzuteilen. Besonders möchte ich Ihr Uhrenre-%
\clearpage\SourceLeaf{430}\HistoricalHead{33}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad 1. PERIODE, BRAUNSCHWEIG.}\HistoricalFoot{XI\,2 Abh. 3.}{5}
\noindent gister von der \textsc{Auch}schen Uhr mitteilen, damit andere Liebhaber auch ein drittes Urteil darüber hören und es dem braven Künstler zur Empfehlung gereichen kann. Haben Sie daher noch einige Beobachtungen von Polhöhen oder Fortsetzung des Gangs der Uhren bei der gegenwärtigen grossen Hitze zur Hand, so bitte ich gehorsamst darum«. \textsc{Gauss}, der in den verlorenen Briefen an \textsc{Zach} häufig über seine Beobachtungen berichtet zu haben scheint, ist jedoch diesem Wunsche nicht nachgekommen, wenigstens ist die erste Beobachtung von \textsc{Gauss}, die in der Monatl. Corresp. veröffentlicht ist, die des Merkurdurchgangs vom 9. Nov. 1802 (astronomisch Nov. 8, Werke VI, S. 231, wo das Datum falsch abgedruckt ist). Er machte diese Beobachtungen mit »einem von \textsc{Baumann} verfertigten zweifüssigen Achromaten«; dies ist wahrscheinlich das im Briefe von \textsc{Lecoq} vom 13. April 1799 oben Seite 9 erwähnte Teleskop des Carolinums, da \textsc{Gauss} im Dezember 1803 noch kein eigenes achromatisches Fernrohr besass\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. Brief an \textsc{Olbers} vom 18. Dezember 1803 auf Seite 34.}\endgroup. Er schreibt an \textsc{Olbers} am 8. April 1803: »Ich gewinne die ausübende Astronomie und was damit zusammenhängt immer lieber. Ich habe diese Zeit hindurch an dem Mars einige Probeversuche in kreismikrometrischen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Als Kreismikrometer diente in jener Zeit der Rand des Gesichtsfeldes nach der Methode von \textsc{Boscovich} oder \textsc{Lacaille}. Vergl. R. \textsc{Wolf}, \textit{Geschichte der Astronomie}, S. 591, wo aber übersehen ist, dass \textsc{Gauss} und noch weit mehr \textsc{Olbers} reichlichen Gebrauch von dieser Methode machten; \textsc{Ambronn}, \textit{Handbuch der astronomischen Instrumentenkunde}, Bd. II, Seite 513; siehe auch unten S. 40. --- \textsc{Brdl.}}\endgroup{} Bestimmungen gemacht, die freilich vorerst nur mittelmässig ausgefallen sind; aber ich sehe doch ein, dass man mit einem besseren und fester stehenden Fernrohre, als das von mir gebrauchte ist, und nach hinlänglicher Übung recht gute Beobachtungen auf diese Weise machen kann. Ich vermute aber doch, dass Sie manche eigentümliche Kunstgriffe und Vorteile dabei haben müssen. Dieser Tage habe ich bei dem jetzigen heiteren Wetter verschiedentlich Winkelmessungen um Braunschweig herum mit meinem Sextanten gemacht (Freund \textsc{Zach} hat mir ihn ganz überlassen), und aus hiesiger Gegend schon eine grosse Anzahl Punkte niedergelegt; ich wundere mich selbst über die grosse Genauigkeit, die dabei erlangt wird, ungeachtet ich meine Winkel in Ermangelung eines Instruments zum Höhenmessen gar nicht auf den Horizont reduziere und viele Standpunkte habe, wo kein Objekt befindlich ist, nach dem ich wieder visieren kann. Ich
\clearpage\SourceLeaf{431}\HistoricalHead{34}{L}{MARTIN BRBNDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent habe den Plan, einst das ganze Land mit einem Dreiecksnetz zu beziehen, wozu meine jetzigen Messungen nur eine Vorübung sind. Das Braunschweigische Land ist zwar schon ehedem vom seligen Major \textsc{Gerlach}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Friedrich Wilhelm Anton Gerlach} (1728---1802) war zuletzt Lehrer an der österr. Ingenieur-Akademie zu Gumpendorf bei Wien. --- \textsc{Brdl.}}\endgroup{} vermessen, allein welcher Genauigkeit seine bisher ungestochene Karte fähig sein kann, wird man daraus schliessen können, dass er nur ein gewöhnliches Astrolabium und Kette, oder, wie einige behaupten, auch dies nicht einmal, sondern nur Messtisch und Schritte gebraucht hat. Eine hinlängliche Anzahl trigonometrisch bestimmter Punkte, mit seinem Detail verbunden, müssen zu einer guten Karte dienen können. Ich wünsche sehr, mich nach und nach mit einem guten Vorrat von optischen Werkzeugen zu versehen. An einem Orte wie Bremen fällt wohl öfters Gelegenheit zu dergleichen vor, und Sie verbänden mich sehr, wenn Sie dann meiner dabei gedächten. Ich sehe gar nicht auf den Preis. Besonders wünschte ich zu acquirieren 1. ein gutes astronomisches Achromat, hinreichend, um Sternbedeckungen, Finsternisse etc. zu beobachten und kreismikrometrischen Messungen zu dienen, 2. ein gutes terrestrisches Achromat, um entlegene Gegenstände, die man im Fernrohr des Sextanten nur \textls[120]{sehen} kann, erkennen und unterscheiden zu können, 3. Kometensucher, um sich in einer Himmelsgegend leichter orientieren zu können, 4. noch einen \textls[120]{kleinen} etwa 4- oder 5-zölligen Sextanten, der sich ohne fremde Beihilfe leicht transportieren lässt.« Und am 18. Dez. 1803: »Von dem vortrefflicher Künstler \textsc{Schröder} in Gotha habe ich einen (nicht achromatischen) Kometensucher erhalten, der, so viel ich bei der flüchtigen Prüfung beurteilen kann, die der seit drei Wochen fast beständig bedeckte Himmel erlaubt hat, sehr gut ist. Ich bin jetzt in meiner gegenwärtigen Wohnung so eingerichtet, dass ich die meisten laufenden Beobachtungen werde mitmachen können. Nur ein eigenes achromatisches Fernrohr fehlt mir noch; ich hoffe aber vor der Hand diesem Mangel durch ein erborgtes\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vermutlich das auf S. 9 und 33 bereits erwähnte des Carolinums. --- \textsc{Brdl.}}\endgroup{} abhelfen zu können. In einem Observationszimmer habe ich wenigstens nach Osten und Süden eine herrliche Aussicht.«

Im Februar 1804 fand sich für \textsc{Gauss} Gelegenheit, ein schönes Spiegelteleskop anzuschaffen.
\clearpage\SourceLeaf{432}\HistoricalHead{35}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 1. PERIODE, BRAUNSCHWEIG.}\HistoricalFoot{}{5*}
In Lilienthal hatte nämlich \textsc{Schröter} seinen Gärtner \textsc{Gefken} durch \textsc{Schrader}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\textsc{Johann Gottlieb Friedrich Schrader}, geb. zu Salzdahlum bei Wolfenbüttel, 1762 oder 63, gest. in St. Petersburg nach 1819. Über seinen längeren Aufenthalt in Lilienthal, wo er mehrere Spiegel herstellte, vgl. \textsc{Joh. A. Repsold}, \textit{Zur Geschichte der astronomischen Messwerkzeuge}, Band I, S. 93.}\endgroup, den bekannten Hersteller von Spiegeln für Reflektoren, im Schleifen dieser unterrichten lassen. \textsc{Harding} machte \textsc{Gauss} in einem Briefe vom 28. Januar 1804 auf einen Spiegel, den \textsc{Gefken} gerade hergestellt hatte und den zu verkaufen er bereit war, aufmerksam. Der Herzog bewilligte den Ankauf des Spiegels mit Rücksicht auf die in Braunschweig einzurichtende Sternwarte. Über ihn äusserte sich \textsc{Harding} in einem Brief an \textsc{Gauss} vom 9. März 1804 folgendermassen: »Sie erhalten den schönen 10-füssigen Spiegel für Ihre künftige Sternwarte! ich hatte ihn längst für mich selbst gekauft; da aber Ihr Herzog ihn für ein so schönes Institut bestimmt hat, so trete ich ihn willig dazu ab. In keinem andern Falle würde ich ihn hingeben, denn er ist wahrlich ein Meisterstück, und verdient es, in Ihrem künftigen Tempel zu paradieren. Sie würden von \textsc{Herschel} keinen bessern erhalten können. Er hat bei einer Brennweite von nur 10 Fuss einen verhältlich sehr grossen Durchmesser von 11 Zoll und gehört mithin unter die Seltenheiten, da solche Verhältnisse nur selten gewählt werden, indem die richtige Figur dabei zu erhalten eine schwere Aufgabe ist. Sie werden gewiss tausendfältiges Vergnügen durch dieses Teleskop geniessen, wozu ich im Voraus gratuliere.«

Der Spiegel traf Ende April 1804 in Braunschweig ein, wurde aber für \textsc{Gauss} eine Quelle vieler Unannehmlichkeiten. \textsc{Gauss} hatte die Montierung dem Mechaniker \textsc{Rudloff} in Wolfenbüttel, die Herstellung der Okulare und des Suchers \textsc{Schröder} in Gotha in Auftrag gegeben. Beide verzögerten ihre Arbeit ungewöhnlich lange und der von \textsc{Rudloff} geforderte übermässige Preis versetzte ihn dem Herzog gegenüber in eine peinliche Lage.

Als der Spiegel endlich im Mai 1806 gebrauchsfähig schien, bemerkte \textsc{Gauss}, dass er sehr schlechte Bilder\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Brief von \textsc{Gauss} an \textsc{Harding} vom 25. Mai 1806; der Briefwechsel \textsc{Gauss-Harding} befindet sich in der Urschrift im \textsc{Gauss}archiv.}\endgroup{} gab, als deren Ursache \textsc{Harding} im September desselben Jahres bei einem Besuch in Braunschweig feststellte, dass der Spiegel sich verzogen hatte. \textsc{Harding} nahm ihn deshalb nochmals nach Lilienthal mit, wo dieser Fehler ohne Schwierigkeit behoben wurde. Aber
\clearpage\SourceLeaf{433}\HistoricalHead{36}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent ehe er von dort zurückkam, war \textsc{Gauss}' Berufung nach Göttingen zu Stande gekommen und dieser hatte schliesslich noch den Verdruss, dass das schöne Instrument auf einen Antrag von \textsc{Gelpke}\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup) vom 10. Oktober 1807 dem Collegium Carolinum zum Gebrauch beim Unterricht überwiesen wurde. Auf den kurzen Befehl, das Instrument abzuliefern, der ihm vom Ministerium noch am gleichen Tage zuging, berichtete \textsc{Gauss} wie folgt in einem an den Geheimrat von \textsc{Wolffradt} gerichteten Brief:\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Über diesen Mann berichtet \textsc{Hänselmann}, \textit{K. F. Gauss, Zwölf Kapitel aus seinem Leben,} S. 83. Am Collegium Carolinum hielt seit einiger Zeit Dr. \textsc{August Heinrich Christian Gelpke}, Subkonrektor des Martineums, astronomische Vorlesungen. Ein komischer Herr: wenn in späteren Jahren seine Zuhörer ihm unermüdlich die Neckfrage nach den drei grössten Astronomen vorlegten, nannte er \textsc{Keppler} und \textsc{La Place}, den dritten namhaft zu machen, verbot ihm seine Bescheidenheit. Dieser Mann war es, der sich am 10. Oktober 1807 an ein Mitglied der interimistischen Landesregierung, Geheimrat v. \textsc{Wolffradt}, mit der Bitte wandte, ihm zum Besten jener seiner Vorlesungen das zehnfüssige \textsc{Newton}sche Teleskop zukommen zu lassen »welches der Dr. \textsc{Gauss} nur als ein von Sr. Durchlaucht dem verstorbenen Herzoge geliehenes Gut besitzt, wie ich gehört habe, und der in diesen Tagen von hier nach Göttingen abreist«.}\endgroup

»Es ist mir gestern von Seiten des Hohen Ministerii ein Reskript zugekommen, welchem zufolge ich das in meinen Händen sich befindende Spiegelteleskop an die mir von dem Konzilium des Collegii Carolini anzuzeigende Person abgeben soll. Ich bin bereit, den Befehlen des Hohen Ministerii Folge zu leisten: inzwischen würde ich glauben, meinen Pflichten sowohl gegen mein mir ewig teures Vaterland als gegen die Wissenschaften zuwider zu handeln, wenn ich unterliesse, Ewr. Exzellenz untertänigst auf einige Umstände aufmerksam zu machen, die dem Hohen Ministerium nicht bekannt sein konnten, und sonst vielleicht Dessen Absichten wegen des künftigen Gebrauchs jenes Instruments modifiziert haben würden, umsomehr da ich persönlich dabei garnicht interessiert bin. Ich nehme mir daher die Freiheit, Ewr. Exzellenz kostbare Zeit auf einige Minuten wegen dieses Gegenstandes in Anspruch zu nehmen: um dabei ganz verständlich zu sein, muss ich auch einige frühere Umstände berühren.

Im Jahre 1804 erhielt ich aus Lilienthal die Nachricht, dass dort ein 10-füssiger Teleskopspiegel, dessen Vortrefflichkeit man ungemein rühmte, feil sei; des Höchstseligen Herzogs Durchlaucht, der zufälligerweise davon hörte, gab Befehl, solchen für die damals intendierte Sternwarte anzukaufen. Dies geschah, der Spiegel kam hier an, und mir wurde der Auftrag gegeben, die
\clearpage\SourceLeaf{434}\HistoricalHead{37}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 1. PERIODE, BRAUNSCHWEIG.}
\noindent Montierung desselben besorgen zu lassen. Ich habe dies teils durch den Mechaniker \textsc{Rudloff} in Wolfenbüttel, teils durch \textsc{Schröder} in Gotha ausführen lassen; beider Arbeit ist zu meiner Zufriedenheit ausgefallen.

Diese durch mancherlei Hindernisse verzögerte Arbeit war erst im Sommer 1806 ganz vollendet. Indess fand ich dann bei dem Instrumente die gehoffte grosse Wirkung \textls[120]{nicht}, und erst nach vielen vergeblichen mühsamen Versuchen musste ich doch zuletzt auf die Überzeugung kommen, dass der Spiegel in seiner dermaligen Beschaffenheit das nicht leiste, was er sollte, und notwendig erst noch einmal durch die Hände des Künstlers gehen müsse, wenn das Instrument brauchbar und des Namens seines berühmten Verfertigers würdig sein sollte. Allein da bald nachher die bekannten Ereignisse eintraten, so glaubte ich nicht, dass es damals der Zeitpunkt sei, diese Sache in Anregung zu bringen, indem ich teils fürchtete, dass dies noch erhebliche Kosten machen würde, teils auch die Aussicht verschwunden war, dass das Instrument bald auf den rechten Platz kommen würde. So hat also diese Sache geruht, bis vor einem Monate, wo der Professor \textsc{Harding} aus Göttingen --- eben der, welcher vor 3 Jahren aus Lilienthal den Spiegel uns angerühmt und geschickt hatte --- mich hier besuchte und sich selbst von der damaligen Unvollkommenheit des Spiegels überzeugte. Die Ursache derselben ist auch ausgemittelt; ich würde zu weitläufig werden und Ewr. Exzellenz ermüden, wenn ich dieselbe hier entwickeln wollte; ich bemerke also nur, dass der Spiegel sich \textls[120]{verzogen} hatte, und zwar infolge einer Einrichtung, deren Schädlichkeit der Verfertiger vor 3 Jahren noch nicht in dem Grade kannte, daher derselbe auch als ganz unschuldig angesehen werden muss, so wie die Versicherung von Männern wie \textsc{Schröter} und \textsc{Harding} keinen Zweifel lassen, dass der Spiegel anfangs so vortrefflich wirklich war, als sie rühmten. Da nun Professor \textsc{Harding} gerade von hier nach Lilienthal reiste, so glaubte ich, dass nie eine erwünschtere Gelegenheit kommen könnte, damit der Künstler unter Herrn \textsc{Hardings} Augen den Fehler redressierte, und ich so in Stand gesetzt würde, bei meiner Abreise von hier ein vollkommenes Instrument abzuliefern. Ich trug also um so weniger Bedenken, in diesem Zeitpunkte den Spiegel nach Lilienthal zum Umschleifen zu schicken, da Herr Professor \textsc{Harding} glaubte, der Künstler werde diese Arbeit Ehrenhalber übernehmen.

Vor ein paar Tagen habe ich nun durch einen Brief des Herrn Professor
\clearpage\SourceLeaf{435}\HistoricalHead{38}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent\textsc{Harding} die angenehme Nachricht erhalten, dass es dem Künstler vollkommen gelungen ist, dem Spiegel seine ursprüngliche Vollkommenheit wiederzugeben; man hat auch auf der berühmten Lilienthaler Sternwarte Proben damit angestellt, die zu beweisen scheinen, dass jetzt das Instrument von einer Vollkommenheit sein wird, dass wenige in Deutschland ihm gleichkommen. Ein solches Instrument würde die erste Sternwarte zieren. Da der Künstler nun auch die oben erwähnte fehlerhafte Einrichtung durch Schaden belehrt nicht wieder anbringen wird, so wird eine neue Krümmung des Spiegels nicht zu besorgen sein. In ein paar Wochen wird der Spiegel wieder hier sein, vielleicht auch schon in wenigen Tagen.

Ewr. Exzellenz sehen hieraus, dass ich in diesem Augenblick zur Ablieferung des Instruments noch nicht im Stande bin: ich gebe indess mein Wort, dass es vor meiner Abreise auf alle Fälle geschehen kann und soll. \textls[120]{Meine} Idee ging dahin, wenn ich den Spiegel zurückhaben und von dem Werte des Instruments selbst Proben gesehen haben würde, den Vorschlag zu tun, dass ein so prachtvolles, seltenes und für den ersten Unterricht unwissender Anfänger viel zu herrliches Instrument, dessengleichen in ganz Deutschland wohl nur in Lilienthal sein möchte, der Universität Helmstedt geschenkt werden möchte, wo es bei dem rühmlichst bekannten Hofrat \textsc{Pfaff} in \textls[120]{würdige} Hände kommen und bei vorfallenden Gelegenheiten auch zum Besten der Wissenschaft selbst gebraucht werden könnte. Wieviel bei einem so kostbaren Instrument auf eine schonende vorsichtige Behandlung ankomme, brauche ich nicht zu erwähnen.

Ich habe es für meine Pflicht gehalten, Ewr. Exzellenz auf den hohen Wert, den dieses Werkzeug nun hoffentlich erhalten haben wird, aufmerksam zu machen: ich würde mir Vorwürfe machen, wenn \textls[120]{ich} durch Stillschweigen gewissermassen schuld wäre, dass es nicht so gebraucht würde, wie es sollte, und wie das wissenschaftliche Publikum, das die Existenz eines solchen Instruments kennt, erwartet. Übrigens aber unterwerfe ich die ganze Angelegenheit dem weisen Ermessen eines Hohen Ministerii und werde das Instrument demjenigen gewissenhaft extradieren, der dazu sich legitimieren wird. Sollten Ewr. Exzellenz noch mündliche Verabredung darüber treffen wollen, so bin ich gern zu Befehl.«

Indessen wurde dieser von \textsc{Gauss} erstattete Bericht ad acta gelegt und
\clearpage\SourceLeaf{436}\HistoricalHead{39}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 1. PERIODE, BRAUNSCHWEIG.}
\noindent das Instrument anscheinend doch an das Collegium Carolinum abgeliefert, da dies vielleicht schon versprochen war. Man vergleiche noch die Briefe von \textsc{Gauss} an \textsc{Bessel} vom 24. Juli 1807 und an \textsc{Olbers} vom 2. Juli 1805, 6. und 29. Oktober 1807; in letzterem sagt \textsc{Gauss}: »Es ist leicht möglich, dass dies Instrument nach meiner Abreise hier in sehr schlechte Hände kommt.«

Ausser den bereits genannten Instrumenten erwähnt \textsc{Gauss} in dem Briefe an \textsc{Olbers} vom 21. September 1804 (vergl. auch Werke VI, S. 248, 251 und 270) ein von ihm als sehr gut bezeichnetes \textsc{Short}sches Spiegelteleskop, das er vom 15. dieses Monats an benutzte und über dessen Herkunft sich nichts feststellen lässt; daneben erwarb er im Jahre 1805 ein \textsc{Ramsden}sches Fernrohr von etwas über \(2\frac{1}{2}\) Fuss Fokallänge (vergl. Brief an \textsc{Olbers} vom 10. Mai 1805). Er berichtet auch an \textsc{Olbers} am 30. Juli 1806, dass er durch \textsc{Zach} ein fünffüssiges Achromat in England auf seine Rechnung bestellt habe, worauf ihm \textsc{Olbers} antwortete, dass er auf \textsc{Zachs} Bestellung des Fernrohrs nicht zu sehr rechnen soll, er habe selbst schon vor 4 Jahren ein solches bestellt, und nichts erhalten.

Im einzelnen schreibt er an \textsc{Olbers} über diese Instrumente am 16. Oktober 1804: »Ich beobachte bei Mondschein \textls[120]{weit} besser als bei ganz dunkeln Nächten. Mit dem lichtstarken \textsc{Short} sehe ich auch bei dem hellsten Mondschein Sterne 9. Grösse ohne Mühe; und wenn ich das Gesichtsfeld mit seinen Grenzen vor mir sehe, so scheint das Auge viel weniger zu ermüden, als wenn ich bloss in schwarze Finsterniss sehe. Haben Sie diese Bemerkung nicht gemacht, oder sehen Sie vielleicht mit Ihrem herrlichen \textsc{Dollond} auch in mondlosen Nächten doch den Umfang des Gesichtsfeldes?« und am 25. September 1804: »Mein Kometensucher, womit ich ihn\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Den Planeten Juno. --- \textsc{Brdl}.}\endgroup{} jetzt wieder sehr gut sehe, da der Mond weiter weg ist (nur am 17., 18. und 21. ging es nicht), kommt mir bei Richtung des Teleskopes, dessen Sucher gänzlich unbrauchbar und dessen Gesichtsfeld nur \(25'\,50''\) hält, vortrefflich zu statten. Ich brauche fast nicht mehr Zeit, den kleinen Stern ins Feld zu bekommen, als wenn es der Mond wäre.«

Mit den ihm zur Verfügung stehenden Instrumenten beobachtete \textsc{Gauss} ausser dem bereits oben S. 9 erwähnten Merkurdurchgang im Jahre 1802 (Werke
\clearpage\SourceLeaf{437}\HistoricalHead{40}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent VI, S. 231) und einzelnen Sternbedeckungen (Werke VI, S. 258) vielfach die Planeten Ceres, Pallas, Juno, Vesta, sowie den Kometen 1806 I (\textsc{Biela}).

Als Kreismikrometer diente zu jener Zeit nach den von \textsc{Lacaille} und \textsc{Boscovich} (um 1740) gemachten Vorschlägen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\textsc{Wolf}, \textit{Handbuch der Astronomie}, Zürich 1892, Bd. II, S. 129; \textsc{Ambronn}, \textit{Handbuch der astronomischen Instrumentenkunde}, Bd. II, Berlin 1899, S. 513.}\endgroup{} der Rand des Gesichtsfeldes. Etwa 60 Jahre später verbesserten \textsc{Köhler} und J. G. \textsc{Repsold} die Beobachtungsmethode durch einen in der Brennebene aufgespannten Messingring\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup. Besonders ausgebildet wurde die Methode durch die zahlreichen Beobachtungen von \textsc{Olbers}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Vergl. \textsc{Bessel}, \textit{Über das Kreismikrometer}, M. C. Bd. XXIV, November 1811, S. 446, sowie die Briefe von \textsc{Bessel} an \textsc{Gauss} vom 10. Dezember 1807, von \textsc{Olbers} an \textsc{Gauss} vom 12. März und 27. Mai 1807, vom 16. Februar 1821 und besonders die Briefe von \textsc{Olbers} an \textsc{Bessel} vom 5. Januar 1807 und vom 9. März 1812.}\endgroup. der ausser dem an vier Fäden befestigten Ringe sich auch einer durch den Kreis gehenden Barre\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\endgroup{} bediente. Das erste Mikrometer in der heute üblichen Form verfertigte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup{} \textsc{Fraunhofer} 1821. --- \textsc{Gauss} scheint jedoch bei seinen Beobachtungen bis in spätere Zeit den Rand des Gesichtsfeldes benutzt zu haben, wie die Notizen im Nachlass und an anderen Stellen bestätigen. Erst in späterer Zeit, Januar 1844 oder etwas früher, erhielt die Göttinger Sternwarte ein \textsc{Merz}sches 6-füssiges Fernrohr mit einem Ringmikrometer mit mehreren Ringen. Notizen darüber finden sich im Nachlass im Beobachtungsbuch Pf, S. 59.

Eine Kreismikrometerbeobachtung der Ceres gelang \textsc{Gauss} zum erstenmale am 29. August 1804 (vergl. Brief an \textsc{Olbers} vom 7. September). Ausser dieser beobachtete er im September des genannten Jahres die eben von \textsc{Harding} entdeckte Juno und zwar sehr fleissig, zunächst bis zum 28. dieses Monats. Dann nahm er davon Abstand, weil ausser den \textsc{Olbers}schen auch noch gute Meridianbeobachtungen, namentlich von \textsc{Zach}, vorlagen. Erst als im November die Beobachtungen der Juno spärlicher wurden, beobachtete er sie am 4. Dezember und später einigemale bis zum 20. Februar, wo sie schon sehr lichtschwach war. \textsc{Zach} erwähnt in der Monatl. Corresp. (Werke VI, S. 263) dass diese Beobachtung überhaupt die letzte in der Opposition war; am gleichen Tage wurde Juno aber auch von \textsc{Olbers} beobachtet. Von der Vesta erhielt \textsc{Gauss} sofort nach der Entdeckung einige Beobachtungen, die
\clearpage\SourceLeaf{438}\HistoricalHead{41}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 2. PERIODE, GÖTTINGEN 1807---1813.}\HistoricalFoot{XI\,2 Abh. 3.}{6}
\noindent er zu seiner ersten Bahnbestimmung benutzte. Seine Braunschweiger Beobachtungen der Pallas fallen in die Jahre 1806 und 1807.

\textsc{Gauss}' Tafeln für Nutation und Aberration sind im Jahre 1804 entstanden, wie er im September an \textsc{Olbers} schreibt; sie sind in der Monatl. Corresp. Band XVII (Werke VI, Seite 123) im Jahre 1808 abgedruckt, jedoch für den Druck nach neuen Werten der Konstanten umgerechnet.

\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-438b}{}\HistoricalHead{41}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 2. PERIODE, GÖTTINGEN 1807---1813.}
\begin{center}2.\ \textls[120]{(erste Göttinger) Periode 1807---1813.}\end{center}

Im November 1807 siedelte \textsc{Gauss} nach Göttingen über, wo zunächst die alte Sternwarte zu seiner Verfügung stand, während der im Jahre 1803 begonnene Bau der neuen Sternwarte infolge der politischen Verhältnisse ins Stocken geraten war und in den ersten Jahren nach \textsc{Gauss} Übersiedelung nach Göttingen nur langsam fortschritt. Die alte Sternwarte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Vergl. den umstehenden, aus dem 2. Teil des in der folgenden Fussnote genannten Werkes entnommenen Lageplan, sowie die nach einem auf der Göttinger Sternwarte vorhandenen Stich hergestellte Abbildung am Schluss dieses Aufsatzes; auch W. \textsc{Schur}, \textit{Beiträge zur Geschichte der Astronomie in Hannover} (Festschrift zur Feier des 150jährigen Bestehens der Göttinger Gesellschaft der Wissenschaften, Berlin 1901, S. 103/104). --- Die Legende zum Lageplan ist nach \textsc{Pütter}:\par\smallskip\noindent\hspace*{2em}\begin{tabular}{@{}r@{\ }l@{\hspace{6em}}r@{\ }l@{}}
1. & Das Observatorium. & 10. & Die katholische Kirche.\\
2. & Der ökonomische Garten. & 11. & Das Grohnder Tor.\\
3. & Das chemische Laboratorium. & 12. & Das Kommandantenhaus.\\
4. & Die Universitätskirche. & 13. & Die Marienkirche.\\
5. & Das Konzilienhaus. & 14. & Die Johanniskirche.\\
6. & Eine der beiden Stadtmühlen. & 15. & Der Fleischscharn.\\
7. & Die Universitätsapotheke. & 16. & Das Rathaus.\\
8. & Eines der beiden Brauhäuser. & 17. & Das Kaufhaus.\\
9. & Die Nikolaikirche & 18. & Die Ratsapotheke.
\end{tabular}}\endgroup\ war 1734 für \textsc{Joh. Andreas v. Segner} erbaut worden und lag an der alten Stadtmauer, von der das entsprechende Stück in der jetzigen Turmstrasse, früher »Klein Paris« genannt, nahe der Nikolaistrasse, noch erhalten ist. Von der alten Sternwarte sind keine Überreste vorhanden, doch scheint ein Stück der Stadtmauer, das erneuert ist, ihre frühere Lage zu bezeichnen; sie befand sich \(6\overset{\prime\prime}{,}11\) nördlich und \(28\overset{\prime\prime}{,}43\) westlich von der neuen Sternwarte (Mittelpunkt der grossen Kuppel, in der gegenwärtig das grosse Heliometer aufgestellt ist), also in \(51^0\,31'\,54\overset{\prime\prime}{,}3\) n.\,B. und \(39^{\mathrm{m}}\,44\overset{\mathrm{s}}{,}35\) östl. v. Greenwich. Im Jahre 1755 erhielt \textsc{Tobias Mayer}, 1762 \textsc{Lowitz} und
\clearpage\SourceLeaf{439}\NoSourceHead
\begin{center}
\includegraphics[width=\textwidth]{orig_XI2_s0439_lage_der_sternwarte_1788.png}
\end{center}

\begin{center}
\textit{Lage der Sternwarte}\\
\textit{in Göttingen\quad 1788.}
\end{center}

\begin{center}
{\small 10\qquad 20\qquad 30}\\
\textit{Calenberger Ruthen}
\end{center}

\begin{center}\small
Petersilienstrasse\quad Neustadt\quad Paulinerstrasse\quad Gothmarstrasse\quad Weenderstrasse\quad Barfusserstr.\\
Grohnder strasse\quad Anger\quad Anger\quad Anger\quad Johannisstrasse\quad Markt\quad Rothe Strasse\\
Grohnder strasse\quad Zindelstrasse\quad Kornmarkt\quad Güldenstrasse\\
Düstere Strasse\quad Nicolai Strasse\quad Kurze Strasse\quad Kurze neue Strasse
\end{center}

\begin{center}\small
1\quad 2\quad 3\quad 4\quad 5\quad 6\quad 7\quad 8\quad 9\quad 10\quad 11\quad 12\quad 13\quad 14\quad 15\quad 16\quad 17\quad 18
\end{center}
\clearpage\SourceLeaf{440}\HistoricalHead{43}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 2. PERIODE, GÖTTINGEN 1807---1813.}\HistoricalFoot{}{6*}
\noindent 1764 \textsc{Kästner} »die Aufsicht darüber«\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\textsc{Pütter}, \textit{Versuch einer akademischen Gelehrtengeschichte}, 1. Teil Göttingen 1765, S. 238. --- 2. Teil Göttingen 1788. --- 3. Teil von F. \textsc{Saalfeld}, Hannover 1820. --- 4. Teil von \textsc{Oesterley}, Göttingen 1838. Die beiden letzteren unter dem Titel »\textit{Geschichte der Universität Göttingen}«.}\endgroup. Der letztere gab für die 1765 erschienene \textit{Göttinger Gelehrtengeschichte} von \textsc{Pütter} folgende Beschreibung der Sternwarte und der Instrumente:

»Das Observatorium befindet sich am mittägigen Ende der Stadt, so dass ihm die Aussicht nach Mittage zu nur durch die entlegenen Berge begrenzt wird, welche etwa drei Grade vom Horizonte wegnehmen. Nordwärts hat es keine hohen Häuser in der Nähe, dass auch dahin die Aussicht so frei ist, als man zu den auf dieser Seite nötigen Beobachtungen verlangen kann. Bekanntermassen beobachtet man die himmlischen Körper ordentlich nicht, wenn sie dem Horizonte sehr nahe sind, und die Fälle, wo man dazu genötigt ist, ereignen sich sehr selten; das wird die Frage beantworten, welche zuweilen von Neugierigen, die das Observatorium besehen, geschieht: ob es auch hoch genug sei? Wegen der angeführten Lage ist das Observatorium auch von der Unbequemlichkeit anderer Sternwarten, welche auf der Nordseite der Städte liegen, frei, die zuweilen Rauch und dergleichen Hindernisse in der Gegend des Himmels finden, wo die himmlischen Begebenheiten ordentlich vorfallen.

»Zum Grunde des Observatorii hat man einen von den runden Türmen in der Stadtmauer gewählt, welche vor diesem zur Verteidigung dienten. Man hat darauf einen Saal erbaut, wo die Werkzeuge zum Observieren befindlich sind, und auch selbst observiert werden kann. Will man etwas dergleichen unter freiem Himmel verrichten, so lassen sich die Werkzeuge gleich aus dem Saale auf einen Gang schaffen, der ihn rings herum umgibt. Über dem Saale befindet sich noch ein Boden unter dem Dache, wo ein Fenster gegen Mittag noch weitere Aussicht gibt. Unter dem Saale ist ein Stübchen angebracht, welches zur Bequemlichkeit des Beobachters dienen könnte, wenn er die Zeit einer himmlischen Begebenheit abwarten muss. Zu einer ordentlichen Wohnung war der Platz nicht zugänglich.

»Das vornehmste Werkzeug ist ein Mauerquadrant, von \textsc{John Bird} in London verfertigt und dem zu Greenwich, wie solcher in \textsc{Smiths} \textit{complete System of optick's} beschrieben wird (B. III, ch. 7), völlig ähnlich. Er hat acht englische Fuss
\clearpage\SourceLeaf{441}\HistoricalHead{44}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent im Halbmesser und ist an einem einzigen grossen Steine so befestigt, dass sich sein Fernrohr, welches ungefähr eben die Länge hat, in der Mittagsfläche dreht; das Fernrohr ist von ausnehmender Güte. Es fasst über 1 Grad. Im gemeinschaftlichen Brennpunkte beider Gläser geht ein Faden senkrecht auf die Mittagsfläche, und auf diesem stehen fünf andere senkrecht, die also Stücke von Stundenkreisen, wie jener ein Stück eines auf die Mittagsfläche senkrechten Kreises, vorstellen. Der mittelste der fünf ist in der Mittagsfläche, die Entfernung jedes Fadens vom nächsten beträgt \(7\frac{1}{2}\) Minuten. Man kann also beim Durchgange der Sonne durch die Mittagsfläche zehn Antritte, fünf von jedem Rande an jedem Faden, und zugleich die Höhe der Sonne bequem beobachten. Bei Sternen hat man fünf solche Beobachtungen nebst der Höhe. Die Zeiten gibt eine Uhr an, die gleich am Quadranten steht, dass der Beobachter die Pendelschläge sehen und hören kann. Für grosse Höhen lässt sich eine Klappe über dem Quadranten vermittelst einer Stange, die der Beobachter gleich bei dem Quadranten ergreifen kann, aufstossen, dass man den Himmel gerade über sich entdeckt, und ebenso wieder zumachen. Bei geringen Höhen dient ein Fenster. Vermittelst dieses Quadranten hat der sel. Prof. \textsc{Mayer} ein sehr vollständiges und richtiges Verzeichnis der Fixsterne im Tierkreise verfertigt. Es befindet sich unter den noch ungedruckten Abhandlungen der königlichen Sozietät der Wissenschaften.

»Weil man den Quadranten in seiner jetzigen Stellung nur gegen Mittag zu brauchen kann, so ist am gegenüber stehenden Ende des Saales auch ein Stein in der Absicht gesetzt worden, dass man den Quadranten daran bringen könne, nördliche Höhen damit zu nehmen. Ebendaselbst steht auch noch eine Pendeluhr. Beide Uhren sind von dem geschickten Künstler, dem hiesigen Ratsherrn \textsc{Kampe}, nach der Art, wie \textsc{Marinoni} \textit{de Spec. Dom.}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Joh. Jacob von Marinoni}, \textit{De astronomica specula domestica et organico apparatu domestico libri duo}, Viennae 1745. --- \textsc{Brdl}.}\endgroup{} die seinige beschreibt, verfertigt. Sie gehen 4 Wochen lang. Eine andere etwas schlechtere Pendeluhr ist auch noch vorhanden.

»Ferner findet sich hier ein beweglicher messingner Quadrant, 1 Fuss im Halbmesser, mit einem Fernrohr von Herrn \textsc{Kampe}. Im Fernrohr ist ein
\clearpage\SourceLeaf{442}\HistoricalHead{45}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\ \ 2. PERIODE, GÖTTINGEN 1807---1813.}
\noindent Mikrometer vom sel. Prof. \textsc{Mayer} nach seiner Erfindung verfertigt (\textit{Cosmogr. Nachr.} 1748\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Joh. Tobias Mayer} (der ältere), \textit{Beschreibung eines neuen Mikrometers}, \textit{Cosmographische Nachrichten und Sammlungen auf das Jahr 1748}, von \textsc{Joh. Tobias Mayer} besorgt, Nürnberg 1750. --- \textsc{Brdl.}}\endgroup).

»Das grösste vorhandene astronomische Fernrohr ist 12 englische Fuss. Die Gläser sind nebst den Fassungen in England verfertigt. Noch eines ist von 6 Fuss, das eine blecherne, hinten erweiterte Röhre hat, das erweiterte Mikrometer nach des Herrn \textsc{von Segner} Angaben Comm. soc. reg. scient. Goett. tom. I p. 27 zu fassen. Es ist aber gegenwärtig kein Mikrometer dabei. Ein sehr schönes \textsc{de la Hire}sches Mikrometer ist von \textsc{John Bird} auch mit dem Zusatze, den \textsc{Smith} \textit{System of opticks} art. 87 §. \textit{Lehrbegriff der Optik} III B. 8, C. 138 §. \textsc{Bradleyen} zuschreibt, Herr \textsc{de la Lande} aber bei \textsc{Bevis} zu London, an einem alten \textsc{Hevel}schen Mikrometer gesehen hat (\textit{Astronomie} art. 1878\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{In der 3. Ausgabe, 1792, art. 2364 (2. Band, S. 603). --- \textsc{Brdl.}}\endgroup). Es kann an das zwölffüssige Fernrohr gebracht werden. Auf der Erde zu gebrauchen sind zwei vortreffliche Fernrohre von \textsc{Guiseppe Campani} vorhanden; das längste von 30 römischen Palmen (etwa 20\(\frac{1}{2}\) Pariser Fuss), das kürzere von 7 Fuss; imgleichen 2 Tubi binoculi. Ausser den nötigen Gestellen zum Gebrauch der langen Fernrohre sind auch noch zwei machinae parallaticae da.

»Der sel. Prof. \textsc{Mayer} hatte sich bekanntermasen sehr mit dem Monde beschäftigt und selbst eine Mondkugel zu verfertigen unternommen. Der Grund davon sollte ein Planisphaerium des Mondes sein, das er nach seinen Beobachtungen gezeichnet hatte, und daraus die Segmente zu Überziehung der Kugel sollten gezeichnet werden. Er hat die meisten dieser Segmente gezeichnet hinterlassen; auch sind einige schon in Kupfer gestochen. Dies alles ist von königlicher Regierung nach seinem Tode gekauft worden und wird auf dem Observatorio verwahrt. Die Zeichnungen vom Monde übertreffen an Richtigkeit und Schönheit alle bisher bekannt gemachten. Zugleich sind durch eben die gnädige Fürsorge viele Bände Manuskripte des sel. \textsc{Mayer} auch zum Gebrauch auf der Sternwarte beibehalten worden, die teils eigene oder zu gewisser Absicht gesammelte Beobachtungen, teils astronomische und auch andere mathematische Untersuchungen enthalten.«

Im zweiten Teil von \textsc{Pütters} \textit{Göttinger Gelehrtengeschichte} (1788), S. 266,
\clearpage\SourceLeaf{443}\HistoricalHead{46}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent wird mitgeteilt, dass an der Südseite der Sternwarte, und später auch an der Nordseite ein Anbau hergestellt wurde zur Aufstellung der Quadranten, die zur Beobachtung im Süden und Norden gedreht werden konnten. Über die in den Jahren 1765—1788 angeschafften Beobachtungsinstrumente lesen wir bei \textsc{Pütter} im wesentlichen:

»1) Ein \textsc{Gregoriani}sches Spiegelteleskop von \textsc{James Short}, 20 Zoll lang, mit zweierlei Okularröhren; ausser dem daran befindlichen kleinen Spiegel ist noch ein zweiter zu stärkeren Vergrösserungen dabei; ein Geschenk von des verstorbenen Herzogs \textsc{von York} königlicher Hoheit.

»2) Eine Uhr mit rostförmigen Pendel, nach \textsc{Harrisons} Erfindung von \textsc{John Shelton} zu London. Dass diese Uhr\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Über diese Uhr vgl. die Fussnote S. 52.}\endgroup{} ihrer Absicht gemäss von Wärme und Kälte ihren Gang nicht merklich ändert, haben beständige Beobachtungen versichert. (\textsc{Kästner}, \textit{Über die Änderungen des Ganges der Pendeluhren im Sommer und im Winter}, Göttingen 1778).

»3) Eine Uhr zum Zählen der Sekunden beim Observieren, wenn man von der ersten zu weit entfernt ist, um die Pendelschläge derselben zu hören; bei jeder Minute tut sie einen Schlag mit einem Glöckchen zur Erinnerung, dass man die Minute aufschreiben muss; von ebendemselben verfertigt.

»4) Ein beweglicher Quadrant von J. \textsc{Sisson} zu London; er hat zwei englische Fuss im Halbmesser und ist sowohl zum Höhenmessen als auch zum Messen der Winkel auf der Erde eingerichtet; er kann zu der letzten Absicht vermittelst Gewinden und eines Bogens horizontal gestellt werden; dabei sind noch drei achromatische Fernrohre. Wenn er horizontal gestellt wird, muss das Fernrohr, das zum Höhenmessen dient, abgenommen, und ein anderes, das man auf seiner Regel neigen kann, daran gebracht werden. Der Rand des Quadranten ist von 10 zu 10 Minuten geteilt, der Vernier gibt 20 Sekunden, und durch die Mikrometerschraube kann man von 4 zu 4 Sekunden angeben. Der Azimuthalzirkel hält 7 Zoll im Halbmesser und ist in halbe Grade geteilt; durch den Vernier erhält man die Winkel von 3 zu 3 Minuten. (Herr \textsc{Demainbray}, welcher die Aufsicht über das königliche Observatorium zu Richmond hatte, veranstaltete diesen Quadranten auf Hofrat \textsc{Kästners}
\clearpage\SourceLeaf{444}\HistoricalHead{47}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 2. PERIODE, GÖTTINGEN 1807---1813.}
\noindent Vorstellung, als in des Königs deutschen Landen die geographische Lage einiger Örter durch astronomische Beobachtungen sollte bestimmt werden. So hat sich Professor \textsc{Lichtenberg} desselben bedient. Man sehe seine Nachricht davon Novi Commentarii Societ. Reg. Scient. T. VII ad. 1776, p. 210)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Georg Christoph Lichtenberg}, \textit{Observationes astronomicae per annos 1772 et 1773} . . . . . . . . \textit{institutae.} --- \textsc{Brdl.}}\endgroup.

»5) Ein Microscopium compositum, Sonnenmikroskop und Camera obscura, von G. \textsc{Adams} zu London. Diese Sammlung optischer Werkzeuge beschreibt ihr Verfertiger \textsc{George Adams}, Mathematical Instrumentmaker to his Majesty in seiner \textit{Micrographia illustrata; or the microscope explained}, vierte Ausgabe, London 1771.

»6) Eine kostbare Uhr von \textsc{Just. Vulliamy} et Son. Sie hat 4 Paar Zeiger; jedes Paar zeigt zusammengehörig Minuten und Sekunden; zu dem letzten Paar gehört noch ein dritter Zeiger, welcher Achtteile einer Sekunde angibt. Wenn alle Zeiger auf 60 gestellt werden, und die Uhr wird in Bewegung gesetzt, so werden alle Zeiger eines Namens gleichförmig gehen. Die Uhr ist alsdann anzusehen, als wären es vier Minuten- und Sekundenuhren, davon die vierte noch Achtelsekunden angibt. Man kann nun jedes dieser Paare hemmen, ohne dass die anderen im Gange gestört werden, und also dadurch die Augenblicke von vier Beobachtungen hinter einander angeben, ohne zu zählen oder die Zahlen aufzuschreiben.

»7) Ein \textsc{Newton}sches Spiegelteleskop von \textsc{Herschel} verfertigt. Der grosse Spiegel hat 10 Fuss Brennweite, 9\(\frac{1}{2}\) Zoll Öffnung; er wiegt 18 Pfund. Ausser dem Okularrohre zum Gebrauche auf der Erde sind zum astronomischen Gebrauche 8 Okulare dabei, die stärkste Vergrösserung ist etwa 1000 mal im Diameter. Der Mechanismus des Stativs ist ganz ausserordentlich künstlich, das Instrument kann sehr leicht und genau dadurch regiert werden, welches den Gebrauch dieses grossen Instruments sehr bequem macht. Rohr und Stativ sind von Mahagoniholz. Ausser dem Gebrauche wird der grosse Spiegel aus dem Rohre herausgenommen und in einen besonderen Kasten gelegt, in welchem eine messingne Büchse befindlich, worin er so genau passt, dass die Luft durch Ventile herausgetrieben und er so auf die beste Art verwahrt wird. Der Prinzen königliche Hoheiten hatten im Juli 1786 dieses Teleskop
\clearpage\SourceLeaf{445}\HistoricalHead{48}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent mitgebracht, und Herr \textsc{Herschel} hat bei seinem hiesigen Aufenthalte 1786 zu dessen Aufstellung und Gebrauch selbst Anweisung gegeben.

»Alle diese Stücke von Num. 2 an sind königliche Geschenke; Num. 2, 3, 4, 5, 7, von Sr. Majestät dem Könige, Num. 6 von Ihro Majestät der Königin.

»8) Eine Tertienuhr von J. A. \textsc{Klindworth} zu Göttingen erfunden und gemacht. Sie hat drei Zeiger, einen für die Minuten, einen für Sekunden und einen, der die Tertien angibt. Man kann sie beim Anfange einer Beobachtung in Bewegung setzen und beim Ende hemmen und so die Zeit sehr genau angeben.

»9) Ein beweglicher Quadrant von dem verstorbenen Bauherrn L. \textsc{Kampe} zu Göttingen. Er hat drei Fuss im Halbmesser; auf dem Rande sind zweierlei Teilungen, eine in 90 Grad, die andere in 96 Teile; jeder Grad ist in 6 Teile geteilt; durch den Vernier erhält man einzelne Minuten und durch die Mikrometerschraube einzelne Sekunden. Von den 96 Teilen ist jeder in 8 Teile geteilt; 17 dieser Teile sind auf dem Vernier in 16 Teile geteilt. Der Azimutalzirkel hält 5 Zoll im Halbmesser und ist in ganze Grade geteilt; durch den Vernier erhält man einzelne Minuten.

»10) Ein achromatischer Tubus von 4 Fuss mit doppeltem Objektiv von \textsc{Dollond}, mit einem messingnen Stative.

»11) Ein vortrefflicher achromatischer Tubus von 4 Fuss mit dreifachem Objektive, dessen Öffnung 4 Zoll, von \textsc{Dollond}. Diesen Tubus hat der sel. Geh. Sekretär \textsc{Schernhagen} zu Hannover besessen und das dazu gehörige Stativ dazu machen lassen. Nach dessen Tode ist dieses Instrument von königlicher Regierung für das Observatorium angekauft.

»Die Instrumente Num. 8---11 hat das Observatorium königlicher Regierung zu verdanken. . . . . . . . .«

Hieraus dürfte annähernd der Zustand zu ersehen sein, in dem \textsc{Gauss} bei seiner Ankunft in Göttingen die alte Sternwarte vorfand, die ihm aus seiner Studienzeit noch wohl in Erinnerung sein mochte. Er schreibt am 5. Januar 1808 an \textsc{Olbers}: »Ihren Klagen über das den Beobachtungen so ungünstige Wetter muss ich in vollem Masse beistimmen; indessen scheinen Sie in Bremen doch noch beträchtlich begünstigter zu sein als wir hier, wo z. B.
\clearpage\SourceLeaf{446}\HistoricalHead{49}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 2. PERIODE, GÖTTINGEN 1807---1813.}\HistoricalFoot{XI\,2 Abh.\ 3.}{7}
\noindent vom 23. November bis 17. Dezember auch nicht ein einziger Abend gewesen ist, wo an Beobachtungen hatte gedacht werden können. Was ich hier in Absicht auf den Kometen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Komet 1807. --- \textsc{Brdl.}}\endgroup{} habe tun können, ist also bisher nur sehr wenig; dazu kommt noch, dass ich hier den Zustand der meisten Instrumente noch unter meiner Erwartung gefunden habe. Der an sich schöne grössere \textsc{Dollond} ist, wie Sie selbst Sich erinnern werden, ganz erbärmlich montiert, ausserdem ist kein Okular dazu, das zu Kreismikrometerbeobachtungen brauchbar wäre; bisher war nur eine \textls[120]{sehr} starke Vergrösserung übrig. \textsc{Harding} hat eine schwächere dazu machen lassen, deren Gesichtsfeld aber zu gross gelassen ist; schon in der Nähe des Randes werden die Fixsterne zu langen Spiessen. Das \textsc{Herschel}sche Teleskop tut allerdings herrlichen Effekt, unser Komet hat noch viel Licht darin, aber ich traue der festen Stellung nicht; auch glaube ich eine merkliche Parallaxe zu haben, meine Beobachtung vom 17. Dezember war damit angestellt. Am 29. Dezember versuchte ich es mit einem \textsc{Short}schen Spiegelteleskop, welches \textls[120]{beinahe} so gut ist, wie das, dessen ich mich immer in Braunschweig bediente\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergleiche oben Seite 39.}\endgroup; das Gesichtsfeld ist ziemlich rein, aber die Montierung ist so äusserst wacklig, dass der leiseste Wind es schon bewegt. Endlich habe ich nun meine Zuflucht zu einem kleinern \textsc{Dollond} genommen, womit ich sowohl in Ansehung der Montierung als des rein begrenzten Gesichtsfeldes sehr zufrieden bin, nur ist es für den Kometen jetzt fast etwas zu schwach, das Gesichtsfeld ist \(47'\), welches mir die Beobachtung sehr erleichtert, da ich in Braunschweig immer mit einem von \(25'\) mich behelfen musste; für die Asteroiden wird dies Instrument mir künftig recht gute Dienste tun, nur schade, dass es keinen Sucher hat. Doch finde ich die Gegenstände leicht, wenn ich irgend einen Leitstern mit blossen Augen sehen kann.«

Einen, allerdings nicht vollständigen Überblick über die Beobachtungstätigkeit auf der Göttinger Sternwarte gibt neben den noch heute im Inventar der Sternwarte vorhandenen Beobachtungsbüchern (vergleiche die Bemerkungen Werke XI\,1, S. 507, sowie weiter unten) das handschriftliche »\textit{Tagebuch der astronomischen Beobachtungen auf der Sternwarte in Göttingen}«, das sich in zwei Bänden und einem kleinen Quartheft im Nachlass befindet und worin die
\clearpage\SourceLeaf{447}\HistoricalHead{50}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent meisten Beobachtungsergebnisse in fortlaufender Zeitfolge eingetragen sind, zum grossen Teil auch mit den zugehörigen Reduktionen. Während das Heft nur die Zeit vom 1. Januar bis 31. Juli 1808 umfasst, beginnt der erste Band erst mit dem 3. November 1808; im ganzen reicht das \textit{Tagebuch}, mit Lücken in den letzten Jahren, bis April 1822. Über seine Beobachtungen mit den in späterer Zeit angeschafften Fundamentalinstrumenten, den Meridiankreisen und dem Passageninstrument, sowie über die meisten Planeten und Kometenbeobachtungen führte \textsc{Gauss} besondere Protokolle, die an anderen Stellen des Nachlasses meist auf Zetteln, ebenfalls nicht vollständig, erhalten sind.

Als regelmässiger Beobachter ist vor allem \textsc{Harding} zu nennen, der bereits 1805 als ausserordentlicher Professor und Inspektor der Sternwarte nach Göttingen berufen war und neben seiner Beobachtungstätigkeit Vorlesungen über die Anfangsgründe der Astronomie, im besonderen aber über Nautik hielt.

Besonders regelmässig sind in das \textit{Tagebuch} die Beobachtungen der Sonne und von Fixsternen mit dem Mauerquadranten eingetragen, die meist von \textsc{Harding} angestellt sind. Sie dienten zur Zeitbestimmung und zur Bestimmung von Sternörtern, die \textsc{Harding} zur Herstellung seiner Himmelskarte\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\footnotetext{\textsc{Harding}, \textit{Atlas novus coelestis}, Göttingen 1822, neue Ausgabe durch \textsc{Jahn} 1856. Zuerst in Lieferungen erschienen; s. auch die wiederholten Mitteilungen darüber in der Monatl. Corr. 1807---1811.}\endgroup) und der Sternverzeichnisse benutzte. Ein Bericht \textsc{Hardings} darüber befindet sich in der Monatl. Corr. 1810 August; es heisst dort:

»Es war wohl nicht anders zu erwarten, als dass den Pariser Astronomen, welche den ungeheuren Schatz von Sternen in der \textit{Histoire céleste française}\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\footnotetext{\textsc{Jos. Jerôme de la Lande}, \textit{Histoire céleste française, contenant les observations faites par plusieurs astronomes français}, Paris 1801. --- \textsc{Brdl.}}\endgroup) zusammenhäuften, noch mancher Stern von nicht unbedeutender Grösse entgehen musste, und wirklich findet man ausser den von ihnen aufgezeichneten am Himmel noch eine so grosse Menge von der 6., 7., 8. und 9. Grösse, dass ein Beobachter, welcher sich entschliessen wollte, auch diese zu bestimmen, eine reiche Nachlese finden könnte, die einer neuen Ernte gleichen würde. So gern ich mich selbst dieser nützlichen Arbeit unterziehen möchte, um desto mehr muss ich es beklagen, dass die hiesige Sternwarte mit den zu diesem Unternehmen notwendigen Instrumenten nicht versehen ist. Denn wenn sie gleich einen vortrefflichen Mauerquadranten besitzt, dessen Wert durch
\clearpage\SourceLeaf{448}\HistoricalHead{51}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 2. PERIODE, GÖTTINGEN 1807---1813.}\HistoricalFoot{}{7*}
\noindent die Arbeiten des unsterblichen \textsc{Tobias Mayer} hinreichend konstatiert ist, so ist er doch gerade zu diesem Unternehmen nicht ganz geeignet, indem das daran befindliche Fernrohr von nur 1\(\frac{1}{4}\) Zoll Öffnung\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{In dem zwischen \textsc{Gauss} und \textsc{Harding} im Mai und Juni 1805 gewechselten Briefen ist davon die Rede, das Fernrohr des Quadranten durch ein anderes mit einem Objektiv von \(3^1\!/_2\) Zoll zu ersetzen. Das letztere scheint auch bei \textsc{Dollond} bestellt worden zu sein (\textsc{Harding} an \textsc{Gauss}, 20. Juni 1805); jedoch befindet sich noch heute das alte Objektiv am Mauerquadranten. --- \textsc{Brdl}.}\endgroup{} kaum Sterne von der 8. Grösse und auch diese nur bei der heitersten Luft zeigt; man weiss, wie selten die Atmosphäre in unseren Gegenden in einem solchen Zustande ist. ---

»Unterdessen habe ich getan, was mir dieser Quadrant möglich macht, und diejenigen bisher noch übergangenen Sterne sechster und siebenter Grösse, die mir bei meinen Nachsuchungen am Himmel vorgekommen sind, näher zu bestimmen gesucht. Das folgende kleine Verzeichnis enthält diejenigen, welche sich auf den zur ersten Lieferung meines Himmelsatlasses gehörenden vier Blättern befinden. Den Besitzern dieser Karten dürfte es vielleicht angenehm sein, die genauere Position dieser Sterne noch früher zu erfahren, als ich sie in dem Vorberichte zu diesem Atlas werde bekannt machen können, und daher erlaube ich mir die Freiheit, Sie um einen Platz in der Mon. Cor. für dieselben zu bitten. Genehmigen Sie es, so werde ich ein ähnliches kleines Verzeichnis solcher Sterne, welche auf den Blättern der vor kurzem herausgekommenen zweiten Lieferung sich befinden, zu gleichem Zwecke nächstens überreichen. Die Sterne dieses Verzeichnisses sind fast sämtlich vier- bis fünfmal, wenige nur einmal beobachtet«\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{An dieser Stelle mag erwähnt werden, dass \textsc{Auwers} die Beobachtungen von \textsc{Tobias Mayer} am Mauerquadranten zur Aufstellung seines Sternverzeichnisses neu reduziert hat (\textsc{Auwers}, \textit{Tobias Mayers Sternverzeichnis nach den Beobachtungen auf der Göttinger Sternwarte in den Jahren 1756 bis 1760}, Leipzig 1894).}\endgroup.

Mehrere dieser Beobachtungen sind von \textsc{Gauss} angestellt, im besonderen die in den Monaten März bis Juni 1811, in welcher Zeit \textsc{Harding} in Paris war, um die Lücken seiner Sternkarten auszufüllen, da er zu diesem Zwecke vom König von Westfalen ein Geschenk von 4000 Francs erhalten hatte\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Vergl. die Briefe von \textsc{Gauss} an \textsc{Olbers} vom 24. Oktober 1810, von \textsc{Olbers} an \textsc{Bessel} vom 15. September 1810, \textsc{Gauss} an \textsc{Bessel} vom 21. Oktober 1810 und \textsc{Gauss} an \textsc{Schumacher} vom 10. März 1811.}\endgroup.

Daneben wurden am Mauerquadranten die grossen Planeten, der Mond, Vesta und vereinzelt auch Ceres beobachtet, und zwar Vesta häufig von \textsc{Gauss}. Von allen diesen Beobachtungen scheinen jedoch nur die der Vesta und auch diese nicht vollständig veröffentlicht worden zu sein. Einzelne Beobachtungen
\clearpage\SourceLeaf{449}\HistoricalHead{52}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent rühren auch von \textsc{Schumacher} (1809), \textsc{Bessel} (1810), \textsc{Gerling} (1810---1813), und \textsc{Wachter} (1811), her; ausser den genannten mögen bei dieser Gelegenheit auch die Namen \textsc{Tiarks} (1808), \textsc{Nicolai}, \textsc{Seeber} (1811), \textsc{Encke}, \textsc{Hanbury}, \textsc{Wachter} (1813), \textsc{Möbius} (1814), \textsc{Tittel} (1815), \textsc{Westphal} (1816), \textsc{Dirksen}, \textsc{Merian} (1817), \textsc{Posselt} (1817--1818), erwähnt werden, die sich als \textsc{Gauss}' Schüler in Göttingen aufhielten.

Neben Vesta konnte Ceres nur unter ganz besonders günstigen Bedingungen und die übrigen kleinen Planeten garnicht am Mauerquadranten beobachtet werden, weil das Fernrohr zu lichtschwach war. \textsc{Gauss} beklagt sich darüber noch im Briefe an \textsc{Olbers} vom 20. Juni 1814 mit folgenden Worten: »Das ernstliche Beobachten der Sonnenflecken werde ich doch wohl verschieben müssen . . . . Am Mauerquadranten ist nichts \textls[120]{Würdiges} zu machen. Den vorige Woche oft von mir beobachteten kleinen Flecken konnte ich mit dem elenden Fernrohr des Quadranten gar nicht sehen; auch ist die Zeit immer zu kurz, um während des Durchgangs die beiden Ränder und den Flecken mit gehöriger Genauigkeit zu beobachten. Es ist wahr, dass ich den Kreis auf mehr als eine Art zu Deklinationsbestimmungen gebrauchen könnte; allein Beobachtungen und Rechnungen rauben dabei \textls[120]{gar} zu viele Zeit, und doch kann das Resultat bei weitem nicht den Grad von Genauigkeit haben, den das Heliometer\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Ein solches hatte \textsc{Gauss} in diesem Jahre (1814) erhalten; vgl. Werke XI 1, S. 290 sowie weiter unten. --- \textsc{Brdl}.}\endgroup) gibt.«

Als Hauptuhr diente die \textsc{Selthon}sche Uhr; diese ist ein Geschenk von \textsc{Georg} III., König von Grossbritannien und Kurfürst von Hannover, und seit dem Jahre 1770 im Gebrauch (Brief an \textsc{Bessel} vom 12. Mai 1820). Sie geht noch heute und steht auf der Sternwarte im östlichen Meridiansaal\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{\textsc{Gauss} lobt diese Uhr in den Berichten an das Kuratorium 1816 (Werke XI 1, S. 295 und 310), sowie in den Gött. Gel. Anz. vom August 1818 aus (Werke VI, S. 413), zeigt sich jedoch später in dem Briefe an \textsc{Olbers} vom 23. August 1819, sowie in dem oben genannten Briefe an \textsc{Bessel}, mit ihr höchst unzufrieden; vergl. auch unten: 6. Periode, \textsc{Reichenbach}sche Instrumente.}\endgroup). Auf der ersten Seite des zweiten Bandes des \textit{Tagebuchs der Sternwarte} findet sich ein von \textsc{Gauss} Hand geschriebenes »Register über Stand und Gang der Uhren«; es betrifft den \textsc{Shelton}schen Regulator und einen nicht näher bezeichneten Chronometer, wahrscheinlich den \textsc{Berthoud}schen. Das Register umfasst die Zeit von August 1812 bis April 1818. Für die Korrektion der am Mauerquadranten beobachteten Durchgangszeiten wegen Azimut und Neigung des
\clearpage\SourceLeaf{450}\HistoricalHead{53}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 2. PERIODE, GÖTTINGEN 1807—1813.}
\noindent Quadranten findet sich auf der ersten Seite des \textit{Tagebuchs der Sternwarte} eine Tafel »gültig von 1808 Nov. bis 1810 Jan.« von \textsc{Gauss}' Hand und eine spätere »gültig von Mai bis 1810 Sept.« von \textsc{Harding} eingetragen.

Grossen Wert legte \textsc{Gauss} auf die Zeitbestimmung durch korrespondierende Sonnenhöhen; nach dem \textit{Tagebuch} liessen sich solcher Beobachtungen z. B. für die Zeit Nov. 1808 bis Jan. 1813 an nicht weniger als 212 Tagen feststellen.

Überhaupt war der Sextant ein von \textsc{Gauss} gern gebrauchtes Instrument; hatte er doch schon in Braunschweig damit beobachtet und besondere Sorgfalt darauf verwandt, möglichst scharfe Beobachtungen damit zu erhalten. Den Ort des Kometen 1811 I hat er an einer Reihe von Tagen durch Abstand von zwei oder mehreren Sternen bestimmt (Werke VI, S. 335).

Manche Stunde verwandte \textsc{Gauss} auch darauf, Höhe und Azimut irdischer Gegenstände »durch Abstände von der wahren und der im Quecksilberhorizont reflektierten Sonne«\textsuperscript{1})\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Brief von \textsc{Gauss} an \textsc{Olbers} vom 19. April 1808.}\endgroup{} zu bestimmen. Er beabsichtigte, mit \textsc{Harding} »kleine Exkursionen und Lustpartien mit dazu zu benutzen, die Gegend von Göttingen mit Dreiecken zu überziehen«\textsuperscript{1}).

Hierzu sei noch folgende Eintragung von \textsc{Gauss}' Hand in das \textit{Tagebuch der Sternwarte} vom 20. September 1811 erwähnt:

»Herr Professor \textsc{Harding} fuhr heute nach dem Meissner, wohin er den \textsc{Berthoud}schen Chronometer, seinen \textsc{Troughton}schen Sextanten und meinen Glashorizont mitnahm. Die Absicht war, dort Pulversignale zu geben, welche ich hier, Herr v. \textsc{Lindenau} auf dem Seeberg und Herr \textsc{Pabst} auf dem Inselberg beobachten sollten. Der Abrede nach sollte Herr Professor \textsc{Harding} heute Abend 5 Signale geben, um \(9^{\mathrm{h}}\,30^{\mathrm{m}}\), \(9^{\mathrm{h}}\,35^{\mathrm{m}}\), \(9^{\mathrm{h}}\,40^{\mathrm{m}}\), \(9^{\mathrm{h}}\,45^{\mathrm{m}}\), \(9^{\mathrm{h}}\,50^{\mathrm{m}}\) mittlerer Göttinger Zeit. Ich hatte das Vergnügen, mit blossen Augen an der \textsc{Shelton}schen Uhr sie folgendermassen zu beobachten . . . . . .«

1808 kaufte \textsc{Gauss} einen neuen Sextanten aus dem Besitze von Dr. \textsc{Heinecken} in Bremen, wie er in dem schon genannten Briefe an \textsc{Olbers}\textsuperscript{1}) schreibt.

Im Oktober 1810 reiste er zu einer chronometrischen Längenbestimmung nach Gotha.

Kreismikrometerbeobachtungen der Planeten Ceres, Pallas, Juno, Vesta und einiger Kometen sind ebenfalls im \textit{Tagebuch der Sternwarte} aufgeführt,
\clearpage\SourceLeaf{451}\HistoricalHead{54}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent von denen die meisten von \textsc{Gauss} herrühren; sie scheinen nicht alle veröffentlicht zu sein (vgl. Werke XI, 1). Das gleiche gilt von Sternbedeckungen und Verfinsterungen der Jupitermonde.

Als gelegentlicher Beobachter veränderlicher Sterne ist \textsc{Harding} bekannt; auch seine Notizen hierzu findet man im genannten \textit{Tagebuch.}

In dem Briefe an \textsc{Olbers} vom 5. Januar 1808 (oben S. 49) beklagt sich \textsc{Gauss}, dass kein zur Kreismikrometerbeobachtung taugliches Okular vorhanden sei, woraus hervorgeht, dass er zu diesen Beobachtungen den Rand des Gesichtsfeldes benutzte; vgl. oben S. 33.

Im übrigen war \textsc{Gauss}' Zeit in dieser Periode (1808---1813) durch den Druck der \textit{Theoria motus} (erschienen 1809) und durch seine umfangreichen Untersuchungen über die Störungen der Pallas in Anspruch genommen (siehe den zweiten Abschnitt dieses Aufsatzes, theoretische Astronomie); im Juli 1813 vollendete er seine Berechnung der allgemeinen Störungen der Pallas.

Doch beschäftigte er sich auch mit einer Reihe von Aufgaben der sphärischen Astronomie und es erschienen die Abhandlungen:

\textit{Methodus peculiaris elevationem poli determinandi} (1808, Werke VI, S. 37).

\textit{Über eine Aufgabe der sphärischen Astronomie} (1808, Werke VI, S. 129).

\textit{Tafeln für die Mittagsverbesserung} (1811, Werke VI, S. 166).

\textit{Tafeln für die Sonnenkoordinaten} (1812, Werke VI, S. 172),

\noindent sowie die schon früher von ihm berechneten

\textit{Tafeln der Nutation und Aberration} (1808, Werke VI, S. 123).

Über seine Gemütsstimmung im Winter 1809---10, die in ihm keine rechte Lust zu wissenschaftlichen Arbeiten aufkommen liess, klagt \textsc{Gauss} in seinen Briefen an \textsc{Bessel} (7. Januar 1810) und an \textsc{Olbers} (Anfang April 1810). Er hatte im Oktober 1809 seine Frau und im März 1810 seinen Sohn \textsc{Louis} verloren; im August 1810 verheiratete er sich wieder, mit \textsc{Minna Waldeck}, der jüngsten Tochter des Hofrats \textsc{Waldeck}.

\bigskip\bigskip\Needspace{6\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-451b}{}\HistoricalHead{54}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\begin{center}3. \textls[120]{(zweite Göttinger) Periode}, \textls[120]{1813---1816}.\end{center}

Die zweite Periode von \textsc{Gauss}' Göttinger astronomischer Tätigkeit wird eingeleitet durch die Ankunft zweier bei \textsc{Reichenbach} bestellter neuer Instrumente, des Repetitionskreises und des Repetitionstheodoliten. Das Repetitions-
\clearpage\SourceLeaf{452}\HistoricalHead{55}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 3. PERIODE, GÖTTINGEN 1813---1816.}
\noindent oder Wiederholungsverfahren wurde zuerst von \textsc{Tobias Mayer}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup{} um 1752 vorgeschlagen, der es auch für ein nautisches Spiegelinstrument\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup{} in Vorschlag brachte; ein solches liess zuerst \textsc{Borda} um 1775 von \textsc{Le Noir} in Paris herstellen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\textsc{Joh. A. Repsold}, \textit{Zur Geschichte der astronomischen Messwerkzeuge}, 1. Band, S. 77 und Figur 122---124.}\endgroup. Bald wurden jedoch die Spiegel fortgelassen und zwei getrennte Fernrohre angebracht\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Ebendort S. 78 und Fig. 125.}\endgroup. Mit einem solchen Instrument konnten nicht nur Zenitdistanzen, sondern, wie mit einem gewöhnlichen Sextanten, durch Schrägstellung des Kreises auch Distanzen in beliebiger Richtung gemessen und repetiert werden. Die Bezeichnung als \textsc{Borda}scher Kreis wurde beibehalten, auch nachdem die Spiegel fortgefallen waren. Die \textsc{Le Noir}schen Instrumente liessen manches zu wünschen übrig, auch waren beim Gebrauch zwei Beobachter nötig. v. \textsc{Zach} sagt darüber im Anschluss an \textsc{Schieggs} Mitteilungen über seine Vermessung von Bayern (M. C., Bd. 10, S. 353, Oktober 1804):

»Längst schon hatte ich die Meinung geäussert, dass man, wenn englische Künstler sich entschliessen könnten, \textsc{Borda}sche Vervielfältigungs-Kreise zu verfertigen, diese Werkzeuge nicht nur auf eine solidere und genauere Art erbauen, sondern gewiss noch vieles zu ihrer Vervollkommnung hinzufügen würde. Wenn man die Arbeiten eines \textsc{Le Noir} gegen die eines \textsc{Ramsden}, \textsc{Troughton}, \textsc{Berge}, \textsc{Carry} vergleicht, so muss dem allerbefangensten, so wie dem allerungeübtesten Beobachter in die Augen springen, welcher grosse Unterschied in den mechanischen Arbeiten der Künstler dieser beiden Nationen noch herrscht. Immer war ich der Meinung, dass die Beobachtungen nach dem Geiste der \textsc{Mayer}-\textsc{Borda}schen Methode viel genauer hätten kommen müssen, als ich sie mit so vieler Vorsicht, Anstrengung und Vervielfältigung bisher mit \textsc{Le Noir}schen Kreisen erhalten habe; offenbar war dieses hauptsächlich den Unvollkommenheiten des Werkzeugs zuzuschreiben, welche nur durch die ängstlichste Sorgfalt, und durch die Menge der Beobachtungen zu bekämpfen waren; ich war aber auch überzeugt, dass man, wenn dieses Werkzeug aus den Händen eines \textsc{Ramsden} gekommen wäre, mit viel weniger Mühe, mit einer viel geringern Anzahl von Beobachtungen sehr bald das genaue Resultat erhalten hätte, welches die Methode der Vervielfältigung in der Theorie so genau verheisst«, und S. 355---356: »da von englischen Künstlern noch zur
\clearpage\SourceLeaf{453}\HistoricalHead{56}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Zeit keine \textsc{Borda}schen Kreise zu erhalten sind, so habe ich den Entschluss gefasst, mir von deutschen Künstlern, welche lange in England, besonders bei \textsc{Ramsden} gearbeitet haben, ein solches Werkzeug verfertigen zu lassen. Es war hier keine Wahl zu treffen; ich bestellte daher einen solchen Kreis bei dem geschickten und rühmlichst bekannten Mechanikus \textsc{Baumann} in Stuttgart und erwarte dieses Werkzeug, welches seiner Vollendung nahe ist, nächstens. . . . . .

»Deutschland zählt jetzt noch einen andern geschickten Künstler, einen Schüler \textsc{Ramsdens}. Aus dem Mai-Stück der M.\,C. 1804, S. 377 haben unsere Leser bereits erfahren, was die Kunst des Artillerie-Hauptmanns \textsc{Reichenbach} in München zu leisten vermag: Alles, was daselbst von seinen Werkzeugen und in dem im vorigen Hefte abgedruckten Schreiben des Prof. \textsc{Schiegg} von seinem \textsc{Borda}schen Kreise angeführt und belegt wird, übersteigt alles, was bisher von dem Vermögen dieser Art Werkzeuge zu unserer Kenntnis gelangt ist. Wie weit lassen die Beobachtungen des Professors \textsc{Schiegg} die mit \textsc{Le Noir}schen Kreisen angestellten hinter sich!«

Hiernach baute also auch \textsc{Reichenbach}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Seite 99/109 und Figuren 141 a und \SourceUncertain{b}{b.} in dem auf voriger Seite genannten Werk von \textsc{Repsold}.}\endgroup{} schon in jener Zeit derartige Kreise, \textsc{Gauss} bestellte einen solchen im Jahre 1811 und erhielt ihn Ende 1812. Er \SourceUncertain{ist}{ist,} von ihm in den G.\,G.\,A. von 1813, Mai (Werke VI, S. 365) beschrieben. Weitere Einzelheiten gibt \textsc{Gauss} in \textsc{Lindenau} und \textsc{Bohnenbergers} Zeitschrift für Astronomie, Band V, März-April 1818 (Werke VI, S. 404). An \textsc{Olbers} schreibt er im Brief vom 8. April 1813 folgendes: »Das Interessanteste, was ich Ihnen von der Göttingischen Astronomie melden kann, ist die Acquisition von zwei \textsc{Reichenbach}schen Instrumenten, einem 12-zölligen Kreise und einem 8-zölligen Theodolithen. Sie kennen den Pariser 3-füssigen Kreis, also brauche ich Ihnen nicht zu sagen, dass dies wahre Wunderwerke sind. Der Kreis (Preis 830 Gulden) ist Ende November, der Theodolith (Preis 400 Gulden) medio Januar angekommen. Aber ausser der Messung einiger terrestrischer Winkel habe ich mit dem Kreis vor der Mitte März nicht beobachten können. Zuerst war auf dem Transport das Hauptniveau beschädigt, und \textsc{Reichenbach} musste erst ein anderes schicken. Dann fand sich, dass unsere Sternwarte nirgends fest genug war für das delikate Instrument, und ich musste erst ein
\clearpage\SourceLeaf{454}\HistoricalHead{57}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 3. PERIODE, GÖTTINGEN 1813—1816.}\HistoricalFoot{XI\,2 Abh.~3.}{8}
\noindent besonderes Fundament aufführen lassen, wo ich indessen nur den nördlichen Meridian beherrsche. Schlechtes Wetter machte dann neue Verzögerung, und dann musste \textsc{Harding} sich erst einige Übung im Einstellen des Niveaus erwerben. Seit einigen Wochen habe ich nun aber einige schöne Beobachtungen gemacht. In 5 Nächten habe ich den Polarstern in der untern Kulmination beobachtet. Hier.die Resultate für die Polhöhe\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup):
\begin{center}
\begin{tabular}{@{}r@{\ }r@{\ }r@{\quad}l@{\ }c@{\ }r@{\ }l@{\qquad}c@{}}
[1813] & März & 20. & \(51^0\,31'\,54\overset{\prime\prime}{,}86\) & \(=\) & 10 & Beobb. & \\
 & » & 22. & \(51^0\,31'\,55\overset{\prime\prime}{,}74\) & \(=\) & 18 & \quad» & Mittel aus 82\\
 & » & 26. & \(51^0\,31'\,57\overset{\prime\prime}{,}40\) & \(=\) & 18 & \quad» & Beobachtungen\\
 & » & 31. & \(51^0\,31'\,56\overset{\prime\prime}{,}25\) & \(=\) & 18 & \quad» & \(51^0\,31'\,56\overset{\prime\prime}{,}25\)\\
 & April & 3. & \(51^0\,31'\,56\overset{\prime\prime}{,}39\) & \(=\) & 18 & \quad» & \\
\end{tabular}
\end{center}
Hierbei war die Distanz des Polarsterns vom Nordpol 1812 \(=1^0\,41'\,41\overset{\prime\prime}{,}74\) vorausgesetzt. Ihre mir wie gerufen mitgeteilte Angabe ist aber
\begin{center}
\begin{tabular}{@{}l@{\quad}r@{\quad}l@{}}
Paris & .\ .\ .\ .\ .\ .\ .\ . & \(1^0\,41'\,41\overset{\prime\prime}{,}19\)\\
Greenwich & .\ .\ .\ .\ .\ . & \(1^0\,41'\,41\overset{\prime\prime}{,}00\)\\
\hspace*{2.5em}» & .\ .\ .\ .\ .\ .\ . & \(1^0\,41'\,41\overset{\prime\prime}{,}60\).\\
\end{tabular}
\end{center}
Setze ich also \(1^0\,41'\,41\overset{\prime\prime}{,}26\), so wird die Polhöhe von Göttingen \(51^0\,31'\,55\overset{\prime\prime}{,}77\), davon geht noch ab \(0\overset{\prime\prime}{,}16\) Reduktion auf das Zentrum der Sternwarte, also:
\begin{center}
Polhöhe der Göttinger Sternwarte \(51^0\,31'\,55\overset{\prime\prime}{,}61\),\\
um \(1\overset{\prime\prime}{,}61\) grösser als \textsc{Mayers} Bestimmung.
\end{center}
Vorher hatte ich noch beobachtet:
\begin{center}
\begin{tabular}{@{}r@{\ }r@{\quad}l@{\ \ }p{0.55\textwidth}@{}}
 & & \multicolumn{2}{@{}l@{}}{Polhöhe (des Platzes, wo der Kreis steht)}\\
März & 14. & \(51^0\,31'\,56\overset{\prime\prime}{,}57\) & aus 4 Höhen des Polarsterns ausser der Kulmination, wo die Deklination wenig Einfluss hatte,\\
» & 15. & \(51^0\,31'\,56\overset{\prime\prime}{,}14\) & aus 4 Höhen von \(\beta\) Cephei in der untern Kulmination,\\
» & 17. & \(51^0\,31'\,54\overset{\prime\prime}{,}77\) & aus 6 Höhen dito,\\
\cline{3-3}
 & & \(51^0\,31'\,55''68\) & nur \(0\overset{\prime\prime}{,}09\) kleiner als die obige Bestimmung.\\
\end{tabular}
\end{center}
Welch ein Instrument ist so ein Kreis! Der Theodolith ist ein ebenso
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Diese stehen auch im Handbuch Ba, S. 25 und sind mit geringen Änderungen in den G.\,G.\,A. 1813, S. 747 (Werke VI, S. 366) abgedruckt. — \textsc{Brdl.}}\endgroup
\clearpage\SourceLeaf{455}\HistoricalHead{58}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent grosses Meisterwerk. Ich bestimme damit einzelne Sekunden. Mit Ungeduld warte ich auf die Zeit, wo der Polarstern in der obern Kulmination beobachtet werden kann. Am Tage ist es meinem Versuche zufolge nicht möglich, aber freilich konnte man dies von einem auch noch so schönen Fernrohr von 16 Linien nicht prätendieren.«

Im gleichen Sinne schrieb er darüber kurz an \textsc{Schumacher} am 3. März 1813. Die auf beide Instrumente bezügliche Eintragung in das \textit{Tagebuch der Sternwarte} lautet:

1812, Nov.\ 26.\quad »Heute kam endlich der seit länger als einem Jahre bei \textsc{Reichenbach} in München bestellte Repetitionskreis an. Die beiden Niveaus sind noch nicht in beobachtungsfertigem Zustande, da sie zu viel Luft haben; die eine Röhre hat auch am Ende einen Sprung. Es ist deshalb an \textsc{Reichenbach} geschrieben.«

1813, Januar 13.\quad »Ankunft des \textsc{Reichenbach}schen Theodoliten.«

1813, Januar 14.\quad »Wegen der künftig mit dem Theodoliten auf der Sternwarte zu machenden Messungen wurde der Mittelpunkt des Gebäudes durch ein kleines Grübchen in der einen Steinplatte bestimmt. Es ist die Platte, deren Nordecke an das östliche Ende der Treppenöffnung stösst. Auf dieser Platte steht der Mittelpunkt des Gebäudes ab:

\medskip
\noindent\begin{minipage}[c]{0.66\textwidth}\centering
\begin{tabular}{@{}c@{\quad}c@{\quad}l@{}l@{\qquad}c@{\qquad}c@{\qquad}l@{\ \ }l@{}}
von & der & \multicolumn{2}{l}{SW-Kante\ \ der\ \ Platte} & & & $335\frac{1}{2}$ & mm\\[2pt]
» & » & NW- & \ » & » & » & $235\frac{1}{2}$ & »\\[2pt]
» & » & NO- & \ » & » & » & 228 & »\\[2pt]
» & » & SO- & \ » & » & » & 328 & »
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{0.3\textwidth}\centering
\begin{tikzpicture}[scale=0.9]
\draw[line width=1pt] (0,0) -- (1.4,-1.25) -- (0.15,-2.65) -- (-1.3,-1.3) -- cycle;
\draw[line width=0.8pt] (-0.07,-0.95) circle (0.2);
\draw[line width=0.8pt] (-0.07,-0.95) circle (0.11);
\fill (-0.07,-0.95) circle (0.04);
\node[above] at (0,0) {\textsf{\textit{N}}};
\node[left] at (-1.3,-1.3) {\textsf{\textit{W}}};
\node[right] at (1.4,-1.25) {\textsf{\textit{O}}};
\node[below] at (0.15,-2.65) {\textsf{\textit{S}}};
\end{tikzpicture}
\end{minipage}
\medskip

1813, Februar 14.\quad »Ankunft des Kistchens mit den neuen Libellen.«

Gegenwärtig (seit 1899) befindet sich der Repetitionskreis im geophysikalischen Institute auf dem Hainberge, der Theodolit noch auf der Sternwarte in Göttingen.

Die Ankunft der genannten Instrumente bewirkte, dass \textsc{Gauss} nunmehr eine lebhaftere Beobachtungstätigkeit entwickelte. Sein Bestreben war auch hier weniger darauf gerichtet, ein umfangreiches Beobachtungsmaterial zu sammeln, als darauf, die einzelnen Beobachtungen auf das vollkommenste Mass
\clearpage\SourceLeaf{456}\HistoricalHead{59}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 3. PERIODE, GÖTTINGEN 1813---1816.}\HistoricalFoot{}{8*}
\noindent von Schärfe zu bringen. Daher richtete sich sein Augenmerk besonders auf genaue Untersuchung und Prüfung der Instrumente und Beobachtungsmethoden. Im \textit{Tagebuch der Sternwarte} treten von dieser Zeit an die neu angeschafften Instrumente in den Vordergrund, und fast alle Eintragungen rühren von \textsc{Gauss} Hand her. Der Mauerquadrant wird weniger häufig genannt; es scheint jedoch, dass die Beobachtungen von \textsc{Harding} zum grössten Teil gar nicht mehr in das \textit{Tagebuch der Sternwarte} eingetragen wurden, sodass ein Überblick über die gesamte Beobachtungstätigkeit auf der Sternwarte daraus nicht zu gewinnen ist. Zur Zeitbestimmung dienten, wie früher, auch korrespondierende Sonnenhöhen.

Die ersten Beobachtungen mit dem \textsc{Reichenbach}schen Repetitionskreise (vergl. den S. 56---58 abgedruckten Brief an \textsc{Olbers}) betreffen die Bestimmung der Polhöhe aus dem Polarstern in der untern Kulmination im März und April 1813, die ausserordentlich gut übereinstimmende Ergebnisse zeigten. Die Unsicherheit, die aus einer Verbesserung der Deklination des Sterns herrühren konnte, beabsichtigte \textsc{Gauss} später durch die Beobachtung der oberen Kulmination zu beseitigen, wozu er aber erst im Januar 1815 kam (Brief an \textsc{Olbers} vom 7. Januar 1815 und an \textsc{Bessel} vom 30. Januar 1815).

\textsc{Gauss} weitere Untersuchungen mit dem \textsc{Reichenbach}schen »\textsc{Borda}kreise« ebenso wie mit den später angeschafften \textsc{Repsold}schen und \textsc{Reichenbach}schen Meridiankreisen stehen unter dem Einfluss eines beständigen ins Einzelne gehenden Briefwechsels mit \textsc{Bessel}. Schon in einem Brief an \textsc{Gauss} vom 18. März 1808 hatte \textsc{Bessel} über seine mit unübertrefflicher Gründlichkeit durchgeführte Bearbeitung\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnote[1]{\textit{Fundamenta astronomiae p. a. 1755 ex observationibus incomparabilis J. Bradley deducta}, Königsberg 1818.}\endgroup{} der \textsc{Bradley}schen Beobachtungen am Mauerquadranten berichtet, aus denen unter anderem seine so berühmt gewordenen Untersuchungen über Refraktion, Präzession und Nutation herausgewachsen sind.

Aus den Beobachtungen von \textsc{Maskelyne} (1790---1799) und von \textsc{Piazzi} (1792---1803) ergaben sich auffallende Unregelmässigkeiten in den Werten der Schiefe der Ekliptik, indem die Bestimmungen aus den Sommersolstitien beständig abwichen von denen aus den Wintersolstitien\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnote[2]{v. \textsc{Zach} berichtet darüber M. C. XVI, 1807 September, S. 124 ff.}\endgroup. Im Mittel ergaben
\clearpage\SourceLeaf{457}\HistoricalHead{60}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent\textsc{Maskelynes} Beobachtungen aus den Sommersolstitien einen um \(4\overset{\prime\prime}{,}6\) grösseren Wert als aus den Wintersolstitien, mit Ausnahme des Jahres 1798. Auch \textsc{Piazzi} fand eine Differenz im gleichen Sinne, aber viel grösser, nämlich \(8\overset{\prime\prime}{,}3\). Indessen zeigten sich bedeutende Sprünge in den Beobachtungen, die ein bestimmtes Gesetz nicht erkennen liessen. Man suchte vergeblich nach einer Erklärung für diese merkwürdige Erscheinung. Auch kamen andere Beobachter zu einem anderen Ergebnis. \textsc{Piazzi} sprach die Vermutung aus, der Grund für diese Erscheinung möchte in atmosphärischen Verhältnissen zu suchen sein (M. C. Bd. XVI, S. 129).

\textsc{Bessel} schreibt darüber schon von Lilienthal\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Bessel} war Anfang 1806 als Nachfolger von \textsc{Harding} an die Lilienthaler Sternwarte des Amtmanns \textsc{Schroeter} übergesiedelt.}\endgroup{} aus in einem Brief an \textsc{Gauss} vom 20. Juli 1808: »Ich bin nun der, durch die \textsc{Bradley}schen Beobachtungen veranlassten, Meinung, dass die Differenzen zwischen den Schiefen der Ekliptik, die man aus den beiden Solstitien findet, nur scheinbar sind, und dass man sich der Wahrheit mehr nähert, wenn man nicht die Sommersonnenwende allein, sondern das Mittel aus beiden nimmt. Ich finde zum Exempel\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Aus \textsc{Bradleys} Beobachtungen. --- \textsc{Brdl}.}\endgroup{} für den 1. Januar 1755:
\begin{center}\begin{tabular}{l@{\quad}l}
aus 7 Sommersolstitien & \(23^0\,28'\,15\overset{\prime\prime}{,}59\)\\
aus 8 Wintersolstitien & \(23^0\,28'\,15\overset{\prime\prime}{,}27.\)
\end{tabular}\end{center}
\noindent Es kommen bei beiden Sonnenwenden einige vor, die sich \(2''\) vom Mittel entfernen, so dass die Differenz von \(0\overset{\prime\prime}{,}32\) eigentlich nichts bedeutet. Der Unterschied meiner Refraktionen von den \textsc{Bradley}schen ist nicht (wenigstens für diese Höhen) von Bedeutung und er kann es keineswegs erklären, dass \textsc{Maskelyne} jetzt mit demselben Instrumente andere Resultate findet; mir scheint dieses einen Beweis für die Mortalität der Mauerquadranten abzugeben. Man muss freilich, um meiner Meinung Eingang zu verschaffen, annehmen, dass die Differenzen, die \textsc{Piazzi} findet, zum Teil von einer unrichtigen Annahme der Polhöhe, die von französischen Astronomen gefundenen aber von der schlechten Beschaffenheit der von diesen gebrauchten Instrumente, herrühren. Es könnte z. B. \textls[120]{möglich} sein, dass die \textsc{Borda}schen Kreise, etwa wegen einer Federung, oder wegen des toten Ganges einer Schraube, alle Zenitdistanzen
\clearpage\SourceLeaf{458}\HistoricalHead{61}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 3. PERIODE, GÖTTINGEN 1813---1816.}
\noindent um einige Sekunden zu klein angäben, und dass diese Fehler, die sich bei den \textls[120]{Unterschieden} zwischen beiden Solstitien \textls[120]{vervierfachen}, die wirkliche Auflösung des Rätsels enthielten. Ich habe Fehler bei astronomischen Instrumenten gefunden, die vielleicht noch versteckter liegen, und wovon ich Sie heute, aus Mangel an Zeit, nicht unterhalten kann. Indess verdient diese Mutmassung vielleicht, dass man darauf achte; um aber die Frage zu entscheiden, werde ich mir wahrscheinlich selbst einen Kreis bei \textsc{Reichenbach} bestellen, der vortrefflich und verhältlich wohlfeil arbeiten soll.« Er fand die Gelegenheit, selbst hierüber Beobachtungen anzustellen, nachdem er nach Königsberg berufen war (Mai 1810), um dort die neue Sternwarte zu bauen und zu übernehmen. Sein erster Versuch, das Wintersolstitium 1813 mit dem 25\,zölligen Meridiankreise von \textsc{Cary} zu bestimmen, scheiterte daran, dass die Ablesungen infolge der Einwirkung der Sonnenwärme bis auf \(10''\) abwichen, weshalb er sich eine Art Schirm gegen die Sonnenwirkung besorgte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Brief an \textsc{Gauss} vom 30. Dezember 1813.}\endgroup.

Auch \textsc{Gauss} reizte die Aufgabe, eine Erklärung für diese Unstimmigkeiten zu finden; nachdem er bereits, wie oben angegeben, die Polhöhe aus dem Polarstern ermittelt hatte, bestimmte er die Schiefe der Ekliptik aus Sonnenbeobtungen am \textsc{Reichenbach}schen Repetitionskreis während des Sommer- und Wintersolstitiums 1813, wozu er in der Zwischenzeit viele sorgfältige Voruntersuchungen mit dem Kreise ausgeführt hatte. Die im \textit{Tagebuch der Sternwarte} ausgeführten Reduktionen der ersten Sommerbeobachtungen ergaben\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Aus der im \textit{Tagebuch der Sternwarte} ausgeführten Reduktion der Beobachtungen geht allerdings nicht sicher hervor, ob dies die endgiltigen Werte sind.}\endgroup:
\begin{center}
\begin{tabular}{@{}llr@{\quad}r@{\qquad\qquad}lr@{\quad}r@{}}
1813 & Juni & 18. & \(23^0\,27'\,52\overset{\prime\prime}{,}09\) & Juni & 26. & \(23^0\,27'\,47\overset{\prime\prime}{,}56\)\\
 & & 19. & 52,23 & & 27. & 52,82\\
 & & 23. & 52,78 & & 29. & 52,78\\
 & & 25. & 52,18 & & 30. & 49,73.
\end{tabular}
\end{center}

Er schreibt hierauf am 2. Juli 1813 an \textsc{Olbers}: »Die Resultate meiner ersten mit dem \textsc{Reichenbach}schen Kreise angestellten Beobachtungen des Polarsterns\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Siehe auch oben S. 57. --- \textsc{Brdl}.}\endgroup\ werden Sie in No. 75 unserer Gel. Anzeigen\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{Werke VI, S. \SourceUncertain{366}{368}. --- \textsc{Brdl}.}\endgroup\ gelesen haben. .\ .\ .\ .\ .\ .\ .\ In der letzten Zeit habe ich mit dem Kreise das Solstitium
\clearpage\SourceLeaf{459}\HistoricalHead{62}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent beobachtet. Es ist doch sonderbar, dass auch aus diesen Beobachtungen, die aus \(\alpha\) Ursae min. bestimmte Polhöhe zu Grunde gelegt, die Schiefe der Ekliptik ungefähr ebenso folgt, wie sie Hr. v. \textsc{Zach} aus den Sommersolstitien gefunden hat, etwa \(6''\) grösser, als man sie im Mittel anzunehmen pflegt. Ich werde indess auf meine Beobachtungen nicht eher Gewicht legen, als bis sie ihre Selbständigkeit erhalten haben, also bis ich wenigstens auch die obere Kulmination des Polarsterns und das Wintersolstitium observiert habe. Es ist mit dieser Erscheinung doch sonderbar. Jede Nachlässigkeit des Beobachters wirkt in diesem Sinn, wenn die Ebene des Instrumentes nicht gehörig vertikal, oder die Gesichtslinie nicht gehörig berichtigt ist, oder die Beobachtung zu weit vom Vertikalfaden entfernt gemacht wird, oder wenn man bei Reduktion der Zenithdistanzen auf die in der Kulmination die Glieder der 4. Ordnung vernachlässigt. Alles dies findet aber bei den hiesigen Beobachtungen keine Anwendung. \textsc{Bessel} findet zwar aus \textsc{Bradleys} Beobachtungen Sommer- und Wintersolstitien übereinstimmend, allein Mauerquadranten können bei einer so delikaten Untersuchung wohl nichts entscheiden. Wäre das Faktum gewiss und von Refraktion unabhängig, so würde man schliessen müssen, dass der Schwerpunkt der Sonne etwa um \(\tfrac{1}{360}\) des Sonnendurchmessers unterhalb des Sonnenmittelpunktes läge, eine sehr leicht mögliche Sache, wenn die Sonne nur einigermassen aus heterogenen Teilen besteht\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{In dem Briefe an \textsc{Olbers} vom 13. September 1813 scheint \textsc{Gauss} diese Vermutung wieder aufzugeben, weil sonst die aus den Merkurdurchgängen folgenden Werte der Knotenlänge der Merkurbahn auch Differenzen zeigen müssten; in einem weiter unten abgedruckten Briefe an \textsc{Olbers} vom Mai 1819 kommt er jedoch wieder darauf zurück. --- Vergl. auch Werke VI, S. 395---396. --- \textsc{Brdl.}}\endgroup. Was würde nicht ein \textsc{Reichenbach}scher Kreis in der südlichen Hemisphäre für Aufschlüsse geben können!«

Über seine Winterbeobachtungen berichtet er sodann an \textsc{Olbers} am 20. Januar 1814: »Das Wintersolstitium hat mir eine um \(14''\) kleinere grösste Deklination der Sonne gegeben als das Sommersolstitium, die Beobachtungen unter sich stimmen vortrefflich überein. Liegt dies am Instrument, so kann ich es nur auf die Sonnen\textls[120]{wärme} schieben, die ich nächsten Sommer vom Instrument ganz abzuhalten suchen werde; immer ist es sonderbar, dass der Einfluss so konstant ist. Bei \textsc{Zachs} Beobachtungen, unter uns, vermute ich, liegt ein Teil der Unterschiede daran, dass er die Gesichtslinie des Fernrohrs
\clearpage\SourceLeaf{460}\HistoricalHead{63}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 3. PERIODE, GÖTTINGEN 1813---1816.}
\noindent nicht mit der Ebene des Instruments parallel gemacht hat; ich schliesse dies aus Äusserungen des Herrn v. \textsc{Lindenau}, denen zufolge \textsc{Zach} in dem Irrtum steht, dass diese Berichtigung bei astronomischen Beobachtungen nicht nötig sei; an meinem Kreise, wie ich ihn erhielt, war die Korrektion \textls[120]{gross}, und dass v. \textsc{Zachs} Kreis auch einer beträchtlichen Korrektion bedürfe, ist mir daraus wahrscheinlich, weil er die Deklination von \(\alpha\) Bootis um \(5''\) grösser gefunden hat als \textsc{Pond}.«

Worauf \textsc{Olbers} am 26. Februar antwortet: »Mit den Solstitien ist es doch eine eigene Sache, ob ich gleich noch immer zu glauben geneigt bin, dass die Winter- und Sommerschiefe der Ekliptik gleich sei. Noch weniger glaube ich mit \textsc{Lindenau} an eine Verschiedenheit der südlichen und nördlichen Neigungen der Planetenbahnen, unabhängig von den Perturbationen. Die verschiedene Temperatur einzelner Teile unserer Messinstrumente wird, fürchte ich, immer vorzüglich den Sonnenbeobachtungen Grenzen setzen. --- In Paris konnte man mit den Sonnenbeobachtungen bei dem \textsc{Reichenbach}schen Kreise anfangs garnicht zurecht kommen, bis man alle Strahlen, die nicht aufs Objektiv fielen, möglichst abhielt. Aber lässt sich wohl alle partikuläre Erwärmung einzelner Teile des Instruments gänzlich vermeiden?«

Bedeuten \(z_s\) und \(z_w\) die Zenitdistanzen der Sonne im Sommer- und Wintersolstitium, \(\varphi\) die Polhöhe und \(\varepsilon\) die Schiefe der Ekliptik, so ist bekanntlich
\[
\begin{aligned}
z_s&=\varphi-\varepsilon\\
z_w&=\varphi+\varepsilon,
\end{aligned}
\]
\noindent sodass die Beobachtungen der Sonne allein \(\varphi\) und \(\varepsilon\) ergeben. Setzte man aber für \(\varphi\) den aus Fixsternbeobachtungen, besonders des Polarsterns, gefundenen Wert, so ergab sich die erwähnte Differenz in \(\varepsilon\). Daher schreibt \textsc{Gauss} an \textsc{Bessel} am 18. (28?) Mai 1814: »Die Zeit wird mir heute zu kurz, um mich noch über einiges den Repetitionskreis betreffendes mit Ihnen zu unterhalten. Auch meine Beobachtungen geben die Sommerschiefe grösser als die Winterschiefe, oder wenn Sie lieber wollen, die Sonne gibt immer (auch in den Äquinoktien) die Polhöhe kleiner als der Polarstern. Wäre das Faktum gewiss und von Refraktion unabhängig, so würde folgen, dass der Schwerpunkt der Sonne mit dem Mittelpunkt nicht zusammenfällt\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Siehe auch S. 62.}\endgroup; allein ich traue den
\clearpage\SourceLeaf{461}\HistoricalHead{64}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Beobachtungen nicht, solange die Teile des Instruments von der Sonnenwärme stets affiziert werden. Geben Sie mir doch eine kleine Beschreibung Ihres Schirmes. Sonderbar ist es immer, dass die Wirkung so gleichförmig in einem Sinne sein soll; aber von meinen Beobachtungen wenigstens kann ich versichern, dass andere Quellen von Fehlern, die auch immer in diesem Sinne wirkten (z. B. Nichtparallelismus der Gesichtslinie mit der Ebene, biquadratischer Teil der Reduktion auf die Kulmination), ausgeschlossen sind. Doch ein andermal mehr davon.«

Die Aufklärung dieses Umstandes beschäftigte \textsc{Gauss} (und andere) mehrere Jahre hindurch und gab ihm Veranlassung, sich auch mit der Theorie der Refraktion zu beschäftigen, um so mehr, als auch die Polhöhenbestimmungen aus Fixsternen Differenzen zeigten; so schreibt er an \textsc{Olbers} am 23. April 1814: »Es ist sonderbar, dass unser Kreis auch durch Fixsterne auf der Südseite des Zenits, wenn ich deren Deklinationen nach \textsc{Pond} annehme, einige Sekunden weniger für die Polhöhe gibt als der Polarstern. \(\alpha\) Orionis, \(\alpha\) Canis min. und \(\alpha\) Leonis gaben gut übereinstimmend \(51^0\,31'\,52\overset{\prime\prime}{,}5\), der Polarstern \(51^0\,31'\,55\overset{\prime\prime}{,}5\) (Sonne im Sommer etwa \(49''\), im Winter \(51''\)). Ich werde bald anfangen eine Reihe von Beobachtungen zu machen, um die Refraktion unabhängig von fremden Bestimmungen abzuleiten. Es scheint hier immer noch eine Nachlese zu halten zu sein. Dass \textsc{Bessel} sich nur an das \textsc{Mariotte}sche Gesetz hält, ohne auf die Wärmeabnahme Rücksicht zu nehmen, die doch ein unbezweifeltes Faktum ist, will mir nicht ganz gefallen.«

In dem Briefe an \textsc{Olbers} vom 31. Dezember 1814 sagt \textsc{Gauss}, er habe »jetzt einen sehr zweckmässigen Schirm\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Ebenso in dem Briefe an \textsc{Bessel} vom 30. Januar 1815, sowie Werke VI, S. 383---384.}\endgroup{} angebracht, wodurch alles Licht ausser dem aufs Objektiv fallenden völlig abgehalten wird.« Allein der Erfolg blieb ganz der alte und bestätigte sich weiter nach einem weiteren Brief an \textsc{Olbers} vom 7. Januar 1815.

\textsc{Reichenbach}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Brief von \textsc{Gauss} an-\textsc{Olbers} vom 27. November 1815.}\endgroup{} meinte, dass die Biegung des Fernrohrs einen merklichen Einfluss auf die Beobachtungen haben könne; \textsc{Gauss} machte entsprechende Untersuchungen durch Anbringung eines Gewichtes\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Vergl. Werke VI, S. 400.}\endgroup; doch konnte hierdurch auch höchstens ein Teil des Unterschiedes erklärt werden (vergl. die Briefe
\clearpage\SourceLeaf{462}\HistoricalHead{65}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 3. PERIODE, GÖTTINGEN 1813—1816.}\HistoricalFoot{XI\,2 Abh.~3.}{9}
\noindent an \textsc{Olbers} vom 15. Februar und 28. April, sowie an \textsc{Bessel} vom 5. September, abgedruckt S. 67, und den Brief von \textsc{Bessel} an \textsc{Olbers} vom 25. Juni 1817.)

Dagegen meint \textsc{Bessel}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. auch \textit{Auszüge aus mehreren Briefen des H. Prof. Bessel} \ .\ .\ .\ .\ .\ . Zeitschrift für Astronomie, 1. Bd., S. 161 (\textsc{Bessels} Werke III, S. 297) und 2. Bd., S. 130 (nicht abgedruckt in den Werken).}\endgroup{} in seinem Brief an \textsc{Gauss} vom 16. Februar 1815, dass nach seinen scharfen Reduktionen, besonders für Refraktion, aus den Beobachtungen von \textsc{Bradley}, \textsc{Maskelyne}, \textsc{Piazzi}, \textsc{Pond} und ihm selbst übereinstimmende Werte der Schiefe aus Sommer- und Wintersolstitium hervorgehen und fügt hinzu: »\textls[120]{Dagegen \SourceUncertain{stebt}{steht} nur} das Zeugnis der Wiederholungskreise und wie ich glaube nur das der kleineren.« In dem Brief vom 17. Juli 1815 gibt \textsc{Bessel} das Mittel für die mittlere Schiefe aus 15 Beobachtungen des Sommersolstitiums mit \(23^0\,27'\,46\overset{\prime\prime}{,}95\) an und fügt hinzu: »Im vorigen Jahre fand ich
\begin{center}
\begin{tabular}{l@{\qquad}r@{\ \ }r@{\ \ }l}
zur Zeit des Sommersolstitiums & \(23^0\) & \(27'\) & \(47\overset{\prime\prime}{,}65\)\\
»\qquad»\qquad»\ \ Wintersolstitiums & 23 & 27 & 47,35.
\end{tabular}
\end{center}
\noindent Ich gestehe Ihnen, dass mir eine Übereinstimmung bis auf einen Teil der Sekunde nicht unerwartet war.« Auch \textsc{Bessels} spätere Beobachtungen zeigten Übereinstimmung. Er schreibt noch am 1. März 1818 an \textsc{Gauss}: »Auffallend ist doch die \textls[120]{Beständigkeit} meines Kreises\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Des \textsc{Cary}schen. — \textsc{Brdl}.}\endgroup; der grösste Unterschied \textls[120]{einer} der acht beobachteten Sonnenwenden vom Mittel aus allen ist noch nicht \(0\overset{\prime\prime}{,}4\).«

Bis in das Frühjahr 1818 zog sich die Diskussion zwischen \textsc{Gauss} und \textsc{Bessel} über diese Frage hin; die Beobachtungen beider zeigten beständig die gleichen widersprechenden Ergebnisse, ohne dass es gelang, das Rätsel zu lösen. An \textsc{Olbers} berichtet \textsc{Gauss} noch häufig darüber, während der Briefwechsel mit \textsc{Bessel} etwas sparsamer wird. \textsc{Bessels} Beobachtungen gaben auch späterhin das gleiche Ergebnis.

Wir nehmen hier die spätere Entwicklung dieser Angelegenheit vorweg. Nachdem \textsc{Gauss}' Beobachtungen mit dem Repetitionskreise auf der neuen Sternwarte wieder zu dem früheren Ergebnis geführt hatten, schrieb er am 2. August 1817 an \textsc{Olbers}: »Ganz bin ich mit Ihrem Urteil einstimmig über die absolute Genauigkeit der Beobachtungen von \textsc{Pond}. Mir deucht, dass Ihre Bemerkung auch auf unseres \textsc{Bessels} Beobachtungen zum Teil Anwendung findet, und es scheint mir wenigstens sehr gewagt, wenn er seine Polhöhe auf \(0\overset{\prime\prime}{,}25\)
\clearpage\SourceLeaf{463}\HistoricalHead{66}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent zuverlässig hält. Wenn wir, anstatt zu sagen, ich weiss keinen bestimmten Fehler an meinem Instrumente nachzuweisen, sagen wollen, das Instrument hat durchaus keinen Fehler, so haben wir, wenn nun auch die Beobachter mit \textsc{Reichenbach}schen Repetitionskreisen in demselben Tone sprechen, schneidende Gegensätze und ein astronomisches Schisma. In der Tat gibt mein Kreis fortwährend und entschieden die Polhöhe aus Sonnenbeobachtungen \(4''\)--\(5''\) kleiner als aus Beobachtungen des Nordsterns, und ich bin jetzt durchaus ausser Stande, am Instrumente eine konstant wirkende Ursache zu entdecken, die Verminderung der Zenithdistanzen bewirkte. (Meine mit dem angeschraubten neuen Gewicht\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Siehe S. 64 und sonst.}\endgroup{} gemachten Beobachtungen geben aus dem Polarsterne, 158 Beobachtungen, Polhöhe \(51^0\,31'\,49\overset{\prime\prime}{,}3\); genau ebenso viel gibt die Übertragung von der alten Sternwarte, obgleich dort mit dem angesteckten Gewicht beobachtet war; über 200 Sonnenbeobachtungen in Solstitiis geben mit \textsc{Carlinis} Schiefe \(4''\), mit \textsc{Bessels} Schiefe \(5\tfrac{1}{2}''\) weniger.) Aus den Ofener Beobachtungen folgt in demselben Sinn etwa halb soviel, aus den Königsberger nichts; \textls[120]{eines} von den drei Instrumenten kann einmal nicht recht haben, ohne dass \textls[120]{zwei} Unrecht haben. Bei Abwägung der Wahrscheinlichkeit werden immer subjektive Rücksichten influieren, und in der Tat sehr natürlich, weil man sein eigenes Instrument am besten kennt, und die Unmöglichkeit, die Unterschiede aus dieser oder jener Ursache zu erklären, am eigenen Instrumente lebendiger anschaut, als am fremden. Es wäre wohl der Mühe wert, dass ein geübter Beobachter mit \textsc{Reichenbach}schen Kreisen ein Jahr auf dem Kap fleissig Sonne und südliche Zirkumpolarsterne beobachtete. Dies würde uns vielleicht manchen Aufschluss geben. Überhaupt tun zwar die Regierungen jetzt viel für Astronomie durch Erbauung von Sternwarten; aber die Ausrüstung astronomischer Reisen ist seit geraumer Zeit ganz aus der Mode gekommen«, worauf \textsc{Olbers} am 16. August antwortet: »Dass auch unseres \textsc{Bessels} Beobachtungen, ihrer schönen Übereinstimmung untereinander unerachtet, in Ansehung ihrer absoluten Genauigkeit doch zweifelhaft bleiben, darin stimme ich Ihnen vollkommen bei. Wahrscheinlich werden Sie schon wissen, dass \textsc{Littrow} aus \textsc{Bessels} Beobachtungen die Deklination von 23 Sternen abgeleitet hat, und sie alle etwa \(3''\) südlicher findet, als das Mittel aus \textsc{Piazzi}, \textsc{Oriani} und \textsc{Pond}, die nahe miteinander übereinstimmen. Entweder
\clearpage\SourceLeaf{464}\HistoricalHead{67}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 3. PERIODE, GÖTTINGEN 1813---1816.}\HistoricalFoot{}{9*}
\noindent gaben also die Instrumente dieser Astronomen alle Zenithdistanzen zu klein, oder \textsc{Bessels} Kreis alle zu gross. Sollten diese Unterschiede \textls[120]{allein} in Fehlern der Messinstrumente liegen? Oder kann auch \textls[120]{etwas} auf die meteorologischen Werkzeuge, die Art ihrer Aufstellung und Benutzung bei der Refraktions-Verbesserung ankommen? Sollte es gar möglich sein, dass Lokalitäten der Sternwarten und ihrer Umgebungen Einfluss auf die Konstante der Refraktion hätten?«

Im Herbst 1817, nachdem \textsc{Gauss} in der Zeitschrift für Astronomie einen längeren Aufsatz über diesen Gegenstand veröffentlicht hatte (Werke VI, S. 393), sprachen sich \textsc{Gauss} und \textsc{Bessel} über diesen Gegenstand noch folgendermassen aus. \textsc{Gauss} schreibt am 5. September 1817: ». . . . . . so beschränkt sich all mein Beobachten auf den 12-zölligen Repetitionskreis. Ich habe damit das Sommersolstitium ganz nach Wunsch beobachtet; früher hatte ich schon eine schöne Reihe Beobachtungen der untern Kulmination des Polarsterns. Bei allen Beobachtungen war das Gewicht am Fernrohr abgenommen und statt dessen ein anderes an den Alhidadenkreis geschraubt; allein in den Resultaten hat dies gar keine Änderung hervorgebracht. Eine merkliche Biegung des Fernrohres findet also nicht statt, und die Aussicht, dadurch den vielbesprochenen Unterschied der Zirkumpolar- und Sonnenbeobachtungen zu erklären, fällt also weg. Ich bin durchaus ausser Stande, an dem Instrumente eine Ursache anzugeben, die stets Verminderung der Zenithdistanzen hervorbringen müsste. Die Hauptmomente meiner Beobachtungen sind folgende; eine etwas detailliertere Angabe werden Sie nächstens in der Zeitschrift finden. . . . .«

\textsc{Gauss} hatte in dem Briefe an \textsc{Olbers} vom 2. August 1817 bemerkt, dass es ihm sehr gewagt schiene, wenn \textsc{Bessel} seine Polhöhe auf \(0\overset{\prime\prime}{,}25\) für zuverlässig hielte (oben S. 65). \textsc{Olbers} glaubte, vom Inhalt dieses Briefes \textsc{Bessel} vertraulich Mitteilung machen zu müssen; er tat dies am 2. November und fügte hinzu: »Sie werden sich, lieber \textsc{Bessel}, von dieser Mitteilung, da ich keine Erlaubnis dazu habe, nichts merken lassen; ich habe sie aber hauptsächlich deswegen gegeben, weil sie Ihnen vielleicht einen Wink gibt, woher ein, mir bisher ganz unbekanntes Stillschweigen von \textsc{Gauss} über Ihre letzten Arbeiten rühren mag, worüber Sie sich beklagen. Es wäre mir sehr leid, wenn zwischen zwei Männern, die ich am mehrsten liebe und ehre und ohne
\clearpage\SourceLeaf{465}\HistoricalHead{68}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Bedenken für die grössten deutschen Astronomen und Mathematiker halte, irgend eine dauernde Kälte stattfinden sollte.«

Hierauf schrieb \textsc{Bessel} am 18. November desselben Jahres an \textsc{Gauss}: »Ihr Brief urteilt \textls[120]{recht und billig} über den streitigen Punkt. Das subjektive Urteil leugne auch ich nicht, in sofern es nämlich nicht auf der Voraussetzung beruht, dass andere, die etwas anderes finden, dieses verschuldet haben. Diese Voraussetzung ist, wie ich Ihnen, teuerster Freund, wohl nicht zu versichern brauche, nie die meinige gewesen, wenn es darauf ankam, die Beobachtungen von \textls[120]{Ihnen}, \textsc{\textls[120]{Pond}} und anderen unter einander oder mit den meinigen zusammenzuhalten. Von dieser Sünde kann ich mich frei erklären, wenn ich gleich die Überzeugung habe, dass nicht \textls[120]{alle} Beobachter im Stande sind, die \textls[120]{gehörige} Vorsicht anzuwenden. --- Wenn ich anfangs, als ich die starken Unterschiede meiner Beobachtungen von andern noch nicht kannte, ohne eine weitere Bemerkung äusserte, meine Polhöhe scheine bis auf \(0\overset{\prime\prime}{,}25\) richtig zu sein, so, beruhte dies nur auf der vollkommenen Harmonie, aller aus \textls[120]{meinen} Beobachtungen gezogenen Folgerungen unter sich, wie ich auch angegeben zu haben glaube. In dieser Harmonie unter sich stehen auch meine Beobachtungen \textls[120]{nicht allein}, sondern sie stehen den \textsc{Bradley}schen zur Seite, und ich glaube, es war nicht ganz ohne Grund, wenn ich, in einem Briefe, den \textsc{Lindenau}, wenn ich nicht irre, hat abdrucken\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Siehe Fussnote 1) auf Seite 65. --- \textsc{Brdl}.}\endgroup{} lassen, sagte, dass ich der \textls[120]{Übereinstimmung} lieber traue als der \textls[120]{Abweichung}, und deshalb die Abstände beider Wendekreise vom Äquator als gleich annähme. --- Jetzt aber haben sich so starke Unterschiede gezeigt, dass wir sehr Unrecht haben würden, wenn wir uns beruhigen wollten. Es ist nicht sowohl ein Streit der Beobachter als ein Streit der Instrumente; dass \textls[120]{diese} allein Schuld an dem Unterschiede sind, ist klar, wenn man sieht, dass alle kleinen Repetitionskreise, alle grossen und \textsc{Bradleys} Quadrant und mein Kreis besondere Klassen bilden. Ihr Urteil, dass die kleinen Kreise nicht den grösseren nachzusetzen sind, weil sie kleiner sind, ist unbestreitbar; wenn ich sie nachsetzte, so war es nur, weil jene der Übereinstimmung näher kamen. Allein ich weiss auch wohl, dass die Übereinstimmung zweier Instrumente, noch weniger also wohl eines Instruments mit einer angenommenen Hypothese, nicht \textls[120]{entscheidend} ist. --- Die Zeit muss und wird die Rätsel, die man nicht leugnen kann, gewiss aufklären.
\clearpage\SourceLeaf{466}\HistoricalHead{69}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 3. PERIODE, GÖTTINGEN 1813---1816.}
\noindent Dass Ihre Hoffnung wegen des Gegengewichts getäuscht ist, ist zu bedauern, da die Sache dadurch noch verwickelter wird. Sollte \textsc{Bohnenberger} Recht haben, wie es gerade nicht unwahrscheinlich sein würde, wenn wirklich eine kleine Beweglichkeit der Achse stattfände, so müsste sich dieses, falls ich übrigens seine Äusserung recht verstanden habe, sehr leicht ausmachen lassen, wenn man die Nonien vor jeder Beobachtung abläse oder --- doch Sie besitzen selbst einen Kreis und ich keinen!

»Wir gewinnen offenbar, wenn wir die Instrumente in gewissen Beziehungen immer schärfer prüfen; wir werden dadurch von den möglichen Fehlerquellen immer mehrere ausschliessen. Aus diesem Grunde habe ich die Verwendung einiger Wochen nicht gescheut, um die Teilungen meines Kreises \textls[120]{aufs Neue} zu untersuchen.«

Die Anspielung auf \textsc{Bohnenberger} in diesem Briefe bezieht sich auf dessen Vermutung, dass eine durch die Schwerewirkung verursachte Exzentrizität der Repetitionskreise den Unterschied hervorbringen könnte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Bohnenberger}, \textit{Zusatz zu dem Schreiben des Herrn Hofrat Gauss}, Zeitschrift für Astronomie, Bd. 4, Juli-August 1817, S. 141. --- Vergl. auch \textit{Auszug aus einem Schreiben des Hrn. Prof. Bessel}, ebendort Bd. 5 (1818), S. 267 (\textsc{Bessels} Werke II, S. 8).}\endgroup. Hierdurch schienen sich in der Tat die Differenzen zu erklären, wenigstens wurde dadurch zunächst eine Fehlerquelle festgestellt, die als deren Ursache gelten mochte. Nach weiteren sorgfältigen Untersuchungen schreibt \textsc{Gauss} an \textsc{Bessel} am 25. März 1818: »Für die Beobachtungen der letzten Wintersonnenwende habe ich die Klemme am Kreise an der Objektivseite anbringen lassen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Zur Prüfung von \textsc{Bohnenbergers} Hypothese. --- \textsc{Brdl.}}\endgroup; die Beobachtungen sind zwar nicht zahlreich, scheinen aber doch anzuzeigen, dass der von \textsc{Bohnenberger} relevierte Umstand nicht ohne Grund ist. Ich gebe Ihnen meine Beobachtungen zu eigener Reduktion nach beliebigen Elementen und füge nur das Resultat bei, welches ich selbst nach \textsc{Carlinis} Refraktions- und Sonnentafeln erhalten habe« . . . . folgen die Beobachtungen . . . . . »Nach \textsc{Carlinis} Schiefe der Ekliptik und unter Voraussetzung, dass die Zenithdistanzen bei der alten Lage der Klemme der Korrektion \(Q\sin z\), bei der neuen \(-Q\sin z\) bedürfen, stehen meine Resultate so:
\begin{center}
\begin{tabular}{@{}l@{\ \ }l@{\quad}r@{}}
Polhöhe & Nordstern (nach Ihren Tafeln) & \(51^0\,31'\,49\overset{\prime\prime}{,}30-0{,}644\,Q\phantom{{}+d\varepsilon.}\)\\
 & Sommersolstitium von 1817 & \(45{,}21+0{,}472\,Q+d\varepsilon\phantom{.}\)\\
 & Wintersolstitium von 1817 & \(48{,}26-0{,}966\,Q-d\varepsilon.\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{467}\HistoricalHead{70}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Mein Wintersolstitium von 1814 haben Sie selbst, aber wie ich glaube nach andern Refraktionstafeln berechnet. Dürfte man annehmen, dass \(Q\) \textls[120]{damals} denselben Wert hatte wie 1817 (der Kreis ist aber mittlerweile auseinander genommen gewesen), so scheint die Vergleichung beider Wintersolstitien ungefähr \(Q=2\overset{\prime\prime}{,}5\) zu geben (ich werde aber diese Rechnung erst genau machen müssen). Dann würde der Nordstern noch etwa \(1\frac{1}{2}\) Sekunden mehr geben als die Sonne. Dies kommt nahe mit dem überein, was \textsc{Oriani} und \textsc{Littrow} mit dreifüssigen Kreisen gefunden haben.«

Die interessante Diskussion zwischen beiden über diesen Gegenstand schliesst mit diesem Briefe; nur am 1. April 1819 stellt \textsc{Bessel} in einem Briefe an \textsc{Gauss} nochmals seine übereinstimmenden Ergebnisse von 1814 bis 1818 zusammen. In dem Briefe an \textsc{Olbers} vom 31. März 1818 stellt \textsc{Gauss} fest, dass seine Beobachtungen des letzten Wintersolstitiums der \textsc{Bohnenberger}schen Hypothese günstig sind, dass diese aber nur einen Teil des beobachteten Unterschiedes der Polhöhe aus Stern- und Sonnenhöhen erklärt.

Die nun erschienene \textsc{Bessel}sche Bearbeitung der \textsc{Bradley}schen Beobachtungen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Siehe Fussnote 1) auf Seite 59.}\endgroup{} und \textsc{Gauss}' Beschäftigung mit dem inzwischen (April 1818) in Göttingen eingetroffenen \textsc{Repsold}schen Meridiankreise gaben jetzt einen neuen wichtigen Stoff zur Unterhaltung und auch im Briefwechsel mit \textsc{Olbers} tritt die so lange behandelte Frage der Solstitien in den Hintergrund. \textsc{Gauss} scheint nun auch seine Beobachtungen mit dem Bordakreise aufgegeben zu haben. Es begegnete ihm wohl hier zum erstenmale, dass eine von ihm begonnene Untersuchung fehlschlug, während sie von anderer Seite mit Erfolg durchgeführt wurde. Der Grund lag in der Mangelhaftigkeit seiner instrumentellen Hilfsmittel und er mag es schwer empfunden haben, dass seine Sternwarte noch weit davon entfernt war, so ausgerüstet zu sein, dass er auch auf dem Gebiet der beobachtenden Astronomie die Hoffnungen erfüllen konnte, die die wissenschaftliche Welt auf ihn zu setzen gewohnt war. Schliesslich musste doch die \textsc{Bohnenberger}sche Hypothese als der wahre Grund der Unstimmigkeiten\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergl. zu dieser Frage auch noch die Briefe von \textsc{Olbers} an \textsc{Bessel} vom 20. April 1820, 2. Dezember 1823 und von \textsc{Bessel} an \textsc{Olbers} vom 25. April 1822.}\endgroup{} angesehen werden. \textsc{Gauss} selbst spricht sich in den G. G. A., Juni 1820 (Werke VI,
\clearpage\SourceLeaf{468}\HistoricalHead{71}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 3. PERIODE, GÖTTINGEN 1813---1816.}
\noindent S. 431) dahin aus und ebenso \textsc{Bessel} in einem Aufsatz\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textit{Über die Abweichung der Fixsterne,} unterm 29. August 1822 eingesandt.}\endgroup{} in \textsc{Bodes} Astronomischem Jahrbuch für 1825, S. 208.

Etwa zur gleichen Zeit\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Im \textit{Tagebuch der Sternwarte} ist als Tag der Ankunft des Heliometers unzweideutig der 23. Mai 1814 angegeben, während es nach dem folgenden Brief an \textsc{Bessel} schon vor dem 18. Mai eingetroffen sein müsste. Vielleicht ist das Datum dieses Briefes verschrieben und soll 28. Mai heissen.}\endgroup, in der die beiden \textsc{Reichenbach}schen Repetitionsinstrumente eintrafen, erhielt \textsc{Gauss} auch ein vor mehr als einem Jahr bestelltes Heliometer\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Vergl. auch Werke VI, S. 377. Es ist das erste von \textsc{Fraunhofer} hergestellte Heliometer; es besass ein einziges geteiltes Objektiv, während \textsc{Dollond} vor das eigentliche Objektiv eine zerschnittene Linse gesetzt hatte. Vergl. auch Brief an \textsc{Bessel} vom 13. November 1814.}\endgroup{} von \textsc{Fraunhofer}. Er schreibt darüber an \textsc{Bessel} am 18.\,(28.?) Mai 1814: »An kleinern Sachen, die schon auf der alten Sternwarte benutzt werden können, habe ich indes seit \(1\frac{1}{2}\) Jahren verschiedene schätzbare, in ihrer Art meisterhafte Stücke acquiriert . . . .\SourceUncertain{,}{;} vor einigen Tagen auch aus demselben Institut ein herrliches achromatisches Heliometer, 43 Pariser Zoll Brennweite, 34 Linien Öffnung. Der geniale Künstler hat an diesem Instrument mehreres eigentümliche angebracht; besonders wichtig ist die Einrichtung, dass die Messungen damit durch Repetition vervielfacht und dadurch von den Lokal-Unvollkommenheiten der Schraube unabhängig gemacht werden können. Die Präzision des Fernrohrs ist ungemein gross. Ich habe nur erst ein Paar Probeobservationen an terrestrischen Objekten, der Sonne, dem Jupiter und Mond gemacht. Wenn ich von der Repetition abstrahierte und nach gewöhnlicher Art den Error Indicis bestimmte, gingen die grössten Unterschiede \textls[120]{unter sich} nur auf \(\frac{1}{2}\) Sekunde. Ich freue mich besonders auf die Beobachtungen von Kometen und Asteroiden, wenn sie in den Bereich von gut bestimmten Sternen kommen. Erlauben Sie mir hier eine Frage. Ihr Heliometer ruht, meine ich, auf einem Äquatoreal; aber Sie bestimmten die Position des Kometen von 1811 nur durch Abstände von zwei Sternen, oder den bewegten Kometen durch verschiedne Abstände von einem Stern. Finden Sie es denn nicht tunlich, den Positionswinkel unmittelbar am Instrument zu beobachten? Vorausgesetzt, dass die Teilung an dem Rotationszirkel mit hinlänglicher Genauigkeit, kann man, obgleich kein Nonius da ist, und die Teilung nur in ganzen Graden, beim Ablesen nicht leicht über \(3'\) fehlen, und dies kann bei einer Distanz von \(19'\) erst einen Irrtum von \(1''\) hervorbringen.
\clearpage\SourceLeaf{469}\HistoricalHead{72}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Mir deucht, dass man auf diese Weise auch den Positionswinkel bei einem Doppelstern mit vieler Genauigkeit müsse bestimmen können, nur dürfte man zu diesem Behuf die beiden Bilder nicht sowohl zur Deckung, sondern bei vergrösserter Distanz der Objektivhälften die vier Bilder auf eine gerade Linie bringen. Ich denke für unser Heliometer auch ein parallatisches Stativ machen zu lassen, auch in der Absicht, das Auffinden kleinerer Sterne, oder grösserer am Tage, zu erleichtern und möglich zu machen.« Ein älteres Heliometer war bereits auf der Sternwarte vorhanden. Im Briefe an \textsc{Olbers} vom 15. Juni 1814 kündigt \textsc{Gauss} auch diesem die Ankunft des Heliometers an und bemerkt dazu: »Ein \textsc{Dollond}sches Heliometer habe ich nie gesehen; ich meine aber, dass diese meistens so eingerichtet sind, dass vor ein \textls[120]{vollständiges} achromatisches Fernrohr zwei (nichtachromatische) Objektivhälften von bedeutender Brennweite vorgesetzt werden, deren Zentrumdistanz durch Skale und Vernier gemessen wird; wenigstens ist das Seeberger Heliometer so nach \textsc{Nicolais} Beschreibung; denn dieser (welcher es nur obenhin betrachtet hatte) erzählte mir gestern, dass es nur Plangläser schienen; ebenso wird wahrscheinlich das Königsberger sein, da es als Akzessorium zu einem vollständigen Äquatoreal gehört. Ein solches Heliometer kann also, als optisches Werkzeug betrachtet, nicht mehr leisten, als ein gemeines Fernrohr von grosser Brennweite. Bei dem unsrigen ist nur \textls[120]{Ein} zerschnittenes achromatisches Objektiv von 43 Par. Zoll Brennweite, 34 Lin. Öffnung, 4 Vergrösserungen von 50, 70, 100, 150. Dies Fernrohr, wenn beide Objektivhälften zusammengebracht werden, ist von ungemeiner Vollkommenheit; ich habe weder Mond noch Sonne je schöner gesehen. Am Monde drängt sich mir \textls[120]{unwillkürlich} die Körperlichkeit der Gebirgsgegenden auf; auf der Sonne zeigen sich jetzt ausser einem kleinen Flecken nebst drei oder vier \textls[120]{sehr} kleinen andern dabei überall Ungleichheiten, namentlich habe ich heute nordöstlich eine Stelle sehr auffallend bemerkt, die gerade so aussieht, wie bald nach Sonnenuntergang im orangefarbenen Abendhimmel ein weissliches Wölkchen, gewiss werden Sie es nach Empfang dieses Briefes auch noch mit Ihrem schönen \textsc{Dollond} wahrnehmen können. Saturn habe ich noch nicht gesehen. --- Die Entfernung der Centrorum der Objektivhälften wird durch Umläufe und Teile (\(\frac{1}{1000}\) leicht abzulesen) einer trefflich gearbeiteten Schraube gemessen, ein Umgang beträgt \(56''\). Verschiedene Bestimmungen des Error Indicis aus grossen und kleinen Objekten, himmlischen und irdischen,
\clearpage\SourceLeaf{470}\HistoricalHead{73}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 3. PERIODE, GÖTTINGEN 1813—1816.}\HistoricalFoot{XI\,2 Abh.\ 3.}{10}
\noindent geschlossen, differieren selten \(\frac{1}{2}\) Sekunde. Doch soll vom Error Indicis eigentlich gar keine Rede sein, denn das Instrument ist zum \textls[120]{Repetieren} eingerichtet, so dass die etwaigen lokalen Ungleichheiten der Schraube ganz eliminiert werden. Heute Nachmittag \(4\frac{1}{2}\) Uhr war der Abstand des grössten Fleckens vom nächsten Rande \(5'\,52\overset{\prime\prime}{,}3\). Ich habe mit \textsc{Nicolai} Beobachtungen der Sonnenflecken verabredet; er soll die Rektaszensionen am Passageninstrument beobachten, ich will die Abstände vom Rande messen und zur Ergänzung die Deklinationen, so gut es gehen will, am Mauerquadranten. Dies ist freilich ein schlechter Notbehelf, das Beste wäre ein Fadenmikrometer auf einer parallatischen Maschine. Indessen habe ich ein parallatisches Stativ für unser Heliometer in München bestellt und hoffe dann, wenn ich es erst besitze, sogleich die Positionswinkel \textls[120]{unmittelbar} mit ziemlicher Schärfe messen zu können, so dass die \textls[120]{Zeit} gar nicht mehr beim Messen zu helfen braucht. Vorerst liegt das Heliometer nur auf einem elenden Stativ. Was für schöne Kometenbeobachtungen werde ich dann künftig machen können. Entdecken Sie uns nur bald einen.«

Als \textsc{Olbers} darauf fragte, was aus dem früher auf der Göttinger Sternwarte befindlichen \textsc{Dollond}schen Heliometer geworden sei, antwortet \textsc{Gauss} am 7. Juli 1814: »Dass ich bei meiner Äusserung, ich habe noch kein \textsc{Dollond}sches Heliometer gesehen, dasjenige ignorierte, dessen Sie erwähnen und das allerdings nebst andern meistens unbrauchbaren Sachen nach \textsc{Kaestners} Tode für die Sternwarte angekauft ist, hat seinen Grund darin, weil dasselbe weder von \textsc{Dollond} ist (sondern von \textsc{Baumann}), noch auch die \textsc{Dollond}sche Einrichtung hat (sondern die \textsc{Bouguer}sche). Sie können aus der Probe, die \textsc{Kaestner} davon gibt, sehen, dass dieser damit auf \(11''\) falsch gemessen hat, dass also dies unbehülfliche Ding kaum so viel leistet, wie ein guter Spiegelsextant. Jene Äusserung von mir bezog sich nur darauf, dass ich nicht wüsste, wie \textsc{Dollond} \textls[120]{nach} Erfindung der achromatischen Gläser seine Heliometer eingerichtet hat. In den Aufsätzen, die dieser Künstler zuerst vor Erfindung der achromatischen Gläser über seine Erfindung in den Philosophical Transactions gab, spricht er von einer dreifachen Einrichtung, 1. ein zerschnittenes Objektiv allein, 2. ein solches von langer Brennweite vor einem ganzen dito von kürzerer, 3. ein solches vor einem Spiegelteleskop. Die \textsc{Fraunhofer}sche Einrichtung, ein zerschnittenes achromatisches Objektiv \textls[120]{allein} anzuwenden, scheint
\clearpage\SourceLeaf{471}\HistoricalHead{74}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent \textsc{Dollond} nicht ausgeführt zu haben; immer scheint er vor das vollständige Objektiv ein zerschnittenes von langer Brennweite zu setzen. Nun wusste ich nicht, ob \textls[120]{dieses} wieder achromatisch oder einfach sei. Allein \textsc{Nicolai} schreibt mir heute, dass auf der Seeberger Sternwarte zwei \textsc{Dollond}sche Heliometer vorhanden sind, wovon das eine wirklich achromatisch sei (übrigens sonderbar genug von negativer Brennweite oder konkav; aus seinen Angaben schliesse ich auf \(-30\) Fuss). Auf diese Art gewinnt allerdings \textsc{Dollond} eine achtmal so grosse Skale, als das meinige hat; das Ablesen kann also mit dem Nonius geschehen, trotzdem glaube ich, dass an dem meinigen die äusserst trefflichen Schrauben eher noch \textls[120]{grössere} Genauigkeit geben, selbst ohne zu repetieren. Einen wichtigen Vorzug hat aber die \textsc{Dollond}sche Einrichtung unstreitig in der grössern Schnelligkeit bei Messungen grosser Winkel; bei der Sonne ist es immer lästig, 70 Drehungen zu machen, und so möchte auch wohl bei einem \textbf{sehr} häufigen Gebrauch die \textsc{Dollond}sche Einrichtung den Vorzug grösserer Dauerhaftigkeit haben. Dagegen muss man bei derselben in Ansehung des Sehens sehr verlieren, an Helligkeit enorm, auch wohl an Deutlichkeit. Wenigstens vermute ich, dass das zerschnittene Objektiv auf der Seeberger Sternwarte nicht recht vollkommen ist, da \textsc{Nicolai} bemerkt, dass bei weiterm Ausziehen der Okularröhre Bilder, die sich vorher berührten, sich trennen, wie dies (obwohl bei konvexen Objektiven in entgegengesetztem Sinn) bei den gemeinen Gläsern längst bemerkt wurde, worüber auch \textsc{Kaestner}, der \textsc{Lalandes} richtige Vorschriften ganz falsch beurteilte, ein Langes und Breites hat. Bei unserm Heliometer findet dies Phänomen nicht statt. Doch ich sehe, dass ich selbst lang und breit werde und Sie nur ermüden muss.«

\textsc{Gauss} beklagte sich jedoch bald über die schlechte Montierung des Heliometers; er hatte kein brauchbares Stativ dazu und beantragte die Anschaffung eines solchen in einer Eingabe an das Ministerium vom Mai 1814 in der er sich folgendermassen ausspricht:

»Ewr. Exzellenzen habe ich untertänigst Anzeige zu machen, dass vor einigen Tagen aus München ein bereits vor anderthalb Jahren bei dem kgl. bayrischen Salinenrat \textsc{von Reichenbach} --- welcher bekanntlich dort in Verbindung mit dem Geheimrat \textsc{von Utzschneider} und dem Optikus \textsc{Fraunhofer} ein durch bewundernswürdige Arbeiten berühmt gewordenes Institut für Verfertigung astronomischer und optischer Instrumente errichtet hat --- für die
\clearpage\SourceLeaf{472}\HistoricalHead{75}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 3. PERIODE, GÖTTINGEN 1813---1816.}\HistoricalFoot{}{10*}
\noindent hiesige Sternwarte bestelltes \textls[120]{Heliometer} angelangt ist. Mit dieser Bestellung hat es folgende Bewandnis.

»Im Jahr 1810, wo für die hiesigen Universitätsinstitute ein besonderer Fonds gestiftet war, wurden davon der Sternwarte jährlich 1750 Franken bestimmt. Die kurrenten Ausgaben, auch mit Einschluss meiner darauf angewiesenen Logisentschädigung, absorbierten davon ungefähr die Hälfte. Die zweckmässigste Verwendung des Überschusses schien mir zu sein, wenn ich damit die künftige Ausrüstung der neuen Sternwarte mit solchen Instrumenten, wie sie der heutige Zustand der praktischen Astronomie erheischt, vorbereitete. Freilich konnten von jenem Überschusse nur solche Stücke angeschafft werden, deren Preis mit der beschränkten Grösse desselben im Verhältnis standen, zumal da mein Wunsch, jene Überschüsse von mehrern Jahren zuweilen für Ein Instrument sammeln zu können, obgleich von dem damaligen Studiendirektorium gutgeheissen, doch nachher in der Ausführung Hindernisse fand. Indes blieb dabei mein Grundsatz, dass alles Anzuschaffende in seiner Art von der ersten Vollkommenheit sein müsste, um auch der neuen Sternwarte ganz würdig zu sein; ausserdem hielt ich es für notwendig, meine Wahl auf solche Instrumente zu richten, deren Einrichtung schon einen nützlichen Gebrauch in dem Lokale der alten Sternwarte zuliess. Auf diese Weise wurden (verschiedner Kleinigkeiten nicht zu erwähnen) im Jahre 1812 ein zwölfzölliger Repetitionskreis, im Jahr 1813 ein achtzölliger Theodolit, beide von \textsc{Reichenbach}, angeschafft; beide Instrumente haben schon mannigfaltigen Gebrauch gewährt und sind in ihrer Art wahre Zierden der Sternwarte. Für das Jahr 1814 war schon gegen Ende des Jahres 1812 das jetzt fertig gewordene 43-zöllige Heliometer bestellt, dessen Preis zufolge eines Schreibens des Geheimrats von \textsc{Utzschneider} 420 Gulden nach 24 fl. Fuss, oder \(233\tfrac{1}{3}\) Taler nach Konventionsgeld ist. Ich zweifle um so weniger, dass Eure Exzellenzen die Annahme dieses Instruments genehmigen werden, da

1) ein Heliometer ein wesentliches Bedürfnis einer gehörig ausgerüsteten Sternwarte ausmacht und auch schon auf der alten Sternwarte ebenso gut wie künftig auf der neuen gebraucht werden kann, und

2) das jetzt in Frage stehende so ausgefallen ist, dass es als ein Meisterwerk betrachtet werden kann, wie es sich freilich von dem grossen Künstler erwarten liess.
\clearpage\SourceLeaf{473}\HistoricalHead{76}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
»Was übrigens die Bezahlung betrifft, die nicht füglich durch bare Übersendung des Geldes geschehen kann, so bemerke ich nur, dass dieselbe für die beiden früher angeschafften Instrumente durch Wechsel auf Augsburg geleistet wurde, welche, da die hiesigen Geldnegocianten auf Augsburg keine Geschäfte machen, damals durch den damaligen Rendanten der Universitätskasse \textsc{Kienitz} aus Kassel herbeigeschafft wurden.

»Noch muss ich bemerken, dass dieses Heliometer noch kein besonderes Stativ hat. Es ist von München noch keines mitgeschickt, weil keines ausdrücklich bestellt war und der Künstler nicht wusste, ob ein mehr oder weniger künstliches Stativ gewünscht werde. Ich habe das Heliometer daher einstweilen auf das Stativ eines von den Fernrohren gesetzt, die sich auf der Sternwarte befinden, welches freilich für den Augenblick als Notbehelf dienen kann, aber der Vortrefflichkeit des Instruments selbst durchaus unwürdig ist. Dieses kann nur dann erst alles leisten, wozu es tüchtig ist, wenn es ein besondres, angemessenes Stativ hat. Man hat die Wahl zwischen einem ordinären Fernrohrstativ und einem sogenannten parallatischen Stativ; ersteres wäre etwas wohlfeiler, allein letzteres gewährt so mannigfaltige und wichtige Vorteile, dass ich nur für dieses stimmen kann, zumal da dessen Preis immer kein sehr grosses Objekt sein kann. Ich bitte demnach Ewr. Exzellenzen um die Erlaubnis, für das Instrument ein besondres parallatisches Stativ in München bestellen zu dürfen. Bekannt ist es übrigens schon und die drei hierher gelieferten Instrumente geben davon jedem Kenner auffallende Beweise, dass das dortige mathematisch-optische Institut seine Preise ungemein billig setzt; in Beziehung auf dieses Stativ kann ich, wenn es gewünscht wird, auch vorher erst anfragen.«

Aus dem genannten Grund und wegen der beschwerlichen Benutzung beschränkte sich \textsc{Gauss} zunächst darauf, einige Voruntersuchungen mit diesem Instrument zu machen; so bestimmte er die Vergrösserungen (Eintragung in das \textit{Tagebuch der Sternwarte} vom 8. Juni 1814) und stellte mit Hilfe des \textsc{Reichenbach}schen Theodoliten eine Zeichnung des Umrisses des Jakobikirchturms her (Eintragung in das \textit{Tagebuch} vom 20. August), um diesen zur Bestimmung des Skalenwertes benutzen zu können; vereinzelt mass er die Durchmesser der Sonne und des Jupiter, auch des Saturnringes und des Uranus.

Im April 1815 erhielt er endlich das neue Stativ, aber auch hiernach
\clearpage\SourceLeaf{474}\HistoricalHead{77}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 3. PERIODE, GÖTTINGEN 1813---1816.}
\noindent erlebte er nicht viel Freude an dem Instrument. Es bahnte sich auch hierüber ein Meinungsaustausch mit \textsc{Bessel} an. Dieser besass anfangs ein altes \textsc{Dollond}sches Heliometer und erhielt später (1829) ein grosses \textsc{Fraunhofer}sches\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\textsc{Wolf}, \textit{Handbuch der Astronomie}, II. Band, S. 140. --- Vergl. auch Briefe von \textsc{Bessel} an \textsc{Olbers} vom 13. Januar 1820 und vom 4. Juni 1829.}\endgroup{} von 5 Zoll Öffnung. \textsc{Gauss} versuchte nach der neuen Montierung nach Ausweis des \textit{Tagebuchs der Sternwarte} einige Messungen des Venus\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Brief an \textsc{Olbers} vom 29. Mai 1815, Werke XI, 1, S. 293.}\endgroup- und des Marsdurchmessers, sowie des Saturnringes (1815 Mai --- Oktober). Auch beobachtete er den Kometen 1815\,II; nur die letztere dieser Beobachtungen hat er selbst veröffentlicht\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Werke VI, S. 388.}\endgroup. Seinen Plan, Sonnenflecken gemeinsam mit \textsc{Nicolai} zu messen, über den er an \textsc{Olbers} am 15. Juni 1814 (siehe oben Seite 73) berichtet, gab er schliesslich ganz auf und schrieb darüber an \textsc{Olbers} im Juni 1815: »Zur Beobachtung von Sonnenflecken habe ich alle Lust verloren. Ich hatte vor 10 Tagen einen ausgezeichnet schönen Flecken scharf beobachtet; ein paar Tage nachher hatte sich die Gruppe so verändert, dass ich garnicht mehr wusste, was ich beobachten sollte. \textls[120]{Isolierte} Flecke hatte ich schon im vorigen Jahre mehreremale zu beobachten angefangen, die bald nachher mitten auf der Sonne ganz verschwunden waren. Das Aufstellen des Heliometers, das Beobachten selbst etc. kostet zu viel Mühe, als dass ich sie an ein so betrügerisch-undankbares Geschäft verschwenden sollte. Erst wenn ich einmal dem Heliometer einen bleibenden Platz geben kann, werde ich solche Beobachtungen wieder anfangen«. Ähnlich klagt er in einem im astronomischen Jahrbuch für 1818 abgedruckten Briefe an \textsc{Bode} (Werke VI, S. 388---389), in dem er sagt, dass er gute Kreismikrometerbeobachtungen vorzöge.

Im Mai 1817 schickte er nach einem schon im Juni 1816 gefassten Entschluss\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{Brief an \textsc{Olbers} vom 4. Juni 1816.}\endgroup{} das Heliometer an \textsc{Fraunhofer} zurück zur Vornahme einiger Verbesserungen und erhielt es auch im November 1817 wieder mit einem neuen Objektiv\begingroup\GaussNewcommand{\thefootnote}{5)}\footnotemark\footnotetext{Brief an \textsc{Bessel} vom 5. September 1817 und an \textsc{Olbers} vom 2. Dezember 1817.}\endgroup. Er kam aber auch auf der neuen Sternwarte nicht dazu, davon einen wirklichen Gebrauch zu machen, wie er an \textsc{Bessel} am 25. März 1818 schreibt: »Gegenwärtig kann ich des Lokals wegen noch gar keinen Gebrauch davon machen; die Zimmer, wo es in Zukunft seinen Platz haben wird, werden
\clearpage\SourceLeaf{475}\HistoricalHead{78}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent erst in diesem Sommer fertig. Die zwei bis jetzt fertigen Zimmer können es nicht aufnehmen, da sie jetzt mit Spiegelteleskopen etc. wie ein Warenlager vollgepfropft sind.«

In seinem Briefe vom 5. Februar 1818 fragte \textsc{Bessel}, ob \textsc{Gauss} »nicht eine Anweisung zum \textls[120]{richtigen} Gebrauche des Heliometers« --- über das damals noch keine rechte Theorie vorhanden war --- »bekannt machen wolle«, worauf \textsc{Gauss} am 25. März antwortet: »Ich bin zwar nicht abgeneigt, in Zukunft einmal etwas über den Gebrauch des Heliometers zu schreiben; ich werde aber damit warten müssen, bis ich erst selbst hinlängliche Erfahrungen eingesammelt habe.« Es kam aber nicht dazu, da seine Zeit durch andere Beschäftigungen in Anspruch genommen wurde.

Späterhin gab \textsc{Hansen} 1827 eine Theorie des Heliometers\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textit{Ausführliche Methode, mit dem Fraunhoferschen Heliometer Beobachtungen anzustellen}. Gotha 1827.}\endgroup, und \textsc{Bessel} veröffentlichte 1841 die Ergebnisse seiner Untersuchungen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textit{Besondere Untersuchung des Heliometers der Königsberger Sternwarte}, Astronom. Untersuchungen, Seite 55 ff.}\endgroup. \textsc{Bessel} war hierbei auch auf die dazu nötigen dioptrischen Untersuchungen gekommen, gerade in derselben Zeit wie \textsc{Gauss}, der seine Abhandlung \textit{Dioptrische Untersuchungen} im Dezember 1840\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Werke V, S. 243.}\endgroup{} der Göttinger Sozietät vorlegte. \textsc{Bessel} schreibt daher am 20. Januar 1841 an \textsc{Gauss}: »Die gütige schnelle Übersendung Ihrer Abhandlung über Dioptrik erkenne ich mit dem lebhaftesten Danke an. Ich habe sie gestern erhalten und --- ziemlich vertraut mit ihrem Gegenstande --- schnell durchlesen können. Ihre meisterhafte Behandlung darf ich nicht hervorheben; sie ist in der Ordnung, denn Niemand hat bis jetzt entscheiden können, ob der wesentliche Inhalt, oder die Form, in welcher er erscheint, in Ihren Arbeiten \textls[120]{am meisten} hervortreten. --- Diese Abhandlung erregt mein Interesse noch von einer dritten Seite; denn es hat sich getroffen, dass ich selbst das Unglück gehabt habe, vor drei Wochen einen Aufsatz über dieselbe Aufgabe an \textsc{Schumacher}\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{\textit{Über die Grundformeln der Dioptrik}, A.\,N. Bd. 18, S. 97 (1841). --- \textsc{Brdl}.}\endgroup{} zu senden. --- Schon vor vielen Jahren hatte ich die \textls[120]{Ordnung} bemerkt, welche die Ausbeutung der einfachen Eigenschaften der Kettenbrüche in diese Materie bringt. Eine damalige Ausarbeitung darüber wartete auf eine \textls[120]{Gelegenheit} zur Bekanntmachung, welche von der Notwendigkeit, Anwendungen von der Dioptrik zu machen, herbeigeführt werden
\clearpage\SourceLeaf{476}\HistoricalHead{79}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 3. PERIODE, GÖTTINGEN 1813---1816.}
\noindent sollte. In der Zwischenzeit nahm \textsc{Möbius}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textit{Kurze Darstellung der Haupteigenschaften eines Systems von Linsengläsern}, \textsc{Crelle}s Journal, Bd. 5 (1830), S. 113 ff.; \textsc{Moebius} Werke, Bd. IV, S. 477 ff. --- \textit{Beitrag zur Lehre von den Kettenbrüchen nebst einem dioptrischen Anhang}, \textsc{Crelle}s Journal, Bd. 6 (1830), S. 215 ff.; \textsc{Moebius} Werke, Bd. IV, S. 503 ff. --- \textsc{Brdl}.}\endgroup{} dieselbe Materie auf und dadurch meinem Aufsatze sein hauptsächlichstes Interesse; denn obgleich er den Vorgängern in der Vernachlässigung der \textls[120]{einzelnen} Konstruktionselemente des Linsensystems unnötigerweise folgte, so schien mir dieses doch so offenbar unnötig zu sein, dass ich glaubte, ihm die Freude an seiner Arbeit durch einen wohlfeilen Zusatz nicht verkümmern zu dürfen. Ich machte dagegen ihn selbst auf diesen Zusatz aufmerksam; allein er hat meiner Mitteilung keine Folge gegeben, vielleicht um mir das, was mir noch an Sache übrig geblieben war, nicht zu nehmen. Vor einigen Monaten gelangte ich indessen zu der Ausarbeitung einer \textls[120]{besonderen} Theorie meines Heliometers, welche nun notwendig geworden ist, da ich im Begriffe bin, eine Reihe von Resultaten, welche auf Beobachtungen mit diesem Instrumente beruhen, zu redigieren. Dort mussten dioptrische Sätze angewandt werden, und nun nahm ich die ihnen von mir gegebene Form wieder auf. Als ich die meine Darstellung derselben enthaltenden Paragraphen \textsc{Jacobi} zeigte, meinte er, ich könne sie, ohne Übelstand, abgesondert bekannt machen, was übereinstimmend mit dieser Meinung ihre Abschrift für die Astronomischen Nachrichten veranlasste. Vielleicht haben Sie meinen Aufsatz schon eher gelesen, als dieses Blatt zu Ihnen gelangt. Es ist nicht gut, mit Ihnen zusammentreffen!«

Zu Anfang des Jahres 1816 oder Ende 1815 erhielt die Göttinger Sternwarte eine Reihe astronomischer Instrumente aus Lilienthal, über die \textsc{Saalfeld} in der \textit{Geschichte der Universität Göttingen}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textit{Geschichte der Universität Göttingen 1788---1820} (Hannover 1820), S. 487, vergl. Fussnote S. 43.}\endgroup{} Folgendes berichtet: »Seit dem Jahre 1815 besitzt auch die Sternwarte die von \textsc{Georg} III. im April 1799 für dieselbe erkaufte Instrumentensammlung des sel. Justizrates \textsc{Schroeter} zu Lilienthal, zu welcher ein Teleskop von 4, 13 und 15 Fuss, zwei von 7 Fuss, ein Achromat von 3, und ein 10 schuhiges von P. \textsc{Dollond} von 3,9 Zoll Öffnung, sowie noch verschiedene Uhren, Mikrometer und andere Maschinen gehören. Auch sind noch zwei grosse Metallspiegel von 10 englischen Zoll Durchmesser nebst dem Maschinenwerke zu einem 27 schuhigen Teleskope
\clearpage\SourceLeaf{477}\HistoricalHead{80}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent vorhanden, welches dereinst an der Seite der Sternwarte aufgerichtet werden wird.«

Der Ankauf dieser Instrumente\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Schreiben von \textsc{Olbers} im Berliner astronomischen Jahrbuch für 1820, S. 242.}\endgroup{} war mit der Massgabe geschehen, dass \textsc{Schroeter} sie bis an sein Lebensende benutzen dürfe. Nach der Einverleibung Lilienthals in das Königreich Westfalen scheint jedoch \textsc{Schroeter} diesen Kauf als hinfällig angesehen zu haben. \textsc{Gauss} schreibt darüber an \textsc{Olbers} am 10. März 1812: »Wissen Sie etwas Näheres über \textsc{Schroeters} Demarche, den Kontrakt, wodurch die Instrumente Eigentum unserer Universität geworden sind, zu brechen, und sie nach Frankreich zu verkaufen? \textsc{Laplace} hat mir Einiges darüber geschrieben, was ich mir nicht ganz erklären kann, woraus aber doch hervorzugehen scheint, dass die Franzosen zwar einige dieser Instrumente gern haben möchten, aber doch eine zweite Disposition darüber als unrechtmässig betrachten. Wie ich darüber denke, glaube ich Ihnen bei Ihrer Anwesenheit hier mündlich gesagt zu haben.«

In dem von \textsc{Gauss} erwähnten Briefe von \textsc{Laplace} vom 25. November 1811\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Handschrift im \textsc{Gauss}archiv.}\endgroup{} heisst es; »Si Monsieur \textsc{Gauss} a l'occasion de voir ou d'écrire à M. \textsc{Schroeter}, je le prie de lui dire que je ne perds point de vue son affaire, que j'en ai parlé plusieurs [fois] à M. de \textsc{Ferment}, intendant général du domaine extraordinaire, qui est plein de bonne volonté et qui n'est arrêté que par la considération, que le contrat d'achat des instruments de M. \textsc{Schroeter}, par le roi d'Angleterre, portant pour charge, qu'ils seraient à sa mort donnés a l'université de Gottingue, ces instruments sont une propriété du roi de Westphalie qui doit par conséquent remplir les conditions du contrat. Mais les choses ayant changé depuis que M. \textsc{Schroeter} est devenu français, j'espère que tout cela pourra s'arranger à son avantage et j'y ferai mon possible.«

Indessen scheint in dieser Sache vorläufig nichts geschehen zu sein. Am 12. Dezember 1812 wurde Lilienthal von den Franzosen überfallen und gebrandschatzt; \textsc{Schroeter} selbst musste flüchten\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Vergl. Brief von \textsc{Olbers} an \textsc{Gauss} vom 6. Juli 1813.}\endgroup{} und konnte sich niemals wieder ganz von diesem Schlage erholen. Die Instrumente indessen scheinen gerettet worden zu sein. Nach der Wiederherstellung des Königreichs Hannover veranlasste \textsc{Schroeter} noch vor seinem Tode die Überführung der Instrumente nach Göttingen.
\clearpage\SourceLeaf{478}\HistoricalHead{81}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 4. PERIODE, GÖTTINGEN 1816---1817.}\HistoricalFoot{XI 2 Abh. 3.}{11}
\textsc{Bessel}, der diese Instrumente von seiner Lilienthaler Zeit her kannte, gibt auf eine Anfrage von \textsc{Gauss} in seinem Briefe vom 14. Februar 1816 nähere Auskunft über sie.

Die Eintragungen in das \textit{Tagebuch der Sternwarte} aus der Periode 1813 bis 1816 rühren fast ausschliesslich von \textsc{Gauss}' Hand her. Sie betreffen, ausser den Beobachtungen mit dem \textsc{Borda}-Kreise und dem Heliometer, solche am Mauerquadranten, an dem die Sonne zur Zeitbestimmung, sowie der Mond, Jupiter, Vesta und der Komet 1813 II\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Teils von \textsc{Gauss}, teils von \textsc{Harding}; veröffentlicht ist nur die Beobachtung der Vesta (Werke VI, S. 377).}\endgroup{} beobachtet wurde. Sehr zahlreich sind auch hier die korrespondierenden Sonnenhöhen vertreten und Messungen von terrestrischen Punkten. Daneben findet man eine Reihe von Kreismikrometerbeobachtungen der Planeten Pallas, Juno, Vesta und von Kometen und Beobachtungen von Finsternissen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Die Kreismikrometerbeobachtungen von Planeten und Kometen sind meist veröffentlicht und Werke VI abgedruckt.}\endgroup. Nur selten kommen im \textit{Tagebuch} Fixsternbeobachtungen am Mauerquadranten von \textsc{Harding} vor, der die Beobachtungsreihe für seine Sternkarten dem Abschluss nahe gebracht hatte. Von Januar bis Juli 1816 ist das \textit{Tagebuch} gänzlich unterbrochen.

\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-478b}{}\HistoricalHead{81}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 4. PERIODE, GÖTTINGEN 1816---1817.}
\begin{center}4. (\textls[120]{dritte Göttinger}) \textls[120]{Periode}, 1817---1818.\end{center}

Im Oktober 1816 bezog \textsc{Gauss} endlich die neue Sternwarte, deren Bau sich über so viele Jahre hingezogen hatte. Der Bau war bereits 1802 vom Könige von Hannover bewilligt worden, wie aus einem Briefe v. \textsc{Zachs} an \textsc{Gauss} vom 27. April 1802\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Handschrift im \textsc{Gauss}archiv.}\endgroup{} hervorgeht, in dem dieser sagt, er sei beauftragt, den Plan dafür zu entwerfen; auch war im März 1803 \textsc{Harding} nach Göttingen gerufen\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Vergl. Brief von \textsc{Gauss} an \textsc{Olbers} vom 23. März 1803.}\endgroup{} worden, um den Meridian für die neue Sternwarte festzulegen. In der bereits Seite 79 genannten \textit{Geschichte der Universität Göttingen} 1788 bis 1820, S. 481, von F. \textsc{Saalfeld} ist das Schicksal des Baues der Sternwarte folgendermassen geschildert:

»Da die bald nach der Stiftung der Universität errichtete Sternwarte (Teil 2, \S\ 189. 190, S. 266f.), welche auf einem alten Festungsturm der
\clearpage\SourceLeaf{479}\HistoricalHead{82}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Stadtmauer angelegt worden war, sich nicht dazu eignete, irgend eines von den vollkommneren Werkzeugen aufzunehmen, wodurch in den letzten 30 Jahren die astronomischen Beobachtungen so sehr verfeinert worden sind, so ward das Bedürfnis einer neuen Sternwarte immer fühlbarer und notwendiger, wenn Göttingens Verdienste um die Astronomie nicht ganz aufhören und angehende Astronomen hinfort Gelegenheit finden sollten, sich hier auszubilden. Schon in dem letzten Dezennium des vorigen Jahrhunderts beschloss daher die königl. Regierung eine neue, ganz nach den Bedürfnissen für den gegenwärtigen Zustand dieser Wissenschaft eingerichtete Sternwarte zu errichten. Es wurden zu dem Ende von den berühmtesten praktischen Astronomen Vorschläge zur vollkommensten Einrichtung und Gutachten über ein passliches Lokal eingeholt, und nach diesen Vorbereitungen um die königl. Genehmigung zur Ausführung dieses Baues nachgesucht. \textsc{Georg} III., als erhabener Selbstkenner der Astronomie und liberaler Beschützer und Beförderer der Wissenschaften überhaupt, geruhte nicht nur den Plan in seiner ganzen Ausdehnung zu genehmigen, sondern auch den möglichst baldigen Beginn des Baues zu befehlen und dazu fürs erste die Summe von 23\,500 Rtlr. zu bewilligen.

»Unter mehreren in Vorschlag gebrachten Plätzen für das neue Gebäude entschied das Urteil der Kunstverständigen für einen südöstlich von der Stadt ausserhalb des Geismartores befindlichen, welcher bei einer mässigen Entfernung von der Stadt eine in diesem Leinetale ziemlich freie Aussicht und --- das Haupterfordernis einer Sternwarte --- einen sehr festen Grund hat. Schon im Frühjahr 1802 ward der zu dieser neuen Anlage erforderliche Grund und Boden angekauft, mit der Herbeischaffung der Baumaterialien der Anfang gemacht, und die Gründung des Hauptgebäudes im April 1803 wirklich vollzogen. Es war der Plan, den ganzen Bau innerhalb 4 bis 5 Jahren zu vollenden; allein die gleich darauf erfolgte französische Invasion veranlasste, dass der eben angefangene Bau wieder eingestellt werden musste, als die Grundmauern kaum 3 Fuss hoch aufgeführt waren. Zwar gab die 1806 erfolgte preussische Besitznahme von dem hannoverschen Lande einige Hoffnung, dass der Bau in kurzem fortgesetzt werden könne; allein die noch im Herbste desselben Jahres erfolgte Katastrophe, welche abermals eine neue heillose Umwandlung herbeiführte, schlug alle Hoffnungen in Hinsicht dieses Gebäudes auf einige Jahre wieder gänzlich nieder. Erst im Jahre 1810 ward von der
\clearpage\SourceLeaf{480}\HistoricalHead{83}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 4. PERIODE, GÖTTINGEN 1817—1818.}\HistoricalFoot{}{11*}
\noindent westfälischen Regierung die Fortsetzung dieses Baues genehmigt und dazu eine Summe von 200\,000 Fr. bestimmt. Damit fing man im Frühling 1811 den Bau wirklich wieder an, allein die Mauern des Hauptgebäudes waren kaum halb vollendet, als am Ende des Jahres 1813 die Auflösung des westfälischen Staates und die Wiederherstellung der früheren Ordnung der Dinge erfolgte. Schon im nächsten Frühjahr ward daher auf Befehl der königl. hannoverschen Regierung dieser so oft unterbrochene Bau wieder begonnen und mit solchem Nachdrucke fortgesetzt, dass das prächtige Gebäude bereits im Herbste 1816 beinahe ganz vollendet war und die astronomischen Beobachtungen darin angefangen werden konnten.«

Der Plan der neuen Sternwarte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Siehe die Abbildung am Schluss dieses Aufsatzes.}\endgroup{} war so angelegt, dass der Mittelbau aus einer Rotunde bestand, über der eine Drehkuppel errichtet wurde, und an die auf jeder Seite sich ein Beobachtungsraum mit Meridianausschnitt anschloss. Die beiden weiterhin angebauten Seitenflügel dienten zu Arbeits- und Wohnräumen. Zu ihrer Ausrüstung mit Beobachtungsinstrumenten plante \textsc{Gauss} anfangs ausser der Anschaffung der nötigen Uhren die eines grossen und eines kleinen Passageninstruments, eines grossen Meridiankreises und eines Äquatoreals\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Siehe \textsc{Gauss}' Bericht vom 9. Februar 1815, Werke XI, 1, S. 294 ff.}\endgroup. Betreffs des Meridiankreises schwankte er zunächst, ob ein solcher von \textsc{Repsold}, \textsc{Reichenbach} oder \textsc{Troughton} gewählt werden sollte, welche drei er als die vortrefflichsten Hersteller bezeichnet; er setzt sie ihrer Güte nach in die umgekehrte Reihenfolge, weil ihm der von \textsc{Troughton} für Greenwich angefertigte Kreis als der vollkommenste erscheint. Schliesslich schlägt er vor, um die Kosten für die anzuschaffenden Instrumente auf mehrere Jahre zu verteilen, zunächst ein Passageninstrument zu bestellen und sogleich einen \textsc{Repsold}schen Meridiankreis\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Vergl. den Brief von \textsc{Schumacher} an \textsc{Gauss} vom 30. Dezember 1809, in welchem Briefe sich eine Abbildung des Kreises befand, mit dem \textsc{Schumacher} häufig beobachtete.}\endgroup{} von dessen in Auflösung begriffener Sternwarte anzukaufen. Da er aber die Hoffnung hegt, dass es durch die Freigebigkeit des Prinzregenten, Königs von England, möglich sein möchte, einen \textsc{Troughton}schen Kreis zu erhalten, so soll der anzukaufende \textsc{Repsold}sche Kreis an die Stelle des kleinen Passageninstruments treten, da für die Aufstellung mehrerer Instrumente immerhin kein Platz auf der Sternwarte
\clearpage\SourceLeaf{481}\HistoricalHead{84}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent vorgesehen sei. \textsc{Repsold} hatte eine kleine Sternwarte auf dem Teile des Hamburger Walles errichtet, der später die Elbhöhe genannt wurde. Schon zu Anfang des Jahres 1810 ging er mit dem Gedanken um, diese eingehen zu lassen und die Instrumente zu verkaufen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. die Briefe \textsc{Gauss} an \textsc{Schumacher} vom \SourceUncertain{10.}{10,} Februar 1810, \textsc{Schumacher} an \textsc{Gauss} vom \SourceUncertain{16}{26}. Februar 1810.}\endgroup.

Am 10. Juni 1812 schreibt \textsc{Schumacher} an \textsc{Gauss}, als dieser angefragt hatte, ob \textsc{Schumacher} ihm »nicht auch dieses Jahr mit Herrn \textsc{Repsolds} trefflichem Kreise einige gute Beobachtungen der neuen Planeten liefern« wolle: »Die Probe mit der Pallas würde \textsc{Repsolds} Kreis wohl bestanden haben, wenn er noch stände, aber die Sternwarte ist jetzt locus ubi Troia fuit. Man fing dieses Frühjahr an, erst die Befriedigung zu stehlen, dann Stühle und Tische, so dass \textsc{Repsold} eiligst die Instrumente wegnahm, um nicht auch die zu verlieren. Der Kreis steht hinter dem Ofen auf \textsc{Repsolds} Stube. Jetzt will man ihm eine Sauvegarde geben, wenn er nur wieder alles in Stand setzt. Es sind aber gute Gründe da, es nicht zu tun.« \textsc{Sch\SourceUncertain{ü}{u}macher} schlug \textsc{Gauss} in einem Brief vom 20. März 1811 vor, den Kreis zu kaufen, worauf \textsc{Gauss} am 25. April antwortete: »Ihre Idee, künftig den \textsc{Repsold}schen Kreis für die neue Sternwarte (woran jetzt wieder gebauet wird) zu kaufen, ist sehr gut; noch ist es aber zu früh, darauf anzutragen, man muss den Bau erst weiter vorrücken lassen; denn in Kassel meint man, die \textsc{Schroeter}schen Instrumente\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Siehe oben \SourceUncertain{S.}{S,} 80. --- \textsc{Brdl}\SourceUncertain{.}{,}}\endgroup{} seien schon eine vollständige Ausrüstung und hat noch keine Idee von dem, was nötig sein wird; ist man nur erst in den Bau tief genug eingegangen, so soll man auch schon Instrumente kaufen«, und am 13. September 1814: »Ich wünschte wohl, \textsc{Repsolds} Kreis für unsere neue Sternwarte zu acquirieren. Dem Plane nach sollten zwei Passageninstrumente angebracht werden, ich finde das zweite sehr überflüssig und sehr gut könnte der dazu bestimmte Platz den Kreis tragen. Wenn nur erst wieder mehr Geld da wäre. Das Gouvernement hat den besten Willen, aber es fehlt an allen Ecken. Für den Bau sind in diesem Jahre mehr nicht als 1500 bewilligt! Für die Institute ist seit Anfang des Jahres noch nichts ausgezahlt. Besoldungen seit einem halben Jahre.«

Der \textsc{Repsold}sche Kreis wurde auch erworben. Er sollte im Januar 1816 abgeliefert werden, traf aber erst im April 1818 ein, da \textsc{Repsold} lange Zeit
\clearpage\SourceLeaf{482}\HistoricalHead{85}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 4. PERIODE, GÖTTINGEN 1817---1818.}
\noindent brauchte, um ihn in Stand zu setzen. \textsc{Gauss} schreibt an \textsc{Bessel} am 23. Dezember 1816: »Leider ist der Zeitpunkt einer angemessenen praktischen Tätigkeit noch aufs neue weiter hinaus gerückt. In der Hoffnung, nun wenigstens in diesem Herbst den \textsc{Repsold}schen Kreis zu erhalten, hatte ich mich dazu bequemt, die neue Wohnung zu beziehen, trotzdem dass sie zum Teil noch unvollendet war, und trotz der tausendfachen Unbequemlichkeiten, die das Bewohnen eines solchen Hauses im Winter, abgeschnitten von der Stadt, mit einer starken Familie hat. Allein vor kurzem erklärte endlich \textsc{Repsold}, dass es nun wenigstens noch vier Monate bis zur Vollendung des Instruments dauern würde. So habe ich also jenes Opfer umsonst gebracht. Die Sternwarte selbst ist auch erst halb vollendet, doch könnten in zwei Zimmern Beobachtungen gemacht werden. Die meisten Instrumente sind von der alten Sternwarte herausgeschafft, und ich denke wenigstens noch eine Anzahl Beobachtungen mit dem Repetitionskreise zu machen. Gestern und heute habe ich damit die Sonne beobachtet; allein die Beobachtungen werden kaum zu gebrauchen sein, weil sie alle ziemlich entfernt auf einer Seite des Mittags liegen, und es an einer guten Zeitbestimmung fehlte. Welch eine Sklaverei, zur Zeitbestimmung immer nur einzelne Sonnenhöhen berechnen zu müssen! Sie werden es mir nicht verargen, dass ich unter solchen Umständen mich lieber mit andern Dingen beschäftige.«

Die Hoffnung, einen \textsc{Troughton}schen Kreis vom König von England zu erhalten, erfüllte sich ebensowenig; auch hat sich keine Notiz darüber auffinden lassen, dass überhaupt ein dahingehender Versuch gemacht worden sei. \textsc{Gauss} beabsichtigte vielmehr, einen zweiten Meridiankreis bei \textsc{Reichenbach} zu bestellen und fasste hierzu den Plan seiner Reise nach München in den Osterferien 1816. Einen hierauf bezüglichen Antrag stellte er an das Kuratorium am 24. März dieses Jahres\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup, dem auch stattgegeben wurde. \textsc{Gauss} trat seine Reise am 18. April an und war im ganzen 5 Wochen von Göttingen abwesend, wovon 12 Tage auf den Aufenthalt in München und Benediktbeuren, wo die optischen Arbeiten unter \textsc{Fraunhofers} Leitung ausgeführt wurden, entfielen.

Einen ausführlichen Bericht über seine Reise erstattete er im Juni 1816 an das Kuratorium\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Abgedruckt Werke XI, 1, S. 302 und 305.}\endgroup; er beantragt, den Meridiankreis und das Passageninstru-
\clearpage\SourceLeaf{483}\HistoricalHead{86}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent ment bei \textsc{Reichenbach}, eine der beiden noch nötigen Pendeluhren bei \textsc{Liebherr}, der sich geschäftlich mit \textsc{Reichenbach} und \textsc{Utzschneider} vereinigt hatte, zu bestellen, dagegen das Äquatoreal oder parallatisch montierte Fernrohr, sowie die zweite Uhr, noch zurückzustellen. An \textsc{Olbers} schreibt er am 4. Juni 1816: »Dass ich auf dieser fünfwöchentlichen Reise den mannigfaltigsten Genuss gehabt habe, werden Sie mir leicht glauben. . . . . \textsc{Reichenbach} hat mich konfidentiell von seiner Teilungsmethode unterrichtet. Es liegt dabei eine sehr glückliche, genialische Idee zum Grunde. Eigentlich ist nur die Methode, wie er seine Teilmaschine geteilt hat, das Geheimnis, nicht aber das Teilen der Instrumente auf der Maschine. Grössere Instrumente als die Teilmaschine liessen sich auch ohne diese unmittelbar nach der Methode teilen; \textsc{Reichenbach} ist aber nicht dafür, über eine gewisse Dimension hinauszugehen, und zwar hauptsächlich wegen der Flexibilität der Metalle. Über letztere haben wir gemeinschaftlich mehrere interessante Versuche gemacht; es ist zum Erstaunen, mit welchem Grade von Genauigkeit sich dieselben anstellen lassen; \textsc{Reichenbach} wird sie in einem besondern Aufsatze in der A.\,Z.\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Zeitschrift für Astronomie. --- \textsc{Brdl.}}\endgroup{} mit bekannt machen.

»Ebenso merkwürdig ist die Genauigkeit, mit welcher man in Benediktbeuren den Oberflächen der Gläser die Kugelgestalt gibt. \textsc{Fraunhofer} versichert, dass bei Prüfung derselben \(\frac{1}{10000000}\) eines Zolles noch merklich gemacht werden könne. Zu einem Achromat von 160 Zoll Brennweite, 9 Zoll Öffnung, waren die Gläser fertig, nur waren sie vorerst in eine schlechte Röhre eingesetzt, so dass die Wirkung an einem trüben Tage nur auf der Erde gesehen werden konnte. Ein etwas kleinerer Achromat von 9 Par. Fuss Brennweite, \(7\frac{1}{4}\) Zoll Bayr. Öffnung, bis 700 malige Vergrösserung, ist mit nach Neapel gekommen und kostete 4500 Gulden. Was von noch grössern Öffnungen erzählt wird, sind Fabeln für jetzt; es wird erst unendliche Mühe kosten, bis man von 9 Zoll zu 10 Zoll übergehen kann.«

Das \textsc{Reichenbach}sche Passageninstrument erhielt \textsc{Gauss} im November 1818, den Meridiankreis im August 1819; zu der Anschaffung des Äquatoreals ist es indessen niemals gekommen. Vielmehr wurde in der später umgebauten Drehkuppel 1886 das grosse Heliometer aufgestellt, das noch heute im Gebrauch ist.
\clearpage\SourceLeaf{484}\HistoricalHead{87}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 4. PERIODE, GÖTTINGEN 1817---1818.}
In den ersten 1½ Jahren nach dem Bezuge der neuen Sternwarte hatte \textsc{Gauss} daher zu seinem Leidwesen kein grösseres brauchbares Instrument zur Verfügung, worüber er häufig klagte. Die Ungewissheit, wann der Bau der Sternwarte fertig werden würde, hatte ihn veranlasst, die Bestellung der Instrumente hinauszuschieben; an \textsc{Bessel} hatte er darüber am 18. (28.?) Mai 1814 geschrieben: »Das Hauptgebäude ist bis auf den innern Ausbau beinahe fertig, die Seitenflügel sind noch gar nicht angefangen. Es wird also immer noch ein Weilchen dauern, bis ich in dieser Rücksicht so glücklich bin wie Sie. Ihnen war es so vorteilhaft, dass die Instrumentalausrüstung schon im voraus da war, mir hingegen ist es nachteilig, dass überall das Vorurteil sitzt, als sei hier ein ähnlicher Fall. An die Bestellung derjenigen Instrumente, wodurch die Sternwarte erst Wert erhalten wird, ist noch gar nicht gedacht. Ich habe absichtlich darüber noch keine speziellen Schritte getan, teils um durch die zu grosse Summe nicht abzuschrecken (für den Bau allein werden von jetzt an noch etwa 25\,000 Taler nötig sein), teils weil ich bei der Ungewissheit, wie lange die Vollendung des Baues sich noch verzögern könne, mich nicht in den Fall setzen wollte, die Hauptinstrumente vielleicht viele Jahre in der Kiste stehen zu haben, zumal in einem Zeitpunkt, wo die astronomischen Instrumente von Jahr zu Jahr so mannigfache Verbesserungen erhalten.«

Die letzte auf der alten Sternwarte eingetragene Notiz im \textit{Tagebuch der Sternwarte} ist vom 13. Juni und die erste auf der neuen Sternwarte vom 13. Oktober 1816. Nachdem schon seit dem 27. Februar 1814 das \textit{Tagebuch} keine regelmässigen Fixsternbeobachtungen am Quadranten von \textsc{Harding} mehr aufweist, weil dessen Beobachtungen für seine Sternkarten vermutlich zum Abschluss gekommen waren, und für die Zeitbestimmungen fast nur Sonnenbeobachtungen am Quadranten, sowie korrespondierende und Zirkummeridianhöhen der Sonne von \textsc{Gauss}' Hand enthält, rühren auch die Eintragungen auf der neuen Sternwarte fast ausschliesslich von \textsc{Gauss}' Hand her. Ausser den eben genannten laufenden Beobachtungen, den bis 1818 fortgesetzten und bereits oben besprochenen Untersuchungen über die Polhöhe und die Schiefe der Ekliptik mit dem \textsc{Reichenbach}schen \textsc{Borda}kreise und den Messungen mit dem Heliometer betreffen sie nur vereinzelte Beobachtungen von Kometen, Planeten und anderen Himmelserscheinungen, da-
\clearpage\SourceLeaf{485}\HistoricalHead{88}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent neben aber eine lange Reihe von Bestimmungen terrestrischer Punkte mit dem \textsc{Reichenbach}schen Theodoliten und dem Sextanten, darunter auch solche zur Vorbereitung der Aufstellung des nördlichen Meridianzeichens. In das \textit{Tagebuch} hat sodann \textsc{Gauss} noch seine »Messungen auf dem Michaelisturm in Lüneburg zur Anknüpfung eines Lüneburger Turms an die Dänischen Dreiecke« 1818 Oktober 3.—9. eingetragen, womit die Eintragungen zunächst aufhören; nur vom 30. Oktober 1820 bis 15. April 1822 finden sich darin ausser Beobachtungen der Kometen 1818 II und 1821 wieder terrestrische Messungen im Anschluss an die Sternwarte. Mit diesen schliesst es gänzlich.

Für seine Beobachtungen mit den Meridianinstrumenten von \textsc{Repsold} und \textsc{Reichenbach} hat \SourceUncertain{\textsc{Gaüss}}{\textsc{Gauss}} besondere Beobachtungsbücher angelegt.

\bigskip\bigskip\Needspace{6\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-485b}{}\HistoricalHead{88}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\begin{center}\textls[200]{5. Periode.}\quad\textls[200]{Der \textsc{Repsold}sche Meridiankreis (1818 und später).}\end{center}

Nach dem Eintreffen des \textsc{Repsold}schen Meridiankreises im April 1818 widmete \textsc{Gauss} einen grossen Teil seiner Zeit diesem Instrument. Er war, wie immer, bestrebt, auch hier seinen Untersuchungen das höchste Mass von Zuverlässigkeit zu geben und nicht auf Kosten grösserer Sorgfalt eine grosse Anzahl von Beobachtungen zusammenzutragen. Dass er trotzdem viel beobachtet hat und von ihm auch mit diesem Instrument längere Beobachtungsreihen angestellt, aber nicht veröffentlicht sind, geht aus dem Folgenden hervor. Über das Eintreffen des Kreises in Göttingen findet sich in dem oft erwähnten \textit{Tagebuch der Sternwarte} folgende Notiz: »1818 April 10. (Freitag), Ankunft des \textsc{Repsold}schen Kreises. Am \SourceUncertain{11:}{11.} April kam der Künstler selbst an und blieb bis zum 19ten Abends bei mir. In dieser Zeit wurde der Kreis aufgestellt, auch die \textsc{Shelton}sche Uhr gereinigt. Letztere hatte dadurch eine Acceleration von ca. \(25^{\mathrm{s}}\) täglich erhalten. Am 20. wurde sie schärfer reguliert; ihr Stand im Mittage des 20. war, wie sich aus den späteren Beobachtungen am Kreise ergab, \(-2\overset{\mathrm{s}}{,}51\) und ihr täglicher Gang \(+1\overset{\mathrm{s}}{,}01\)«.

Seine Beobachtungen an diesem Kreise hat \textsc{Gauss} in ein besonderes, am 1. Mai 1818 begonnenes, Buch eingetragen, das er \textit{Tagebuch der Beobachtungen am Repsoldschen Meridiankreise} betitelt hat und über das er in seinem S. 91 abgedruckten Brief an \textsc{Bessel} vom 10. Mai berichtet. Dieses \textit{Tagebuch} befindet sich auf der Göttinger Sternwarte, wurde dort aber erst nach Vollendung des
\clearpage\SourceLeaf{486}\HistoricalHead{89}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 5. PERIODE, REPSOLD-KREIS.}\HistoricalFoot{XI2 Abh.\ 3.}{12}
\noindent Bandes XI, 1 der Werke aufgefunden (siehe die Bemerkung Werke XI, 1, S. 507). Es enthält die sauber eingetragenen Beobachtungsprotokolle nebst den ersten Reduktionen; die unmittelbar am Instrument gemachten Aufzeichnungen sind mit wenigen Ausnahmen nicht mehr vorhanden. Einige Beobachtungsergebnisse hat \textsc{Gauss} in den \textit{Handbüchern} Ba (15) und Bc (17) zwischen anderen Notizen eingetragen. Ausserdem befindet sich im Nachlass eine grosse Anzahl loser Zettel, die ausser den wenigen noch vorhandenen Beobachtungsprotokollen meist Vorbereitungsrechnungen zu den Beobachtungen enthalten, insbesondere Reduktionen von Sternörtern, Hilfstafeln für die Fadendistanzen und andere Reduktionen, Instrumentalfehler, Uhrvergleichungen. Das Fernrohr des Meridiankreises hatte anfangs\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark[1]\footnotetext[1]{Am 1. Juni wurden 5 neue Fäden eingezogen; siehe S. 92.}\endgroup{} drei Vertikalfäden, deren Abstände auf der ersten Seite des \textit{Tagebuchs}, auf der sich auch Notizen über die Reduktionsformeln finden, zu \(16\overset{\prime\prime}{,}397\) und \(16\overset{\prime\prime}{,}085\) (einstweilen anzunehmen) angegeben sind. Vom 1. bis 31. Mai\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark[1]\endgroup{} hat \textsc{Gauss} an 21 Tagen beobachtet, an den meisten einige Hauptsterne, an einigen die Sonne. Über diese seine ersten Beobachtungen und Untersuchungen am Instrument geben am besten die beiden folgenden Briefstellen Aufschluss.

\textsc{Gauss} schreibt an \textsc{Olbers} am 4. Mai 1818: »Ich sehne mich um so mehr nach besserm Wetter, da ich seit vierzehn Tagen im Besitze des \textsc{Repsold}schen Kreises bin, mit dem ich aber noch wenig habe machen können. Die ersten Tage gingen über die ersten Berichtigungen hin und seitdem ist es nur ausnahmsweise etwas heiter gewesen. Noch habe ich keine einzige vollständige Beobachtung des Polarsterns erhalten können, obgleich ich allemal auf dem Platze war. Einiges kann ich Ihnen indessen schon davon schreiben. Die Ablesungen geschehen durch die mikroskopischen Mikrometer mit ausserordentlicher Schärfe. Der Kreis ist unmittelbar von \(5'\)\,---\,\(5'\) geteilt; jeder Strich erscheint im Brennpunkte des zusammengesetzten Mikroskops sehr vergrössert; die mikrometrische Schraube führt darüber ein rundes Loch, etwa \(20''\) im Durchmesser (jeder Strich mag etwa \(7''\) halten), dessen Bisektion man sehr genau beurteilt; bei Tage lese ich auf eine Sekunde, bei Licht auf \(\frac{1}{2}\) Sekunde ganz zuverlässig ab. Da drei Ablesungen unter rechten Winkeln von einander angebracht sind (eine vierte verstattete der Bau des Instruments nicht wohl), so habe ich deren Korrespondenz schon einmal von 15 zu 15 Grad
\clearpage\SourceLeaf{487}\HistoricalHead{90}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent geprüft, wo sich ergab, dass eine kleine Exzentrizität von \(0\overset{\prime\prime}{,}8\) da ist, und übrigens alles sich erklären liess, ohne einen zufälligen Teilungsfehler über \(1''\) anzunehmen. Eine absolute Bestimmung der Teilungsfehler lässt sich natürlich auf diesem Wege nicht erhalten; ich bekomme zu diesem Behuf noch ein bewegliches Prüfungsmikroskop\footnote{Siehe darüber S. 103. --- \textsc{Brdl}.}. Ganz unverrückbar scheinen die Mikroskope nicht zu sein (sie sitzen übrigens nicht am Stein unmittelbar, sondern am beweglichen Teil des Lagers fest); folgendes sind die Resultate der Libelle, welche einen zwei Speichen des Kreises verbindenden Zylinder bis auf \(1''\) (zuverlässig genau) nivellierte seit der Zeit, wo ich die Mikroskope selbst berichtigt habe\footnote{Diese Angaben entsprechen den Eintragungen im \textit{Handbuch} Ba, S. 71, 73, 76. --- \textsc{Brdl}.}:

\begin{center}
\begin{tabular}{@{}l@{\ \ }r@{\ \ }l@{\quad}r@{\qquad}r@{\qquad}r@{}}
 & & & \multicolumn{1}{c}{A} & \multicolumn{1}{c}{B} & \multicolumn{1}{c}{C}\\
April & 30. & & \(3'\,22\overset{\prime\prime}{,}9\) & \(3'\,31\overset{\prime\prime}{,}6\) & \(3'\,14\overset{\prime\prime}{,}0\)\\
Mai & 1. & Vorm. & \(3\phantom{'}\,21{,}3\) & \(3\phantom{'}\,31{,}0\) & \(3\phantom{'}\,13{,}1\)\\
\hspace*{1em}» & 1. & Nachm. & \(3\phantom{'}\,22{,}1\) & \(3\phantom{'}\,31{,}7\) & \(3\phantom{'}\,15{,}5\)\\
\hspace*{1em}» & 3. & Vorm. & \(3\phantom{'}\,18{,}9\) & \(3\phantom{'}\,29{,}6\) & \(3\phantom{'}\,11{,}1\)\\
\hspace*{1em}» & 3. & Nachm. & \(3\phantom{'}\,20{,}4\) & \(3\phantom{'}\,30{,}0\) & \(3\phantom{'}\,12{,}0\).
\end{tabular}
\end{center}

»Beim Pointieren auf Sterne, die \textls[120]{zwischen zwei} horizontale Fäden gefasst werden, glaube ich bei ruhiger Luft nicht über \(1''\) fehlen zu können. Die Beobachtungen mit dem Instrument als Kreis sind noch gar zu wenig zahlreich, um Resultate geben zu können; die Durchgangs\textls[120]{zeiten} von Fundamentalsternen nach \textsc{Bessels} Katalog gaben am 1. Mai folgende Übereinstimmung\footnote{Diese Angaben entsprechen den Eintragungen im \textit{Handbuch} Ba, S. 63, wo aber die Zahlen nachträglich etwas geändert sind; die entsprechenden Beobachtungen sind im \textit{Tagebuch} des \textsc{Repsold}schen Kreises vermerkt. Auf Seite 65 des \textit{Handbuchs} Ba findet sich die Überschrift »Erste Beobachtungen mit \textsc{Repsold}s Kreise«; diese beginnen mit dem 20. April, liegen also zum Teil vor dem Anfang des \textit{Tagebuchs}. --- \textsc{Brdl}.}:
\[
\left.\begin{tabular}{@{}r@{\,}l@{\quad}r@{}}
 & Capella & \(-\,0\overset{\mathrm{s}}{,}49\)\\
 & Sirius & \(-\,0{,}70\)\\
 & Castor & \(-\,0{,}48\)\\
 & Procyon & \(-\,0{,}65\)\\
 & Pollux & \(-\,0{,}53\)\\
\SourceUncertain{\(\alpha\)}{\(a\)} & Hydrae & \(-\,0{,}77\)\\
 & Regulus & \(-\,0{,}55\)
\end{tabular}\right\}\quad
\begin{minipage}{.42\textwidth}Stand der Uhr gegen Sternzeit; der Gang ist noch unbekannt, da vorher die Linse etwas gestellt, und seitdem noch keine Beobachtung möglich war.\end{minipage}
\]
\clearpage\SourceLeaf{488}\HistoricalHead{91}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 5. PERIODE, REPSOLD-KREIS.}\HistoricalFoot{}{12*}
»Die Achse lässt sich vermittelst einer äusserst schönen Libelle auf \(1''\) genau nivellieren. Eine kleine Unvollkommenheit hat noch die Beleuchtung, welcher aber \textsc{Repsold} nach seiner Zurückkunft (er ist von hier nach München und Zürich gereist) abhelfen wird.\ .\ .\ .\ .\ .\ .\ . Soeben habe ich abermals den Kreis nivelliert und gefunden:
\[
\text{Mai 4.}\quad 3'\,18\overset{\prime\prime}{,}7\qquad 3'\,28\overset{\prime\prime}{,}2\qquad 3'\,10\overset{\prime\prime}{,}4.
\]
»Es wird mir daher sehr wahrscheinlich, dass die gegenseitige Stellung der Mikroskope weit unveränderlicher ist, als ich anfangs dachte; denn sonst würde doch schwerlich das Mikroskop C sich ebenso viel gesenkt, wie das B gehoben und A südlich geschoben haben. Vielleicht liegen die kleinen Unterschiede mehr daran, dass ich den zu nivellierenden Zylinder nicht jedesmal sorgfältig abgewischt habe; ein paar kleine Stäubchen können schon einigen Ausschlag geben. Ein Instrument wie dieses will in allen Teilen äusserst delikat behandelt sein, und ein längerer Gebrauch muss erst alle Vorsichtsregeln lehren.

»Das Ablesen mit Mikroskopen gefällt auch mir (wie \textsc{Bessel}) mehr wie das mit Nonien; ich zweifle, ob bei diesem Radius letztere eine solche Schärfe geben können. Ein Vorteil bei jenen besteht auch darin, dass man \textls[120]{ganz unbefangen} abliest, da man, wenn der mittlere Unterschied der Verniers einmal bekannt oder äusserst klein ist, unwillkürlich bei den folgenden Verniers immer schon durch die gelesenen etwas präokkupiert ist.«

Weiterhin schreibt \textsc{Gauss} am \textls[120]{10. Mai 1818} an \textsc{Bessel}: »Seit dem ersten Mai habe ich mein \textit{Tagebuch} angefangen, aber erst zwei Seiten voll Beobachtungen erhalten\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup). Die wenigen frühern Beobachtungen lasse ich weg, da sie nur zu den vorläufigen Berichtigungen der Uhr, der Aufstellung, der Gesichtslinie und der Mikroskope dienten. Soviel ich bis jetzt urteilen kann, wird sich viel mit diesem Instrumente leisten lassen. Schlimm ist es, dass der zu der Sternwarte gewählte Platz mir schwerlich verstatten wird, eine Meridianmarke ganz so wie ich wünschte, zu errichten. Im Norden läuft die Meridianlinie durch zahllose Gärten, die mit Obstbäumen mir ein paar Grad abschneiden, und im Süden begrenzt meinen Horizont ein Berg, der dicht mit Waldung bewachsen ist. \textls[120]{Vielleicht} kann ich es dahin bringen, dass diese
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Notizen hierüber stehen im \textit{Handbuch} Ba, S. 74--78. --- \textsc{Brdl}.}\endgroup
\clearpage\SourceLeaf{489}\HistoricalHead{92}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent durchgehauen wird; vorläufig werde ich also mein Zeichen am Fuss dieses Berges errichten müssen, wo es nie so gut zu sehen sein kann, als wenn es im Norden sich gegen den Himmel projizierte. Indessen verspreche ich mir eine gute Wirkung von der Einrichtung, die ich zu wählen denke; ich denke nämlich zwei Zeichen ein Paar Fuss von einander zu setzen, so dass mein Feld, wenn das Instrument eingestellt ist, so aussieht:

\begin{center}
\begin{tikzpicture}[scale=0.75]
\begin{scope}
\clip (0,0) circle (1);
\draw[line width=.4pt] (-0.6,1) -- (-0.6,-0.5);
\draw[line width=.4pt] (0,1) -- (0,-0.5);
\draw[line width=.4pt] (0.58,1) -- (0.58,-0.5);
\draw[line width=.4pt] (-1,0.08) -- (1,0.08);
\draw[line width=.4pt] (-1,-0.06) -- (1,-0.06);
\foreach \yy in {-0.55,-0.66,-0.77,-0.88,-0.99}
  \draw[line width=.4pt] plot[domain=-1:1,samples=80] (\x,{\yy+0.035*sin(\x*1400+\yy*500)});
\end{scope}
\draw[line width=1pt] (-0.31,0.27) -- (0.27,0.27);
\draw[line width=.8pt] (-0.08,0.27) -- (-0.08,-0.23);
\draw[line width=.8pt] (0.04,0.27) -- (0.04,-0.23);
\draw[line width=1.3pt] (0,0) circle (1);
\end{tikzpicture}
\end{center}

\noindent Die Bisektion lässt sich mit grosser Schärfe machen. Ein Meridianzeichen ist mir desto notwendiger, da das Klima hier so äusserst ungünstig ist. In der untern Kulmination habe ich den Polarstern schon 5 oder 6 Mal vollständig beobachtet, in der obern ihn erst 2 Mal sehen können, aber nur in einzelnen Augenblicken so, dass ich zwar die Zenitdistanzen erhielt, aber keinen einzigen Fadenappuls. Eine Rektaszension habe ich also noch garnicht beobachtet. Bei allen Beobachtungen fühle ich den hohen Wert Ihrer Tafeln für die Rektaszensionen der Fundamentalsterne und wünschte nur ähnliche auch für die Deklinationen zu haben. . . . . . .«

Eine Beschreibung des \textsc{Repsold}schen Meridiankreises gibt \textsc{Gauss} nebst Mitteilungen über Beobachtungen des Polarsterns auch in den Göttinger Gelehrten Anzeigen (Werke VI, S. 410) und in einem in den Astronomischen Nachrichten abgedruckten Brief an \textsc{Bode} (Werke VI, S. 415). \textsc{Repsold} spricht davon in seiner \textit{Geschichte der astronomischen Messwerkzeuge}, S. 112—113 und weist dort auf einen Brief von \textsc{Gauss} an \textsc{Zach} hin, der in \textsc{Zachs} Correspondance astronomique, géographique etc., Band II, Seite 55 abgedruckt und eine französische Übersetzung des vorerwähnten Briefes an \textsc{Bode} ist.

Über seine ersten Beobachtungen nach dem Einziehen der neuen Fäden berichtet \textsc{Gauss} an \textsc{Olbers} am 24. Juni 1818: »Ich habe inzwischen mit meinem \textsc{Repsold}schen Kreise schon ziemlich viel observiert. In den ersten Tagen dieses Monats kam \textsc{Repsold} von seiner Reise hierher zurück und zog mir neue Spinnfäden ein, 5 vertikale statt der vorigen 3, und 2 horizontale \(12\overset{\prime\prime}{,}7\) von einander entfernte statt der vorigen \(21\overset{\prime\prime}{,}1\) von einander abstehenden\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Die entsprechende Eintragung steht im \textit{Tagebuch}, S. 8. — \textsc{Brdl}.}\endgroup). . . .
\clearpage\SourceLeaf{490}\HistoricalHead{93}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 5. PERIODE, REPSOLD-KREIS.}
\noindent Seitdem haben die Beobachtungen an Genauigkeit noch sehr gewonnen. Besonders erfüllt und übertrifft das Instrument als Mittagsfernrohr schon jetzt alle meine Wünsche. Die Übereinstimmung meiner Nordstern-Rektaszensionen unter sich ist in der Tat so gross und \textls[120]{so viel grösser als bei andern Astronomen}, dass sie meine eigene Bewunderung erregt; sie beweist zugleich die grosse Solidität der Aufstellung. Sehen Sie hier meine bisherigen Resultate\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup) seit Einziehung der neuen Fäden (Juni 3,25 bedeutet \(6^{\mathrm{h}}\) nach der untern Kulmination)
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Die entsprechenden Beobachtungen stehen im \textit{Tagebuch}, fol. 8---14. --- \textsc{Brdl}.}\endgroup

\begin{center}
\begin{tabular}{@{}l@{\qquad}r@{}l@{\qquad\qquad\qquad}r@{\,}r@{\,}r@{\qquad}c@{}}
 & \multicolumn{2}{c}{} & \multicolumn{3}{c}{Beob. AR} & Unterschied v. \textsc{Bessels} Tafeln\\
Juni & 3 & ,25 & \(0^{\mathrm{h}}\) & \(55^{\mathrm{m}}\) & \(58\overset{\mathrm{s}}{,}65\) & \(+2\overset{\mathrm{s}}{,}93\)\\
 & 4 & ,25 & & & 58,18 & \(+2{,}80\)\\
 & 5 & ,25 & & & 58,56 & \(+2{,}45\)\\
 & 6 & ,25 & & & 58,91 & \(+2{,}22\)\\
 & 8 & ,5 & & 56 & 1,14 & \(+2{,}97\)\\
 & 10 & ,25 & & & 2,58 & \(+3{,}20\)\\
 & 11 & ,25 & & & 2,68 & \(+2{,}59\)\\
 & 12 & ,5 & & & 3,31 & \(+2{,}36\)\\
 & 16 & ,75 & & & 6,11 & \(+2{,}13\)\\
 & 18 & ,25 & & & 7,31 & \(+2{,}26\)\\
 & 19 & ,25 & & & 8,29 & \(+2{,}51\)\\
 & 21 & ,25 & & & 10,31 & \(+3{,}08\)\\
\end{tabular}
\end{center}

»Bei \textsc{Bessels} Tafeln, \textit{Jahrbuch} 1817, ist schon auf die Verbesserung \textit{Jahrbuch} 1818 Rücksicht genommen. Die untere Kulmination vom 3. Juni war bloss an zwei Fäden etwas unsicher beobachtet, sie weicht am meisten von den übrigen ab; die andern stimmen aber \textls[120]{beinahe} so gut überein, wie man sonst von Sternen im Äquator gewohnt ist. Der beträchtliche Unterschied von \textsc{Bessels} Tafel ist auffallend, \textls[120]{ein Teil} davon wird durch \textsc{Lindenaus} Nutationsverminderung weggeschafft werden. Ich bediene mich immer der 96-maligen Vergrösserung.

»Die Deklinationen geben zwar meistens eine nicht minder befriedigende Übereinstimmung, wie folgende Probe vom \textls[120]{Regulus} zeigt:
\clearpage\SourceLeaf{491}\HistoricalHead{94}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent\hfill auf 1818 Anfang reduziert\par
\noindent\makebox[7.4em][l]{Kr.\ im Osten}$\left\{\begin{tabular}{@{}l@{}}
\makebox[2.2em][l]{Juni}\makebox[1.6em][r]{4.}\makebox[8.4em][r]{$12^0\,51'\,12\overset{\prime\prime}{,}5$}\makebox[3em][l]{}\makebox[8.4em][r]{$12^0\,51'\,10\overset{\prime\prime}{,}1$}\makebox[3em][l]{}\\
\makebox[2.2em][c]{»}\makebox[1.6em][r]{6.}\makebox[8.4em][r]{14,1}\makebox[3em][l]{}\makebox[8.4em][r]{11,7}\makebox[3em][l]{}
\end{tabular}\right.$\par
\noindent\makebox[7.4em][l]{Kr.\ im Westen}$\left\{\begin{tabular}{@{}l@{}}
\makebox[2.2em][c]{»}\makebox[1.6em][r]{7.}\makebox[8.4em][r]{15,5}\makebox[3em][l]{$\,-\delta$}\makebox[8.4em][r]{13,0}\makebox[3em][l]{$\,-\delta$}\\
\makebox[2.2em][c]{»}\makebox[1.6em][r]{8.}\makebox[8.4em][r]{14,7}\makebox[3em][l]{$\,-\delta$}\makebox[8.4em][r]{12,2}\makebox[3em][l]{$\,-\delta$}\\
\makebox[2.2em][c]{»}\makebox[1.6em][r]{9.}\makebox[8.4em][r]{12,0}\makebox[3em][l]{}\makebox[8.4em][r]{9,5}\makebox[3em][l]{}\\
\makebox[2.2em][c]{»}\makebox[1.6em][r]{10.}\makebox[8.4em][r]{15,0}\makebox[3em][l]{}\makebox[8.4em][r]{12,4}\makebox[3em][l]{}\\
\makebox[2.2em][c]{»}\makebox[1.6em][r]{12.}\makebox[8.4em][r]{15,1}\makebox[3em][l]{}\makebox[8.4em][r]{12,4}\makebox[3em][l]{}\\
\makebox[2.2em][c]{»}\makebox[1.6em][r]{13.}\makebox[8.4em][r]{13,7}\makebox[3em][l]{}\makebox[8.4em][r]{11,0}\makebox[3em][l]{}
\end{tabular}\right.$\par
\noindent\makebox[7.4em][l]{Kr.\ im Osten}$\left\{\begin{tabular}{@{}l@{}}
\makebox[2.2em][c]{»}\makebox[1.6em][r]{18.}\makebox[8.4em][r]{17,1}\makebox[3em][l]{}\makebox[8.4em][r]{14,2}\makebox[3em][l]{}\\
\makebox[2.2em][c]{»}\makebox[1.6em][r]{21.}\makebox[8.4em][r]{18,0}\makebox[3em][l]{$\,-\delta$}\makebox[8.4em][r]{12,0}\makebox[3em][l]{$\,-\delta$.}
\end{tabular}\right.$\par
\medskip
»Die Vergleichung geschah immer mit dem Polarstern, von dessen Deklination das Resultat unabhängig ist, wenn die vorhergehende obere und folgende untere Kulmination beobachtet werden konnte; an drei Tagen fehlte letztere, daher hier noch die Korrektion \(\delta\) von \textsc{Bessels} Tafeln vorkommt, die im Mittel nach meinen Beobachtungen gegen \(+\,1''\) ist. Das Mittel aus diesen Resultaten stimmt nahe mit \textsc{Pond}, \textsc{Oriani}, \textsc{Piazzi} überein und weicht beträchtlich von demjenigen ab, welches Hr.\ \textsc{Littrow} aus \textsc{Bessels} Beobachtungen gezogen hat. Sie sehen, dass auch die Lage des Kreises im Osten und Westen gar keinen Unterschied machte, obgleich dann an ganz verschiedenen Stellen abgelesen wird; es sind dies gewissermassen Beobachtungen mit zwei verschiedenen Instrumenten. Ein Beweis für die Vortrefflichkeit der Teilung. Sie sehen, dass ich den Kreis hierbei nach \textsc{Pond}scher Manier\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Siehe oben S. 95---96. --- \textsc{Brdl.}}\endgroup{} gebraucht habe. Allein obgleich dies in den meisten Fällen gut geht, so sind mir doch schon ein paar Mal Ausnahmen vorgekommen, die beweisen, dass man sich nicht unbedingt auch nur 12 Stunden auf Unverrücktheit verlassen kann. Die Deklination des Nordsterns selbst habe ich ein paar Mal auf diese Art \(4''\) grösser als aus \textsc{Bessels} Tafel gefunden, welches, wenn diese sie auch \(1''\) zu klein geben, eine Verrückung von \(6''\) in 12 Stunden voraussetzt (am Pointieren und Ablesen lag es gewiss nicht, auch wurde eigentlich bei jeder Kulmination die Zenitdistanz \textls[120]{dreimal} beobachtet); auch stimmten die Mikroskope unter sich gut; es sind also nur drei Möglichkeiten:
\clearpage\SourceLeaf{492}\HistoricalHead{95}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 5. PERIODE, REPSOLD-KREIS.}
1. entweder der Stein hat sich etwas gedreht (um eine horizontale Achse von Osten nach Westen, d.\,i. die eine Seite hat sich im Süden oder Norden etwas gesenkt);

2. oder das Lager, welches die Mikroskope trägt, hat sich etwas gedreht;

3. oder die Verbindung des Kreises oder Fernrohres mit der Achse ist in der Nacht etwas geändert.

»Wäre 1. oder 2. der Fall gewesen, so hätte sich dies auch an der Libelle zeigen müssen; ich bin hierdurch auf die Notwendigkeit geführt, unmittelbar nach jeder Polarstern- und Sonnenbeobachtung oder jeder sehr wichtigen Beobachtung zu nivellieren, welches freilich etwas lästig ist, zumal jetzt, wo die Libelle noch keine Skale hat (die mir \textsc{Repsold} schicken wird); allein dies ist nicht zu ändern, und ich möchte darin eine Bestätigung finden von dem, was ich immer geglaubt habe, dass das Nichtversehensein mit Libelle oder Lot bei \textsc{Ponds} Kreise ein grosser Fehler ist; freilich muss es eine Libelle sein wie die \textsc{Repsold}sche, mit der man keine halbe Sekunde fehlen kann. Wäre aber No.\ 3 der Fall gewesen (was ich aber um so weniger glauben kann, da ich selbst in den betreffenden Nächten gar nicht observiert habe und \textsc{Harding} auch das Instrument damals nicht berührt zu haben versichert), so könnte dies durch die Libelle, wie sie jetzt angebracht ist, nicht erkannt werden, wohl aber mit einer neuen Libelle, die \textsc{Repsold} mir auf meinen Wunsch noch liefern wird, und die unmittelbar auf das Fernrohr gestellt wird. Diese neue Libelle und ihre Vergleichung mit der alten, die zwischen zwei Kreisspeichen aufgehängt wird, wird sehr wesentlich sein, um über diesen Umstand Aufschluss zu geben; denn in der Tat ist die Verbindung des Kreises mit der Achse vielleicht, wenn das Instrument einmal unsanft behandelt wird, wohl einer kleinen Veränderlichkeit unterworfen, da jene Verbindung nur von einem kleinen Radius abhängt; jedoch kann hierüber die Erfahrung allein entscheiden. Übrigens sind alle Verbindungen durch Messingschrauben gemacht und am ganzen Instrument ist beinahe gar kein Stahl (bloss die Mikroskopschrauben ausgenommen und die Stellschraube des Kreises für die Höhe --- aber nicht die Stellschraube für die beiden Lager)«.

Die in diesem Briefe erwähnte \textsc{Pond}sche Manier bestand darin, dass man die Deklinationen nicht aus den Zenitdistanzen in Verbindung mit der Polhöhe, sondern aus dem Ort des Pols (wie \textsc{Gauss} es nennt) bestimmte, den
\clearpage\SourceLeaf{493}\HistoricalHead{94}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\begin{center}
\begin{tabular}{@{}l@{\ }l@{\qquad}l@{\qquad\qquad}l@{}}
 & & & \hspace*{-2em}auf 1818 Anfang reduziert\\
Kr.\ im Osten & $\left\{\begin{tabular}{@{}r@{\ \ }r@{}}Juni & 4.\\ » & 6.\end{tabular}\right.$ & \begin{tabular}{@{}r@{}p{3em}@{}}$12^0\,51'\,12\overset{\prime\prime}{,}5$ & \\ $14{,}1$ & \end{tabular} & \begin{tabular}{@{}r@{}p{3em}@{}}$12^0\,51'\,10\overset{\prime\prime}{,}1$ & \\ $11{,}7$ & \end{tabular}\\[1ex]
Kr.\ im Westen & $\left\{\begin{tabular}{@{}r@{\ \ }r@{}}\phantom{Juni} » & 7.\\ » & 8.\\ » & 9.\\ » & 10.\\ » & 12.\\ » & 13.\end{tabular}\right.$ & \begin{tabular}{@{}r@{}p{3em}@{}}$15{,}5$ & $\;-\;\delta$\\ $14{,}7$ & $\;-\;\delta$\\ $12{,}0$ & \\ $15{,}0$ & \\ $15{,}1$ & \\ $13{,}7$ & \end{tabular} & \begin{tabular}{@{}r@{}p{3em}@{}}$13{,}0$ & $\;-\;\delta$\\ $12{,}2$ & $\;-\;\delta$\\ $9{,}5$ & \\ $12{,}4$ & \\ $12{,}4$ & \\ $11{,}0$ & \end{tabular}\\[1ex]
Kr.\ im Osten & $\left\{\begin{tabular}{@{}r@{\ \ }r@{}}\phantom{Juni} » & 18.\\ » & 21.\end{tabular}\right.$ & \begin{tabular}{@{}r@{}p{3em}@{}}$17{,}1$ & \\ $18{,}0$ & $\;-\;\delta$\end{tabular} & \begin{tabular}{@{}r@{}p{3em}@{}}$14{,}2$ & \\ $12{,}0$ & $\;-\;\delta.$\end{tabular}
\end{tabular}
\end{center}

»Die Vergleichung geschah immer mit dem Polarstern, von dessen Deklination das Resultat unabhängig ist, wenn die vorhergehende obere und folgende untere Kulmination beobachtet werden konnte; an drei Tagen fehlte letztere, daher hier noch die Korrektion \(\delta\) von \textsc{Bessels} Tafeln vorkommt, die im Mittel nach meinen Beobachtungen gegen \(+\,1''\) ist. Das Mittel aus diesen Resultaten stimmt nahe mit \textsc{Pond}, \textsc{Oriani}, \textsc{Piazzi} überein und weicht beträchtlich von demjenigen ab, welches Hr. \textsc{Littrow} aus \textsc{Bessels} Beobachtungen gezogen hat. Sie sehen, dass auch die Lage des Kreises im Osten und Westen gar keinen Unterschied machte, obgleich dann an ganz verschiedenen Stellen abgelesen wird; es sind dies gewissermassen Beobachtungen mit zwei verschiedenen Instrumenten. Ein Beweis für die Vortrefflichkeit der Teilung. Sie sehen, dass ich den Kreis hierbei nach \textsc{Pond}scher Manier\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Siehe oben S. 95--96. --- \textsc{Brdl}.}\endgroup{} gebraucht habe. Allein obgleich dies in den meisten Fällen gut geht, so sind mir doch schon ein paar Mal Ausnahmen vorgekommen, die beweisen, dass man sich nicht unbedingt auch nur 12 Stunden auf Unverrücktheit verlassen kann. Die Deklination des Nordsterns selbst habe ich ein paar Mal auf diese Art \(4''\) grösser als aus \textsc{Bessels} Tafel gefunden, welches, wenn diese sie auch \(1''\) zu klein geben, eine Verrückung von \(6''\) in 12 Stunden voraussetzt (am Pointieren und Ablesen lag es gewiss nicht, auch wurde eigentlich bei jeder Kulmination die Zenitdistanz \textls[120]{dreimal} beobachtet); auch stimmten die Mikroskope unter sich gut; es sind also nur drei Möglichkeiten:
\clearpage\SourceLeaf{494}\HistoricalHead{97}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 5. PERIODE, REPSOLD-KREIS.}\HistoricalFoot{XI 2 Abh. 3.}{13}
\noindent 1818 mit, denen ich \textsc{Ponds} Polardistanzen und die daraus folgende Polhöhe beisetze. Natürlich ist dies Verfahren des \textsc{Repsold}schen Kreises unwürdig, und umgekehrt, wenn erst aus Zirkumpolarsternen die Polhöhe abgeleitet ist, werden daraus die Deklinationen geschlossen werden müssen. Indessen lässt sich vorläufig hieraus abnehmen, dass meine Deklinationen von den \textsc{Pond}schen wohl nur sehr wenig abweichen werden. Bei \(\alpha\) Librae würde die Übereinstimmung mit den übrigen noch grösser sein, wenn ich dieselbe Refraktion wie \textsc{Pond} gebraucht hätte (ich habe \textsc{Bessels} Tafel angewandt). Die Beobachtungen von mehrern andern Sternen habe ich noch nicht reduziert. Die Zahl der Beobachtungen ist nach der Formel \(\frac{4ab}{a+b}\) berechnet, wo \(a\) die Zahl der Beobachtungen bedeutet, wo der Kreis im Osten war, \(b\) die, wo er im Westen war (gemäss meiner Wahrscheinlichkeitstheorie).

Lauter Tag-Beobachtungen:

\begin{center}
\begin{tabular}{l|c|r|r|r}
\hline\hline
 & & & \textsc{Ponds} & \\
 & Beobb. & \multicolumn{1}{c|}{Z.-D.} & \multicolumn{1}{c|}{Poldistanz} & \multicolumn{1}{c}{Polhöhe} \\
\hline\hline
Nordstern\ \ U.\,C. & \(16{,}5\) & \(-\,40^0\;\;7'\,53\overset{\prime\prime}{,}60\) & \(1^0\,39'\,44\overset{\prime\prime}{,}35\) & \(51^0\,31'\,50\overset{\prime\prime}{,}75\) \\
\(\beta\) Ursae\ \ min.\ \ O.\,C. & \(13{,}7\) & \(-\,23\;\;22\;\;\;7{,}18\) & \(15\;\;\;\;6\;\;\;\;2{,}50\) & \(50{,}32\) \\
Capella\ \ O.\,C. & \(\phantom{1}8{,}9\) & \(+\;\;5\;\;43\;\;46{,}87\) & \(44\;\;11\;\;57{,}65\) & \(49{,}22\) \\
Arcturus & \(18{,}5\) & \(+\,31\;\;23\;\;43{,}25\) & \(69\;\;51\;\;53{,}95\) & \(49{,}30\) \\
\(\beta\) Leonis & \(14\phantom{,5}\) & \(+\,35\;\;56\;\;26{,}01\) & \(74\;\;24\;\;37{,}50\) & \(48{,}51\) \\
\(\alpha\) Orionis & \(\phantom{1}8{,}9\) & \(+\,44\;\;\;\;9\;\;57{,}13\) & \(82\;\;38\;\;\;\;8{,}85\) & \(48{,}28\) \\
\(\alpha^2\) Librae & \(13{,}7\) & \(+\,66\;\;48\;\;30{,}11\) & \(105\;\;16\;\;38{,}70\) & \(51{,}41\) \\
\end{tabular}
\end{center}

An \textsc{Bessel} schreibt \textsc{Gauss} über den gleichen Gegenstand am 5. Dezember 1818: »Meine ersten Beobachtungen am \textsc{Repsold}schen Kreise, die Polarstern-geraden Aufsteigungen und die Uranusopposition, . . . . werden Sie wahrscheinlich in unsern Gelehrten Anzeigen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VI, S. 410 f. --- \textsc{Brdl.}}\endgroup\ gefunden haben. Das Instrument hat sich auch seitdem als ein äusserst vollkommenes Mittagsfernrohr bewährt, hingegen bei den Deklinationen (die ich immer nach \textsc{Ponds} Manier durch Vergleichung mit der nächsten oder zweitnächsten Nordsternkulmination bestimmte) zeigten sich öfters Unterschiede grösser als ich erwartet hatte. Ich
\clearpage\SourceLeaf{495}\HistoricalHead{98}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent\parshape 21 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0pt \linewidth\rlap{\smash{\raisebox{-10.3\baselineskip}{\begin{tikzpicture}[x=0.85cm,y=0.85cm,baseline={(0,4.31)}]\foreach \a/\b/\c/\d/\s in {0/0/2.82/0.45/1, 0/0.45/2.82/1.02/-1, 0.07/1.02/2.75/1.50/1, 0.24/1.50/2.64/1.92/-1, 0.37/1.92/2.50/2.22/1}{\begin{scope}\clip (\a,\b) rectangle (\c,\d);\foreach \t in {-1.0,-0.94,...,3.8}{\draw[line width=.2pt] (\t,\b) -- ++(\s*0.6,0.6);}\end{scope}\draw[line width=.5pt] (\a,\b) rectangle (\c,\d);}\draw[line width=.5pt] (0.75,0)--(0.75,0.45) (2.15,0)--(2.15,0.45) (1.02,0.45)--(1.02,1.02) (1.82,0.45)--(1.82,1.02) (0.75,1.02)--(0.75,1.50) (2.15,1.02)--(2.15,1.50) (1.02,1.50)--(1.02,1.92) (1.82,1.50)--(1.82,1.92);\draw[line width=.5pt] (0.67,2.22) rectangle (0.94,3.70);\draw[line width=.5pt] (1.97,2.22) rectangle (2.24,3.70);\foreach \x in {0.71,0.75,...,0.91}{\draw[line width=.2pt] (\x,2.22)--(\x,3.70);}\foreach \x in {2.01,2.05,...,2.21}{\draw[line width=.2pt] (\x,2.22)--(\x,3.70);}\draw[line width=.5pt,fill=white] (1.38,4.26) -- (1.33,3.55) -- (1.40,2.62) -- (1.48,2.62) -- (1.55,3.55) -- (1.50,4.26) -- cycle;\draw[line width=.2pt] (1.44,4.26)--(1.44,2.62);\fill (1.32,4.26) rectangle (1.65,4.31);\fill (1.41,2.55) rectangle (1.47,2.62);\draw[line width=.5pt,fill=white] (0.94,3.50)--(1.44,3.43)--(1.97,3.50)--(1.97,3.56)--(1.44,3.63)--(0.94,3.56)--cycle;\draw[line width=.5pt] (1.38,3.40) rectangle (1.50,3.66);\draw[->,line width=.5pt] (2.95,0) -- (2.95,2.18);\node[rotate=90,font=\scriptsize\itshape] at (3.17,1.05) {12 Fuss};\node[font=\scriptsize\itshape] at (0.12,2.22) {A};\end{tikzpicture}}}}habe mich endlich überzeugt, dass diese Manier, bei meinem Instrumente wenigstens, verwerflich ist. Ich habe die Erfahrung gemacht, dass die Mikroskope sich in wenigen Stunden merklich, in 12 Stunden oft \(4''\), \(5''\) auch \(6''\) verstellen, doch nach 24 Stunden immer ziemlich wieder auf den vorigen Punkt zurückkommen. Höchst merkwürdig ist 1) dass diese Verstellung für alle 3 Mikroskope sehr nahe dieselbe ist, 2) dass sie von Mittag bis spät in die Nacht ohne Ausnahme in einem Sinn geht, 3) dass dieser Sinn in Beziehung auf die Teilung entgegengesetzt ist, nachdem der Kreis von der östlichen Lage in die westliche gebracht ist, übrigens aber ungefähr dieselbe Grösse hat. Das Phänomen ist also ganz so, als ob die beiden Pfeiler eine gemeinschaftliche oszillierende Bewegung haben, so dass sie ein paar Stunden nach Mittag am weitesten nach Norden oben übergeneigt sind, und spät in der Nacht am weitesten nach Süden. Recht klar kann ich mir die Ursache noch nicht machen. Temperatur der Steine oder vielleicht des Steines (A), auf dem beide Pfeiler gemeinschaftlich ruhen, mag im Spiele sein, aber gewöhnlich schreitet die Änderung mit der Temperaturänderung im Zimmer so fort, dass ich auf \(1^0\) Reaumur fast \(2''\) Oszillation rechnen muss, welches doch etwas viel scheint. Am Instrument ist übrigens alles von Messing und durchaus aller Stahl vermieden, lediglich die Mikrometerschrauben ausgenommen, deren verschiedene Ausdehnung aber nur einen \textls[120]{sehr} kleinen Teil des Phänomens erklären könnte, und auch nur in der einen Lage des Instruments, während sie bei der anderen Lage damit in Widerspruch sind. Seitdem beziehe ich alles auf das Zenit, bin aber freilich gezwungen, viel öfter zu nivellieren als vorher, welches sehr lästig ist. Meine ältern Beobachtungen habe ich daher grösstenteils verwerfen müssen. Hier einige auf den Anfang von 1818 reduzierte Zenitdistanzen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. auch den Brief an \textsc{Gerling} auf der vorigen Seite. --- \textsc{Brdl}.}\endgroup. Viele andere sind noch nicht berechnet:

\begin{center}\begin{tabular}{@{}l@{\,}l@{\quad}l@{\quad}l@{\qquad}r@{\ \ }r@{\ \ }r@{\qquad\qquad}r@{}}
&&&&&&& \multicolumn{1}{c}{Gewicht}\\
\(\alpha\) & Ursae & minoris & U. Culm. & \(-40^0\) & \(7'\) & \(53\overset{\prime\prime}{,}62\) & 18,2\\
\(\beta\) & \quad» & \quad\ » & O. Culm. & \(-23\) & 22 & 7,17 & 16,0\\
\multicolumn{3}{@{}l}{Capella} & & \(+\phantom{0}5\) & 43 & 46,87 & 8,9\\
\end{tabular}\end{center}
\clearpage\SourceLeaf{496}\HistoricalHead{99}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 5. PERIODE, REPSOLD-KREIS.}\HistoricalFoot{}{13\(^*\)}
\begin{center}
\begin{tabular}{l@{\hspace{6em}}r@{\ \ }r@{\ \ }r@{\hspace{3em}}r}
 & & & & Gewicht\\
Arcturus & \(31^0\) & \(23'\) & \(43\overset{\prime\prime}{,}10\) & 19,8\\
Aldebaran & 35 & 23 & 43,50 & 6,9\\
\(\beta\) Leonis & 35 & 56 & 26,01 & 14,0\\
\(\alpha\) Orionis & 44 & 9 & 57,13 & 8,9\\
\(\alpha\) Serpentis & 44 & 31 & 25,55 & 10,7\\
\(\alpha\) Librae & 66 & 48 & 30,11 & 13,7\\
Sirius & 68 & 0 & 14,39 & 6,0\\
\end{tabular}
\end{center}

»Die Beobachtungen sind lauter Tagbeobachtungen und mit Ihrer Refraktion reduziert. Die Anzahl der Nordstern-oberen Kulminationen, seitdem ich immer gleich vorher oder nachher nivelliere, ist noch sehr klein. Meine Polhöhe werde ich also erst nach Jahresfrist kennen. Auch muss ich erst den Apparat zur Bestimmung der Teilungsfehler erwarten\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Vergl. S. 103. --- \textsc{Brdl}.}\endgroup.«

Über \textsc{Gauss}' eigentliche Beobachtungstätigkeit mit dem \textsc{Repsold}schen Kreise geben in erster Linie die folgenden Briefstellen Aufschluss:

\textsc{Gauss} an \textsc{Olbers}, 24. September 1818. --- »Den \textsc{Repsold}schen Kreis habe ich bisher hauptsächlich für Deklinationen von Hauptfixsternen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Die entsprechenden Beobachtungen sind im \textit{Tagebuch} des \textsc{Repsold}schen Kreises eingetragen. In einem Brief an \textsc{Bode} vom 7. September 1818, der im Berliner Astronomischen Jahrbuch (Werke VI, S. 414) abgedruckt ist, sagt \textsc{Gauss}: »Von meinen zahlreichen Fixsternbeobachtungen ist erst ein Teil reduziert und ich behalte mir die Mitteilung der Resultate auf die Zukunft vor.« --- \textsc{Brdl}.}\endgroup{} angewandt; es können jedoch, da ich, durch Erfahrung belehrt, durchaus die Beobachtungen auf das Zenit und nicht nach \textsc{Ponds} Manier auf den Pol beziehe, erst nach Jahresfrist Resultate daraus hervorgehen, die auch dann erst definitiv werden können, wenn ich den Apparat zur Bestimmung der Teilungsfehler\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup{} erhalten habe.«

\textsc{Gauss} an \textsc{Bessel}, 27. Januar 1819. --- »Die grosse Stabilität des \textsc{Repsold}schen Kreises im Azimut und in der Horizontalität schreibe ich vorzüglich der Vorsicht mit zu, dass beide Pfeiler auf \textls[120]{einer} grossen Unterlage stehen. Ist dies auch bei dem Ihrigen? --- Meine Deklinationsbeobachtungen sind eigentlich erst seit der Zeit zuverlässig, wo ich sie auf das Zenit beziehe und alle Stunde oder zwei Stunden nivelliere\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Vergl. S. 95---96 und S. 97---98 (\textsc{Pond}sche Manier). --- \textsc{Brdl}.}\endgroup. Aus Hamburg habe ich eine neue
\clearpage\SourceLeaf{497}\HistoricalHead{100}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Libelle mitgebracht, die \textsc{Repsold} auf meinen Wunsch verfertigt hat, und die die erste fast noch übertrifft (\textls[120]{unter uns}, ich finde, dass \textsc{Repsolds} Libellen die \textsc{Reichenbach}schen übertreffen). Diese Libelle wird unmittelbar auf den Würfel gestellt, an den die zwei Teile des Fernrohrs geschraubt sind. Meine bisherige Erfahrung zeigt \rotatebox[origin=c]{180}{i}ndessen die Differenz zwischen dieser und der alten zwischen den Speichen des Kreises aufgehängten Libelle fast ganz konstant; letztere habe ich noch einmal an \textsc{Repsold} zurückgeschickt, um eine Skale anzubringen, die ihr anfangs fehlte, und erst kürzlich habe ich sie zurückerhalten. Beide Libellen sind fast von gleicher Empfindlichkeit, \(2\tfrac{1}{4}\) Millimeter auf die Sekunde einfacher Ausschlag. Seit Ende Oktober\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Seit dem 25. Oktober nach Ausweis des \textit{Tagebuchs}. --- \textsc{Brdl}.}\endgroup, wo ich die neue Libelle gebrauche, habe ich die Beobachtung von 80 bis 100 ausgewählten Zirkumpolarsternen zu meinem Hauptgeschäft gemacht. Ich denke jeden wo möglich 12 Mal in jeder Kulmination zu beobachten, 6 Mal nämlich in der einen, 6 Mal in der andern Lage des Kreises. Bisher habe ich etwa 500 bis 600 Beobachtungen, worunter aber manche wegfallen, weil das schlechte Wetter oft hinderte, die einseitig beobachteten Sterne noch hinreichend oft, ehe der Tag mich übereilte, in der andern Lage zu beobachten. Der Kollimationsfehler\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{So nennt \textsc{Gauss} den Fehler des Zenitpunktes. --- \textsc{Brdl}.}\endgroup{} scheint zwar fast absolut konstant (der Zeit nach), ist aber nicht für alle Höhen derselbe. Höchst merkwürdig ist mir aber, dass dieser nach den Höhen veränderliche Kollimationsfehler, welcher, wenn er nach den Zenitdistanzen selbst geordnet wird, \textls[120]{gar keine Regelmässigkeit} zeigt, eine ganz auffallende Regelmässigkeit zeigt, wenn er nach den Differenzen der Höhen von den nächsten \(5^0\) geordnet wird, so dass ich mich überzeugt halte, dass er in der \textls[120]{Art} der Teilung seinen Grund hat. \textsc{Repsold} hat nämlich den Kreis zuerst in 72 Teile von \(5^0\) zu \(5^0\) geteilt, nachher die Unterabteilungen mit einer Mikrometerschraube gemacht. Er glaubte, dass der Theorie nach aus dieser Methode kein Fehler von \(\tfrac{1}{2}\) Sekunde entstehen könnte, aber ich glaube, er hat sich geirrt. Unglücklicherweise habe ich jenen so merkwürdigen Umstand nicht bemerkt, ehe ich nach Hamburg reiste, welches ich sehr bedauere, da ich sonst mündlich die hierauf Bezug habenden Details hätte erfahren können. Ich werde nun suchen, schriftlich von ihm, was möglich ist, auszumitteln, die Dimension seines Apparats etc. Soviel hatte er mir früher
\clearpage\SourceLeaf{498}\HistoricalHead{101}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 5. PERIODE, REPSOLD-KREIS.}
\noindent schon mündlich gesagt, dass er diejenigen 72 Striche, die er zuerst geteilt habe, nicht mehr nachweisen könne. Um Ihnen eine anschauliche Vorstellung von dieser Sache zu geben, setze ich die Kollimationsfehler aus den bisher reduzierten Sternen in doppelter Ordnung her. Mich dünkt, dies Tableau beweist die Vortrefflichkeit der ersten Teilung in \(5^0\) auf das schönste .\ .\ .\ .\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Hier folgt eine Tabelle der Werte des Zenitpunkts, wie sie sich aus den Beobachtungen von 38 Sternen ergeben. --- \textsc{Brdl.}}\endgroup).

»Das Vorherrschen der grössern Kollimationsfehler in dem ersten Drittel dieses zweiten Tableaus ist so auffallend, dass man sich nicht enthalten kann, es für reell zu halten. Ist die oben angedeutete Quelle die wahre, so sind wahrscheinlich die 72 Striche der ersten Teilung ungefähr in \((n\times5^0)+(0^0\,40')\) oder in \((n\times5^0)-(0^0\,40')\) gewesen. Sie finden leicht, dass der Kollimationsfehler dann eine solche Kurve bildet

\begin{center}
\begin{tikzpicture}[x=0.55cm,y=0.55cm,line width=0.8pt]
\draw (0,0) -- (0,2.3);
\draw (5,0) -- (5,2.3);
\draw (0,2.3) to[out=0,in=-130] (0.79,2.75) to[out=-50,in=180] (2.5,1.85) to[out=0,in=-130] (4.21,2.75) to[out=-50,in=180] (5,2.3);
\draw[dashed] (5,2.3) to[out=0,in=-120] (5.9,2.83);
\draw[line width=0.4pt] (2.5,1.75) -- (2.5,1.95);
\node[below] at (0,0) {\(\mathit{0}^0\)};
\node[below] at (2.5,0) {\(\mathit{2}\tfrac{\mathit{1}}{\mathit{2}}^0\)};
\node[below] at (5,0) {\(\mathit{5}^0\)};
\end{tikzpicture}
\end{center}

»Dass ein paar Sterne, besonders 34 Cephei, etwas abweichen, mag an den Beobachtungsfehlern (oder zum Teil an örtlichen Teilungsfehlern) liegen, denn unter einer grossen Menge Beobachtungen werden immer auch zuweilen einige vorkommen, wo in den Mitteln eine weniger vollkommene Kompensation stattgefunden hat. Mit Verlangen erwarte ich den Apparat zur Prüfung der Teilung, woran \textsc{Repsold} jetzt noch arbeitet\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{Siehe S. 103. --- \textsc{Brdl.}}\endgroup).

»Resultate aus den Beobachtungen gebe ich Ihnen jetzt noch nicht, ich muss warten, bis erst die entgegengesetzten Kulminationen beobachtet werden können. Bald werde ich damit anfangen. Leider fühle auch ich schon zuweilen die Leiden der praktischen Astronomen. Eben jetzt bin ich mit inflammierten Augen geplagt gewesen und noch jetzt darf ich nicht wohl mehr als 2 Stunden täglich beobachten.«

Auf diesen Brief antwortet \textsc{Bessel} am 1. April 1819 unter anderem: »Wie vielen Dank bin ich Ihnen für Ihren so sehr lehrreichen Brief vom 27. Januar schuldig! Was ist nicht alles zu bemerken, ehe unsere Beobachtungen wirklich bis auf kleine Teile sicher werden. Ihre Bemerkungen über den \textsc{Rep}-
\clearpage\SourceLeaf{499}\HistoricalHead{102}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent\textsc{sold}schen Kreis sind in dieser Hinsicht das feinste, was wir haben, und recht geeignet, die Astronomen aufmerksam zu machen, dass nicht jeder, der einen Kreis umdrehen kann, im Stande ist, eine einzelne Sekunde zu beobachten. Schreiten wir auf diesem Wege fort, so werden wir bald genug erfahren, was es mit den Rätseln in der praktischen Astronomie für eine Bewandtnis hat. Aber wie viele Astronomen sind denn vorhanden, die einer ähnlichen Aufmerksamkeit fähig wären? --- Ich habe schon oft gedacht, dass nicht alles Gold ist, was glänzt.«

Endlich möge noch folgende Stelle aus einem Briefe von \textsc{Gauss} an \textsc{Olbers} vom Mai 1819 hier Platz finden: »Ich habe dieser Tage einige neue Beobachtungen am \textsc{Repsold}schen Meridiankreis diskutiert, um den wahrscheinlichen Fehler der beobachteten Antritte an die einzelnen Fäden zu bestimmen. \textsc{Littrows} Verfahren (Zeitschrift V, S. 12) ist unrichtig; nach Verbesserung seiner Fehler findet sich aus den dortigen Datis der wahrscheinliche Fehler eines von \textsc{Bessel} beobachteten Antritts nicht \(=0\overset{\mathrm{s}}{,}10\), sondern \(=0\overset{\mathrm{s}}{,}130\). Aus meinen Beobachtungen, die ich diskutiert habe, folgt:
\begin{center}
\begin{tabular}{@{}r@{\quad}l@{\quad}l@{\quad}c@{\quad}c@{\quad}r@{}}
\(0\overset{\mathrm{s}}{,}087\) & aus & \multicolumn{2}{l}{Arcturus-Beobachtungen,} & Gewicht & 35\\
\(0{,}114\) & aus & \(\alpha\) Persei- & » & » & 55\\
\(0{,}137\) & aus & \(\alpha\) Cassiopeiae- & » & » & 29\\
\(0{,}115\) & aus & \(\varkappa\) Draconis- & » & » & 44.
\end{tabular}
\end{center}
\noindent\textls[120]{Mein} wahrscheinlicher Fehler scheint also etwas geringer als bei \textsc{Bessel}. Ich weiss nicht recht, wie dies zugeht. \textsc{Bessel} hat längere Übung als ich; seine Uhr schlägt vermutlich noch etwas schärfer ab als die meinige. Meine stärkere Vergrösserung kann auch die Ursache \textls[120]{hiervon} nicht sein. Die Vergleichung meiner Sterne unter sich zeigt, dass die Deklination nur \textls[120]{schwach} dabei mitwirkt, und der wahrscheinliche Fehler hat nicht die Form \(\alpha\sec\delta\) (wie \textsc{Bohnenberger} zu glauben scheint), sondern die Form \(\sqrt{\alpha^2\sec^2\delta+\beta^2}\), wo \(\alpha\) vom Fehler des Sehens, \(\beta\) vom Fehler des Ohrs abhängt und wo, wie die Vergleichung meiner Sterne zeigt, \(\alpha\) \textls[120]{viel} kleiner sein muss als \(\beta\). Um \(\alpha\) zu bestimmen, muss man denselben Versuch bei Sternen machen, die dem Pol \textls[120]{sehr} nahe stehen, welches ich aber noch nicht besonders genau untersucht habe; doch dürfte mein \(\alpha\) vielleicht nur halb so gross sein als bei \textsc{Bessel}, was durch die stärkere Vergrösserung und feinern Fäden sehr erklärlich ist.
\clearpage\SourceLeaf{500}\HistoricalHead{103}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad 5. PERIODE, REPSOLD-KREIS.}
\noindent Allein dass mein \(\beta\) auch noch etwas kleiner ist als bei \textsc{Bessel}, nimmt mich, wie gesagt, etwas Wunder. Es wäre interessant, diese Grössen für viele Beobachter und Instrumente zu diskutieren. Da ich erwarten kann, dass bei \textsc{Reichenbachs} Mittagsfernrohr für mich \(\alpha\) und \(\beta\) wenigstens nicht grösser ausfallen werden, als bei \textsc{Repsolds} Instrument, und jenes 7 Fäden hat, so wird, wenn jenes Instrument dieselbe Stabilität hat wie dieses, ein einjähriger Kursus gewiss ebenso zuverlässige Resultate hervorbringen, als ein dreijähriger von Königsberger Beobachtungen. Ich habe keinen Zweifel, dass \textsc{Bessel} seine Meinung von seinen Instrumenten etwas herabstimmen wird, wenn er erst im Besitz des \textsc{Reichenbach}schen Meridiankreises sein wird.

»Bald werde ich nun auch den Apparat in Tätigkeit setzen, um die Teilungsfehler des \textsc{Repsold}schen Kreises zu bestimmen. Ich habe darüber bereits mehrere höchst merkwürdige Erfahrungen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Hierüber finden sich Notizen im \textit{Handbuch} Ba (15), S. 100—107. — \textsc{Brdl}.}\endgroup. Sonnen-Beobachtungen habe ich noch nicht sehr viele gemacht, aber alle konkurrieren, \textls[120]{dasselbe} Resultat zu geben, was die Repetitionskreise\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergl. die oben besprochenen Beobachtungen mit dem \textsc{Borda}kreise. — \textsc{Brdl}.}\endgroup{} gegeben haben. Die Polhöhe aus Sonnen-Beobachtungen ist etwa \(5''\) kleiner als aus Zirkumpolarsternen; ebenso stimmen meine Deklinationen südlicher Sterne nicht mit den \textsc{Bessel}schen, sondern sehr nahe mit den \textsc{Pond}schen überein und fallen eher noch jenseits. Inzwischen beweist dieses alles noch garnichts entschieden. Über die Konstantenfehler der Höhenmessungs-Instrumente sind noch von Niemand Untersuchungen angestellt, auch von \textsc{Bessel} nicht. Meine Meinung ist, dass jedes Instrument hierbei ein Individuum ist, und dass wir das Wahre noch garnicht kennen. Jedes Instrument wird seinem Bau nach, sowie wegen der \textls[120]{Biegungen} der Teile Fehler der gemessenen Zenitdistanzen von der Form \(\alpha\sin z+\beta\cos z\) haben; der zweite Teil fällt weg bei Instrumenten, die umgewandt werden können, also nicht bei \textsc{Ponds} Kreise, aller Wahrscheinlichkeit nach ist er aber unmerklich. Allein der erste Teil kann meiner Meinung nach durch alles Äquilibrieren nicht mit Gewissheit weggeschafft werden, und \textls[120]{ich sehe durchaus kein Mittel, ihn zu erforschen, als durch den Quecksilberhorizont}. Leider sind diese Beobachtungen sehr mühsam, und ich habe bisher nur erst ein paar gemacht, die zeigen, dass \(\alpha\) bei \textsc{Repsolds} Kreise nur sehr klein sein kann. Wäre \textsc{Bessels} Kreis fehlerfrei, so müsste nach den Resul-
\clearpage\SourceLeaf{501}\HistoricalHead{104}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent taten zu schliessen, \(a\) bei \textsc{Ponds} Kreise etwa \(=-3\overset{\prime\prime}{,}3\) und bei \textsc{Repsolds} Kreise \(=-4\overset{\prime\prime}{,}8\) sein, was anzunehmen mir schwer wird; eher möchte ich zugeben, dass \textsc{Ponds} Kreis fehlerfrei sei, und \(a=-1\overset{\prime\prime}{,}5\) bei mir und \(=+3\overset{\prime\prime}{,}3\) bei \textsc{Bessel}. Immer bleibt mir einiger Unterschied zwischen Mittelpunkt der Sonnenfigur und Schwerpunkt sehr wahrscheinlich\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. oben S. 62 und 63. --- \textsc{Brdl.}}\endgroup. Leider kommt die Ungewissheit der Refraktion dazu; die Sonnenbeobachtungen darf man ohne \textls[120]{Petitio principii} nicht mit zuziehen und bei den Zirkumpolarsternen wird wohl immer 1 Prozent Ungewissheit bleiben. Meine eigenen Beobachtungen würden sogar \textls[120]{sehr entschieden} zeigen, dass die \textsc{Bessel}sche Refraktion etwas \textls[120]{vermindert} werden müsse, wenn nicht die Teilungsfehler erst noch untersucht werden müssten. Bis dahin muss ich mein Urteil noch suspendieren.«

Wir ersehen aus dem Briefwechsel und dem noch vorhandenen Material, dass \textsc{Gauss} einen umfangreichen Beobachtungsplan aufgestellt hatte, von dem er auch einen grossen Teil ausgeführt hat, ohne ihn jedoch zum Abschluss zu bringen und ohne die Ergebnisse, mit Ausnahme der gelegentlich im Meridian angestellten Planetenbeobachtungen, zu veröffentlichen. Im Inventar der Göttinger Sternwarte befindet sich ausser dem oft genannten \textit{Tagebuch} des \textsc{Repsold}schen Kreises und den beiden \textit{Tagebüchern} der \textsc{Reichenbach}schen Meridianinstrumente noch ein Buch mit dem Titel \textit{Rechnungen und Notizen, die Beobachtungen an den Meridiankreisen betreffend.} Dies Buch enthält auf den ersten Seiten unter der Überschrift »Verzeichnis zu beobachtender Sterne« eine, übrigens nicht vollständig ausgefüllte Liste von 316 Sternen, in der die Zirkumpolarsterne vorherrschen und übrigens doppelt aufgeführt und gezählt sind, entsprechend der Beobachtung in beiden Kulminationen. Das Buch enthält weiterhin einige wenige Notizen und einzelne Reduktionen der Beobachtungen am \textsc{Repsold}schen Kreise und eine Zusammenstellung der Ergebnisse bis Ende 1818 unter der Überschrift »Resultate der beobachteten Zenitdistanzen bis Ende 1818«. Dabei ist die daraus folgende Polhöhe angegeben unter der Annahme der Deklinationen nach \textsc{Bessel}, \textsc{Piazzi}, \textsc{Pond} und \textsc{Oriani}. Weiterhin finden sich in dem Buche noch einige Notizen über das \textsc{Reichenbach}sche Passageninstrument und eine Zusammenstellung von Reduktionsformeln.

Nach dem \textit{Tagebuch} hat \textsc{Gauss} in der Zeit vom 3. Juni 1818, nach Ein-
\clearpage\SourceLeaf{502}\HistoricalHead{105}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 5. PERIODE, REPSOLD-KREIS.}\HistoricalFoot{XI 2 Abh. \SourceUncertain{3}{s}.}{14}
\noindent ziehung der neuen Fäden, bis zum 27. September an 83 Tagen verschiedene Hauptsterne, an einigen Tagen nur die Sonne oder den Polarstern beobachtet. Die Beobachtungen fallen fast ausnahmslos in die Zeit von Mittag oder frühem Nachmittag bis in die späten Abendstunden und betreffen täglich meist 10 bis 15 Sterne. In der Zeit von Ende September bis Ende Oktober befand sich \textsc{Gauss} in Lüneburg, um die auf Seite 88 erwähnten Messungen auf dem Michaelisturm auszuführen. Nach seiner Rückkehr wandte er sich fast ausschliesslich der Beobachtung von Zirkumpolarsternen zu (vergl. den oben Seite 100 abgedruckten Brief an \textsc{Bessel}). Das \textit{Tagebuch} weist vom 23. Oktober 1818 bis 21. August 1819 im ganzen 141 Beobachtungstage auf, an denen ausser den Zirkumpolarsternen nur vereinzelt Südsterne und die Sonne, im Juli und August Jupiter und der Komet 1819\,II, beobachtet wurden. Auch diese Beobachtungen, die in der Zeit von April bis Mai besonders zahlreich sind und täglich bis zu 30 Sterne umfassen, fallen stets in die Stunden vom frühen Nachmittag bis zum späten Abend.

Am 23. August 1819 wurde der Kreis abgenommen, worüber sich im \textit{Tagebuch} folgende Notiz findet: »Der Kreis wurde am 23. August abgenommen, um die Pfeiler zur Aufnahme des Apparats zur Prüfung der Teilungen vorzurichten, und andere Einrichtungen in dem Zimmer zu treffen. Anfang Oktober wurde der Kreis wieder aufgestellt. Da die Fädenbeleuchtung besonders für kleine Sterne bisher immer schwierig gewesen war, so wurde der Beleuchtungsspiegel von neuem plan geschliffen und matt versilbert. Da auch dies noch nicht zureichend befunden war, die äusserst feinen Fäden immer gut zu beleuchten, so nahm ich diese heraus und zog dafür stärkere ein, und zwar nunmehro 7 vertikale«.

In derselben Zeit begannen auch die ernstlichen Beobachtungen am \textsc{Reichenbach}schen Passageninstrument, das schon im September 1818 aufgestellt war (vergl. weiter unten), und \textsc{Gauss} wandte nun sein Hauptaugenmerk auf dieses Instrument. Nach der Wiederaufstellung des Kreises liefen zunächst die Beobachtungen an beiden Instrumenten neben einander her. Mit dem Kreise beobachtete \textsc{Gauss} im Oktober noch häufig verschiedene Hauptsterne, im November werden die Beobachtungen spärlicher und mit dem 20. Januar 1820 schliesst das \textit{Tagebuch} gänzlich; in dieser Zeit lassen sich nur 24 Beobachtungstage feststellen. Die Veranlassung dazu, dass \textsc{Gauss} seine Beobach-
\clearpage\SourceLeaf{503}\HistoricalHead{106}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent tungen mit dem \textsc{Repsold}schen Kreise einschränkte und schliesslich gänzlich einstellte, gab das Eintreffen des \textsc{Reichenbach}schen Meridiankreises, der im Oktober 1819 aufgestellt wurde.

Er schreibt am 1. Mai 1820 an \textsc{Olbers}: »Allein für jetzt habe ich wenig Lust, mit dem letztern\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Dem \textsc{Repsold}schen Kreise. --- \textsc{Brdl}.}\endgroup{} viel zu beobachten, da die Beobachtungen bei weitem schlechter unter sich harmonieren als beim \textsc{Reichenbach}schen, so dass ich mit jenem immer erst eine viel grössere Anzahl Beobachtungen machen muss. Nach den Erfahrungen, die ich nun gemacht habe, schreibe ich dies hauptsächlich der Hemmungsart zu, und ich werde daher künftig auch am \textsc{Repsold}schen Kreise eine veränderte Hemmung anbringen lassen, bei der der Kreis selbst ganz frei bleibt.«

Einen Teil der Beobachtungen am Kreise hat \textsc{Gauss}, wie schon erwähnt (siehe die Fussnoten oben Seite 90, 91 und 103) im \textit{Handbuch} Ba (15) auf den Seiten 44---50, 63---85, 93---107 reduziert. Die Reduktion der Beobachtungen der Zirkumpolarsterne aus der Zeit vom 27. Oktober 1818 bis zum 27. Juni 1819 hat er im \textit{Handbuch} Bc (17), Seite 147---182 ausgeführt. Übereinstimmend mit dem \textit{Tagebuch} und dem Briefe an \textsc{Bessel} vom 27. Januar 1819 (abgedruckt oben Seite 100) umfassen diese Aufzeichnungen bis zum letztgenannten Datum etwa 400 bis 500, und in der ganzen Zeit etwa 1000 Beobachtungen der im Briefe an \textsc{Bessel} genannten und einiger anderen Sterne, gegen 50 an Zahl.

Auffallen wird, dass \textsc{Gauss} die Beobachtungen am \textsc{Repsold}schen Kreis, wie auch schon die mit dem \textsc{Borda}schen und die späteren an den \textsc{Reichenbach}schen Instrumenten ausschliesslich selbst machte; nur bei den gleichzeitigen Beobachtungen des Jupiter und des Kometen 1819\,II (Werke VI, S. 424) am \textsc{Repsold}schen Kreise und am Passageninstrument beobachtete \textsc{Harding} am ersteren, sowie einige Male am letzteren; ebenso beobachtete ausnahmsweise \textsc{Encke} im Oktober 1819 und \textsc{Struve} im August 1820 einige Durchgänge am Passageninstrument zusammen mit \textsc{Gauss}. Nirgends sonst, mit Ausnahme der späteren Jahre, in denen \textsc{Gauss} nicht mehr regelmässig beobachtete, findet sich ein Anzeichen dafür, dass \textsc{Gauss} diese Instrumente einem Anderen zum Beobachten überliess. \textsc{Olbers} macht im Briefe vom 2. Juni 1818 eine dahingehende Anspielung; er schreibt: »Sie hatten die Güte, mich neulich aufzufordern,
\clearpage\SourceLeaf{504}\HistoricalHead{107}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 5. PERIODE, REPSOLD-KREIS.}\HistoricalFoot{}{14*}
\noindent Ihnen ausser den gewöhnlichen noch einige Beobachtungsgegenstände vorzuschlagen. Besonderes wüsste ich jetzt gerade nichts. . . . . . . Aber könnte eine so reich mit Instrumenten dotierte Sternwarte, wobei es Ihnen ausser Herrn Professor \textsc{Harding} selten auch an andern geschickten und eifrigen Gehülfen fehlen wird, ausser den laufenden gewöhnlichen Beobachtungen nicht auch gleich eine grosse Arbeit anfangen, die zwar erst in mehreren Jahren zu vollenden ist, aber einen bleibenden Nutzen gewähren wird und noch viele Entdeckungen verspricht? Ich meine eine \textls[120]{Revision} und \textls[120]{Komplettierung} der französischen \textit{Histoire Céleste} von \textsc{Lalande}. Sie sehen, dass ich dabei nur auf Ihre Gehülfen rechne. Denn es wäre unverantwortlich, wenn Sie selbst Ihre für die Wissenschaft so kostbare Zeit mit Beobachtungen der Appulse kleiner Sterne an die Fäden des Fernrohrs zubringen wollten.« \textsc{Gauss} antwortet am 24. Juni: »Eine Revision der \textit{Histoire Céleste} halte ich mit Ihnen für ein nützliches Unternehmen. Viele \textls[120]{glänzende} Ausbeute ist aber wohl nicht davon zu erwarten, da das meiste der Art schon durch \textsc{Hardings} Revision hat oder hätte gefunden sein können. . . . . . . Übrigens habe ich jetzt auch gar keine jungen Leute hier, die ich zu einem solchen Geschäft brauchen könnte. Mir deucht, am leichtesten würde es gehen, wenn viele Astronomen sich darin teilten, und zur Revision von einem oder ein paar Tausend Sternen würde ich mich dann gern erbieten.« \textsc{Wolf} sagt in seiner \textit{Geschichte der Astronomie}, Seite 522: »als z. B. der \textsc{Reichenbach}sche Multiplikationskreis\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Gemeint ist der \textsc{Borda}kreis. --- \textsc{Brdl}.}\endgroup{} 1812 in Göttingen aufgestellt war, durften zwar \textsc{Encke} und \textsc{Nicolai}, wenn \textsc{Gauss} observierte, leuchten und Beobachtungen niederschreiben, doch anfassen durfte ausser \textsc{Gauss} Niemand das Instrument, und einmal schreibt \textsc{Encke}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{C. \textsc{Bruhns}, \textit{Joh. Franz Encke,} Leipzig 1869.}\endgroup: »Der Kreis von \textsc{Reichenbach}\textsuperscript{1)} ist wunderschön, und noch jetzt zieht \textsc{Gauss} Handschuhe an, wenn er ihn anfasst«.

Auch gelegentlich der Hannoverschen Landesvermessung beklagt \textsc{Bessel}, dass \textsc{Gauss} einen grossen Teil seiner Zeit mit der Ausführung untergeordneter Arbeiten verliere; er schreibt in einem undatierten Brief Anfang 1823, nachdem er von den Vorteilen der Landesvermessung gesprochen hat: »Dieses ist nun die gute, sehr gute Seite Ihres Unternehmens, aber die schlechte habe ich lange vorher gefühlt, ehe Sie darüber klagten; solcher Zeitverlust ist nicht
\clearpage\SourceLeaf{505}\HistoricalHead{108}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent für Sie, und Sie sollten sich demselben nur in so fern unterziehen, als zur Vollendung der Theorie des Gegenstandes notwendig ist. Diese kann im Zimmer nie so gut ausgeführt werden, als bei der Ausübung, indem die Bedürfnisse sich erst bei der Ausübung darbieten; aber ein Dreieck oder zwei wären genug, um alles kennen zu lernen, was etwa entgangen wäre, und das übrige müsste N.\,N. machen und nicht \textsc{Gauss}.« Dagegen muss berücksichtigt werden, dass \textsc{Gauss} nicht wagte, die feineren Beobachtungen \textsc{Harding} anzuvertrauen und keinen anderen Gehilfen besass. Über die hieraus und aus der Stellung \textsc{Hardings} erwachsenden Schwierigkeiten finden sich mehrfach Äusserungen im Briefwechsel, im besonderen in dem Briefe von \textsc{Gauss} an \textsc{Schumacher} vom 4. März 1821 und von \textsc{Olbers} an \textsc{Bessel} vom 26. April 1816.

\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-505b}{}\HistoricalHead{108}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\begin{center}6. \textls[120]{Periode}, \textsc{Reichenbach}\textls[120]{sche} \textls[120]{Instrumente} 1818---1820.\end{center}
Nach dem Eintreffen der \textsc{Reichenbach}schen Instrumente, des Passageninstruments und des Meridiankreises, ging \textsc{Gauss} mit seiner gewohnten Sorgfalt an die Benutzung beider, aber auch hier dauerte seine eingehende Beschäftigung mit ihnen nur verhältnismässig kurze Zeit, da im Jahre 1820 bereits die Vorbereitungen für die Hannoversche Landesvermessung begannen.

Eine Beschreibung des Passageninstruments\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Vergl. auch \textsc{Joh. A. Repsold}, \textit{Zur Geschichte der astronomischen Messwerkzeuge}, Bd. I, S. 102 und Figur 144.}\endgroup{} gibt \textsc{Gauss} in den Göttingischen Gelehrten Anzeigen vom Oktober 1819 (Werke VI, S. 422) und im Berliner Astronomischen Jahrbuch für 1822 (Werke VI, S. 425); er rühmt dabei die vorzügliche Optik des Instruments, in der es dem \textsc{Repsold}schen Meridiankreise überlegen sei. Den wahrscheinlichen Fehler der Beobachtung eines Fadenantritts nahe im Äquator findet er aus fast 300 beobachteten Sternen zu \(0\overset{\mathrm{s}}{,}095\). Auch die Vorrichtung zum Umlegen hebt er hervor, das sich nach einer vom Mechaniker \textsc{Rumpf} in Göttingen getroffenen Einrichtung in etwa 5 Minuten bewerkstelligen liess, während es beim \textsc{Reichenbach}schen Kreise etwa 8 Minuten und beim \textsc{Repsold}schen über eine halbe Stunde in Anspruch nahm.

An \textsc{Olbers} schreibt er am 24. September 1818: »Das \textsc{Reichenbach}sche Mittagsfernrohr habe ich nun auch aufgestellt, es fehlt aber noch allerlei, so
\clearpage\SourceLeaf{506}\HistoricalHead{109}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 6. PERIODE, REICHENBACH-INSTRUMENTE.}
\noindent dass meine Beobachtungen eigentlich noch keinen Wert haben und nur als vorläufige anzusehen sind. Ich beobachte daher jetzt eigentlich nur den Nordstern bei Tage, um die Fadenintervalle zu erhalten. Diese sind nur \(10\overset{\mathrm{s}}{,}3\) im Äquator und die Anzahl der Fäden 7. Die Fäden selbst sind zwar auch von meinen Antagonisten, den Spinnen, aber \textls[120]{viel} gröber als die \textsc{Repsold}schen, ausserdem ist die Beleuchtung gleichförmiger und die optische Kraft des Fernrohrs bedeutend grösser. Es hat daher eben keine Schwierigkeit die Pallas zu observieren, sowie die Nebulosa Aquarii (was im \textsc{Repsold}schen Instrument nicht geht, wenigstens meinen Augen mehrere Male misslang). Ich habe mehrere Abende den 4/6 Saturntrabanten am Passageninstrument bei guter Beleuchtung mit observiert, die optische Wirkung dieses Instruments ist wahrhaft prachtvoll. \(\beta\) Ursae minoris zeigt sich bei Tage ungefähr wie \PlanetVenus{} dem blossen Auge in der Abenddämmerung, \(\alpha\) Librae beobachte ich noch jetzt bei Tage, womit ich an \textsc{Repsolds} Kreise schon seit vier Wochen aufhörte, \(\alpha\) Herculis zeigt sich noch immer sehr schön als Doppelstern etc. Zum Stellen ist dieselbe Einrichtung wie am Greenwicher Passageninstrument, nämlich am Fernrohr ein Kreis mit einer Libelle; bis jetzt finde ich jedoch diese Einrichtung zeitraubender als die gewöhnliche, wo man nur Eine Operation hat, so wie hier zwei. Kleine Sterne bei Tage mit der stärksten Vergrösserung, die nur \(9'\) Feld hat, verfehle ich noch öfters. Übung wird hier wohl helfen« —

\noindent und im Mai 1819:

»Mein herrliches \textsc{Reichenbach}sches Mittagsfernrohr habe ich bisher eigentlich noch gar nicht im Ernst brauchen können, weil die Maschine zum Umlegen noch fehlte. Diese ist jetzt durch den hiesigen Mechaniker \textsc{Rumpf} vollendet und wird in den nächsten Tagen angeschlagen werden. Leider fehlt mir nur noch eine zweite Uhr, die mit der \textsc{Shelton}schen zu vergleichen wäre«

\noindent — und endlich am 16. September 1819:

»Noch besser werden Sie die Harmonie der Beobachtungen aus den Vergleichungen von \(\gamma\) und \(\beta\) Aquilae mit \(\alpha\) Aquilae erkennen; es ist die Korrektion der aus \textsc{Bessels} Tafeln entlehnten relativen Stellungen gegen \(\alpha\), welche ich in folgendem Tableau darstelle:
\clearpage\SourceLeaf{507}\HistoricalHead{110}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\begin{center}
\begin{tabular}{r@{\ \ }c@{\ \ }r@{\qquad}r@{\qquad\qquad}r@{\ \ }c@{\ \ }r@{\qquad}r}
& & \multicolumn{1}{c}{$\gamma$\hspace*{1.2em}} & \multicolumn{1}{c}{$\beta$\hspace*{1.2em}} & & & \multicolumn{1}{c}{$\gamma$\hspace*{1.2em}} & \multicolumn{1}{c}{$\beta$\hspace*{1.2em}}\\
Juli & 27. & $-0\overset{\mathrm{s}}{,}09$ & $+0\overset{\mathrm{s}}{,}03$ & August & 23. & $-0{,}04$ & $-0\overset{\mathrm{s}}{,}01$\\
» & 28. & $-0{,}08$ & $-0{,}03$ & » & 25. & $-0{,}01$ & $+0{,}17$\\
» & 29. & $-0{,}19$ & $+0{,}01$ & » & 26. & $+0{,}02$ & $-0{,}05$\\
» & 30. & $-0{,}17$ & $-0{,}11$ & » & 27. & $-0{,}06$ & $-0{,}08$\\
August & 1. & $-0{,}03$ & \multicolumn{1}{c}{$0$} & » & 28. & $-0{,}17$ & $-0{,}13$\\
» & 3. & $+0{,}05$ & $-0{,}05$ & September & 4. & $-0{,}01$ & $-0{,}22$\\
» & 4. & $-0{,}06$ & $+0{,}12$ & » & 5. & $-0{,}06$ & $-0{,}13$\\
» & 5. & $-0{,}06$ & $+0{,}01$ & » & 7. & \multicolumn{1}{c}{$0$} & $+0{,}01$\\
» & 11. & \multicolumn{1}{c}{---} & $+0{,}02$ & » & 8. & \multicolumn{1}{c}{---} & $-0{,}09$\\
» & 12. & $-0{,}14$ & \multicolumn{1}{c}{---} & » & 9. & $-0{,}13$ & $-0{,}11$\\
» & 13. & $-0{,}16$ & \multicolumn{1}{c}{---} & » & 10. & $-0{,}03$ & $-0{,}08$\\
» & 18. & $+0{,}01$ & $+0{,}02$ & » & 11. & $-0{,}08$ & $-0{,}13$\\
» & 19. & \multicolumn{1}{c}{---} & $-0{,}04$ & » & 12. & $-0{,}04$ & $-0{,}07$\\
» & 21. & $+0{,}09$ & $-0{,}08$ & & & &
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r@{\quad}l}
Im Mittel 24 Beobachtungen von $\gamma$ & $-0\overset{\mathrm{s}}{,}061$\\
25 Beobachtungen von $\beta$ & $-0{,}041$\\
\textsc{Bessels} neuer Katalog gibt für $\gamma$ & $-0{,}076$\\
für $\beta$ & $-0{,}032$.
\end{tabular}
\end{center}
»Meine Wahrscheinlichkeitstheorie gibt hieraus den wahrscheinlichen Fehler Einer Vergleichung
\begin{center}
\begin{tabular}{r@{\quad}l}
aus $\gamma$ & $0\overset{\mathrm{s}}{,}048$\\
aus $\beta$ & $0{,}055$\\
\hline
im Mittel & $0{,}052$.
\end{tabular}
\end{center}
»Da dieser Fehler aus den Fehlern bei zwei beobachteten Sternen zusammengesetzt ist, so wird der wahrscheinliche Fehler der Beobachtung Eines Sterns
\[
=0\overset{\mathrm{s}}{,}037.
\]
»Dies stimmt sehr nahe überein mit meinem Resultat für den wahrscheinlichen Fehler Eines Appulses, den ich \(=0\overset{\mathrm{s}}{,}095\) gefunden habe.«

Nicht uninteressant ist, was er an \textsc{Olbers} über das Fadenkreuz schreibt, nämlich am 24. Juli 1818: »Den Nebelfleck im Wassermann werde ich nächstens
\clearpage\SourceLeaf{508}\HistoricalHead{111}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 6. PERIODE, REICHENBACH-INSTRUMENTE.}
\noindent zu beobachten\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup{} versuchen. Ich fürchte nur, dass bei lichtschwachen Gegenständen meine Fäden zu \textls[120]{fein} sind. Bei derjenigen Beleuchtung, die Sterne 8. und 9. Grösse vertragen, sieht das Auge diese Fäden schon nicht ohne Anstrengung. Und doch möchte ich diese feinen Fäden ungern missen, da die Beobachtungen selbst, namentlich die bei Tage, sehr dadurch an Genauigkeit gewinnen. Finde ich, dass die Beobachtungen der Pallas z. B. nicht gut gehen wollen, so ziehe ich wohl selbst noch zwischen mein Netz neue stärkere Fäden ein, etwa nach folgender Figur:

\begin{center}
\begin{tikzpicture}[x=0.8cm,y=0.8cm,line cap=round]
\draw[line width=0.6pt] (0,0) -- (5.43,0);
\draw[line width=0.6pt] (0,-0.15) -- (5.43,-0.15);
\foreach \x in {0.45,1.55,2.67,3.82,4.95} \draw[line width=0.5pt] (\x,0.9) -- (\x,-1.0);
\foreach \x in {1.0,2.1,3.28,4.4} \draw[line width=1.2pt] (\x,0.9) -- (\x,-1.0);
\draw[line width=1pt,dash pattern=on 12pt off 4pt] (0.32,1.15) .. controls (-0.1,0.4) and (-0.1,-0.6) .. (0.3,-1.25);
\draw[line width=1pt,dash pattern=on 12pt off 4pt] (5.11,1.15) .. controls (5.53,0.4) and (5.53,-0.6) .. (5.13,-1.25);
\end{tikzpicture}
\end{center}

»Die horizontalen Fäden sind an sich schon etwas dicker und werden schon bei schwächerer Beleuchtung gut erkennbar.«

Ferner am 16. Oktober 1819, wo er ebenfalls über den \textsc{Repsold}schen Kreis spricht: »Auch habe ich, da die so äusserst feinen Fäden\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Am \textsc{Repsold}schen Kreise. --- \textsc{Brdl}.}\endgroup{} nicht gut so zu beleuchten waren, um auch kleine Sterne beobachten zu können, zuerst den Spiegel herausgenommen, ganz eben schleifen und matt versilbern lassen. Da jedoch auch dies noch nicht helfen wollte, so habe ich die Fäden herausgerissen und andere, dickere eingezogen. Die Einrichtung des \textsc{Reichenbach}schen Mittagsfernrohrs ist mir so angenehm geworden, dass ich sie hierbei \SourceUncertain{nachgeabmt}{nachgeahmt} und statt der vorigen 5 Fäden jetzt 7 mit engern Intervallen (zwischen \(10^{\mathrm{s}}\) und \(11^{\mathrm{s}}\) für den Äquator) eingezogen habe. Leider hatte ich in dieser Jahreszeit nicht viel Auswahl mehr unter Spinnenfäden, doch ist es mir zu meiner Zufriedenheit gelungen. Ich denke, dass es nun keine Schwierigkeiten haben wird, auch die kleinen Planeten mit diesem schönen Instrumente zu beobachten.« Im Briefe an \textsc{Olbers} vom 1. Mai 1820 äussert sich \textsc{Gauss} sehr eingehend über das Einziehen der Fäden, das er, wie wir im vorigen gesehen haben, selbst ausführte.

Das auf der Göttinger Sternwarte noch vorhandene \textit{Tagebuch der Beobachtungen am Reichenbachschen Mittagsfernrohr} beginnt mit dem 26. August 1819. Die vor dieser Zeit liegenden Beobachtungen sind in dem \textit{Beobachtungsbuch} Pg (31\,b), S. 14\,---\,28 eingetragen; die letzteren umfassen die Zeit vom 27. Juli bis
\clearpage\SourceLeaf{509}\HistoricalHead{112}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent 29. August\SourceUncertain{.}{\textperiodcentered}\quad Die Eintragungen vom 26. bis 29. August finden sich in beiden Büchern gleichlautend. Die unmittelbar am Instrument gemachten Aufzeichnungen dürften auch hier nicht aufzufinden sein. Die erwähnten ersten Beobachtungen betreffen etwa 30 Hauptsterne; daneben wurde die Sonne, der Mond, Jupiter, Venus, Uranus und der Komet 1819 II beobachtet. Vom 26. August bis zum 27. Dezember 1819 weist das \textit{Tagebuch} 53 Beobachtungstage auf. Sodann wurde es zur Verbesserung der Beleuchtung nach einer Notiz des \textit{Tagebuchs} abgenommen und am 31. Dezember wieder aufgestellt. Vom 1. Januar 1820 bis zum 16. Mai 1821 lassen sich 151 Beobachtungstage nachweisen. Im Sommer 1821 trat eine lange Pause ein, weil \textsc{Gauss} bereits mit der Triangulation für die Landesaufnahme beschäftigt war. Nach der Wiederaufnahme der Beobachtungen am 23. Oktober werden die Beobachtungen allmählich spärlicher. Nach dem März 1822 findet man im \textit{Tagebuch} nur noch vereinzelte Beobachtungen im November und Dezember 1822, eine einzelne Mondbeobachtung im Dezember 1823, und endlich nach langer Unterbrechung vereinzelte Beobachtungen im Februar und März 1851!

Unter dem Datum des 10. September 1827 findet sich im \textit{Tagebuch} eine Eintragung über die Messung der Fadenintervalle des Mittagsfernrohrs mit dem Heliometer. Im \textit{Handbuch} Ba (15), S. 153 sind die vom 26. August bis 25. September 1819 beobachteten Sterne unter der Überschrift »Fundamentalsterne am Mittagsfernrohr« zusammengestellt mit Angaben, die anscheinend den Stand der Uhr betreffen.

Die zwischendurch angestellten Beobachtungen des Saturn und der Vesta vom September 1819 und der Pallas und des Mars vom Januar 1820 sind veröffentlicht (Werke VI, S. 428). Dagegen scheinen die ebenfalls aus dem \textit{Tagebuch} nachzuweisenden Beobachtungen des Merkur, der Venus und der Ceres (vergl. Werke VI, S. 429) nicht reduziert worden zu sein.

Die Beobachtungszeiten fallen auch hier, wie beim \textsc{Repsold}schen Kreise in die Nachmittags- und späten Abendstunden, nur einige wenige in die Morgenstunden.

Unter dem Datum des 8. Mai 1821 verweist \textsc{Gauss} im \textit{Tagebuch} gelegentlich einer Notiz über die \textsc{Liebherr}sche Uhr auf ein »Umlegebuch«, wonach zu vermuten ist, dass er noch andere Notizbücher bei seinen Beobachtungen benutzt hat, über deren Verbleib nichts bekannt geworden ist. Auch die vier
\clearpage\SourceLeaf{510}\HistoricalHead{113}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 6. PERIODE, REICHENBACH-INSTRUMENTE.}\HistoricalFoot{XI\,2 Abh.\ 3.}{15}
\noindent nachträglich auf der Göttinger Sternwarte aufgefundenen \textit{Tagebücher} sind nicht dem \textsc{Gauss}archiv einverleibt und daher bei der Bearbeitung des Bandes XI, 1 übersehen worden.

In den Jahren 1819—1822 wurden auch auf \textsc{Gauss}' Vorschlag von ihm selbst, von \textsc{Nicolai} in Mannheim, \textsc{Soldner} in München und \textsc{Encke} in Seeberg die Rektaszensionen des Mondes und einiger Mondsterne zur Bestimmung der Längenunterschiede\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. den Aufsatz von \textsc{Nicolai}, Astron. Nachr. 1, S. 7 und 2, S. 17 (auch \textsc{Gauss}' Werke VI, S. 443).}\endgroup{} beobachtet, und auch \textsc{Bessel} und \textsc{Struve} nahmen später daran teil. Die Beobachtungen wurden durch längere Jahre fortgesetzt, jedoch beteiligte sich \textsc{Gauss} nur bis zum Juli 1820\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergl. den Brief von \textsc{Gauss} an \textsc{Bessel} vom 17. August 1820.}\endgroup{} daran.

\textsc{Bessel} schreibt aus diesem Anlass an \textsc{Gauss} am 10. Januar 1820: »Ihr Vorschlag zu gemeinschaftlichen Mondbeobachtungen ist vortrefflich in jeder Beziehung: erstens wird er uns die Bestimmung der Meridiandifferenzen liefern; zweitens wird er am deutlichsten zeigen, wie genau man die Örter beobachten kann; drittens wird er eine Verbindung zwischen die Astronomen und Sternwarten bringen, die manches, was jetzt nicht taugt und was mir, der ich gern ein recht tätiges und kräftiges Zusammenwirken erleben möchte, höchst zuwider ist, aufheben kann. Bringen \textls[120]{Sie} mehr dergleichen auf die Bahn, so wird bald eine innige Verbindung eintreten, statt des jetzigen törichten Egoismus; die Zeit wird wiederkehren, wo der Eine Freude hat an der Arbeit des Andern. — Schade, dass ich nicht an diesen Beobachtungen habe teilnehmen können; allein treffen Sie doch nochmals eine solche Verabredung und zwar für die Sommermonate, wo das Wetter sicherer ist«, worauf \textsc{Gauss} am 5. März erwidert: »Von den Sternen zur Vergleichung mit dem Monde habe ich auch an \textsc{Struve} das Verzeichnis geschickt. Da diese Beobachtungen vorerst ununterbrochen fortgesetzt werden, so kann die Verknüpfung der Teilnehmer vielleicht auch sonst weiter führen. Sie klagen in Ihrem letzten Briefe den törichten Egoismus der jetzigen Astronomen an; ich verstehe dies, sowie einiges andere in demselben, nicht ganz. Allein ich glaube, dass wenigstens die meisten deutschen Astronomen einen solchen Vorwurf nicht verdienen; wenigstens scheinen mir die, mit denen ich in Verbindung stehe, alle nichts mehr zu wünschen, als mit vereinten Bemühungen für das Beste der Wissen-
\clearpage\SourceLeaf{511}\HistoricalHead{114}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\begingroup\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent schaft zu wirken, sowie alle das Absterben der Zeitschrift\footnote{Die von \textsc{Lindenau} und \textsc{Bohnenberger} 1816 als Fortsetzung der eingegangenen »Monatlichen Korrespondenz« begründete »Zeitschrift für Astronomie« erschien nur bis 1818, in welchem Jahre v. \textsc{Zach} in Genua unter dem Titel »Correspondance astronomique« eine neue Zeitschrift begründete. — \textsc{Brdl}.}, die durch das in Genua herauskommende Journal natürlich nicht ersetzt wird, schmerzhaft fühlen. Ob auch ausländische Astronomen ebenso geneigt sein möchten, ihre Arbeiten an die der deutschen Astronomen anzuschliessen, mag ich zwar nicht bestimmen, allein viel anders als jetzt ist es doch wohl in dieser Rücksicht auch sonst nicht gewesen.«

\bigskip
\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip

Besonders schwer empfand \textsc{Gauss} den Mangel einer guten Uhr. Schon im Briefe an \textsc{Olbers} vom Mai 1819 bemerkt er (oben S. 109), dass ihm »eine zweite Uhr« fehlt, »die mit der \textsc{Shelton}schen zu vergleichen wäre«. Von der letzteren, die seit 1770 im Gebrauch war\footnote{Vergl. oben S. 52.}, sagt er noch in seinem Bericht an das Kuratorium vom 9. Februar 1815\footnote{Werke XI, 1, S. 295.}, dass sie noch gut sei, dass aber noch zwei weitere für die neue Sternwarte nötig seien, die jedoch nicht zu den dringendsten Bedürfnissen gehörten. Die beiden älteren Pendeluhren von \textsc{Kampe}\footnote{Oben S. 44.} kamen schon längst nicht mehr in Betracht.

Am 23. August 1819 schreibt er an \textsc{Olbers}: »Leider will es nur mit der \textsc{Shelton}schen Uhr gar nicht mehr gehen; gestern habe ich sie reinigen lassen, aber wenigstens die ersten 18 Stunden nachher ist sie ebenso ungleichförmig gegangen wie vorher. Ich werde es noch einige Wochen ansehen und dann versuchen, ob ein Nachschleifen der Zähne des Ankers, die, wie sich jetzt zeigte, doch bedeutend (in 48 Jahren) angegriffen sind, helfen will. Die Vortrefflichkeit des \textsc{Reichenbach}schen Passageninstruments geht grösstenteils verloren, wenn die Uhr seiner nicht würdig ist.«

Aus diesem Grunde entlieh \textsc{Gauss} zunächst von \textsc{Repsold} eine von dessen Uhren. Anfang Mai erhielt er eine \textsc{Liebherr}sche Uhr, wie aus einem Briefe an \textsc{Bessel} vom 12. Mai 1820 hervorgeht. Die betreffenden Briefstellen mögen ihres Interesses wegen hier Platz finden.
\clearpage\endgroup
\clearpage\SourceLeaf{512}\HistoricalHead{115}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 6. PERIODE, UHREN.}\HistoricalFoot{}{15*}
\textsc{Bessel} schrieb an \textsc{Gauss} am 30. April 1820: »Meine Uhr\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Die \textsc{Repsold}sche. --- \textsc{Brdl}.}\endgroup{} ist bei \textsc{Repsold} gewesen, der sie sehr gut verbessert hat. Der Anker war ausgeschliffen, weshalb \textsc{Repsold} einen neuen von orientalischen Granaten gemacht hat, welches bekanntlich sehr harte Steine sind. Auch hat er auf meine Bitte das ganze Werk in einen fest schliessenden Kasten von Messing eingeschlossen, so dass nur unten eine Öffnung ist, durch welche wohl kaum Staub in die Uhr kommen wird, da das Gehäuse fest verleimt ist und ausser seiner Tür noch einen mit Seidenzeug bezogenen Rahmen hat. Diesen Verbesserungen zufolge ging die Uhr vollkommen gut, so dass ich sie fast zwei Monate lang bis auf weniger als \(1^{\mathrm{s}}\) mit der Sternzeit zusammenstimmen sah; mit dem April aber fing sie an vorzueilen, so dass sie endlich fast eine halbe Sekunde täglich gewann. Der Grund zeigte sich bald in einer \textls[120]{sehr hörbaren} Reibung am Anker, die mich endlich zwang, die Uhr abzunehmen. Durch eine Lupe betrachtet scheint der eine der Steine schon wieder ein wenig angegriffen zu sein; ich weiss dieses ewige Schleifen und Reiben garnicht zu erklären, habe aber noch ein Mittel versucht, was vielleicht dem Übel abhilft. Es rührt nämlich offenbar von einem Mangel an Öl her, und doch fand ich, als ich die Uhr abnahm, das \textsc{Repsold} etwas an den Anker gebracht hatte; ich glaube nun, dass man nur suchen muss, das Öl am Anker zu \textls[120]{erhalten}, und dass dieses geschehen wird, wenn man nur \textls[120]{äusserst} wenig davon nimmt und dieses so anbringt, dass es den Zahn nicht verlassen kann; --- demzufolge habe ich alles alte Öl weggenommen und statt dessen ein sehr kleines Tröpfchen auf die Mitte der Zähne des Ankers gebracht, so dass es sich weder unter die Fassung der Steine noch seitwärts ziehen kann. Wenn das Steigrad es nicht nach und nach verteilt, so muss dieses Mittel helfen. Sie würden mir einen grossen Dienst erweisen, wenn Sie mir eine sichere Abhilfe dieses Übels vorschlagen könnten; ich riskiere dabei die Uhr, die doch eine der schönsten ist, welche ich kenne, und die, wenn ihr guter Gang dauerhaft gemacht werden könnte, gar nichts zu wünschen übrig lassen würde. Jetzt, nachdem diese Uhr ohne am Pendel zu ändern, wieder aufgestellt ist, folgt sie genau der Sternzeit, so wie nach ihrer Regulierung im Winter.«

\textsc{Gauss} antwortete darauf am 12. Mai 1820: »Was Ihre Uhr betrifft, so scheint
\clearpage\SourceLeaf{513}\HistoricalHead{116}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent es mir doch fast, als ob Sie jetzt etwas zu viel von ihr verlangen. Wenn meine Uhr künftig keine grösseren Anomalien zeigt, als dass sie, nachdem sie 2 Monat in einer Sekunde geblieben, ihren täglichen Gang allmählich \(\frac{1}{2}\) Sekunde ändert, so werde ich sehr zufrieden sein. Die \textsc{Repsold}sche Uhr, die ich bisher (als Notbehelf, da die \textsc{Shelton}sche jetzt zu feinen Beobachtungen ganz unbrauchbar ist) gebraucht habe, zeigt weit grössere Unregelmässigkeiten, ebenso wie früher ja auch die Ihrige. An jener mag das vorläufige hölzerne Pendel die Hauptursache sein, das ich, wenn die Uhr hier bleibt (\textsc{Repsold} hatte sie mir vorläufig nur aus Gefälligkeit geliehen), mit einem Kompensationspendel vertauschen lassen werde. Seit zehn Tagen habe ich nun auch die neue \textsc{Liebherr}sche Uhr aufgestellt, das Wetter ist aber, seitdem ihr Gang unter eine Sekunde abgeglichen ist, ungünstig gewesen, so dass nicht viele Beobachtungen gemacht werden konnten. Die wenigen, die ich gemacht habe, deuten freilich auf einige Unregelmässigkeiten hin, allein ich kann hieraus noch gar nichts schliessen, zumal da diese Uhr noch kein besonderes Gehäuse hat. Für jetzt ist nur ein anderes vorgeschoben, wo ich oft genötigt gewesen bin, um den Schlag bei Tage unter Geräusch zu hören, die obere Tür zu öffnen, so dass häufiger Temperaturwechsel und vielleicht anderweitige Störung mitwirkt. Doch geht sie auch so, wie es scheint, beträchtlich gleichförmiger wie die \textsc{Repsold}sche in ihrem bisherigen Zustande.

»Die \textsc{Shelton}sche zeigte, als ich auf sie beschränkt war, gewisse Unregelmässigkeiten, die ich mir nicht ganz erklären kann, sie teilte nämlich den Tag ungleich; der Stand der Uhr gegen Sternzeit war während aller Beobachtungen eines Tages oft bis auf \(0\overset{\mathrm{s}}{,}1\) bis \(0\overset{\mathrm{s}}{,}2\) konstant und nach den Beobachtungen des andern Morgens hatte sie dann während der Nacht \(1^{\mathrm{s}}\), auch wohl \(2^{\mathrm{s}}\) verloren; wäre es immer \(2^{\mathrm{s}}\) (oder eine gerade Zahl) gewesen, so dächte ich, sie hätte einmal (oder einigemale) nicht ausgelöst, allein wie gesagt, zuweilen nur \(1^{\mathrm{s}}\), übrigens nie Gewinn. Dieser Fehler, möge die Ursache sein, welche sie wolle, und der auch blieb, nachdem die Uhr gereinigt war, machte sie ganz unbrauchbar; übrigens zeigten sich bei der Reinigung die Zähne des Ankers beträchtlich angegriffen, was wohl, nachdem sie 50 Jahre ununterbrochen gegangen, nicht zu verwundern ist. Ich werde diese Zähne jetzt abschleifen und neu polieren lassen.«
\clearpage\SourceLeaf{514}\HistoricalHead{117}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 6. PERIODE, UHREN.}
Auch folgende Stellen aus dem Briefwechsel mit \textsc{Bessel} mögen angeführt werden:

\textsc{Bessel} an \textsc{Gauss} am 1. Juni 1820: »Meine Uhr geht fortwährend vortrefflich und ich zweifle nicht, dass es auch so lange so bleiben wird, bis wieder eine hörbare Reibung sich einstellt. Hier haben Sie das Register seit der letzten Versorgung des Ankers mit Öl:

\begin{center}
\begin{tabular}{@{}r@{\ }r@{\quad}r@{\ \ }r|l@{\qquad\qquad\qquad}r@{\ }r@{\quad}r@{\ \ }r|l@{}}
April & 25. & $18^{\mathrm{h}}$ & $32^{\mathrm{m}}$ & $\;-4\overset{\mathrm{s}}{,}07$ & Mai & 11. & $14^{\mathrm{h}}$ & $55^{\mathrm{m}}$ & $\;-4\overset{\mathrm{s}}{,}30$ \\
 & 26. & 10 & 49 & $\;-4{,}04$ & & 12. & 5 & 9 & $\;-4{,}31$ \\
 & 28. & 10 & 4 & $\;-3{,}96$ & & 13. & 8 & 24 & $\;-4{,}30$ \\
 & 29. & 9 & 34 & $\;-3{,}92$ & & 14. & 9 & 24 & $\;-4{,}14$ \\
 & 30. & 6 & 59 & $\;-3{,}88$ & & 15. & 14 & 48 & $\;-4{,}21$ \\
Mai & 2. & 7 & 16 & $\;-3{,}64$ & & 16. & 4 & 5 & $\;-4{,}28$ \\
 & 3. & 13 & 15 & $\;-3{,}72$ & & 17. & 6 & 39 & $\;-4{,}52$ \\
 & 4. & 12 & 2 & $\;-4{,}10$ & & 18. & 10 & 9 & $\;-4{,}76$ \\
 & 8. & 14 & 47 & $\;-4{,}37$ & & 19. & 11 & 7 & $\;-5{,}04$ \\
 & 9. & 9 & 47 & $\;-4{,}55$ & \multicolumn{5}{l}{} \\
\end{tabular}
\end{center}

»Da die genaue Regulierung des Ganges in die kalte Jahreszeit (Februar) fiel und dieser sich damals eine lange Zeit hindurch bewährte, so ist die Gleichheit dieses Ganges bei der grossen Hitze im Mai eine sehr auffallende Bestätigung der Richtigkeit der Kompensation. --- Lassen Sie daher \textsc{Repsolds} Uhr nicht wieder aus Ihren Händen! denn es lässt sich von \textsc{Repsold} voraussetzen, dass er alles Folgende noch vollkommener macht als das Vorangegangene. --- Interessant war es mir, den Fehler Ihres alten \textsc{Shelton} kennen zu lernen; der Satz, den ich hundertmal aufgestellt und befolgt habe, wird immer mehr bestätigt: eine Grundbestimmung taugt nur dann, wenn sie aus wenigstens ein Jahr umfassenden Beobachtungen hergeleitet ist; Nacht und Tag und Sommer und Winter bringen oft etwas hervor, woran wir nicht denken, auch vieles, was wir gar nicht erkennen«.

\textsc{Gauss} an \textsc{Bessel} am 11. März 1821: »Leider hat der Astronom nur immer seine Not mit den Uhren. Meine \textsc{Liebherr}sche Uhr ist die erste Zeit vortrefflich gegangen, aber jetzt eilt sie auf eine mir unerklärliche Art gewaltig vor, wohl schon fünf oder sechs Mal hatte ihr täglicher Gang über 2 Sekunden gewonnen; wenn das Pendel etwas herunter geschraubt war, ging sie
\clearpage\SourceLeaf{515}\HistoricalHead{118}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent anfangs langsamer, accelerierte aber bald wieder stufenweise immer mehr. Jetzt will ich sie nun einmal gehen lassen, zu sehen, wie weit sie es treibt. Die Temperatur im Kasten ist übrigens in der ganzen Zeit keinen bedeutenden Änderungen ausgesetzt gewesen, auch ist die Grösse der Schwingungen nur kaum merklich kleiner geworden. Leider ist mein Mechanikus \textsc{Rumpf} bereits seit vier Monaten abwesend; sobald er zurückkommt, will ich sehen, ob Reinigung etc. hilft.«

Ebenso schreibt \textsc{Gauss} an \textsc{Olbers} im April 1821: »Sehr in Not bin ich auf meiner Sternwarte mit den \textls[120]{Uhren}. Ich habe eigentlich keine einzige, die was wert ist. Die neue \textsc{Liebherr}sche ging ein halbes Jahr vortrefflich, aber seitdem immer schlechter und ist jetzt ganz unbrauchbar. Sie geht immer geschwinder, so dass ihr täglicher Gang während des März \(15^{\mathrm{s}}\) zunahm; nachher hat \textsc{Rumpf} sie etwas gereinigt und eine kleine Abänderung gemacht, worauf sie eine kurze Zeit wieder besser ging, allein bald fing sie das alte Spiel wieder an, und jetzt geht sie wieder täglich \(14^{\mathrm{s}}\) vor. Den Grund kann ich nicht erraten, die Schwingungen sind nur wenig kleiner geworden. Wie ich höre, ist es mit \textsc{Soldners} Uhr nicht besser gegangen, und er hat das neue Echappement, wovon man sich anfangs so viel versprach, weggeworfen und einen gewöhnlichen Anker machen lassen. Wie es nachher damit gegangen, weiss ich nicht, aber es ist wahrscheinlich, dass sie auf alle Fälle nicht exquisit gehen wird, da die Arbeit nur mittelmässig ist und nur das an sich sinnreiche aber künstliche Echappement die mittelmässige Arbeit unschädlich machen sollte. Die 50jährige \textsc{Shelton}sche Uhr ist seit 2 Jahren auch herzlich schlecht. Es wird am Ende wohl kein Rat sein, als eine Uhr aus England kommen zu lassen. Da Sie viel mit \textsc{Young} korrespondieren, so hätten Sie vielleicht die Güte, einmal bei ihm anzufragen, welcher Künstler jetzt am besten arbeitet, welches etwa der Preis ist, und wie lange man etwa nach der Bestellung warten muss?«

Auch noch im Februar 1826 beklagt sich \textsc{Gauss} im Briefe an \textsc{Olbers} vom 19. Februar: »Die unbeschreibliche Schlechtigkeit meiner Uhren verleidet mir hier jetzt alles Observieren; allein ich habe Nachricht, dass ein Regulator von \textsc{Hardy}, welchen S. K. H. der Herzog von \textsc{Sussex} der Sternwarte zum Geschenk machen will, nächstens abgesandt werden soll. Mit dem grössten
\clearpage\SourceLeaf{516}\HistoricalHead{119}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 6. PERIODE, REICHENBACH-KREIS.}
\noindent Widerwillen wende ich sonst meine Zeit auf Arbeiten, aus denen bei aller angewandten Mühe doch nichts Rechtliches herauskommen kann.«

Über die \textsc{Hardy}sche Pendeluhr, die er bald darauf erhielt, berichtet er in den Göttingischen Gelehrten Anzeigen vom Juni 1826 (Werke VI, S. 453).

\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip

Am 10. oder 11. August 1819 traf der \textsc{Reichenbach}sche Meridiankreis in Göttingen ein, an demselben Tage, an dem \textsc{Olbers} nach einem \(4\frac{1}{2}\)tägigen Besuch bei \textsc{Gauss} eben abgereist war\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Gauss} an \textsc{Olbers} 23. August 1819, an \textsc{Bessel} 9. Dezember 1819.}\endgroup. Eine Bemerkung über Ankunft des Kreises findet sich in \textsc{Gauss}' Aufzeichnungen über seine Beobachtungen mit dem Passageninstrument im Heft Pg (31\,b), S. 19. Die Aufstellung verzögerte sich indessen bis gegen Anfang Oktober. Aus der Zeit vom 3. Oktober bis zum 27. Dezember weist das genannte Heft, S. 33---42, Notizen über die vorbereitenden Untersuchungen, Nivellement der Achse, Bestimmung der Fadendistanzen und der Ungleichheit der Zapfen, Berichtigung des Azimuts und des Zenitpunktes auf. \textsc{Gauss} schreibt am 9. Dezember 1819 an \textsc{Bessel}\,: »Jetzt ist nun zwar der Kreis seit einigen Wochen aufgestellt, allein das Wetter war so ungünstig, dass ich nur erst wenige Beobachtungen habe machen und auch an die Berichtigungen noch nicht die letzte Hand legen können. Bei solchen Gelegenheiten, wie diese, fällt mir, wenn das Wetter so ungünstig ist, der Mangel eines Meridianzeichens sehr schmerzhaft, welches ich bei anhaltendem günstigen Wetter wenig oder garnicht vermisse, da alle meine Pfeiler in Rücksicht der Azimutalstellung eine fast absolute Unveränderlichkeit zeigen. Ich bin noch immer unschlüssig, was ich in dieser Beziehung tue, und der alte \textsc{Schröter} hätte in dieser Rücksicht den Platz der Sternwarte nicht leicht schlechter wählen können. Die Mittagslinie geht gegen Norden und Süden durch Gärten, die mit Bäumen dicht verwachsen sind. Im Süden ist zwar nur ein Garten, der \textsc{Hardings} Schwiegervater angehört, welcher Umstand aber eher nachteilig ist, da dieser weder gern die Bäume missen noch Geldentschädigung annehmen will. Bei einem ganz fremden würde das Dutzend Bäume gegen etwa hundert Taler Entschädigung längst haben weggeschafft sein können. Inzwischen ist auch die Frage, ob viel gewonnen wird. Der
\clearpage\SourceLeaf{517}\HistoricalHead{120}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Horizont wird da durch einen Berg mit dichter (Privat-)Waldung begrenzt; ein Meridianzeichen würde sich daher nicht gegen den Himmel projizieren, und da ohnehin in dieser hügligen Gegend, wo gewöhnlich die Luft in den Gründen voller Dünste ist, nach Süden das Sehen fast immer schlechter geht, so würden oft Wochen, wo nicht Monate hingehen, wo das Zeichen auch nicht ein Mal gebraucht werden könnte. Nach Norden würde ich, wenn eine Allee durchgehauen würde, ein sehr schönes Terrain finden, wo in der Entfernung von einer Stunde ein Zeichen auf einem nackten Hügel sich gegen den Himmel projizierte. Aber nach dem Massstabe im Süden, wo ein Garten in die Quere geschnitten gegen hundert Taler Kosten machen wird, würde die Entschädigung der Garteneigentümer im Norden gewiss wenigstens einige tausend Taler betragen, und dann die Unterhandlung mit so vielen einzelnen, zumal da bei der milden Verfahrungsart unseres Gouvernements durchaus alles im Wege der Güte geschehen müsste. Bei dieser Lage der Dinge habe ich für die \textsc{Reichenbach}schen Instrumente noch eine andere Idee, womit ich nächstens Versuche machen und Ihnen künftig den Erfolg anzeigen will.

»Es wird mich sehr freuen, wenn Sie mir in Zukunft Ihre Erfahrungen den Meridiankreis betreffend unumwunden mitteilen wollen, so wie ich Ihnen mit Vergnügen die meinigen anzeigen werde. Bisher sind ihrer noch zu wenig, als dass viel daraus geschlossen werden könnte, und der Abänderungen wegen, von denen \textsc{Reichenbach} Sie auch unterrichtet haben wird, muss ich nun von neuem den Gebrauch des Instruments auf einige Zeit entbehren. Inzwischen kann ich doch nicht unterlassen, mich noch etwas mit Ihnen darüber zu unterhalten.

»Das Fernrohr ist sehr schön und scheint dem des Mittagsfernrohrs nur wenig nachzustehen. Nur gefällt mir nicht die Einrichtung, die Gesichtslinie zu korrigieren. Die Berichtigung \textls[120]{in der Ebene}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Indexfehler des Zenitpunktes, von \textsc{Gauss} sonst als Kollimationsfehler bezeichnet. --- \textsc{Brdl.}}\endgroup{} des Meridians hätten wir \textsc{Reichenbach} gern geschenkt, ich werde sie nie brauchen; hätte \textsc{Reichenbach} sie weggelassen, so wäre die andere Berichtigung \textls[120]{senkrecht} zur Ebene\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Korrektion im Azimut. --- \textsc{Brdl.}}\endgroup{} des Meridians einfacher und für sich bestehender geworden. Freilich, wenigstens nach meiner Beobachtungsart, ist dies hauptsächlich nur für das erste Mal; weder am \textsc{Repsold}schen Kreise noch am Mittagsfernrohr habe ich diese
\clearpage\SourceLeaf{518}\HistoricalHead{121}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 6. PERIODE, REICHENBACH-KREIS.}\HistoricalFoot{XI 2 Abh. 3.}{16}
\noindent Schrauben seit der ersten Berichtigung wieder angerührt, da ich ihre Veränderung, die ohnehin höchst unbedeutend ist, lieber in Rechnung bringe. Schmerzlich empfinde ich den grossen Unterschied des Ablesens der Verniers\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnote[1]{Vergl. oben S. 91. Im Jahre 1889 wurden die Nonien am \textsc{Reichenbach}schen Kreise durch Ablesemikroskope ersetzt. Vergl. Fussnote 3). --- \textsc{Brdl}.}\endgroup{} und der Mikroskope. Jene geben (falls nicht längere Erfahrung mich künftig anders urteilen lässt) bei grösserer Anstrengung und grösserem Zeitaufwand doch viel geringere Genauigkeit. Freilich wäre bei einem Meridiankreise von dieser Einrichtung, den man doch nicht alle Tage umlegen kann, die Anwendung der Mikroskope bedenklicher gewesen, weil man auf ihre unveränderte Relation zur Alhidade während einiger Wochen hätte müssen rechnen können. Doch dächte ich, könnten die Mikroskope mehr vergrössern. Am Ende gilt dies doch auch von der Libelle, und vielleicht wäre bei diesem Kreise das Lot vorzuziehen gewesen.«

\textsc{Bessel} hatte nach Erbauung der Königsberger Sternwarte zunächst mit einem 25zölligen \textsc{Cary}schen Transit Circle beobachtet; im Oktober 1819 erhielt er fast zur gleichen Zeit wie \textsc{Gauss} einen \textsc{Reichenbach}schen Meridiankreis; er schreibt am 5. März 1820 an \textsc{Gauss}, dass dieses Instrument sich nun in beobachtungsfähigem Zustande befinde\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnote[2]{1842 erhielt \textsc{Bessel} einen Kreis von \textsc{Repsold}.}\endgroup.

Beide beginnen nun ihre Erfahrungen, wie auch bei früheren Gelegenheiten, in einem lebhaften Briefwechsel auszutauschen, aus dem das Wesentlichste Werke XI, 1, S. 317---342 abgedruckt ist.

Einen ausführlichen Bericht über den Göttinger Kreis\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnote[3]{Vergl. auch \textsc{Repsold}, \textit{Geschichte der astronomischen Messwerkzeuge}, S. 104. Über die in den Jahren 1887---1889 angebrachten Änderungen am \textsc{Reichenbach}schen Kreise vergl. E. \textsc{Grossmann}, \textit{Beobachtungen des Mondkraters Mösting}, Astron. Nachr., Bd. 137, S. 113 f.}\endgroup{} gibt \textsc{Gauss} in den Göttingischen Gelehrten Anzeigen vom Juni 1820 (Werke VI, S. 429). \textsc{Bessel} beschreibt den seinigen in den \textit{Königsberger Beobachtungen}, 6. Abteilung, S. III (\textsc{Bessels} Werke II, S. 34), in denen auch seine Beobachtungsergebnisse niedergelegt sind.

Das auf der Göttinger Sternwarte nachträglich aufgefundene \textit{Tagebuch der Beobachtungen am Reichenbachschen Meridiankreise} enthält zunächst die sauber eingetragenen Protokolle einer Beobachtungsreihe vom 8. Dezember 1819 bis 4. Januar 1820 und dann die folgende Notiz: »Da die anfängliche Hemmung
\clearpage\SourceLeaf{519}\HistoricalHead{122}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent sowohl des Kreises als der Alhidade zu mehrern Bedenklichkeiten Veranlassung gab, so wurde nötig gefunden, eine abgeänderte Hemmung vorzurichten. Zu diesem Behuf hatte Herr \textsc{von Reichenbach} die beiden Stellschrauben nötig, die ich daher nebst den sonst noch nötigen Abmessungen unter dem 31. Dezember 1819 nach München abschickte. Von Anfang an war auch der eine Horizontalfaden nicht ganz straff gewesen, und die Schlaffheit nahm immer mehr zu. Ich nahm daher, um neue Fäden einzuziehen, am 2. Februar das Netz heraus. Ich wünschte diese Gelegenheit zu benutzen, um auch die Zahl der vertikalen Fäden zu vergrössern; allein durch die Berührung des Wachses, womit die alten Fäden befestigt waren, wurden auch diese zum Teil schlaff, und ich war daher genötigt, das ganze Netz zu erneuern.

»Das neue Netz, aus sieben vertikalen und zwei horizontalen Fäden bestehend, war am 9. Februar vollendet; die horizontalen sind beträchtlich näher bei einander, als zuvor.

»Die neuen Hemmungsarme kamen am 14. Februar an und wurden am 17. Februar durch Herrn \textsc{Rumpf} angelegt. Am 18. wurde in das Gegengewicht der Alhidade Blei nachgegossen und das Instrument aufgestellt. Einige andere von \textsc{Reichenbach} vergessene und hier erst vorzurichtende Kleinigkeiten verzögerten die Gebrauchsfertigkeit bis zum 21.«

Es folgt sodann im \textit{Tagebuch} eine Beobachtungsreihe vom 21. Februar bis zum 9. September 1820. Sie betrifft, ausser der Bestimmung der Polhöhe, die Deklinationen von 34 Zirkumpolarsternen, die in beiden Kulminationen beobachtet wurden, und von 35 südlicheren Fundamentalsternen. Die Rektaszensionen der letztgenannten hatte \textsc{Gauss} fast alle im Vorjahre am Passageninstrument bestimmt (vgl. oben S. 112); ein Teil der Zirkumpolarsterne war von ihm am \textsc{Repsold}schen Meridiankreise beobachtet (vgl. oben S. 105).

Daneben beobachtete er gleichzeitig, wie auch \textsc{Bessel} im August 1820, 20 Zenitsterne, die \textsc{Schümacher} im Vorjahre in Lauenburg zur Bestimmung der Polhöhe im Anschluss an die dänische Gradmessung beobachtet hatte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Briefe von \textsc{Gauss} an \textsc{Bessel} vom 17. August und 7. Dezember 1820, von \textsc{Bessel} an \textsc{Gauss} vom 11. September und 20. November 1820.}\endgroup. In einem Brief an \textsc{Bode} vom 3. September 1820 (abgedruckt im \textit{Berliner Astron. Jahrbuch} für 1823, Werke VI, S. 433) gibt \textsc{Gauss} an, dass die Zahl seiner Beobachtungen seit dem 21. Februar rund 1200 beträgt.
\clearpage\SourceLeaf{520}\HistoricalHead{123}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 6. PERIODE, REICHENBACH-KREIS.}\HistoricalFoot{}{16*}
Über die Beobachtungen der Zirkumpolarsterne bis zum 19. März 1820 berichtet \textsc{Gauss} in den Göttingischen Gelehrten Anzeigen vom Juni 1820 (Werke VI, S. 431), jedoch ohne Angabe der Deklinationen; die Deklinationen der \textsc{Schumacher}schen Sterne, der Sonne und des Mars aus dieser Zeit findet man im Berliner Astronomischen Jahrbuch für 1823 (Werke VI, S. 432 und 434). Sonst hat er hiervon nichts veröffentlicht. Seine Ergebnisse konnten jedoch zum grössten Teil aus dem Nachlass und aus dem Briefwechsel mit \textsc{Bessel} entnommen und für Band XI, 1 bearbeitet werden. Es sind nämlich im Buche Pe (27) unter dem Titel \textit{Resultate der Beobachtungen am Reichenbachschen Kreise für die einzelnen Sterne} die Ergebnisse für die Deklinationen der Fundamentalsterne (Werke XI, 1, S. 346---347) und von Zirkumpolarsternen (Werke XI, 1, S. 343---345), im Buche Pf (28) unter dem Titel \textit{Resultate aus den Beobachtungen am Reichenbachschen Meridiankreise und am Mittagsfernrohr} die \textit{Scheinbaren Zenitdistanzen des Äquators aus beobachteten Zirkumpolarsternen} erhalten. Daneben finden sich an den genannten Stellen und im Heft Pg (31\,b) Notizen über Nivellement, Teilungsfehler und anderes.

Das Umlegen des Meridiankreises geschah während dieser Beobachtungsreihe sechsmal und \textsc{Gauss} teilte diese hiernach in sieben Perioden ein, nämlich\textsuperscript{1}):\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{1) Vergl. auch die Briefe an \textsc{Bessel} vom 12. Mai 1820 (Werke XI, 1, S. 320) und vom 7. Dezember 1820 (ebendort S. 329).}\endgroup
\begin{center}
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{\quad}l@{\quad}r@{\quad}c@{\quad}l@{\quad}r@{}}
I. & Periode & 1820 & Februar & 21 & bis & März & 19,\\
II. & » & & März & 20 & » & April & 12,\\
III. & » & & April & 12 & » & Mai & 27,\\
IV. & » & & Mai & 27 & » & Juli & 18,\\
V. & » & & Juli & 18 & » & August & 10,\\
VI. & » & & August & 11 & » & August & 18,\\
VII. & » & & August & 19 & » & September & 9.
\end{tabular}
\end{center}

Von seinen Beobachtungen nach dem September 1820, von denen weiter unten die Rede sein wird, hat \textsc{Gauss} nur wenige reduziert. Er sagt schon in dem Briefe an \textsc{Bessel} vom 7. Dezember 1820, dass er längere Zeit nicht zur Reduktion der Beobachtungen aus den drei letzten hierunter erwähnten Perioden kommen konnte; vergl. die Bemerkungen Werke XI, 1, S. 357.
\clearpage\SourceLeaf{521}\HistoricalHead{124}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\textsc{Gauss} und \textsc{Bessel} tauschten zunächst ihre Ergebnisse für die Deklinationen einiger von den 36 Sternen des 1805 erschienenen Kataloges von \textsc{Maskelyne} aus, vergl. den Brief von \textsc{Gauss} an \textsc{Bessel} vom 1. Juni 1820 (Werke XI, 1, S. 323). Im weiteren Briefwechsel stellte sich heraus, dass die Bestimmungen beider bis auf einige Zehntelsekunden übereinstimmten, vergl. den Brief von \textsc{Gauss} an \textsc{Bessel} vom 11. März 1821 (Werke XI, 1, S. 332), in dem jener die Deklinationen von 35 Fundamentalsternen gibt. Auch die von beiden angestellten Beobachtungen der Zenitsterne, die \textsc{Schumacher} in Lauenburg beobachtet hatte, wurden nach einigen Schwierigkeiten zur Übereinstimmung gebracht und \textsc{Gauss} schreibt hierüber an \textsc{Bessel} am 7. Dezember 1820: »Über die Unterschiede unserer Deklinationen wage ich noch kein Urteil zu äussern, wir müssen erst viel mehr Erfahrungen vergleichen. Wie glücklich würde man sich vor wenigen Jahren schon bei einer solchen Übereinstimmung gehalten haben, zumal bei einem Instrument von so kleinen Dimensionen, was nicht repetiert und wo die Ablesung im Grunde noch der schwache Teil ist.«

Indessen erwies sich späterhin diese Übereinstimmung als illusorisch. Als \textsc{Bessel} im Jahre 1822 in der 7. Abteilung der \textit{Königsberger Beobachtungen} seine Sternörter veröffentlichte\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Auch \textit{Berliner Astron. Jahrbuch} für 1825 (\textsc{Bessels} Werke II, S. 248).}\endgroup), setzte er diese auf Grund einer Neureduktion merklich südlicher an als in seinen früheren brieflichen Mitteilungen an \textsc{Gauss} und glaubte nun aus den ihm früher von \textsc{Gauss} mitgeteilten Göttinger Beobachtungen auf eine Verminderung der Göttinger Polhöhe, die \textsc{Gauss} zu \(48\overset{\prime\prime}{,}7\) annahm\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{Brief von \textsc{Gauss} an \textsc{Bessel} vom 17. August 1820 (Werke XI, 1, S. 328).}\endgroup), um \(1\tfrac{1}{2}''\) schliessen zu müssen. \textsc{Gauss} entging dies zunächst, da er in der folgenden Zeit mit der Vorbereitung zur Hannoverschen Gradmessung beschäftigt und der Briefwechsel mit \textsc{Bessel} spärlicher geworden war, und weil er sich auch bei der früher gefundenen Übereinstimmung mit \textsc{Bessel} beruhigt hatte. Allerdings war er noch nicht dazu gekommen, die Biegung seines Instruments gründlich zu untersuchen; er beabsichtigte dies nachzuholen.

Als er endlich von \textsc{Olbers} im Januar 1824 (Werke XI, 1, S. 333) darauf aufmerksam gemacht wurde, dass \textsc{Bessel} meinte, \textsc{Gauss} habe die Göttinger Polhöhe um \(1\tfrac{1}{2}''\) zu gross angenommen, stellt er fest, dass \textsc{Bessels} neue Deklinationen von den seinigen im genannten Sinne abweichen. Er untersucht infolgedessen die Biegung seines Instruments durch Vergleichung seiner Dekli-
\clearpage\SourceLeaf{522}\HistoricalHead{125}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 6. PERIODE, REICHENBACH-KREIS.}
\noindent nationen mit den neuen \textsc{Bessel}schen (Werke XI, 1, S.~338 und 348). Unter Anwendung der hieraus folgenden Biegung erzielt er wieder Übereinstimmung; sein Wert der Polhöhe bestätigt sich und erhält nur eine Verminderung von wenigen Zehntelsekunden\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Brief an \textsc{Bessel} vom 14. März 1824 (Werke XI, 1, S.~338).}\endgroup{} und damit übrigens eine fast vollkommene Übereinstimmung mit neueren Bestimmungen.

Die Schwierigkeiten, die sich für \textsc{Gauss} wie für \textsc{Bessel} bei der Berücksichtigung der Refraktion und der Biegung der Instrumente boten, führten zu manchen Zweifeln bei den Reduktionen. Die Unsicherheit der ersteren wurde durch \textsc{Bessels} neue Refraktionstafeln\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{In den \textit{Fundamenta Astronomiae} (vergl. oben S.~59); von \textsc{Gauss} in etwas bequemere Form gebracht (H. C. \textsc{Schumacher}, \textit{Sammlung von Hülfstafeln} 1822) und von \textsc{Bessel} verbessert im \textit{Berliner Astron. Jahrbuch} für 1826 (vergl. den Brief von \textsc{Bessel} an \textsc{Gauss} vom 7. November 1822).}\endgroup{} fast gänzlich behoben. Um den Einfluss der Biegung zu bestimmen, war \textsc{Bessel} auf den Gedanken gekommen, ausser dem direkten Sternbilde das von einem künstlichen Horizont reflektierte Bild zu beobachten, (vergl. Brief an \textsc{Gauss} vom 20. März und Briefe an \textsc{Olbers} vom 11. Mai und vom 3. August 1820, Werke XI, 1, S.~318f.) und \textsc{Gauss} hatte fast gleichzeitig ebenfalls das Bild des Polarsterns im Wasserhorizont beobachtet (vergl. Brief an \textsc{Bessel} vom 12. Mai 1820, Werke XI, 1, S.~323 und VI, S.~432). Indessen sagt \textsc{Gauss} schon im Briefe an \textsc{Olbers} vom Mai 1819 (vergl. oben S.~103), dass »jedes Instrument seinem Bau nach, sowie wegen der Biegungen der Teile Fehler der gemessenen Zenitdistanzen von der Form \(\SourceUncertain{\alpha}{a}\sin z+\beta\cos z\) haben wird«, und dass er »durchaus kein Mittel« sieht, um den Koeffizienten \(\SourceUncertain{\alpha}{a}\) »zu erforschen, als durch den Quecksilberhorizont«\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Das \textit{Tagebuch} des \textsc{Repsold}schen Kreises weist zuerst am 28. Januar 1819 eine Beobachtung des Polarsterns im Quecksilberhorizont auf.}\endgroup{} (auch Werke VI, S.~427). Den Vorschlag, der Unsicherheit in der Bestimmung des Zenitpunktes durch Beobachtung des reflektierten Bildes zu entgehen, hatte \textsc{Bessel} schon 1809 im Berliner Astronomischen Jahrbuch für 1812 gemacht\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{\textsc{Bessels} Werke II, S.~3 und 4.}\endgroup).

\textsc{Gauss}' Beobachtungen des direkten und des reflektierten Bildes des Polarsterns zur Bestimmung der Polhöhe mit Berücksichtigung der Biegung aus den Jahren 1820 und 1824 sind in der Abhandlung \textit{Bestimmung des Breitenunterschiedes zwischen den Sternwarten Altona und Göttingen} (Werke IX, S.~40
\clearpage\SourceLeaf{523}\HistoricalHead{126}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent bis 47) niedergelegt; sie führten schliesslich zu dem Wert \(51^0\,31'\,47\overset{\prime\prime}{,}85\) für die Göttinger Polhöhe (Platz des \textsc{Reichenbach}schen Meridiankreises).

Während der im vorigen besprochenen ersten Beobachtungsreihe mit dem \textsc{Reichenbach}schen Meridiankreis vom Februar bis September 1820 begannen die ersten Vorbereitungen für die Hannoversche Gradmessung; im Mai 1820 bewilligte der König die Mittel zur Fortsetzung der dänischen Gradmessung durch das Königreich Hannover und, nachdem die Nachricht von dieser Bewilligung schon allgemein bekannt war, forderte ein Ministerialerlass vom 30. Juni 1820 \textsc{Gauss} auf, »über die Art und Weise und über die Zeit, zu welcher diese Arbeit unternommen werden kann, wie über die etwa erforderlichen Kosten und sonst zu treffenden Vorkehrungen« Bericht\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. den Aufsatz von \textsc{Galle}, Abhandlung 1 dieses Bandes.}\endgroup{} zu erstatten; vergl. Brief an \textsc{Olbers} vom 8. Juli 1820.

Am 28. Juni 1820 schreibt \textsc{Gauss} an \textsc{Bessel}: »Überhaupt, so sehr ich die Astronomie liebe, fühle ich doch das beschwerliche des Lebens eines praktischen Astronomen ohne Hilfe oft nur zu sehr, am peinlichsten aber darin, dass ich darüber fast gar nicht zu irgend einer zusammenhängenden grössern theoretischen Arbeit kommen kann. Meine Abhandlung über die Anwendung der Wahrscheinlichkeitsrechnung auf die Naturwissenschaften, die eine neue Begründung der Methode der kleinsten Quadrate und sehr viel anderes neues enthalten wird, liegt schon seit länger als Jahresfrist halbvollendet. Ich weiss daher kaum, ob ich mich darüber zu freuen habe, dass der König die Fortsetzung der dänischen Gradmessung durch das Königreich Hannover genehmigt hat, in Rücksicht auf welche übrigens über das Wann und Wie der Ausführung bis jetzt noch nichts bestimmtes verfügt ist.« Auch im Briefe an \textsc{Olbers} vom 13. Februar 1821 klagt er über die Zersplitterung seiner Zeit; er schreibt: »Bis Ende Januar war hier fast ununterbrochen bedeckter Himmel, so dass in meinem \textit{Tagebuche} eine grosse Lücke ist. Aber auch nachher habe ich mich nur auf die Kometenbeobachtungen und die Durchgänge von ein paar Sternen beschränkt, indem ich die zufällige Unterbrechung einer meiner Vorlesungen benutzt habe, wieder eine theoretische Arbeit vorzunehmen, die ich schon 1818 angefangen, aber bei meiner zerstückelten Zeit und so mannigfaltigen zum Teil widerwärtigen und nicht immer die zu \textls[120]{solchen} Arbeiten
\clearpage\SourceLeaf{524}\HistoricalHead{127}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 6. PERIODE, REICHENBACH-KREIS.}
\noindent nötige freie Heiterkeit des Geistes lassenden Beschäftigungen oft auf lange Zeit wieder weggelegt hatte. Es ist die neue Begründung der sogenannten Methode der kleinsten Quadrate oder vielmehr eine ziemlich ausgedehnte allgemeinere Untersuchung, wovon diese nur Ein Teil ist. Jetzt ist die erste Hälfte ganz vollendet, die ich in Kurzem der Sozietät zu übergeben denke; die zweite, welche auch bis auf einiges noch überzuarbeitende fertig ist, wird vermutlich auch noch vor Ostern mit gedruckt werden können. Sie werden manche artige Sachen darin finden. Mit Betrübnis fühle ich, wie wenig ich in meiner Lage mit \textls[120]{allen} ihren Missverhältnissen von dem leisten kann, was ich vielleicht unter glücklichern Umständen hätte leisten können, und dass wohl selbst der grössere Teil meiner frühern \textls[120]{Lukubrationen} mit mir untergehen wird. --- Verzeihen Sie, teuerster \textsc{Olbers}, den Ausbruch eines Gefühls, welches gerade jetzt beim Empfang eines mit jugendlichem Feuer geschriebenen Briefes von einem 18\,jährigen Florentiner, Namens \textsc{Libri}, der mir eine kleine vielversprechende Abhandlung über höhere Arithmetik zuschickte, wieder recht lebendig bei mir geworden ist.«

Seine besprochene Beobachtungsreihe am \textsc{Reichenbach}schen Meridiankreis schliesst am 9. September 1820; am 12. September reiste er bereits nach Altona, um mit \textsc{Schumacher} über die Auswahl der Basis für die Messungen und über die sonstigen Veranstaltungen zu beraten. Am 29. Oktober nahm er seine Beobachtungen wieder auf; sie wurden aber in der Folgezeit häufig unterbrochen und nur zum Teil reduziert.

Wenn er sich bisher an der Gradmessung nur insoweit beteiligt hatte, als er im August 1818 seine Denkschrift\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Diese Denkschrift ist anscheinend nirgends veröffentlicht worden, vergl. auch den Brief an \textsc{Schumacher} vom 12. August 1818 und den Aufsatz von \textsc{Galle}, S. 58.}\endgroup{} über die Fortsetzung durch Hannover an den Geh. Kammerrat v. \textsc{Arnswaldt}, Kurator der Göttinger Universität eingesandt, im Oktober desselben Jahres an \textsc{Schumachers} Messungen bei Lüneburg teilgenommen, im Juni 1819 nochmals nach Lauenburg gelegentlich der dortigen Aufstellung des \textsc{Ramsden}schen Zenitsektors gereist und im September die eben erwähnte Reise nach Altona unternommen, sowie am \textsc{Reichenbach}schen Kreise im August 1820 gleichzeitig mit \textsc{Schumacher} dessen Zenitsterne zur Vergleichung beobachtet hatte, so musste er nun zu diesem Zwecke den Hauptteil seiner Zeit hergeben.
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{525}\HistoricalHead{128}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\begin{center}\textls[120]{7. Periode.}\quad\textls[120]{Geringere astronomische Tätigkeit.}\end{center}
In den Jahren 1821---1825 sehen wir \textsc{Gauss} in den Sommer- und Herbstmonaten zum grossen Teil, mit Rekognoszierungen und Messungen für die Gradmessung und die anschliessenden Dreiecke beschäftigt, unterwegs. Daneben gehen seine Verarbeitung der Messungen und seine theoretischen Untersuchungen, aus denen im Dezember 1822 die Preisschrift \textit{Allgemeine Auflösung der Aufgabe, die Teile einer gegebenen Fläche auf einer anderen gegebenen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten Teilen ähnlich wird} und später, im Oktober 1827 die \textit{Disquisitiones generales circa superficies curvas} hervorgingen. In den ersten Teil dieser Periode fällt auch die Abfassung der \textit{Theoria combinationis observationum erroribus minimis obnoxiae.}

Wenn \textsc{Gauss} schon früher über die Zersplitterung seiner Zeit geklagt hatte, so mag jetzt besonders oft in ihm der Wunsch rege geworden sein, Göttingen mit einem anderen Ort zu vertauschen, wo er mehr Herr seiner Zeit sein konnte. Als \textsc{Bessel} in seinem Brief vom 11. Dezember 1823 seine Freude darüber ausdrückte, dass »nun der grösste Teil des Zeitverlustes« (die Triangulierung für die eigentliche Gradmessung) »überwunden ist«, und in demselben Briefe sich über \textsc{Gauss}' Berufung nach Berlin\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Die Verhandlungen über \textsc{Gauss}' Berufung nach Berlin, die erstmalig 1809 angeregt und 1821 und 1824 wieder aufgenommen werden, zogen sich bis zum Jahre 1826 hin. Im Jahre 1821 machte auch \textsc{Schumacher} einen Versuch, \textsc{Gauss} nach Hamburg zu ziehen. --- \textsc{Brdl.}}\endgroup{} ausspricht, antwortet \textsc{Gauss} am 14. März 1824: »Glauben Sie nun aber ja nicht, dass ich Ihrem Briefe nicht Gewicht genug beilege, wenn ich Ihnen jetzt melde, dass ich wahrscheinlich jetzt mich in neue Messungsoperationen einlasse, die nicht unter einigen Jahren werden zu vollenden sein. In der Tat werde ich dadurch nicht einen Augenblick gebunden sein, wenn eine Verwirklichung der Berliner Pläne oder angemessene andere Aufforderungen eintreten sollten. Allein, teuerster \textsc{Bessel}, dies ist noch nicht genug: Sie haben sich in mehrern Briefen so stark über den geringen Wert, welchen Sie auf die Resultate der Messungen legen, erklärt, mir gewissermassen einen Vorwurf daraus gemacht, dass ich meine Zeit damit verliere, mir Glück gewünscht, dass der Zeitverlust vorbei sei. Grosser Gott, wie falsch beurteilen Sie mich. Aber es ist mir zu viel daran gelegen, von \textls[120]{Ihnen} nicht falsch beurteilt zu werden, als dass
\clearpage\SourceLeaf{526}\HistoricalHead{129}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 7. PERIODE, GRADMESSUNG.}\HistoricalFoot{XI2 Abh. 3.}{17}
\noindent ich nicht wünschen sollte, mich bei Ihnen zu rechtfertigen. Wahrlich, über die Sache selbst denke ich eben so. Alle Messungen in der Welt wiegen nicht \textls[120]{ein} Theorem auf, wodurch die Wissenschaft der ewigen Wahrheiten wahrhaft weiter gebracht wird. Aber Sie sollen nicht über den absoluten, sondern über den relativen Wert urteilen. Einen \textls[120]{solchen} haben ohne Zweifel die Messungen, wodurch mein Dreieckssystem mit dem \textsc{Krayenhoff}schen und dadurch mit den französischen und englischen verbunden werden soll. Und wie gering Sie auch diesen Wert anschlagen, in meinen Augen ist er doch höher als diejenigen Geschäfte, die dadurch unterbrochen werden. Ich bin ja \textls[120]{hier} so weit davon entfernt, Herr meiner Zeit zu sein. Ich muss sie teilen zwischen Collegia lesen (wogegen ich von jeher einen Widerwillen gehabt habe, der, wenn auch nicht entstanden, doch vergrössert ist durch das Gefühl, welches mich immer dabei begleitet, meine Zeit wegzuwerfen) und praktisch astronomischen Arbeiten. So viel Freude ich nun auch daran immer gehabt habe, so werden Sie mir doch zugeben, dass, wenn man bei den unzähligen kleinen und kleinlichen Geschäften dabei aller reellen Hilfe entbehrt, das Gefühl, seine Zeit zu verlieren, nur dadurch beseitigt werden kann, wenn man sich bewusst ist, einen \textls[120]{grossen wichtigen} Zweck dabei zu verfolgen. Das haben Sie uns andern nun aber schwer gemacht, da Sie uns zuvor gekommen sind und den meisten Desideraten bereits auf eine so musterhafte Art abgeholfen haben. Uns andern bleibt nun wenig mehr übrig, als hin und wieder eine Nachlese zu halten.

»Was bleibt mir also für solche Arbeiten, auf die ich selbst einen höhern Wert legen könnte, als flüchtige \textls[120]{Nebenstunden}? Ein anderer Charakter als der meinige, weniger empfindlich für unangenehme Eindrücke, oder ich selbst, wenn manches andere anders wäre als es ist, würde vielleicht auch solchen Nebenstunden noch mehr abgewinnen können, als ich es im \textls[120]{allgemeinen} kann. Wie die Sachen einmal liegen, darf ich eine Unternehmung nicht abweisen, die, obwohl mit tausend Beschwerden verbunden und vielleicht aufreibend auf meine Kräfte wirkend, doch reell nützlich ist, die freilich auch von Andern ausgeführt werden könnte, während ich selbst unter günstigern Verhältnissen etwas besseres täte, allein, die bestimmt, wenn ich sie nicht auf \textls[120]{mich} nehme, gar \textls[120]{nicht} zur Ausführung kommen würde; endlich, auch das darf ich Ihnen nicht verhehlen, eine Sache, die in \textls[120]{etwas} das Missverhältnis
\clearpage\SourceLeaf{527}\HistoricalHead{130}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent ausgleicht, welches zwischen meiner Diensteinnahme — derselben anno 1824, wie sie 1810 unter \textsc{Jérôme} festgesetzt wurde — und den Bedürfnissen einer zahlreichen Familie stattfindet. Doch nun kein Wort mehr zu dieser \textls[120]{vertraulichen} Mitteilung, zu der ich genötigt war, weil es mir weh tat, von \textls[120]{Ihnen} falsch beurteilt zu werden.«

In diesem Briefe spricht sich \textsc{Gauss} deutlich dahin aus, dass die beobachtende Astronomie bei \textsc{Bessel} in den besten Händen sei und seine eigene Arbeitstätigkeit auf andern Gebieten ihm daher wichtiger scheine.

Das \textit{Tagebuch} des \textsc{Reichenbach}schen Meridiankreises weist in der Folgezeit folgende Anzahl von Beobachtungstagen mit den dazwischen liegenden Unterbrechungen auf:

\noindent\hspace*{1.5em}\begin{tabular}{@{}c r@{\ }l l c r@{\ }l l r c@{}}
vom & 29. & Oktober & 1820 & bis & 29. & Mai & 1821: & 55 & Beobachtungstage .\\
» & 2. & Januar & 1822 & » & 6. & Februar & 1822 & 4 & »\\
» & 19. & Dezember & 1822 & » & 8. & Januar & 1823 & 7 & »\\
» & 7. & April & 1823 & » & 12. & April & 1823 & 6 & »\\
» & 6. & August & 1823 & » & 24. & August & 1823 & 6 & »\\
» & 17. & Oktober & 1823 & » & 9. & Dezember & 1823 & 15 & »\\
» & 5. & Januar & 1824 & » & 9. & Mai & 1824 & 42 & »\\
» & 5. & Januar & 1825 & » & 10. & April & 1825 & 26 & »\\
» & 1. & Oktober & 1825 & » & 8. & November & 1825 & 10 & »\\
» & 2. & Januar & 1826 & » & 26. & November & 1826 & 91 & »\\
» & 22. & Januar & 1827 & » & 16. & Mai & 1827 & 19 & »\\
» & 13. & Juli & 1827 & » & 17. & Dezember & 1827 & 54 & »\\
\end{tabular}

Hierauf werden die Beobachtungen spärlicher. Im Mai und Juni 1828, sowie im März 1829 und im April und Mai 1830 finden sich noch einige längere Beobachtungsreihen, 1828 im ganzen 34, 1829 im ganzen 29, 1830 im ganzen 31 Beobachtungstage; sodann sind nur mehr vereinzelte Beobachtungen eingetragen: die Jahre 1831 mit 17, 1832 mit 8, 1833 mit 7, 1834 mit 18, 1835 mit 5 Beobachtungstagen. Hierauf folgt eine lange Unterbrechung; erst 1843 findet sich eine vereinzelte Beobachtung, 1844 im ganzen 3 und 1846 im ganzen 21 Beobachtungstage.

Diese Beobachtungen stehen zum grossen Teil in Beziehung zur Gradmessung.

So schlägt \textsc{Gauss} in dem Briefe vom 20. Dezember 1823 \textsc{Schumacher} die
\clearpage\SourceLeaf{528}\HistoricalHead{131}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 7. PERIODE, GRADMESSUNG.}\HistoricalFoot{}{17*}
\noindent gleichzeitige Beobachtung von Zenitsternen in Altona und Göttingen vor, um die Polhöhen beider Orte unmittelbar zu vergleichen, vorläufig durch Beobachtung von 11 Sternen an den Meridiankreisen und später in ausgedehnterem Masse am Zenitsektor; \textsc{Schumacher} hatte nämlich zwischen der direkt bestimmten astronomischen Polhöhe von Altona und der aus der Göttinger Polhöhe von \textsc{Gauss} geodätisch übertragenen eine Differenz von \(5''\) gefunden, in der \textsc{Gauss} sogleich »einen entscheidenden Beweis des unregelmässigen Fortschreitens der Richtung der Schwere« sieht\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup). Mit den Beobachtungen wurde sofort im Januar 1824 an beiden Orten mit den Meridiankreisen begonnen, woraus sich die grössere Zahl von Beobachtungstagen in dieser Zeit (siehe vorige Seite) erklärt; über sie berichtet \textsc{Gauss} an \textsc{Olbers} am 28. Februar 1824: »Eine Reihe von Beobachtungen von Zenitalsternen, hier und in Altona angestellt (Januar und Februar d. J.) an den Meridiankreisen geben die Amplitudo des Bogens unabhängig von allen absoluten Polhöhen \(=2^0\,0'\,58\overset{\prime\prime}{,}77\) also \(4''\) kleiner als die geodätische Messung mit \textsc{Walbecks} Erddimensionen. Fast genau denselben Unterschied finden wir bei Lauenburg, wo die Zenitalsterne, daselbst mit dem Zenitsektor und in Göttingen mit dem Meridiankreise beobachtet, die Amplitude \(1^0\,50'\,29\overset{\prime\prime}{,}98\) und die geodätische Messung \(1^0\,50'\,33\overset{\prime\prime}{,}93\) geben. Ich zweifle jetzt garnicht mehr an dem unregelmässigen Fortschreiten der Richtung der Schwere und sehe die Übereinstimmung von Lauenburg und Altona wie etwas Zufälliges an. In der Tat, von Göttingen zum Brocken ist die Abweichung im entgegengesetzten Sinn und mehr als zweimal grösser; die geodätische Messung gibt die Amplitudo \(0^0\,26'\,13\overset{\prime\prime}{,}99\), während die Vergleichung der astronomisch bestimmten Polhöhen (\(51^0\,31'\,48\overset{\prime\prime}{,}00\) und \(51^0\,58'\,11\overset{\prime\prime}{,}65\)) \(0^0\,26'\,23\overset{\prime\prime}{,}65\) gibt, oder eigentlich noch etwas mehr, da \textsc{Zachs} Beobachtungsplatz merklich südlich (leicht \(1''\)) vom Dreieckspunkt war. Zwischen dem Brocken und Lauenburg wird also die Differenz fast \(15''\) betragen, und so viel kann man dem, wenn auch schlechten \textsc{Lenoir}schen Instrumente unmöglich Fehler zutrauen.« \textsc{Gauss} wies darauf hin, wie wichtig es sei, diese Beobachtungen an denselben Plätzen mit anderen Instrumenten (dem Zenitsektor) zu wiederholen. Die von ihm angeregten Beobachtungen mit dem Sektor wurden oft hinausgeschoben und endlich im
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{In dem Briefe an \textsc{Schumacher} vom 7. November 1823.}\endgroup
\clearpage\SourceLeaf{529}\HistoricalHead{132}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Jahre 1827 (im April in Göttingen und im Juni in Altona) von ihm selbst ausgeführt und die Ergebnisse in der \textit{Bestimmung des Breitenunterschiedes zwischen den Sternwarten Göttingen und Altona} (Werke IX, S. 5\,ff.) bekannt gemacht. Die Zenitdistanzen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke IX, S. 39.}\endgroup{} der 43 hierzu benutzten Sterne bestimmte \textsc{Gauss} ausserdem, ebenso wie ihre Rektaszensionen in der Zeit von April bis August 1927 am \textsc{Reichenbach}schen Meridiankreise\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Ebenda, S. 8. --- Vergl. auch den Aufsatz von A. \textsc{Galle}, Abhandlung 1 dieses Bandes, S. 120.}\endgroup. Zeitweise beteiligte sich Leutnant \textsc{Nehus} an diesen Beobachtungen.

Als \textsc{Gauss} 1823 in seinem Aufsatz \textit{Neue Methode die gegenseitigen Abstände der Fäden in Meridianfernrohren zu bestimmen} (Astronomische Nachrichten 43, Werke VI, S. 445) zeigte, dass das Fadenkreuz eines Fernrohrs durch ein zweites gegenübergestelltes Fernrohr beobachtet werden kann, hatte auch \textsc{Bessel} 1824 die Methode der Kollimatoren benutzt, um die Biegung im Horizont zu bestimmen (Astr. Nachr. 3, S. 209, \textsc{Bessels} Werke II, S. 43). Er schreibt darüber an \textsc{Gauss} am 23. Oktober 1824: »Dass auch Sie dieselbe Idee gehabt haben, wodurch ich die horizontale Biegung des Fernrohrs der Meridiankreise bestimmt habe, habe ich durch \textsc{Schumacher} gehört; es ist zwar nicht sehr aufmunternd, dass ich von so vielem, was ich vornehme, später die Überzeugung erhalte, dass es auch ohne mich geschehen sein würde; allein ich bin darüber mit mir längst einig, auch nicht im Stande, deshalb das zu unterlassen, was mir nützlich zu sein scheint«, worauf \textsc{Gauss} am 20. November antwortet: »Wenn bei dem Zusammentreffen unserer Ideen über die Ausmittelung der Flexion der Fernrohre einer von uns beiden etwas verloren hat, so wäre nach gewöhnlichen Ansichten ich wohl der. Allein mir genügt vollkommen, dass das Verfahren nun Eigentum der Astronomen ist, und ich freue mich aufrichtig, dass Sie es sind, der mir in der \SourceUncertain{Bekanutmachung}{Bekanntmachung} zuvorgekommen ist. Eine ernstliche Anwendung habe ich selbst noch nicht gemacht, denn die beiden Fernrohre, die zur Hilfe angewandt werden, sollen meiner Meinung nach dem zu prüfenden nicht gar zu weit nachstehen und ich besitze keine zwei solche, wenigstens könnte ich bei der Lokalität meiner Sternwarte das eine nicht gehörig anbringen, ohne erst komplizierte Vorrichtungen anfertigen zu lassen.«

Über die Teilungsfehler des \textsc{Reichenbach}schen Meridiankreises machte \textsc{Gauss} eingehende Untersuchungen im Juli 1826, über die er im Briefe an
\clearpage\SourceLeaf{530}\HistoricalHead{133}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad 7. PERIODE, NADIRBEOBACHTUNGEN U. A.}
\noindent\textsc{Bessel} vom 20. November 1826 und in der \textit{Bestimmung des Breitenunterschiedes} (Werke IX, S. 46) berichtet (vergl. auch den undatierten Brief an \textsc{Schumacher} vom August 1826, sowie die Briefe von \textsc{Schumacher} an \textsc{Gauss} vom 8. September 1826 und von \textsc{Gauss} an \textsc{Olbers} vom 14. Januar 1827). Im Nachlass befinden sich die entsprechenden Rechnungen im Buche Pe (27), S. 28---37.

Im Jahre 1826 machte \textsc{Bohnenberger} in seinem Aufsatze \textit{Neue Methode den Indexfehler eines Höhenkreises zu bestimmen und die Horizontalaxe eines Mittagsfernrohrs zu berichtigen, ohne Lot und ohne Libelle} (Astron. Nachr., Bd. 4, S. 327) seinen bekannten Vorschlag, den Nadirpunkt durch den Quecksilberhorizont zu bestimmen. Diese Methode benutzte \textsc{Gauss} sogleich, und um eine möglichst ebene Quecksilberfläche zu erhalten, liess er das Gefäss schräg nach oben sich verjüngend abdrehen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. den undatierten Brief an \textsc{Schumacher} vom Juli 1827 (Werke XI, 1, S. 342) und den an \textsc{Olbers} vom 31. Januar 1829 (Werke XI, 1, S. 20).}\endgroup; auch verbesserte er später die Beleuchtung durch Entfernung der zweiten Okularlinse, so dass sich zwischen dem unter \(45^0\) geneigten Spiegel und dem Fadensystem kein Glas befindet (Werke VI, S. 472, vergl. auch Werke IX, S. 47). An \textsc{Bessel} schreibt er am 12. März 1826: »Ich hatte dieselbe Idee zur Bestimmung des Kollimationsfehlers, die so nahe liegt, auch gleich anfangs gehabt, aber sah nicht wohl ab, wie sie ausführbar wäre. \textsc{Bohnenberger} hat sie nun praktisch bewährt, aber ich hätte gewünscht, dass er über das Detail der Einrichtungen ausführlicher gewesen wäre. In der Tat sehe ich bis diese Stunde noch immer die Ausführbarkeit nicht recht ein bei grössern Instrumenten. Bei starken Vergrösserungen sehe ich keinen Platz zur Anbringung des Illuminateurs, und ohne starke Vergrösserungen zu gebrauchen erhält man doch keine angemessene Genauigkeit. Versuchsweise habe ich in die schwächste Vergrösserung des Fernrohrs des Meridiankreises einen Glasspiegel einsetzen und an der Seite eine Öffnung anbringen lassen, aber bei den ersten gestern angestellten Versuchen hat es mir auch hier nicht gelingen wollen, eine brauchbare Beleuchtung des Netzes zu erhalten. Nicht weniger schwierig scheint mir zu sein, sich die Mittel zur feinen Bewegung zu verschaffen«, und am 20. November 1826: »Da ich nun überdies den Kollimationsfehler durch Beobachtung des Nadirpunktes im Quecksilberspiegel täglich bestimme (eine Methode, die eine unvergleichliche Genauigkeit gibt, und die ich für einen der wichtigsten Fort-
\clearpage\SourceLeaf{531}\HistoricalHead{134}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent schritte der praktischen Astronomie halte), so erhalten die Beobachtungen eine Übereinstimmung, die alle frühere bedeutend übertrifft.« \textsc{Gauss} scheint sich in der Tat über die Methode den Nadir zu bestimmen, schon in einem nicht mehr vorhandenen Briefe an \textsc{Reichenbach} vom 11. Januar 1813 geäussert zu haben, auf den dieser am 23. Januar antwortete\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{\textsc{Repsold}, \textit{Geschichte der astronomischen Messwerkzeuge}, I, S. 119.}\endgroup): »Die Anwendung des künstlichen Horizonts zur vertikalen Stellung des Kreises und Rektifizierung der kleinen Querlibelle ist eine sehr gute und anwendbare Idee.« \textsc{Gauss} hatte zu jener Zeit gerade seine Beobachtungen mit dem \textsc{Borda}kreise begonnen, auf dessen Libelle sich \textsc{Reichenbachs} Bemerkung zweifellos bezieht, und war jedenfalls dabei auf diesen Gedanken gekommen.

Während der Periode der Beobachtungen am \textsc{Reichenbach}schen Meridiankreise unternahm \textsc{Gauss} auch einige Untersuchungen über die \textls[120]{Eigenbewegung des Sonnensystems}, von denen er ebenfalls nichts veröffentlicht hat. Seine ersten Versuche hierüber fallen in das Jahr 1819, in dem auf seine Veranlassung dieses Problem als Preisfrage von der Göttinger Sozietät gestellt wurde\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{Werke XI, 1, S. 405.}\endgroup). Von diesen Versuchen ist jedoch nichts erhalten, wie \textsc{Gauss} selbst in dem Briefe an \textsc{Olbers} vom 18. Dezember 1821\,\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\GaussNewcommand{\thefootnote}{3)}\footnotetext{Ebenda, S. 408.}\endgroup) sagt. Er scheint sich dabei auf einige vorläufige Untersuchungen nach dem allgemeinen Grundsatz beschränkt zu haben, nach dem man durch die angenommene Richtung der Sonnenbewegung »so viel als möglich von den eigenen beobachteten Bewegungen der Sterne weg erklären kann«\,\begingroup\GaussNewcommand{\thefootnote}{4}\footnotemark\GaussNewcommand{\thefootnote}{4)}\footnotetext{Ebenda, S. 409.}\endgroup).

Seine Untersuchungen im Winter 1821---22 wurden durch den Brief von \textsc{Olbers} vom 25. November 1821 angeregt, in dem \textsc{Olbers} über seine eigenen Versuche berichtet. Bereits \textsc{Herschel}\begingroup\GaussNewcommand{\thefootnote}{5}\footnotemark\GaussNewcommand{\thefootnote}{5)}\footnotetext{Drei Abhandlungen in den Philosoph. Transactions, London, 1783, 1805, 1806; siehe das genaue Zitat Werke XI, 1, S. 449 Fussnote.}\endgroup) hatte aus den von \textsc{Maskelyne} festgestellten Eigenbewegungen für den Apex einen Punkt im Sternbild des Herkules gefunden. Auch \textsc{Bessel} hatte einige derartige Versuche angestellt bei Gelegenheit seiner Bestimmung der Eigenbewegung von Sternen\,\begingroup\GaussNewcommand{\thefootnote}{6}\footnotemark\GaussNewcommand{\thefootnote}{6)}\footnotetext{\textit{Fundamenta Astronomiae}, 1818, S. 308\,f. --- \textsc{Bessel} hatte bei Gelegenheit der Untersuchung der Eigenbewegungen die Pole der Eigenbewegung für die 71 am stärksten bewegten Sterne berechnet, um einen Parallelismus in diesen Bewegungen festzustellen. \textsc{Herschels} Ergebnis fand er dabei nicht bestätigt.}\endgroup). Er
\clearpage\SourceLeaf{532}\HistoricalHead{135}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 7. PERIODE, BEWEGUNG DER SONNE.}
\noindent schreibt darüber an \textsc{Gauss} in dem undatierten Briefe vom Dezember (?) 1822\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Werke XI, 1, S. 427.}\endgroup: »Es ist zwar nicht schwer, denjenigen Punkt zu finden, welcher das Maximum der Projektionen der Bewegungen auf die nach den Sternen gezogenen grössten Kreise gibt; aber ohne ihn näher aufgesucht zu haben, glaube ich, nach der Auftragung der in den \textit{Fundamentis} gegebenen Bestimmung der Pole auf einen Globus, doch nicht, dass das Maximum vom Minimum so sehr verschieden sein würde, dass die Bewegung nach \textls[120]{einer} Richtung mit grosser Wahrscheinlichkeit daraus folgte.«

Projiziert man die jährliche Eigenbewegung eines Sterns auf den durch den Stern und den Apex gelegten Grosskreis, konstruiert man also das Dreieck mit den Ecken Anfangsort \(P\), Endort \(P'\) des Sterns, Fusspunkt \(Q\) des Lotes, so soll nach \textsc{Gauss} erster Definition im Briefe an \textsc{Olbers} vom 18. Dezember 1821 \(\Sigma\,\overline{P'Q}^2\) ein Minimum sein. Er fügt aber hinzu, dass diese Definition, bei der Grösse \textls[120]{und} Richtung der Eigenbewegung berücksichtigt werden und bei der daher die Sterne mit grosser Eigenbewegung zu grosses Gewicht erhalten, »wenn sie überhaupt die richtige ist, es doch nur bei dem gegenwärtigen Zustande unserer Kenntnisse ist, wo wir nur von einer kleinern Anzahl eigner \textls[120]{beobachteter} Bewegungen auf der Himmelskugel die \textls[120]{Richtung} etwas genau kennen.« Er verbessert sie sogleich im folgenden Briefe vom 15. Januar 1822 in eine andere, bei der nur die Richtungen der Eigenbewegungen berücksichtigt werden. Er projiziert nämlich das Stück des Grosskreises zwischen dem gegenwärtigen Ort des Sterns und dem Antiapex \(P\) auf den Grosskreis der Eigenbewegung. Ist \(T\) der Fusspunkt des Lotes, so soll jetzt \(\Sigma\sin^2\overline{PT}\) ein Minimum sein. Es ist das dieselbe Bedingung, die später \textsc{Kobold} und \textsc{Harzer} ihren Untersuchungen zugrunde gelegt haben.

\textsc{Gauss} schliesst jedoch bei den beiden genannten Definitionen die »ungünstigen« Sterne, d.\,h. diejenigen, die sich vom Antiapex entfernen, aus. Er rechnet nach der letzteren Formel und findet so aus den Eigenbewegungen von 70 \textsc{Bessel}schen Sternen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Von den auf der vorigen Seite erwähnten 71 \textsc{Bessel}schen Sternen lässt \textsc{Gauss} den Stern 42 Comae, der die geringste Eigenbewegung hat, fort, weil er die Sterne nach ihrer Eigenbewegung in Gruppen zu je zehn einteilt, vermutlich, weil diesen Gruppen verschiedenes Gewicht zukommen dürfte; vergl. die Gruppeneinteilung unten S. 139, sowie Werke XI, 1, S. 453--454 und die Anmerkung 12), ebendort S. 487.}\endgroup{} für den Apex den Wert: \(259^0\,40'\), \(-3^0\,49'\),
\clearpage\SourceLeaf{533}\HistoricalHead{136}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent sowie den um \(180^0\) abstehenden, da die Gleichung eine solche Doppellösung bedingt. Er entscheidet sich für den ersteren Wert, weil von den 30 Sternen mit den grössten Eigenbewegungen sich 19 diesem Punkte nähern. Dieses Ergebnis erscheint ihm jedoch verdächtig, weil von den 71 \textsc{Bessel}schen Sternen sich 48 nach Süden und nur 23 nach Norden bewegen und daher der Apex nicht wohl so weit südlich liegen kann.

Er versucht daher eine andere Methode\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{In dem Briefe an \textsc{Olbers} vom 22. Januar 1822, Werke XI, 1, S. 419.}\endgroup{} nach dem Grundsatz, dass möglichst wenige Sterne »ungünstig« sein sollen, indem er die Punkte \(Q\) wählt, die auf dem Grosskreis der Eigenbewegung um \(90^0\) vom jetzigen Ort des Sterns im Sinne der Eigenbewegung abstehen. Für alle Sterne, die sich dem Antiapex nähern, ist der Abstand der Punkte \(Q\) von diesem kleiner, für alle ungünstigen grösser als \(90^0\). Bestimmt man dann einen Grosskreis so, dass in der einen Halbkugel möglichst viele, in der andern möglichst wenige Punkte \(Q\) sich befinden, so bilden Apex und Antiapex die Pole dieses Grosskreises. Er vereinfacht die Rechnung, indem er »nur den gemeinschaftlichen Schwerpunkt aller \(Q\)'s (im Innern der Kugel)« sucht; »der dadurch gezogene Radius, fortgesetzt, wird, wo nicht genau, doch sehr nahe das vorteilhafteste \(P\) auf der Kugel geben«. Er findet so nach Verbesserung eines kleinen Rechenfehlers für den Apex den Ort: \(266^0\,18'\), \(+34^0\,48'\). Das scheinbare Paradoxon, dass seine Rechnung nach der früheren Formel einen so erheblich verschiedenen Wert ergibt, erklärt er damit, dass bei den sukzessiven Annäherungen immer mehr Sterne als scheinbar ungünstig ausgeschlossen werden. Er beginnt daher die Rechnung von neuem, indem er als ungünstig nur diejenigen 12 Sterne ansieht, die nach der Schwerpunktsrechnung sich als solche ergeben hatten, während deren Zahl bei der ersten Rechnung 23 war. Die entsprechende Bedingung fasst er in die Gleichung \(\Sigma\sin^2\overline{PT}+n=\) Minimum, wo \(n\) die Anzahl der ungünstigen Sterne bedeutet. Im nächsten Briefe an \textsc{Olbers} vom 29. Januar 1822\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke XI, 1, S. 423 f.}\endgroup{} verbessert er diese Formel in
\[
\Sigma\sin^2\overline{TP}+\Sigma\sin^2\overline{SP},
\]
\noindent wo das erste Glied für die günstigen Sterne gilt und dieselbe Bedeutung hat wie früher, während im zweiten, das für die ungünstigen Sterne gilt, \(\overline{SP}\) die
\clearpage\SourceLeaf{534}\HistoricalHead{137}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 7. PERIODE, BEWEGUNG DER SONNE.}\HistoricalFoot{XI{\scriptsize 2} Abh.\ 3.}{18}
\noindent Entfernung des Sterns vom Antiapex bedeutet. Die Quadratsumme der Sinusabstände der ungünstigen Sterne vom Antiapex soll also möglichst klein sein, offenbar weil bei einem dem Antiapex näher stehenden Sterne die ungünstige Eigenbewegung wahrscheinlicher ist.

Eine Hauptschwierigkeit bei dem Problem blieb die Frage, welche Sterne als günstig und welche als ungünstig anzusehen sind. Um hier eine möglichst gute Entscheidung zu treffen, hat \textsc{Gauss} nach Ausweis seines Briefes an \textsc{Olbers} vom 29. Januar 1822 und einer im Nachlass vorhandenen Zeichnung\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke XI, 1, S.~451 und 452.}\endgroup{} eine graphische Methode benutzt. Er sucht denjenigen Punkt auf der Himmelskugel, von dem sich möglichst wenige Sterne entfernen, zunächst graphisch angenähert zu ermitteln. Das Gebiet, in dem dieser Punkt liegt, ermittelt er auf folgende Weise\,:

Wenn man durch den Ort eines Sterns einen Grosskreis senkrecht zu seiner Eigenbewegung legt, so teilt dieser Kreis die Kugel in zwei Halbkugeln, von denen diejenige für die Lage des Antiapex günstig ist, in die der Stern durch seine Eigenbewegung hinübertritt. Zieht man nun auf einem Globus die genannten Kreise für alle benutzten Sterne, so teilen diese die ganze Kugelfläche in Dreiecke, Vierecke und andere Polygone. Die Seiten dieser Polygone teilen die Himmelskugel so, dass das Innere jedes Polygons in Beziehung auf jeden Stern entweder zur günstigen oder zur ungünstigen Halbkugel gehört. Sucht man dann dasjenige Polygon auf, dessen Inneres am wenigsten ungünstig ist, d.~h. von dessen Innerem sich am wenigsten Sterne entfernen, so bildet dieses den wahrscheinlichsten Bereich für den Antiapex. Die Zeichnung für den ganzen Globus auszuführen, ist schon bei einer nicht sehr grossen Anzahl von Sternen unmöglich\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergl. den Brief an \textsc{Argelander} vom 16. Februar 1838, Werke XI, 1, S.~435.}\endgroup. \textsc{Gauss} hat sie auf einem Blatt Papier für die Gegend des Himmels ausgeführt, in der nach seinen früheren Rechnungen der Antiapex genähert liegen musste. Er findet so als wahrscheinlichstes Gebiet für den Antiapex das Viereck mit den Ecken\,:
\[
\begin{array}{r@{\,}r@{}c@{}r@{\,}r}
78^0 & 40\rlap{$'$} & {}-{} & 30^0 & 40\rlap{$'$}\\[2pt]
78 & 42 & {}-{} & 30 & 57\\[2pt]
79 & 13 & {}-{} & 31 & 9\\[2pt]
80 & 4 & {}-{} & 30 & 32.
\end{array}
\]
\clearpage\SourceLeaf{535}\HistoricalHead{138}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Von den innerhalb dieses Vierecks gelegenen Punkten entfernen sich nur 11 Sterne, während die übrigen 60 sich ihnen nähern.

\textsc{Gauss} hätte nun auf Grund dieser Feststellung nach seiner letztgenannten Formel rechnen können. Er unterlässt dies aber, obwohl er in einer anscheinend aus dem Jahre 1838 stammenden Notiz\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke XI, 1, S. 438.}\endgroup{} jene Formel als die »beste Methode« bezeichnet. Er beabsichtigt nun vielmehr nach einer anderen Methode zu rechnen, die den später von \textsc{Bravais} und \textsc{Airy} angewandten entspricht. Sie beruht darauf, dass die Quadratsumme der Pekuliarbewegungen der Sterne zu einem Minimum gemacht wird. Die entsprechende Formel gibt er in dem schon erwähnten Briefe an \textsc{Olbers} vom 29. Januar 1822\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Ebenda, S. 424.}\endgroup, wo er diese Methode als eine Vervollkommnung seiner Methode des letzten Briefes bezeichnet und sagt, dass sie dadurch »wohl am Ende die \textls[120]{echte} und am ungezwungesten mit der Wahrscheinlichkeitsrechnung zu verknüpfende sein wird.« Über die Ableitung der Formeln findet sich keine Notiz im Nachlass; sie lassen sich indes auf demselben Wege ableiten, den \textsc{Airy} benutzt hat. Auch hat \textsc{Gauss} zunächst nicht nach diesen Formeln gerechnet, weil er sich erst genauere Werte für die Eigenbewegungen verschaffen wollte. Er sagt in seinem Briefe an \textsc{Bessel} vom 15. November 1822\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Ebenda, S. 426.}\endgroup: »Künftig werde ich daher diese Arbeit wieder vornehmen, allein erst, wenn ich mehr Zeit habe, und dann wünsche ich auch alle beobachteten eigenen Bewegungen erst neu zu bestimmen, wozu ich erst wieder in anhaltendes Beobachten kommen muss, was vor 1824 schwerlich geschehen kann. Sehr vieles findet sich freilich schon in meinen Beobachtungen von 1820\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Ebenda, S. 343 und 346. --- \textsc{Brdl}.}\endgroup, was aber grösstenteils noch nicht berechnet ist.«

Er kam jedoch nicht wieder auf diesen Gegenstand zurück, als bis er die Abhandlung von \textsc{Argelander} \textit{Über die eigene Bewegung des Sonnensystems}\begingroup\GaussNewcommand{\thefootnote}{5)}\footnote{Mémoires présentés à l'Académie de St. Pétersbourg, 1837, S. 561\,ff.}\endgroup{} zugeschickt erhielt. \textsc{Argelander} hatte in den Jahren 1827 bis 1830 auf der Åboer Sternwarte an dem dort 1827 aufgestellten \textsc{Reichenbach}schen Meridiankreise vorzugsweise die Sterne mit grösserer Eigenbewegung beobachtet und daraufhin seinen Katalog\begingroup\GaussNewcommand{\thefootnote}{6)}\footnote{560 \textit{stellarum fixarum positiones mediae ineunte anno} 1830, Helsingfors 1835.}\endgroup{} von 560 Sternen veröffentlicht. Seinen Unter-
\clearpage\SourceLeaf{536}\HistoricalHead{139}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 7. PERIODE, BEWEGUNG DER SONNE.}\HistoricalFoot{}{18*}\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent suchungen über die eigene Bewegung der Sonne legte er diejenigen Sterne zugrunde, deren jährliche Eigenbewegung er aus der Vergleichung seines Kataloges mit den von \textsc{Bessel}\footnote{\textit{Fundamenta}, S. 137 f,} nach \textsc{Bradleys} Beobachtungen abgeleiteten Sternörtern grösser als \(0\overset{\prime\prime}{,}1\) fand. Es ergaben sich so 390 Sterne.

Nach Empfang der Abhandlung von \textsc{Argelander} schrieb \textsc{Gauss} an diesen am 16. Februar 1838\footnote{Werke XI, 1, S. 433.} und schilderte ihm seine graphische Methode, durch die er das Polygon (Viereck) aufgesucht hatte, von dessen Innerem sich am wenigsten Sterne entfernen. Er bemerkt, dass seine Bestimmung aus 71 Sternen nahe mit dem \textsc{Argelander}schen Ergebnis übereinstimmt und fügt hinzu, dass es naturgemässer wäre, nicht die Anzahl der ungünstigen Sterne, sondern die Quadratsumme der Sinus ihrer Apexdistanzen zu einem Minimum zu machen, ein Grundsatz, den er schon in dem Briefe an \textsc{Olbers} vom 29. Januar 1822 ausgesprochen hatte.

Seine zuletzt in dem eben erwähnten Briefe an \textsc{Olbers} vom 29. Januar 1822\footnote{Ebenda, S. 424.} angegebene Methode erwähnt \textsc{Gauss} in dem Briefe an \textsc{Argelander} nicht; jedoch rechnet er nunmehr nach dieser Methode unter Benutzung der auch von \textsc{Argelander} benutzten 390 Sterne, bestimmt aber selbst deren Eigenbewegungen durch Vergleichung des \textsc{Argelander}schen Kataloges mit dem \textsc{Bessel-Bradley}schen, weil er bei \textsc{Argelander} mehrere Rechenfehler\footnote{\textsc{Gauss} äussert sich über die \textsc{Argelander}sche Abhandlung ausser in den Werke XI, 1 abgedruckten Briefstellen an \textsc{Olbers} auch in dem Briefe an \textsc{Schumacher} vom 30. März 1838, Werke XII, S. 273, der erst nach Erscheinen des Bandes XI, 1 bekannt geworden ist.} entdeckt hatte. Er ordnet die Sterne nach der Grösse ihrer Eigenbewegungen und stellt eine Rangliste\footnote{Werke XI, 1, S. 462---465.} von je 10 Sternen auf. Hierauf berechnet er zunächst aus je 10, dann aus je 30, 60 und mehr Sternen den Apex und zuletzt aus allen das Gesamtergebnis\footnote{Vergl. die Bearbeitung der entsprechenden Nachlassnotizen durch O. \textsc{Birck}, Werke XI, 1.}. Er findet z.~B. aus den Gruppen von je 60, die letzte Gruppe zu 90 Sternen, die folgenden Werte\footnote{In dem Briefe an \textsc{Olbers} vom 5. April 1838, Werke XI, 1, S. 443 und 444.} für den Apex (Aequinoctium 1792,5):
\clearpage\SourceLeaf{537}\HistoricalHead{140}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\begin{center}
\begin{tabular}{c@{\qquad}r@{\enspace}l@{\qquad}r@{\enspace}l}
Gruppe & \multicolumn{2}{c}{\(\alpha\)} & \multicolumn{2}{c}{\(\delta\)}\\
I. & \(251^0\) & \(58'\) & \(+37^0\) & \(50\)\\
II. & \(260\) & \(10\) & \(+33\) & \(45\)\\
III. & \(256\) & \(53\) & \(+41\) & \(46\)\\
IV. & \(273\) & \(47\) & \(+16\) & \(56\)\\
V. & \(248\) & \(54\) & \(+16\) & \(17\)\\
VI. & \(270\) & \(46\) & \(+11\) & \(45\)
\end{tabular}
\end{center}
\noindent und als Endergebnis\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote}}\footnotemark[1]\footnotetext[1]{Werke XI, 1, S. 444.}\endgroup): \(261^0\,51'\), \(+27^0\,6'\).

Er wiederholt die Rechnung, indem er jetzt die Sterne nach den Sinus ihrer Apexdistanzen in 5 Klassen ordnet und erhält damit folgende Werte\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote}}\footnotemark[2]\footnotetext[2]{Ebenda, S. 479.}\endgroup) (Aequinoctium 1792,5):
\begin{center}
\begin{tabular}{c@{\qquad}r@{\enspace}l@{\qquad}r@{\enspace}l}
Klasse & \multicolumn{2}{c}{\(\alpha\)} & \multicolumn{2}{c}{\(\delta\)}\\
I. & \(272^0\) & \(36'\) & \(+33^0\) & \(11'\)\\
II. & \(261\) & \(17\) & \(+36\) & \(26\)\\
III. & \(249\) & \(19\) & \(+21\) & \(18\)\\
IV. & \(258\) & \(2\) & \(+24\) & \(17\)\\
V. & \(272\) & \(38\) & \(+23\) & \(11.\)
\end{tabular}
\end{center}
\noindent Das hieraus folgende Gesamtergebnis \(261^0\,31'\), \(+27^0\,20'\) weicht etwas von dem vorigen ab, vermutlich infolge kleinerer Rechenfehler. In seinem Briefe an \textsc{Olbers} vom 5. April 1838\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote}}\footnotemark[3]\footnotetext[3]{Ebenda, S. 441.}\endgroup) bemerkt er zu der auffallenden Tatsache, dass bei der Einteilung in Gruppen die letzten Gruppen der weniger stark bewegten Sterne einen erheblich südlicher gelegenen Apex ergeben: »Dies ist freilich wenig von \textsc{Argelanders} Endresultat verschieden. Indessen ist die Vereinigung der drei letzten Gruppen in Eine nicht recht zulässig, erstlich weil an sich die kleinen Bewegungen geringere Zuverlässigkeit geben und daher den folgenden Gruppen ungleiches Gewicht beigelegt werden müsste, dessen richtige Taxierung aber eigentümliche Schwierigkeiten hat. Zweitens aber, was unendlich wichtiger ist, weil (cf. die obigen 6 Gruppen) die letztern Gruppen so unverkennbar einen südlichern Punkt indizieren, was den gegründeten Verdacht erregt, dass eine \textls[120]{konstante} Ursache im Spiel ist. Eine solche kon-
\clearpage\SourceLeaf{538}\HistoricalHead{141}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. 7. PERIODE\SourceUncertain{,}{.} BEWEGUNG DER SONNE.}
\noindent stante Ursache wäre, wenn \textls[120]{durchschnittlich} \textsc{Bradleys} Deklinationen zu südlich, oder \textsc{Argelanders} zu nördlich wären, oder beides zugleich stattfände. Offenbar werden dadurch die Resultate verfälscht (im Sinn der Deklination) und desto mehr, je kleiner die beobachtete eigene Bewegung ist. Nach einem freilich sehr rohen und sehr prekären Überschlage schätze ich, dass, diese Diskordanz wegzuschaffen, man annehmen müsste, die beobachtete 75\,jährige Deklinationsbewegung sei etwa durchschnittlich \(4''\) zu gross (zu nördlich). Ich möchte die Möglichkeit von \(-2\overset{\prime\prime}{,}5\) bei \textsc{Bradley} und \(+1\overset{\prime\prime}{,}5\) konstanten Durchschnittsfehler bei \textsc{Argelander} nicht unbedingt leugnen. Auch könnte \textls[120]{vielleicht} eine strengere Rechnung, die aber fast unüberwindliche Arbeit erfordern würde, etwas weniger als \(4''\) geben. Wäre die Erklärung die richtige, so dürfte die wahre Deklination wohl \(40^0\) erreichen.«

Im Winter 1825/26 nach der Rückkehr von seiner letzten, zum Zwecke seiner geodätischen Messungen unternommenen, Reise schreibt \textsc{Gauss} am 12. Februar \SourceUncertain{1826}{1826} an \textsc{Schumacher}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Ahnlich spricht er sich in dem Briefe an \textsc{Olbers} vom 19. Februar 1826 aus.}\endgroup: »Ich habe kaum während einer Periode meines Lebens so angestrengt gearbeitet und doch vergleichungsweise so wenig reinen Ertrag produziert wie in diesem Winter. So geht es aber oft bei mathematischen Anstrengungen, wo nicht das Arbeiten, wie das Verfertigen eines Schuhes über einen gegebenen Leisten vollendet werden kann. Ich habe mich zuweilen in diesem Winter Wochen lang, Monate lang mit einer Aufgabe beschäftigt, ohne sie zu meiner Zufriedenheit lösen zu können. Ich war etwas verwundert über Ihre Äusserung, als ob mein Fehler darin bestehe, die Materie zu sehr der vollendeten Form hintanzusetzen. Ich habe während meines ganzen wissenschaftlichen Lebens immer das Gefühl gerade vom Gegenteil gehabt, d. i. ich fühle, dass oft die Form vollendeter hätte sein können und dass darin Nachlässigkeiten zurückgeblieben sind. Denn so werden Sie es doch nicht verstehen, als ob ich mehr für die Wissenschaft leisten würde, wenn ich mich mehr damit begnügte, einzelne Mauersteine, Ziegel etc. zu liefern, anstatt eines Gebäudes, sei es nun ein Tempel oder eine Hütte, da gewissermassen doch das Gebäude auch nur Form der Backsteine ist. Aber ungern stelle ich ein Gebäude auf, worin Hauptteile fehlen, wenn gleich ich wenig auf den äussern Aufputz gebe. Auf keinen Fall aber, wenn Sie sonst mit Ihrem
\clearpage\SourceLeaf{539}\HistoricalHead{142}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Vorwurf auch recht hätten, passt er auf meine Klagen über die gegenwärtigen Arbeiten, wo es nur das gilt, was ich Materie nenne; und ebenso kann ich Ihnen bestimmt versichern, dass, wenn ich gern auch eine gefällige Form gebe, diese vergleichungsweise nur sehr wenig Zeit und Kraft in Anspruch nimmt oder bei frühern Arbeiten genommen hat. Höchst drückend aber fühle ich bei schleunigen Arbeiten meine äussern Verhältnisse, und das Kollegienlesen ist z. B. in diesem Winter unbeschreiblich angreifend für mich gewesen, und Dinge, die an sich leicht sind, werden mir dabei oft sehr schwer. Ob ich meine Messungsarbeiten als vollendet ansehen soll oder nicht, weiss ich selbst noch nicht.«

\textsc{Gauss} beschäftigte sich in der nun folgenden Zeit auch wieder mit zahlentheoretischen Untersuchungen und war damit zu einer Beschäftigung zurückgekehrt, die er mehrere Jahre hindurch entbehren oder wenigstens stark einschränken musste. Es stehen nun bis zum Jahre 1832 mathematische und mathematisch-physikalische Untersuchungen im Vordergrund. 1828 erschienen ausser den \textit{Disquisitiones generales circa superficies curvas}\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Werke IV, S. 217.}\endgroup{} seine Abhandlungen \textit{Theoria residuorum biquadraticorum, Commentatio} I\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Werke II, S. 65.}\endgroup, und das \textit{Supplementum Theoriae combinationis observationum}\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{Werke IV, S. 55.}\endgroup, die er schon 1825 und 1826 der Göttinger Sozietät vorgelegt hatte; endlich 1829 die \textit{Principia generalia theoriae figurae fluidorum in statu aequilibri}\begingroup\GaussNewcommand{\thefootnote}{4}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotetext{Werke V, S. 29.}\endgroup{} und 1832 die \textit{Theoria residuorum biquadraticorum, Commentatio} II\begingroup\GaussNewcommand{\thefootnote}{5}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{5)}\footnotetext{Werke II, S. 93.}\endgroup.

Daneben laufen noch dauernd seine Rechnungen zur Landesvermessung, die sich im wesentlichen bis in das Jahr 1838 hinauszogen, wenn er auch selbst an den praktischen Messungen nicht mehr teilnahm; auch wurde er 1829 zum Mitgliede der Kommission für die Hannoversche Mass- nnd Gewichtsregulierung ernannt.

Astronomische Arbeiten treten damit ganz in den Hintergrund und die grossen Instrumente der Göttinger Sternwarte wurden wenig von ihm benutzt. Die oben auf Seite 130 angegebenen Beobachtungsreihen nach dem Jahre 1827, seit
\clearpage\SourceLeaf{540}\HistoricalHead{143}{R}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad 7. PERIODE, LETZTE BEOBACHTUNGEN.}
\noindent der Bestimmung des Breitenunterschiedes zwischen Göttingen und Altona, sollten vielleicht zur schärferen Bestimmung der Eigenbewegung einiger Sterne dienen, da er in dem Briefe an \textsc{Bessel} vom 15. November 1822 äusserte, er wolle seine Untersuchungen über die Bewegung der Sonne erst wieder vornehmen, wenn er selbst alle beobachteten Eigenbewegungen neu bestimmt haben würde\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. oben S. 138.}\endgroup. Aber auch dieser Plan ist nicht zur Durchführung gekommen. Der Briefwechsel mit \textsc{Bessel} ruhte monatelang, zuweilen über ein Jahr gänzlich. Doch liegen auch aus dieser Zeit Beobachtungen von Planeten und Kometen vor, die \textsc{Gauss} gelegentlich ausführte, und die teils von ihm selbst veröffentlicht und Werke VI abgedruckt, teils erst Werke XI, 1 aus dem Nachlass oder dem Briefwechsel bekannt gemacht sind. Häufig beobachtete er Ceres, Pallas und die meisten Kometen.

Wenn diese Zeit auch im ganzen eine sehr reiche Ausbeute an wichtigen Untersuchungen hervorbrachte, so drückt sich in den Briefen an \textsc{Schumacher} und \textsc{Olbers} doch immer wieder, wie schon früher, seine Unzufriedenheit aus, wohl dadurch hervorgerufen, dass infolge der Zersplitterung kein ruhiges ungestörtes Arbeiten möglich war und so vieles liegen bleiben musste. Ausserdem drückte auf seine Stimmung die Krankheit seiner zweiten Frau, die schon im Jahre 1823 kränklich und seit 1826 schwer leidend war; sie starb im September 1831.

Im März 1832 schreibt \textsc{Gauss} an \textsc{Schumacher}, dass er sich mit der Theorie des Erdmagnetismus beschäftige, und dieses Gebiet ist es nun, das ihn in Gemeinschaft mit \textsc{Wilhelm Weber} in den nächsten Jahren in Anspruch nimmt. Es ist daher aus dieser Zeit noch weniger über \textsc{Gauss}' astronomische Tätigkeit zu berichten. 1836/37 raubte ihm die Hannoversche Mass- und Gewichtsregulierung einen grossen Teil seiner Zeit. Der Briefwechsel, im besonderen mit \textsc{Olbers}, handelt nun vorzugsweise von persönlichen Angelegenheiten, umsomehr als auch \textsc{Olbers}, der 1840 starb, seines vorgerückten Alters wegen nicht mehr beobachtete.

Am 31. August 1834 starb \textsc{Gauss}' langjähriger Gehilfe \textsc{Harding}; sein Nachfolger wurde Dr. \textsc{Goldschmidt}, der sich bereits an den magnetischen Beobachtungen beteiligt hatte und späterhin auf der Sternwarte auch eine Reihe von Planeten- und Kometenbeobachtungen ausführte.
\clearpage\SourceLeaf{541}\HistoricalHead{144}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
In seinem hohen Alter kehrte \textsc{Gauss} nochmals zur Benutzung des \textsc{Reichenbach}schen Meridiankreises zurück. Das \textit{Tagebuch} des \textsc{Reichenbach}schen Kreises weist vom 6. März bis zum 28. Juni 1846 noch 21 Beobachtungstage auf, an denen \textsc{Gauss} eine neue Untersuchung der Instrumentalfehler des Kreises\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. Werke XI, 1, S. 351 f.}\endgroup{} vornahm und sehr häufig den Polarstern zu einer Neubestimmung der Fadenabstände, sowie einige wenige Hauptsterne beobachtete. Mit dem letzteren Datum schliesst das \textit{Tagebuch}. Jedoch beobachtete er nach Ausweis des \textit{Beobachtungsbuches} Pc (24) vom 4. Juli 1846 bis zum 27. Juni 1851, zuletzt 74 Jahre alt, nochmals die meisten der früher beobachteten Fundamentalsterne --- mehrere davon 10 bis 20 mal --- und einige andere Sterne. Ausserdem schloss er die Planeten Venus und Merkur an und beobachtete die neuentdeckten Planeten Metis (\textsc{Grahams} Planet), Parthenope, Victoria, Iris, Flora und den Neptun. Die letzteren Beobachtungen hat er auch veröffentlicht; sie sind Werke VI abgedruckt.

Auch die Sonnenfinsternisse vom 8. Oktober 1848 und vom 28. August 1851 beobachtete er noch; die letztere\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Ebenda, S. 479.}\endgroup{} ist wohl seine letzte Beobachtung gewesen.

\begin{center}\rule{12em}{0.4pt}\end{center}
\clearpage\SourceLeaf{542}\NoSourceHead\HistoricalFoot{\textbf{Gauss' Werke XI/2, Abh. 3.}}{}
\begin{center}
\includegraphics[height=.36\textheight,keepaspectratio]{orig_XI2_s0542_alte_sternwarte_1773.png}\\[6pt]
Die alte Sternwarte in Göttingen im Jahre 1773.\\
{\small Nach einem Stich von J. P. \textsc{Kaltenhofer}.}
\end{center}
\vfill
\begin{center}
\includegraphics[height=.36\textheight,keepaspectratio]{orig_XI2_s0542_neue_sternwarte_1816.png}\\[6pt]
Die neue Sternwarte in Göttingen, vollendet 1816.\\
{\small Nach einem Stich von E. \textsc{Wagner} (Zeichnung von E. \textsc{Hornemann}).}
\end{center}
\vfill
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{544}\NoSourceHead\HistoricalFoot{XI\,2 Abh.\ 3.}{19}
\begin{center}\textbf{Zweiter Abschnitt.}\end{center}
\begin{center}\textbf{Theoretische Astronomie}\footnotemark[1]\textbf{).}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnotetext[1]{Durchgesehener Abdruck aus Heft VII der \textit{Materialien für eine wissenschaftliche Biographie von Gauss}, 1918.}\endgroup
\begin{center}\textls[120]{Einleitendes}.\end{center}
\textsc{Gauss}' Bestreben, »seinen Untersuchungen die Form vollendeter Kunstwerke zu geben« und »nie eine Arbeit zu veröffentlichen, bevor diese eine durchaus vollendete Form erhalten hatte«\footnotemark[2]) ist auch die Ursache, dass er von den zahlreichen von ihm geplanten, grundlegenden und den Gegenstand erschöpfenden astronomischen Werken nur eines, die \textit{Theoria motus corporum coelestium in sectionibus conicis solem ambientium}, Hamburg 1809, seinen Zeitgenossen geschenkt hat. In ihm behandelt er, soweit es die Bestimmung einer Bahn aus den Beobachtungen betrifft, ausschliesslich die elliptische und die hyperbolische Bewegung. Vielleicht mag er mit Rücksicht darauf, dass \textsc{Olbers}\footnotemark[3]( die Aufgabe der parabolischen Bahnbestimmung mit Erfolg gelöst hatte, die weitere Durchführung seiner Untersuchungen über diesen Gegenstand einstweilen zurückgestellt haben. Jedenfalls hat er hierüber nur die Abhandlung \textit{Observationes cometae secundi A. 1813 in observatorio Gottingensi factae, adiectis nonnullis adnotationibus circa calculum orbitarum parabolicarum}, Göttingen 1813\footnotemark[4]) veröffentlicht, in der er sich ausdrücklich auf das \textsc{Olbers}sche Werk bezieht. Und doch beabsichtigte er, auch hier ein grosses grundlegendes Werk zu schaffen, wie unter anderem aus der von \textsc{Lindenau} im November 1815 verfassten Einleitung zu der »Zeitschrift für Astronomie, herausgegeben von \textsc{Lin}-
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnotetext[2]{\textsc{Sartorius v. Waltershausen}, \textit{Gauss zum Gedächtnis}, Leipzig 1856, S. 82.}\footnotetext[3]{\textit{Über die leichteste und bequemste Methode, die Bahn eines Kometen zu berechnen}, Weimar 1797 (\textsc{Wilhelm Olbers}, \textit{Sein Leben und seine Werke}, Band I, herausgegeben von C. \textsc{Schilling}, Berlin 1894).}\footnotetext[4]{Werke VI, S. 25.}\endgroup
\clearpage\SourceLeaf{545}\HistoricalHead{146}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS}
\noindent\textsc{denau} und \textsc{Bohnenberger}, Erster Band«, hervorgeht, wo es (S. 46) heisst: »\textsc{Gauss} hat neuerlich beinahe die ganze Kometentheorie umgearbeitet, neue Tafeln entworfen, und wir haben ein eigentümliches Werk darüber von ihm zu erwarten, was wohl nichts zu wünschen übrig lassen wird.« Die Vorarbeiten für dieses Werk, die sich im Nachlass vorgefunden haben, sind Werke VII, 1906, S. 323---373, zusammengestellt.

Ebenso hat die gewaltige Arbeit, die \textsc{Gauss} bei der Berechnung der Störungen der Pallas geleistet hat, erst bei der Veröffentlichung des VII. Bandes seiner Werke im Jahre 1906 der astronomischen Welt zugänglich gemacht werden können. Trotz sorgfältiger Durchsicht und Bearbeitung des Nachlasses wird natürlich nicht erwartet werden können, dass die ganze Fülle von Gedanken und Kunstgriffen, die \textsc{Gauss} hier zur Anwendung brachte, damit ans Tageslicht gezogen ist, umsomehr als ausser dem Text der im VII. Band, S. 439f. abgedruckten \textit{Exposition d'une nouvelle méthode de calculer les perturbations planétaires} der gesamte auf Pallas bezügliche Nachlass fast nur aus einer nahezu unübersehbaren Zahl von Blättern mit Rechnungen, ohne jeden erläuternden Text besteht. Die eigentliche Berechnung der Störungen, die bis auf einen kleinen Rest der Marsstörungen von \textsc{Gauss} ganz durchgeführt worden ist, hat sich zwar vollständig aufklären und veröffentlichen lassen, aber über die tiefer liegenden Überlegungen von \textsc{Gauss} und über die Gründe, warum er seine Entwicklungen überall gerade in der vorliegenden Art und Weise gemacht hat, sowie über andere Einzelheiten lassen sich mit Sicherheit keine Schlüsse ziehen. Daher kann man, wie auf vielen auf anderen Gebieten, so auch hier, nur an der Hand des Nachlasses, nicht aber aus den gedruckten Abhandlungen allein ein Bild von der Entwicklung der \textsc{Gauss}schen Arbeiten gewinnen. Was man darüber vermuten kann, wird weiter unten bei der eingehenden Besprechung dieser Arbeiten gesagt werden.

\begin{center}\rule{.2\textwidth}{.4pt}\end{center}

Der Beginn der Periode von \textsc{Gauss}' eingehendster Beschäftigung mit astronomischen Untersuchungen wird durch die Entdeckung des Planeten Ceres im Jahre 1801 eingeleitet. Doch hatte er sich schon vorher vielfach mit kleineren oder grösseren astronomischen Problemen beschäftigt; über seine frühzeitig angestellten astronomischen Beobachtungen ist im ersten Abschnitt dieses Aufsatzes \textit{Praktische und sphärische Astronomie} berichtet worden.
\clearpage\SourceLeaf{546}\HistoricalHead{147}{R}{THEORETISCHE ASTRONOMIE. EINLEITENDES.}\HistoricalFoot{}{19*}
In der \textit{Scheda} Aa vom Jahre 1798, die mit der \textit{Scheda prima de curva lemniscata} beginnt, steht auf S.~16 die Überschrift \textit{Scheda secunda de motu cometarum.} Darauf folgen aber die Differentialgleichungen des Zweikörperproblems mit Bezeichnungen, die sich auf die Erde beziehen und aus denen \textsc{Gauss} das Flächenintegral und einige weitere Beziehungen ableitet, ohne auf die Theorie der Kometenbahnen einzugehen. Da er aber in der \textit{Tagebuch}notiz Nr. 94 vom Juli 1798\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup) sagt »Cometarum theoriam perfectiorem reddidi«, so mag er in dieser Zeit einige weitergehende Entwickelungen über die parabolische Bewegung gemacht haben, die er dann nicht weiter ausgebaut hat und über die keine Aufzeichnungen erhalten sind. In der \textit{Scheda} Ac sehen wir ihn Ende 1799 oder Anfang 1800 mit dem Studium der oben genannten \textsc{Olbers}schen Abhandlung über die Bahnbestimmung der Kometen beschäftigt, und in der \textit{Scheda} Ae vom Sommer 1800 findet man mehrere ganz vereinzelte Notizen, die darauf hinweisen, dass er sich schon zu jener Zeit mit dem Studium einzelner Werke der theoretischen Astronomie, im besonderen auch der Mechanik des Himmels beschäftigt hatte. Während seiner Studienzeit in Göttingen 1795---1798 hatte er nach Ausweis der Verzeichnisse der Göttinger Universitätsbibliothek von dieser ausser den bereits oben S.~8 angegebenen, noch folgende astronomische Werke entliehen: \textsc{Clairaut}, \textit{Théorie de la Lune}; \textsc{Lagrange}, \textit{Mécanique analytique}; \textsc{Newton}, \textit{Opera omnia}\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup).
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Werke X, 1, S. 536.}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Die \textit{Principia} \textsc{Newtons} hatte \textsc{Gauss} schon 1794 erworben.}\endgroup

\bigskip\Needspace{6\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-546b}{}\HistoricalHead{147}{R}{THEORETISCHE ASTRONOMIE. EINLEITENDES.}
\begin{center}\textbf{1. Theorie des Mondes.}\end{center}

Die erste grössere Arbeit auf astronomischem Gebiete, die \textsc{Gauss} unternommen hat, ist die Bearbeitung der Theorie des Mondes, die sich im Nachlass auf zusammengehefteten Blättern befindet, in den Werken Band VII, 1906, S.~613f. abgedruckt ist und nach der \textit{Tagebuch}notiz Nr. 120\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup) (»Theoriam motus Lunae aggressi sumus«) aus dem August 1801 stammt.
\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{Werke X, 1, S. 562.}\endgroup

Bis zum Jahre 1788 waren zur Berechnung der Ephemeriden des \textit{Nautical Almanac} die \textsc{Mayer}schen Mondtafeln\begingroup\GaussNewcommand{\thefootnote}{4}\footnotemark\endgroup) im Gebrauch. Indessen war \textsc{Mason}
\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotetext{\textit{Tabulae motuum Solis et Lunae novae et correctae,} London 1770. --- \textsc{T. Mayer} hatte zuerst seine \textit{Novae tabulae motuum Solis et Lunae} in den Comm. Soc. scient. Gott., Göttingen, 1752 veröffentlicht, diese}\endgroup
\clearpage\SourceLeaf{547}\HistoricalHead{148}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}%
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent sodann weiter verbessert und die verbesserten Tafeln 1755 zum Wettbewerb um den für die Längenbestimmung vom Board of Longitude ausgesetzten Preis nach London geschickt. Die Entscheidung über den Preis zog sich in die Länge; T. \textsc{Mayer} starb 1762 und seine Witwe sandte seine Handschriften, die eine weitere Verbesserung der Tafeln enthielten, ebenfalls nach London. Dort wurde seine \textit{Theoria Lunae iuxta systema Newtonianum} 1767, und die eigentlichen Tafeln \textit{Tabulae motuum Solis et Lunae novae et correctae} 1770 gedruckt. Die Witwe erhielt einen Teil des Preises. --- Vergl. R. \textsc{Wolf}, \textit{Geschichte der Astronomie,} München 1877, S. 497.}\endgroup
\noindent vom Board of Longitude beauftragt worden, sie weiter zu verbessern, und seit 1789 traten daher die \textsc{Mason}schen Tafeln\footnotemark[1]\footnotetext[1]{\textsc{Charles Mason}, \textit{Tob. Mayers Lunar tables improved,} London 1787. --- Vergl. auch \textsc{Lalande}, \textit{Astronomie} II, 3. Ausgabe, Paris 1792, S. 175.} an die Stelle der ursprünglichen \textsc{Mayer}schen. Da sich bald das Bedürfnis einer weiteren Verbesserung der Tafeln fühlbar machte, so stellte die Pariser Akademie im Jahre 1798 die Preisaufgabe\footnotemark[2]\footnotetext[2]{Monatl. Corr. 1800, Mai, S. 541.}:

»Aus einer grossen Anzahl der besten, zuverlässigsten alten und neuen Mondbeobachtungen, wenigstens 500 an der Zahl, die Epochen der mittleren Länge des Apogäums und des aufsteigenden Knotens der Mondbahn zu bestimmen.«

\textsc{Bürg} bearbeitete\footnotemark[2] diese Aufgabe, indem er mehr als 3000 Beobachtungen benutzte, die er mit den \textsc{Mayer}schen Mondtafeln verglich, und indem er auch sonst über den Rahmen der gestellten Preisaufgabe hinausging. Er erhielt, ebenso wie \textsc{Bouvard}, der auch eine Abhandlung eingereicht hatte, den Preis im Jahre 1800. \textsc{Bürg} setzte seine Untersuchungen über die Mondbewegung fort, und auch \textsc{Laplace} begann um diese Zeit, seine Mondtheorie zu schaffen. Im Jahre 1800 setzte das Pariser Bureau des Longitudes einen neuen Preis\footnotemark[3]\footnotetext[3]{Ebenda, August, S. 165.} aus für die Erfüllung folgender Bedingungen:

»1) Aus der Vergleichung einer grossen Anzahl guter Beobachtungen den Wert der Koeffizienten der Mondungleichheiten auf das genaueste zu bestimmen und für die Länge, für die Breite und für die Parallaxe dieses Gestirns genauere und vollständigere Formeln zu geben als diejenigen sind, auf welchen die bisher gebrauchten Mondtafeln beruhen.

2) Aus diesen Formeln Mondtafeln mit einer hinlänglichen Bequemlichkeit und Sicherheit für die Berechnung zu entwerfen.«

Die Erteilung des Preises war an keinen Zeitpunkt gebunden.
\endgroup
\clearpage\SourceLeaf{548}\HistoricalHead{149}{R}{THEORETISCHE ASTRONOMIE.\quad THEORIE DES MONDES.}
Vielleicht ist hierin der Anlass zu suchen, dass \textsc{Gauss} die Bearbeitung der Mondtheorie in Angriff nahm. Er leitete als Fundamentalgleichungen die Differentialgleichungen des reziproken kurtierten Radiusvektors, der mittleren Länge (oder der Zeit) und der Tangente der Breite ab und benutzte die wahre Länge als unabhängige Veränderliche. Seine Fundamentalgleichungen sind also ähnlich denen von \textsc{Clairaut}\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{\textsc{Clairaut}, \textit{Théorie de la Lune,} St.\,Petersburg 1752, 1765.}\endgroup, d'\textsc{Alembert}\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{D'\textsc{Alembert}, \textit{Recherches sur différents points importants du système du monde,} Paris, I.---III. Band, 1754---1756.}\endgroup{} und den später von \textsc{Laplace}\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{\textsc{Laplace}, \textit{Mécanique céleste,} Tome III., Livre VII, Paris 1802.}\endgroup, \textsc{Plana}\begingroup\GaussNewcommand{\thefootnote}{4}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotetext{\textsc{Plana}, \textit{Théorie du mouvement de la Lune,} Turin 1832.}\endgroup{} u.~a. aufgestellten, nicht aber den \textsc{Euler}schen\begingroup\GaussNewcommand{\thefootnote}{5}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{5)}\footnotetext{\textsc{Euler}, \textit{Opuscula varii argumenti,} Berlin 1746\,; \textit{Theoria motus Lunae exhibens omnes eius inaequalitates,} Petersburg 1753 und \textit{Theoria motuum Lunae nova methodo pertractata,} Petersburg 1772.}\endgroup.

Die Integration wird durch Annäherungen ausgeführt, bei denen die Entwicklungen nach Potenzen der Exzentrizität und der Tangente der Neigung fortschreiten. Die Integrationsdivisoren entwickelt \textsc{Gauss} nach Potenzen des Verhältnisses der mittleren Bewegungen von Mond und Erde. Die Form, die die Resultate dadurch erhalten, stimmt also im wesentlichen mit denen der späteren \textsc{Plana}schen Theorie\begingroup\GaussNewcommand{\thefootnote}{4}\footnotemark\endgroup) überein. Das Ergebnis der ersten Annäherung vergleicht \textsc{Gauss} mit den Werten von \textsc{Tobias Mayer}. Indessen hat er die ganze Arbeit bald wieder aufgegeben und nur die Berechnung der Breitenstörungen durchgeführt; sie ist offenbar plötzlich abgebrochen worden, wofür sich die Erklärung aus der Einleitung zur \textit{Theoria motus} und aus einem Briefe an \textsc{Schumacher} vom 23. Januar 1842 ergibt, in dem es heisst: »Eben im Sommer 1801 hatte ich mir vorgesetzt, ähnliche Arbeit über den Mond auszuführen; aber kaum hatte ich die theoretischen Vorarbeiten angefangen (denn diese sind es, auf welche in der Vorrede meiner \textit{Theoria motus Corporum Coelestium} angespielt wird), als das Bekanntwerden von \textsc{Piazzis} Ceresbeobachtungen mich in eine ganz andere Richtung zog.« Die in diesem Briefe erwähnte Stelle aus der Vorrede zur \textit{Theoria motus} sehe man im Abdruck des \textit{Tagebuchs} bei der Nr. 119, Werke X, 1, S. 561.

Über den Fortschritt der Untersuchungen von \textsc{Laplace} und \textsc{Bürg} finden sich ausführliche Berichte in der Monatl. Corr. 1800---1802 und dies mag dazu beigetragen haben, dass \textsc{Gauss} auch späterhin seine Arbeit anscheinend
\clearpage\SourceLeaf{549}\HistoricalHead{150}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent nicht wieder zur Hand genommen hat. \textsc{Laplaces} Ergebnisse erschienen 1802 im dritten Bande der \textit{Mécanique céleste}; \textsc{Bürg} erhielt 1803 den neuen Preis, während der Druck seiner Mondtafeln\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{J. T. \textsc{Bürg}, \textit{Tables de la Lune in den Tables astronomiques publiées par le Bureau des Longitudes de France}, Prémière Partie, à Paris, chez Courcier, 1806.}\endgroup{} sich bis zum Jahre 1806 hinzog. Im Jahre 1803 hat \textsc{Gauss} in der \textit{Scheda} Am die Ergebnisse von \textsc{Laplaces} Untersuchungen aus der \textit{Mécanique céleste} (Band III) herausgeschrieben und einige Notizen dazu gemacht, die sich auf die Tafeln von \textsc{Mason} und auf die bis dahin bekannt gewordenen Ergebnisse von \textsc{Bürgs} Untersuchungen zu beziehen scheinen.

\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-549b}{}\HistoricalHead{150}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent\textbf{II. Bahnbestimmung aus drei oder vier Beobachtungen (im besonderen Theoria motus).}
\begin{center}1. \textls[120]{Die Entdeckung der Ceres.}\end{center}
Die von \textsc{Piazzi} in Palermo am 1. Januar 1801 gemachte Entdeckung der Ceres wurde erst im Mai durch die deutschen Zeitungen bekannt und die ersten genaueren Nachrichten darüber gab das Juni-Heft der \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmelkunde}, die v. \textsc{Zach}, Oberstleutnant und Direktor der Sternwarte Seeberg bei Gotha, seit dem Jahre 1799 herausgab und die als Sammelpunkt wichtiger neuer geographischer und astronomischer Nachrichten diente. \textsc{Piazzi} hatte am 24. Januar 1801 einen Brief an Professor \textsc{Bode}, Direktor der Berliner Sternwarte, und zu gleicher Zeit an \textsc{Oriani} in Mailand und auch an \textsc{Lalande} in Paris gerichtet, in dem er mitteilt, dass er einen sehr kleinen Kometen ohne Nebel und Schweif im Sternbilde des Stiers entdeckt habe\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Monatl. Corr. 1801, Juni, S. 604.}\endgroup. Im Februar berichtete \textsc{Lalande} darüber zwar an v. \textsc{Zach}, ohne aber den näheren Ort am Himmel anzugeben, sodass v. \textsc{Zach} auf weitere Nachricht wartete. Die Briefe von \textsc{Piazzi} an \textsc{Oriani} und \textsc{Bode} gelangten erst im April an ihre Bestimmungsorte --- der an \textsc{Bode} war 71 Tage unterwegs ---, während \textsc{Piazzi} das Objekt nur bis zum 11. Februar hatte verfolgen können. In seinen Briefen gab \textsc{Piazzi} nur zwei beobachtete Örter vom 1. und 23. Januar an, roh auf ganze Minuten abgerundet, und bemerkte nur noch, dass vom 10. auf den 11. Januar die rückläufige Bewegung in die rechtläufige übergegangen sei; im übrigen fügte er in seinem Briefe an
\clearpage\SourceLeaf{550}\HistoricalHead{151}{R}{THEORETISCHE ASTRONOMIE.\quad ENTDECKUNG DER CERES.}
\noindent\textsc{Oriani} hinzu, er habe die Vermutung, dass es sich um einen Planeten handele, während er in den Briefen an \textsc{Bode} und \textsc{Lalande} nur von einem Kometen spricht.

Beide, \textsc{Bode} sowohl wie \textsc{Oriani}, gaben die Nachricht sogleich an v. \textsc{Zach} weiter, der dann in dem erwähnten Hefte der Monatlichen Correspondenz einen ausführlichen Artikel \textit{Über einen zwischen Mars und Jupiter längst vermuteten, nun wahrscheinlich entdeckten neuen Hauptplaneten unseres Sonnensystems} brachte, während \textsc{Bode} die Entdeckung der Kgl. Preussischen Akademie der Wissenschaften mitteilte und für die Bekanntmachung in einigen Zeitungen sorgte.

v. \textsc{Zach} hatte gerade im September 1800 bei Gelegenheit einer »kleinen astronomischen Reise nach Celle, Bremen und Lilienthal«, über die er in den Heften der Monatlichen Correspondenz der Jahre 1800 bis 1801 ein ausführliches \textit{Tagebuch} veröffentlichte, mit fünf anderen Astronomen (\textsc{Schröder}, \textsc{Harding}, \textsc{Olbers} und wahrscheinlich v. \textsc{Ende} und \textsc{Gildemeister}), die sich in Lilienthal trafen, beschlossen, »eine geschlossene Gesellschaft von 24 praktischen, in ganz Europa verbreiteten Astronomen« zu gründen\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Monatl. Corr. 1801, Juni, S. 602.}\endgroup, die sich das Aufsuchen des zwischen Mars und Jupiter vermuteten Planeten durch gleichzeitige Verbesserung der Sternverzeichnisse angelegen sein lassen sollten. Auch \textsc{Piazzi} befand sich unter den 24 ausgewählten Astronomen, hatte aber die Einladung, an der Gesellschaft teilzunehmen, noch nicht erhalten\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Ebenda, S. 603.}\endgroup. \textsc{Bode} sowohl wie \textsc{Oriani} hielten daher gleich an der Auffassung fest, dass das neue Objekt ein Planet sei, der sich zwischen Mars und Jupiter bewegt, und auch v. \textsc{Zach} trat natürlich dieser Auffassung bei, umsomehr als die oberflächliche Berechnung einer Kreisbahn darauf hindeutete. v. \textsc{Zach} versuchte eine etwas schärfere Berechnung einer Kreisbahn, die ihm eine merkwürdige Ähnlichkeit mit der Bahn des Kometen von 1770 zu zeigen schien\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{Ebenda, S. 614; es handelt sich um den Kometen 1770 I (Nr. 102 des \textsc{Galle}schen Verzeichnisses); die halbe grosse Axe ist aber das einzige Element, das bei beiden Bahnen Ähnlichkeit zeigt.}\endgroup, so dass er sich fragte, ob beide Objekte nicht vielleicht identisch seien; gewisse Zweifel an der Natur des neuen Planeten bestanden also immer noch: \textsc{Piazzi} spricht in einem späteren Briefe von ihm als von einem Kometen und auch die Pariser Astronomen scheinen der gleichen Ansicht gewesen zu sein und daher weniger Wert auf die Entdeckung gelegt zu haben\begingroup\GaussNewcommand{\thefootnote}{4}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotetext{Monatl. Corr. 1801, Juli, S. 56---57.}\endgroup.
\clearpage\SourceLeaf{551}\HistoricalHead{152}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\textsc{Bode} hatte inzwischen an \textsc{Piazzi} mit der Bitte um genaue Mitteilung seiner Beobachtungen geschrieben, erhielt aber zunächst keine befriedigende Antwort. Es entspann sich ein eingehender Briefwechsel über \textsc{Piazzis} Entdeckung zwischen \textsc{Bode}, v. \textsc{Zach}, \textsc{Olbers}, der die Nachricht aus der Zeitung erfahren hatte, und \textsc{Burckhardt} in Paris, wohin \textsc{Piazzi} endlich in einem weiteren Brief an \textsc{Lalande}, der in Paris am 31. Mai eintraf, seine Beobachtungen genauer mitgeteilt hatte, aber mit der Bitte, sie vorläufig nicht zu veröffentlichen; den deutschen Astronomen teilte sie \textsc{Burckhardt} unter der gleichen Bedingung mit. Auf Grund der genaueren Beobachtungen berechnete \textsc{Burckhardt} auch schon eine Ellipse; seine Versuche, die Beobachtungen durch eine Parabel darzustellen, scheiterten. Die entsprechenden Elemente sind im Juliheft der Monatlichen Correspondenz mitgeteilt, in der v. \textsc{Zach} in allen Monatsheften \textit{Fortgesetzte Nachrichten über einen} .\ .\ .\ .\ \textit{neuen Hauptplaneten} gab.

Die vollständigen Beobachtungen von \textsc{Piazzi} vom 1. Januar bis 11. Februar 1801 wurden endlich im Septemberhefte der Monatl. Correspondenz veröffentlicht, nachdem sie \textsc{Piazzi} mit einigen Verbesserungen an \textsc{Bode}, \textsc{Lalande} und \textsc{Oriani} geschickt hatte, und gelangten so auch in die Hände von \textsc{Gauss}.

Im Oktoberheft der Monatl. Corr. sagt v. \textsc{Zach}, dass gegen Mitte August bis Ende September 1801 nun von fast allen Astronomen Versuche gemacht wurden, den aus den Strahlen der Sonne wieder austretenden Planeten aufzufinden, aber ohne Erfolg; es herrschte auch allgemein in dieser Zeit schlechte Witterung. Die von \textsc{Burckhardt} berechnete elliptische Bahn war unsicher, nicht so sehr deswegen, weil das beobachtete Bahnstück ziemlich klein war, was damals von den Astronomen als die Hauptschwierigkeit\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. \textit{Theoria motus}, Einleitung, Werke VII, S. 7.}\endgroup{} empfunden wurde, sondern deswegen, weil er von einer willkürlichen Annahme über die Lage des Perihels ausging. Die Aufgabe, eine noch völlig unbekannte Planetenbahn aus den Beobachtungen zu bestimmen, war bisher nur beim Uranus aufgetreten, und hier konnte man zunächst eine Kreisbahn rechnen und sodann mit Hilfe entfernt liegender früherer Beobachtungen von \textsc{Flamsteed} 1690 und \textsc{Tobias Mayer} 1756, die \textsc{Bode} auffand, die Bahn genauer bestimmen. \textsc{Olbers}, der ebenfalls mit wenig Aussicht auf Erfolg die Berechnung einer
\clearpage\SourceLeaf{552}\HistoricalHead{153}{R}{THEORETISCHE ASTRONOMIE.\ \ ENTDECKUNG DER CERES.}\HistoricalFoot{XI\,2 Abh.\ 3.}{20}
\noindent elliptischen Bahn begonnen hatte, empfiehlt, der Vorausberechnung eine Kreisbahn zugrunde zu legen, deren Elemente er auch angibt; denn: »War der neue Planet vor dem 1. Januar durch sein Aphelium gegangen, so vermehrt sich seine heliozentrische Geschwindigkeit immer, und auch seine geozentrischen Längen müssen im August und September grösser sein, als nach der Kreis-Hypothese. Ist er aber im Februar durch sein Perihelium gegangen, so hat sich nachmals die heliozentrische Geschwindigkeit vermindert und seine geozentrischen Längen müssen im August und September kleiner sein, als nach der Kreis-Hypothese. Weil man nun nicht wissen kann, welcher von beiden Fällen eintritt, so ist es zur künftigen Aufsuchung des Gestirns sicherer, die aus der Kreis-Hypothese gefolgerten Örter zugrunde zu legen, die von den wahren nicht sehr abweichen können, und die unter beiden möglichen Fällen das Mittel halten«\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Monatl. Corr. 1801, Oktober, S. 367.}\endgroup. \textsc{Olbers}, wie auch \textsc{Burckhardt} nahmen fälschlich an, dass der Planet zur Zeit seiner Entdeckung nicht weit entweder vom Perihel oder vom Aphel gestanden, während \textsc{Gauss} später zeigte, dass er sich nahezu zwischen beiden befunden habe\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{A. a. O., 1801, Dezember, S. 639, Werke VI, S. 201.}\endgroup.

\textsc{Piazzi} verfasste eine kleine Schrift\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textit{Risultati delle Osservazioni della nuova Stella scoperta il di’ 1 Gennajo all’ Osservatorio Reale di Palermo,} Palermo 1801.}\endgroup, in der er über die erste Entdeckung und die weiteren Beobachtungen eingehende Mitteilungen machte und auch, ausser einer von ihm selbst berechneten Kreisbahn, die ihm durch \textsc{Oriani} zugesandten, von den anderen Astronomen berechneten Bahnen angibt. Der Schrift ist auch ein nochmals verbessertes Verzeichnis seiner Beobachtungen beigefügt. Im Novemberheft der Monatl. Corr. gibt v. \textsc{Zach} einen ausführlichen Auszug aus dieser Schrift, »welche wahrscheinlich nicht so leicht und nicht so bald in den deutschen \SourceUncertain{Buchhandel}{Büchhandel} kommen dürfte«, und druckt auch die verbesserten Beobachtungen ab, die ausser kleineren Änderungen eine Verbesserung der Rektaszension des 11. Februar um \(15''\) gegenüber den im Septemberheft abgedruckten Beobachtungen enthalten\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Vergl. oben S. 17.}\endgroup.

Mit Rücksicht auf \textsc{Olbers}’ erwähnten Vorschlag, die Vorausberechnung zur Wiederauffindung des Planeten auf eine Kreisbahn zu gründen, berechnete
\clearpage\SourceLeaf{553}\HistoricalHead{154}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent v. \textsc{Zach} eine Ephemeride\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Monatl. Corr. 1901, November, S. 578---581.}\endgroup{} für November und Dezember, um »dadurch allen Astronomen und Liebhabern der Sternkunde, die sich mit der Aufsuchung des Gestirns beschäftigen wollen, einen kleinen Dienst zu erweisen.«

\bigskip
Inzwischen hatte sich \textsc{Gauss}, der die Monatl. Corr. in Braunschweig erhielt\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Gauss}' Exemplare der Monatl. Corr. aus den Jahren 1800---1813 befinden sich in der \textsc{Gauss}-Bibliothek auf der Göttinger Sternwarte und enthalten manche handschriftliche Eintragungen von seiner Hand.}\endgroup, im Stillen an die Arbeit gemacht; das Interesse für den neuen Planeten veranlasste ihn, seine Mondtheorie und seine rein mathematischen Untersuchungen liegen zu lassen\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Vergl. den Abdruck des \textit{Tagebuchs}, Werke X, 1, S. 561---563 und oben S. 149.}\endgroup. In seinem \textit{Tagebuch} finden sich aus dem Jahre 1801 die Notizen Nr. 119: »Methodus nova simplicissima expeditissima elementa orbitarum corporum coelestium investigandi; --- Brunsv[igae, 1801]«, Sept. m[edio] und Nr. 121: »Formulas permultas novas in Astronomia Theorica utilissimas eruimus. --- 1801 Mense Octobr.«

Die ältesten im Nachlass (\textit{Schedae} Ag, Ah, \textit{Handbuch} Bb) vorhandenen Aufzeichnungen über die Ceres stammen erst aus dem Anfang des November und über \textsc{Gauss}' Untersuchungen in den ersten Wochen lässt sich daher keine volle Klarheit gewinnen. Einen Niederschlag der in der \textit{Tagebuch}notiz Nr. 121 genannten »Formulae permultae« mag das Werke XI, 1, S. 221\,ff. abgedruckte Stück aus dem \textit{Handbuch} Bb (November 1801) geben.

Man sieht aber soviel, dass \textsc{Gauss} sofort den Plan fasste, wirklich neue brauchbare Methoden zur Bahnbestimmung zu schaffen, und dass er dabei von dem Gedanken ausging, sich nicht auf Versuche nach der einen oder anderen Richtung und auf irgend welche hypothetischen Voraussetzungen zu beschränken, sondern systematisch eine Bahn zu finden, die sich so gut wie möglich an die Beobachtungen anschliesst: wenn die \textsc{Piazzi}schen Beobachtungen auch nur 41 Tage umfassen, so muss es doch eine Ellipse geben, die sie am besten darstellt und die geeignet ist, die zur Wiederauffindung vorausberechneten Örter möglichst nahe anzugeben. Es galt also, eine Ellipse zu finden, die von allen willkürlichen Voraussetzungen frei war, und auf den ersten Seiten des oben genannten \textit{Handbuchs} Bb vom November 1801 finden wir diese Aufgabe bereits vollständig gelöst, wenn auch in einer weniger vollkommenen Form, als in der \textit{Theoria motus}.
\clearpage\SourceLeaf{554}\HistoricalHead{155}{R}{THEORETISCHE ASTRONOMIE. GAUSS' ERSTE METHODEN DER BAHNBESTIMMUNG.}\HistoricalFoot{}{20*}
In einer kleinen Handschrift \textit{Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Planeten angewandten Methoden} hat \textsc{Gauss} seine ältesten Methoden zusammengestellt, und diese Handschrift hat er am 6. August 1802 an \textsc{Olbers} geschickt\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Vergl. die Briefe vom 6., 18. August, 11., 14., 21. September, 10. Oktober 1802, 29. Oktober, 2. November 1805 aus dem Briefwechsel zwischen \textsc{Gauss} und \textsc{Olbers}.}\endgroup, von dem er sie im November 1805 zurückerhielt. Kurz nach dem Erscheinen der \textit{Theoria motus} bekam sie v. \textsc{Lindenau}, vermutlich bei einem Besuch bei \textsc{Gauss}, zu Gesicht und veröffentlichte sie mit \textsc{Gauss}' Zustimmung in der Monatl. Corr. im September 1809\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Werke VI, S. 148.}\endgroup.

\bigskip
\begin{center}2. \textls[200]{Einleitendes über \textsc{Gauss}' Methoden der Bahnbestimmung.}\end{center}

Obwohl die Bestimmung der Bahn eines Himmelskörpers aus drei gegebenen Beobachtungen eine fest umschriebene Aufgabe ist, so ist doch bekanntlich eine explizite Lösung nicht durchführbar, weil die beobachteten Örter und die zu bestimmenden Elemente der Bahn in sehr verwickelten Beziehungen zu einander stehen. Man ist auf die Lösung der Aufgabe durch Annäherungen angewiesen und daher ist die Aufstellung einer fast unbegrenzten Anzahl von Methoden möglich, die durch mehr oder minder durchgreifende Unterschiede gekennzeichnet sind.

Man wird erwarten, dass \textsc{Gauss} das Gebiet, auf dem sich diese Methoden bewegen können, nach allen Richtungen hin durchforscht hat; man wird aber auch verstehen, dass er dies nicht sofort bei seinen ersten Bahnberechnungen hat durchführen können, da hier die numerische Bearbeitung des Einzelfalls drängte, damit die Bahn des neuen Planeten so bald als möglich mit ausreichender Genauigkeit zum Zweck der Wiederauffindung am Himmel bekannt wurde. So erklärt es sich, dass \textsc{Gauss}' erste Bahnberechnungen zwar auf einem wichtigen neuen Grundgedanken beruhen, dem die Willkürlichkeit älterer Methoden nicht mehr anhaftet, dass sie aber in der einzelnen Durchführung noch nicht die Vervollkommnung und Verfeinerung zeigen, wie die Methoden der \textit{Theoria motus}.

Dieser erste grundlegende Gedanke besteht in der Aufstellung einer Gleichung zwischen den Abständen des Planeten von der Sonne und von der Erde in der mittleren Beobachtung; es ist dies die im Folgenden mit 3) bezeich-
\clearpage\SourceLeaf{555}\HistoricalHead{156}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent nete Gleichung. Sie steht auf den Werke XI, 1, S. 222, abgedruckten ersten Seiten des \textit{Handbuchs} Bb als Gleichung I und findet sich wieder als Gleichung (7) des Artikels 6 in der soeben erwähnten \textit{Summarischen Übersicht}\footnote[1]{Werke VI, S. 158---159.}. \textsc{Gauss} sagt dort von ihr: »Diese Formel . . . ist der wichtigste Teil der ganzen Methode und ihre erste Grundlage« und schreibt in dem die Sendung an \textsc{Olbers} begleitenden Briefe vom 6. August 1802: »Der wesentlichste Punkt ist die Formel (7) im 6. Artikel, auf die ich vor beinahe einem Jahr auf einem ganz anderen Wege kam. Sie ist gewissermassen das Pendant zu der Ihrigen\footnote[2]{Nämlich der bekannten \textsc{Olbers}schen Beziehung zwischen den Abständen von der Erde im ersten und dritten Ort, Gleichung 6) auf S. 160. --- \textsc{Brdl}.} und man könnte sagen, dass beide ein zweites Differential brauchen; die Ihrige braucht die Veränderung der geozentrischen Geschwindigkeit, um das Verhältnis der Abstände, die meinige braucht die Veränderung der Richtung, um die Abstände selbst zu finden. Dass es ausser der Ihrigen Formel noch eine ähnliche geben müsse, hatte ich vor fünf Jahren geahnt, da ich zum erstenmal Ihre Bestimmung der Kometenbahn las; ich äusserte damals etwas darüber gegen den sel. \textsc{Lichtenberg}, der mich sehr aufmunterte, mich in die Untersuchung einzulassen, allein meine damaligen sehr eifrigen Beschäftigungen mit der höhern Arithmetik, sowie mit Untersuchungen aus einem andern Fache der Analyse\footnote[3]{Gemeint sind wohl die aus dem Jahre 1797 stammenden Untersuchungen über lemniskatische Funktionen; vergl. überhaupt die Nummern 50---82 des \textit{Tagebuchs} Werke X, 1, S. 509---525, in denen über \textsc{Gauss}' mathematische Untersuchungen während des Jahres 1797 berichtet wird. --- \textsc{Brdl}.}, worüber ich Ihnen in Zukunft einmal schreibe, brachten mir den Gegenstand bald wieder aus dem Sinne. Als ich im vorigen Jahre ganz unvermutet auf die Formel geriet, sah ich sogleich, von welchem Werte sie zur Abkürzung der ersten Annäherungsversuche bei einer von Hypothesen unabhängig sein sollenden\footnote[4]{Diese Worte bestätigen die oben ausgesprochene Vermutung, dass \textsc{Gauss} sogleich daran dachte, eine von willkürlichen Voraussetzungen freie Methode der Bahnbestimmung zu finden. --- \textsc{Brdl}.} Bestimmung der Bahn eines Himmelskörpers sein müsse. Glücklicherweise erhielt ich um die Zeit gerade die \textsc{Piazzi}schen Beobachtungen im Septemberheft der Monatl. Corr., an denen ich mich sogleich eine Probe der Methode zu machen entschloss. Die Verschiedenheit meiner Resultate von den vorhergegangenen bestimmte mich, sie bekannt zu machen, und die
\clearpage\endgroup
\clearpage\SourceLeaf{556}\HistoricalHead{157}{R}{THEORETISCHE ASTRONOMIE. GAUSS' ERSTE METHODEN DER BAHNBESTIMMUNG.}
\noindent ferneren Rechnungen, worin ich dadurch verwickelt wurde, veranlassten die fernere Ausbildung der Methode.«

In dem Briefe an \textsc{Olbers} vom 25. Mai 1802 sagt \textsc{Gauss}, dass er auf seine Fundamentalformel auf bizarrem Wege gekommen sei. Vielleicht darf man hiernach vermuten, dass er zuerst die streng geltenden Gleichungen aufgestellt hat, die sich im \textit{Handbuch} Bb\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke XI, 1, S. 222.}\endgroup{} neben den genähert geltenden finden.

Man wird wohl nicht fehlgehen in der Annahme, dass die Auffindung dieser Gleichung den Anlass zur \textit{Tagebuch}notiz\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke X, 1, S. 561.}\endgroup{} Nr. 119 »Methodus nova simplicissima expeditissima elementa orbitarum corporum coelestium investigandi, Brunsv[igae, 1801] Sept. m[edio]« gab, mit der auch die Zeitangabe im vorstehenden Briefe übereinstimmt.

\textsc{Olbers} richtete, nachdem er die \textit{Summarische Übersicht} gelesen, einige darauf bezügliche Fragen an \textsc{Gauss} und bemerkt im Briefe vom 11. September 1802: »Übrigens wird Ihnen die grosse Analogie Ihrer Hauptgleichung (7) mit der \textsc{La Place}schen (\textit{Mechanik des Himmels,} übersetzt von \textsc{Burckhardt}, I. Teil, S. 279 oder Mém. de l'Acad. Roy. de Paris 1780, S. 31) bekannt sein«\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textsc{La Place}, \textit{Mécanique céleste,} Première Partie, Livre I, No. 31 (Band I, S. 207 der Originalausgabe von 1799).}\endgroup. \textsc{Gauss} antwortet am 14. September: »Die \textsc{La Place}sche Formel, die ich vor vielen Jahren in seiner \textit{Théorie du Mouvement Elliptique} gesehen hatte, war mir ganz aus dem Gedächtnisse gekommen, bis ich ganz vor kurzem die \textit{Mécanique Céleste} erhielt. Mich dünkt, sie muss sich sehr leicht aus (7) herleiten lassen.«

In der \textit{Theoria motus} finden wir die \textsc{Gauss}sche Hauptgleichung nicht mehr in der gleichen Form; er ist hier noch einen Schritt weiter gegangen, indem er die von ihm mit \(P\) und \(Q\) bezeichneten Grössen einführt, von denen weiter unten gesprochen werden soll.

Auch sind die gesamten mehr auf Interpolation beruhenden ersten \textsc{Gauss}schen Rechnungsmethoden in der \textit{Theoria motus} durch systematisch vorgehende ersetzt, die er erst in den Jahren 1805---1807 schuf; auf sie beziehen sich die \textit{Tagebuch}notizen\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Werke X, 1, S. 564---565.}\endgroup{} Nr. 125, 126, 127, 129. Darüber sagt \textsc{Gauss} im Briefe an \textsc{Olbers} vom 3. Februar 1806: »Ich habe in diesem Jahre fleissig an meiner Methode, die Planetenbahnen zu bestimmen, gearbeitet; obgleich bisher nicht
\clearpage\SourceLeaf{557}\HistoricalHead{158}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent so sehr an der Ausarbeitung, als an der grössern Vervollkommnung einzelner Teile derselben. Manches, glaube ich, ist mir gut gelungen und hat wenigstens eine von der vorigen ganz verschiedene Gestalt bekommen«, und in der Vorrede zur \textit{Theoria motus} selbst: »Methodi enim ab initio adhibitae identidem tot tantasque mutationes passae sunt, ut inter modum, quo olim orbita Cereris calculata est, institutionemque in hoc opere traditam vix ullum similitudinis vestigium remanserit«\footnote{Werke VII, 1906, S. 8—9.}.

Indessen hat \textsc{Gauss} gelegentlich den einen oder anderen Teil seiner älteren Methoden auch in der \textit{Theoria motus} erwähnt\footnote{Vergl. die Einleitung, Werke VII, 1906, S. 9.}.

Wie \textsc{Gauss} auch in art. 2 der \textit{Summarischen Übersicht} hervorhebt, stützt sich die erste Berechnung der völlig unbekannten Bahn eines Himmelskörpers aus drei Beobachtungen auf die Lösung zweier verschiedener Aufgaben:

Erstens: \textls[120]{auf irgend eine Weise eine genäherte Bahn zu finden.}

Zweitens: \textls[120]{diese Bahn so zu »verbessern«, dass sie den Beobachtungen so gut als möglich Genüge leistet.}

Ist die Bahn schon auf irgend eine Weise genähert bekannt, so entfällt die erste Aufgabe.

Im besonderen gelangt man zur Lösung der ersten Aufgabe, indem man anstatt der beiden Angaben, die der mittlere beobachtete geozentrische Ort liefert, zwei andere benutzt\footnote{Vergl. \textit{Theoria motus}, art. 119.}; als solche stellt man sich am einfachsten die Abstände des Planeten von der Erde im ersten und dritten Ort vor. Das wichtigste ist also zunächst die Auffindung genäherter Werte dieser beiden Grössen und dies ist auf zwei wesentlich verschiedenen Wegen möglich, entweder durch eine reine Versuchsmethode, die im ersten Grunde auf Erraten beruht, oder durch systematisches Vorgehen.

Die reine Versuchsmethode besteht in irgend einer willkürlichen Annahme über die beiden Stücke, auf Grund deren man die Bahn berechnet und die Abweichung von den Beobachtungen feststellt; durch weitere Versuche kann man zu brauchbaren Näherungswerten der beiden Stücke und damit der Bahnelemente gelangen. Da aber die anzunehmende Hypothese sich auf zwei Stücke erstreckt, so werden die Versuche sich in der Regel als
\clearpage\SourceLeaf{558}\HistoricalHead{159}{R}{THEORETISCHE ASTRONOMIE. GAUSS’ ERSTE METHODEN DER BAHNBESTIMMUNG.}
\noindent praktisch undurchführbar erweisen; daher bemüht man sich, eine genäherte Beziehung zwischen beiden Stücken aufzufinden, die sich durch bekannte Grössen ausdrückt, so dass man nur eines willkürlich zu wählen braucht.

So leitet \textsc{Olbers} in seiner Methode der Kometenbahnstimmung die genäherte Gleichung\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Es bedeuten: \begin{tabular}[t]{@{}c@{\quad}l@{}}\(\delta,\ \delta''\) & die kurtierten Abstände von der Erde im ersten und dritten Ort,\\ \(\alpha,\ \alpha',\ \alpha''\) & die drei beobachteten geozentrischen Längen,\\ \(\beta,\ \beta',\ \beta''\) & die drei beobachteten geozentrischen Breiten,\\ \(t,\ t',\ t''\) & die drei Beobachtungszeiten,\\ \(L'\) & die heliozentrische Länge der Erde im mittleren Ort.\end{tabular}}\endgroup
\par\medskip
\noindent\makebox[\linewidth]{\rlap{\hspace*{1.5em}1)}\hfill\(\delta''=M\delta\)\hfill}
\par\medskip
\noindent ab, wo
\par\medskip
\noindent\makebox[\linewidth]{\rlap{\hspace*{1.5em}2)}\hfill\(\displaystyle M=\frac{\mathrm{tg}\,\beta'\sin(\alpha-L')-\mathrm{tg}\,\beta\sin(\alpha'-L')}{\mathrm{tg}\,\beta''\sin(\alpha'-L')-\mathrm{tg}\,\beta'\sin(\alpha''-L')}\cdot\frac{t''-t'}{t'-t}\)\hfill}
\par\medskip
\noindent aus den Beobachtungen bekannt ist. Diese Formel beruht auf der genähert giltigen Voraussetzung, dass die Sehnen zwischen den beiden Örtern des beobachteten Körpers und ebenso die zwischen den beiden Örtern der Erde von den Radienvektoren der mittleren Beobachtung im Verhältnis der Zwischenzeiten geschnitten werden, und \textsc{Olbers} leitet sie aus dieser Voraussetzung ab\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{\textsc{Wilhelm Olbers}, \textit{Sein Leben und seine Werke}, herausgegeben von C. \textsc{Schilling}, I. Band, Berlin 1894, S. 30.}\endgroup.

\bigskip\bigskip
\noindent\textls[200]{3. Übersicht über \textsc{Gauss}’ Methoden zur genäherten Bestimmung der Abstände von der Erde (\(\delta\) und \(\delta''\)) im ersten und dritten Ort.}

\medskip
Die \textsc{Olbers}sche Gleichung finden wir auch in der mehrfach erwähnten Notiz des \textit{Handbuchs} Bb; sie ist dort von \textsc{Gauss} mit II bezeichnet\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Werke XI, 1, S. 222.}\endgroup.

Ebenso finden wir sie in der \textit{Summarischen Übersicht} im 5. Artikel\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{Werke VI, S. 157.}\endgroup, wo sie aber nur beiläufig abgeleitet und nicht benutzt wird. Auch im \textit{Handbuch} Bb benutzt \textsc{Gauss} diese Gleichung nicht wie \textsc{Olbers}, der einen willkürlichen Wert von \(\delta\) annimmt, daraus \(\delta''\) berechnet und dann auf Grund dieser beiden hypothetischen Werte die Bahn bestimmt. \textsc{Gauss} geht vielmehr bereits bei seinen ersten Bahnbestimmungen auf dem zweiten erwähnten systematischen Wege vor, indem er direkt aus den Beobachtungen genäherte Werte für \(\delta\)
\clearpage\SourceLeaf{559}\HistoricalHead{160}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent und \(\delta''\) zu finden versucht, auf die er dann die Bahnbestimmung aufbaut. Und zwar findet er genäherte Werte für diese beiden Grössen, indem er zunächst einen solchen für den kurtierten Abstand des Planeten \(\delta'\) in der mittleren Beobachtung sucht.

Zu diesem Zwecke benutzt er eben seine genähert geltende Hauptgleichung\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Es bedeuten: \begin{tabular}[t]{@{}r@{\quad}l@{}}\(R'\) & den Abstand der Erde von der Sonne in der mittleren Beobachtung,\\ \(r'\) & den Abstand des Planeten von der Sonne in der mittleren Beobachtung,\\ \(M, M', M''\) & die mittleren Längen der Erde in den drei Beobachtungen.\end{tabular}\\ Über die Ableitung der Gleichung siehe S. 162 f.}\endgroup
{\footnotesize \begin{flalign*}
&\text{3)}&&\frac{R'}{\delta'}\left(1-\frac{R'^3}{r'^3}\right)=\frac{\mathrm{tg}\,\beta\sin(\alpha''-\alpha')-\mathrm{tg}\,\beta'\sin(\alpha''-\alpha)+\mathrm{tg}\,\beta''\sin(\alpha'-\alpha)}{\mathrm{tg}\,\beta\sin(L'-\alpha'')-\mathrm{tg}\,\beta''\sin(L'-\alpha)}\cdot\frac{2}{(M'-M)(M''-M')}.&&
\end{flalign*}}

Im \textit{Handbuch} Bb stellt \textsc{Gauss} neben diese die Beziehung zwischen \(\delta'\) und \(r'\), die sich unmittelbar aus dem Dreieck Sonne-Erde-Planet ergibt, nämlich
\begin{flalign*}
&\text{4)}&&\frac{r'}{\delta'}=\sqrt{1+\mathrm{tg}^2\beta'+\frac{R'^2}{\delta'^2}-2\,\frac{R'}{\delta'}\cos(L'-\alpha')}.&&
\end{flalign*}

Aus beiden Gleichungen bestimmt er durch Versuche, die sehr schnell zum Ziele führen, \(\delta'\), während \(r'\) nicht weiter in Betracht kommt. Um hieraus genäherte Werte für \(\delta\) und \(\delta''\) zu finden, geht er im \textit{Handbuch} Bb von der Annahme aus, dass die Logarithmen der drei Abstände von der Erde sich proportional den Zwischenzeiten ändern, also von der Beziehung
\[
\frac{\log\delta''-\log\delta'}{t''-t'}=\frac{\log\delta'-\log\delta}{t'-t},
\]
\noindent aus der folgt
\begin{flalign*}
&\text{5)}&&\begin{aligned}\log\delta\ &=\log\delta'-\frac{t'-t}{t''-t}\log\frac{\delta''}{\delta}\\ \log\delta''&=\log\delta'+\frac{t''-t'}{t''-t}\log\frac{\delta''}{\delta}.\end{aligned}&&
\end{flalign*}

Da der Quotient \(\frac{\delta''}{\delta}\) aus der \textsc{Olbers}schen Gleichung:
\begin{flalign*}
&\text{6)}&&\frac{\delta''}{\delta}=\frac{\mathrm{tg}\,\beta'\sin(L'-\alpha)-\mathrm{tg}\,\beta\sin(L'-\alpha')}{\mathrm{tg}\,\beta''\sin(L'-\alpha')-\mathrm{tg}\,\beta'\sin(L'-\alpha'')}\cdot\frac{t''-t'}{t'-t}&&
\end{flalign*}
\noindent bekannt ist, so lassen sich die Werte von \(\delta\) und \(\delta''\) berechnen.

Dies ist das älteste \textsc{Gauss}sche Verfahren, wie es uns in der Nachlassnotiz aus dem \textit{Handbuch} Bb entgegentritt. In der \textit{Summarischen Übersicht} hat er diese Methode bereits verfeinert, indem er anstelle der vorigen Gleichung
\clearpage\SourceLeaf{560}\HistoricalHead{161}{R}{THEORETISCHE ASTRONOMIE.\quad GAUSS' ERSTE METHODEN DER BAHNBESTIMMUNG.}\HistoricalFoot{XI 2 Abh. 3.}{21}
\noindent die beiden Gleichungen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VI, S. 156, Gleichungen (5) und (6).}\endgroup

\medskip\noindent\makebox[2.5em][r]{7)}\hfill$\displaystyle\begin{aligned}
\delta\; &= -\frac{f'}{f}\cdot\frac{\mathrm{tg}\,\beta'\sin(L'-\alpha'')-\mathrm{tg}\,\beta''\sin(L'-\alpha')}{\mathrm{tg}\,\beta\sin(L'-\alpha'')-\mathrm{tg}\,\beta''\sin(L'-\alpha)}\,\delta'\\
\delta'' &= -\frac{f'}{f''}\cdot\frac{\mathrm{tg}\,\beta\sin(L'-\alpha')-\mathrm{tg}\,\beta'\sin(L'-\alpha)}{\mathrm{tg}\,\beta\sin(L'-\alpha'')-\mathrm{tg}\,\beta''\sin(L'-\alpha)}\,\delta'
\end{aligned}$\hfill\hspace*{2.5em}\medskip

\noindent anwendet\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Es bedeuten: \(f,\ f',\ f''\) die Dreiecksflächen zwischen den Radienvektoren der zweiten und dritten,\\\hspace*{8em}der ersten und dritten, der ersten und zweiten Beobachtung,\\\hspace*{4em}\(g,\ g',\ g''\) die entsprechenden Sektoren.}\endgroup.

Er schreibt hier aber \(\frac{g}{f}\cdot\frac{f'}{g'}\cdot\frac{t''-t}{t''-t'}\) für \(-\frac{f'}{f}\) und \(\frac{g''}{f''}\cdot\frac{f'}{g'}\cdot\frac{t''-t}{t'-t}\) für \(-\frac{f'}{f''}\) und nimmt \(\frac{f}{g}\), \(\frac{f'}{g'}\), \(\frac{f''}{g''}\) gleich Eins, solange er keinen besseren Näherungswert für diese Verhältnisse hat. Auf eine Anfrage von \textsc{Olbers}, warum er hier nicht gleich
\[
f:f':f''=(t''-t'):(t''-t):(t'-t)
\]
\noindent setzt, antwortet er im Briefe an diesen vom 21. September 1802:

»Den Koeffizienten \(-\frac{f'}{f}\) würde ich unter die Form
\[
-\frac{f'}{f+f''}\cdot\frac{f+f''}{f}=\frac{1}{1-\frac{f+f'+f''}{f'}}\cdot\frac{f+f''}{f}
\]
\noindent setzen. Der erste Faktor lässt sich sehr nahe bestimmen\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Es ist nämlich näherungsweise \(\dfrac{f+f'+f''}{f'}=-\frac{1}{2r'^3}(M'-M)(M''-M')\). --- \textsc{Brdl.}}\endgroup{} und den zweiten kann man für den Fall, wo die Zwischenzeiten gleich sind, ohne Bedenken \(=\frac{t''-t}{t''-t'}\) setzen. Mir scheint, dass man so in diesem Fall der Wahrheit um eine Dimension näher komme, als wenn man gleich \(-\frac{f'}{f}=\frac{t''-t}{t''-t'}\) setzte. Ich gestehe indess, dass ich bisher mich jener Korrektion noch nicht bedient, und mich auch ohne dieselbe ebenso gut befunden habe.«

Der Quotient der beiden Gleichungen ergibt übrigens die \textsc{Olbers}sche Gleichung, wie \textsc{Gauss} auch in der \textit{Summarischen Übersicht} erwähnt.

In der \textit{Theoria motus} finden wir, wie oben bereits gesagt, die Fundamentalgleichung 3) nicht mehr in der gleichen Form vor. \textsc{Gauss} stellt hier nicht mehr die Anfangswerte der kurtierten Abstände \(\delta\) und \(\delta''\) an die Spitze, sondern er führt als solche die von ihm mit \(P\) und \(Q\) bezeichneten Grössen ein, für die er mit einer Hypothese über das Verhältnis vom Sektor zum
\clearpage\SourceLeaf{561}\HistoricalHead{162}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\tolerance=9999\emergencystretch=6em
\noindent Dreieck, die mit der bei Aufstellung der Gleichungen 7) gebrauchten inhaltsgleich ist, die Näherungswerte
\[
P=\frac{\theta''}{\theta},\quad Q=\theta\theta''
\]
\noindent ansetzt, deren Erklärung im folgenden (S. 163, Fussnote) gegeben wird. Aus \(P\) und \(Q\) findet \textsc{Gauss} dann die beiden Grössen \(\delta\) und \(\delta''\), sodass man allerdings die Sache auch so auffassen kann, als ob er diese letzteren Werte seiner Bahnbestimmung zugrunde legt.

\bigskip\bigskip
\begin{quote}\noindent\textls[120]{4.} \penalty0 \textls[120]{Ableitung} \penalty0 \textls[120]{von} \penalty0 \textls[120]{\textsc{Gauss}'} \penalty0 \textls[120]{Hauptgleichung} \penalty0 \textls[120]{zur} \penalty0 \textls[120]{genäherten} \penalty0 \textls[120]{Bestimmung} \penalty0 \textls[120]{von} \penalty0 \textls[120]{\(\delta'\)} \penalty0 \textls[120]{und} \penalty0 \textls[120]{Zusammenhang} \penalty0 \textls[120]{mit} \penalty0 \textls[120]{der} \penalty0 \textls[120]{\textit{Theoria motus}.}\end{quote}

Es treten uns hier also im ganzen drei Methoden der Bahnbestimmung, insbesondere der Bestimmung von \(\delta\) und \(\delta''\) entgegen, die des \textit{Handbuchs} Bb, die der \textit{Summarischen Übersicht} und die vervollkommnete der \textit{Theoria motus}.

Um den Zusammenhang der älteren Methoden mit denen der \textit{Theoria motus} zu zeigen, mögen die Fundamentalgleichungen zur Bestimmung des Abstandes \(\delta'\) von der Erde, auf denen einerseits die beiden älteren Methoden unmittelbar, andererseits die der \textit{Theoria motus} mittelbar beruht, neben einander entwickelt werden. Wir benutzen dabei hier die Bezeichnungen der \textit{Theoria motus} und schliessen uns auch in der Entwicklung an die letztere an; die Ableitung, die \textsc{Gauss} in der \textit{Summarischen Übersicht} gibt, erscheint verwickelter.

In der \textit{Theoria motus}, art. 112, leitet \textsc{Gauss} die bekannten Gleichungen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Es bedeuten: \begin{tabular}[t]{@{}r@{\enskip}p{22em}@{}}\(x,\ y,\ z\) & usw. die heliozentrischen Koordinaten des Planeten in den drei Örtern,\\
\(n,\ n',\ n''\) & die doppelten Dreiecksflächen zwischen den Radienvektoren des zweiten und dritten, des ersten und dritten, des ersten und zweiten Ortes,\\
\multicolumn{2}{@{}l@{}}{\(X,\ Y,\ Z\) usw., \(N,\ N',\ N''\) die entsprechenden Grössen für die Erde,}\\
\(D,\ D',\ D''\) & die kurtierten Abstände der Erde vor der Sonne,\\
\(L,\ L',\ L''\) & die heliozentrischen Längen der Erde,\\
\(B,\ B',\ B''\) & die heliozentrischen Breiten der Erde.\end{tabular}}\endgroup:
\[
\text{8)}\hspace{10em}
\begin{aligned}
0&=nx-n'x'+n''x''\\
0&=ny-n'y'+n''y''\\
0&=nz-n'z'+n''z''
\end{aligned}
\hspace{12em}
\]
\noindent ab; ihre Ableitung finden wir auch in der \textit{Summarischen Übersicht}, art. 4, je-
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{562}\HistoricalHead{163}{R}{THEORETISCHE ASTRONOMIE.\quad GAUSS' ERSTE METHODEN DER BAHNBESTIMMUNG.}\HistoricalFoot{}{21*}
\noindent doch an dieser Stelle auch die entsprechenden Gleichungen für die Erde:
\begin{flalign*}
&\text{9)}&
\begin{aligned}
0&=NX-N'X'+N''X''\\
0&=NY-N'Y'+N''Y''\\
0&=NZ-N'Z'+N''Z'',
\end{aligned}
&&&
\end{flalign*}
\noindent die in der \textit{Theoria motus} nicht angewendet werden; hierin liegt der wesentliche Unterschied beider Methoden.

Setzt man in den Gleichungen 8) die Werte
\begin{flalign*}
&\text{10)}&
\begin{aligned}
x&=\delta\cos\alpha+D\cos L\\
y&=\delta\sin\alpha+D\sin L\\
z&=\delta\,\mathrm{tg}\,\beta+D\,\mathrm{tg}\,B
\end{aligned}
&&&
\end{flalign*}
\noindent und entsprechend die von \(x', y', z', x'', y'', z''\) ein, so folgen die Gleichungen (1)---(3) des art. 112 der \textit{Theoria motus}:
\begin{flalign*}
&\text{11)}&
\begin{aligned}
0&=n(\delta\cos\alpha+D\cos L)-n'(\delta'\cos\alpha'+D'\cos L')+n''(\delta''\cos\alpha''+D''\cos L'')\\
0&=n(\delta\sin\alpha+D\sin L)-n'(\delta'\sin\alpha'+D'\sin L')+n''(\delta''\sin\alpha''+D''\sin L'')\\
0&=n(\delta\,\mathrm{tg}\,\beta+D\,\mathrm{tg}\,B)-n'(\delta'\,\mathrm{tg}\,\beta'+D'\,\mathrm{tg}\,B')+n''(\delta''\,\mathrm{tg}\,\beta''+D''\,\mathrm{tg}\,B'').
\end{aligned}
&&&
\end{flalign*}
Eliminiert man aus diesen \(\delta\) und \(\delta''\), indem man der Reihe nach mit
\[
-\,\mathrm{tg}\,\beta\sin\alpha''+\mathrm{tg}\,\beta''\sin\alpha,\quad\mathrm{tg}\,\beta\cos\alpha''-\mathrm{tg}\,\beta''\cos\alpha,\quad\sin(\alpha''-\alpha)
\]
\noindent multipliziert und addiert, so wird:
\begin{flalign*}
&\text{12)}&
a\delta'=b+\tfrac{n}{n'}c+\tfrac{n''}{n'}d,
&&&
\end{flalign*}
\noindent wo
\begin{flalign*}
&\text{13)}&
\begin{aligned}
a&=\mathrm{tg}\,\beta\sin(\alpha''-\alpha')+\mathrm{tg}\,\beta'\sin(\alpha-\alpha'')+\mathrm{tg}\,\beta''\sin(\alpha'-\alpha)\\
b&=\phantom{-}\;D'\{\mathrm{tg}\,\beta\sin(L'-\alpha'')-\mathrm{tg}\,\beta''\sin(L'-\alpha)+\mathrm{tg}\,B'\sin(\alpha''-\alpha)\}\\
c&=-D\;\{\mathrm{tg}\,\beta\sin(L-\alpha'')-\mathrm{tg}\,\beta''\sin(L-\alpha)+\mathrm{tg}\,B\sin(\alpha''-\alpha)\}\\
d&=-D''\{\mathrm{tg}\,\beta\sin(L''-\alpha'')-\mathrm{tg}\,\beta''\sin(L''-\alpha)+\mathrm{tg}\,B''\sin(\alpha''-\alpha)\}
\end{aligned}
&&&
\end{flalign*}
\noindent bekannt sind.

Diese in art. 132 der \textit{Theoria motus} abgeleitete Gleichung 12) ist die strenge Bestimmungsgleichung für \(\delta'\), in der die noch unbekannten Grössen \(n, n', n''\) zur ersten Bestimmung durch genäherte Werte ersetzt werden. \textsc{Gauss} zeigt\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textit{Theoria motus,} art. 132---133.}\endgroup, dass man bis auf Grössen 4. Ordnung richtig schreiben kann\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Es bedeuten \(\theta\), \(\theta'\), \(\theta''\) die Zwischenzeiten zwischen der zweiten und dritten, der ersten und dritten, der ersten und zweiten Beobachtung, multipliziert mit der \textsc{Gauss}schen Konstante \(k\).}\endgroup
\clearpage\SourceLeaf{563}\HistoricalHead{164}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\begin{flalign*}
\hspace{2em}14)&&a\delta'=b+\frac{c\theta+d\theta''}{\theta'}\Bigl(1+\frac{\theta\theta''}{2r'^3}\Bigr),&&\phantom{14)}
\end{flalign*}
\noindent weil die Beziehungen
\[
\frac{cn+dn''}{n+n''}=\frac{c\theta+d\theta''}{\theta'},\quad\frac{n+n''}{n'}=1+\frac{\theta\theta''}{2r'^3}
\]
\noindent bis auf Grössen 4. Ordnung richtig sind. Aus der Gleichung 14) lässt sich nun durch Heranziehung der ähnlichen Gleichung für die Erdbewegung die Fundamentalgleichung der \textit{Summarischen Übersicht} und der Nachlassnotiz aus \textit{Handbuch} Bb ableiten. Die Gleichungen 9) werden nämlich
\begin{flalign*}
\hspace{2em}15)&&\begin{aligned}
&ND\cos L-N'D'\cos L'+N''D''\cos L''=0\\
&ND\sin L-N'D'\sin L'+N''D''\sin L''=0\\
&ND\operatorname{tg}B-N'D'\operatorname{tg}B'+N''D''\operatorname{tg}B''=0.
\end{aligned}&&\phantom{15)}
\end{flalign*}
\noindent Multipliziert man diese mit denselben Grössen wie oben die Gleichungen 11) und addiert man, so erhält man ähnlich der Gleichung 12):
\begin{flalign*}
\hspace{2em}16)&&b=-\frac{N}{N'}c-\frac{N''}{N'}d.&&\phantom{16)}
\end{flalign*}
\noindent Auch hier kann man genähert setzen
\[
b=-\frac{c\theta+d\theta''}{\theta'}\Bigl(1+\frac{\theta\theta''}{2R'^3}\Bigr)
\]
\noindent oder mit der gleichen Genauigkeit
\[
\frac{c\theta+d\theta''}{\theta'}=-b\Bigl(1-\frac{\theta\theta''}{2R'^3}\Bigr),
\]
\noindent und dieser Wert in 14) eingesetzt, gibt wieder bis zur 4. Ordnung genau
\begin{flalign*}
\hspace{2em}17)&&a\delta'=-b\,\frac{\theta\theta''}{2}\Bigl(\frac{1}{r'^3}-\frac{1}{R'^3}\Bigr)&&\phantom{17)}
\end{flalign*}
\noindent oder
\[
\frac{R'}{\delta'}\Bigl(1-\frac{R'^3}{r'^3}\Bigr)=\frac{a}{b}\cdot\frac{2R'^4}{\theta\theta''};
\]
\noindent diese Gleichung endlich geht in die Fundamentalgleichung 3) über, wenn man die Breite der Erde vernachlässigt, also
\[
B'=0,\quad R'=D'
\]
\noindent setzt und bedenkt, dass
\clearpage\SourceLeaf{564}\HistoricalHead{165}{R}{THEORETISCHE ASTRONOMIE.\ \ METHODE DER THEORIA MOTUS.}
\begin{align*}
M'-M&=\frac{k}{R'^{\frac{3}{2}}}(t'-t)=\frac{\theta''}{R'^{\frac{3}{2}}}\\
M''-M'&=\frac{k}{R'^{\frac{3}{2}}}(t''-t')=\frac{\theta}{R'^{\frac{3}{2}}}
\end{align*}
\noindent genommen werden kann.

\bigskip\Needspace{6\baselineskip}
\begin{center}5.\ \textls[200]{Methode der} \textit{Theoria motus} \textls[200]{zur genäherten Bestimmung des Abstandes \(\delta'\) im mittleren Ort.}\end{center}
\GaussNewcommand{\thefootnote}{\arabic{footnote}}
Wie schon erwähnt, stellt \textsc{Gauss} in seinen älteren Methoden neben die Hauptgleichung 3) die Beziehung 4) und bestimmt \(\delta'\) aus beiden durch Versuche oder wie er es nennt, durch die indirekte Methode. Er sagt in art. 6 der \textit{Summarischen Übersicht} »Die indirekte Methode ist hier bei weitem die bequemste; man kommt nach wenigen Versuchen, wofür sich leicht zweckmässige Vorschriften geben lassen, sehr schnell zum Ziele.«

In der \textit{Theoria motus} hat er aber diese indirekte Methode verlassen. Dort handeln die art. 139---141 von der Bestimmung von \(\delta'\), oder vielmehr von der von \(r'\), da hier die Abstände von der Sonne anstelle derer von der Erde benutzt werden, und zwar finden wir hier eine geometrische Lösung der Aufgabe, bei der der Zusammenhang mit der ursprünglichen Hauptgleichung 3) und selbst der mit der in der \textit{Theoria motus} auftretenden entsprechenden Gleichung 14) nicht mehr zu erkennen ist. Darum haben bereits \textsc{Encke}\footnotemark[1]) und \textsc{Klinkerfues}\footnotemark[2]) eine von der \textsc{Gauss}schen abweichende Ableitung gegeben.

Wir wollen, um den Zusammenhang zu zeigen, die Gleichungen der \textit{Theoria motus} art. 141 möglichst kurz aus der Hauptgleichung und zwar in ihrer strengen Form 12) ableiten. Diese erstere lautet mit den \textsc{Gauss}schen Bezeichnungen \(P\) und \(Q\)\footnotemark[3])

\medskip
\noindent\hspace*{\parindent}18)\hfill\(\displaystyle a\delta'=b+\frac{c+dP}{1+P}\Big(1+\frac{Q}{2r'^3}\Big),\)\hfill\mbox{}

\noindent wo

\noindent\hspace*{\parindent}19)\hfill\(\displaystyle P=\frac{n''}{n},\quad Q=2\Big(\frac{n+n''}{n'}-1\Big)r'^3.\)\hfill\mbox{}
\medskip

\footnotetext[1]{\textit{Über die Bestimmung einer elliptischen Bahn aus drei vollständigen Beobachtungen,} art. 9---10. Berliner Astronomisches Jahrbuch für 1854.}
\footnotetext[2]{\textsc{Klinkerfues}, \textit{Theoretische Astronomie,} 48. Vorlesung, Braunschweig 1871, zweite Auflage, herausgegeben von H. \textsc{Buchholz}, Braunschweig 1899.}
\footnotetext[3]{\textit{Theoria motus,} art. 134.}
\clearpage\SourceLeaf{565}\HistoricalHead{166}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
Nennt man im Dreieck Sonne-Erde-Planet, dessen drei Seiten \(R'\), \(r'\), \(\Delta'\) sind, den Winkel am Planeten \(z\) und den aus der Beobachtung bekannten Winkel an der Erde \(180^0-\lambda\), so ist
\[
\Delta'=\delta'\cos\beta'=\frac{R'\sin(\lambda-z)}{\sin z},\quad r'=\frac{R'\sin\lambda}{\sin z}.
\]
\noindent Es wird also die Hauptgleichung
\[
\frac{aR'}{\cos\beta'}\sin(\lambda-z)=\Bigl(b+\frac{c+dP}{1+P}\Bigr)\sin z+\frac{c+dP}{1+P}\,\frac{Q\sin^4z}{2R'^3\sin^3\lambda}
\]
\noindent oder
\[
\frac{aR'}{\cos\beta'}\sin\lambda\cos z-\Bigl(b+\frac{aR'}{\cos\beta'}\cos\lambda\Bigr)\sin z=\frac{c+dP}{1+P}\Bigl(\sin z+\frac{Q\sin^4z}{2R'^3\sin^3\lambda}\Bigr).
\]
\noindent Setzt man
\[
-\frac{aR'}{\cos\beta'}\sin\lambda=g\sin\sigma,\quad-\Bigl(b+\frac{aR'}{\cos\beta'}\cos\lambda\Bigr)=g\cos\sigma,
\]
\noindent so wird
\[
g\cdot\frac{1+P}{c+dP}\sin(z-\sigma)=\sin z+\frac{Q\sin^4z}{2R'^3\sin^3\lambda},
\]
\noindent welche Gleichung mit der des art. 141 der \textit{Theoria motus}
\[
\sin z+\frac{Q\sin^4z}{2R'^3\sin^3\lambda}=b\frac{P+1}{P+a}\sin(z-\sigma)
\]
\noindent identisch ist, wo aber die mit \(a\), \(b\) bezeichneten Grössen nicht gleich den oben und im art. 132 der \textit{Theoria motus} ebenso bezeichneten sind. \textsc{Gauss} hat die vorstehende Gleichung im Jahre 1806 aufgestellt; sie findet sich nämlich im \textit{Handbuch} Bd, S. 92. Durch Einführung des Winkels \(\sigma\) verschwinden die beiden Grössen \(\delta'\) und \(r'\) aus der Hauptgleichung und die Aufgabe reduziert sich auf die Bestimmung dieses Winkels, zu welchem Zweck \textsc{Gauss} im art. 141 der Gleichung noch die bequemere Form

\medskip\noindent\hspace*{2em}20)\hfill\(cQ\sin\omega\sin^4z=\sin(z-\omega-\sigma)\)\hfill\hspace*{4em}\par\medskip
\noindent gibt, wo
\[
c=\frac{1}{2R'^3\sin^3\lambda\sin\sigma}\quad\text{und}\quad\operatorname{tg}\omega=\frac{\sin\sigma}{b\,\dfrac{P+1}{P+a}-\cos\sigma}
\]
\noindent gesetzt ist. In der Gleichung 20) ist \(z\) allein unbekannt, wenn man von den im Verlauf der Annäherungen zu bestimmenden Grössen \(P\) und \(Q\) absieht, von denen die erstere im Winkel \(\omega\) vorkommt und für die \textsc{Gauss} in der
\clearpage\SourceLeaf{566}\HistoricalHead{167}{R}{THEORETISCHE ASTRONOMIE.\quad METHODE DER THEORIA MOTUS.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent ersten Annäherung setzt:
\[
P=\frac{\theta''}{\theta},\qquad Q=\theta\theta''.
\]
Es ergibt sich sodann \(r'\) aus der Gleichung

\medskip
\noindent\makebox[3em][l]{\quad 21)}\hfill\(\displaystyle r'=\frac{R'\sin\lambda}{\sin z}.\)\hfill\mbox{}

\bigskip\bigskip
\begin{center}6.\ \textls[120]{Bestimmung von} \(\delta\) \textls[120]{und} \(\delta''\) \textls[120]{aus} \(\delta'\) \textls[120]{bezw. von} \(r\) \textls[120]{und} \(r''\) \textls[120]{aus} \(r'\).\end{center}

Nachdem \(r'\) bezw. \(\delta'\) gefunden sind, hat man jetzt \(r\) und \(r''\) bezw. \(\delta\) und \(\delta''\) zu berechnen. In der ältesten Nachlassnotiz bedient sich \textsc{Gauss} der Beziehungen 5) und der \textsc{Olbers}schen Gleichung 6), um \(\delta\) und \(\delta''\) aus \(\delta'\) zu finden, in der \textit{Summarischen Übersicht} der schon verfeinerten Gleichungen 7). In der \textit{Theoria motus}, wo die \(r\) statt der \(\delta\) angewandt sind, erscheint das weiter verbesserte Verfahren verwickelter: \textsc{Gauss} berechnet hier zunächst die Ausdrücke (art. 143---144)

\medskip
\noindent\makebox[3em][l]{\quad 22)}\hfill\(\displaystyle \frac{n'r'}{n}=\frac{(P+a)\,R'\sin\delta'}{b\sin(z-\sigma)},\quad \frac{n'r'}{n''}=\frac{1}{P}\,\frac{n'r'}{n},\)\hfill\mbox{}

\medskip
\noindent\makebox[3em][l]{\quad 23)}\hfill\(\displaystyle
\begin{aligned}
r\ \sin\zeta\ &=\frac{n'r'}{n}\,\frac{\sin\varepsilon}{\sin\varepsilon'}\sin(z+A'D-\delta')=p\\
r\cos\zeta\ &=\varkappa(\lambda p-1)=q\\
r''\sin\zeta''&=\frac{n'r'}{n''}\,\frac{\sin\varepsilon''}{\sin\varepsilon'}\sin(z+A'D''-\delta')=p''\\
r''\cos\zeta''&=\varkappa''(\lambda''p''-1)=q'',
\end{aligned}\)\hfill\mbox{}

\medskip
\noindent wobei die Grössen \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\), \(A'D\), \(A'D''\), \(\delta'\) aus der vorhergehenden Rechnung\footnote{\textit{Theoria motus}, art. 136---137.} bekannt sind und auch \(\varkappa\), \(\varkappa''\), \(\lambda\), \(\lambda''\) sich durch bekannte Grössen ausdrücken.

Er findet so neben \(r\) und \(r''\) noch die beiden Winkel \(\zeta\) und \(\zeta''\), die mit Hilfe der Beziehungen\footnote{Es bedeutet hier \(f'=\dfrac{v''-v}{2}\) die halbe Differenz der Anomalien (oder Längen in der Bahn) im ersten und dritten Ort.\par Die Winkel \(\zeta\), \(\zeta''\), \(u\), \(u''\) sind Hilfswinkel, deren geometrische Bedeutung aus der Figur 4 und dem art. 149 der \textit{Theoria motus} hervorgeht.}
\endgroup
\clearpage\SourceLeaf{567}\HistoricalHead{168}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\[
\text{24)}\qquad
\begin{aligned}
\sin f'\sin\frac{u''+u}{2}&=\sin\frac{\varepsilon'}{2}\sin\frac{\zeta+\zeta''}{2}\\
\sin f'\cos\frac{u''+u}{2}&=\cos\frac{\varepsilon'}{2}\sin\frac{\zeta-\zeta''}{2}\\
\cos f'\sin\frac{u''-u}{2}&=\sin\frac{\varepsilon'}{2}\cos\frac{\zeta+\zeta''}{2}\\
\cos f'\cos\frac{u''-u}{2}&=\cos\frac{\varepsilon'}{2}\cos\frac{\zeta-\zeta''}{2}
\end{aligned}
\]
\noindent auch gleich \(f'\) und die Winkel \(u\), \(u''\) liefern; \(f'\) dient zur Verbesserung der Werte von \(P\) und \(Q\), während \(u\) und \(u''\) erst später bei genauerer Bestimmung der Bahn gebraucht werden. Vorarbeiten hierzu finden sich im \textit{Handbuch} Bd, S. 92.

\bigskip
\begin{center}\textls[120]{7. Bestimmung einer genäherten Bahn aus hypothetischen Werten von \(\delta\) und \(\delta''\) oder von \(i\) und \(\AscNode\), nach den älteren Methoden.}\end{center}

Sind einmal ausser den beobachteten Örtern zwei Stücke, und zwar insbesondere zwei Abstände des Planeten von der Erde (oder der Sonne) genähert bekannt, so kann man daraus eine genäherte Bahn berechnen und die Lösung der zweiten Aufgabe, nämlich diese Bahn zu »verbessern«, entweder daran anschliessen oder auch unmittelbar damit vereinigen. Auch hier kann man zwei grundsätzlich verschiedene Wege einschlagen, indem man entweder eine reine Versuchsmethode gebraucht oder systematisch vorgeht.

Den ersteren Weg benutzt \textsc{Gauss} stets bei seinen ersten Bahnbestimmungen, und zwar so, dass er eine genäherte Bahn nicht nur aus den gefundenen hypothetischen Werten der Abstände, sondern auch aus zwei weiteren benachbarten Wertepaaren berechnet und sodann diejenigen Werte interpoliert, die die Beobachtungen darstellen. Er geht also von drei angenommenen Wertepaaren, etwa: 1. \(\delta\), \(\delta''\); 2. \(\delta+\varepsilon\), \(\delta''\); 3. \(\delta\), \(\delta''+\varepsilon''\) aus und berechnet aus allen dreien je eine Bahn. Die Vergleichung dieser Bahn mit den Beobachtungen gibt die Mittel an die Hand, um auf die richtigen Bahnelemente zu schliessen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. \textit{Theoria motus}, art. 120---122.}\endgroup. Die Einzelheiten des Verfahrens können dabei sehr verschieden gewählt werden und an verschiedenen Stellen gibt \textsc{Gauss} hierfür verschiedene Methoden an.
\clearpage\SourceLeaf{568}\HistoricalHead{169}{R}{THEORETISCHE ASTRONOMIE. GAUSS' ERSTE METHODEN DER BAHNBESTIMMUNG.}\HistoricalFoot{XI 2 Abh. 3.}{22}
Im \textit{Handbuch} Bb, sowie in der \textit{Summarischen Übersicht}, art. 9, unter I., erwähnt \textsc{Gauss} zunächst seine »erste Verbesserungsmethode«, die eben darin besteht, dass man aus den drei Hypothesen für \(\delta\) und \(\delta''\) drei Bahnen berechnet, die die beiden äusseren Beobachtungsörter scharf darstellen; sodann berechnet man aus den drei Elementensystemen die mittlere Beobachtung und schliesst aus den Abweichungen dieser durch Interpolation auf diejenigen Werte der Abstände, oder auf diejenigen Werte der Elemente, die auch diesen mittleren Ort so scharf wie möglich darstellen; im Bedarfsfalle wiederholt man das gleiche Verfahren, bis die erwünschte Genauigkeit erreicht ist.

Zur Bestimmung der Bahn aus den verschiedenen Hypothesen dienen die \textit{Vorschriften zur Berechnung der Elemente, aus zweien geozentrischen Örtern, der Zwischenzeit, und den zugehörigen Abständen} in der Nachlassnotiz aus dem \textit{Handbuch} Bb\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke XI, 1, S. 223.}\endgroup. Wie in dieser ganzen Nachlassnotiz, so gibt \textsc{Gauss} auch sonst eine Fülle von Formeln zur Lösung der vorgesetzten Aufgabe, aus denen der Rechner sich die heraussuchen kann, die ihm am bequemsten scheinen. Wie oben schon gesagt, dürfte hiermit die \textit{Tagebuch}notiz Nr. 121 vom Oktober 1801 in Verbindung stehen. Leider ist aus jener Zeit im Nachlass nichts erhalten, was uns Aufschluss über die Entstehung dieser Formeln geben könnte; auch unter den vielen in den \textit{Schedae} Ag und Ah vorhandenen numerischen Rechnungen findet sich keine, die von hypothetischen Werten der Abstände \(\delta\) und \(\delta''\) ausgeht. Nur in der späteren \textit{Scheda} Ai (1802) ist auf S. 14 und anscheinend auch S. 20\,f. ein Bruchstück einer solchen Rechnung für Ceres erhalten. Ebenso beruhen mehrere der Bahnbestimmungen für Pallas, von denen aber die allerersten im Nachlass ebenfalls nicht erhalten sind, auf dieser Methode (\textit{Schedae} Ak zu Anfang und besonders Al).

Dagegen gehen die ältesten erhaltenen Rechnungen, die sich auf Ceres beziehen, und einige auf Pallas bezügliche, von hypothetischen Werten für die Neigung \(i\) und die Knotenlänge \(\AscNode\) aus\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergl. Ebenda, S. 232\,f. und 241\,f.}\endgroup. Vielleicht ist \textsc{Gauss} hier noch von den alten früher bei den grossen Planeten üblichen Methoden beeinflusst, die bis auf \textsc{Kepler} zurückgehen\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Vergl. F. \textsc{Th. Schubert}, \textit{Theoretische Astronomie,} St. Petersburg 1798, II. Teil, §\,101; auch \textsc{Kepler}, \textit{De stella Marte,} Cap. XII.}\endgroup, und bei denen allerdings die Umlaufszeit
\clearpage\SourceLeaf{569}\HistoricalHead{170}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent bekannt war. Wenn nämlich die Beobachtungen während der Oppositionszeit nahe am Knoten liegen, so konnte man zunächst einen Näherungswert für die Knotenlänge finden, und hieraus nicht nur die Neigung, sondern auch die heliozentrischen Koordinaten und die Koordinaten in der Bahn. Die \textsc{Piazzi}schen Beobachtungen der Ceres geben nun die geozentrische Breite am 1. Januar zu \(-3^0\,7'\) und am 11. Februar zu \(-0^0\,36'\), so dass in der Tat der Planet sich kurz vor seinem Durchgang durch den aufsteigenden Knoten befand, und die genannte Methode mit einer Hypothese über die Umlaufszeit sehr wohl zum Ziele führen konnte. Eine solche war sogleich gegeben, weil man in Ceres den zwischen Mars und Jupiter längst vermuteten Planeten sah. Andererseits liefert eine Beobachtung des Planeten in der Ekliptik (\(\beta=0\)) zwei einfache Gleichungen für \(\delta\), \(r\) und die Länge. Es ist möglich, dass \textsc{Gauss} diese beiden Wege vorgeschwebt haben, die er sehr bald durch seine »formulae permultae« verfeinerte. Auch die \textsc{Gauss}sche klassische Methode beginnt mit Näherungswerten der Grössen \(P\) und \(Q\), aus denen \(i\), \(\AscNode\) und die heliozentrischen Örter gefunden werden. In seinen numerischen Rechnungen löst \textsc{Gauss} nun meist die Aufgabe so, dass er hypothetische Werte von \(i\) und \(\AscNode\) an die Spitze stellt, daraus als erstes Geschäft die Radienvektoren und die Längen in der Bahn für alle drei Beobachtungen berechnet, sodann die Bahn aus den beiden äusseren Örtern in der Bahn bestimmt und schliesslich aus den gefundenen Bahnelementen den mittleren Ort (ebenfalls in der Bahn) berechnet und seine Abweichung von der Beobachtung feststellt. Indem er dies für drei Hypothesen, etwa: 1. \(i\), \(\AscNode\); 2. \(i+\varepsilon_1\), \(\AscNode\); 3. \(i\), \(\AscNode+\varepsilon_2\) ausführt, erhält er aus den genannten Abweichungen die nötigen Daten, um verbesserte Werte von \(i\) und \(\AscNode\) zu interpolieren, mit denen er dieselbe Rechnung wiederholt\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Siehe Werke XI, 1, S. 241 f.; vergl. auch ebendort S. 229.}\endgroup.

Die von hypothetischen Werten von \(i\) und \(\AscNode\) ausgehende Methode nennt \textsc{Gauss} sowohl in der Nachlassnotiz wie in der \textit{Summarischen Übersicht} seine »Zweite Verbesserungsmethode«. Bei ihr ist die Aufgabe zu lösen: \textls[120]{Aus zwei geozentrischen Örtern, der Neigung und der Länge des Knotens die Bahn zu berechnen}, und zwar zerfällt diese Aufgabe in zwei Einzelaufgaben, Erstens: \textls[120]{Aus einem geozentrischen Orte, der Neigung und}
\clearpage\SourceLeaf{570}\HistoricalHead{171}{R}{THEORETISCHE ASTRONOMIE. GAUSS' ERSTE METHODEN DER BAHNBESTIMMUNG.}\HistoricalFoot{}{22*}\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent\textls[120]{der Länge des Knotens, die heliozentrische Länge in der Bahn und den Abstand von der Sonne zu finden,} welche Aufgabe für jede der beiden äusseren Beobachtungen zu lösen ist, und Zweitens: \textls[120]{Aus zwei heliozentrischen Längen in der Bahn und den zugehörigen Abständen von der Sonne die Bahnelemente zu finden.}

Die Lösung der ersten Einzelaufgabe finden wir in der einfachsten Form im \textit{Handbuch} Bb\footnote{Werke XI, 1, S. 228.}. \textsc{Gauss} hat sich aber mit ihr anscheinend vielfach beschäftigt. In der \textit{Scheda} Ag, S. 5\footnote{Ebenda, S. 232 f.}, ist sie mit Beispielen in derselben Weise gelöst wie an der eben erwähnten Stelle; weiter finden wir aber in der \textit{Scheda} Ag, S. 56, und im \textit{Handbuch} Bb, S. 15, eine weitere Ausführung derselben Aufgabe zum Zwecke, ihre Auflösung für logarithmisches Rechnen geschmeidiger zu gestalten, und endlich hat \textsc{Gauss} diese letztere Lösung in der Monatl. Corr., Juni 1802\footnote{Werke VI, S. 87.} veröffentlicht.

Die zweite Einzelaufgabe bietet reizvollere Einzelheiten. Die Lösung kann auch nicht explizit erfolgen. Wenn die Bahnelemente noch völlig unbekannt sind, so geht \textsc{Gauss} von einem Näherungswert des Parameters der Bahn \(p\) aus und der Kunstgriff, durch den er sich diesen Näherungswert verschafft, verdient besonders hervorgehoben zu werden. Er findet sich angedeutet im \textit{Handbuch} Bb, ausführlicher dargestellt in der \textit{Summarischen Übersicht}\footnote{Ebenda, S. 161.} und besteht im Grunde aus einer mechanischen Quadratur:

Der Sektor \(g'\) zwischen den beiden äusseren Beobachtungen ist, wenn man die Masse des Planeten vernachlässigt,
\[
g'=\frac{k}{2}\sqrt{p}\,(t''-t),
\]
\noindent wo \(k\) die \textsc{Gauss}sche Konstante bedeutet. Nimmt man den Erdbahnhalbmesser als Einheit, also die mittlere Bewegung der Erde gleich \(k\), so ist
\[
g'=\frac{\sqrt{p}}{2}\,(U''-U),
\]
\noindent wenn \(U\), \(U''\) die mittleren Längen der Sonne sind; also wird
\clearpage\SourceLeaf{571}\HistoricalHead{172}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\[
\sqrt{p}=\frac{2g'}{U''-U}.
\]
\noindent Es ist aber, wenn \(v\) und \(v''\) die wahren Längen im ersten und dritten Ort und \(w\) eine Integrationsvariable bedeutet,
\[
2g'=\int_{v}^{v''}r^2\,dw=\int_{v}^{v''}\varphi(w)\,dw,
\]
\noindent wofür man nach der Formel von \textsc{Cotes} genähert setzen kann
\[
2g'=\tfrac{1}{2}(\varphi(v)+\varphi(v''))(v''-v)
\]
\noindent oder genauer
\[
2g'=\left(\frac{1}{6}\varphi(v)+\frac{2}{3}\varphi\left(\frac{v+v''}{2}\right)+\frac{1}{6}\varphi(v'')\right)(v''-v).
\]
\noindent Es wird also für die erste rohe Annäherung
\[
2g'=\tfrac{1}{2}(r^2+r''^2)(v''-v)
\]
\noindent und damit

\noindent\hspace*{1.5em}25)\hfill\(\displaystyle\sqrt{p}=\frac{r^2+r''^2}{2}\cdot\frac{v''-v}{U''-U}\)\hfill\hspace*{3.5em}\par
\noindent und genauer
\[
2g'=\frac{r^2+r''^2+4\mathfrak{R}}{6}(v''-v),
\]
\noindent wenn \(\mathfrak{R}\) der zur Länge \(\frac{v+v''}{2}\) gehörende Radiusvektor des Planeten ist, also

\noindent\hspace*{1.5em}26)\hfill\(\displaystyle\sqrt{p}=\frac{r^2+r''^2+4\mathfrak{R}}{6}\cdot\frac{v''-v}{U''-U}.\)\hfill\hspace*{3.5em}\par
\noindent Für \(\mathfrak{R}\) leitet man aus den Gleichungen
\[
\begin{aligned}
\frac{p}{r}-1&=e\cos\,(v-\pi)\\
\frac{p}{r''}-1&=e\cos\,(v''-\pi)\\
\frac{p}{\mathfrak{R}}-1&=e\cos\left(\frac{v+v''}{2}-\pi\right)
\end{aligned}
\]
\noindent durch Elimination von \(e\) und \(\pi\) den Wert

\noindent\hspace*{1.5em}27)\hfill\(\displaystyle\frac{1}{\mathfrak{R}}=\frac{\frac{1}{2}\left(\frac{1}{r}+\frac{1}{r''}\right)}{\cos\frac{v''-v}{2}}-\frac{2\sin^2\frac{v''-v}{4}}{p\cos\frac{v''-v}{2}}\)\hfill\hspace*{3.5em}
\clearpage\SourceLeaf{572}\HistoricalHead{173}{R}{THEORETISCHE ASTRONOMIE. GAUSS’ ERSTE METHODEN DER BAHNBESTIMM\SourceUncertain{U}{Ü}NG.}
\noindent ab. Nachdem man aus der Formel 25) \(p\) genähert gefunden, ergibt sich \(\mathfrak{R}\) und damit aus 26) auch ein genauerer Wert von \(p\).

Diese Bestimmungsmethode von \(p\) wendet \textsc{Gauss} in einer Werke XI, 1, S. 243 abgedruckten numerischen Bahnbestimmung der Ceres an. Aus dem vorausgesetzten Werte von \(p\) ergibt sich dann leicht die ganze Bahn.

Auch in der \textit{Theoria motus}, art. 86, erwähnt er diese Methode, ohne dass sie dort praktische Verwendung findet. Im Briefe an \textsc{Olbers} vom 21. September 1802 schreibt \textsc{Gauss} den Wert für den Parameter in einer noch bequemeren Form, die sich auch im Nachlass in der \textit{Scheda} Ag, S. 3, vorfindet.

Anstatt die Bahnbestimmung mit einem vorausgesetzten Wert von \(p\) vorzunehmen, kann man auch von genäherten Werten der Exzentrizität oder der Perihellänge ausgehen, wie \textsc{Gauss} im \textit{Handbuch} Bb\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Werke XI, 1, S. 226.}\endgroup{} und in der \textit{Summarischen Übersicht} zeigt\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Vergl. auch art. 80---81 der \textit{Theoria motus}.}\endgroup; indessen ist dies nur angängig, wenn man diese Grössen schon genähert kennt.

Im \textit{Handbuch} Bb gibt \textsc{Ga\SourceUncertain{u}{ü}ss} noch eine \textit{Dritte Verbesserungsmethode} an, die von hypothetischen Werten von \(i\) und \AscNode{} ausgeht, nebst einem Beispiel\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{Werke XI, 1, S. 229.}\endgroup.

\bigskip\Needspace{6\baselineskip}
\begin{center}8. \textls[120]{Verbesserung der Bahn nach den älteren Methoden.}\end{center}

Hat man jetzt durch Lösung beider Einzelaufgaben die genäherten Bahnen gefunden, die unter den für \(i\) und \AscNode{} oder \(\delta\) und \(\delta''\) gemachten Hypothesen die beiden äusseren Beobachtungen scharf darstellen, so berechnet man, wie bereits erwähnt, aus den Bahnelementen den mittleren Ort und stellt seine Abweichung vom beobachteten fest. Hier benutzt nun \textsc{Gauss} bei seinen im Nachlass erhaltenen Rechnungen zur Bahnbestimmung den mittleren heliozentrischen Ort, während er im \textit{Handbuch} Bb den geozentrischen dafür empfiehlt; das erstere ist das bequemere.

Nachdem für die drei Hypothesen von \(i\) und \AscNode{} die entsprechenden Fehler des mittleren Orts gefunden sind, bestimmt \textsc{Ga\SourceUncertain{u}{ü}ss} die wahren Werte dieser Grössen durch Interpolation; die numerische Ausführung erhellt aus einem Werke XI, 1, S. 248 abgedruckten Beispiel. Im Nachlass finden sich dar-
\clearpage\SourceLeaf{573}\HistoricalHead{174}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent über keine weiteren Aufzeichnungen; in der \textit{Theoria motus} handeln die art. 120---122 davon.

Im art. 8 der \textit{Summarischen Übersicht} führt \textsc{Gauss} noch eine andere Verbesserungsmethode an, auf die er »erst bei Veranlassung der Pallas verfiel« und die er dort »mit dem glücklichsten Erfolg« anwandte\begingroup\GaussNewcommand{\thefootnote}{1}\footnote{Werke VI, S. 163.}\endgroup). Sie besteht darin, dass man eine gefundene Bahn, die die äusseren Beobachtungen genau und die mittlere mit gewissen Fehlern darstellt, dadurch verbessert, dass man die ganze Rechnung von der Bestimmung von \(\delta\) und \(\delta''\) an von neuem macht und dazu die äusseren Beobachtungen nach ihrem wahren Wert ansetzt, die mittlere jedoch so, dass man an ihr die gefundenen Fehler mit entgegengesetzten Vorzeichen anbringt.

\bigskip\Needspace{6\baselineskip}
\begin{center}9. \textls[120]{Geschichtliches über \textsc{Gauss}' Bahnbestimmungen.}\end{center}
Die älteren Rechnungen zur Bestimmung der Bahn der Ceres befinden sich, soweit sie erhalten sind, in den \textit{Schedae} Ag und Ah und stammen aus dem November 1801; die allerersten aus dem Oktober und vielleicht schon aus dem September sind nicht erhalten. \textsc{Gauss} hat die Elementensysteme, die er bei weiterer Verbesserung der Bahn fand, numeriert. Die Elementensysteme I---III sind nach den \textsc{Piazzi}schen im Septemberheft 1801 der Monatl. Corr. veröffentlichten Beobachtungen berechnet; die Berechnung der als I bezeichneten Elemente\begingroup\GaussNewcommand{\thefootnote}{2}\footnote{Vergl. Werke XI, 1, S. 232 f.}\endgroup) geschah nach der »Dritten Verbesserungsmethode«, von der er später in der \textit{Theoria motus}, art. 82 (vergl. auch art. 126) sagt, dass sie »orbitae dimensiones eruendi magnam praecisionem nunquam admittet, nisi tria loca heliocentrica intervallis considerabilibus ab invicem distent«.

Dabei ist bemerkenswert, dass auch hier von einer Hypothese über \(i\) und \(\AscNode\) ausgegangen wird, ohne dass aus dem Nachlass ersichtlich ist, wie die Ausgangswerte (\(\AscNode=81^0\,27'\,4\overset{\prime\prime}{,}62\); \(\log\operatorname{tg}i=9{,}2621790\)) erlangt worden sind\begingroup\GaussNewcommand{\thefootnote}{3}\footnote{Vergl. oben S. 169.}\endgroup). Auch ist auffallend, dass \textsc{Gauss} keine runden Anfangswerte für sie annimmt, sondern z.\,B. in \(\AscNode\) die Sekunden zu \(4\overset{\prime\prime}{,}62\) ansetzt. Dass er sie bis auf Hundertel Sekunden überhaupt ansetzt, darf weniger verwundern, weil
\clearpage\SourceLeaf{574}\HistoricalHead{175}{R}{THEORETISCHE ASTRONOMIE.\quad GESCHICHTLICHES ÜBER GAUSS' BAHNBESTIMMUNGEN.}
\noindent er ja eine möglichst scharfe Darstellung der \textsc{Piazzi}schen Beobachtungen beabsichtigte, wenn auch diese Genauigkeit bei der ersten Bahnbestimmung und mit Rücksicht darauf überflüssig sein mag, dass die Beobachtungen selbst nicht entsprechend genau sind. Aber \textsc{Gauss} liebte es bekanntlich, mit einer übertriebenen Anzahl von Stellen zu rechnen, auch da, wo nicht, wie hier, eine gewisse Begründung dafür gefunden werden kann\textsuperscript{1})\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Vergl. \textsc{Ph. Maennchen}, \textit{Gauss als Zahlenrechner}, Werke X, 2, Abh. 6.}\endgroup. Wahrscheinlich aber ist die Ableitung der Elemente I nicht die erste Bahnbestimmung der Ceres, die \textsc{Gauss} ausgeführt hat; jedenfalls sind die Rechnungen, die vor der \textit{Scheda} Ag liegen, verloren gegangen\textsuperscript{2})\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{\textsc{Gauss} sagt in der Einleitung zur \textit{Theoria motus} (Werke VII, 1906, S. 8), dass er die erste Bahnbestimmung der Ceres im Oktober 1801 gemacht habe.}\endgroup, wie es ja auch gewiss mit der Entwicklung der Formeln aus dem September und dem Oktober der Fall ist, die wir in den Stücken Bb, Ag und an anderen Stellen des Nachlasses fertig zusammengestellt finden.

Der erhaltene Teil der Rechnung der Elemente I\textsuperscript{3})\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{Werke XI, 1, S. 232 f.}\endgroup{} bezieht sich nur auf die Bahnbestimmung aus der ersten Hypothese über \(i\) und \AscNode{} und schliesst mit der Berechnung der Zwischenzeiten zwischen den drei Beobachtungen; es findet sich dann nur noch die Bemerkung: »Durch Interpolation fand man sodann folgende Elemente, welche die beiden äussern Beobachtungen genau, die mittlere mit \(+\,1\overset{\prime\prime}{,}84\) Fehler in der Länge und \(-\,2\overset{\prime\prime}{,}36\) in der Breite\textsuperscript{4})\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotetext{Werke VI, S. 200. --- \textsc{Brdl.}}\endgroup{} darstellen«, worauf die ungeordnet angegebenen Werte der Elemente I folgen, ohne dass angegeben ist, wie diese Interpolation ausgeführt wurde.

Es scheint übrigens, dass die \textit{Scheda} Ag ursprünglich aus losen Blättern bestand, die erst nach ihrer Benutzung geheftet wurden, so dass das Auftreten von Lücken erklärlich ist. Von der Berechnung der Elemente II ist kaum etwas erhalten.

Nachdem \textsc{Gauss} auch diese abgeleitet und gesehen hatte, dass beide Elementensysteme I und II die \textsc{Piazzi}schen Beobachtungen gut darstellten, sandte er beide an v. \textsc{Zach}, wie aus einem im \textsc{Gauss}archiv vorhandenen Brief v. \textsc{Zachs} hervorgeht. Da dieser inzwischen die kleine Abhandlung von \textsc{Piazzi} mit den verbesserten Beobachtungen erhalten hatte, so teilte er die letzteren sofort \textsc{Gauss} mit, der aber schon mit der Berechnung seiner Elemente III fast fertig war. Diese, sowie die auf Grund der verbesserten \textsc{Piazzi}schen Beobachtungen
\clearpage\SourceLeaf{575}\HistoricalHead{176}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent berechneten Elemente IV, teilte er nun auch v.~\textsc{Zach} mit und fügte eine Ephemeride bei, die vom 25. November bis 31. Dezember reichte.\ \ v.~\textsc{Zach} veröffentlichte die gesamten bisherigen Resultate von \textsc{Gauss} im Dezemberheft 1801 der Monatl. Corr.\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Werke VI, S.~199.}\endgroup.\ \ Nachdem v.~\textsc{Zach} und viele andere die Ceres auch nach der \textsc{Gauss}schen Ephemeride im Dezember bei meist ungünstigem Wetter vergebens gesucht hatten, konnte v.~\textsc{Zach} endlich im Februarheft 1802 von der glücklichen Wiederauffindung des Planeten berichten.\ \ Brieflich hatte er sie \textsc{Gauss} am 17. Januar 1802 mitgeteilt.\ \ In der Nacht vom 31. Dezember auf den 1. Januar konnte v.~\textsc{Zach} nämlich feststellen, dass ein am 7. Dezember von ihm beobachteter verdächtiger Stern die Ceres war.\ \ Am 1. Januar fand auch \textsc{Olbers} den Planeten auf; sein Ort stimmte sehr genau mit der \textsc{Gauss}schen Ephemeride überein.\ \ \textsc{Gauss} scheint von der Wiederauffindung der Ceres durch \textsc{Olbers} zuerst aus den Zeitungen gehört zu haben und er richtete an diesen am 18. Januar einen Brief, um \textsc{Olbers}' Beobachtungen zu erhalten; mit diesem Brief beginnt der Briefwechsel zwischen beiden Männern, aus dem man, ebenso wie aus den fortgesetzten Mitteilungen v.~\textsc{Zachs} über die Beobachtungen und Berechnungen der Ceres in der Monatl. Corr.\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Ebenda, von S.~199 an.}\endgroup{} entnehmen kann, wie die darauf folgende Zeit nun für \textsc{Gauss} fast gänzlich mit neuen Verbesserungen der Ceresbahn ausgefüllt war.

Nach der Wiederauffindung der Ceres, bis zu der \textsc{Gauss} noch ein Elementensystem V berechnet hatte, machte er sich sogleich daran, die neuen \textsc{Zach}schen Beobachtungen damit zu vergleichen und v.~\textsc{Zach} sagt in der Monatl. Corr. vom März 1802\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{Ebenda, S.~206.}\endgroup: »Als ich dem Dr. \textsc{Gauss} die Nachricht von der glücklichen Auffindung der so sehnlichst erwarteten Ceres, und meine drei ersten Beobachtungen derselben mitgeteilt hatte, so war das erste, was er nach Empfang derselben tat, dass er sie sogleich nach seinen oben angezeigten Elementen V berechnete.\ \ Er fand den Fehler bei der ersten Beobachtung vom 7. Dezember in AR \(+24'\,8''\); bei der zweiten vom 11. Januar \(+30'\,53''\); bei der dritten vom 16. Januar \(+31'53''\).\ \ Nach seinen (verbesserten) Elementen IV weichen \textperiodcentered sie nach einem Überschlage in folgender Ordnung ab: \(+14\tfrac{1}{2}\) Minuten, \(+19\tfrac{3}{4}\) Minuten, \(+20\tfrac{1}{2}\) Minuten.\ \ Dass diese
\clearpage\SourceLeaf{576}\HistoricalHead{177}{R}{THEORETISCHE ASTRONOMIE. GESCHICHTLICHES ÜBER GAUSS’ BAHNBESTIMMUNGEN.}\HistoricalFoot{XI\,2 Abh.\ 3.}{23}
\noindent Elemente IV der Wahrheit etwas näher kommen, als die V, hält Dr.\ \textsc{Gauss} für Zufall; vielleicht ist es aber auch zum Teil Folge der Einwirkung der Planetenstörungen bei den \textsc{Piazzi}schen Beobachtungen, besonders auf die Breiten.«

In der Folgezeit ist ein grosser Teil von \textsc{Gauss}’ Zeit durch Bahnverbesserung und Berechnungen, auch der inzwischen entdeckten Pallas (April 1802), der Juno (September 1804) und der Vesta (März 1807) in Anspruch genommen. Die erste Bahn für Vesta berechnete \textsc{Gauss} in nur 10 Stunden\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Vergl. Werke VI, S. 285---286.}\endgroup). Da er sich ausserdem wohl Sorgen um seine Zukunft machte, da ferner die Berufungen nach Petersburg (von 1802 an) und nach Landshut (1802), sowie die Aussicht auf die Berufung nach Göttingen in jene Zeit fielen, und da er sich auch längere Zeit auf der Sternwarte Seeberg (1803) aufhielt, so dauerte nicht nur die Unterbrechung seiner mathematischen Untersuchungen an, sondern auch die weitere Ausfeilung seiner Methoden zur Bahnbestimmung und die Vorbereitung der \textit{Theoria motus} unterblieb, bis er diese endlich im Jahre 1806 wieder vornahm. Im Jahre 1805 hatte er begonnen, die Störungen der Ceres zu entwickeln; aber auch hier gab es viel zu rechnen, und dass er schliesslich selbst das Unbehagliche dieser dauernden mechanischen Beschäftigung empfand, zeigt ein Brief an \textsc{Olbers} vom 10. Mai 1805 in dem er sagt: »Die Methode, nach der ich die Ceresstörungen zu berechnen angefangen hatte, habe ich doch wieder aufgegeben. Das gar zu viele mechanische tote Rechnen, was ich dabei vor mir sah, hat mich abgeschreckt.« Auch die Nr.\ 122 des \textit{Tagebuchs}\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{Werke XI, 1, S. 563.}\endgroup) gibt dem Ausdruck. In den Jahren 1806---1807 entstanden dann endlich die verfeinerten Methoden der \textit{Theoria motus}.

\bigskip\Needspace{8\baselineskip}
\begin{center}\textls[200]{10. Übersicht über die verschiedenen Methoden}\\
\textls[200]{der Bahnbestimmung aus hypothetischen Werten von} \(\delta\) \textls[200]{und} \(\delta''\)\\
\textls[200]{oder von} \(i\) \textls[200]{und} \(\AscNode\).\end{center}

Eine ausführlichere Schilderung der verschiedenen in Betracht kommenden Methoden der Bahnbestimmung gibt \textsc{Gauss} in der \textit{Theoria motus}, art.\ 124---129. Er bespricht dort zehn verschiedene Methoden, von denen die fünf ersten von hypothetischen Werten von \(\delta\), \(\delta''\) oder, was auf dasselbe hinaus-
\clearpage\SourceLeaf{577}\HistoricalHead{178}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent kommt, von $r$, $r''$ und die fünf letzten in ähnlicher Weise von hypothetischen Werten für $i$ und \AscNode{} ausgehen.

Bei der ersten Methode berechnet man aus $\delta$ und $\delta''$ Radiusvektor, heliozentrische Länge und Breite im ersten und dritten Ort und hieraus $i$, \AscNode{} und die Längen in der Bahn $v$ und $v''$, wie in der Werke XI, 1, S. 223 abgedruckten Notiz [3.] aus dem \textit{Handbuch} Bb; hieraus findet man die Elemente wie in der Notiz [4.] a.\,a.\,O., S. 224 und hieraus den mittleren geozentrischen Ort, wie in den Notizen [5.] und [6.] ebendort, S. 227 und 228. Die Vergleichung mit dem beobachteten mittleren Ort ergibt die beiden Daten (Fehler in Länge und Breite) für die Interpolation der verbesserten Ausgangswerte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Siehe Werke XI, 1, S. 248.}\endgroup.

Bei der zweiten Methode rechnet man bis zu den Elementen wie in der vorigen; sodann leitet man aber jetzt den heliozentrischen Ort für die mittlere Beobachtung ab; den letzteren rechnet man ausserdem aus dem beobachteten geozentrischen Ort und den für $i$ und \AscNode{} gefundenen Werten. Die Vergleichung beider heliozentrischer Werte liefert die beiden Daten (Fehler in $r$ und $v$) für die Interpolation.

Bei der dritten Methode rechnet man bis zur Bestimmung von $i$, \AscNode, $v$, $v''$, wie bei der ersten, sodann aus $i$, \AscNode{} und dem mittleren beobachteten geozentrischen Ort die Grössen $r'$ und $v'$; hierauf aus den drei heliozentrischen Örtern, also aus $r$, $r'$, $r''$, $v$, $v'$ $v''$ die Elemente und aus den Elementen die beiden Zwischenzeiten zwischen dem ersten und zweiten und zwischen dem zweiten und dritten Ort; die Vergleichung zwischen diesen errechneten Zwischenzeiten und den wahren gibt hier die Daten zur Interpolation.

Die vierte Methode stimmt bis zur Auffindung von $r$, $r'$, $r''$, $v$, $v'$, $v''$ mit der dritten überein; hierauf rechnet man aber die Elemente einmal aus $r$, $r'$, $v$, $v'$ und zweitens aus $r'$, $r''$, $v'$, $v''$. Für jedes Element erhält man so eine Differenz zwischen beiden Systemen. Als Daten für die Interpolation wählt man zwei dieser Elemente aus.

Die fünfte Methode endlich verfährt wie die vierte; jedoch führt man die Rechnung nicht bis zur Bestimmung der Elemente durch, sondern nur bis zu den Grössen $\eta$ und $\eta''$, die das Verhältnis zwischen Sektor und Dreieck ausdrücken\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergl. unten S. 180.}\endgroup{} und benutzt deren Differenz zur Interpolation.
\clearpage\SourceLeaf{578}\HistoricalHead{179}{R}{THEORETISCHE ASTRONOMIE. ÜBERSICHT ÜBER GAUSS' METHODEN D. BAHNBESTIMMUNG.}\HistoricalFoot{}{23*}
Die fünf übrigen Methoden unterscheiden sich von den vorigen nur dadurch, dass man von hypothetischen Werten von \(i\) und \(\AscendingNode\) ausgeht; bei der sechsten und siebenten Methode berechnet man aus \(i\), \(\AscendingNode\) und den beiden äusseren beobachteten Örtern die Grössen \(r\), \(r''\), \(v\), \(v''\) und verfährt dann weiter, wie bei der ersten und zweiten Methode.

Bei der achten bis zehnten Methode leitet man aus \(i\), \(\AscendingNode\) und allen drei beobachteten Örtern die Grössen \(r\), \(r'\), \(r''\), \(v\), \(v'\), \(v''\) ab und verfährt dann weiter wie bei der dritten bis fünften. Für die siebente Methode gelten die Vorschriften der Notiz [7.] aus dem \textit{Handbuch} Bb und für die achte die der Notiz [8.] ebendort\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke XI, 1, S.~228---229.}\endgroup.

\bigskip\Needspace{4\baselineskip}
\begin{center}11.\ \textls[200]{Vervollkommnete Methode der} \textit{\textls[200]{Theoria motus}}.\end{center}
Bei der Schilderung dieser Methoden hält \textsc{Gauss} den Gesichtspunkt fest, dass man die ganze Rechnung für drei vorausgesetzte Wertepaare durchführt, und es finden sich Beispiele für die siebente Methode in der Notiz [III.] aus der \textit{Scheda} Ah\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke XI, 1, S.~241.}\endgroup{} und für die achte in der Notiz [II.] aus Ag\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Ebenda, S.~232.}\endgroup. Es handelt sich hierbei um das oben (S.~158) als »reine Versuchsmethode« bezeichnete Verfahren.

Das Festhalten an dieser mag hier auffallen, da doch die vollkommenere in der \textit{Theoria motus} wirklich durchgeführte Methode anstelle der Interpolation aus drei Wertepaaren die Methode der sukzessiven Annäherung setzt\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Vergl. \textit{Theoria motus}, art.~135.}\endgroup, die sogleich besprochen werden soll.

Oben ist geschildert, wie \textsc{Gauss} in der \textit{Theoria motus} mit einem gewissen Anklang an seine ältesten Methoden sich einen Näherungswert für den Abstand \(r'\) des Himmelskörpers im mittleren Beobachtungsort verschafft\begingroup\GaussNewcommand{\thefootnote}{5)}\footnote{Vergl. die Gleichungen \SourceUncertain{20}{26}) und 21).}\endgroup. Dabei bilden hier die beiden Grössen \(P\) und \(Q\) den Ausgangspunkt der Annäherungen, ähnlich wie es früher \(\delta\) und \(\delta''\) oder \(i\) und \(\AscendingNode\) gewesen waren, und in der ersten Annäherung ist
\begin{flalign*}
\text{28)}&&P=\frac{\theta''}{\theta},\quad Q=\theta\theta''.&&
\end{flalign*}
\clearpage\SourceLeaf{579}\HistoricalHead{180}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
Wenn man in voller Analogie mit den älteren Methoden der Rechnung hypothetische Werte von \(P\) und \(Q\) zugrunde legen würde, so würde man so vorgehen, dass man mit drei Hypothesen, etwa:
\begin{gather*}
1.\ \ P_0=\frac{\theta''}{\theta},\quad Q_0=\theta\theta'';\qquad 2.\ \ P_1=P_0+\varepsilon_1,\quad Q_1=Q_0;\\
3.\ \ P_2=P_0,\quad Q_2=Q_0+\varepsilon_2,
\end{gather*}
\noindent drei Bahnen berechnet, die die beiden äusseren Beobachtungen genau darstellen, und dann aus den Abweichungen der mittleren Beobachtung verbesserte Werte von \(P\) und \(Q\) interpoliert. Man sieht, dass der Nachteil der älteren Methoden darin liegt, dass man in allen drei Hypothesen die Rechnung bis zur Bestimmung der Elemente durchführen muss.

Die neue Methode der \textit{Theoria motus} verlässt den Weg der versuchsweisen interpolatorischen Verbesserung der Ausgangswerte, indem sie erstens nur mit \textls[120]{einer} Hypothese \(P_0\) und \(Q_0\) rechnet und mit der hieraus gefundenen Bahn diese hypothetischen Werte unmittelbar verbessert, und indem sie zweitens auch bei der Berechnung dieser ersten genäherten Bahn nicht bis zur Bestimmung der Elemente durchgeführt zu werden braucht.

Die strengen Werte von \(P\) und \(Q\) (Gleichung 19) lassen sich schreiben\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Es bedeuten: \(\eta\) und \(\eta''\) das Verhältnis des Sektors zum Dreieck zwischen je zwei Orten, \(f, f''\) die halbe Differenz der wahren Anomalien: \(f=\frac{1}{2}(v''-v')\), \(f''=\frac{1}{2}(v'-v)\).}\endgroup
\begin{flalign*}
\text{29)} && P=\frac{\theta''}{\theta}\cdot\frac{\eta}{\eta''},\quad Q=\frac{r'^2}{rr''\eta\eta''\cos f\cos f'\cos f''}\,\theta\theta'' &&
\end{flalign*}
\noindent und das Näherungsverfahren besteht darin, auf möglichst kurzem Wege aus den genäherten Werten von \(P\) und \(Q\) die Grössen \(\eta\), \(\eta''\), \(r\), \(r'\), \(r''\), \(f\), \(f'\), \(f''\) zu finden, um die ersteren damit zu verbessern, bis alles stimmt. Erst wenn die schliesslichen Werte dieser Grössen gefunden sind, werden die Elemente berechnet. Aus den Gleichungen 24) und den vorhergehenden ist ersichtlich, wie \(r\), \(r'\), \(r''\) und \(f'\) gefunden werden; hier können auch gleich die Grössen \(\theta\) und \(\theta''\) wegen Aberration verbessert werden. Es folgt dann die Bestimmung von \(f\) und \(f''\) aus den Gleichungen des art. 144:
\begin{flalign*}
\text{30)} && \begin{aligned}
\sin 2f\phantom{''} &= r\phantom{''}\,\sin 2f'\cdot\frac{n}{n'r'}\\
\sin 2f'' &= r''\sin 2f'\cdot\frac{n''}{n'r'},
\end{aligned} &&
\end{flalign*}
\noindent und es sind jetzt \(\eta\) und \(\eta''\) zu bestimmen.
\clearpage\SourceLeaf{580}\HistoricalHead{181}{R}{THEORETISCHE ASTRONOMIE.\quad METHODE DER THEORIA MOTUS.}
Von der Bestimmung dieser Grössen handeln die art. 88---94 der \textit{Theoria motus}. Den Gang der äusserlich recht verwickelten Rechnung kann man durch die folgenden Formeln deutlich machen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\(g=\frac{1}{2}(E''-E')\) bedeutet die halbe Differenz der exzentrischen Anomalien im zweiten und dritten Ort; ebenso wird \(g''=\frac{1}{2}(E'-E)\) gesetzt.}\endgroup:
\[
\begin{array}{@{}l@{\hspace{4em}}c@{}}
\text{31)} & \displaystyle m=\frac{\theta}{\sqrt{8\cos^3 f\,.\,(rr')^{\frac{3}{2}}}},\quad 2l=\frac{\sqrt{\frac{r'}{r}}+\sqrt{\frac{r}{r'}}}{2\cos f}-1,\quad x=\sin^2\tfrac{g}{2}\\[3ex]
\text{32)} & \displaystyle \sqrt{l+x}+(l+x)^{\frac{3}{2}}\,\frac{2g-\sin 2g}{\sin^3 g}=m\\[3ex]
\text{33)} & \displaystyle \eta=\frac{m}{\sqrt{l+x}}.
\end{array}
\]
Aus der Gleichung 32) ist \(g\) oder \(x\) zu bestimmen. \textsc{Gauss} entwickelt hierzu die Grösse \(\mathrm{X}=\frac{2g-\sin 2g}{\sin^3 g}\) in eine Potenzreihe nach \(x\) und verwandelt diese in einen Kettenbruch. Er setzt sodann
\[
\mathrm{X}=\frac{\frac{4}{3}}{1-\frac{6}{5}(x-\xi)}
\]
\noindent und erhält auf elementarem Wege den ersten der beiden\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Werke VII, 1906, S. 117.}\endgroup{} für \(\xi\) angegebenen Kettenbrüche; vom zweiten sagt er, dass er seine Ableitung an anderer Stelle geben werde, da sie auf weniger elementaren Grundsätzen beruht. Dies ist in den \textit{Disquisitiones generales circa seriem infinitam} \(1+\frac{\alpha\,.\,\beta}{1\,.\,\gamma}x+\cdots\), art. 14\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Werke III, S. 137.}\endgroup{} geschehen, wo er die Beziehungen zwischen den functiones contiguae, und im besonderen die allgemeine Formel für die Kettenbruchentwicklung von
\[
\frac{F(\alpha,\beta+1,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)}
\]
\noindent benutzt. Die Vorarbeiten hierzu finden sich, wie diejenigen zu diesem Kapitel der \textit{Theoria motus} überhaupt, im \textit{Handbuch} Bd (Oktober 1805) und sind teilweise Werke X, 1, S. 326 abgedruckt\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{Man vergleiche auch die Bemerkungen von \textsc{Schlesinger} ebendort S. 330.}\endgroup. \textsc{Gauss} entwirft eine Hilfstafel, die \(\xi\) als Funktion von \(x\) gibt und durch deren Benutzung die Bestimmung von \(x\) und hieraus die von \(\eta\) sich sehr einfach gestaltet.

In derselben Weise wird \(g''\) bezw. \(x''\) und daraus \(\eta''\) bestimmt und somit findet man nach 29) genauere Werte für \(P\) und \(Q\), mit denen die Rechnung
\clearpage\SourceLeaf{581}\HistoricalHead{182}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent (zweite Hypothese) wiederholt wird, bis man definitive Werte für \(\eta\) und \(\eta''\) und für \(g\) und \(g''\) hat; aus diesen ergeben sich (\textit{Theoria motus}, art. 95, 96) die Elemente in einfacher Weise.

Im \textit{Handbuch} Bb, S. 24---34 finden sich Vorarbeiten zu den art. 88---96, die nach der \textit{Tagebuch}notiz\footnotemark[1]) Nr. 125 »Methodum ex duobus locis heliocentricis corporis circa solem moventis eiusdem elementa determinandi novam perfectissimam deteximus« aus dem Januar 1806 zu stammen scheinen; ebenso im \textit{Handbuch} Bd, S. 37---47, worauf sich vermutlich die \textit{Tagebuch}notiz\footnotemark[1]) Nr. 126: »Methodum e tribus planetae locis geocentricis eius orbitam determinandi ad summum perfectionis gradum eveximus«, vom Mai 1806, bezieht.\footnotetext[1]{Werke X, 1, S. 564.}

\bigskip
\begin{center}12. \textls[120]{Besondere Fälle der Bahnbestimmung.}\end{center}
Die Bahnbestimmung eines Planeten aus den ersten nach der Entdeckung gemachten Beobachtungen kennzeichnet sich dadurch, dass der vom Planeten zurückgelegte Teil seiner Bahn und also die Winkel \(2f\), \(2f'\), \(2f''\) zwischen den Radienvektoren klein sind.

Wenn einerseits naturgemäss eine Bahnbestimmung aus einem kleinen Bogen mit grösserer Unsicherheit behaftet ist, so führt andererseits in diesem Falle die \textsc{Gauss}sche Methode sehr schnell zum Ziel, sodass in der Regel schon die zweite Hypothese über \(P\) und \(Q\) zu hinreichend genauen Elementen führt\footnotemark[2]); sie ist aber auch brauchbar, wenn die Beobachtungen weiter auseinander liegen; nur wird man, falls die Konvergenz der Hypothesen zu wünschen übrig lässt, sobald man mit der dritten Hypothese für \(P\) und \(Q\) die Rechnung bis zur Bestimmung des vierten Wertepaares dieser Grössen durchgeführt hat, nicht mit diesem vierten Wertepaare weiterrechnen, sondern durch Interpolation aus den drei ersten Hypothesen einen besseren Näherungswert ansetzen\footnotemark[3]), ähnlich wie bei den älteren Methoden. \textsc{Gauss} hat von Anfang an Wert darauf gelegt, seinen Methoden allgemeine Gültigkeit zu geben und die \textit{Theoria motus} enthält Beispiele, die die verschiedenen vorkommenden Fälle erleuchten. Er schreibt in einem in der Monatl. Corr.\footnotemark[4]) abgedruckten\footnotetext[2]{Vergl. die Rechenbeispiele, art. 150---157 der \textit{Theoria motus}.}\footnotetext[3]{Vergl. das Beispiel art. 158---161 der \textit{Theoria motus}.}\footnotetext[4]{Werke VI, S. 275.}
\clearpage\SourceLeaf{582}\HistoricalHead{183}{R}{THEORETISCHE ASTRONOMIE.\quad BESONDERE FÄLLE DER BAHNBESTIMMUNG.}
\noindent Briefe an v.~\textsc{Zach} vom 8.~Juli 1806: »Es ist mir übrigens überaus lieb, dass ich nicht schon 1802 meine Methode, wie ich die Ceres- und Pallasbahn berechnet hatte, bekannt gemacht habe, so viele Aufforderungen auch deshalb an mich gelangten. Denn seitdem habe ich noch immer an der Vervollkommnung der Methode selbst gearbeitet, besonders in dem vorigen Winter, und ihre jetzige Gestalt sieht ihrer ersten fast gar nicht mehr ähnlich. Um hiervon eine Probe zu geben, will ich nur eines Umstandes erwähnen. Da das Problem so sehr verwickelt ist, so ist es der Natur der Sache nach nicht anders möglich, als dass bei der allerersten Annäherung einige Voraussetzungen gemacht werden müssen, die nur näherungsweise richtig sind (wie z.~B. bei Dr.~\textsc{Olbers}' Methode die ist, dass die Chorden bei der Erde und dem Kometen durch die mittleren radii vectores im Verhältnisse der Zwischenzeiten geschnitten werden). Voraussetzungen von dieser Art liegen also auch nach meiner Methode bei der ersten Annäherung zugrunde, und zwar solche, die desto weniger von der Wahrheit abweichen, je kleiner die Zwischenzeiten sind. Man darf also die Beobachtungen, auf die man die erste Annäherung gründet, nicht gar zu weit von einander entfernt annehmen, weil man sonst vermöge der näherungsweise wahren Voraussetzung bei der ersten Rechnung gar zu weit von der Wahrheit zurückbleiben, und daher zu viele und beschwerliche Wiederholungen der Verbesserungsmethoden machen müsste. Doch konnte ich, wie meine Methode 1802 war, bei der Pallas sogleich Beobachtungen anwenden, die 27 Tage auseinander waren; viel weiter hätte ich indes doch nicht gehen mögen. Dagegen ist jetzt meine Methode so beschaffen, dass ich neulich, als ich die mir von Ihnen gütigst mitgeteilten Beobachtungen \textsc{Orianis} von 1805 zu einem, für mein Werk bestimmten Exempel benutzen wollte, und also dieselben so behandeln musste, als wenn ich von der Pallasbahn noch gar nichts wüsste, sogleich und zwar mit dem allerglücklichsten Erfolge die äussersten, 71 Tage von einander entfernten Beobachtungen zugrunde legen konnte\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Vergl. \textit{Theoria motus}, art. 156. --- \textsc{Brdl}.}\endgroup), und es leidet gar keinen Zweifel, dass ich darin noch beträchtlich weiter hätte gehen können.«

Im art. 159 der \textit{Theoria motus} gibt \textsc{Gauss} ein Beispiel für die Bahnbestimmung der Ceres, bei dem die Beobachtungen 260 Tage auseinanderliegen.

Doch ist hierzu folgendes zu bemerken: In der Gleichung 12) sind \(\frac{b}{a}\),
\clearpage\SourceLeaf{583}\HistoricalHead{184}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent\(\frac{c}{a}\), \(\frac{d}{a}\) bei ersten Bahnbestimmungen mit kurzen Zwischenzeiten grosse Zahlen zweiter Ordnung, und zwar ist \(b\) positiv, \(c\) und \(d\) negativ. Andererseits setzt \textsc{Gauss} die Grössen \(\frac{\vartheta}{r'^{3/2}}\), \(\frac{\vartheta''}{r'^{3/2}}\), deren Summe \(\frac{\vartheta'}{r'^{3/2}}\) und \(e\) als kleine Grössen erster Ordnung voraus.

Im Juno-Beispiel ist rund
\[
\frac{b}{a}=78{,}0,\quad\frac{c}{a}=-38{,}4,\quad\frac{d}{a}=-108{,}5,\quad e=0{,}25.
\]
\noindent Beim Ceres-Beispiel finden dagegen andere Verhältnisse statt; hier ist:
\[
\frac{b}{a}=1{,}10,\quad\frac{c}{a}=+3{,}11,\quad\frac{d}{a}=-2{,}04,\quad e=0{,}08
\]
\noindent und
\[
\frac{\vartheta}{r'^{3/2}}=0{,}52,\quad\frac{\vartheta''}{r'^{3/2}}=0{,}55,\quad\frac{\vartheta'}{r'^{3/2}}=1{,}07.
\]
\noindent Nimmt man die letzteren als klein von erster Ordnung an, so wird
\[
\frac{\vartheta''}{r'^{3/2}}-\frac{\vartheta}{r'^{3/2}}=0{,}03
\]
\noindent klein mindestens von zweiter Ordnung.

\(\delta'\) erscheint also nicht als Unterschied zweier grosser Zahlen zweiter Ordnung, wie beim Juno-Beispiel und ähnlichen, bei denen Fehler in \(\frac{n}{n'}\) und \(\frac{n''}{n'}\) von grossem Einfluss sind; obwohl diese Fehler hier an sich wegen der grossen Zwischenzeiten grösser sind, so werden sie doch durch die kleineren Faktoren \(\frac{c}{a}\) und \(\frac{d}{a}\) nicht merklich vergrössert\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Diese Bemerkung zum Ceres-Beispiel verdanke ich einer Mitteilung von \textsc{Joh. Frischauf}.}\endgroup.

Sind die Zwischenzeiten aussergewöhnlich gross, so wird auch immer aus den ersten Beobachtungen eine genäherte Bahn bereits bekannt sein und man wird dann nicht von den Näherungswerten 28) für \(P\) und \(Q\) ausgehen, sondern gleich genauere Werte für die erste Hypothese nach 29) anwenden (art. 163).

\bigskip
Es gibt bekanntlich eine Reihe von Fällen, in denen die Methode der Bahnbestimmung aus drei Beobachtungen versagt. In den art. 160---162 bespricht \textsc{Gauss} die Fälle, in denen die drei geozentrischen Örter so ausgewählt sind, dass sich die Bahn entweder garnicht oder nur sehr ungenau bestimmen lässt,
\clearpage\SourceLeaf{584}\HistoricalHead{185}{R}{THEORETISCHE ASTRONOMIE. PARABELNAHE ELLIPSEN UND HYPERBELN.}\HistoricalFoot{XI2 Abh.\ 3.}{24}
\noindent nämlich 1. wenn die drei Himmelskörper Sonne, Erde, Planet bei einer der Beobachtungen ganz oder nahezu in einer geraden Linie sich befinden, oder 2. wenn der erste und dritte geozentrische Ort ganz oder nahezu zusammenfallen, oder endlich 3. wenn die drei geozentrischen Örter des Planeten und der heliozentrische Erdort in der mittleren Beobachtung ganz oder nahezu in einem grössten Kreise liegen. Diese Fälle müssen durch eine andere Auswahl der benutzten Beobachtungen vermieden werden.

Den Fall, in dem zwei ganz verschiedene Bahnen den drei Beobachtungen genügen, bespricht \textsc{Gauss} im art. 142; die Entscheidung, in welcher von beiden der Himmelskörper sich bewegt, kann nur durch eine vierte entferntere Beobachtung erbracht werden.

Dem Falle endlich, in dem die Neigung der Bahn gleich Null oder sehr klein ist, passt sich die Methode der Bahnbestimmung aus vier Beobachtungen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textit{Theoria motus}, art. 164---171.}\endgroup{} an, die im wesentlichen auf den gleichen Grundsätzen beruht, wie die aus dreien. \textsc{Gauss} beabsichtigte anfangs, hier eine Bahnbestimmung des Uranus als Beispiel zu geben, konnte aber die dazu nötigen Beobachtungen nicht zusammenbekommen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergl. den Briefwechsel zwischen \textsc{Gauss} und \textsc{Olbers} vom 27. und 31. Januar, 12. März 1807.}\endgroup; er benutzte dann zu diesem Zweck die unmittelbar darauf entdeckte Vesta.

\bigskip\Needspace{6\baselineskip}
\begin{center}\textls[120]{13. Rechnung für parabelnahe Ellipsen und Hyperbeln.}\\\textls[120]{Hyperbolische, parabolische und Kreisbahn-Bestimmung.}\end{center}

Im \textit{Tagebuch} finden wir im April 1806 die Notiz\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Werke X, 1, S. 565.}\endgroup{} Nr. 127: »Methodus nova ellipsin et hyperbolam ad parabolam reducendi«. Diese bezieht sich auf die art. 30---46 der \textit{Theoria motus}, in denen die Berechnung der wahren Anomalie aus der Zeit, und umgekehrt, für parabelnahe Ellipsen und Hyperbeln behandelt wird; entsprechende Vorarbeiten dazu stehen im \textit{Handbuch} Bd, S. 52f. und 91. Bemerkenswert sind dabei die scharfen Untersuchungen der art. 30---32 über die Genauigkeit, mit der sich die wahre Anomalie aus der mittleren ergibt; da diese Genauigkeit zu wünschen übrig lässt, wenn \(e\) nahe gleich Eins ist, so entstanden die Entwicklungen zur Reduktion parabelnaher Ellipsen und
\clearpage\SourceLeaf{585}\HistoricalHead{186}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Hyperbeln auf die Parabel. Nach art. 30 scheint es, als ob \textsc{Gauss} an anderer Stelle sich weiter über die Genauigkeit logarithmischer Rechnungen überhaupt verbreiten wollte.

Zur Bestimmung einer hyperbolischen Bahn wendet \textsc{Gauss} ähnliche Methoden an, wie zu der einer elliptischen Bahn. In der \textit{Theoria motus} gibt er jedoch ein Zahlenbeispiel nur für die Berechnung der Elemente aus zwei Radienvektoren, dem eingeschlossenen Winkel und der Zwischenzeit (art. 105).

\bigskip
Dass \textsc{Gauss} in der \textit{Theoria motus} nicht auf die Bestimmung einer parabolischen Bahn eingeht, mag, wie schon oben gesagt, seinen Grund darin haben, dass diese Aufgabe schon von \textsc{Olbers} in brauchbarer Form gelöst war. Er begann erst später sich damit zu beschäftigen, als er selbst die Bahnen einiger Kometen berechnete. In einem Briefe an \textsc{Olbers} vom 3. Januar 1806 präzisiert er den von \textsc{Olbers} im \S\ 37 seiner Abhandlung noch nicht klar herausgeschälten Fall näher, in dem die \textsc{Olbers}schen Methode nicht anwendbar ist. Dies veranlasste wahrscheinlich \textsc{Olbers} zu seiner Mitteilung vom Juni 1806 im Berliner astronomischen Jahrbuch für 1809\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{W. \textsc{Olbers}, \textit{Sein Leben und seine Werke}, Bd. I, S. 76.}\endgroup.

Im Jahre 1813 bei Gelegenheit der Beschäftigung mit dem Kometen 1813 II fand \textsc{Gauss} eine erhebliche Verbesserung der \textsc{Olbers}schen Methode. Bei dieser lässt sich nämlich in häufig vorkommenden Fällen die Berechnung der Radienvektoren der beiden äusseren Beobachtungen und der Sehne aus dem hypothetischen Abstand von der Erde im mittleren Ort nicht scharf genug ausführen. \textsc{Gauss} gibt hierfür andere Formeln, die den Hauptinhalt der Abhandlung \textit{Observationes Cometae secundi a. 1813}\ .\ .\ .\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Werke VI, S. 25.}\endgroup{} bilden und sich auch in seinem Briefe an \textsc{Olbers} vom 25. Juli 1813 finden.

Im Jahre 1815 endlich beschäftigte er sich eingehender mit der parabolischen Bahnbestimmung; er gibt nicht nur der \textsc{Lambert}schen Gleichung eine andere Gestalt, sondern entwickelt auch eine Reihe anderer wichtiger Beziehungen. Er begann den Entwurf einer Notiz \textit{Allgemeine Theorie der Berechnung der Kometenbahnen}, dem er ein im Briefe an \textsc{Olbers} vom 13. Januar 1815 erwähntes Musterbeispiel beifügt. Die entsprechenden Bruchstücke aus dem Nachlass sind Werke VII, 1906, S. 323---374 abgedruckt; dazu ge-
\clearpage\SourceLeaf{586}\HistoricalHead{187}{R}{THEORETISCHE ASTRONOMIE.\quad HYPERBOLISCHE UND PARABOLISCHE BAHNEN.}\HistoricalFoot{}{24*}
\noindent hört auch eine Tafel zur Berechnung der wahren Anomalie, die vollständiger ist als die \textsc{Barker}sche. Er schreibt darüber an \textsc{Olbers} am 29. Mai 1815: »Meine theoretischen Untersuchungen über die Berechnung der Kometenbahnen im allgemeinen hätte ich wohl einige Neigung, in Zukunft einmal in einem eigenen Werke bekannt zu machen, als Supplement zu meiner \textit{Th. M. C. C.} Es könnte vielleicht 6---8 Bogen stark werden, und ich würde dann noch eine Tafel für die parabolische Bewegung von einer neuen Einrichtung beifügen, deren Gebrauch noch etwas bequemer ist als der der \textsc{Barker}schen. Diese möchte auch noch 3 Bogen betragen. Der Grund dazu ist schon gelegt, wobei mir Herr \textsc{Encke} noch geholfen hat« und an \textsc{Schumacher} am 5. Januar 1845: »Das Zusatzkapitel, welches ich einmal zu der \textit{Th. M. C. C.} zu machen im Sinn hatte, würde die Berechnung der rein parabolischen Bahn betroffen haben. Eigentlich ausgearbeitet ist darüber niemals etwas gewesen; einzelnes ist aber so aufgeschrieben, dass ich es später danach wohl wiederherstellen könnte. Allein meine nächsten Arbeiten werden sich jedenfalls auf die Fortsetzung meiner geodätischen (theoretischen) Untersuchungen beziehen.«

Das Problem der Kreisbahn mag \textsc{Gauss} übergangen haben, weil sich nur in besonderen Fällen, z. B. wenn die Beobachtungen zur Bestimmung einer Ellipse nicht ausreichen, die Berechnung einer solchen empfiehlt und diese »Arbeit sich durch eine sehr leichte und einfache Rechnung erledigen lässt«\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Einleitung zur \textit{Theoria motus}, Werke VII, 1906, S. 6.}\endgroup); bei der Ceres hatte sich die Unzweckmässigkeit der Berechnung einer Kreisbahn in vollem Masse gezeigt. Jedoch findet sich in dem bekannten Lehrbuch von \textsc{Klinkerfues}\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{S. Fussnote, S. 165.}\endgroup) eine Methode der Kreisbahnbestimmung, die von \textsc{Gauss} herrührt und Werke XI, 1, S. 253 abgedruckt ist.

\bigskip\Needspace{6\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-586b}{}\HistoricalHead{187}{R}{THEORETISCHE ASTRONOMIE.\quad HYPERBOLISCHE UND PARABOLISCHE BAHNEN.}
\begin{center}\textbf{III.\quad Bahnverbesserung aus einer grösseren Reihe von Beobachtungen.}\end{center}
\begin{center}1.\ \textls[120]{Einleitendes}.\end{center}
Die \textsc{Gauss}schen Methoden zur Verbesserung einer Planetenbahn aus einer grösseren Reihe von Beobachtungen treten uns an vielen zertreuten Stellen seiner Veröffentlichungen und seines Nachlasses entgegen und daher dürfte eine Zusammenstellung erwünscht sein. Im dritten Abschnitt der \textit{Theoria}
\clearpage\SourceLeaf{587}\HistoricalHead{188}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent\textit{motus} finden wir in erster Linie die Begründung der zur Anwendung kommenden Methode der kleinsten Quadrate, in der \textit{Disquisitio de elementis ellipticis Palladis} dagegen die eigentlichen astronomischen Formeln.

Über die Bildung der Normalörter spricht \textsc{Gauss} in den art. 173---174 der \textit{Theoria motus}; in seinen praktischen Rechnungen legt er die Normalörter meist in den Augenblick der Opposition in Länge, wodurch die Rechnung möglichst vereinfacht wird. Die Zeit der Opposition ergibt sich aus der Gleichheit der heliozentrischen Länge der Erde und der aus den Beobachtungen folgenden geozentrischen Länge des Planeten; beiden ist dann auch die heliozentrische Länge des Planeten gleich, die neben der aus den Beobachtungen folgenden geozentrischen Breite die Grundlage für die Bahnverbesserung bietet. Diese Methode ist natürlich nur dann anwendbar, wenn in der Nähe der Opposition Beobachtungen in genügender Zahl vorliegen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Man vergleiche hierzu auch die Notizen Werke VII, 1906, S. 310.}\endgroup.

\bigskip
\begin{center}2. \textls[120]{Bahnverbesserung aus vier Oppositionen.}\end{center}

In der \textit{Disquisitio de elementis ellipticis Palladis} benutzt \textsc{Gauss} zur Bahnverbesserung zwei verschiedene Verfahren; das erstere (art. 5---8), das in ähnlicher Weise auch bei seinen Störungsrechnungen zur Anwendung kommt (vergl. S. 192), soll hier so geschildert werden, wie es in der \textit{Disquisitio} benutzt wird, indem nämlich nur vier Oppositionen benutzt werden; wegen des zweiten sehe man Seite 193. Beim ersteren findet die Methode der kleinsten Quadrate nur teilweise Anwendung; es kann folgendermassen geschildert werden:

Da Neigung und Knotenlänge bereits ziemlich genau bekannt zu sein pflegen, so ist es auch die Reduktion auf die Ekliptik und daher lassen sich die Längen in der Bahn, nur mit einem sehr kleinen Fehler behaftet, berechnen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Man kann hierzu die direkte Formel
\[
\mathrm{tg}\,(v-\AscNode)=\frac{\mathrm{tg}\,(\alpha-\AscNode)}{\cos i}
\]
\noindent benutzen; schärfer rechnet man nach der Formel (vergl. \textit{Theoria motus,} art. 50)
\[
\sin\,(v-\alpha)=2\sin^2\frac{i}{2}\sin\,(v-\AscNode)\cos\,(\alpha-\AscNode)
\]
\noindent indem man für \(v-\AscNode\) den aus der ersteren berechneten Wert benutzt, wodurch man gleichzeitig eine Kontrolle erhält.\par
\hspace*{\parindent}Es bedeuten: \begin{tabular}[t]{@{}l@{}}\(v\) die wahre Länge in der Bahn,\\ \(\alpha\) die heliozentrische Länge.\end{tabular}}\endgroup. Man gewinnt hierdurch den Vorteil, dass man die Verbesserung
\clearpage\SourceLeaf{588}\HistoricalHead{189}{R}{THEORETISCHE ASTRONOMIE. BAHNVERBESSERUNG AUS VIER OPPOSITIONEN.}
\noindent der Elemente getrennt, einerseits für die Länge des Perihels, die Exzentrizität, die mittlere tägliche Bewegung und die Länge in der Epoche, und andererseits für die Neigung und die Länge des Knotens ausführen kann; dadurch hat man nur mit vier Unbekannten zu operieren, von denen sich noch eine, die Verbesserung der Länge in der Epoche, sofort eliminieren lässt.

Aus den Längen in der Bahn \(v\) berechnet \textsc{Gauss} mit den genäherten Werten von \(\pi\) und \(\varphi\) die mittlere Anomalie \(M\) und ihre Ableitungen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\(\begin{array}[t]{@{}r@{\;=\;}l@{}}M&\text{mittlere Anomalie,}\\(M)&\text{berechneter genäherter Wert der mittleren Anomalie}\\\mu&\text{mittlere Bewegung,}\\\varepsilon&\text{mittlere Länge in der Epoche,}\\t,\,t'\ \ldots&\text{seit dem Periheldurchgang verflossene Zeit,}\\w&v-\pi=\text{wahre Anomalie,}\\\varphi&\text{Exzentrizitätswinkel; }e=\sin\varphi.\end{array}\)}\endgroup

\medskip\noindent\hspace*{2em}34)\hfill\(\displaystyle\frac{\partial M}{\partial\pi}=-\frac{\cos^3\varphi}{(1+e\cos w)^2}=m\)\hfill\null\par
\noindent und\par
\noindent\hspace*{2em}35)\hfill\(\displaystyle\frac{\partial M}{\partial\varphi}=m\,\frac{(2+e\cos w)\sin w}{\cos\varphi}=n\)\hfill\null\par
\noindent und erhält so für jeden Normalort eine Beziehung von der Form\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup

\medskip\noindent\hspace*{2em}36)\hfill\(\displaystyle M=(M)+m\Delta\pi+n\Delta\varphi,\)\hfill\null\par\medskip
\noindent also bei vier Oppositionen vier solche Gleichungen für \(M\), \(M'\), \(M''\), \(M'''\).\quad Da
\[
\begin{gathered}
\begin{aligned}
M\;&=\varepsilon-\pi+\mu t\\
M'&=\varepsilon-\pi+\mu t'
\end{aligned}\\
\text{usw.}
\end{gathered}
\]
\noindent so ergeben sich durch Elimination von \(\varepsilon-\pi\) drei Gleichungen

\medskip\noindent\hspace*{2em}37)\hfill\(\displaystyle\begin{aligned}
\mu(t'-t)\;\;&=(M')-(M)+(m'-m)\,\Delta\pi+(n'-n)\,\Delta\varphi\\
\mu(t''-t')\;&=(M'')-(M')+(m''-m')\,\Delta\pi+(n''-n')\,\Delta\varphi\\
\mu(t'''-t'')&=(M''')-(M'')+(m'''-m'')\,\Delta\pi+(n'''-n'')\,\Delta\varphi.
\end{aligned}\)\hfill\null\par\medskip
\noindent Aus diesen lässt sich auch \(\mu\) sofort eliminieren und daher \(\Delta\pi\) und \(\Delta\varphi\) durch eine kurze Rechnung bestimmen, worauf auch sogleich \(\mu\) und \(\varepsilon\) gefunden werden.

Die auf diese Weise gefundenen Werte von \(\mu\), \(\varepsilon\), \(\pi\) und \(\varphi\) sind noch mit dem Fehler der vorausgesetzten Werte von \(i\) und \AscNode{} behaftet, aber nur soweit dieser durch die Reduktion auf die Ekliptik eingeht, also mit einem sehr geringen Betrage. Man berechnet aus ihnen die Radienvektoren in den
\clearpage\SourceLeaf{589}\HistoricalHead{190}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent vier Beobachtungen und erhält daraus die heliozentrischen Breiten \(\gamma\) nach der Formel\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{\begin{tabular}[t]{@{}r@{\ }l@{}}\(\varbeta={}\) & geozentrische Breite,\\ \(\gamma={}\) & heliozentrische Breite,\\ \(r={}\) & Radiusvektor,\\ \(R={}\) & Radiusvektor der Erde.\end{tabular}}\endgroup):

\noindent\hspace*{2.5em}38)\hfill\(\displaystyle\sin\,(\varbeta-\gamma)=\frac{R\sin\varbeta}{r}.\)\hfill\hspace*{5em}\par

Um auf den Einfluss der Fehler in \(i\) und \(\Node\) Rücksicht zu nehmen, setzt \textsc{Gauss}

\noindent\hspace*{2.5em}39)\hfill\(\displaystyle\gamma=(\gamma)+\left(\frac{d\gamma}{d\Node}\right)\Delta\Node+\left(\frac{d\gamma}{di}\right)\Delta i=(\gamma)+a\Delta\,\Node+b\Delta i,\)\hfill\hspace*{2em}\par

\noindent wo \((\gamma)\) der berechnete Wert für die heliozentrische Breite ist. Über die Differentialquotienten \(\left(\frac{d\gamma}{d\Node}\right)\) und \(\left(\frac{d\gamma}{di}\right)\) sagt \textsc{Gauss}, dass er sie nicht auf analytischem Wege, sondern auf numerischem bestimmen wolle. Der Grund hierfür ist vielleicht der, dass die erstere Bestimmungsart, wenn sie streng ausgeführt wird, etwas verwickelt ist; denn \(\left(\frac{d\gamma}{d\,\Node}\right)\) und \(\left(\frac{d\gamma}{di}\right)\) sind nicht gleich den partiellen Ableitungen von \(\gamma\) im gewöhnlichen Sinne, weil \(\gamma\) nicht aus den Elementen allein, sondern aus dem beobachteten \(\varbeta\) abgeleitet ist und die Fehler \(\Delta i\) und \(\Delta\,\Node\) hier nur bei der Reduktion auf die Ekliptik und damit implizite in die Elemente \(\pi\) und \(\varphi\), sowie auch in \(r\) eingehen. \textsc{Gauss} bestimmt \(\left(\frac{d\gamma}{d\,\Node}\right)\) und \(\left(\frac{d\gamma}{di}\right)\), indem er die ganze vorausgehende Rechnung wiederholt unter Voraussetzung von etwas veränderten Ausgangswerten von \(i\) und \(\Node\), sodass er im ganzen drei Bestimmungen erhält; so wird bei ihm z.~B. für die Opposition der Pallas\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{Werke VI, S. 12--13.}\endgroup) von 1805
\begin{center}
\begin{tabular}{c|c|c|c}
Hypothese & \(\Node\) & \(i\) & \((\gamma)\)\\
I & \(172^0\,28'\,46\overset{\prime\prime}{,}8\) & \(34^0\,37'\,31\overset{\prime\prime}{,}5\) & \(-33^0\,39'\,48\overset{\prime\prime}{,}15\)\\
II & \(172\quad 29\;\;46{,}8\) & \(34\quad 37\;\;31{,}5\) & \(-33\quad 39\;\;51{,}10\)\\
III & \(172\quad 28\;\;46{,}8\) & \(34\quad 38\;\;31{,}5\) & \(-33\quad 39\;\;35{,}63\)
\end{tabular}
\end{center}
\noindent und hieraus
\[
\gamma=-33^0\,39'\,48\overset{\prime\prime}{,}15-0{,}0492\,\Delta\Node+0{,}2087\,\Delta i
\]
\noindent Er wendet also das Verfahren an, dass wir schon bei seinen ersten Bahnbe-
\clearpage\SourceLeaf{590}\HistoricalHead{191}{R}{THEORETISCHE ASTRONOMIE. BAHNVERBESSERUNG AUS VIER OPPOSITIONEN.}\providecommand{\Knoten}{\text{\GaussSignCode{260A}}}
\noindent stimmungen kennen gelernt haben und das wir heute als numerische Differentiation bezeichnen, wobei allerdings hier nur die ersten Differenzen berücksichtigt werden.

Drei weitere ähnliche Gleichungen ergeben sich für die übrigen Oppositionen.

Während die eben gefundenen Werte der heliozentrischen Breiten aus den beobachteten geozentrischen Breiten folgen, berechnet \textsc{Gauss} andererseits die heliozentrischen Breiten mit den (in Hypothese I) vorausgesetzten Werten von \(i\) und \(\Knoten\) aus den beobachteten Längen nach der Formel\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Hier bezeichnen:\\\hspace*{1.5em}\((\delta)\) die heliozentrische Breite, gerechnet nach der Formel 40),\\\hspace*{1.5em}\(\delta\)\enspace den wahren Wert der heliozentrischen Breite\\\hspace*{1.5em}\(\alpha\)\enspace die heliozentrische Länge.}\endgroup

\noindent\hspace*{2em}40)\hfill\(\mathrm{tang}\,\delta=\mathrm{tang}\,i\,.\,\sin\,(\alpha-\Knoten),\)\hfill\null\par
\noindent und es wird\par
\noindent\hspace*{2em}41)\hfill\(\displaystyle\delta=(\delta)+\tfrac{\partial\delta}{\partial\Knoten}\,\Delta\Knoten+\tfrac{\partial\delta}{\partial i}\,\Delta i=c\,\Delta\Knoten+f\Delta i,\)\hfill\null\par
\noindent wo\par
\noindent\hfill\(c=-\tfrac{1}{2}\sin 2\,\delta\,.\,\mathrm{cotang}\,(\alpha-\Knoten)\)\hfill\null\par
\noindent\hspace*{2em}42)\hfill\(\displaystyle f=\tfrac{\sin 2\delta}{\sin 2i}.\)\hfill\null\par

Für die Opposition von 1805 findet \textsc{Gauss} z. B.
\[
\delta=-33^0\,40'\,50\overset{\prime\prime}{,}63+0{,}1252\,\Delta\Knoten-0{,}9870\,\Delta i.
\]
\noindent Da \(\delta=\gamma\) sein muss, so liefert die Opposition von 1805 die Gleichung\par
\noindent\hspace*{2em}43)\hfill\(62\overset{\prime\prime}{,}48-0{,}1744\,\Delta\Knoten+1{,}1957\,\Delta i=0.\)\hfill\null\par
\noindent Daneben ergeben die drei übrigen Oppositionen drei weitere ähnliche Gleichungen und da hiermit \(\Delta i\) und \(\Delta\,\Knoten\) überbestimmt sind, so leitet \textsc{Gauss} ihre Werte nach der Methode der kleinsten Quadrate ab.

Um nun endlich auch die vier übrigen oben gefundenen Elemente durch Beseitigung des Einflusses von \(\Delta i\) und \(\Delta\,\Knoten\) weiter zu verbessern, kann man entweder ihre genauen Werte durch Interpolation aus den drei Hypothesen für \(i\) und \(\Knoten\) bestimmen, oder, was zuverlässiger ist, die Bestimmung mit den scharfen Werten von \(i\) und \(\Knoten\) wiederholen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergl. \textit{Disquisitio de elementis Palladis}, art. 8, Werke VI, S. 14---15.}\endgroup.
\clearpage\SourceLeaf{591}\HistoricalHead{192}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\begin{center}\textbf{3. \textls[120]{Bahnverbesserung aus mehreren Oppositionen und mit Berücksichtigung der Störungen.}}\end{center}

Legt man der Elementenverbesserung mehr als vier Oppositionen zugrunde, so erhält man mehr als vier Gleichungen der Form 37) und kann diese, wie die Gleichungen 43), nach der Methode der kleinsten Quadrate auflösen. Nimmt man auch auf die Störungen Rücksicht, so ist die Rechnung wesentlich die gleiche, nur muss man die gestörten Werte der Elemente benutzen. Das Verfahren, dass \textsc{Gauss} hier gewöhnlich anwandte, schliesst sich an das vorerwähnte an. Es soll hier ebenfalls auseinandergesetzt werden\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup):

Es seien \(i_0\), \(\AscNode_0\), \(\pi_0\), \(\varphi_0\) usw. die wahren und \((i_0)\), \((\AscNode_0)\), \((\pi_0)\), \((\varphi_0)\) usw. genäherte Werte der mittleren oder Normal-Elemente, wie \textsc{Gauss} sie nennt.

Indem man zu \((i_0)\), \((\AscNode_0)\), \((\pi_0)\), \((\varphi_0)\) die Störungen hinzufügt, erhält man die Näherungswerte für die gestörten (oskulierenden) Elemente, die mit \((i)\), \((\AscNode)\), \((\pi)\), \((\varphi)\) bezeichnet werden mögen. Mit den letzteren berechnet man wie im vorstehenden (Gleichung 36) die mittlere Anomalie \((M)\) und hieraus die mittlere Länge \((L)=(M)+(\pi)\), so dass entsprechend der Gleichung 36) der wahre Wert der gestörten mittleren Länge ist
\par\noindent\hspace*{\parindent}44)\hfill\(L=(L)+(m+1)\Delta\pi+n\Delta\varphi.\)\hfill\null\par
Für die mittlere Länge gilt hier der Ausdruck
\par\noindent\hspace*{\parindent}45)\hfill\(L=\varepsilon+\int\mu\,dt.\)\hfill\null\par
\noindent Fasst man die Störungen dieser Grösse als Störungen der mittleren Länge zusammen, indem man setzt\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup)
\[
\delta L=\delta\varepsilon+\delta\int\mu\,dt,
\]
\noindent so hat man
\par\noindent\hspace*{\parindent}46)\hfill\(L=\varepsilon_0+\mu_0t+\delta L=\varepsilon_0+(\mu_0)t+\delta L+t\,.\,\Delta\mu.\)\hfill\null\par
\noindent Zieht man also von \((L)\) die Störungen \(\delta L\) und die aus dem Näherungswerte von \(\mu\) folgende mittlere Bewegung seit der Epoche \(t=0\) ab, wobei man setzen kann
\par\noindent\hspace*{\parindent}47)\hfill\((\varepsilon_0)=(L)-\delta L-(\mu_0)t,\)\hfill\null\par
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Man vergleiche dazu Werke VII, 1906, S. 479—482, 486—488, 561—564.}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Nach Werke VII, 1906, Seite 480.}\endgroup
\clearpage\SourceLeaf{592}\HistoricalHead{193}{R}{THEORETISCHE ASTRONOMIE. DIREKTES VERFAHREN ZUR BAHNVERBESSERUNG.}\HistoricalFoot{XI\,2 Abh.~3.}{25}
\noindent so erhält man für jede Opposition eine Gleichung von der Form
\begin{alignat*}{2}
&\text{48)}\qquad\qquad & \varepsilon_0&=(\varepsilon_0)+(m+1)\,\Delta\pi+n\,\Delta\varphi-t\,\Delta\mu.
\end{alignat*}
\noindent\textsc{Gauss} eliminiert aus diesen Gleichungen, deren Anzahl $s$ sein mag, zunächst die Epoche $\varepsilon_0$, indem er das Mittel:
\begin{alignat*}{2}
&\text{49)}\qquad\qquad & \varepsilon_0&=\frac{1}{s}\{\Sigma(\varepsilon_0)+\Delta\pi\,.\,\Sigma(m+1)+\Delta\varphi\,.\,\Sigma n-\Delta\mu\,.\,\Sigma t\}
\end{alignat*}
\noindent nimmt und dieses von jeder der $s$ Gleichungen abzieht; die entstehenden $s$ Gleichungen für $\Delta\pi$, $\Delta\varphi$ und $\Delta\mu$ löst er dann nach der Methode der kleinsten Quadrate.

Der weitere Verlauf der Rechnung zur Verbesserung der Werte von $i$ und $\Node$ ist derselbe wie im vorstehenden (S. 190); die Koeffizienten $a$ und $b$ können dabei in der Regel ihrer Kleinheit wegen fortgelassen werden, wodurch die Rechnung sich erheblich vereinfacht\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. Werke VII, 1906, S. 482.}\endgroup.

\bigskip
Im Gegensatz zu dem soeben besprochenen Verfahren, das \textsc{Gauss} bei seinen Störungsrechnungen anwendet, steht das zweite direkte Verfahren zur Bahnverbesserung aus einer grösseren Reihe von Oppositionen, das sich in der \textit{Disquisitio de elementis ellipticis Palladis}, art. 10—14, findet. \textsc{Gauss} stellt hier die allgemein gültigen Gleichungen für die Differentialänderungen der heliozentrischen Länge und der geozentrischen Breite auf; nämlich\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{$l\ =$ heliozentrische Länge,\newline $\beta\ =$ geozentrische Breite,\newline $(l)$ und $(\beta)$ genäherte Werte der vorgenannten Grössen,\newline $b\ =$ heliozentrische Breite.}\endgroup
\begin{alignat*}{2}
&\text{50)}\quad & l&=(l)+\frac{a^2\cos\varphi\cos i}{r^2\cos^2 b}\,\Delta L+\frac{t\,a^2\cos\varphi\cos i}{r^2\cos^2 b}\,\Delta n+\left(\frac{\cos i}{\cos^2 b}-\frac{a^2\cos\varphi\cos i}{r^2\cos^2 b}\right)\Delta\pi\\
&& &\quad+\frac{a^2\cos i}{r^2\cos^2 b}(2-e\cos E-e^2)\sin E\,\Delta\varphi\\
&& &\quad+\left(1-\frac{\cos i}{\cos^2 b}\right)\Delta\,\Node-\mathrm{tg}\,b\cos(l-\Node)\,\Delta i,\\[1ex]
&\text{51)}\quad & \beta&=(\beta)-\frac{a\sin\beta\sin(\beta-b)\,\mathrm{tg}\,\varphi\sin w}{r\sin b}\,\Delta L\\
&& &\quad+\left\{\frac{2\sin\beta\sin(\beta-b)}{3\,\mu\sin b}-\frac{at\sin\beta\sin(\beta-b)\,\mathrm{tg}\,\varphi\sin w}{r\sin b}\right\}\Delta\mu\\
&& &\quad+\frac{a\sin\beta\sin(\beta-b)\,\mathrm{tg}\,\varphi\sin w}{r\sin b}\,\Delta\pi+\frac{a\sin\beta\sin(\beta-b)\cos\varphi\cos w}{r\sin b}\,\Delta\varphi\\
&& &\quad+\frac{2\sin\beta\cos(\beta-b)\cos b}{\sin 2i}\,\Delta i-\sin\beta\cos(\beta-b)\cos b\,\mathrm{ctg}\,(l-\Node)\,\Delta\,\Node.
\end{alignat*}
\clearpage\SourceLeaf{593}\HistoricalHead{194}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
Da es sich um Oppositionen handelt, so kann man statt \(l\) überall die geozentrische Länge nehmen und daher die Gleichungen mit sechs Unbekannten direkt nach der Methode der kleinsten Quadrate lösen. \textsc{Gauss} bedient sich in der \textit{Disquisitio} der Eliminationsmethode, die er dort ausführlich beschreibt.

Eine bequemere Form für die vorstehenden Gleichungen findet sich im \textit{Handbuch} Be, S. 49; diese ist Werke VII, 1906, S. 311---312 abgedruckt.

\bigskip\Needspace{4\baselineskip}
\begin{center}4. \textls[120]{Allgemeine Formeln zur Bahnverbesserung.}\end{center}
Allgemeine Formeln zur Bahnverbesserung, bei denen nicht vorausgesetzt wird, dass die Beobachtungen sich auf Oppositionen beziehen, hat \textsc{Gauss} wohl nur bei seinen ersten Bahnbestimmungen angewandt; hier stellt sich die Rechnung weniger einfach. \textsc{Gauss} schildert zwei verschiedene hierfür in Betracht kommende Methoden in grossen Zügen in der \textit{Theoria motus}, art. 187---189, und mit Berücksichtigung der Störungen ebendort, art. 190---192. Die entsprechenden Differentialformeln gibt er in den art. 76---77 der \textit{Theoria motus} und im \textit{Handbuch} Be, Seite 56---57\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Werke VII, 1906, S. 296---297.}\endgroup; \textsc{Gauss} scheint jedoch von ihnen kaum Gebrauch gemacht zu haben.

Über die ausführliche Begründung der Methode der kleinsten Quadrate, die \textsc{Gauss} in der \textit{Theoria motus} art. 175---186 gibt, ist an anderer Stelle berichtet worden\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{A. \textsc{Galle}, \textit{Über die geodätischen Arbeiten von Gauss,} Werke XI, 2, Abh. 1, S. 4---15.}\endgroup.

\bigskip\bigskip\Needspace{6\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-593b}{}\HistoricalHead{194}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\begin{center}\textbf{IV.\quad Allgemeines über Gauss’ störungstheoretische Arbeiten.}\end{center}
\begin{center}1. \textls[120]{Einleitendes.}\end{center}
Für die Planeten Ceres und Pallas hat \textsc{Gauss} Störungen berechnet, die Werke VII, 1906, in grösserem Umfange veröffentlicht worden sind. Während er die Pallas-Störungen nach einer mehr und mehr vervollkommneten Methode fast ganz durchgeführt hat, müssen die Berechnungen der Ceres-Störungen als Vorversuche bezeichnet werden; denn die hier angewandten Methoden waren noch wenig entwickelt, so dass --- namentlich bei der Pallas --- eine eingehendere Bestimmung der Störungen fast unüberwindlich lange Rech-
\clearpage\SourceLeaf{594}\HistoricalHead{195}{R}{THEORETISCHE ASTRONOMIE. STÖRUNGSRECHNUNGEN. EINLEITENDES.}\HistoricalFoot{}{25*}
\noindent nungen erfordert hätte. Während \textsc{Gauss} bei der Ceres Koordinatenstörungen anwendet, ist er nach längerem Schwanken, wofür er sich entscheiden solle, zuletzt bei der Pallas ganz zu Elementenstörungen übergegangen.

Er fand bei diesen Arbeiten Gelegenheit, seine mathematischen Untersuchungen anzuwenden, und zwar einerseits die über das arithmetisch-geometrische Mittel und die hypergeometrische Reihe, andererseits seine Interpolationstheorie. Er wird hiernach auf zwei grundsätzlich verschiedene Methoden geführt. Die erste beruht auf der analytischen Entwicklung der Störungsfunktion, wie sie auch schon von \textsc{Laplace} angewandt worden war: sie gibt die allgemeinen analytischen Ausdrücke für die Störungen als Funktionen der Elemente, sodass die Formeln für alle Planeten anwendbar sind, wenn die entsprechenden Zahlenwerte eingesetzt werden; \textsc{Gauss} benutzte dieses Verfahren bei der ersten Berechnung der Ceres-Störungen, bei der er sich auf die ersten Potenzen der Exzentrizität beschränkt und Koordinatenstörungen rechnet. Bei der Weiterführung der Rechnungen erwies sich diese Methode als nicht durchführbar. Die zweite Methode beruht auf der interpolatorischen Entwicklung der Störungsfunktion nach der \textit{Theoria Interpolationis}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke III, S. 265.}\endgroup; sie ist die einzige, die in schwierigeren Fällen, wie sie z.\,B. Pallas bietet, durchführbar ist. Man erhält dabei nicht die allgemeinen analytischen Ausdrücke, die für jeden Planeten gelten, sondern die Entwicklung wird mit Zahlenwerten, entsprechend den Elementen eines bestimmten Planeten, ausgeführt und gilt nur für diesen. \textsc{Gauss} hat diese Methode bei der Pallas benutzt. Für die zweite Berechnung der Ceres-Störungen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke VII, 1906, S. 401 f.}\endgroup{} bedient sich \textsc{Gauss} eines gemischten Verfahrens, indem er die Entwicklungen teils analytisch, teils interpolatorisch ausführt. Er hatte damals wohl die Vorzüge des interpolatorischen Verfahrens erkannt, zögerte aber vielleicht, das analytische Verfahren ganz zu verlassen, weil er einen gewissen Wert auf die Anwendung seiner Untersuchungen über das arithmetisch-geometrische Mittel legte, die beim rein interpolatorischen Verfahren ganz fortfällt.

\bigskip
\begin{center}2. \textls[120]{Geschichtliches über Gauss’ Störungsrechnungen.}\end{center}

\textsc{Gauss} spricht sich \textsc{Olbers} gegenüber in einem Briefe vom 25. Juni 1802 dahin aus, dass er zwar die Störungen der beiden entdeckten Planeten be-
\clearpage\SourceLeaf{595}\HistoricalHead{196}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent rechnen wolle, dass er es aber für voreilig halte, die Störungen der im März 1802 entdeckten Pallas schon jetzt vorzunehmen, ehe sie eine längere Zeit hindurch beobachtet sei; er schreibt in diesem Briefe: »Auf die Störungen eher Rücksicht zu nehmen, ehe die Pallas einen weit grössern Bogen beschrieben hat, scheint mir übrigens ziemlich überflüssig. Eine ohne Rücksicht auf dieselben den Beobachtungen genau angepasste Ellipse schliesst diese schon mit ein und muss sie eine geraume Zeit einschliessen. Es scheint mir daher nicht bloss eine unnötige, sondern selbst eine missliche Arbeit, von Grössen, deren kleine Unterschiede, und noch kleinere Unterschiede der Unterschiede, die Quelle unserer Kenntnis sein müssen, sehr grosse Quantitäten (wie die Störungsgleichungen gewiss bei Pallas sein müssen), die sich noch dazu bei dem jetzigen Zustande der Perturbationstheorie keineswegs sehr genau bestimmen lassen, erst abzuziehen, um sie nachher wieder hinzusetzen zu müssen. Wenn ich den Einfluss des Jupiter in diesem Jahre zu untersuchen Lust und Musse bekommen sollte, so würde ich einen andern Weg einschlagen und die Elemente selbst als veränderlich ansehen; ich vermute sogar, dass dies bei der Pallas überhaupt auch künftig vorzuziehen sein wird; denn wenn man, wie sonst gewöhnlich, den nach mittlern Elementen berechneten Ort durch Gleichungen wird verbessern wollen, so denke ich, werden diese so gross und zahlreich sein, dass wenigstens meine Geduld schwerlich zureichen würde, eine grosse Anzahl Örter auf diesem Wege zu berechnen. Ich denke fast, es wird immer leichter sein, einen Ort aus Elementen ohne Tafeln zu berechnen, als mit Tafeln vielleicht 30 oder 40 Gleichungen für Länge, Breite und Radiusvektor zu berechnen, und es scheint mir daher, dass es wohl vielleicht das Beste sein wird, dass man in den Tafeln wenigstens vor der Hand etwa von 3 Monat zu 3 Monat die veränderlichen oskulierenden rein elliptischen Elemente angibt. Vielleicht wäre dies selbst bei der Ceres nicht ohne Nutzen. --- Übrigens glaube ich auch, dass die Pallas nach einigen Umläufen das beste Mittel sein wird, die Masse des Jupiter zu bestimmen.«

Schon in diesem Briefe deutet \textsc{Gauss} an, dass die Berechnung der Elementenstörungen vermutlich den Vorzug vor der der Koordinatenstörungen verdiene; doch scheint er in dieser Frage später unschlüssig gewesen zu sein\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. den folgenden Brief und S. 203.}\endgroup, was darin seine Erklärung findet, dass es wesentlich von der angewandten Me-
\clearpage\SourceLeaf{596}\HistoricalHead{197}{R}{THEORETISCHE ASTRONOMIE. STÖRUNGSRECHNUNGEN. GESCHICHTLICHES.}
\noindent thode abhängt, welche Berechnungsart vorzuziehen ist. Bei seiner zuletzt bei der Pallas angewandten rein interpolatorischen Methode erwies sich in der Tat die Form der Elementenstörungen als die vorteilhaftere.

Am 12. Oktober 1802 schreibt er an \textsc{Olbers}: »Sollten Sie aber die \Pallas{} noch in der \textit{Hist. Cél.} auffinden, so werde ich schwerlich der Begierde widerstehen können, davon noch Gebrauch zu machen. Doch bin ich selbst auf diesen Fall noch unschlüssig, ob ich die Elemente als veränderlich ansehen, oder die an die rein elliptisch berechneten Örter anzubringenden Störungen durch Quadraturen berechnen würde. Herr \textsc{Burckhardt} hat, wie ich aus der Monatl. Corr. sehe, die Perturbationen bloss nach den ersten Potenzen der Exzentrizität und Neigung berechnet; dies Verfahren, welches bei der \Ceres{} vor der Hand mehrere Jahre hindurch völlig hinreichend sein wird, scheint mir bei der \Pallas{} wenig mehr zu helfen, als wenn man von den Störungen ganz abstrahiert. Überhaupt wird die Berechnung der Störungen der \Pallas{} künftig noch eine wahre Qual für die Analysten sein. Sich durch Quadraturen von einem Jahre zum andern hinzuhelfen, hat freilich alle zu verlangende Schärfe, allein man wird doch auch wünschen, und die Würde der Wissenschaft fordert, dass man künftig, wenn man erst hinlänglich Beobachtungen hat, den Ort für jede entferntere Zeit bestimme. Allein wenn man die Störungen auf die gewöhnliche Art durch Reihen ausdrücken will, so werden diese äusserst langsam konvergieren, und ich glaube, dass man, wenn man den Ort jedesmal auf \(1''\) genau berechnen will, vielleicht mehrere hundert Gleichungen für Länge, Breite und Radiusvektor nötig haben wird.« Er sagt weiter in diesem Briefe, dass er für Ceres nach den Elementen VII die Störungen berechnet, »aber bloss erst die erste Potenz der Exzentrizität in Betracht gezogen« habe.

Die letzten Worte beziehen sich auf die Werke VII, 1906, S. 377f. abgedruckte erste Berechnung der Ceresstörungen, die er sehr schnell durchführte und deren Ergebnisse bereits im Dezember 1802 veröffentlicht wurden\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Monatl. Corr., Bd. VI; Werke VI, S. 227.}\endgroup. Sie beruht im wesentlichen auf denselben Entwicklungen wie die \textsc{Laplace}schen Untersuchungen. Die gewonnenen Ergebnisse brachte er in einer zur Anwendung sehr bequemen Form in Tafeln, welche ebenfalls (Bd. VI, S. 235) veröffent-
\clearpage\SourceLeaf{597}\HistoricalHead{198}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent licht sind. Die Rechnung sowie die Tafeln sind im folgenden (Seite 214\,ff.) näher besprochen.

\textsc{Gauss} begnügte sich einstweilen mit diesen Ergebnissen. Er entwickelte sich nur, wie er im April 1803 an \textsc{Olbers} schreibt, die Differentialgleichungen für die Elementenstörungen, die er später anzuwenden gedachte; entsprechende Formeln finden sich in der \textit{Scheda} Al, Seite 5.

Im Juni 1804 stellte die Pariser Akademie eine Preisaufgabe zur Berechnung der Störungen der kleinen Planeten, die sie in der »Gazette nationale ou le Moniteur universel« Nr. 281, Samedi 11 messidor an 12 de la Republique (30. Juni 1804), S. 1276 mit folgenden Worten bekannt machte:

\begin{center}Sujet du prix de Mathématiques.\\
»Donner la théorie des perturbations de la planète Pallas, découverte par\\
M. \textsc{Olbers}.\end{center}
Les géomètres ont donné la théorie des perturbations avec une étendue et une exactitude suffisantes pour toutes les planètes anciennes connues, et pour toutes celles qu'on pourra découvrir encore, tant qu'elles seront renfermées dans le même zodiaque, et qu'elles n'auront qu'une excentricité peu considérable. Mercure était jusqu'à nos jours la plus excentrique de toutes les planètes, et en même temps celle qui avait l'inclination la plus forte; mais son peu de masse et sa position à l'une des limites du système planétaire la rendent peu propre à causer des altérations bien sensibles dans les mouvements des autres planètes. Uranus, découvert il y a vingt-trois ans par M. \textsc{Herschell}, se trouve placé à l'autre limite du système. Avec peu de masse et une excentricité médiocre, il a encore la plus petite de toutes les inclinations connues; en sorte que les formules qui avaient servi pour Jupiter et Saturne ont été plus que suffisantes pour cette planète moderne. Cérès, découverte il y a quatre ans par M. \textsc{Piazzi}, ayant avec une excentricité assez considérable, une inclination de \(10^0\,38'\), doit être sujette à de fortes et de nombreuses inégalités. Il paraît cependant que tous les astronomes qui ont travaillé à les déterminer se sont contentés des formules connues, dont le développement ne passe pas le produit de trois dimensions des inclinations et des excentricités. Ceux de cinq dimensions ont été employés dans la \textit{Mécanique céleste} pour un cas particulier, d'après une formule de M. \textsc{Burck}-
\clearpage\SourceLeaf{598}\HistoricalHead{199}{R}{THEORETISCHE ASTRONOMIE. STÖRUNGSRECHNUNGEN. GESCHICHTLICHES.}
\noindent\textsc{hardt}. Le même astronome a présenté depuis à l'Institut national le développement général et complet des troisième, quatrième et cinquième ordres; mais ce degré de précision ne suffirait certainement pas pour la planète Pallas, dont l'excentricité est plus forte même que celle de \SourceUncertain{Mercure,}{Mercure,.} et l'inclination de \(34^0\,37'\), c'est à dire cinq fois plus grande que celle d'aucune autre planète connue. Il est même difficile de conjecturer quelles seront les puissances et quelles seront les dimensions des produits qu'il sera permis de négliger, et les calculs pourraient être d'une longueur, et les formules d'une complication telles qu'elles pourraient effrayer les astronomes les plus en état d'exécuter un pareil travail. Cette considération a déterminé la classe des sciences mathématiques et physiques de l'Institut national de France à proposer ce sujet pour le prix qu'elle doit distribuer dans sa séance publique du premier lundi de messidor an 14. En conséquence, elle invite les géomètres et les astronomes à discuter complètement toutes les inégalités de cette théorie, et à n'en omettre aucune qui ne soit reconnue entièrement négligeable; et comme ces inégalités pourraient varier assez sensiblement si les éléments elliptiques n'étaient pas encore assez exactement connus, il est indispensable que les concurrents ne se bornent pas à donner les coëfficients numériques des équations, ils doivent aussi donner les coëfficients analytiques, afin que l'on puisse y mettre les valeurs les plus exactes de la distance moyenne, de l'excentricité, de l'aphélie et de l'inclination, lorsque ces éléments seront mieux connus. Il résultera de ces coëfficients analytiques un autre avantage; ce que les planètes Cérès et Pallas, étant à des distances du Soleil si peu différentes, qu'il est même aujourd'hui très-difficile de dire laquelle des deux est la plus voisine ou la plus éloignée, la formule donnée pour Pallas pourra, sans beaucoup de changements, servir aussi pour Cérès, ainsi que pour toute autre planète qu'on pourrait découvrir par la suite, et dont on aurait de cette manière une théorie plus complète et plus certaine. La classe espère que la question paraîtra assez intéressante aux astronomes, pour qu'ils y donnent des soins proportionnés à la difficulté du sujet. Le prix sera une médaille d'or, d'un kilogramme.

Les ouvrages envoyés au concours devront être inscrits en français ou en latin, et ne seront reçus que jusqu'au 1\textsuperscript{er} germinal an 14. Ce terme est de rigueur.«
\clearpage\SourceLeaf{599}\HistoricalHead{200}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\textsc{Gauss} schreibt darüber an \textsc{Olbers} am 24. Juli 1804: »Dass das Nationalinstitut in Paris auf die Theorie der \Pallas-Störungen einen Preis gesetzt hat, weiss ich bloss vom Hörensagen, da ich Zeitungen nur unordentlich zu lesen pflege. Steht vielleicht im Moniteur oder sonstwo das Programm in extenso, so bitte ich um Nachweisung der Nummer. Mir deucht eine solche weitläufige Arbeit fast noch zu voreilig. Wenn indes in diesem Jahre recht gute Meridianbeobachtungen gemacht und vom vorigen noch welche bekannt werden (ohne welche man die Neigung der Bahn und mehreres nur erst beiläufig bestimmen kann) — vielleicht werden sich in der Conn. des tems XIV., die ich noch nicht gesehen, noch welche von \textsc{Bouvard}, oder von dem Observat. de l’école militaire, von \textsc{Burckhardt} oder \textsc{Le François} finden —, so bin ich unter gewissen Umständen wohl geneigt, mich auf die Arbeit einzulassen« und am 7. September desselben Jahres: »Das Programm im Moniteur wegen des Preises habe ich neulich gelesen. Einer solchen Art, die Störungen der Pallas zu behandeln, wie sie da verlangt wird, nämlich mit Hülfe analytischer Formeln, in denen man bloss die andern Elemente eines andern Planeten, z. B. der \Ceres, schlechtweg substituieren darf, um dessen Störungen zu finden, fühle ich meine Geduld nicht gewachsen; aber vornehmen werde ich nach meiner Manier die Pallasstörungen gewiss, obwohl wahrscheinlich die \Ceres-Störungen früher. Denn auch bei der \Ceres{} scheint durch dasjenige, was ich bisher von den Störungen mitgenommen habe, noch wenig gewonnen zu sein. Etwas sonderbar scheint es mir, dass das Nationalinstitut selbst gesteht, dass die analytischen Formeln, wodurch es nun einmal das Problem gelöst wissen will, wohl so verwickelt sein möchten, dass sie auch den allergewichtigsten Astronomen abschrecken müssen.«

Im Januar 1805 bemerkte \textsc{Gauss}, dass seine Ceres-Störungen, namentlich die Sekularveränderung der Neigung und des Knotens, schlecht mit den Beobachtungen stimmten. Es war dies wohl die Folge eines Rechenfehlers; \textsc{Gauss} scheint sich nicht die Mühe genommen zu haben, diesen aufzusuchen. Er begann vielmehr, jetzt auch die Entwicklungen für die zweiten Potenzen der Exzentrizität nach der gleichen Methode auszuführen; diese seine Untersuchungen finden sich im \textit{Handbuch} Bc, S. 50—54, und brechen auf der letzteren Seite gänzlich ab, da die Entwicklungen zu umständlich wurden; er schreibt am 10. Mai 1805 an \textsc{Olbers}: »Die Methode, nach der ich die \Ceres-Störungen zu
\clearpage\SourceLeaf{600}\HistoricalHead{201}{R}{THEORETISCHE ASTRONOMIE. STÖRUNGSRECHNUNGEN. GESCHICHTLICHES.}\HistoricalFoot{XI2 Abh.\ 3.}{26}
\noindent berechnen angefangen hatte, habe ich doch wieder aufgegeben. Das gar zu viele mechanische tote Rechnen, was ich dabei vor mir sah, hat mich abgeschreckt; auch selbst wenn alle Rechnungen, die ich Fremden hätte übertragen können, von Herrn \textsc{Bessel} und Herrn v.~\textsc{Lindenau} (der sich gleichfalls mich bei dergleichen Arbeiten zu unterstützen gefälligst erboten hat) übernommen wären, würde für mich noch mehr übrig geblieben sein, als meine Geduld hätte bestreiten können.

»Ich habe indessen bereits eine andere Methode ausgesonnen, die ebenso weit führen kann, als jene, aber bei weitem weniger --- obwohl künstlichere --- Arbeit erfordert. Ich habe schon stark angefangen, sie auf die Ceres anzuwenden, wiewohl vorerst nur nach einem eingeschränktern Plane, indem ich nur bis an die 5.~Potenzen der Exzentrizitäten von \Jupiter{} und \Ceres{} gehe. Diese Methode hat um so mehr Reiz für mich, da ich dabei von vielen, schon vor längerer Zeit angestellten, ziemlich tiefen Untersuchungen über eigene Arten von transzendenten Funktionen einen glücklichen Gebrauch machen kann. Ich werde in der Folge Ihnen eine Idee davon zu geben suchen. Auch hoffe ich, dass ich im Stande sein werde, alles so einzurichten, dass ich durch eine fremde Unterstützung eine ansehnliche Erleichterung erhalte, zwar nicht bei meiner diesmaligen Rechnung für die \Ceres{} (denn gerade in dem Teile, wo Hilfe zu brauchen wäre, bin ich schon selbst zu weit vorgerückt), aber doch wenn ich dieselbe wiederhole, welches nötig sein wird, da ohne Zweifel die erweiterten Störungsgleichungen noch mit ansehnlichen Änderungen in den Elementen selbst verbunden sein werden --- oder auch wenn ich einst diese Arbeit bei der \Pallas{} und \Juno{} vornehme, wo sie beträchtlich weitläufiger sein wird.«

Die von \textsc{Gauss} hier erwähnte »andere Methode«, die er »ausgesonnen«, beruht einerseits auf seinen Untersuchungen über Interpolationstheorie, über die er an \textsc{Olbers} am 3.~Januar 1806 schreibt, andererseits auf den Entwicklungen, die er im Briefe an \textsc{Bessel} vom 3.~September 1805\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke X, 1, S.~237.}\endgroup{} auseinandersetzt. Es ist die oben (S.~195) erwähnte gemischte Methode, nach der die zweite Berechnung der Ceresbahn ausgeführt worden und die unten S.~227f. besprochen ist. \textsc{Gauss} hat nach ihr nur die Breitenstörungen berechnet, die am leichtesten durchzuführen waren, und gerade nach der ersten Rechnung
\clearpage\SourceLeaf{601}\HistoricalHead{202}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent nicht gestimmt hatten. Im weiteren erwies sich auch diese Methode ihrer Weitläufigkeit wegen als nicht durchführbar. Er schreibt an \textsc{Olbers} am 2. Juli 1805: »Mit meiner Rechnung der Störungen der \Ceres{} bin ich leider noch nicht fertig. Teils habe ich nicht immer anhaltend daran gearbeitet, teils habe ich auch daran bei weitem mehr Mühe gehabt, als ich vorher glaubte, hie und da auch wohl mehr, als notwendig gewesen wäre. Aber die zweckmässigste Ausübung einer Methode lernt man erst bei ihrer Anwendung. Mit den Störungen der Breite hatte ich angefangen. Ich hatte bei meiner ersten Rechnung alles, was von den Exzentrizitäten abhing, übergangen; \textsc{Oriani} hatte nur ein Glied mitgenommen. Nunmehr habe ich alle Gleichungen, die ich über \(1''\) fand, mitgenommen, worunter auch ein paar sind, die von dem Produkte der Exzentrizitäten abhängen, also (da ohnehin in alle Breitengleichungen die Neigung entriert) von der Ordnung 3 sind. Von dieser Arbeit habe ich nun gewissermassen auch schon Früchte geerntet. Sie erinnern sich, dass ich mich schon seit 1803 beklagt habe, dass sich die Breiten in der \Opposition{} von 1803 mit denen von 1801 nach der aus der Theorie gefundenen Bewegung des \AscNode{} nicht mehr vereinigen liessen, und dass ich gezwungen war, den \DescNode{} 1803 um \(3'\) weiter zu rücken. Ebenso stimmte in der \Opposition{} 1804 die Breite nicht mit der von 1802; die Neigung musste weit mehr verringert werden, als die Theorie angab.

»Bei meinen neuesten Elementen musste ich dem \AscNode{} eine tägliche tropische Bewegung von \(0\overset{\prime\prime}{,}241\), und der Neigung eine tägliche Abnahme von \(0\overset{\prime\prime}{,}0243\) geben, um die Beobachtungen zu vereinigen, so dass
\begin{center}\begin{tabular}{llllll}
\AscNode & 1801 Jan. 1. & \(80^0\,54'\,46''\) & Neigung & 1802 \Opposition & \(10^0\,38'\;\;1''\)\\
 & 1803 \Opposition & \(80^0\,58'\,28''\) & & 1804 \Opposition & \(10^0\,37'\,38''\).
\end{tabular}\end{center}

»Zu meiner grossen Freude ist dieses nun nicht mehr nötig, und die Beobachtungen stimmen jetzt mit den neuen Breitengleichungen und Sekularbewegungen recht gut.«

Die Fehler in den Breitenstörungen waren damit allerdings behoben. \textsc{Gauss} scheint nun aber nach allen Richtungen hin Versuche gemacht zu haben, die Methoden der Störungsrechnungen zu verbessern, und vor allem die ermüdenden langwierigen Entwicklungen und Rechnungen abzukürzen, nachdem er sich davon überzeugt hatte, dass die \textsc{Laplace}sche Methode der
\clearpage\SourceLeaf{602}\HistoricalHead{203}{R}{THEORETISCHE ASTRONOMIE. STÖRUNGSRECHNUNGEN. GESCHICHTLICHES.}\HistoricalFoot{}{26*}
\noindent Koordinatenstörungen, ebenso wie die von ihm selbst zunächst bei der Ceres angewandte, bei den kleinen Planeten nicht durchführbar ist. Zunächst versuchte er die Rechnung durch Entwerfen von Tafeln abzukürzen, die gleichzeitig auch für die anderen Planeten anwendbar waren.

Diese Tafeln beruhen auf der Entwicklung des Ausdruckes
\[
(a^2+a'^2-2\,aa'\cos\varphi)^{-\frac{1}{2}},
\]
\noindent bei der ihn \textsc{Bessel} wesentlich unterstützte (vergl. unten S. 231); sodann aber ruhten seine Arbeiten über Störungstheorie fast vollständig bis zum August 1810. Er beklagt sich bei \textsc{Olbers} über das viele mechanische tote Rechnen und es mögen ihn in der Tat die langwierigen Rechnungen, die die von ihm benutzte Methode noch immer erforderte, von der Fortsetzung dieser Arbeiten abgeschreckt haben. Dazu kamen noch andere Gründe: seine im November 1807 erfolgte Übersiedlung nach Göttingen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. oben S. 41.}\endgroup, der Tod seiner Frau und seines Sohnes, die Drucklegung der \textit{Theoria motus} und vielleicht auch die traurigen politischen Verhältnisse; auch hat er sich in dieser Zeit vielfach nicht wohl gefühlt und klagt gegenüber \textsc{Olbers} (im Briefe vom April 1810) besonders über den unglücklichen Winter 1809/10\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergl. oben S. 54.}\endgroup. Die Weiterführung der Ceres-Störungen ist gänzlich unterblieben. Im Jahre 1810 beginnt er indessen, einen grossen Teil seiner Zeit den Störungen der Pallas zu widmen.

Entsprechend seinen Äusserungen \textsc{Olbers} gegenüber (oben S. 196), dass die Berechnung der Störungen erst dann sich lohnen würde, wenn Pallas durch eine längere Reihe von Oppositionen hindurch beobachtet sei, untersucht er zunächst in der ersten Hälfte des Jahres 1810, wahrscheinlich im Frühsommer, ob sich bereits eine Einwirkung der Störungen nachweisen lässt; die entsprechenden Untersuchungen hat er in der \textit{Disquisitio de elementis ellipticis Palladis} .\ .\ .\ \textit{oppositionibus annorum} 1803, 1804, 1805, 1807, 1808, 1809\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Werke VI, S. 1.}\endgroup\ veröffentlicht. Die Ergebnisse zeigen die starke Einwirkung der Störungen; die Differenzen in der Länge betragen bis zu \(3\tfrac{1}{2}'\) und die in der Breite fast \(1\tfrac{1}{2}'\).

Inzwischen hatte die Pariser Académie des Sciences den schon im Jahre 1804 ausgesetzten Preis auf die Berechnung der Störungen der Planeten immer
\clearpage\SourceLeaf{603}\HistoricalHead{204}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent von neuem aufgeschoben; \textsc{Gauss} schreibt an \textsc{Olbers} am 24. Oktober 1810: »Wüsste ich, dass das Institut die Preisfrage noch einmal prorogierte, so wäre ich nicht abgeneigt, die Pallas dazu zu wählen, sonst muss billig die Ceres den Vortritt haben, wo auch, weil bald die achte \Opposition{} beobachtet wird, eine grössere Satisfaktion zu erwarten ist. Bei der \PallasSign{} würde ich doch wohl zuerst anfangen, die Elemente als variabel anzusehen und ihre Störungen während 7 Jahren durch Quadraturen zu bestimmen, wozu ich mir Formeln entworfen habe, die mir etwas bequemer scheinen als die \textsc{Laplace}schen. Falls es dann gelingt (wie es nicht anders zu erwarten ist), die 6 bisher beobachteten Oppositionen, die sich gar nicht mehr in eine Ellipse fügen wollen, gut zu vereinigen, so würde ich nach meiner schon vor 4 oder 5 Jahren entworfenen Methode die Störungen in der sonst üblichen Form, als periodische Störungen der Länge, der Breite und des Radiusvektor, oder noch besser seines Logarithmen berechnen.«

Danach beabsichtigte er zur Vorbereitung zuerst spezielle Störungen zu rechnen und zwar für die Elemente und sodann allgemeine Störungen für die Koordinaten. Auch hier zeigt sich, dass er zum Teil noch immer an den letzteren festhielt, obwohl er schliesslich ganz zu Elementenstörungen überging; denn er hat später auch bei den allgemeinen Störungen der Pallas Elementenstörungen benutzt.

Am 26. November 1810 berichtet er \textsc{Olbers} über seine Berechnung der speziellen Störungen und wiederholt, dass er vielleicht auch die allgemeine Theorie der Störungen unternehmen wolle. Er fragt, ob \textsc{Olbers} »durch seinen Wink in Paris eine nochmalige Verlängerung der Preisfrage veranlassen« könne. Die hier erwähnte Berechnung der speziellen Störungen bezieht sich auf die Werke VII, 1906, S. 473---482 abgedruckte erste Rechnung\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. unten S. 233, 234.}\endgroup.

Am 13. Dezember 1810 schreibt \textsc{Gauss} an \textsc{Olbers}, dass er die Rechnung vollendet und eine seine »kühnste Erwartung übertreffende Übereinstimmung herausgebracht« habe. Abgesehen von der schlecht beobachteten Breite der 5. Opposition (1808), die um \(16''\) abweicht, ist die grösste Abweichung \(6''\). Andererseits zeigte sich, dass die letzte von \textsc{Gauss} auf Grund rein elliptischer Elemente abgeleitete und in der Monatl. Corr. veröffentlichte Ephemeride
\clearpage\SourceLeaf{604}\HistoricalHead{205}{R}{THEORETISCHE ASTRONOMIE. STÖRUNGSRECHNUNGEN. GESCHICHTLICHES.}
\noindent schon über \(1^0\) falsch war. Er erwähnt in diesem Brief auch, dass er angefangen habe, die Rechnung der speziellen Störungen nochmals schärfer (die erste Rechnung berücksichtigte nur die Störungen erster Ordnung) auszuführen; im Dezember wurde er hiermit fertig.

Diese zweite Rechnung ist Werke VII, 1906, S. 483f. abgedruckt; sie ergab im wesentlichen eine ebenso gute Darstellung der Oppositionen, wie die erste. Da schon die Ergebnisse der ersten Rechnung so befriedigend waren, konnte eine noch bessere Übereinstimmung kaum erwartet werden und die übrigbleibenden sehr kleinen Fehler sind auf die Einwirkung der übrigen Planeten zu setzen. \textsc{Gauss} berichtet über diese seine Rechnungen in der Monatl. Corr., Dezember 1810 und Januar 1811\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VI, S. 320—324.}\endgroup{} und sagt dort, dass er die Rechnung auch deswegen wiederholt habe, »weil bei dieser weitläufigen Arbeit hier und da Fehler sich eingeschlichen haben konnten.« Kleinere Fehler lassen sich in der Tat nachweisen und auch hieraus geht hervor, dass \textsc{Gauss} in der Regel auf eine genaue Prüfung seiner einzelnen Rechnungen verzichtete und es vorzog, selbst eine längere Rechnung ganz von neuem zu wiederholen.

Im Juli oder August 1811 begann \textsc{Gauss} die Berechnung der allgemeinen Störungen der Pallas. Er äussert sich jetzt über die Vorteile, die die Elementenstörungen bieten, in einem Briefe an \textsc{Olbers} vom 12. August 1811\SourceUncertain{;}{,} nachdem er die Rechnung für die Neigung und die Knotenlänge vollendet hatte: »Die 80 Gleichungen für Inklination und \AscNode{} liessen sich in 40 für die Breite zusammenziehen, ich glaube aber nicht, dass etwas gewonnen wird, denn wenn man die Elemente selbst stören lässt, so kann man ohne Bedenken einerlei gestörte Elemente als mehrere Monate gültig ansehen, und braucht also alle Jahre nur einmal für 6 Elemente die Störungen zu berechnen (vielleicht zusammen etwa 300—400 Gleichungen); dahingegen, wenn man bei den Elementen bloss Sekularänderungen anbringt und die periodischen bei Breite, Länge und Radiusvektor (zusammen vielleicht gegen 200), diese in einem Jahre doch wohl wenigstens für 6 verschiedene Örter berechnet werden müssten, um interpolieren zu können. Doch kann man dies in der Folge machen, wie man will, wenn nur erst alle Störungen in irgend einer Form da sind.«
\clearpage\SourceLeaf{605}\HistoricalHead{206}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
Auch für die allgemeinen Störungen liegen zwei vollständige Rechnungen vor, die beide gänzlich auf der interpolatorischen Methode beruhen.

Die erste Rechnung\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. unten S. 235 ff.}\endgroup, bei der die 5. Potenzen der Exzentrizitäten und die 23. Potenzen des Verhältnisses der halben grossen Axen \(\SourceUncertain{\alpha}{a}=\frac{a}{a'}\) berücksichtigt sind, dürfte im März 1812 vollendet worden sein. \textsc{Gauss} verglich die Ergebnisse mit den Beobachtungen (den Oppositionen) und bestimmte die mittleren Elemente. Bei dieser Bestimmung scheint er die merkwürdige Entdeckung gemacht zu haben, dass die mittleren Bewegungen von Jupiter und Pallas sich wie 7\,:\,18 verhalten. Er schreibt darüber an \textsc{Bessel} am 5. Mai 1812: ». . . habe ich mich hauptsächlich mit den Pallasstörungen durch Jupiter beschäftigt. Sie werden darüber in \textsc{Nr}. 67 unserer Gelehrten Anzeigen einiges gelesen haben. Ihnen teile ich das merkwürdige, daselbst in einer Chiffre niedergelegte Resultat gern mit, doch mit der Bitte, dass es vorerst ganz unter uns beiden bleibe. Es besteht darin, dass die mittlern Bewegungen von \Jupiter{} und \Pallas{} in dem rationalen Verhältnis 7\,:\,18 stehen, was sich durch die Einwirkung Jupiters immer genau wieder herstellt, wie die Rotationszeit unsers Mondes. Ich habe mit einer zweiten Berechnung der periodischen Störungen bereits einen Anfang gemacht . . .«

Die gleiche Mitteilung hat er in einem kürzlich aufgefundenen Briefe an \textsc{Olbers}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke XII, S. 243. Siehe auch die Antwort von \textsc{Olbers}, Werke VII, 1906, S. 421.}\endgroup{} gemacht; beide bittet er, über diese Entdeckung vorläufig zu schweigen; er legt sie indessen in den Göttingischen Gelehrten Anzeigen vom 25. April 1812\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Werke VI. S. 350.}\endgroup{} in der Chiffre
\begin{center}1111000100101001\end{center}
\noindent nieder, zu der er »zu seiner Zeit den Schlüssel geben« wollte. Das Letztere ist nun unterblieben und bei der Art und Weise, wie solche Chiffren gewählt zu werden pflegten, darf man auch nicht hoffen, die Lösung zu finden. Da man indessen aus dem Briefwechsel weiss, was sie bedeutet, so ist das auch gegenstandslos\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Im dyadischen System gibt 111 die Zahl 7 und 10010 die Zahl 18.}\endgroup.
\clearpage\SourceLeaf{606}\HistoricalHead{207}{R}{THEORETISCHE ASTRONOMIE. STÖRUNGSRECHNUNGEN. GESCHICHTLICHES.}
Im Nachlass haben sich nur vereinzelte ganz spärliche Notizen über diese Entdeckung auffinden lassen; sie sind Werke VII, 1906, S. 557---559 mit den nötigen Ergänzungen abgedruckt\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. unten S. 245.}\endgroup.

Von vornherein besteht kein Zweifel, dass \textsc{Gauss} hier die Erscheinung meint, die \textsc{Laplace} bereits bei den Jupitersmonden entdeckt hatte\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textit{Mécanique céleste}, t. IV, 1805, S. 16 und 64\,f.}\endgroup{} und die auch in der Theorie der kleinen Planeten eine Rolle spielt. Die Analogie mit der Rotation des Mondes, auf die \textsc{Gauss} hinweist, ist allerdings nur eine äusserliche; sie hat aber wohl schon \textsc{Laplace} veranlasst, den Ausdruck Libration dafür zu gebrauchen.

\textsc{Gauss} schreckte nicht davor zurück, die ganze gewaltig umfangreiche Rechnung der allgemeinen Störungen zu wiederholen\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Vergl. unten S. 237.}\endgroup{} und dabei schärfer zu rechnen, indem er die 11. Potenzen der Exzentrizität berücksichtigte. Er begann diese Arbeit sofort im April (oder schon Ende März) 1812.

Über den ersten Teil dieser Rechnung hat \textsc{Gauss} ein ausführliches \textit{Tagebuch} geführt, das vom 5. April bis zum 25. November 1812 reicht und angibt, welche Rechnungen er an einzelnen Tagen vollendet, wieviel Ziffern er gerechnet hatte, wieviel noch zu rechnen übrig waren, und wann diese voraussichtlich fertig sein würden. Dies \textit{Tagebuch} ist Werke VII, 1906, S. 605---607 abgedruckt; mit \textit{Präparation der Jupiter- und der Pallasörter} bezeichnet \textsc{Gauss} die Berechnung der Koordinaten dieser Planeten, aus denen weiter die Komponenten \(T\), \(V\), \(W\) der Störungsfunktion folgen.

Bei der Berechnung der Koordinaten, die im \textit{Handbuch} Bc, S. 97---99 steht, finden sich auch Notizen, nach denen \textsc{Gauss} in der Tat die Ziffern gezählt hat, die er beim Rechnen hat schreiben müssen. Eine Nachzählung der Ziffern würde schon an sich eine gewaltige Arbeit sein.

Fast das ganze \textit{Tagebuch} handelt, bis 9. Juli, nur von der Berechnung und Interpolation der Grössen \(T\), \(V\), \(W\).

Nach dem \textit{Tagebuch} erforderte diese das Schreiben von 338\,400 Ziffern, dagegen die Berechnung der Störungen der halben grosse Achse 51\,040, und die für Knoten, Neigung und Exzentrizität zusammen circa 140\,000. Die ganze Arbeit wird man daher wohl auf 7---800\,000 Ziffern schätzen können.
\clearpage\SourceLeaf{607}\HistoricalHead{208}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent\textsc{Gauss}' tägliche Leistung bewegt sich zwischen 2600 und 4400 Ziffern und beträgt im Durchschnitt 3500. Man darf wohl annehmen, dass \textsc{Gauss}' Zeit zwischen dem 5. April und 25. November 1812 fast ausschliesslich mit diesen Rechnungen ausgefüllt war. Dabei umfassen die schliesslichen Störungsausdrücke einschliesslich der sekularen Störungen:
\begin{center}
\begin{tabular}{@{}l@{\quad}r@{\quad}c@{}}
im Knoten & 105 & Störungsglieder\\
in der Neigung & 105 & »\\
in der Perihellänge & 184 & »\\
im Exzentrizitätswinkel & 124 & »\\
im Logarithmus der halben grossen Achse & 145 & »\\
in der mittleren Länge in der Epoche & 161 & »
\end{tabular}
\end{center}

Die zweite Rechnung der allgemeinen Jupiterstörungen der Pallas hatte \textsc{Gauss} im Juli 1813 vollendet; aber erst im Herbst 1816 begann er, deren Ergebnisse in Tafeln zu bringen, durch die die Berechnung der Störungsbeträge, die sonst einzeln aus den Störungsgleichungen berechnet werden müssen, ausserordentlich erleichtert wird; diese Tafeln sind vollkommen erhalten und Werke VII, 1906, S. 572—577 abgedruckt. Ihre Berechnung wurde zum grossen Teil von \textsc{Encke} ausgeführt und sie wurden im Spätherbst 1817 fertig.

Die Störungen der Pallas durch Saturn und Mars sind nicht bedeutend; schon im Frühjahr 1813 dachte \textsc{Gauss} daran, auch sie zu berücksichtigen. Die ersteren zu berechnen übernahm in jener Zeit \textsc{Nicolai}, und zwar nach einer Methode, die sich nur in unwesentlichen Punkten von der von \textsc{Gauss} bei den Jupiterstörungen benutzten unterscheidet. Sie wurden im Juli 1815 vollendet. In \textsc{Gauss}' Nachlass finden sich die Briefe von \textsc{Nicolai} an \textsc{Gauss} nebst den Rechnungsergebnissen von \textsc{Nicolai}; die Rechnungen selbst werden auf der Heidelberger Sternwarte aufbewahrt. Von \textsc{Gauss}' Hand findet sich darüber nirgends etwas vor.

Wie \textsc{Gauss} verschiedentlich an \textsc{Olbers} berichtet\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnote[1]{Briefe an \textsc{Olbers} vom 15. Juni 1814, 2. Dezember 1817.}\endgroup, verschlechterte die Berücksichtigung der Saturnstörungen erheblich die sonst gute Übereinstimmung mit den Beobachtungen, und es hat sich nicht aufklären lassen, ob sich bei den \textsc{Nicolai}schen Rechnungen ein Fehler eingeschlichen hat oder ob der
\clearpage\SourceLeaf{608}\HistoricalHead{209}{R}{THEORETISCHE ASTRONOMIE. STÖRUNGSRECHNUNGEN. GESCHICHTLICHES.}\HistoricalFoot{XI 2 Abh. 3.}{27}
\noindent Grund wo anders zu suchen ist. Es wäre auch heute noch von Interesse, diese Rechnungen nochmals durchzusehen und womöglich zu veröffentlichen. Im Briefe an \textsc{Olbers} vom 15. Juni 1814 sagt \textsc{Gauss}, dass die Übereinstimmung besser wird, wenn er allen Störungen der Epoche das entgegengesetzte Vorzeichen gibt. Da nach Werke VII, 1906, S. 587 bei den Störungen durch Mars die gleichen Formeln mit entgegengesetztem Vorzeichen benutzt sind, so liegt der Verdacht eines Fehlers im Vorzeichen allerdings nahe.

Die Berechnung der Störungen der Pallas durch Mars sollte nach einem Briefe von \textsc{Gauss} an \textsc{Olbers} vom 8. April 1813\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VII, 1906, S. 422.}\endgroup{} anscheinend \textsc{Encke} übernehmen; indessen sehen wir, dass \textsc{Gauss} selbst 1814 mit dieser Berechnung beginnt und dabei teilweise eine neue besondere Methode anwendet, die man wieder, wie die zweite Rechnung der Ceresstörungen, als eine gemischt analytische und interpolatorische bezeichnen kann, und bei der er das Verhalten der Funktion \(r^2+r'^2-2rr'\cos w\) im komplexen Gebiet untersucht\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergl. unten, S. 249\,ff.}\endgroup.

Schon im Sommer 1802 äussert sich \textsc{Gauss} in Briefen an \textsc{Olbers} dahin, dass die neuen Planeten und insbesondere Pallas ein vorzügliches Mittel bieten werden, um die Jupitermasse zu bestimmen und im April 1814 machte er den ersten Versuch hierzu, indem er auch diese Masse in die Gleichungen zur Verbesserung der Elemente einführte; die entsprechende Rechnung ist Werke VII, 1906, S. 562\,f. abgedruckt. Er fand hier den Wert \(\frac{1}{1042{,}86}\). Nach einer späteren Rechnung, über die er im Briefe an \textsc{Olbers} vom 24. Juli 1816 berichtet und bei der die Saturn- und Marsstörungen berücksichtigt sind, fand er die Jupitermasse gleich \(\frac{1}{1050}\), also einen sehr genauen Wert, da sie nach den besten Bestimmungen von \textsc{Newcomb} \(\frac{1}{1047{,}4}\) beträgt.

Die Rechnung der Marsstörungen ist der einzige Teil von \textsc{Gauss} gewaltigem Unternehmen über die Pallas, der nicht vollendet ist und hier war die noch zu leistende Arbeit sehr gering.

Die Pariser Preisfrage war inzwischen auf das äusserste bis zum Jahre 1816 hinausgeschoben worden. \textsc{Olbers} schreibt an \textsc{Gauss} am 25. Januar 1815: »Ich hoffe doch .\ .\ .\ Sie werden Ihre Methode dem Pariser Institut mitteilen. Nur Ihretwegen hat man den Preis so lange offen gelassen.« \textsc{Gauss} kam aber nicht dazu, die Arbeit fertigzustellen und einzusenden; er schreibt an \textsc{Olbers}
\clearpage\SourceLeaf{609}\HistoricalHead{210}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent am 8. Januar 1816: »Sollte der Preis nunmehr ausgegeben oder zurückgenommen sein, so würde ich meine Theorie nunmehr entweder stückweise in den Kommentaren oder auch in einer besondern Schrift herauszugeben denken«. Es scheint, dass man \textsc{Gauss} nochmals Gelegenheit geben wollte, sich um den Preis zu bewerben; denn \textsc{Olbers} schreibt ihm am 7. März 1816: ».\ .\ .\ Jetzt eile ich nur, Ihnen wegen der Preisaufgabe zu Paris, wenn sie es etwa noch nicht erfahren haben sollten, das Nähere zu melden. Der Ausspruch über den Preis wegen der Perturbationen der Planeten, namentlich der Pallas, ist wieder bis zum Jahr 1817 vertagt worden. Doch müssen die Schriften vor dem 1. Oktober 1816 eingesandt sein. Die Preisfrage war: »»Die Theorie der Planeten, deren Exzentrizität und Neigung zu gross sind, als dass wir im Stande wären, ihre Störungen nach den schon bekannten Methoden genau zu berechnen««. Die Klasse verlangt keine numerische Anwendung, sondern nur analytische Formeln, aber so eingerichtet, dass ein geschickter Rechner fähig sei, sie mit Sicherheit entweder auf den Planeten Pallas, oder auf einen andern der neu entdeckten oder noch zu entdeckenden Planeten anzuwenden. --- Es waren nur zwei Abhandlungen eingelaufen, deren Verfasser aber die ausgesprochene Absicht der Klasse in der Preisankündigung nicht genug berücksichtigt haben. Beide (besonders der eine) haben noch zu mancherlei analytische Entwicklungen vorbeigelassen, die die Mathematiker noch erst machen müssten, um sie in den Stand zu setzen, die Auflösung des Problems, die sie gegeben haben, verstehen und beurteilen zu können. Sie haben es zu sehr versäumt, sich bis zu dem Standpunkte des Kalkulators herabzulassen, der nun wünschen sollte, Tafeln für die Pallas oder irgend einen andern Planeten zu bilden. Die Nachträge, die sie zu verschiedenen Zeiten eingeschickt haben, sind weit entfernt, alle diese Schwierigkeiten zu heben. Da die Klasse aus diesen Nachträgen und aus den eingeschickten Noten der anonymen Verfasser ersehen hat, dass sie nicht Zeit hatten, sich in alle die notwendigen Entwicklungen einzulassen, und zugleich in Erwägung zieht, dass auch vielleicht andere Mathematiker, die die Fähigkeit und Geschicklichkeit besitzen, diesen schwierigen Gegenstand zu behandeln, aus derselben Ursache abgehalten worden sind, als Preisbewerber aufzutreten, so hat sie die Preisausteilung noch bis Januar 1817 ausgesetzt· --- Der Preis ist doppelt, eine goldene Medaille, 6000 Francs wert .\ .\ .\,«
\clearpage\SourceLeaf{610}\HistoricalHead{211}{R}{THEORETISCHE ASTRONOMIE. STÖRUNGSRECHNUNGEN. GESCHICHTLICHES.}\HistoricalFoot{}{27*}
Im oben erwähnten Brief an \textsc{Olbers} vom 8. Januar 1816 sagt \textsc{Gauss}, dass er seine Theorie jetzt ausarbeiten wolle; wahrscheinlich war zu dieser Zeit die Werke VII, 1906, S. 439---472 abgedruckte Handschrift, von der zwei Entwürfe im Nachlass vorhanden sind, zum Teil schon entstanden; man wird jedenfalls den zweiten Entwurf in das Jahr 1816 setzen müssen, während der erste auch schon vor diesem Briefe, also 1815, abgefasst sein könnte.

Da das Manuskript in französischer Sprache geschrieben ist, so war es wohl für die Einsendung nach Paris bestimmt; aber auch bis zu dem letzten von der Pariser Akademie gesetzten Termin, dem 1. Oktober 1816, wurde \textsc{Gauss} nicht fertig. Im Briefwechsel mit \textsc{Olbers} finden sich keine weiteren Anspielungen auf diese Angelegenheit; \textsc{Gauss} war in dieser Zeit sehr stark mit der Einrichtung der neuen Sternwarte beschäftigt und reiste im April zur Besprechung mit \textsc{Reichenbach} und \textsc{Fraunhofer} über instrumentelle Einrichtungen nach München\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl oben S. 85.}\endgroup; vom Juli 1816 bis Februar 1817 ruhte der Briefwechsel mit \textsc{Olbers} ganz. Jedoch setzte \textsc{Gauss} daneben zunächst noch seine Arbeiten über Pallas fort. In das Jahr 1817 fällt, wie oben erwähnt, die Entwerfung der Tafeln für die Jupiterstörungen. Im März 1818 hatte er die zwölf Oppositionen aus den Jahren 1803---1817 verglichen und daraus neue mittlere Elemente bestimmt; er teilt dies \textsc{Encke} in einem Brief vom 25. März 1818 mit und bittet ihn, nun auch »die scharfe Vergleichung der sämtlichen Meridianbeobachtungen der Pallas vom April und Mai 1802 mit den oskulierenden Elementen zu übernehmen«.

Diese Rechnung hat \textsc{Encke} auch ausgeführt.

In der Folgezeit kam \textsc{Gauss} nicht wieder dazu, sich mit der Pallas oder überhaupt mit Fragen der theoretischen Astronomie eingehend zu beschäftigen. Neben den Untersuchungen und den Beobachtungen mit den neuen für die Sternwarte erworbenen Instrumenten war es vor allem seit dem Jahre 1820 die Hannoversche Landesvermessung, die ihn in Anspruch nahm. Er schreibt am 17. März 1822 an \textsc{Schumacher}: ». . . Was die Pallastafeln betrifft und die letzten Elemente, so sind alle darauf Bezug habenden Papiere so vereinzelt, dass es mir jetzt platterdings unmöglich ist, mich gleich wieder so hineinzustudieren, dass ich zur zuverlässigen Berechnung Anleitung geben könnte. Falls nicht noch etwas dazwischen kommt, was dieses Jahr die Fortsetzung meiner
\clearpage\SourceLeaf{611}\HistoricalHead{212}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent Messungen suspendiert oder verhindert, so müssen die Astronomen sich diesmal helfen so gut sie können . . .« und am 8. Februar 1834 an \textsc{Gerling} »Ich habe dieser Tage (nach mehrjähriger Unterbrechung) die der Opposition nahe Pallas zu beobachten angefangen, wo \textsc{Enckes} Ephemeride etwa \(5'\) fehlt. Es ist mir dabei ein schmerzlicher Gedanke, dass meine vor mehr als 20 Jahren gemachte Arbeit über die Pallasstörungen ohne Fortsetzung, Entwicklung und Bekanntmachung bisher hat bleiben müssen, auch wahrscheinlich wie vieles Andere einst mit mir untergehen wird. Sie glauben nicht, wie schwer es mir durch so vielfache Zersplitterung der Zeit so wie unter dem Druck so mancher Verhältnisse\footnote{Vergl. oben S. 141—143. — \textsc{Brdl}.} wird, eine wissenschaftliche Arbeit durchzuführen . . .« und endlich in einem Briefe an \textsc{Bessel} vom 21. März 1843: »Die erste Abhandlung\footnote{Gemeint ist \textsc{Bessels} \textit{Bestimmung der Masse des Jupiter}, Astronomische Untersuchungen II, S. 1. — \textsc{Bessels} Werke III, S. 348. — \textsc{Brdl}.} über die Jupitermasse hat bei mir eine Erinnerung geweckt, die mir immer schmerzhaft ist, nämlich an meine alte Arbeit über die Pallasstörungen. Sie ist seit fast einem Vierteljahrhundert mir so fremd geworden, dass es mir schwer wird, mich selbst in den vorhandenen Papieren zu orientieren . . .«; er fügt hinzu, dass »das letzte, was sich« unter seinen Papieren »vorfindet, die Berechnung und Vergleichung der 14. Opposition vom 6. Januar 1820« ist.

Bekanntlich fand \textsc{Hansen} bei der Bearbeitung der Störungen des \textsc{Encke}schen Kometen ein ähnliches Verfahren zur Berechnung der Störungen wie das von \textsc{Gauss} angewandte, das er 1843 veröffentlichte; er schrieb darüber an \textsc{Gauss} und schickte ihm seine Abhandlung \textit{Darlegung eines Verfahrens, um die absoluten Störungen der Himmelskörper, welche sich in Bahnen von beliebiger Neigung und elliptischer Excentricität bewegen, zu berechnen}\footnote{Monatsberichte der Kgl. Preussischen Akademie der Wissenschaften, Berlin 1843.}. \textsc{Gauss} antwortet ihm am 11. März 1843\footnote{Werke VII, 1906, S. 436.}: »Von einer Woche zur andern ist mein Dank für die gefällige Übersendung des Berliner Monatsberichts (der um dieselbe Zeit auch auf gewöhnlichem Wege mir zu Gesicht kam) verschoben, weil ich hoffte einige Zeit zu gewinnen, in den Gegenstand etwas weiter in meiner Antwort eingehen zu können. Leider ist diese Hoffnung getäuscht, und selbst in den bevorstehenden Ferien, für welche sich schon im voraus so viele Rückstände
\clearpage\SourceLeaf{612}\HistoricalHead{213}{R}{THEORETISCHE ASTRONOMIE. STÖRUNGSRECHNUNGEN. GESCHICHTLICHES.}
\noindent und neue Abhaltungen gesammelt haben, darf ich mir kaum Hoffnung für einige freie Musse machen.

Ich beschränke mich daher darauf, meine Freude darüber auszusprechen, dass Sie bei den Perturbationsrechnungen auf ähnliche Art verfahren, wie ich schon vor mehr als 30 Jahren bei meinen weitumfassenden Rechnungen über die Pallasstörungen zu Werke gegangen bin, in so fern Sie den Gebrauch von Reihen nach den Exzentrizitäten und Neigungen ganz kassieren. Freilich haben Sie für die Kometenstörungen auch ganz besondere, noch andere Untersuchungen nötig gehabt, zu denen für die Pallas keine Veranlassung sich fand, und überhaupt in vielen andern Beziehungen abweichende Wege eingeschlagen. Bei den Störungen der Pallas durch Jupiter brauchte ich die Methode der variabeln Elemente und zwar mit Vorbedacht, denn obgleich man so 6 Elemente zu behandeln hat, während bei dem andern Verfahren nur halb so viele sind, so habe ich doch für den praktischen Gebrauch jenes vorgezogen; man braucht die Rechnung für jedes Jahr nur einmal (für einen Tag) zu machen, wozu ich eine besondere Hilfstafel konstruierte, vermittelst welcher in vergleichungsweise sehr kurzer Zeit die Rechnung absolviert werden kann, obgleich zusammen 801 Gleichungen (1602, wenn die Sinus- und Cosinus-Glieder desselben Arguments getrennt gezählt werden; es sind vollständig alle, deren Koeffizient über \(0\overset{\prime\prime}{,}1\) geht) berücksichtigt worden\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Es ist wohl unnötig zu bemerken, dass die Arbeit, von der ich jetzt spreche, ganz verschieden ist von der gleichfalls von mir für den ganzen Zeitraum von 1802 bis etwa 1818 oder 1820 fortgeführten Rechnung durch Quadratur; diese nenne ich spezielle, jene generelle Rechnung und letztere hat in jener eine bei so ausgedehnten Rechnungen höchst notwendige Kontrolle gefunden.}\endgroup). Durch sehr einfache Mittel kann man dann das Resultat für die ganze Beobachtungs-Saison ausreichend machen, ohne der Schärfe etwas zu vergeben. Auch die Störung durch Saturn wurde berechnet und die durch Mars nach einer wesentlich verschiedenen Methode angefangen, aber nicht vollendet. Andere immer weiter sich verzweigende Geschäfte haben mir später gar nicht erlaubt, auf jene Arbeiten wieder zurückzukommen, und es steht dahin, ob in meinem Alter ich Musse und Lust haben werde, mich wieder in die Sachen hineinzuarbeiten, da noch so viele andere Dinge sind, die ich eben so ungern untergehen lassen möchte. Sie sind sehr glücklich, dass Sie in einer äussern Lage sind, wo Sie Ihre Zeit nicht zu versplittern brauchen, und es wird mir jedenfalls zur Be-
\clearpage\SourceLeaf{613}\HistoricalHead{214}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent ruhigung gereichen, dass dieser Zweig der Astronomie bei Ihnen in den besten Händen ist. Ob ich bei den Marsstörungen etwas mit Ihrer mir angezeigten Integrationsart zusammenhängendes gebraucht habe, kann ich jetzt, wo mir die Sachen seit fast 25 Jahren entfremdet sind, nicht bestimmt ermitteln, möchte es aber fast bezweifeln . . .«

\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-613b}{}\HistoricalHead{214}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\begin{center}\textbf{V.\ Störungen der Ceres.}\end{center}
\begin{center}1.\ \textls[120]{Erste Methode.}\end{center}

Im Oktober (oder schon im September) 1802 machte sich \textsc{Gauss} an die erste Berechnung der Störungen der Ceres\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup), die er in der Form der Koordinatenstörungen ausführte, wesentlich nach den von \textsc{Laplace} und \textsc{Schubert} gegebenen Methoden, nach denen auch \textsc{Oriani} die Hauptstörungen der Ceres und \textsc{Burckhardt} die der Pallas berechnet hatte. Er entwickelte sich aber seine Formeln selbst; die Entwicklungen finden sich im Nachlass ausserordentlich zerstreut in den \textit{Schedae} und den \textit{Handbüchern} vor.\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Werke VII, 1906, S. 377\,ff.}\endgroup

Das ihm Eigne ist in erster Linie die Entwicklung der Störungsfunktion, bei der er seine Untersuchungen über das arithmetisch-geometrische Mittel ausnutzen konnte.

Die Gleichungen für die Störungen\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup) nehmen bei ihm die folgende Form an\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup):\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Ebenda, S. 381.}\endgroup\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{\(r,\ r'\) Radiusvektoren von Ceres und Jupiter,\newline \(\delta r\) Störungen des Radiusvektor,\newline \(\delta v\) Störungen der Länge in der Bahn,\newline \(\theta\) Breite über der als fest angenommenen ungestörten Bahnebene,\newline \(\mu\) Jupitermasse,\newline \(a,\ e,\ n\) Bahnelemente der Ceres,\newline \(V\) wahre Anomalie, wofür auch die wahre Länge \(v\) gesetzt werden kann,\newline \(\rho=\delta r\).}\endgroup
\[
\begin{aligned}
&&\delta r&=\frac{\mu a}{\sqrt{1-e^2}}\{\cos V\!\int\! rQ\sin V.n\,dt-\sin V\!\int\! rQ\cos V.n\,dt\}\\
\text{52)}\qquad&&\delta v&=\frac{1}{\sqrt{1-e^2}}\Big\{\frac{2r\,d\rho+\rho\,dr}{a^2n\,dt}+3\mu a\iint\partial R.n\,dt+2\mu a\!\int\! r\Big(\frac{dR}{dr}\Big)n\,dt\Big\}\\
&&\theta&=\frac{\mu a}{\sqrt{1-e^2}}\Big\{\cos V\!\int\! r\Big(\frac{dR}{dz}\Big)\sin V.n\,dt-\sin V\!\int\! r\Big(\frac{dR}{dz}\Big)\cos V.n\,dt\Big\}
\end{aligned}
\]
\clearpage\SourceLeaf{614}\HistoricalHead{215}{R}{THEORETISCHE ASTRONOMIE.\ \ STÖRUNGEN DER CERES, ERSTE METHODE.}
\noindent wo\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{\(z=r\theta\) Abstand der Ceres von der ungestörten Bahnebene,\\
\(z'\) Abstand des Jupiter von der ungestörten Bahnebene,\\
\(\mathfrak{R}\) Abstand zwischen Jupiter und Ceres,\\
\(w\) Winkel zwischen den Radienvektoren von Ceres und Jupiter,\\
\(\left(\dfrac{dR}{dr}\right)\) und \(\left(\dfrac{dR}{dz}\right)\) partielle Ableitungen von \(R\),\\
\(\partial R\) Ergebnis der Differentiation von \(R\), wenn nur die Koordinaten der Ceres variiert werden.}\endgroup)

\noindent 53)\hfill\(\displaystyle\begin{aligned}
R&=\frac{r\cos w}{r'^2}-\frac{1}{\mathfrak{R}}\\
\mathfrak{R}&=\sqrt{r^2+r'^2-2rr'\cos w}\\
Q&=2\int\partial R+r\left(\frac{dR}{dr}\right)\\
\left(\frac{dR}{dz}\right)&=z'\left(\frac{1}{r'^3}-\frac{1}{\mathfrak{R}^3}\right).
\end{aligned}\)\hfill\null

Es kommt darauf an, alle unter den Integralzeichen vorkommenden Grössen nach Vielfachen von \(nt\) oder der mittleren Längen und Anomalien von Ceres und Jupiter zu entwickeln, damit die Integrationen direkt ausgeführt werden können. Dies erfordert zunächst die Entwicklung von \(r\), \(r'\), \(w\), \(\sin V\), \(\cos V\) und sodann die von \(R\) und \(Q\) nach Vielfachen der mittleren Anomalien \(M\) und \(M'\) und damit auch nach Potenzen der Exzentrizitäten; diese Entwicklung führt \textsc{Gauss} direkt aus, indem er nur die ersten Potenzen der Exzentrizitäten berücksichtigt.

Ist nämlich etwa
\[
\frac{1}{\mathfrak{R}}=f(r,r',w)\qquad f_0=f(a,a',D)=(a^2+a'^2-2aa'\cos D)^{-\frac{1}{2}},
\]
\noindent wo \(D=M-M'+\mathrm{constans}\), und setzt man
\begin{alignat*}{2}
r\ &=a(1+\Delta r)&\qquad\qquad\Delta r\ &=e\cos M\\
r'&=a'(1+\Delta r')&\qquad\qquad\Delta r'&=e'\cos M'\\
w&=D+\Delta w&\qquad\qquad\Delta w&=-2e\sin M+2e'\sin M',
\end{alignat*}
\noindent wo \(\Delta r\), \(\Delta r'\), \(\Delta w\) die Exzentrizitäten enthalten, so ist
\[
\frac{1}{\mathfrak{R}}=f_0+\frac{\partial f_0}{\partial a}\,a\Delta r+\frac{\partial f_0}{\partial a'}\,a'\Delta r'+\frac{\partial f_0}{\partial D}\,\Delta w.
\]
\noindent Sodann sind aber \(f_0\) und seine Ableitungen nach Vielfachen von \(D\) zu entwickeln.
\clearpage\SourceLeaf{615}\HistoricalHead{216}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
Zur Entwicklung von \(f_0\) braucht man die der Grösse

\noindent\hspace*{\parindent}54)\hfill\(\displaystyle (a^2+a'^2-2aa'\cos D)^{-\frac{1}{2}}=\tfrac{1}{2}P^0+P'\cos D+P''\cos 2D+\cdots\)\hfill\null

\noindent und zur Entwicklung von \(\frac{\partial f_0}{\partial a}\), \(\frac{\partial f_0}{\partial a'}\), \(\frac{\partial f_0}{\partial D}\) die der Grösse

\noindent\hspace*{\parindent}55)\hfill\(\displaystyle (a^2+a'^2-2aa'\cos D)^{-\frac{3}{2}}=\tfrac{1}{2}Q^0+Q'\cos D+\cdots.\)\hfill\null

\noindent Ausserdem braucht man auch die Entwicklung von
\[
(a^2+a'^2-2aa'\cos D)^{-\frac{5}{2}}
\]
\noindent um die Ausdrücke für \(\partial R\) und \(\left(\frac{dR}{dr}\right)\) herzustellen.

Schon \textsc{Laplace}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textit{Mécanique céleste}, t. I., S. 267 ff.}\endgroup{} und vor ihm \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textit{Institutiones calculi integralis} I \S\ 279. \textsc{Leonhardi Euleri}, Opera omnia, series I, vol. 11, S. 165 ff.}\endgroup{} zeigten, dass sämtliche Koeffizienten dieser Reihen sich durch Rekursion berechnen lassen, sobald man \(P^0\) und \(P'\) kennt, und auch \textsc{Gauss} leitet sich solche Rekursionsformeln ab. Sie sind hauptsächlich im \textit{Handbuch} Bb, S. 16, entwickelt und finden sich auch an anderen Stellen des Nachlasses; abgedruckt sind sie Werke VII, 1906, S. 384. Zur Berechnung von \(P^0\) und \(P'\) ist \textsc{Laplace} aber gezwungen, die bei nicht sehr kleinem \(\alpha\) schwach konvergenten Reihen

\noindent\hspace*{\parindent}56)\hfill\(\displaystyle\begin{aligned}
\frac{1}{2}a'P^0&=1+\left(\frac{1}{2}\right)^2\alpha^2+\left(\frac{1.1}{2.4}\right)^2\alpha^4+\left(\frac{1.1.3}{2.4.6}\right)^2\alpha^6+\left(\frac{1.1.3.5}{2.4.6.8}\right)^2\alpha^8+\cdots\\
-\frac{a'^2}{a}P'&=1-\frac{1.1}{2.4}\alpha^2+\frac{1}{4}\cdot\frac{1.1.3}{2.4.6}\alpha^4-\frac{1.3}{4.6}\cdot\frac{1.1.3.5}{2.4.6.8}\alpha^6+\cdots
\end{aligned}\)\hfill\null

\noindent zu benutzen, wo \(\alpha=\frac{a}{a'}\).

\textsc{Gauss} war infolge seiner Untersuchungen über das arithmetisch-geometrische Mittel im Stande, zur Berechnung dieser Koeffizienten ein sehr stark konvergentes Verfahren einzuschlagen, da \(P^0\) nichts anderes ist, als das reziproke arithmetisch-geometrische Mittel aus \(\tfrac{1}{2}(a+a')\) und \(\tfrac{1}{2}(a-a')\), und auf ähnliche Weise auch \(P'\) gefunden werden kann. Ihm waren zu jener Zeit (1802) sicherlich die Integraldarstellungen
\[
P^{(n)}=\frac{2}{a\pi}\alpha^{n+1}\int_0^\pi\frac{\sin^{2n}\varphi\,d\varphi}{\sqrt{1-\alpha^2\sin^2\varphi}}
\]
\noindent geläufig und ebenso die Beziehungen dieser Integrale für \(n=0\) und 1 zum
\clearpage\SourceLeaf{616}\HistoricalHead{217}{R}{THEORETISCHE ASTRONOMIE. STÖRUNGEN DER CERES, ERSTE METHODE.}\HistoricalFoot{XI 2 Abh. 3.}{28}
\noindent arithmetisch-geometrischen Mittel. In der unvollendeten Handschrift \textit{De origine proprietatibusque generalibus numerorum mediorum arithm.-geometricorum}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke III, S. 361.}\endgroup, in der er sich ausdrücklich auf die Anwendung seiner Untersuchungen zur Entwicklung der Störungsfunktion bezieht, befolgt er zur Berechnung von \(P^0\) den folgenden Gedankengang\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergl. auch \textsc{Schlesinger}, \textit{Über Gauss' Arbeiten zur Funktionentheorie,} Materialien, Heft III, S. 53 f.}\endgroup:

Es sei
\begin{flalign*}
&\text{57)}&&\frac{1}{\sqrt{1-u^2\cos^2\varphi}}=P+2\,Q\cos 2\varphi+2\,R\cos 4\,\varphi+2\,S\cos 6\,\varphi+\cdots&&
\end{flalign*}
\noindent Indem man auf beiden Seiten zwischen den Grenzen \(0\) und \(\pi\) integriert, erhält man
\begin{flalign*}
&\text{58)}&&\int_0^\pi\frac{d\varphi}{\sqrt{1-u^2\cos^2\varphi}}=\pi P.&&
\end{flalign*}
\noindent Andererseits ist aber
\begin{flalign*}
&\text{59)}&&\begin{aligned}\int_0^\pi\frac{d\varphi}{\sqrt{1-u^2\cos^2\varphi}}&=\int_0^\pi\Bigl\{1+\tfrac{1}{2}\,u^2\cos^2\varphi+\tfrac{1.3}{2.4}\,u^4\cos^4\varphi+\cdots\Bigr\}\,d\varphi\\&=\Bigl\{1+\Bigl(\tfrac{1}{2}\Bigr)^2u^2+\Bigl(\tfrac{1.3}{2.4}\Bigr)^2u^4+\cdots\Bigr\}\,\pi.\end{aligned}&&
\end{flalign*}
\noindent Es ist also
\begin{flalign*}
&\text{60)}&&P=1+\Bigl(\tfrac{1}{2}\Bigr)^2u^2+\Bigl(\tfrac{1.3}{2.4}\Bigr)^2u^4+\cdots.&&
\end{flalign*}

In der \textit{Handschrift} wird nun bewiesen, dass die Entwicklung des reziproken arithmetisch-geometrischen Mittels aus \(1+u\) und \(1-u\) nach Potenzen von \(u\) ebenfalls die vorstehende Reihe ergibt; es ist also
\begin{flalign*}
&\text{61)}&&P=\frac{1}{M(1+u,\ 1-u)}=\frac{1}{M(1,\ \sqrt{1-u^2})}.&&
\end{flalign*}
\noindent Der Ausdruck \((a^2+a'^2-2\,aa'\cos D)^{-\frac{1}{2}}\) lässt sich auf die Form \(\dfrac{1}{c\sqrt{1-u^2\cos^2\varphi}}\) bringen, wenn man setzt
\begin{flalign*}
&\text{62)}&&u^2=\frac{4\,aa'}{(a+a')^2},\quad c=a+a',\quad \varphi=\frac{D}{2}.&&
\end{flalign*}
\clearpage\SourceLeaf{617}\HistoricalHead{218}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent Es ist also
\[
\text{63)}\qquad P^0=\frac{2}{c}\,P=\frac{1}{M\left(\frac{c}{2},\,\frac{c}{2}\sqrt{1-u^2}\right)}=\frac{1}{M\left(\frac{a'+a}{2},\,\frac{a'-a}{2}\right)}.
\]
\noindent Zur Bestimmung von \(Q\) und damit auch von \(P'=\frac{2}{c}\,Q\) bietet der zweite Teil der \textit{Handschrift} nur die Entwicklung von \(dM(x,\,y)\). Da \textsc{Gauss} hier ein Zahlenbeispiel vom Planeten Ceres entnimmt, so ist wohl anzunehmen, dass hier auch die Beziehungen zur Bestimmung von \(Q\) abgeleitet werden sollten. Indes bricht die \textit{Handschrift} hier ab. Dagegen finden sich an anderen Stellen des Nachlasses Entwicklungen zur Berechnung von \(P\) und \(Q\). In der \textit{Scheda} \textls[120]{Ac} entwickelt\footnote{Werke X, 1, S. 188.} \textsc{Gauss} den Ausdruck
\[
(\mu^2-\cos^2\varphi)^{-\frac{1}{2}}=A+2\,B\cos 2\varphi+\cdots.
\]
\noindent und erhält, indem er \(A=F(\mu)\), \(B=G(\mu)\) setzt, die Funktionalgleichungen
\begin{align*}
F\left(\frac{1}{2}\left(\mu+\frac{1}{\mu}\right)\right)&=2\,\mu\,F(\mu^2)\\
G\left(\frac{1}{2}\left(\mu+\frac{1}{\mu}\right)\right)&=\frac{1}{\mu}\,G(\mu^2)+\frac{1}{\mu}\,F(\mu^2).
\end{align*}
\noindent Für den Quotienten \(\frac{G}{F}=\frac{A}{B}\) gibt er dann die dort angegebene Reihe\footnote{Ebenda, Gleichung [28].}, die der unten unter 74) abgeleiteten entspricht.

In derselben \textit{Scheda} entwickelt er an anderer Stelle\footnote{Ebenda, S. 198, [6.]} den Ausdruck
\[
\frac{1}{\sqrt{1-\mu^2\sin\varphi^2}}=A-2\,A'\cos 2\varphi+\cdots
\]
\noindent und gibt die expliziten Reihen für \(A\) und \(A'\), womit man die unten abgeleiteten Reihen 64) und 65) vergleichen kann\footnote{Vergl. hierzu H. \textsc{Geppert}, \textit{Nachlass zur Theorie des arithmetisch-geometrischen Mittels und der Modulfunktion von C. F. Gauss}, \textsc{Ostwalds} Klassiker der exakten Wissenschaften Nr. 225, 1927, §§ 8---10, insbesondere S. 46---47.}.

Zur Ergänzung der in der genannten \textit{Handschrift} gegebenen Entwicklungen kann der folgende Gedankengang dienen: Man hat
\[
\frac{\cos 2\varphi}{\sqrt{1-u^2\cos^2\varphi}}=Q+(P+R)\cos 2\varphi+(Q+S)\cos 4\varphi+\cdots
\]
\clearpage\endgroup
\clearpage\SourceLeaf{618}\HistoricalHead{219}{R}{THEORETISCHE ASTRONOMIE. STÖRUNGEN DER CERES, ERSTE METHODE.}\HistoricalFoot{}{28*}
\noindent und hieraus
\[
\int_0^\pi\frac{\cos 2\varphi d\varphi}{\sqrt{1-u^2\cos^2\varphi}}=\pi Q,
\]
\noindent also
\begin{flalign*}
\quad\text{64)}&&\int_0^\pi\frac{\cos^2\varphi d\varphi}{\sqrt{1-u^2\cos^2\varphi}}=\frac{\pi}{2}(P+Q).&&&
\end{flalign*}
Entwickelt man diesen Ausdruck ähnlich wie den Ausdruck 59), so erhält man
\begin{flalign*}
\quad\text{65)}\qquad\frac{1}{2}(P+Q)=\frac{1}{2}+\left(\frac{1}{2}\right)^2\cdot\frac{3}{4}u^2+\left(\frac{1.3}{2.4}\right)^2\frac{5}{6}u^4+\left(\frac{1.3.5}{2.4.6}\right)^2\cdot\frac{7}{8}u^6+\cdots;&&
\end{flalign*}
\noindent hieraus und aus 60) folgt
\begin{flalign*}
\quad\text{66)}\qquad\frac{1}{2}(P-Q)=\frac{1}{2}+\left(\frac{1}{2}\right)^2\cdot\frac{1}{4}u^2+\left(\frac{1.3}{2.4}\right)^2\cdot\frac{1}{6}u^4+\left(\frac{1.3.5}{2.4.6}\right)^2\cdot\frac{1}{8}u^6+\cdots.&&
\end{flalign*}
\noindent Aus den beiden letzten Entwicklungen kann man auch die für \(Q\) herstellen, worauf wir jedoch hier verzichten.

Differenziert man 60) nach \(u^2\), so wird
\begin{flalign*}
\quad\text{67)}&&\frac{dP}{du^2}=\left(\frac{1}{2}\right)^2+\left(\frac{1.3}{2.4}\right)^2 2u^2+\left(\frac{1.3.5}{2.4.6}\right)^2 3u^4+\cdots&&&
\end{flalign*}
\noindent und hieraus findet man
\begin{flalign*}
\quad\text{68)}\qquad(1-u^2)\frac{dP}{du^2}=\frac{1}{4}+\left(\frac{1}{2}\right)^2\frac{1}{8}u^2+\left(\frac{1.3}{2.4}\right)^2\frac{1}{12}u^4+\left(\frac{1.3.5}{2.4.6}\right)^2\frac{1}{16}u^6+\cdots,&&
\end{flalign*}
\noindent also nach 66)
\[
(1-u^2)\frac{dP}{du^2}=\frac{1}{4}(P-Q)\text{\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup}
\]
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Man vergleiche hierzu die Bemerkungen von \textsc{Schlesinger}, Werke X, 1, S. 265.}\endgroup
\noindent und
\begin{flalign*}
\quad\text{69)}&&\frac{Q}{P}=1-2\frac{1-u^2}{u}\frac{1}{P}\frac{dP}{du}.&&&
\end{flalign*}
\noindent Nach 61) ist aber
\begin{flalign*}
\quad\text{70)}&&\frac{1}{P}\frac{dP}{du}=-\frac{1}{M(1,\sqrt{1-u^2})}\frac{dM(1,\sqrt{1-u^2})}{du}.&&&
\end{flalign*}
Am Schlusse der genannten Handschrift\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke III, S. 373.}\endgroup{} gibt \textsc{Gauss} die Formel
\begin{flalign*}
\quad\text{71)}\qquad dM(x,y)=\frac{M(x,y)}{2z}\left\{\frac{dx}{x}(z+2z'+4z''+\cdots)+\frac{dy}{y}(z-2z'-4z''\ldots)\right\}&&
\end{flalign*}
\clearpage\SourceLeaf{619}\HistoricalHead{220}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent wo

\noindent\hspace*{2em}72)\hfill$\displaystyle\begin{aligned}z\;&=x^2-y^2\\z'&=x'^2-y'^2\\z''&=x''^2-y''^2\\&\hspace{-1.2em}\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\end{aligned}$\hfill\null

\noindent und
\[
x'=\frac{x+y}{2},\;\;y'=\sqrt{xy},\;\;x''=\frac{x'+y'}{2},\;\;y''=\sqrt{x'y'},
\]
\noindent die nach dem Algorithmus des arithmetisch-geometrischen Mittels gebildeten Grössen sind.\quad Hieraus hat man

\noindent\hspace*{2em}73)\hfill$\displaystyle\frac{1}{M(1,\sqrt{1-u^2})}\,\frac{dM(1,\sqrt{1-u^2})}{du}=-\frac{1}{2z}\,\frac{u}{1-u^2}(z-2z'-4z''-\cdots)$\hfill\null

\noindent und daher nach 69) und 70)

\noindent\hspace*{2em}74)\hfill$\displaystyle\frac{Q}{P}=\frac{2}{z}(z'+2z''+4z'''+\cdots);$\hfill\null

\noindent die Grössen $z$, $z'$, $z''$ \dots\ sind nach 72) zu bilden, und zwar, da sie mit einem Proportionalitätsfaktor multipliziert werden können, mit den Werten
\[
x=C,\quad y=C\sqrt{1-u^2}.
\]
Wenden wir die Formel 74) auf die Entwicklung 54) an, so wird in Übereinstimmung mit der Gleichung\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Werke VII, 1906, S. 385.}\endgroup{} für $P'$

\noindent\hspace*{2em}75)\hfill$\displaystyle\frac{P'}{P^0}=\frac{2}{z}(z'+2z''+3z'''+\cdots)$\hfill\null

\noindent wo nach 62)
\[
x=C,\quad y=\frac{a'-a}{a'+a}.
\]
\noindent Wählt man
\[
C=\frac{a'+a}{2},
\]
\noindent so erhält man auch für $z$, $z'$, $z''$, \dots\ die gleichen Werte wie in Werke VII.

In dem Werke X, 1, Seite 237 abgedruckten Briefe an \textsc{Bessel} gibt \textsc{Gauss} eine später von ihm aufgefundene Entwicklungsmethode, über die man unten Seite 231\,ff. vergleiche.\quad Eine Kettenbruchentwicklung für den Quotienten $\frac{P'}{P^0}$ findet sich jedoch schon aus dem Jahre 1800 in der \textit{Scheda} Ac\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Abgedruckt Werke X, 1, S. 185; man vergleiche die Bemerkungen von \textsc{Schlesinger}, ebenda, S. 268.}\endgroup.
\clearpage\SourceLeaf{620}\HistoricalHead{221}{R}{THEORETISCHE ASTRONOMIE. TAFELN FÜR DIE CERESSTÖRUNGEN.}
Die Integrationen bieten, sobald die Entwicklungen ausgeführt sind, nichts besonderes, da nur die Divisoren anzubringen sind; die sekularen Glieder verwandelt \textsc{Gauss} in Störungen der Exzentrizität und der Aphellänge bezw. der Neigung und der Knotenlänge.

\textsc{Gauss} stützte seine Rechnung auf die Cereselemente VII; mit Hilfe der so gefundenen Störungen verbesserte er diese Elemente und berechnete die Störungen aufs neue, um daraus schliesslich die Elemente VIII abzuleiten. Mitte Oktober 1802 hatte er diese Arbeit vollendet, wie er \textsc{Olbers} in einem Briefe vom 12. Oktober dieses Jahres mitteilt; die Störungsgleichungen sind in der Monatl. Corresp., Bd. VI, Seite 492---498\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VI, S. 227---230.}\endgroup\ veröffentlicht.

\bigskip
\begin{center}2. \textls[120]{Tafeln der Ceresstörungen.}\end{center}

Zur Vergleichung der Beobachtungen mit der Rechnung und zu der darauf beruhenden Verbesserung der Elemente ist der Betrag der Störungen nach den erhaltenen Störungsgleichungen zu berechnen. Diese langwierige Arbeit kann durch Entwerfen von Tafeln abgekürzt werden.

\textsc{Gauss} sagt darüber\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Brief an \textsc{Olbers} vom 12. Oktober 1802.}\endgroup: »In der Zeit, dass ich nach den Störungsformeln den numerischen Wert berechne, könnte ich mehr wie eine Bahnbestimmung machen« und entwirft nach folgenden Grundsätzen eine Tafel der Ceresstörungen:

Die von den Exzentrizitäten unabhängigen Störungsglieder hängen nur vom Argument \(\Ceres-\Jupiter\)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\Ceres\ mittlere Länge der Ceres,\newline\hspace*{0pt}\Jupiter\ mittlere Länge des Jupiter.}\endgroup\ und seinen Vielfachen ab, können also für dies Argument tabuliert werden. Diesen Teil der Störungen nennt \textsc{Gauss} den ersten Teil und tabuliert ihn\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Werke VI, S. 237, vergl. auch Werke VII, 1906, S. 396\,f.}\endgroup\ in Tafel I (Länge) und Tafel III (Radiusvektor). Die Störungsglieder, die die erste Potenz der Exzentrizitäten enthalten, sind von der Form
\[
a_i\genfrac{}{}{0pt}{}{\sin}{\cos}(iD-\Ceres-c_i),
\]
\noindent wo \(a_i\) und \(c_i\) numerisch gegebene Konstanten sind, \(D=\Ceres-\Jupiter\) ist und \(i\) eine
\clearpage\SourceLeaf{621}\HistoricalHead{222}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent ganze positive oder negative Zahl oder Null bedeutet. Die Summe aller dieser Glieder mit verschiedenem \(i\) lässt sich auf die Form bringen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. Werke VI, S. 236.}\endgroup
\[
A\sin\,(\varphi-\Ceres),
\]
\noindent wo \(A\) und \(\varphi\) nur von \(D\) abhängen und für dieses Argument tabuliert werden können. Hierbei gebraucht \textsc{Gauss} einen besonderen Kunstgriff; man kann nämlich allgemein statt \(\varphi\) auch eine Grösse \(B+nD\) einführen, wo dann \(B\) gleichfalls als Funktion von \(D\) tabuliert werden kann und die obige Summe die Form
\[
A\sin\,(B+nD-\Ceres)
\]
\noindent annimmt. Der Vorteil der Einführung von \(B\) liegt darin, dass man \(n\) so wählen kann, dass \(B\) sich möglichst langsam mit der Zeit, also mit \(D\), ändert, wodurch die Entnahme aus der Tafel wesentlich erleichtert wird. \textsc{Gauss} wählt für Ceres \(n=2\), offenbar weil das Hauptstörungsglied das Argument \(2D-\Ceres-c_2\) hat.

Auffallend ist, dass \textsc{Gauss} auch die kleinsten Störungsglieder berücksichtigt und nur beiläufig\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Ebenda, S. 235.}\endgroup{} von der Fortlassung der kleineren, »die einzeln unter \(2''\) betragen«, spricht, und dass er die Tafelwerte bis auf Zehntel Sekunden angibt, obwohl er doch bereits die von den zweiten Potenzen der Exzentrizitäten abhängenden Glieder nicht berücksichtigt hat.

Auch hier zeigt sich, wie bei vielen anderen Gelegenheiten, \textsc{Gauss}' Neigung, die Rechnung mit weit mehr Stellen auszuführen, als der Genauigkeit der zugrundeliegenden Zahlen entspricht

\bigskip\Needspace{6\baselineskip}
\begin{center}3.\ \textls[120]{\textsc{Gauss}' zweite Methode zur Berechnung der Störungen}\\ \textls[120]{der Ceres.}\quad (\textit{Theoria interpolationis.})\end{center}

Da \textsc{Gauss} von den Ergebnissen seiner ersten Methode nicht befriedigt war, schlug er einen neuen Weg zur Entwicklung der Störungsfunktion und der davon abhängenden Grössen ein.

Ganz neue Gesichtspunkte boten sich ihm hier durch seine Untersuchungen über Interpolationstheorie, wie sie in seiner nachgelassenen Handschrift \textit{Theoria}
\clearpage\SourceLeaf{622}\HistoricalHead{223}{R}{THEORETISCHE ASTRONOMIE. CERESSTÖRUNGEN, ZWEITE METHODE.}
\noindent\textit{interpolationis methodo nova tractata} niedergelegt sind\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke III, S. 265.}\endgroup. Es scheint, dass dies Manuskript zum Teil unter der Einwirkung des Gedankens der Anwendung auf die Berechnung der Störungen entstanden ist; insbesondere kommen die Untersuchungen der art. 10\,f. in Betracht.

Es tritt hier an die Stelle der analytischen Entwicklung einer periodischen Funktion in eine Reihe, bei der die Herstellung der allgemeinen Ausdrücke für die Koeffizienten allzu verwickelt wird, die interpolatorische, rein numerische Entwicklung\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Diese Methode hat bekanntlich auch \textsc{Hansen} angewandt. Vergl. den Briefwechsel zwischen \textsc{Gauss} und diesem, Werke VII, 1906, S. 433---437.}\endgroup. Der numerische Wert der zu entwickelnden Funktion wird für eine Reihe von Werten des Argumentes berechnet, die auf den ganzen Umkreis von \(2\pi\), also auf die Periode, regelmässig verteilt sind, und daraus ergeben sich durch eine einfache Rechnung die numerischen Werte der Koeffizienten. Je mehr dieser Koeffizienten man berechnen will, für desto mehr Werte des Argumentes ist die Berechnung der Funktion auszuführen, in desto mehr Teile ist also der Umkreis zu teilen.

Ein ähnliches Verfahren wird bekanntlich heutzutage vielfach zur Entwicklung von beobachteten Grössen benutzt, so in der Astronomie zur Entwicklung der Ausdrücke für die Teilungsfehler oder der durch die mechanische Konstruktion entstehenden Fehler eines geteilten Kreises und in der Meteorologie unter der Bezeichnung harmonische Analyse zur Darstellung irgend welcher als periodisch vorausgesetzter Erscheinungen durch eine trigonometrische Reihe, sowie zu vielen anderen Zwecken. Zur besseren Übersicht mögen die Grundlagen des Verfahrens, wie es bei \textsc{Gauss} auftritt, hier auseinandergesetzt werden:

Es sei \(S\) eine periodische Funktion von \(x\) mit der Periode \(2\pi\), die sich durch die Reihe
\par\smallskip\noindent\hspace*{2em}76)\hfill\(S=\sum\alpha_m\cos mx+\sum\beta_m\sin mx\)\hfill\null\par\smallskip
\noindent darstellen lässt, und es seien die Zahlenwerte von \(S\) für eine Reihe gleichmässig auf die Periode verteilter Werte von \(x\), nämlich \(x=0,\ \omega,\ 2\omega\ldots(r-1)\,\omega\) bekannt. Diese Zahlenwerte seien \(S_0\), \(S_1\), \(S_2\ldots S_{r-1}\); aus ihnen können die \(\alpha_m\) und \(\beta_m\) berechnet werden. Setzt man nämlich\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Vergl. art. 20 der \textit{Theoria interpolationis}; Werke III, S. 295.}\endgroup
\clearpage\SourceLeaf{623}\HistoricalHead{224}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\[
\text{77)}\qquad\quad
\begin{array}{l@{\qquad}l}
\alpha_0=\frac{1}{r}\sum\limits_0^{r-1}S_i & \\[1.5ex]
\alpha_1=\frac{2}{r}\sum\limits_0^{r-1}S_i\cos i\omega & \beta_1=\frac{2}{r}\sum\limits_0^{r-1}S_i\sin i\omega\\[1.5ex]
\alpha_2=\frac{2}{r}\sum\limits_0^{r-1}S_i\cos 2i\omega & \beta_2=\frac{2}{r}\sum\limits_0^{r-1}S_i\sin 2i\omega\\[1ex]
\multicolumn{2}{l}{.\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .}\\[1ex]
\alpha_m=\frac{2}{r}\sum\limits_0^{r-1}S_i\cos mi\omega & \beta_m=\frac{2}{r}\sum\limits_0^{r-1}S_i\sin mi\omega\\[1ex]
\multicolumn{2}{l}{.\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .}
\end{array}
\]
\noindent so ist folgendes zu bemerken, wofür \textsc{Gauss} die Beweise erbringt:

Bricht die Reihe 76) mit einem bestimmten Gliede \(m=\mu\) ab, so ist die Anzahl der zu bestimmenden Koeffizienten gleich \(2\mu+1\); ist die Anzahl \(r\) der gegebenen Werte von \(S\), ebenfalls gleich \(2\mu+1\), so sind die Koeffizienten nicht nur eindeutig bestimmt, sondern die Darstellung von \(S\) durch 76---77) ist auch streng richtig; ist \(r=2\mu\), also eine gerade Zahl, so sind durch die obigen Formeln alle Koeffizienten \(\alpha\) und \(\beta\), mit Ausnahme der letzten, \(\alpha_\mu\) und \(\beta_\mu\), streng bestimmt; die beiden letzteren bleiben unbestimmt. Es besteht aber eine Beziehung zwischen ihnen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Ist die Einteilung des Kreisumfanges so gewählt, dass die gegebenen Werte von \(S\) die Werte für \(x=0\) und \(x=\pi\) enthalten, so ist \(\alpha_\mu\) bestimmt, \(\beta_\mu\) unbestimmt. Liegen die gegebenen Werte symmetrisch zu \(x=0\) und \(x=\pi\), ohne diese selbst zu enthalten, so ist \(\alpha_\mu\) unbestimmt, \(\beta_\mu\) bestimmt. Der erstere Fall tritt gewöhnlich bei der numerischen Anwendung ein.}\endgroup.

Ist jedoch die Anzahl der Koeffizienten grösser als die Anzahl der gegebenen Werte \(S_i\), ist die Reihe also im besonderen eine unendliche, so werden zwar, wenn \(r=2\mu+1\) ist, die Koeffizienten bis \(\alpha_\mu\), \(\beta_\mu\), und wenn \(r=2\mu\) ist, bis \(\alpha_{\mu-1}\), \(\beta_{\mu-1}\) eindeutig bestimmt; die Darstellung der Funktion \(S\) ist aber nur eine genäherte und zwar werden die Koeffizienten \(\alpha\), \(\beta\) mit einer Annäherung gefunden, die durch die Vernachlässigung der auf \(\alpha_\mu\), \(\beta_\mu\) bezw. \(\alpha_{\mu-1}\), \(\beta_{\mu-1}\) folgenden Koeffizienten gegeben ist.

Hieraus ergibt sich für die praktische Anwendung folgender Schluss: Schreiten die Koeffizienten \(\alpha\), \(\beta\) nach Potenzen einer Grösse \(\varepsilon\) fort, ist also etwa \(\alpha_i=a_i\varepsilon^i\), \(\beta_i=b_i\varepsilon^i\) und ist die Reihe unendlich, so gilt die Darstellung 76) genähert bis auf Grössen der Ordnung \(\varepsilon^\mu\) einschliesslich, wenn \(r=2\mu+1\), und ausschliesslich, wenn \(r=2\mu\). Die Formeln 77) sind Werke VII, 1906,
\clearpage\SourceLeaf{624}\HistoricalHead{225}{R}{THEORETISCHE ASTRONOMIE. CERESSTÖRUNGEN. THEORIA INTERPOLATIONIS.}\HistoricalFoot{XI2 Abh.\ 3.}{29}
\noindent S. 496f. für die Werte \(\mu=48,\ 24,\ 12\) für die praktische Rechnung in vereinfachte Form gebracht, und durch aus dem Nachlass abgedruckte Beispiele erläutert worden.

\textsc{Gauss} benutzt diese Methode auch, um die Richtigkeit seiner Konvergenzuntersuchung der Entwicklung der Mittelpunktsgleichung zu prüfen\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Werke X, 1, S. 424 (vergl. auch ebenda S. 432---433 und die \textit{Erläuterungen} S. 442).}\endgroup.

Bei den Störungsrechnungen handelt es sich um die Entwicklung einer Funktion nach zwei Veränderlichen, den mittleren Längen des störenden und des gestörten Körpers; auf diesen Fall kommt \textsc{Gauss} in der \textit{Theoria interpolationis} nicht zu sprechen und es finden sich darüber auch nirgends Aufzeichnungen im Nachlass, ausser den Zahlenrechnungen für die Störungen der Ceres und der Pallas. Es bietet indes keine Schwierigkeiten, das Verfahren auch hierfür zu entwickeln:

Es sei \(S\) eine periodische Funktion mit der Periode \(2\pi\) von zwei Variabeln \(x\) und \(y\), die sich in der Form:
\begin{flalign*}
\text{78)} && S=\sum\sum\alpha_{m.n}\cos(mx+ny)+\sum\sum\beta_{m.n}\sin(mx+ny) &&
\end{flalign*}
\noindent darstellen lässt.

Ferner seien die Zahlenwerte von \(S\) bekannt für alle Wertepaare \(x, y\), die man erhält, wenn die Periode für \(x\) in \(r\) Teile und die für \(y\) in \(s\) Teile geteilt wird; das Intervall der Teilung für \(x\) sei \(\omega=\frac{2\pi}{r}\), das für \(y\) sei \(\omega'=\frac{2\pi}{s}\) und die zahlenmässig bekannten Werte von \(S\), deren Anzahl \(rs\) ist, seien
\[
\begin{array}{l@{\quad}l|l@{\quad}l}
S_{0.0} & \text{für } x=0,\ \ y=0 & S_{1.0} & \text{für } x=\omega,\ \ y=0\\
S_{0.1} & \text{für } x=0,\ \ y=\omega' & S_{1.1} & \text{für } x=\omega,\ \ y=\omega'\\
S_{0.2} & \text{für } x=\ \ 0,y=2\,\omega' & S_{1.2} & \text{für } x=\omega,\ \ y=2\,\omega'\\
\multicolumn{2}{l|}{.\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .} & \multicolumn{2}{l}{.\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .}\\
S_{0.s-1} & \text{für } x=0,\ \ y=(s-1)\,\omega' & S_{1.s-1} & \text{für } x=\omega,\ \ y=(s-1)\,\omega'
\end{array}
\]
\centerline{usw.}

\noindent Ferner seien
\[
S_0,\ S_1\ldots S_{r-1}\ \text{die Werte von } S \text{ für } x=0,\ \omega,\ 2\,\omega\ldots(r-1)\,\omega;
\]
\noindent dann sind diese Werte periodische Funktionen von \(y\) und man kann die Ent-
\clearpage\SourceLeaf{625}\HistoricalHead{226}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent wicklungen ansetzen:
\[
\begin{array}{@{}l@{\qquad\qquad}l@{\;}l@{}l@{}}
 & S_0 & =p_{0.0} & {}+p_{0.1}\cos y+p_{0.2}\cos 2y+\cdots\\
 & & & {}+q_{0.1}\sin y+q_{0.2}\sin 2y+\cdots\\
 & S_1 & =p_{1.0} & {}+p_{1.1}\cos y+p_{1.2}\cos 2y+\cdots\\
\text{79)} & & & {}+q_{1.1}\sin y+q_{1.2}\sin 2y+\cdots\\[1ex]
 & \multicolumn{3}{l}{.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.}\\[1ex]
 & S_{r-1} & =p_{r-1.0} & {}+p_{r-1.1}\cos y+p_{r-1.2}\cos 2y+\cdots\\
 & & & {}+q_{r-1.1}\sin y+q_{r-1.2}\sin 2y+\cdots
\end{array}
\]
\noindent und nach der im vorhergehenden beschriebenen Interpolationsmethode die Koeffizienten \(p\) und \(q\) in diesen Reihen zahlenmässig berechnen und zwar
\[
\begin{array}{@{}l@{\qquad}l@{}}
p_{0.0},\ p_{0.1}\ldots; & q_{0.1},\ q_{0.2}\ldots\ \text{aus}\ S_{0.0},\ S_{0.1}\ldots S_{0.s-1};\\
p_{1.0},\ p_{1.1}\ldots; & q_{1.1},\ q_{1.2}\ldots\ \text{aus}\ S_{1.0},\ S_{1.1}\ldots S_{1.s-1}\ \text{usw.}
\end{array}
\]
\noindent Setzt man weiter
\[
\begin{array}{@{}l@{\qquad\qquad}l@{\;}l@{}l@{}}
\raisebox{-0.6\normalbaselineskip}[0pt][0pt]{80)} & S & =p_0 & {}+p_1\cos y+p_2\cos 2y+\cdots\\
 & & & {}+q_1\sin y+q_2\sin 2y+\cdots,
\end{array}
\]
\noindent so sind die Koeffizienten \(p\) und \(q\) in diesem Ausdruck periodische Funktionen von \(x\) und zwar sind \(p_{0.0},\ p_{1.0}\ldots p_{r-1.0}\) die Zahlenwerte von \(p_0\) für \(x=0\), \(\omega\), \(\ldots\ (r-1)\,\omega\); \(p_{1.0},\ p_{1.1},\ \ldots\ p_{r-1.1}\) die Zahlenwerte von \(p_1\) für dieselben \(x\)-Werte usw.\ \ Es lassen sich daher in den Reihen
\[
\begin{array}{@{}l@{\qquad\qquad}l@{\;}l@{}l@{}}
 & p_0 & =\gamma_{0.0} & {}+\gamma_{0.1}\cos x+\gamma_{0.2}\cos 2x+\cdots\\
 & & & {}+\delta_{0.1}\sin x+\delta_{0.2}\sin 2x+\cdots\\
\text{81)} & p_1 & =\gamma_{1.0} & {}+\gamma_{1.1}\cos x+\gamma_{1.2}\cos 2x+\cdots\\
 & & & {}+\delta_{1.1}\sin x+\delta_{1.2}\sin 2x+\cdots\\[1ex]
 & \multicolumn{3}{l}{.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.}
\end{array}
\]
\noindent die Koeffizienten \(\gamma\) und \(\delta\) wieder zahlenmässig berechnen.

Es bleibt jetzt nur noch übrig, die gefundenen Reihen 81) für \(p_0\), \(p_1\ldots\) in 80) einzusetzen und die Produkte der Cosinus und Sinus auszumultiplizieren, damit man die Entwicklung in der Form 78) erhält.

Bei der Besprechung der Pallasstörungen werden wir noch weitere Kunstgriffe kennen lernen, die \textsc{Gauss} bei diesen seinen Entwicklungen benutzt hat.

Da die Entwicklung der in der Störungsfunktion auftretenden Funktionen in trigonometrische Reihen nach den Vielfachen der mittleren Längen oder
\clearpage\SourceLeaf{626}\HistoricalHead{227}{R}{THEORETISCHE ASTRONOMIE. CERESSTÖRUNGEN, ZWEITE METHODE.}\HistoricalFoot{}{29*}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent Anomalien gleichzeitig nach Potenzen der Exzentrizitäten (und Neigungen) fortschreitet, ohne aber eine eigentliche Potenzreihe zu sein, so bedeutet die Einteilung der Periode in eine bestimmte Anzahl von Teilen auch die Vernachlässigung einer bestimmten Potenz der Exzentrizitäten.

Nach einer Äusserung von \textsc{Gauss} in einem Brief an \textsc{Olbers} vom 25. März 1805 plante er die Entwicklung bis zu den 11. Potenzen der Exzentrizitäten, beschränkte sich dann aber nach einem weiteren Briefe vom 10. Mai desselben Jahres auf die 5. Potenzen.

Er begann seine Rechnungen mit den Breitenstörungen der Ceres; diese sind Werke VII, 1906, S. 401f. abgedruckt. Die hier angewandte Methode zeigt aber bei weitem noch nicht die Vollkommenheit, wie die bei den Störungen der Pallas angewandte. Ein Grund hierfür mag darin liegen, dass \textsc{Gauss} zunächst Koordinatenstörungen rechnete, bei denen die Störungen nicht, wie bei den Elementenstörungen, durch einfache Quadraturen gefunden werden.

Die Gleichung für die Breitenstörungen ist dieselbe wie oben, nämlich:
\[
\text{82)}\qquad\theta=\frac{\mu a}{\sqrt{1-e^2}}\left\{\cos V\int r\left(\frac{dR}{dz}\right)\sin V.\,n\,dt-\sin V\int r\left(\frac{dR}{dz}\right)\cos V.\,n\,dt\right\}\text{\footnotemark}.
\]
\footnotetext{Vergl. auch Werke VII, 1906, S. 402.}

Hier lässt sich die rechte Seite nicht direkt nach der \textit{Theoria interpolationis} entwickeln, sondern es müssen erst die Grössen unter den Integralzeichen entwickelt, dann die Integrationen ausgeführt und dann die Multiplikationen mit den ebenfalls zu entwickelnden Grössen \(\cos V\) und \(\sin V\) ausgeführt werden.

Die Grössen unter den Integralzeichen werden durch trigonometrische Reihen dargestellt, die nach zwei Argumenten, den mittleren Längen des störenden und des gestörten Körpers, fortschreiten.

Um das etwas verwickelte von \textsc{Gauss} hier angewandte Verfahren klar zu machen, wollen wir das Glied unter dem ersten Integralzeichen, nämlich
\[
\mathrm{X}=r\left(\frac{dR}{dz}\right)\sin V
\]
\noindent betrachten. Es ist, wie oben Gleichung 53)\footnotemark[1],
\[
\left(\frac{dR}{dz}\right)=z'\left(\frac{1}{r'^3}-\frac{1}{\mathfrak{R}^3}\right)
\]
\endgroup
\clearpage\SourceLeaf{627}\HistoricalHead{228}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent und\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{$J$ Neigung beider Bahnen gegeneinander,\\ $v'$ wahre Länge Jupiters,\\ $\Node$ Knotenlänge,\\ $\varepsilon'$ \SourceUncertain{Mittelpunktsgleichung}{Mittelpunktagleichung} Jupiters.}\endgroup
\[
z'=r'\sin J\sin\,(v'-\Node)=r'\sin J\sin\,(\Jupiter+\varepsilon'-\Node).
\]
\noindent Hiermit wird:

\noindent\hspace*{2.5em}83)\hfill$\begin{aligned}
X\ &=X_1X_2\\
X_1&=rr'\sin J.\sin V.\sin\,(\Jupiter+\varepsilon'-\Node)\\
X_2&=\Bigl(\tfrac{1}{r'^3}-\tfrac{1}{\mathfrak{R}^3}\Bigr).
\end{aligned}$\hfill\hbox{}\par

Die Grösse $\sin J$ wird als konstant angesehen, da die vom Quadrat der störenden Masse abhängenden Glieder nicht berücksichtigt werden; die Grössen $r$ und $\sin V$ können nach Vielfachen der mittleren Anomalie $M$ entwickelt werden in der Form

\noindent\hspace*{2.5em}84)\hfill$\Sigma a_\varkappa\genfrac{}{}{0pt}{}{\cos}{\sin}nM,$\hfill\hbox{}\par

\noindent wo die $a_\varkappa$ von der Form

\noindent\hspace*{2.5em}85)\hfill$a_\varkappa=e^\varkappa\Sigma b_ie^i$\hfill\hbox{}\par

\noindent sind. Die Reihe nach den Vielfachen von $M$ schreitet also nach Potenzen der Exzentrizität $e$ fort, aber in der Weise, dass $a_\varkappa$ nicht gleich dem Produkt aus $e^\varkappa$ in einen konstanten Faktor, sondern selbst gleich einer Potenzreihe nach $e$ ist, die mit dem Gliede in $e^\varkappa$ beginnt. Da die analytische Entwicklung einerseits zu ziemlich unübersichtlichen Ausdrücken führt (man kann sie am besten durch Anwendung der \textsc{Bessel}schen Funktionen ausführen), andererseits bei nicht allzu grossem $e$ die Glieder hinreichend stark abnehmen, so empfiehlt sich hier die interpolatorische Methode. Das gleiche gilt von der Entwicklung der Grösse $r'$ und von der der Grösse $\sin\,(\Jupiter+\varepsilon'-\Node)$, die nach Vielfachen der mittleren Anomalie Jupiters $M'$ und gleichzeitig nach Potenzen von dessen Exzentrizität $e'$ fortschreiten.

\textsc{Gauss} entwickelt daher grundsätzlich $X_1$ nach der interpolatorischen Methode und teilt den Umkreis in 10 Teile, wobei er die Rechnung also für die Werte $M$ und $M'$ gleich \(18^0\), \(54^0\), \(90^0\), .\ .\ .\ \(342^0\) ausführt. Hierdurch vereinfacht sie sich. Die Formeln 77) bedürfen dazu einer Umformung, die
\clearpage\SourceLeaf{628}\HistoricalHead{229}{R}{THEORETISCHE ASTRONOMIE. CERESSTÖRUNGEN, ZWEITE METHODE.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent Werke VII, 1906, S. 404 angegeben ist. Die Einteilung des Umkreises in 10 Teile entspricht nach obigem der Vernachlässigung der 5. Potenzen der Exzentrizitäten.

Anders liegt die Sache bei der Grösse \(\frac{1}{\mathfrak{R}^3}\); es ist
\[
\mathfrak{R}=(r^2+r'^2-2\,rr'\cos w)^{\frac{1}{2}}.
\]
\noindent Setzt man der Kürze halber\footnote{\(\SourceUncertain{\alpha}{a}\) Mittelpunktsgleichung der Ceres minus Reduktion auf die Jupiterbahn,\\ \(b\) heliozentrische Breite der Ceres.} \(x=\Jupiter-\Ceres+\varepsilon'-\SourceUncertain{\alpha}{a}\), so ist \(\cos w=\cos b\cos x\) und man kann setzen\footnote{Werke VII, 1906, S. 404.}
\begin{flalign*}
\text{86)}&&\mathfrak{R}^2=\frac{rr'\cos b}{\beta}\,(1+\beta^2-2\,\beta\cos x),&&
\end{flalign*}
\noindent wo
\begin{flalign*}
\text{87)}&&\beta=\frac{\sqrt{r^2+r'^2+2rr'\cos b}-\sqrt{r^2+r'^2-2\,rr'\cos b}}{\sqrt{r^2+r'^2+2rr'\cos b}+\sqrt{r^2+r'^2-2\,rr'\cos b}}.&&
\end{flalign*}
\noindent\textsc{Gauss} entwickelt
\begin{flalign*}
\text{88)}&&\frac{2}{\mathfrak{R}^3}=\frac{1}{2}\,Q+Q'\cos x+Q''\cos 2\,x+\cdots&&
\end{flalign*}
\noindent und erhält hiermit
\begin{flalign*}
\text{89)}&&-2\,X_2=\frac{2}{\mathfrak{R}^3}-\frac{2}{r'^3}=\frac{1}{2}\,Q^{(0)}+Q'\cos x+\cdots,&&
\end{flalign*}
\noindent wo \(Q^{(0)}=Q-\frac{4}{r'^3}\), und wo die \(Q\) ausser von dem Faktor \(\frac{rr'\cos b}{\beta}\) nur noch von \(\beta\) abhängen. Da \(\cos b\) nahe gleich Eins ist, so ist \(\beta\) nahe gleich \(\frac{r}{r'}\), da wir \(r'>r\) voraussetzen. Ist nun das Verhältnis \(\frac{r}{r'}\) nicht erheblich von Eins verschieden, so nehmen die Glieder der Reihe weniger stark ab; denn sie schreiten im wesentlichen nach Potenzen von \(\beta\) fort. Es ist wünschenswert bei der Entwicklung ziemlich weit zu gehen. Hierin wird der Grund zu suchen sein, warum \textsc{Gauss} den Faktor \(X_2\) analytisch entwickelt. Wahrscheinlich hat er schon hier die im Briefe an \textsc{Bessel}\footnote{Werke X, 1, S. 238; vergl. hier unten S. 231.} beschriebene Methode zur Berechnung der \(Q\), wenigstens teilweise, benutzt.

Die Ausführung der ganzen etwas unübersichtlichen Rechnung gestaltet sich etwa so:

Ist zunächst die Entwicklung 89) von \(X_2\) nach der analytischen Methode für jede Wertekombination \(r\), \(r'\), \(\cos b\), also für jedes Wertepaar \(\boldsymbol{M}\), \(\boldsymbol{M}'\), das
\clearpage\endgroup
\clearpage\SourceLeaf{629}\HistoricalHead{230}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent für die interpolatorische Methode gebraucht wird, durchgeführt, so sind damit die Zahlenwerte der \(Q\) für jedes dieser Wertepaare, 100 an der Zahl, bekannt\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Vergl. die Werte von log \(Q''\) in der Tabelle Werke VII, 1906, S. 405.}\endgroup. Bei der ersten Methode der Ceresstörungen (oben Gleichung 55 u.\ f.) war diese Entwicklung nur einmal für die konstanten Grössen \(a\) und \(a'\) auszuführen. \textsc{Gauss} hat hier die \(Q\) bis zum Gliede \(Q^{(10)}\) berechnet, also dabei noch die 10.\ Potenz von \(\frac{r}{r'}\) berücksichtigt; denn es ist \(r'^{3}\,Q^{(n)}\) von der Grössenordnung \(\left(\frac{r}{r'}\right)^{n}\).

Setzt man die Reihe 89) für \(X_{2}\) in den Ausdruck 83) für \(X\) ein, so erhält man z.\ B. für den mit \(Q''\) multiplizierten Teil von \(X\)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Vergl. auch Werke VII, 1906, S. 403, Gleichung 2).}\endgroup:
\begin{multline*}
90)\qquad\mathrm{pars}\,X=\frac{rr'}{4}\sin J\sin V.\,Q''\{\sin(D-\Ceres+\varepsilon'-2a+\Node)\\
-\sin(3D+\Ceres+3\varepsilon'-2a-\Node)\}.
\end{multline*}

Die Zahlenwerte dieser Glieder werden wieder für jedes Wertepaar \(M\), \(M'\) berechnet und damit durch die Interpolation nach den Formeln 77)---81) die Entwicklung dieses Teils von \(X\) gefunden.

Die Einzelheiten der \textsc{Gauss}schen Rechnungsart, die hier nur in grossen Umrissen geschildert ist, sind Werke VII, 1906, S. 403---406 an dem zweiten Gliede des vorstehenden Ausdrucks 90) als Beispiel auseinandergesetzt.

Ist die Grösse \(X\) nach Vielfachen von \(M\) und \(M'\) entwickelt, so ist nach 82) die Integration durch Anbringung der Divisoren auszuführen und sodann mit der gleichfalls auf interpolatorischem Wege gewonnenen Entwicklung von \(\cos V\) und dem konstanten Faktor \(\frac{\mu a}{\sqrt{1-e^{2}}}\) zu multiplizieren.

Wie bereits erwähnt, hat \textsc{Gauss} nach der eben besprochenen Methode nur die Breitenstörungen gerechnet, die er in einem Briefe an \textsc{Olbers} vom 2.\ Juli 1805 mitteilt\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Ebenda, S. 408---409.}\endgroup. Diese Störungen enthalten im ganzen 27, nach Zusammenziehen der Glieder gleicher Periode, 16 Glieder.

Die Rechnung wird vereinfacht durch verschiedene auftretende Symmetrien, insbesondere auch durch die der beiden Glieder in Gleichung 82), von denen wir oben nur das erste betrachtet haben. Sie ist aber dennoch äusserst umständlich. Die Berechnung der Breitenstörungen dehnt sich trotz der raum-
\clearpage\SourceLeaf{630}\HistoricalHead{231}{R}{THEORETISCHE ASTRONOMIE. CERESSTÖRUNGEN, ZWEITE METHODE.}
\noindent sparenden Schreibweise von \SourceUncertain{\textsc{Gauss}}{\textsc{Gaüss}}, bei der durchschnittlich 2000---3000 Ziffern auf einer Quartseite des \textit{Handbuchs} Bc stehen, über 11 Seiten aus.

Aus seinen Untersuchungen über Ceres schliesst \textsc{Gauss} im genannten Briefe vom 2. Juli 1805, dass »die sämtlichen bei der Pallas merklichen Gleichungen der Länge, Breite und des Radiusvektor leicht auf 500 steigen können« und »dass man vielleicht mehrere Tage nötig hat, um einen einzigen Ort zu berechnen« und fährt fort: »Durch ähnliche, aber freilich viel zahlreichere Tafeln, wie meine älteren\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. oben S. 221. --- \textsc{Brdl}.}\endgroup{} für die Ceresstörungen, wird indes die Arbeit sehr erleichtert werden können, aber die Berechnung solcher Tafeln wird auch Monate kosten, nachdem die Formeln entwickelt sind«.

\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-630b}{}\HistoricalHead{231}{R}{THEORETISCHE ASTRONOMIE. CERESSTÖRUNGEN, ZWEITE METHODE.}
\begin{center}\textbf{VI.\quad Tafeln zur Entwicklung von} \((a^2+a'^2-2\,aa'\cos x)^{-\frac{1}{2}}\).\end{center}

\textsc{Gauss} hatte wohl zunächst die Absicht, nach der im vorigen geschilderten Methode oder nach einer ganz ähnlichen die Störungen der Ceres zu vollenden und auch die der anderen Planeten (der Pallas und der im März 1805 entdeckten Juno) zu berechnen. Die Berechnung der Breitenstörungen der Ceres hatte gute Ergebnisse geliefert, war aber recht umfangreich. \textsc{Gauss} suchte daher die Arbeit durch Entwerfen von Tafeln abzukürzen und es lag am nächsten, solche Tafeln für die Entwicklung des Ausdruckes 88), also für die Koeffizienten \(Q\) herzustellen.

\textsc{Bessel} hatte ihm seine Hilfe bei der Ausführung von Zahlenrechnungen angeboten und auch schon bei einer anderen Gelegenheit gewährt.

Nach den obigen Gleichungen 83) und 86) galt es, den Ausdruck
\[
(1+\beta^2-2\,\beta\cos x)^{-\frac{3}{2}}
\]
\noindent für verschiedene Werte von \(\beta\) zu entwickeln. Waren dann die Koeffizienten \(Q\) für eine Reihe von solchen Werten tabuliert, so konnten diese Tafeln auch für andere Planeten angewandt werden. In dem Briefe an \textsc{Bessel} vom 3. September 1805\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke X, 1, S. 237.}\endgroup{} bittet \textsc{Gauss} diesen, ihn bei der Berechnung der Tafel zu unterstützen und setzt ihm die Berechnungsweise eingehend auseinander.

Die Vorschriften, die er \textsc{Bessel} gibt, beziehen sich allerdings auf die
\clearpage\SourceLeaf{631}\HistoricalHead{232}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Entwicklung von
\[
(1+\beta^2-2\beta\cos x)^{-\frac{1}{2}}
\]
\noindent bezw.
\[
(a^2+a'^2-2\,aa'\cos x)^{-\frac{1}{2}}=\tfrac{1}{2}\,A^{(0)}+A'\cos x+A''\cos 2\,x+\cdots.
\]
\noindent Es ist wohl anzunehmen, dass \textsc{Gauss} diesen Ausdruck gewählt hat, weil er ihn auch sonst brauchte und die Entwicklung, die zu den Exponenten \(-\frac{3}{2}\), \(-\frac{5}{2}\) usw. gehört, sich leicht aus der zu \(-\frac{1}{2}\) gehörenden herstellen lässt.

Die Entwicklungsmethode, die \textsc{Gauss} im Briefe an \textsc{Bessel} schildert, ist bei weitem vollkommner als die bei der ersten Berechnung der Ceresstörungen (S. 215\,f.) angewandte. Es ist wohl anzunehmen, dass \textsc{Gauss} gerade im Anschluss an diese Untersuchungen begonnen hat, sich mit der Theorie der allgemeinen hypergeometrischen Reihe \(F(\SourceUncertain{\alpha}{a},\beta,\gamma,x)\) zu beschäftigen; die ältesten uns erhaltenen Aufzeichnungen zu dieser Theorie stammen nämlich aus den ersten Monaten des Jahres 1806, sie sind Werke X, 1, S. 326 abgedruckt\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Vergl. die Bemerkungen von \textsc{Schlesinger}, a.\,a.\,O., S. 331.}\endgroup. Man findet in diesen Aufzeichnungen den Kettenbruch, der den Quotienten zweier hypergeometrischen Reihen darstellt\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Siehe a.\,a.\,O., S. 329, Verwandlung.}\endgroup, und der den in dem Briefe an \textsc{Bessel} gegebenen Kettenbruch für den Quotienten zweier aufeinanderfolgender \(Q\) als besonderen Fall enthält. Den hierauf gegründeten Beweis für die \textsc{Bessel} mitgeteilten Entwicklungen gibt \textsc{Gauss} in einer im Jahre 1809 verfassten Aufzeichnung \textit{Einiges über die unendliche Reihe} usw.\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Werke X, 1, S. 338. --- Siehe insbesondere a.\,a.\,O., S. 345---349 und die zugehörigen Bemerkungen von \textsc{Schlesinger}, S. 354.}\endgroup. Im Nachlass und in Veröffentlichungen finden sich noch viele Stellen, auch aus späterer Zeit, die von der Entwicklung des obigen Ausdrucks handeln; so in den \textit{Disquisitiones circa seriem infinitam} etc. (1812)\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{Werke III, S. 128, ferner Werke VIII, S. 84; vergl. auch den Aufsatz von \textsc{Schlesinger} über \textit{Gauss' Arbeiten zur Funktionentheorie}, Materialien Heft III, S. 84, 90---91.}\endgroup. Die fertig gerechnete Tafel befindet sich im Nachlass; sie gibt die Grössen \(\pi^{(i)}=\left(\frac{a}{a'}\right)^{i}\sqrt{a'^2-a^2}\,A^{(i)}\) mit dem Argument \(\theta=\mathrm{arc\,tang}\,\frac{a}{a'}\) und geht bis \(\pi^{(10)}\). Sie scheint aber niemals zur Anwendung gelangt zu sein, da \textsc{Gauss}, als er nach langer Unterbrechung die Störungen der Pallas im Jahre 1810 vornahm, das rein interpolatorische Verfahren anwandte.
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{632}\HistoricalHead{233}{R}{THEORETISCHE ASTRONOMIE. PALLASSTÖRUNGEN, VORBEREITUNGEN.}\HistoricalFoot{XI2 Abh.\ 3.}{30}
\begin{center}\textbf{VII. Störungen der Pallas und Vorbereitungen dazu.}\end{center}
\begin{center}1. \textit{\textls[120]{Disquisitio de elementis ellipticis Palladis.}}\end{center}
Diese Abhandlung ist im wesentlichen als eine Vorarbeit zu den Störungsrechnungen anzusehen.

Die zur Anwendung kommenden Methoden sind bereits oben S. 188\,f. besprochen; nach ihnen bestimmt \textsc{Gauss} zunächst rein elliptische Elemente der Pallas aus den drei folgenden Gruppen von Oppositionen: 1803, 04, 05, 07; 1804, 05, 07, 08; 1805, 07, 08, 09.

Es zeigt sich einerseits aus der Vergleichung mit den Beobachtungen, dass für den Zeitraum von vier Oppositionen rein elliptische Elemente die Bahn hinreichend genau darstellen, um den Planeten für die nächste Folgezeit so vorauszuberechnen, dass ein Wiederauffinden mit dem Fernrohr keine Schwierigkeit macht; andererseits aber weichen die drei Elementensysteme doch so von einander ab, dass die Berücksichtigung der Störungen als eine Forderung der Wissenschaft bezeichnet werden muss\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textit{Disqu.} art. 9---10.}\endgroup.

Es handelte sich nun um die Frage, welches Elementensystem der Störungsrechnung zugrunde gelegt werden sollte, und \textsc{Gauss} wählt dasjenige\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textit{Disqu.} art. 11\,f.}\endgroup, das sich allen beobachteten Oppositionen am besten anschliesst. Von der Bestimmung eines solchen handeln bereits die art. 172---189 der \textit{Theoria motus}, in denen \textsc{Gauss} die Methode der kleinsten Quadrate ausführlich begründet.

Die hier benutzten Gleichungen zur Bestimmung der Verbesserungen der Elemente erhalten, wenigstens mit bezug auf die Längen, eine besondere Form, weil es sich um Oppositionen handelt, also die heliozentrische Länge statt der geozentrischen gebraucht wird; sie sind oben S. 193 abgedruckt.

Am Schluss der \textit{Disquisitiones} gibt \textsc{Gauss} an, wie das gefundene Elementensystem die sechs Normalorte darstellt; es zeigen sich in der Länge Differenzen bis zu \(3\tfrac{1}{2}\) Minute und in der Breite bis fast \(1\tfrac{1}{2}\) Minute.

\bigskip
\begin{center}2. \textls[120]{Spezielle Störungen der Pallas.}\end{center}
Die Rechnung der speziellen Störungen betrachtet \textsc{Gauss} als Vorbereitung zur Berechnung der allgemeinen Störungen; die von ihm angewandte Methode
\clearpage\SourceLeaf{633}\HistoricalHead{234}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\makeatletter\GaussNewcommand{\@makefntext}[1]{\noindent\hspace*{2.4em}\@thefnmark)\ #1}\makeatother\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote}}
\noindent ist heute wenigstens in ihren Grundzügen jedem theoretischen Astronomen geläufig.

\textsc{Gauss} berechnet die Störungen der Elemente: Neigung, Knotenlänge, mittlere tägliche Bewegung, Exzentrizitätswinkel, Perihellänge und mittlere Länge in der Epoche; die Differentialgleichungen\footnote{Werke VII, 1906, S. 474.}) unterscheiden sich nicht wesentlich von den in der nachgelassenen Abhandlung \textit{Exposition d'une nouvelle méthode de calculer les perturbations planétaires}\footnote{Ebenda, S. 457.}) gegebenen.

Die von ihm gebrauchten Formeln für die mechanische Quadratur leitet \textsc{Gauss} ebenfalls in der genannten \textit{Exposition}\footnote{Ebenda, S. 462.}) ab. Weitere Nachlassnotizen darüber sind nicht vorhanden und auch die numerischen Rechnungen sind nur ganz lückenhaft erhalten. Die mechanische Quadratur hängt bekanntlich mit der Interpolationsrechnung zusammen. Über die erstere hat \textsc{Gauss} eine Abhandlung \textit{Methodus nova integralium valores} usw. 1814 veröffentlicht\footnote{Werke III, S. 163.}), die aber in keiner näheren Beziehung zu seinen Störungsrechnungen steht; seine Arbeiten über die letztere sind erst aus der von \textsc{Schering} aus dem Nachlass abgedruckten\footnote{Ebenda, S. 265.}) Abhandlung \textit{Theoria interpolationis methodo nova tractata} bekannt geworden; in dieser geht \textsc{Gauss} nicht auf mechanische Quadratur ein, sondern entwickelt nur die Grundlage für seine Rechnung der allgemeinen Störungen. Dagegen hat \textsc{Encke} nach Vorlesungen von \textsc{Gauss} im Berliner astronomischen Jahrbuch für 1830 in einem Aufsatz \textit{Über Interpolation}\footnote{\textsc{Encke} leitet den Aufsatz mit der Bemerkung ein: »Der folgende Aufsatz ist aus den Vorlesungen entlehnt, die ich im Jahre 1812 bei dem Herrn Hofrat GAUSS zu hören das Glück hatte. In dem ganzen Gange der Entwicklung bin ich, so viel die Erinnerung gestattete, dem Vortrage meines geehrten Herrn Lehrers gefolgt, da er die grösste Gründlichkeit mit der grössten Einfachheit und Eleganz verbindet.« --- Vergl. auch Werke XII, S. 29.}) einiges gegeben, das in anderer Form in der \textit{Theoria interpolationis} zu finden ist, und in einem zweiten Aufsatz \textit{Über mechanische Quadratur} im Jahrbuch für 1837 die Methode auseinandergesetzt, die ihm \textsc{Gauss} bei Übertragung der Berechnung der speziellen Störungen der Pallas im Jahre 1812 mitgeteilt habe\footnote{\textsc{Encke} bemerkt am Anfange dieses Aufsatzes: »Bei meinem Aufenthalt in Göttingen im Jahre 1812}). Hiernach scheint es, dass \textsc{Encke} die Fortsetzung der \textsc{Gaussschen}
\clearpage\SourceLeaf{634}\HistoricalHead{235}{R}{THEORETISCHE ASTRONOMIE. SPEZIELLE PALLASSTÖRUNGEN.}\HistoricalFoot{}{30*}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent übertrug mir Herr Hofrat \textsc{Gauss} die Berechnung der speziellen Störungen der Pallas, und leitete mir zu diesem Behufe seine Methoden und Formeln ab, deren er seit längerer Zeit sich bedient hatte. Er hatte damals die Absicht, selbst etwas über diesen Gegenstand bekannt zu machen und behielt sich diese Erläuterung vor. Jetzt, wo leider die Aussicht auf ein eigenes Werk von \textsc{Gauss}, wegen seiner vielfachen andern wichtigen Untersuchungen, so gut wie verschwunden scheint, hat er es mir gestattet, das, was ich aus seinen Vorträgen für die nachherige häufige Anwendung auf Kometen und kleine Planeten benutzt habe, hier zu publizieren; wobei ich nur noch hinzuzufügen mir erlaube, dass der Weg zum Beweise der Formeln nicht genau der ist, welchen \textsc{Gauss} bei mir genommen, weil es mir nicht ratsam schien, allzuviele verwandte Betrachtungen einzumischen. Diese Bemerkung soll, wie sich von selbst versteht, nur bevorworten, dass, wenn vielleicht in der Beweisführung Einiges nicht bestimmt genug erscheinen möchte, der Fehler ganz allein mir Schuld gegeben werden muss.« — Vergl. auch Werke XII, S. 31.}\endgroup
\noindent Rechnung der speziellen Störungen von 1811 übernommen hatte; denn die Werke VII, 1906, abgedruckten, bis 1811 reichenden Störungsrechnungen sind im Jahre 1810 von \textsc{Gauss} selbst ausgeführt. Von der \textsc{Encke}schen Berechnung ist anscheinend nichts erhalten.

Die erste Rechnung der speziellen Störungen der Pallas beruhte während des ganzen sich von Juni 1803 bis September 1811 erstreckenden Zeitraums auf einem konstanten Elementensystem, nämlich dem in der \textit{Disquisitio de elementis Palladis} abgeleiteten; daher sind dabei nur die Störungen von der ersten Ordnung berücksichtigt; die Verbesserungen der Elemente sind nach der oben S. 192f. besprochenen Methode ermittelt.

Um noch schärfer zu rechnen und die Störungen zweiter Ordnung zu berücksichtigen, wiederholt \textsc{Gauss} die Rechnung mit veränderlichen Elementen, indem er »den ganzen Zeitraum 1803—1811 in acht Perioden« teilt\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. den Brief an \textsc{Olbers} vom 13. Dezember 1810 und Werke VII, 1906, S. 464.}\endgroup{} und jeder besondere aus der ersten Rechnung abgeleitete Elemente zugrunde legt\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke VII, 1906, S. 483.}\endgroup. Weiteres siehe oben S. 205.

\bigskip
\begin{center}3.\quad\textls[120]{Erste Rechnung der allgemeinen Störungen der Pallas.}\end{center}

Hier berechnet \textsc{Gauss}, wie bei den speziellen Störungen, die Störungen der Elemente. Die Differentialgleichungen\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Ebenda, S. 490.}\endgroup{} zeigen einige nicht sehr wesentliche Unterschiede gegen die früher bei Ermittlung der speziellen Störungen gebrauchten; doch führt \textsc{Gauss} anstelle des Exzentrizitätswinkels den Logarithmus des Parameters und anstelle der mittleren täglichen Bewegung ihren
\clearpage\SourceLeaf{635}\HistoricalHead{236}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent hyperbolischen Logarithmus bezw. den gemeinen Logarithmus der halben grossen Achse ein.

Die Ausdrücke für die Ableitungen der Elemente, die, nachdem sie durch trigonometrische Reihen dargestellt sind, direkt integriert werden können, sind periodische Funktionen der beiden Argumente \(M\) und \(M'\), d.\,i. der mittleren Anomalien von Pallas und Jupiter, wenn man ein konstantes elliptisches Elementensystem zugrunde legt, also die Störungen zweiter Ordnung vernachlässigt; im strengen Sinne treten noch die Apsiden- und Knotenbewegungen als Argumente hinzu.

\textsc{Gauss} beschränkt sich durchweg auf die Ermittlung der Störungen erster Ordnung; dagegen bemüht er sich, möglichst hohe Potenzen der Exzentrizitäten und des Verhältnisses der mittleren Entfernungen zu berücksichtigen. Er wandte daher die oben S. 225\,f. besprochene rein interpolatorische Methode an. Vielleicht hat er auch die in den artt. 25---28 der \textit{Theoria interpolationis} entwickelte Methode benutzt, bei der die Periode in eine Anzahl primärer Teile, und diese wieder weiter sekundär eingeteilt werden, wodurch das Schema der Rechnung vereinfacht wird.

Da jedoch im Nachlass nur die numerischen Rechnungen für Pallas ohne jedes erklärende Wort vorhanden sind, so wurden Werke VII, 1906, Seite 491---500 alle Formeln hergestellt, die \textsc{Gauss} nach Ausweis seiner numerischen Rechnungen benutzt hat.

Über die Anordnung der \textsc{Gauss}schen Rechnung und über seine Kunstgriffe ist folgendes zu sagen:

Die Ausdrücke der Ableitungen der Elemente sind zwar periodische Funktionen der beiden Argumente \(M\) und \(M'\) und können nach den Formeln auf S. 225---226 entwickelt werden; ihre gesamte Entwicklung nach diesen Argumenten setzt sich aber aus drei Einzelentwicklungen zusammen: die Koordinaten der Pallas sind periodische Funktionen von \(M\) und die des Jupiter ebensolche von \(M'\), die gegenseitige Entfernung beider Planeten aber ist eine periodische Funktion von \(M'-M\). Die Glieder in den Entwicklungen der Pallaskoordinaten nehmen ab wie die Potenzen der Pallasexzentrizität und die der Jupiterkoordinaten wie die der Jupiterexzentrizität; da die erstere gross und die letztere klein ist, so folgt zunächst, dass man bei der letzteren nicht so weit in der Entwicklung zu gehen braucht, wie bei der ersteren, also für
\clearpage\SourceLeaf{636}\HistoricalHead{237}{R}{THEORETISCHE ASTRONOMIE. ALLGEMEINE PALLASSTÖRUNGEN.}
\noindent das Argument \(M\) den Umkreis in eine grössere Anzahl von Abschnitten teilen wird, als für \(M'\); die Entwicklung nach diesem letztern Argument tritt überhaupt in den Hintergrund.

Die Entwicklung des gegenseitigen Abstandes beider Planeten nach Vielfachen von \(M'-M\) enthält ebenfalls die Potenzen beider Exzentrizitäten, aber ausserdem nehmen ihre Glieder nach Potenzen der Grösse \(\alpha\) ab, wo \(\alpha=\frac{a}{a'}\) das \textls[120]{Verhältnis} der beiden halben grossen Achsen ist, und diese letztere Entwicklung ist also ebenfalls viel weiter fortzusetzen, als die nach \(M'\). Mit ihr hat sich \textsc{Gauss} schon bei seinen früheren Untersuchungen im Anschluss an seine Arbeiten über das arithmetrisch-geometrische \textls[120]{Mittel} besonders beschäftigt, wie oben besprochen worden ist. Er hat sie bei den Ceresstörungen im wesentlichen noch nach der analytischen Methode ausgeführt. Es sind also die Entwicklungen nach \(M\) und \(M'-M\) die wichtigen und aus diesem Grund hat er wahrscheinlich diese beiden Argumente gewählt; denn bei dieser Anordnung gehen die grössten Glieder den kleineren voraus. \textsc{Gauss} hat in seiner ersten Rechnung der allgemeinen Störungen der Pallas den Umkreis für \(M\) in 12 und für \(M'-M\) in 48 Teile geteilt, wodurch also im grossen und ganzen die 5. Potenzen der Exzentrizität und die 23. Potenzen von \(\alpha\) berücksichtigt werden. Zur Übersicht über die Einzelheiten der Rechnung, im besonderen über das Zusammenziehen der Cosinus- und Sinusglieder in ein einziges Glied wird ein Hinweis auf Werke VII genügen; die Ergebnisse für die Störungen findet man ebenfalls dort, ebenso wie die \textls[120]{Vergleichung} mit den Oppositionen und die \textls[120]{Verbesserung} der Elemente; die letztere allerdings unvollständig, da sich im Nachlass nur weniges darüber vorfand.

\bigskip\bigskip
\begin{center}4.\quad\textls[120]{Zweite Rechnung der allgemeinen Störungen der Pallas.}\end{center}

Die zweite Rechnung der allgemeinen Störungen ist noch umfangreicher als die erste, da \textsc{Gauss} hier für \(M\) den Umkreis in 24 Teile teilt, also noch die 11. Potenzen von \(e\) berücksichtigt. Die Differentialgleichungen für die Elemente sind nicht wesentlich geändert. Die schliesslichen Störungsausdrücke unterscheiden sich in der Form von denen der ersten Rechnung dadurch, dass \textsc{Gauss} hier überall in den Argumenten die mittleren Längen statt der mittleren Anomalien eingeführt und die Konstanten in den Argumenten so gewählt hat,
\clearpage\SourceLeaf{637}\HistoricalHead{238}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent dass alle Glieder positives Vorzeichen erhalten. Die Unterschiede der numerischen Ergebnisse in beiden Rechnungen sind klein und es wird hier ein Hinweis auf Werke VII und auf S. 207—208 oben genügen.

\bigskip\Needspace{4\baselineskip}
\noindent 5. \textls[120]{Die grössten Gleichungen in den Störungen der Pallas. Libration.}

Ist \(E\) irgend eines der oskulierenden Bahnelemente des gestörten Planeten, so finden sich nach der Entwicklung der Störungsfunktion und der von ihr abhängenden Grössen bekanntlich Gleichungen der Form:

\par\noindent\hspace*{2em}\makebox[0pt][l]{91)}\hfill\(\displaystyle \frac{dE}{dt}=\sum\limits_{m}\sum\limits_{m'}a_{m\,.\,m'}\sin\,(m'L'-mL+A_{m\,.\,m'}),\)\hfill\null\par

\noindent wo bei Vernachlässigung der Störungen höherer Ordnung \(a_{m\,.\,m'}\) und \(A_{m\,.\,m'}\) Konstanten sind und\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\begin{tabular}[t]{@{}r@{\;}c@{\;}l@{}}\(L'\) & \(=\) & Mittlere Länge Jupiters,\\ \(L\) & \(=\) & Mittlere Länge der Pallas,\\ \(n'\) & \(=\) & konstante mittlere tägliche Bewegung Jupiters,\\ \(n\) & \(=\) & oskulierende mittlere tägliche Bewegung der Pallas.\\ \(\varepsilon',\,\varepsilon\) & \(=\) & Werte von \(L'\) und \(L\) für \(t=0\).\end{tabular}}\endgroup

\par\noindent\hspace*{2em}\makebox[0pt][l]{92)}\hfill\(\displaystyle \begin{aligned}L'&=n't+\varepsilon',\\ L&=\int\limits_{0}^{t}n\,dt+\varepsilon\end{aligned}\)\hfill\null\par

\noindent ist. Durch Integration findet man, wenn man \(n\) als konstant ansieht, was der Vernachlässigung der Störungen von höherer Ordnung entspricht:

\par\noindent\hspace*{2em}\makebox[0pt][l]{93)}\hfill\(\displaystyle \begin{aligned}E&=E_0+\delta E,\\ \delta E&=a_{0.0}\,t-\sum\tfrac{a_{m\cdot m'}}{m'n'-mn}\cos\,(m'L'-mL+A_{m.m'}).\end{aligned}\)\hfill\null\par

\noindent \(E_0\) bedeutet den mittleren Wert des Elementes und \(\delta E\) seine Störungen; \(a_{0.0}\,t\) ist das sekulare Störungsglied. Die Grösse der periodischen Störungsglieder hängt vom Divisor \(m'n'-mn\) ab und zwar hat das grösste auftretende Störungsglied im Falle der Pallas das Argument \(5\,L'-2\,L\); die fünfmalige mittlere Bewegung Jupiters minus der doppelten der Pallas \(=5\,n'-2\,n\) beträgt nur etwa \(42''\).

\textsc{Gauss} bezeichnet die entsprechenden Glieder unter Hinzuziehung der vom doppelten und dreifachen Argument (\(10\,L'-4\,L\) und \(15\,L'-6\,L\)) abhängenden
\clearpage\SourceLeaf{638}\HistoricalHead{239}{R}{THEORETISCHE ASTRONOMIE. PALLASSTÖRUNGEN. LIBRATION.}
\noindent in der Länge als die \textls[120]{grosse Gleichung}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VII, 1906, S. 559.}\endgroup. Obwohl er bei Ermittlung der Störungen selbst nur die erste Potenz der störenden Masse berücksichtigt, berechnet er zur Bestimmung der Störungsbeträge für die einzelnen Epochen die mittlere Länge der Pallas mit Einschluss dieser grossen Gleichung, nimmt also hier auf die höheren Potenzen der Störungen Rücksicht; auch zur Berechnung der mittleren Länge Jupiters benutzt er die dortige grosse Gleichung nach den Tafeln von \textsc{Bouvard}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Ebenda, S. 559---560.}\endgroup.

Besonderes Aufsehen erregte aber die \textsc{Gauss}sche Mitteilung seiner Entdeckung, dass die mittleren Bewegungen von Jupiter und Pallas im rationalen Verhältnis 7 : 18 ständen, »was sich durch die Einwirkung Jupiters immer \textls[120]{genau} wieder herstellt, wie die Rotationszeit unseres Mondes«. So schreibt er an \textsc{Bessel}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Ebenda, S. 421. --- Vergl. auch den Brief an \textsc{Olbers} vom 20. März 1812, Werke XII, S. 236.}\endgroup{} am 5. Mai 1812, als er gerade seine zweite Rechnung der allgemeinen Störungen begonnen hatte\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Vergl. oben S. 206.}\endgroup.

Aufzeichnungen darüber, wie \textsc{Gauss} die Entdeckung ursprünglich gemacht, sind nicht vorhanden; wohl aber haben sich im Nachlass nach langem Suchen zwei kleine Zettel gefunden, die aus der Zeit der Vollendung der zweiten Rechnung der allgemeinen Störungen stammen und auf denen einige numerische Rechnungen über das Librationsglied stehen, die Werke VII, S. 558---559 mit den nötigen Ergänzungen abgedruckt sind. Im Artikel [24] der \textit{Exposition}\begingroup\GaussNewcommand{\thefootnote}{5)}\footnote{Werke VII, S. 468.}\endgroup, der ebenfalls später entstanden ist, spricht \textsc{Gauss} von dem Fall des rationalen Verhältnisses der mittleren Bewegungen; er sagt, dass in diesem Fall in \(\int n\,dt\) (also in der mittleren Länge) ein dem Quadrat der Zeit proportionales Glied entsteht, das aber periodische Form erhält, wenn man die höheren Potenzen der störenden Masse berücksichtigt und er fügt hinzu, dass dieser Fall bei Pallas wirklich eintritt. Der Inhalt der erwähnten Zettel und die Einzelausführung der zweiten Rechnung der allgemeinen Störungen geben hierfür die Erklärung. Es ist darüber folgendes zu bemerken:

\textsc{Gauss} kannte, als er jene Briefe an \textsc{Bessel} und \textsc{Olbers} schrieb, noch nicht die Zahlenwerte der Konstanten des Librationsgliedes, auf die sich die Rechnung
\clearpage\SourceLeaf{639}\HistoricalHead{240}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent auf den Zetteln stützt; er fand diese vielmehr erst aus der erweiterten Entwicklung der Störungsfunktion bei der zweiten Rechnung im Hochsommer 1812\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Zwischen dem 20. Juli und 10. August, vergl. Werke VII, 1906, S. 608.}\endgroup. Man muss daher vermut\textsuperscript{e}n, dass er zunächst nur die Integrationsdivisoren \(m'n'-mn\) zahlenmässig untersucht hat.

Bezeichnen \(n_0\) und \(\varepsilon_0\) Mittelwerte von \(n\) und \(\varepsilon\), so ist
\[
L=n_0t+\varepsilon_0+\int\delta n\,dt+\delta\varepsilon.
\]
\indent Das Integral \(\int\delta n\,dt\) enthält kein der Zeit proportionales Glied; um aber den sekularen Teil von \(\delta\varepsilon\) nach den Ergebnissen der ersten Störungsrechnung festzustellen, hat man\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke VII, 1906, S. 526, 519, 521.}\endgroup
\[
\begin{array}{@{}l@{}r@{}}
\text{sekularer Teil von }\delta\varepsilon-(1-\cos i)\,\delta\Node-(1-\cos\varphi)\{\delta\tilde{\omega}-(1-\cos i)\,\delta\Node\} & {}=-0\overset{\prime\prime}{,}04183\\
\qquad\text{»}\qquad\quad\text{»}\qquad\text{»}\quad\ \delta\Node & {}=-0{,}09645\\
\qquad\text{»}\qquad\quad\text{»}\qquad\text{»}\quad\ \delta\tilde{\omega}-(1-\cos i)\,\delta\Node & {}=-0{,}01310
\end{array}
\]
\noindent und hieraus ergibt sich
\[
\text{sekularer Teil von }\delta\varepsilon=-0\overset{\prime\prime}{,}0593.
\]
\noindent Da \(n_0=769\overset{\prime\prime}{,}2443\)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Ebenda, S. 527.}\endgroup{} gefunden war, so wird der sekulare Teil von \(L\) gleich \((769\overset{\prime\prime}{,}2443-0\overset{\prime\prime}{,}0593)\,t\), also die augenblickliche mittlere Bewegung gleich \(769\overset{\prime\prime}{,}1850\); die tropische mittlere Bewegung Jupiters hatte \textsc{Gauss}\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Ebenda, S. 508.}\endgroup{} nach \textsc{Laplace} zu \(299\overset{\prime\prime}{,}2650\) angenommen und mit dem ebenfalls von \textsc{Gauss} gebrauchten Werte der täglichen Präzession von \(0\overset{\prime\prime}{,}13717\) folgt hieraus die siderische mittlere Bewegung Jupiters zu \(299\overset{\prime\prime}{,}1278\). Um die kleinsten Divisoren aufzufinden, kann man das Verhältnis der mittleren Bewegungen \(\frac{n'}{n}=\frac{299\overset{\prime\prime}{,}1278}{769\overset{\prime\prime}{,}1850}\) in einen Kettenbruch verwandeln und erhält diesen gleich
\[
\cfrac[l]{1}{2+\cfrac[l]{1}{1+\cfrac[l]{1}{1+\cfrac[l]{1}{3+\cfrac[l]{1}{7913+\cdots}}}}}
\]
\noindent Die Näherungswerte sind
\[
\tfrac{1}{2};\ \tfrac{1}{3};\ \tfrac{2}{5};\ \tfrac{7}{18}\ \text{usw.}
\]
\clearpage\SourceLeaf{640}\HistoricalHead{241}{R}{THEORETISCHE ASTRONOMIE. PALLASSTÖRUNGEN. LIBRATION.}\HistoricalFoot{XI\,2 Abh.\ 3.}{31}
Hier tritt ausser dem Näherungsbruch \(\frac{2}{5}\), der die sogenannte grosse Gleichung veranlasst, ganz besonders der nächste im Betrage von \(\frac{7}{18}\) hervor; dieser stellt den Bruch fast genau dar, da das darauf folgende Glied des Kettenbruchs ungewöhnlich gross ist; es ist in der Tat:
\begin{align*}
\frac{18}{7}\text{-mal Bewegung des Jupiter} &= 769\overset{\prime\prime}{,}1857\\
\text{Bewegung der Pallas} &= 769\overset{\prime\prime}{,}1850.
\end{align*}
Der Divisor \(18n'-7n\) ergab sich also verschwindend klein, und die analytische Untersuchung dieses Falles dürfte \textsc{Gauss} in ähnlicher Weise gemacht haben, wie \textsc{Laplace} bei Betrachtung der Libration der Jupitermonde.

Nach Werke VII, 1906, S. 542 ist mit den dortigen Bezeichnungen
\[
\frac{dn}{dt}=3n^2aeT\sin(v-\pi)+\frac{3n^2b^2}{r^2}V.
\]
\noindent Die Entwicklung des Ausdruckes rechter Hand in der Form 91) möge das kritische Glied
\par\noindent\hspace*{2em}94)\hfill\(\displaystyle n^2a\sin(m'L'-mL+A_{m.m'})\)\hfill\hphantom{94)}\hspace*{2em}\par
\noindent enthalten, wo in unserem Falle \(m'=18\), \(m=7\). \ Setzt man
\par\noindent\hspace*{2em}95)\hfill\(\displaystyle u=m'L'-mL+A_{m.m'}\)\hfill\hphantom{95)}\hspace*{2em}\par
\noindent und bedenkt, dass
\[
\frac{dL}{dt}=n+\frac{d\varepsilon}{dt},\qquad\frac{dL'}{dt}=n',
\]
\noindent so wird
\par\noindent\hspace*{2em}96)\hfill\(\displaystyle \frac{du}{dt}=m'n'-mn-m\frac{d\varepsilon}{dt}\)\hfill\hphantom{96)}\hspace*{2em}\par
\noindent und
\par\noindent\hspace*{2em}96)\hfill\(\displaystyle \frac{d^2u}{dt^2}=-mn^2a\sin u+P,\)\hfill\hphantom{96)}\hspace*{2em}\par
\noindent wo \(P\) nur weniger wichtige periodische Glieder enthält. \ Vernachlässigt man \(P\), und nimmt man den Faktor \(n^2\) als konstant an, so kann die letztere Gleichung genau wie die Pendelgleichung diskutiert werden und zwar bei Annahme einer anziehenden oder abstossenden Schwerkraft, je nachdem \(a\) positiv oder negativ ist; man erhält
\par\noindent\hspace*{2em}98)\hfill\(\displaystyle \left(\frac{du}{n\,dt}\right)^2=C+2ma\cos u.\)\hfill\hphantom{98)}\hspace*{2em}\par
Die einzelnen Fälle der Bewegung von \(u\) mögen hier aufgeführt werden,
\clearpage\SourceLeaf{641}\HistoricalHead{242}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent da eine wirklich vollständige Darstellung in der Literatur kaum aufzufinden sein dürfte. Ist
\[
1.\ \ C<-2m|a|,
\]
\noindent so findet keine reelle Bewegung statt. Ist
\[
2.\quad -2m|a|<C<0,
\]
\noindent so schwankt \(u\) periodisch mit der Amplitude \(\pm\,\mathrm{arc\,cos}\,\frac{C}{2m|a|}\) und zwar um die stabile Ruhelage \(u=0\) oder \(\pi\), je nachdem \(a\) positiv oder negativ ist; die Amplitude ist absolut genommen kleiner als \(\frac{\pi}{2}\). Ist
\[
3.\quad 0<C<2m|a|,
\]
\noindent so schwankt \(u\) in gleicher Weise mit der Amplitude
\[
\pm\,\mathrm{arc\,cos}\Big(-\frac{C}{2m|a|}\Big),
\]
\noindent die absolut genommen grösser als \(\frac{\pi}{2}\) ist. Ist endlich
\[
4.\quad C>2m|a|,
\]
\noindent so kann \(\frac{du}{dt}\) niemals verschwinden; es tritt der Fall des ganz herumschwingenden Pendels ein, und zwar in der einen oder anderen Richtung, je nach dem Vorzeichen des Anfangswertes von \(\frac{du}{dt}\).

Daneben gelten die Spezialfälle:
\[
\mathrm{a.}\quad C=-2m|a|;
\]
\noindent stabile Ruhelage bei \(u=0\) oder \(\pi\), je nachdem \(a\) positiv oder negativ.
\[
\mathrm{b.}\quad C=0;
\]
\noindent periodische Schwankung von \(u\) mit der Amplitude \(\pm\frac{\pi}{2}\).
\[
\mathrm{c.}\quad C=2m|a|;
\]
\noindent in diesem Falle ist
\[
\begin{array}{@{}l@{\qquad\qquad}l@{\;}l}
\text{bei positivem } a\text{:} & \mathrm{tg}\Big(45^0+\dfrac{u}{4}\Big) & =e^{\pm\sqrt{ma}\,.\,n(t-t_0)},\\[2ex]
\text{bei negativem } a\text{:} & \mathrm{tg}\,\dfrac{u}{4} & =e^{\pm\sqrt{m|a|}\,.\,n(t-t_0)}.
\end{array}
\]
\noindent Die Bewegung ist hier doppelt asymptotisch; \(u\) nähert sich der labilen Ruhelage (\(u=\pi\), wenn \(a\) positiv, \(u=0\), wenn \(a\) negativ) für \(t=\pm\infty\), also ohne
\clearpage\SourceLeaf{642}\HistoricalHead{243}{R}{THEORETISCHE ASTRONOMIE. PALLASSTÖRUNGEN. LIBRATION.}\HistoricalFoot{}{31*}
\noindent sie in endlicher Zeit zu erreichen. Doch tritt hier für \(\lim e^{\pm t_0}=0\) der noch engere Spezialfall ein, dass \(u\) dauernd in der labilen Ruhelage bleibt.

Da sehr genähert
\[
\frac{du}{dt}=m'n'-mn,
\]
\noindent so kann aus der obigen Kettenbruchentwicklung geschlossen werden, dass \(\frac{du}{dt}\) hier in der Tat verschwindet, \(u\) periodisch ist, und das rationale Verhältnis \(\frac{n'}{n}=\frac{m}{m'}\) sich immer wieder herstellt.

In den Fällen 2. und 3. schwankt \(m'\frac{n'}{n}-m\) zwischen den Grenzen \(\pm\sqrt{C+2m|\alpha|}\); im Falle 4. dagegen entweder zwischen \(+\sqrt{C\pm2m|\alpha|}\) oder zwischen \(-\sqrt{C\pm2m|\alpha|}\). Da \(\alpha\) äusserst klein ist, so sind auch die Änderungen von \(n\) sehr klein.

Die Diskussion der Gleichung 98) stützt sich auf verschiedene Vernachlässigungen und ist daher nicht streng. Der Veränderlichkeit von \(n^2\) ist, immer unter Beiseitelassung von \(P\), unschwer Rechnung zu tragen. Man hat dann die Gleichungen
\[
\frac{du}{dt}=m'n'-mn,\qquad\frac{dn}{dt}=n^2\alpha\sin u,
\]
\noindent zu diskutieren. Setzt man
\[
n=\frac{n_0}{1-v}\quad\text{und}\quad mn_0=m'n',
\]
\noindent so wird
\[
\frac{du}{dt}=-m'n'\frac{v}{1-v},\qquad\frac{dv}{dt}=n_0\alpha\sin u.
\]
\noindent Diese Gleichungen haben die kanonische Form:
\[
\text{99)}\hspace{4em}\begin{aligned}\frac{du}{dt}&=\phantom{-}\frac{\partial H}{\partial v}\\[2pt]\frac{dv}{dt}&=-\frac{\partial H}{\partial u}\end{aligned}\hspace{2em}H=n_0\alpha\cos u+m'n'(v+\log\,(1-v)).
\]
\noindent Ein Integral dieser Gleichungen ist
\[
\text{100)}\hspace{12em}H=c.\hspace{14em}
\]
Die Grösse \(\frac{du}{dt}\) verschwindet nur für \(v=0\), d.\ h. nach 100) für \(n_0\alpha\cos u=c\), oder für
\[
u=\pm\,\mathrm{arc\,cos}\,\frac{c}{n_0\alpha}.
\]
\clearpage\SourceLeaf{643}\HistoricalHead{244}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent Ist \(c>n_0|a|\), so verschwindet \(\frac{du}{dt}\) niemals, entsprechend dem obigen Fall 4. Ist \(|c|<n_0|a|\), so schwankt \(u\) periodisch, wie in den Fällen 2. und 3., vorausgesetzt, dass nicht gleichzeitig \(\frac{dv}{dt}\) verschwindet. \(\frac{du}{dt}\) und \(\frac{dv}{dt}\) können nur dann gleichzeitig verschwinden, wenn \(c=\pm n_0|a|\). Für diesen Sonderwert von \(c\) treten die Sonderfälle a. und c. ein: ist \(u=0\) oder \(\pi\), so bleibt es beständig konstant (Fall a.); ist \(u\) nicht gleich einem dieser Werte, so tritt der doppelt asymptotische Fall unter c. ein.

Diese Untersuchung lässt sich insofern weiter ausdehnen, als sich ohne Schwierigkeit in 97) die Glieder von \(P\) berücksichtigen lassen, deren Argumente Vielfache von \(u\) sind. Man würde dann Gleichungen von der Form 99) erhalten, bei denen
\[
H=n_0\sum\tfrac{a_i}{i}\cos iu+m'n'(v+\log(1-v))=c
\]
\noindent wäre. Die Untersuchung käme dann auf die Feststellung der reellen Wurzeln der Gleichung
\[
n_0\sum\tfrac{a_i}{i}\cos iu-c=0
\]
\noindent heraus. Konvergieren die \(a_i\) stark genug, so wird diese Gleichung nur die Wurzeln \(u=0\) und \(\pi\) haben und die Ergebnisse werden den obigen wesentlich gleich sein. Dass dieser Fall eintritt, ist bei Pallas zu erwarten, wo \(m\) und \(m'\) verhältnismässig grosse Zahlen sind. Anders kann der Fall liegen, wenn diese Zahlen klein sind, die mittleren Bewegungen sich etwa wie \(\frac{m}{m'}=\tfrac{1}{2}\), \(\tfrac{1}{3}\) oder \(\tfrac{2}{3}\) verhalten.

Wollte man noch auf weitere Glieder in \(P\) und darauf Rücksicht nehmen, dass die Grössen \(a_{m.m'}\) und \(A_{m.m'}\) in den Ausdrücken 91) streng genommen nicht konstant sind, so werden die Untersuchungen schwieriger\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Wir verweisen auf \textsc{Charlier}, \textit{Mechanik des Himmels,} Leipzig, II. Band, 1907, 11. Abschnitt, \S~4---6, zweite durchgesehene Auflage 1927.}\endgroup).

Nachdem \textsc{Gauss} durch seine zweite Rechnung der allgemeinen Störungen die Zahlenwerte der Koeffizienten \(a\) und \(A\) gefunden hatte, konnte er die Grenzen, zwischen denen \(n\) schwankt, sowie die Länge der Periode, wenn auch nur sehr unsicher, berechnen. Auf dem ersten der oben erwähnten Zettel stehen ausser der Zahlenrechnung für die Grössen \(18L'-7L\) und \(C\) die Gleichungen:
\clearpage\SourceLeaf{644}\HistoricalHead{245}{R}{THEORETISCHE ASTRONOMIE. PALLASSTÖRUNGEN. LIBRATION.}%
\providecommand{\Pallas}{\text{\GaussSignCode{26B4}}}%
\providecommand{\Jupiter}{\text{\GaussSignCode{2643}}}%
\providecommand{\BarlessRoot}{\left\delimiter"270370}%
\[
\begin{aligned}
\text{»}\frac{d^2\Pallas}{dt^2} &= \quad 0\overset{\prime\prime}{,}02955\sin(18\Jupiter-7\Pallas+198^0\,39'\,8''),\\
\frac{d^2\Pallas}{dt^2} &= \quad 0\overset{\prime\prime}{,}02955\sin u\,[=a\sin u],\\
\frac{d^2u}{dt^2} &= -0\overset{\prime\prime}{,}20685\sin u\,[=-7a\sin u],\\
\left(\frac{du}{dt}\right)^2 &= C+0\overset{\prime\prime}{,}4137\cos u\,[=C+14a\cos u],\\
dt &= \frac{du}{\surd(-0{,}00000159+0{,}00000200\cos u)}\text{«.}
\end{aligned}
\]
Auf dem zweiten Zettel lauten die Notizen (ausser den auf der folgenden Seite erwähnten Zahlenrechnungen):
{\footnotesize \begin{alignat*}{2}
&& \text{»}\frac{d^2\Pallas}{dt^2} &= a\sin(18\Jupiter-7\Pallas+A),\\
\text{101)}\quad && \frac{d^2u}{dt^2} &= -7a\sin u,\qquad \frac{18\,d\Jupiter}{dt}=7+\mu,\\
\text{102)}\quad && \left(\frac{du}{dt}\right)^2 &= C+14a\cos u=(14a+C)\cos^2\psi,\\
\text{103)}\quad && C &= \mu^2-14a\cos U,\\
&& \cos u &= 1-2\sin^2\tfrac{1}{2}u,\\
&& \left(\frac{du}{dt}\right)^2 &= C+14a-28a\sin^2\frac{1}{2}u=(C+14a)\left(1-\frac{28\alpha}{C+14\alpha}\sin^2\frac{1}{2}u\right),\\
&& \BarlessRoot\frac{28\alpha}{C+14\alpha}\right.\cdot\sin\frac{1}{2}u &= \sin\psi,\\
&& \BarlessRoot\frac{7\alpha}{C+14\alpha}\right.\cdot\cos\frac{1}{2}u\,.\,du &= \cos\psi\,.\,d\psi,\\
&& \frac{du}{dt} &= \cos\psi\,.\surd(C+14a),\\
&& \frac{d\psi}{dt} &= \surd7a\,.\BarlessRoot\left(1-\frac{C+14\alpha}{28\alpha}\sin^2\psi\right)\right.,\\
\text{104)}\quad && &\qquad \frac{d\psi}{\BarlessRoot\left(7\alpha-\dfrac{C+14\alpha}{4}\sin^2\psi\right)\right.},\quad \frac{1}{M(\surd7\alpha,\ \surd(7\alpha\cos^2\tfrac{1}{2}U-\tfrac{1}{4}\mu^2))},\\
\text{105)}\quad && \text{Maximum von }\frac{du}{dt} &= \surd(28a\sin^2\tfrac{1}{2}U+\mu^2)\text{.«}
\end{alignat*}}
Die Gleichungen 101) und 102) entsprechen den Gleichungen 97) und 98); \textsc{Gauss} schreibt stets kurz \(dt\) für \(n\,dt\). Nach Gleichung 103) berechnet er \(C\) auf dem ersten Zettel; \(\mu\) und \(U\) bedeuten die aus den Beobachtungen festzustellenden Anfangswerte von \(\frac{du}{n\,dt}-18\frac{n'}{n}-7\) und \(u=18L'-7L+A\).
\clearpage\SourceLeaf{645}\HistoricalHead{246}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
Aus den Werten
\[
\begin{aligned}
n'&=299\overset{\prime\prime}{,}12817,\\
n&=769\overset{\prime\prime}{,}16512,
\end{aligned}
\]
\noindent die \textsc{Gauss} seiner zweiten Rechnung zugrunde legte\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VII, 1906, S. 529.}\endgroup, ergibt sich
\[
\log\mu=6{,}2936-10,
\]
\noindent wo die letzte Stelle schon um einige Einheiten unsicher ist. Der von \textsc{Gauss} angegebene Wert (6,29314) enthält noch eine Stelle mehr und entspräche genau dem Wert \(7n=5384\overset{\prime\prime}{,}15600\) oder \(n=769\overset{\prime\prime}{,}165143\).

Bei der Berechnung von \(U\) hat \textsc{Gauss} anscheinend ein Versehen begangen. Es folgt nämlich nach Werke VII, 1906, S. 557 das kritische Glied
\[
\frac{du}{n^{\SourceUncertain{2}{3}}dt}=+0\overset{\prime\prime}{,}012\cos(18M'-7M)-0\overset{\prime\prime}{,}027\sin(18M'-7M)
\]
\noindent oder, indem man beide Teile zusammenzieht:
\[
\frac{du}{n^2dt}=0\overset{\prime\prime}{,}02955\sin(18M'-7M+156^0\,2'\,14'').
\]
\noindent Der Koeffizient \(a=0\overset{\prime\prime}{,}02955\) stimmt genau mit dem obigen \textsc{Gauss}schen Werte überein. Setzt man aber, ebenfalls mit den Werten Werke VII, 1906, S. 529,
\[
\begin{aligned}
M'&=L'-\pi'=L'-\phantom{1}11^0\,17'\,\phantom{5}5\overset{\prime\prime}{,}4\\
M&=L\phantom{'}-\pi\phantom{'}=L\phantom{'}-121^0\,\phantom{1}8'\,54\overset{\prime\prime}{,}5
\end{aligned}
\qquad18\pi'-7\pi=75^0\,5'\,16'',
\]
\noindent so erhält man
\[
\frac{du}{n^2dt}=0\overset{\prime\prime}{,}02955\sin(18L'-7L+80^0\,56'\,58''),
\]
\noindent übrigens in voller Übereinstimmung mit dem von \textsc{Gauss} berechneten Wert, Werke VII, 1906, S. 557 (Glied in \(\int ndt\)). Es ist also \(A=80^0\,56'\,58''\), während \textsc{Gauss} auf den Zetteln mit dem Wert \(A=198^0\,39'\,8''\) gerechnet hat. Zur Berechnung von \(U\) setzt er \(18L'-7L=125^0\,36'\,49''\), ein Wert, der sehr unsicher ist, aber annähernd mit den für verschiedene Epochen nachgerechneten Werten übereinstimmt. Hiermit findet er\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke VII, 1906, S. 608, steht versehentlich \(\log C=4{,}26300\) statt \(4{,}20126n\).}\endgroup
\[
U=324^0\,15'\,57'',\qquad\log C=4{,}20126n-10,
\]
\noindent während man mit dem richtigen Werte von \(A\) erhält:
\[
U=206^0\,33'\,46'',\qquad\log C=4{,}26300-10.
\]
\clearpage\SourceLeaf{646}\HistoricalHead{247}{R}{THEORETISCHE ASTRONOMIE. PALLASSTÖRUNGEN DURCH MARS.}
\noindent Es ist also jedenfalls \(C<14a\) und die Änderung von \(u\) periodisch. Die Gleichung 104) gibt die Periode der Libration und die Gleichung 105) gibt die Grenzen, zwischen denen \(n\) schwankt. Die Berechnung beider Grössen steht auf dem zweiten Zettel neben den Formeln. Man findet die Periode zu 1894 Pallasumläufen \(=\) 737 Jupiterumläufen, während \textsc{Gauss} nach seinen Zahlen angibt: 1026,17 Pallasumläufe \(=\) 399,07 Jupiterumläufe.

Bei der Berechnung des Ausdruckes 105) ist auf dem Zettel versehentlich \(\frac{1}{4}\mu^2\) statt \(\mu^2\) gesetzt, womit \textsc{Gauss} die Grenzen von \(n\) zu
\[
\frac{18}{7}n'\pm0\overset{\prime\prime}{,}06838
\]
\noindent fand\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. Werke VII, 1906, S. 559 und 608.}\endgroup. Die richtige Rechnung ergibt:
\[
\text{für }n\text{: }\frac{18}{7}n'\pm0\overset{\prime\prime}{,}2153,\qquad\text{für }u\text{: }\pm156^0
\]
\noindent und mit den \textsc{Gauss}schen Zahlen:
\[
\text{für }n\text{: }\frac{18}{7}n'\pm0\overset{\prime\prime}{,}0722,\qquad\text{für }u\text{: }\pm37^0\,35'.
\]

\textsc{Gauss} mag die Rechnung auf den Zetteln nur flüchtig gemacht und darauf weniger Wert gelegt haben, da die Grundlagen recht unsicher sind; daher erklärt es sich wohl auch, dass er seine Zahlen nicht geprüft hat. Die Untersuchung gab ihm nun die Unterlagen für seine in der Handschrift \textit{Exposition d'une nouvelle méthode} etc.\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Ebenda, S. 468.}\endgroup{} aufgestellte Behauptung, dass die bei einem rationalen Verhältnis von \(n\) und \(n'\) auftretenden sekularen Glieder in \(n\) bei Berücksichtigung der höheren Potenzen der störenden Masse die periodische Form annehmen. Für die praktische Rechnung empfiehlt er die Beibehaltung des sekularen Gliedes in \(n\), d. h. die Entwicklung des Librationsgliedes nach Potenzen von \(t\), und verfährt hiernach auch selbst\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Ebenda, S. 557.}\endgroup.

\bigskip
\begin{center}6.\quad\textls[120]{Tafeln für die Jupiterstörungen der Pallas.}\end{center}

Die gesamte Anzahl der Störungsglieder beläuft sich nach S. 208 auf 824 und bei der Berechnung eines einzelnen Pallasortes müssten nach den Ausdrücken Werke VII, 1906, S. 543—556, alle diese Glieder berechnet
\clearpage\SourceLeaf{647}\HistoricalHead{248}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent werden, wobei schon die Bildung der Argumente die Geduld eines Einzelnen leicht übersteigen würde. \textsc{Gauss} entwarf daher die Werke VII, 1906, S. 572 bis 577 abgedruckten Tafeln, die sich mit den zugehörigen Rechnungen vollständig im Nachlass vorfanden. Er teilt die periodischen Glieder nach ihren Argumenten in 13 Gruppen und stellt jede Gruppe als Funktion der Differenz \(L'-L\) der mittleren Längen von Pallas und Jupiter dar. Mit dieser Grösse als Argument können die Zahlen zur Berechnung der Summe einer ganzen solchen Gruppe direkt aus den Tafeln entnommen werden. Die Berechnung der Tafeln, an der sich neben \textsc{Encke} noch \textsc{Westphal} hervorragend beteiligte, wurde in etwas mehr als einem Jahr fertiggestellt.

\bigskip\bigskip
\begin{center}7.\ \textls[120]{Störungen der Pallas durch Mars.}\end{center}

Von den Marsstörungen hat \textsc{Gauss} nur die Störungen der halben grossen Achse, die des ersten Teils \(\delta\!\int n\,dt\) der Epoche und die der Exzentrizität fertig gerechnet und hierbei im wesentlichen wieder dieselbe Methode gebraucht, wie bei den Jupiter- und Saturnstörungen. Die nicht erhebliche Arbeit der Berechnung der übrigen Elemente ist liegen geblieben.

Andererseits finden sich aber Aufzeichnungen im Nachlass, nach denen \textsc{Gauss} versuchte, eine andere neuartige Methode zur Entwicklung der Komponenten der störenden Kräfte anzuwenden, die sich etwa in folgender Weise beschreiben lässt. Es sind die Ausdrücke \(\frac{x'-x}{\rho^3}\), \(\frac{y'-y}{\rho^3}\), \(\frac{z'-z}{\rho^3}\) nach Vielfachen der mittleren Anomalien \(M\) (Pallas) und \(M'\) (Mars) zu entwickeln. Da nicht nur die Exzentrizität der Pallas, sondern auch die des Mars beträchtlich ist, und auch das Verhältnis der beiden halben grossen Axen \(\frac{a'}{a}\) nicht klein ist, so konvergieren die trigonometrischen Reihen nach allen drei Vielfachen von \(M\), \(M'\), \(M-M'\) und nach allen drei Parametern \(\left(e,\ e'\text{ und }\frac{a'}{a}\right)\) ziemlich schwach und man muss hier auf den Vorteil verzichten, die Entwicklung nach \(e'\) an die letzte Stelle zu setzen, wie oben S. 236--237 bei Gelegenheit der Jupiterstörungen auseinandergesetzt worden ist; vielmehr müsste die Entwicklung nach den Vielfachen aller drei Argumente \(M\), \(M'\) und \(M'-M\) mit gleichem Recht behandelt werden und dazu reicht die bei den Jupiterstörungen benutzte rein interpolatorische Methode nicht aus, da sie nur die Berücksichtigung zweier Argumente gestattet.
\clearpage\SourceLeaf{648}\HistoricalHead{249}{R}{THEORETISCHE ASTRONOMIE. PALLASSTÖRUNGEN DURCH MARS.}\HistoricalFoot{XI\,2 Abh.\ 3.}{32}
Um diesem Umstand Rechnung zu tragen, scheint \textsc{Gauss} ein gemischtes, teils interpolatorisches, teils analytisches Entwicklungsverfahren angewandt oder wenigstens versucht zu haben. Er teilt den Umkreis für das Argument \(M\) in 24 Teile und führt daher die Entwicklung nach dem Argument \(M'\) für die Einzelwerte \(M=0,\ 15^0,\ 30^0,\ \ldots\ 345^0\) aus; bei dieser Entwicklung stellt er folgende Betrachtungen an.

Für den Abstand der Pallas vom Mars lässt sich die Formel\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Die ähnliche Formel \(\rho^2=(A-a\cos E')^2+(B-b\sin E')^2+C^2\) benutzt \textsc{Gauss} in der \textit{Determinatio attractionis} etc., Werke III, S. 334.}\endgroup
\[
\rho^2=A+B\cos(E'-C)+D\cos^2E'
\]
\noindent ableiten, wo \(E'\) die exzentrische Anomalie des Mars und \(A\), \(B\), \(C\), \(D\) Funktionen der exzentrischen, wie auch der mittleren Anomalie der Pallas sind, also für jeden \(M\)-Wert bestimmte Zahlenwerte haben; der Ausdruck für \(\rho^2\) lässt sich in Faktoren zerlegen:
\[
\tfrac{\rho^2}{D}=\{\mathrm{M}-\cos(E'-\varphi)\}\{\mathrm{N}-\cos(E'+\varphi)\},
\]
\noindent wo M, N, \(\varphi\) aus \(A\), \(B\), \(C\), \(D\) zu berechnen sind\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Siehe Werke VII, 1906, S. 595.}\endgroup. Hiermit wird:
\[
\frac{x'-x}{\rho^3}=\frac{x'-x}{D^{\frac{3}{2}}[\mathrm{M}-\cos(E'-\varphi)]^{\frac{3}{2}}[\mathrm{N}-\cos(E'+\varphi)]^{\frac{3}{2}}}.
\]
\noindent\textsc{Gauss} betrachtet nun die Wurzeln der Gleichung \(\rho^2=0\), im besonderen
\[
\mathrm{M}-\cos(E'-\varphi)=0.
\]
\noindent Die Wurzeln dieser Gleichung da, da \(\mathrm{M}>1\) ist,
\[
E'=\varphi+k\pi+ix,
\]
\noindent wo \(k\) eine ganze positive oder negative Zahl oder Null bedeutet und wo
\[
e^x=\mathrm{M}\pm\sqrt{\mathrm{M}^2-1}
\]
\noindent ist.

Der entsprechende Wert von \(M'\) ergibt sich aus der \textsc{Kepler}schen Gleichung
\[
M'=E'-e'\sin E'=E'-e'\sin\varphi\cos(E'-\varphi)-e'\cos\varphi\sin(E'-\varphi)
\]
\noindent oder, wenn man
\[
\cos(E'-\varphi)=\mathrm{M}=\tfrac{1}{\sin\zeta},
\]
\noindent und damit
\[
\sin(E'-\varphi)=i\operatorname{ctg}\zeta
\]
\clearpage\SourceLeaf{649}\HistoricalHead{250}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent setzt:
\[
M'=E'-\frac{e'\sin\varphi}{\sin\zeta}\SourceUncertain{-}{+}ie'\cos\varphi\,.\,\mathrm{ctg}\,\zeta.
\]
\noindent Setzt man nun
\[
\varphi'=\varphi-\frac{e'\sin\varphi}{\sin\zeta}
\]
\noindent und der Kürze halber
\[
y=e'\cos\varphi\,.\,\mathrm{ctg}\,\zeta,
\]
\noindent so wird
\[
M'-\varphi'=E'-\varphi-iy,
\]
\noindent also
\begin{align*}
\cos(M'-\varphi')&=\tfrac{1}{2}e^{y}\{\cos(E'-\varphi)+i\sin(E'-\varphi)\}\\
&\quad+\tfrac{1}{2}e^{-y}\{\cos(E'-\varphi)-i\sin(E'-\varphi)\}\\
&=\tfrac{1}{2}e^{y}\,\mathrm{tg}\,\tfrac{1}{2}\zeta+\tfrac{1}{2}e^{-y}\,\mathrm{ctg}\,\tfrac{1}{2}\zeta.
\end{align*}
\noindent Setzt man noch
\[
e^{y}\,\mathrm{tg}\,\tfrac{1}{2}\zeta=\mathrm{tg}\,\tfrac{1}{2}\zeta',
\]
\noindent so wird schliesslich
\[
\cos(M'-\varphi')=\frac{1}{\sin\zeta'}.
\]
\noindent Die beiden Gleichungen
\[
\cos(E'-\varphi)-\mathrm{M}=\cos(E'-\varphi)-\frac{1}{\sin\zeta}=0
\]
\noindent und
\[
\cos(M'-\varphi')-\frac{1}{\sin\zeta'}=0
\]
\noindent werden also durch die gleichen Werte von \(M'\) befriedigt. Daher hat man
\[
\mathrm{M}-\cos(E'-\varphi)=c\left\{\frac{1}{\sin\zeta'}-\cos(M'-\varphi')\right\},
\]
\noindent und, wenn man
\[
\lambda=\left\{\frac{1}{\sin\zeta'}-\cos(M'-\varphi')\right\}^{\frac{3}{2}}
\]
\noindent setzt,
\[
\frac{x'-x}{\rho^{3}}=\frac{x'-x}{c^{\frac{3}{2}}D^{\frac{3}{2}}(\mathrm{N}-\cos(E'+\varphi))^{\frac{3}{2}}}\cdot\frac{1}{\lambda}=\frac{(x'-x)\lambda}{\rho^{3}}\cdot\frac{1}{\lambda}.
\]
Diese Grösse ist also in zwei Faktoren zerlegt und aus dem ersten Faktor \(\frac{(x'-x)\lambda}{\rho^{3}}\) ist die ungünstige Konvergenz verschwunden, die durch die Grösse \((\mathrm{M}-\cos(E'-\varphi))^{-\frac{3}{2}}\) veranlasst wird. Dieser erste Faktor wird sich also nach der interpolatorischen Methode nach Vielfachen von \(M'\) entwickeln lassen, ohne dass man sehr viele Glieder zu berechnen, und ohne dass man den Umkreis in allzuviele Teile zu teilen braucht. Dafür wird zwar der zweite Faktor \(\frac{1}{\lambda}\)
\clearpage\SourceLeaf{650}\HistoricalHead{251}{R}{THEORETISCHE ASTRONOMIE. PALLASSTÖRUNGEN DURCH MARS.}\HistoricalFoot{}{32*}
\noindent mit Berücksichtigung einer grösseren Anzahl Glieder entwickelt werden müssen\SourceUncertain{,}{;} jedoch lässt dieser sich leicht beliebig weit entwickeln, da es sich hier um nichts anderes als um die von \textsc{Gauss} so vielfach betrachtete Entwicklung des Ausdrucks
\[
(\alpha-\beta\cos\psi)^{-\frac{3}{2}}
\]
\noindent handelt.

Man könnte wohl auch den zweiten Faktor \((\mathrm{N}-\cos\,(E'+\varphi))^{-\frac{3}{2}}\) in gleicher Weise heraussetzen; doch hat \textsc{Gauss} dieses zweite Verfahren überhaupt nicht weiter verfolgt, weil die Ersparnis an Rechenarbeit doch nicht sehr gross zu sein scheint. Vermutlich hat er den Faktor \((\mathrm{M}-\cos\,(E'-\varphi))^{-\frac{3}{2}}\) gewählt, weil die Funktion \(\mathrm{M}-\cos\,(E'-\varphi)\) die der reellen Achse am nächsten gelegene Nullstelle in der komplexen \(M'\)-Ebene hat. Die entsprechende Wurzel \(M'\) hat den kleinsten imaginären Teil; ihr reeller Teil ist \(\varphi'\) und man kann annehmen, dass die Entwicklung nach \(M'-\varphi'\) diejenige auf der reellen Achse ist, die am schwächsten konvergiert.

Der \textsc{Gauss}sche Kunstgriff besteht also darin, dass man eine Funktion, deren Entwicklung schwach konvergiert, mit einem Faktor multipliziert, der die Konvergenz verstärkt. Das Produkt entwickelt man sodann nach der interpolatorischen Methode. Die Entwicklung des reziproken Faktors, mit der nachher wieder zu multiplizieren ist, wird zwar schwach konvergieren; man kann den Faktor aber so wählen, dass seine Entwicklung sich leicht weit genug fortsetzen lässt.

Man kann sich das Verfahren an dem analogen Fall einer Potenzreihenentwicklung vergegenwärtigen:

Es sei die Funktion
\[
y=\tfrac{1}{f(x)}
\]
\noindent gegeben, wo \(f(x)\) eine ganze rationale Funktion sein mag und die Gleichung
\[
f(x)=0
\]
\noindent keine reelle Wurzel hat. Ihre Wurzeln seien \(a_1\pm ib_1\), \(a_2\pm ib_2\) usw., so dass
\[
f(x)=((x-a_1)^2+b_1^2)\,((x-a_2)^2+b_2^2)\cdots.
\]
\noindent Es wird verlangt, \(y\) in einem beliebigen Punkte der reellen Achse so in eine Potenzreihe zu entwickeln, dass diese Reihe möglichst leicht hergestellt werden
\clearpage\SourceLeaf{651}\HistoricalHead{252}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent kann. Wenn $b$ die kleinste der Grössen $b_1$, $b_2$, \dots\ ist, so wird die Konvergenz der Entwicklung von $y$, wenigstens im entsprechenden Punkte $a$ und seiner Umgebung, durch die Nullstelle $a+ib$ begrenzt. Nimmt man den Faktor
\[
\lambda=(x-a)^2+b^2
\]
\noindent heraus, so konvergiert die Entwicklung von $\lambda y$ stärker als die von $y$. Es kann also vorteilhaft sein, die Grössen $\lambda y$ und $\frac{1}{\lambda}$, jede für sich, zu entwickeln und durch Multiplikation beider Entwicklungen die von $y$ herzustellen. Man wird nämlich bei der Entwicklung von $\lambda y$ weniger hohe Potenzen von $x$ zu berücksichtigen brauchen, wie bei der von $y$ und bei der von $\frac{1}{\lambda}$. Nun ist aber die Entwicklung von
\[
\frac{1}{\lambda}=\frac{1}{b^2}\sum_0^\infty(-1)^n\Bigl(\frac{x-a}{b}\Bigr)^{2n}
\]
\noindent formell leichter herzustellen, als die von $y$ und $\lambda y$, es wird also durch die Zerlegung ein Vorteil gewonnen.

Solche Erwägungen mögen es gewesen sein, die \textsc{Gauss} hier verfolgt hat. In einer Notiz des \textit{Handbuchs} 19, Be (S.~76—77)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VII, 1906, S.~599—600.}\endgroup, gibt \textsc{Gauss} eine andere Methode zur Aufsuchung des Faktors $\lambda$:

Er bringt die Gleichung $\rho^2=0$ auf die Form:
\[
a+b\cos 2E'-\cos(E'+D)=0
\]
\noindent und bestimmt ihre Wurzeln $E'$ in der Form $E'=x+y$, wo $x$ reell und $y$ rein imaginär sein soll; die Formeln zur Berechnung von $x$ und $\cos y$ gibt er an; letztere Grösse ist reell und grösser als Eins. Der entsprechende Wert von $M'$ sei $\xi_0+i\eta_0$.

Ist $\lambda$ wieder der zur Entwicklung des Ausdrucks $\frac{1}{\rho^2}$ aus diesem herauszunehmende Faktor, so ist also $\frac{1}{\lambda}$ in eine Reihe nach Vielfachen von $M'-\xi_0$ zu entwickeln; man wird also $\lambda$ die Form geben:
\[
\lambda=(C-\cos(M'-\xi_0))^{\frac{3}{2}}.
\]
\noindent Die Konstante $C$ ist so zu bestimmen, dass $\lambda$ gleichzeitig mit $\rho$ verschwindet, also
\[
C=\cos i\eta_0.
\]

Dabei stellt \textsc{Gauss} noch die folgende Betrachtung an:
\clearpage\SourceLeaf{652}\HistoricalHead{253}{R}{THEORETISCHE ASTRONOMIE. SEKULARE STÖRUNGEN.}\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
Sind
\[
u=a\cos(n\boldsymbol{M}'+A)\quad\text{und}\quad u'=a'\cos((n+1)\boldsymbol{M}'+A')
\]
\noindent zwei aufeinanderfolgende Glieder einer konvergenten Reihe, und zwar im besonderen der Entwicklung von \(\frac{1}{\lambda}\), so ist:
\[
\frac{u'}{u}=\frac{a'}{a}\,\frac{e^{i\boldsymbol{M}'-i(A-A')}+e^{-i(2n+1)\boldsymbol{M}'-i(A+A')}}{1+e^{-2in\boldsymbol{M}'-2iA}}.
\]
\noindent Setzt man
\[
\boldsymbol{M}'=\xi+i\eta,
\]
\noindent so ist
\[
\lim_{n\to\infty}\frac{u'}{u}=\lim\frac{a'}{a}\,e^{-\eta}\{\cos(\xi-A+A')+i\sin(\xi-A+A')\}.
\]

Macht man die von \textsc{Gauss} nicht ausdrücklich hervorgehobene Voraussetzung, dass \(\lim\frac{u'}{u}\) einen bestimmten Wert hat, so ist dieser höchstens gleich Eins, da die Reihe als konvergent vorausgesetzt ist. Lässt man \(\boldsymbol{M}'\) in \(\boldsymbol{M}_0'=\xi_0+i\eta_0\) übergehen und konvergiert die Reihe für alle Werte von \(\boldsymbol{M}'\) bis \(\boldsymbol{M}_0\) ausschliesslich, so muss \(\lim\frac{u'}{u}\) im Punkt \(\boldsymbol{M}_0'\) sich beliebig der Eins nähern; es ist daher:
\[
\lim\frac{a'}{a}=e^{\eta_0},\quad\lim(A-A')=\xi_0.
\]

\bigskip
\begin{center}8. \textls[120]{Sekulare Störungen.}\end{center}

Seine Untersuchungen über die sekularen Störungen hat \textsc{Gauss} in der \textit{Determinatio attractionis} etc.\footnote{Werke III, S. 331. Deutsch von H. \textsc{Geppert}, \textsc{Ostwalds} Klassiker der exakten Wissenschaften, Nr. 225.} veröffentlicht; aus gewissen Äusserlichkeiten kann man vermuten, dass diese Untersuchungen etwa um dieselbe Zeit (1814) ausgeführt worden sind, wie die Berechnung der Marsstörungen der Pallas. Im \textit{Handbuch} Be, S. 82, wo sich Vorarbeiten zur \textit{Determinatio} finden, fällt nämlich nicht bloss die Ähnlichkeit der Gleichung für \(\rho^2\) mit der bei der Pallas benutzten auf, sondern dort ist auch ein Zahlenbeispiel von der Pallas entnommen. In der \textit{Anzeige} der \textit{Determinatio attractionis}\footnote{Werke III, S. 360.} vom Jahre 1818 sagt \textsc{Gauss}, dass er »diese Resultate schon vor vielen Jahren gefunden hat«.

Ebendort\footnote{Ebenda, S. 357.} heisst es: »Vermöge eines, vielleicht bis jetzt noch von nie-
\clearpage\endgroup
\clearpage\SourceLeaf{653}\HistoricalHead{254}{L}{MARTIN BRENDEL, ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.}
\noindent mand ausdrücklich ausgesprochenen, aber aus der physischen Astronomie leicht zu beweisenden Lehrsatzes, sind die Sekularveränderungen einer Planetenbahn durch die Störung eines andern Planeten dieselben, der störende Planet mag eine elliptische Bahn nach \textsc{Keplers} Gesetzen wirklich beschreiben, oder seine Masse mag auf den Umfang der Ellipse in dem Masse verteilt angenommen werden, dass auf Stücke der Ellipse, die sonst in gleich grossen Zeiten beschrieben werden, gleich grosse Anteile an der ganzen Masse kommen: vorausgesetzt, dass die Umlaufszeiten des gestörten und des störenden Planeten nicht in rationalem Verhältnis zu einander stehen«\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Vergl. \textsc{Bessels} Rezension, Jenaer Allgemeine Literaturzeitung, 1821, Nr. 58.\ \ F. W. \textsc{Bessel}, \textit{Recensionen}, Leipzig 1878, S. 193.}\endgroup. Man muss hier die Einschränkung machen, dass die \textsc{Gauss}sche Methode nur die ersten Potenzen der störenden Masse berücksichtigt oder dass man nur diese als sekulare Störungen bezeichnet, wie es wohl in der älteren Störungstheorie üblich war. Jedoch wird dadurch z. B. im Falle des Mondes keine genügende Annäherung erreicht; ähnliches tritt ein, wenn die Umlaufszeiten beider Planeten nahezu in einem niedrigzahligen rationalen Verhältnis stehen; in diesem Falle werden die von den dritten Potenzen der störenden Masse abhängenden\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Vergl. M. \textsc{Brendel}, \textit{Theorie der kleinen Planeten}, 2. Teil, S. 49---51 u. sonst (Abhandlungen der K. Gesellsch. der Wissensch. zu Göttingen, Math.-phys. Klasse, Neue Folge, Bd. VI, Nr. 4, Berlin 1909).}\endgroup\ Glieder, die die Sekularbeschleunigung hauptsächlich bedingen, merklich.

\bigskip
\begin{center}9. \textls[120]{Schlussbemerkung.}\end{center}
Mit den Jahren 1816---17 schliessen \textsc{Gauss}' Arbeiten aus dem Gebiete der theoretischen Astronomie gänzlich ab. Seine späteren astronomischen Untersuchungen gehören in das Gebiet der beobachtenden und sphärischen Astronomie, während sich der Schwerpunkt seiner Arbeiten überhaupt auf verwandte Gebiete verschob; in den nächstfolgenden Jahren steht besonders die Geodäsie im Vordergrund seiner Tätigkeit. Näheres über \SourceUncertain{\textsc{Gauss}}{\textsc{Gaüss}}' astronomische Beschäftigungen in dieser Zeit sehe man im ersten Abschnitt dieser Abhandlung.

\bigskip
\begin{center}\rule{4.5cm}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{654}\NoSourceHead
\begin{center}{\LARGE\textbf{Inhaltsverzeichnis.}}\end{center}
\begin{center}\rule{8em}{0.4pt}\end{center}
\begin{center}ERSTER ABSCHNITT. --- PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\end{center}
\noindent Einleitung\dotfill\ Seite\makebox[4em][c]{3}\par
\noindent 1.\ \textls[200]{Die Braunschweiger Periode, bis 1807.}\par
\noindent\hspace*{1.5em}Studienzeit\dotfill\makebox[8em][c]{7}\par
\noindent\hspace*{1.5em}Bekanntschaft mit \textsc{Lecoq} und Briefwechsel mit \textsc{v. Zach}\dotfill\makebox[8em][c]{9}\par
\noindent\hspace*{1.5em}\textsc{Ulugh Beighs} Sonnentafeln, Methode der kleinsten Quadrate\dotfill\makebox[8em][c]{11}\par
\noindent\hspace*{1.5em}Beobachtungen mit dem Sextanten\dotfill\makebox[8em][c]{13, 20, 33}\par
\noindent\hspace*{1.5em}Ruf nach St. Petersburg\dotfill\makebox[8em][c]{16, 20, 27, 32}\par
\noindent\hspace*{1.5em}Bahnbestimmung der Ceres\dotfill\makebox[8em][c]{17}\par
\noindent\hspace*{1.5em}Unterstützung durch Herzog \textsc{Karl Wilhelm Ferdinand}\dotfill\makebox[8em][c]{18, 21, 22}\par
\noindent\hspace*{1.5em}Ruf nach Göttingen\dotfill\makebox[8em][c]{21, 29, 32}\par
\noindent\hspace*{1.5em}Plan einer Sternwarte in Braunschweig\dotfill\makebox[8em][c]{22, 27---32}\par
\noindent\hspace*{1.5em}Pulversignale auf dem Brocken zur Längenbestimmung\dotfill\makebox[8em][c]{25}\par
\noindent\hspace*{1.5em}Persönliche Bekanntschaft mit \textsc{v. Zach}, Aufenthalt auf der Sternwarte Seeberg\dotfill\makebox[8em][c]{26}\par
\noindent\hspace*{1.5em}\textsc{Hardings} Berufung nach Göttingen\dotfill\makebox[8em][c]{29}\par
\noindent\hspace*{1.5em}Tod des Herzogs\dotfill\makebox[8em][c]{32}\par
\noindent\hspace*{1.5em}Instrumente und Beobachtungen in Braunschweig\dotfill\makebox[8em][c]{33, 39}\par
\noindent\hspace*{1.5em}\textsc{Geffken}sches Spiegelteleskop\dotfill\makebox[8em][c]{35---39}\par
\medskip
\noindent 2.\ \textls[200]{Zweite (erste Göttinger) Periode, 1807---1813.}\par
\noindent\hspace*{1.5em}Übersiedelung nach Göttingen\dotfill\makebox[8em][c]{41}\par
\noindent\hspace*{1.5em}Beschreibung der alten Göttinger Sternwarte\dotfill\makebox[8em][c]{41}\par
\noindent\hspace*{1.5em}Instrumente der alten Göttinger Sternwarte\dotfill\makebox[8em][c]{43}\par
\noindent\hspace*{1.5em}Tagebuch der astronomischen Beobachtungen auf der Sternwarte in Göttingen\dotfill\makebox[8em][c]{49}\par
\noindent\hspace*{1.5em}\textsc{Hardings} Sternkarten\dotfill\makebox[8em][c]{50}\par
\noindent\hspace*{1.5em}\textsc{Hardings} Reise nach Paris\dotfill\makebox[8em][c]{51}\par
\noindent\hspace*{1.5em}Schüler von \textsc{Gauss}\dotfill\makebox[8em][c]{52}\par
\noindent\hspace*{1.5em}\textsc{Shelton}sche Uhr\dotfill\makebox[8em][c]{52}\par
\noindent\hspace*{1.5em}Veröffentlichungen\dotfill\makebox[8em][c]{54}\par
\medskip
\noindent 3.\ \textls[200]{Dritte (zweite Göttinger) Periode, 1813---1816.}\par
\noindent\hspace*{1.5em}\textsc{Borda}scher Repetitionskreis von \textsc{Reichenbach}\dotfill\makebox[8em][c]{55}\par
\noindent\hspace*{1.5em}Bestimmung der Göttinger Polhöhe\dotfill\makebox[8em][c]{57}\par
\noindent\hspace*{1.5em}Briefwechsel mit \textsc{Bessel}\dotfill\makebox[8em][c]{59}
\clearpage\SourceLeaf{655}\HistoricalHead{256}{L}{INHALTSVERZEICHNIS.}
\noindent\hspace*{1.2em}Schiefe der Ekliptik und Polhöhe\dotfill Seite 59\par
\noindent\hspace*{1.2em}\textsc{Bessels} Berufung nach Königsberg\dotfill 61\par
\noindent\hspace*{1.2em}Theorie der Refraktion\dotfill 64\par
\noindent\hspace*{1.2em}Widersprechende Ergebnisse für die Schiefe der Ekliptik\dotfill 65\par
\noindent\hspace*{1.2em}Heliometer von \textsc{Fraunhofer}\dotfill 71\par
\noindent\hspace*{1.2em}Dioptrische Untersuchungen\dotfill 78\par
\noindent\hspace*{1.2em}Instrumente aus Lilienthal\dotfill 79\par
\noindent\hspace*{1.2em}\textsc{Hardings} Sternkarten vollendet\dotfill 81, 87\par
\smallskip
\noindent 4. \textls[120]{Vierte (dritte Göttinger) Periode, 1817—1818.}\par
\noindent\hspace*{1.2em}Vollendung der neuen Göttinger Sternwarte\dotfill 81, 83, 87\par
\noindent\hspace*{1.2em}Beschreibung der neuen Sternwarte\dotfill 82\par
\noindent\hspace*{1.2em}Ankunft des Repsoldschen Meridiankreises\dotfill 84\par
\noindent\hspace*{1.2em}\textsc{Gauss} Reise nach München und Benediktbeuren\dotfill 85\par
\noindent\hspace*{1.2em}Ankunft des \textsc{Reichenbach}schen Passageninstruments und des Meridiankreises\dotfill 86\par
\noindent\hspace*{1.2em}Letzte Eintragungen in das Tagebuch der Sternwarte\dotfill 87\par
\smallskip
\noindent 5. \textls[120]{Fünfte Periode.} — \textls[120]{Der \textsc{Repsold}sche Meridiankreis (1818 und später).}\par
\noindent\hspace*{1.2em}Beobachtungen am \textsc{Repsold}schen Kreise\dotfill 88\par
\noindent\hspace*{1.2em}Meridianzeichen\dotfill 92\par
\noindent\hspace*{1.2em}Stabilität des Kreises\dotfill 93\par
\noindent\hspace*{1.2em}Polhöhe\dotfill 96\par
\noindent\hspace*{1.2em}Zenitdistanzen\dotfill 98\par
\noindent\hspace*{1.2em}Briefwechsel mit \textsc{Bessel} und \textsc{Olbers}\dotfill 99\par
\noindent\hspace*{1.2em}Kollimationsfehler (Äquatorpunkt)\dotfill 100\par
\noindent\hspace*{1.2em}Wahrscheinlicher Beobachtungsfehler\dotfill 102\par
\noindent\hspace*{1.2em}Apparat zur Bestimmung der Teilungsfehler\dotfill 103\par
\noindent\hspace*{1.2em}Biegung, Quecksilberhorizont\dotfill 103\par
\noindent\hspace*{1.2em}Anzahl der Beobachtungstage\dotfill 105\par
\smallskip
\noindent 6. \textls[120]{Sechste Periode.} — \textls[120]{\textsc{Reichenbac}sche Instrumente.}\par
\noindent\hspace*{1.2em}Erste Beobachtungen mit dem Passageninstrument\dotfill 109\par
\noindent\hspace*{1.2em}Fadenkreuz\dotfill 111\par
\noindent\hspace*{1.2em}Tagebuch der Beobachtungen am Passageninstrument\dotfill 112\par
\noindent\hspace*{1.2em}Bestimmung von Längenunterschieden durch Mondbeobachtungen\dotfill 113\par
\noindent\hspace*{1.2em}Uhren\dotfill 114\par
\noindent\hspace*{1.2em}Der \textsc{Reichenbach}sche Meridiankreis\dotfill 119\par
\noindent\hspace*{1.2em}Meridianzeichen\dotfill 119\par
\noindent\hspace*{1.2em}Zirkumpolar- und Fundamentalsterne\dotfill 122\par
\noindent\hspace*{1.2em}\textsc{Schumacher}sche Zenitsterne; dänische Gradmessung\dotfill 122\par
\noindent\hspace*{1.2em}Beobachtungsperioden, Umlegen des Kreises\dotfill 123\par
\noindent\hspace*{1.2em}Übereinstimmung mit \textsc{Bessels} Beobachtungen\dotfill 124\par
\noindent\hspace*{1.2em}Biegung\dotfill 125\par
\noindent\hspace*{1.2em}\textsc{Bessels} Refraktionstafeln\dotfill 125\par
\noindent\hspace*{1.2em}Quecksilberhorizont\dotfill 125\par
\noindent\hspace*{1.2em}Vorbereitung der Hannoverschen Gradmessung\dotfill 126
\clearpage\SourceLeaf{656}\HistoricalHead{257}{R}{INHALTSVERZEICHNIS.}\HistoricalFoot{XI\,2 Abh.\ 3.}{33}
\tolerance=9999\emergencystretch=6em
\noindent 7. \textls[200]{Siebente} \penalty0 \textls[200]{Periode.} \penalty0 \textls[200]{---} \penalty0 \textls[200]{Geringere} \penalty0 \textls[200]{astronomische} \penalty0 \textls[200]{Tätigkeit.}\par
\noindent\hspace*{1.5em}\textsc{Gauss} Klagen über die Zersplitterung seiner Zeit\dotfill Seite 128, 141\par
\noindent\hspace*{1.5em}Hannoversche Landesvermessung\dotfill 128\par
\noindent\hspace*{1.5em}Übersicht über die Beobachtungen am \textsc{Reichenbach}schen Kreise\dotfill 130\par
\noindent\hspace*{1.5em}Lotabweichung\dotfill 131\par
\noindent\hspace*{1.5em}Beobachtungen am Zenitsektor, Breitenunterschied zwischen Göttingen und Altona\dotfill 131\par
\noindent\hspace*{1.5em}Bestimmung der Fadenabstände durch einen Kollimator\dotfill 132\par
\noindent\hspace*{1.5em}Teilungsfehler\dotfill 132\par
\noindent\hspace*{1.5em}Nadirbeobachtungen\dotfill 133\par
\noindent\hspace*{1.5em}Eigenbewegung der Sonne\dotfill 134\par
\noindent\hspace*{1.5em}Hannoversche Mass- und Gewichtsregulierung\dotfill 142\par
\noindent\hspace*{1.5em}Tod von \textsc{Harding}\dotfill 143\par
\noindent\hspace*{1.5em}Letzte Beobachtungen\dotfill 144\par
\begin{center}\rule{5em}{0.4pt}\end{center}
\noindent\textls[200]{Tafel.}\quad Abbildung der alten und der neuen Göttinger Sternwarte.\par
\begin{center}ZWEITER ABSCHNITT. --- THEORETISCHE ASTRONOMIE.\end{center}
\noindent Einleitendes\dotfill 145\par
\noindent\hspace*{1em}I. \textls[200]{Theorie} \penalty0 \textls[200]{des} \penalty0 \textls[200]{Mondes}\dotfill 147\par
\noindent\hangindent=3em\hspace*{0.6em}II. \textls[200]{Bahnbestimmung} \penalty0 \textls[200]{aus} \penalty0 \textls[200]{drei} \penalty0 \textls[200]{oder} \penalty0 \textls[200]{vier} \penalty0 \textls[200]{Beobachtungen} \penalty0 \textls[200]{(im} \penalty0 \textls[200]{besonderen} \penalty0 \textls[200]{\textit{Theoria motus}).}\par
\noindent\hangindent=5em\hspace*{3em}1. Die Entdeckung der Ceres\dotfill 150\par
\noindent\hangindent=5em\hspace*{3em}2. Einleitendes über \textsc{Gauss}' Methoden der Bahnbestimmung\dotfill 155\par
\noindent\hangindent=5em\hspace*{3em}3. Übersicht über \textsc{Gauss}' Methoden zur genäherten Bestimmung der Abstände von der Erde im ersten und dritten Ort\dotfill 159\par
\noindent\hangindent=5em\hspace*{3em}4. Ableitung von \textsc{Gauss}' Hauptgleichung zur genäherten Bestimmung von \(\delta'\) und Zusammenhang mit der \textit{Theoria motus}\dotfill 162\par
\noindent\hangindent=5em\hspace*{3em}5. Methode der \textit{Theoria motus} zur genäherten Bestimmung des Abstandes \(\delta'\) im mittleren Ort\dotfill 165\par
\noindent\hangindent=5em\hspace*{3em}6. Bestimmung von \(\delta\) und \(\delta''\) aus \(\delta'\) bezw. von \(r\) und \(r''\) aus \(r'\)\dotfill 167\par
\noindent\hangindent=5em\hspace*{3em}7. Bestimmung einer genäherten Bahn aus hypothetischen Werten von \(\delta\) und \(\delta''\) oder von \(i\) und \AscendingNode, nach den älteren Methoden\dotfill 168\par
\noindent\hangindent=5em\hspace*{3em}8. Verbesserung der Bahn nach den älteren Methoden\dotfill 173\par
\noindent\hangindent=5em\hspace*{3em}9. Geschichtliches über \textsc{Gauss}' Bahnbestimmungen\dotfill 174\par
\noindent\hangindent=5em\hspace*{2.5em}10. Übersicht über die verschiedenen Methoden der Bahnbestimmung aus hypothetischen Werten von \(\delta\) und \(\delta''\) oder von \(i\) und \AscendingNode\dotfill 177\par
\noindent\hangindent=5em\hspace*{2.5em}11. Vervollkommnete Methode der \textit{Theoria motus}\dotfill 179\par
\noindent\hangindent=5em\hspace*{2.5em}12. Besondere Fälle der Bahnbestimmung\dotfill 182\par
\noindent\hangindent=5em\hspace*{2.5em}13. Rechnung für parabelnahe Ellipsen und Hyperbeln; hyperbolische und Kreisbahn-Bestimmung\dotfill 185\par
\noindent III. \textls[200]{Bahnverbesserung} \penalty0 \textls[200]{aus} \penalty0 \textls[200]{einer} \penalty0 \textls[200]{grösseren} \penalty0 \textls[200]{Reihe} \penalty0 \textls[200]{von} \penalty0 \textls[200]{Beobachtungen.}\par
\noindent\hangindent=5em\hspace*{3em}1. Einleitendes\dotfill 187\par
\noindent\hangindent=5em\hspace*{3em}2. Bahnverbesserung aus vier Oppositionen\dotfill 188\par
\noindent\hangindent=5em\hspace*{3em}3. Bahnverbesserung aus mehreren Oppositionen und mit Berücksichtigung der Störungen\dotfill 192\par
\noindent\hangindent=5em\hspace*{3em}4. Allgemeine Formeln zur Bahnverbesserung\dotfill 194
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{657}\HistoricalHead{258}{L}{INHALTSVERZEICHNIS.}
\noindent\makebox[2.4em][r]{IV.}\ \textls[120]{Allgemeines über \textsc{Gauss}' störungstheoretische Arbeiten.}\par
\noindent\hspace*{3.2em}1.\ Einleitendes\ \dotfill\ Seite\ 194\par
\noindent\hspace*{3.2em}2.\ Geschichtliches über \textsc{Gauss}' Störungsrechnungen\ \dotfill\ 195\par
\smallskip
\noindent\makebox[2.4em][r]{V.}\ \textls[120]{Störungen der Ceres.}\par
\noindent\hspace*{3.2em}1.\ Erste Methode\ \dotfill\ 214\par
\noindent\hspace*{3.2em}2.\ Tafeln der Ceresstörungen\ \dotfill\ 221\par
\noindent\hspace*{3.2em}3.\ \textsc{Gauss}' zweite Methode zur Berechnung der Störungen der Ceres.\ \textit{Theoria interpolationis}\ \hfill\ 222\par
\smallskip
\noindent\makebox[2.4em][r]{VI.}\ \textls[120]{Tafeln zur Entwicklung von} \((a^2+a'^2-2\,aa'\cos x)^{-\frac{1}{2}}\)\ \dotfill\ 231\par
\noindent\makebox[2.4em][r]{VII.}\ \textls[120]{Störungen der Pallas und Vorbereitungen dazu.}\par
\noindent\hspace*{3.2em}1.\ \textit{Disquisitio de elementis ellipticis Palladis}\ \dotfill\ 233\par
\noindent\hspace*{3.2em}2.\ Spezielle Störungen der Pallas\ \dotfill\ 233\par
\noindent\hspace*{3.2em}3.\ Erste Rechnung der allgemeinen Störungen der Pallas\ \dotfill\ 235\par
\noindent\hspace*{3.2em}4.\ Zweite Rechnung der allgemeinen Störungen der Pallas\ \dotfill\ 237\par
\noindent\hspace*{3.2em}5.\ Die grössten Gleichungen in den Störungen der Pallas.\ \ Libration\ \dotfill\ 238\par
\noindent\hspace*{3.2em}6.\ Tafeln für die Jupiterstörungen der Pallas\ \dotfill\ 247\par
\noindent\hspace*{3.2em}7.\ Störungen der Pallas durch Mars.\ \ Verstärkung der Konvergenz\ \dotfill\ 248\par
\noindent\hspace*{3.2em}8.\ Sekulare Störungen\ \dotfill\ 253\par
\noindent\hspace*{3.2em}9.\ Schlussbemerkung\ \dotfill\ 254\par
\vspace{6\baselineskip}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{BEMERKUNGEN ZUR ZWEITEN ABTEILUNG DES ELFTEN BANDES.}{orig-div-658-0}\hypertarget{orig-div-658-0}{}\zlabel{orig-div-658-0}\SourceLeaf{658}\NoSourceHead
\begin{center}{\large\textbf{BEMERKUNGEN}}\\[2pt]{\large\textbf{ZUR ZWEITEN ABTEILUNG DES ELFTEN BANDES.}}\end{center}

Der lange gehegte Plan einer wissenschaftlichen Biographie von \textsc{Gauss} gewann um das Jahr 1910 feste Gestalt, indem (vergl. den 9. \textit{Bericht über den Stand der Herausgabe von Gauss' Werken,} Nachrichten der K. Gesellschaft der Wissenschaften zu Göttingen, Geschäftliche Mitteilungen 1911, 1. Heft) beschlossen wurde, »monographische Darstellungen der wissenschaftlichen Lebensarbeit von \textsc{Gauss} auf den einzelnen Gebieten« (sogenannte \textls[120]{Essays}) abfassen zu lassen. Diese sollten »nach der auch sonst bei der Herausgabe der Werke und bei der Anordnung des Archivs gewählten Reihenfolge: Arithmetik, Analysis, Geometrie, Geodäsie, Physik, Astronomie« geordnet, vorerst (vergl. den 10. \textit{Bericht,} Nachrichten usw. 1913) einzeln, jeweils nach Fertigstellung, im Buchhandel ausgegeben, dann aber in den zweiten Abteilungen der Bände X und XI der Werke gesammelt werden, so zwar, dass der Band X,~2 die auf die Reine Mathematik bezüglichen, der Band XI,~2 die auf die Anwendungsgebiete bezüglichen Essays enthält. --- Es liegt in der Natur von \textsc{Gauss}' wissenschaftlicher Produktion, dass eine scharfe Scheidung dessen, was zu X,~2 und was zu \SourceUncertain{XI.~2}{XI,~2} gehören sollte, nicht möglich ist; wir haben die auf Geodäsie, Physik (insbesondere Magnetismus, Elektrodynamik und Optik) und Astronomie (praktische und theoretische) bezüglichen Essays zu dem vorliegenden Bande XI,~2 vereinigt und bemerken, dass die Essays, die die Gebiete der Mechanik fester und flüssiger Körper und die Potentialtheorie einerseits, das numerische Rechnen und die Chronologie andererseits behandeln, für den Band X,~2 vorbehalten bleiben.

Die hier zusammengefassten drei Essays sind einzeln paginiert und bilden, besonders soweit sie eine Darstellung der nur im Nachlass und Briefwechsel niedergelegten Untersuchungen zu geben suchen, eine unentbehrliche Ergänzung der in den Bänden V, VII, IX, XI,~1 veröffentlichten, zum Teil sehr fragmentarischen Nachlassteile und der zugehörigen Bemerkungen der Bearbeiter. ---

Die Redaktion lag in den Händen der Unterzeichneten.

\hfill M. \textsc{Brendel}.\quad L. \textsc{Schlesinger}.\hspace*{1em}

\vspace{6\baselineskip}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{INHALT.}{orig-div-659-0}\hypertarget{orig-div-659-0}{}\zlabel{orig-div-659-0}\SourceLeaf{659}\NoSourceHead
\vspace*{8\baselineskip}
\begin{center}{\LARGE\bfseries\textls[400]{INHALT.}}\end{center}
\medskip
\begin{center}{\large\bfseries GAUSS WERKE BAND XI2,}\end{center}
\medskip
\begin{center}{\large\bfseries ABHANDLUNGEN\\ ÜBER GAUSS' WISSENSCHAFTLICHE TÄTIGKEIT AUF DEN GEBIETEN DER GEODÄSIE, PHYSIK UND ASTRONOMIE.}\end{center}
\medskip
\noindent Abhandlung 1: Über die geodätischen Arbeiten von \textsc{Gauss}.\quad Von A. \textsc{Galle}\ \dotfill\ S. 1---165\par
\noindent Abhandlung 2: Über \textsc{Gauss}' physikalische Arbeiten (Magnetismus, Elektrodynamik, Optik).\par
\noindent\hphantom{Abhandlung 2: }Von \textsc{Clemens Schaefer}\ \dotfill\ S. 1---217\par
\noindent Abhandlung 3: Über die astronomischen Arbeiten von \textsc{Gauss}.\quad Von \textsc{Martin Brendel}\ \dotfill\ S. 1---258\par
\begin{center}\rule{8em}{0.4pt}\end{center}
\noindent Bemerkungen zu Band XI, 2\ \dotfill\ S. 259\par
\vspace{8\baselineskip}
\begin{center}\rule{12em}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{660}\NoSourceHead
\begin{center}
{\Large\bfseries CARL FRIEDRICH GAUSS}\\[2pt]
{\huge\bfseries W\,E\,R\,K\,E}\\[4pt]
{\bfseries HERAUSGEGEBEN VON DER GESELLSCHAFT DER WISSENSCHAFTEN}\\
{\bfseries ZU GÖTTINGEN.}\\[4pt]
{\small\bfseries IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN.}
\end{center}

\noindent Band\par
\vspace{-2pt}\noindent\hfill\rule{8em}{0.4pt}\hfill\mbox{}\par

{\small
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{I.}\enspace DISQUISITIONES ARITHMETICAE.\ \ Zweiter Abdruck.\ \ 478 Seiten.\ \ 1870.\hfill Kart.\ RM 48.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{II.}\enspace HÖHERE ARITHMETIK.\ \ Zweiter Abdruck.\ \ 528 Seiten.\ \ 1876.\hfill Kart.\ RM 53.---\par
\noindent\hangindent=3.5em\hangafter=1\hspace*{3.5em}NACHTRAG zum ersten Abdruck des zweiten Bandes.\ \ Seite 495---528.\ \ 1876.\hfill Kart.\ RM \ 3.80\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{III.}\enspace ANALYSIS.\ \ Zweiter Abdruck.\ \ 499 Seiten.\ \ 1876.\hfill Kart.\ RM 50.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{IV.}\enspace WAHRSCHEINLICHKEITSRECHNUNG UND GEOMETRIE.\ \ Zweiter Abdruck.\ \ 492 Seiten. 1880.\hfill Kart.\ RM 50.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{V.}\enspace MATHEMATISCHE PHYSIK.\ \ Zweiter Abdruck.\ \ 642 Seiten.\ \ 1877.\hfill Kart.\ RM 64.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{VI.}\enspace ASTRONOMISCHE ABHANDLUNGEN UND AUFSÄTZE. 664 Seiten.\ \ 1874.\hfill Kart.\ RM 69.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{VII.}\enspace THEORIA MOTUS UND THEORETISCH-ASTRONOMISCHER NACHLASS. (Parabolische Bewegung, Storungen der Ceres und der Pallas, Theorie des Mondes). 650 S.\ \ 1906.\hfill Kart.\ RM 65.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{VIII.}\enspace ARITHMETIK, ANALYSIS, WAHRSCHEINLICHKEITSRECHNUNG, GEOMETRIE. (Nachträge zu Band I---IV.)\ \ 458 Seiten.\ \ 1900.\hfill Kart.\ RM 46.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{IX.}\enspace GEODÄSIE.\ \ (\SourceUncertain{Fortsetzung}{Fortsetznng} von Band IV.)\ \ 528 Seiten.\ \ 1903.\hfill Kart.\ RM 53.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{X.}\enspace Abteilung 1.\ \ NACHLASS UND BRIEFWECHSEL ZUR REINEN MATHEMATIK.\ \ (Nachträge zu Band I---IV und VIII.)\ \ TAGEBUCH.\ \ 586 Seiten.\ \ 1917.\hfill Kart.\ RM 59.---\par
\noindent\hangindent=3.5em\hangafter=1\hspace*{3.5em}NACHBILDUNG DES TAGEBUCHS (Notizenjournals) 1796---1814.\hfill RM \ 1.20\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{XI.}\enspace Abteilung 1.\ \ NACHTRAGE ZUR PHYSIK, CHRONOLOGIE UND ASTRONOMIE.\ \ (Nachträge zu Band V---VII.)\ \ 518 Seiten.\ \ 1927.\hfill Brosch.\ RM 47.~---.\ \ Kart.\ RM 48.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{XII.}\enspace VARIA UND ATLAS DES ERDMAGNETISMUS.\ \ 415 Seiten, 5 Zahlentafeln und 19 Karten. 1929.\hfill Brosch.\ RM 49.---.\ \ Kart.\ RM 50.---\par
\vspace{2pt}\noindent\hfill\rule{8em}{0.4pt}\hfill\mbox{}\par\vspace{2pt}
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{X.}\enspace Abteilung 2.\ \ ABHANDLUNGEN ÜBER GAUSS' WISSENSCHAFTLICHE TÄTIGKEIT AUF DEN GEBIETEN DER REINEN MATHEMATIK.\par
\noindent\hangindent=5.5em\hangafter=0 Abhandlung 1 und 5: ÜBER GAUSS' ZAHLENTHEORETISCHE ARBEITEN.\ \ Von \textsc{Paul Bachmann}. --- GAUSS UND DIE VARIATIONSRECHNUNG.\ \ Von \textsc{Oscar Bolza}.\ \ 75 + 95 Seiten.\ \ 1922.\hfill Brosch.\ RM 17.---\par
\noindent\hangindent=5.5em\hangafter=0 Abhandlung 4: GAUSS ALS GEOMETER.\ \ Von \textsc{Paul Staeckel}.\ \ 123 Seiten.\ \ 1923.\hfill Brosch.\ RM 12.50\par
\noindent\hangindent=5.5em\hangafter=0 Abhandlung 6: GAUSS ALS ZAHLENRECHNER. Von \textsc{Philipp Maennchen}.\ \ Etwa 60 Seiten. Unter der Presse.\par
\noindent\hangindent=5.5em\hangafter=0 Abhandlungen 2, 3 und 7 in Vorbereitung.\par
\noindent\hangindent=5.5em\hangafter=1\makebox[3em][r]{XI.}\enspace \SourceUncertain{Abteilung}{Abteilnng} 2.\ \ ABHANDLUNGEN ÜBER GAUSS' WISSENSCHAFTLICHE TÄTIGKEIT AUF DEN GEBIETEN DER GEODÄSIE, PHYSIK UND ASTRONOMIE.\ \ 642 Seiten.\ \ 1929.\par
\vspace{6pt}
\noindent\hspace*{9em}Hieraus einzeln:\par
\noindent\hangindent=5.5em\hangafter=0 \SourceUncertain{Abhandlung}{Abhandlnng} 1: ÜBER DIE GEODÄTISCHEN ARBEITEN VON GAUSS.\ \ Von A. \textsc{Galle}. 165 Seiten.\ \ 1924.\hfill Brosch.\ RM 17.---\par
\noindent\hangindent=5.5em\hangafter=0 Abhandlung 2: ÜBER GAUSS' PHYSIKALISCHE ARBEITEN.\ \ Von \textsc{Clemens Schaefer}. 217 Seiten.\ \ 1929.\hfill Brosch.\ RM 24.---\par
\noindent\hangindent=5.5em\hangafter=0 Abhandlung 3: ÜBER DIE ASTRONOMISCHEN ARBEITEN VON GAUSS.\ \ Von \textsc{Martin Brendel}.\ \ 260 Seiten.\ \ 1929.\par
\noindent\hangindent=5.5em\hangafter=0 \hspace*{2em}Die Bände X, 2 und XI, 2 bestehen aus einzelnen Abhandlungen (Essays), die besonders paginiert sind und in der Reihenfolge ihrer Fertigstellung auch gesondert ausgegeben werden. Mit der letzten \SourceUncertain{Abhandlung}{Abhandlnng} eines jeden Bandes wird Titelblatt und Inhaltsverzeichnis geliefert.\par
\noindent\hangindent=3.5em\hangafter=1 Supplementband.\ \ REGISTER.\ \ BESCHREIBUNG DES NACHLASSES.\ \ BIOGRAPHISCHES.\ \ In Vorbereitung.\par
}
\vspace{12pt}
\noindent\rule{\linewidth}{0.4pt}\\[-9pt]
\rule{\linewidth}{0.4pt}
\begin{center}
GÖTTINGEN, {\small\textsc{gedruckt in der dieterichschen universitäts-buchdruckerei (w. fr. kaestner).}}
\end{center}
\clearpage\endgroup

\clearpage\NoSourceHead
\pdfbookmark[0]{Zur digitalen Ausgabe}{orig-notice}\hypertarget{orig-notice}{}\zlabel{orig-notice}\begin{center}\large Zur digitalen Ausgabe\end{center}
Diese Ausgabe enthält die zweite Abteilung des elften Bandes von Gauss' Werken (Göttingen 1929) vollständig: die Titelblätter mit dem Bildnis; A.~Galle, „Über die geodätischen Arbeiten von Gauss“, mit der Einleitung, den Abschnitten I bis XVII, dem Anhang zur Erfindung des Heliotrops und dem Inhaltsverzeichnis; die Seite über die Gauss-Medaille und die Verlagsanzeige; Clemens Schaefer, „Über Gauss' physikalische Arbeiten (Magnetismus, Elektrodynamik, Optik)“, mit dem Register und der Verlagsanzeige; Martin Brendel, „Über die astronomischen Arbeiten von Gauss“, mit der praktischen und sphärischen Astronomie (Einleitung und sieben Perioden, mit der Tafel der alten und der neuen Göttinger Sternwarte) und der theoretischen Astronomie (Einleitendes und die Abschnitte I bis VII); das Inhaltsverzeichnis, die Bemerkungen zum Bande, das Inhaltsverzeichnis der Abteilungen und die letzte Verlagsanzeige. Wiedergegeben sind die Digitalisatblätter \SourceScope; die übrigen Blätter sind leer.

Text, Formeln, Tabellen und Figuren wurden von einer KI in bearbeitbares LaTeX transkribiert und gesetzt: von Claude Opus 5.5 (Anthropic) mit der Einstellung effort high, über die Message Batches API, mit einer Anfrage je Digitalisatblatt, am 8. Dezember 2026. Grundlage ist das \href{https://gdz.sub.uni-goettingen.de/id/PPN236059505}{Göttinger Digitalisat PPN236059505}. 27 Blätter wurden zweimal gelesen; wo die beiden Lesungen im Inhalt voneinander abweichen, wurde am Digitalisat entschieden, und wo keine der beiden dem Druck entsprach, wurde nach dem Druck berichtigt (READINGS.tsv). Zusammensetzung, Satz und die Prüfung einzelner Blätter am Digitalisat (CHECKED\_PAGES.tsv) besorgte Claude Opus 5.5 mit der Einstellung effort max am 9. Dezember 2026. Die historische Autorschaft von Galle, Schaefer und Brendel bleibt erhalten. Die moderne Schrift und der neue Seitenumbruch bilden keine historische Typenidentität ab. Die Druckseitenzahlen stehen im Kopf, die fortlaufende Seitenzählung dieser Ausgabe unten in der Mitte.

Historische Schreibweise, Zahlen und Angaben sind beibehalten, auch offensichtliche Druckfehler der Vorlage. Eine mathematische oder sachliche Berichtigung des historischen Textes ist nicht Gegenstand dieser Ausgabe.

Unsichere Lesungen sind im Quelltext mit dem Befehl \texttt{\textbackslash SourceUncertain} ausgezeichnet. Der Satz zeigt die wahrscheinlichere Lesung; jede solche Stelle steht mit den anderen Lesungen, die das Digitalisat zulässt, in DOUBTS.tsv neben dieser Datei.

Die Bildnisse auf den Titelblättern, die Gauss-Medaille, die Figuren 3 und 4 zum elektromagnetischen Telegraphen, der Plan der Lage der Sternwarte 1788 und die beiden Ansichten der alten und der neuen Sternwarte auf der Tafel sind als Bilder aus dem Digitalisat in voller Auflösung wiedergegeben (ILLUSTRATIONS.tsv); alle gedruckte Schrift außerhalb dieser Bilder, auch die Bildunterschriften, ist Text. Die übrigen Figuren sind als bearbeitbare Zeichnungen gesetzt.

Hinweis zu den Rechten an Clemens Schaefers Abhandlung „Über Gauss' physikalische Arbeiten“ (mit ihrem Titelblatt, ihrem Register und ihrer Verlagsanzeige; Teildateien title\_II bis verlagsanzeige\_II): Die Rechte am Originalwerk liegen bei seinem Verfasser oder dessen Vertretern oder Erben. Unsere Transkription, Übersetzung, Korrekturen und unser Satz wurden von KI erstellt. Sie haben keinen menschlichen Urheber und sind nach unserem Verständnis nicht urheberrechtlich geschützt; soweit dennoch ein Recht von uns besteht, ist es unter CC0 1.0 der Gemeinfreiheit gewidmet. Diese gesamte Arbeit gibt das Originalwerk wieder oder übersetzt es; nichts hier lizenziert oder gestattet daher eine Vervielfältigung, Übersetzung oder sonstige Nutzung dieses Werkes. Diese Ausgabe wird zu Bildungszwecken und ohne Gewinnabsicht veröffentlicht, und wir beanspruchen keine Rechte, die wir nicht haben. Wenn Sie Rechte an diesem Werk haben und seiner Veröffentlichung hier widersprechen, eröffnen Sie bitte ein Issue auf GitHub; wir nehmen es dann herunter.

\clearpage
\endgroup
\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{en-}
\pdfbookmark[-1]{Part II. English translation}{en-edition}
\hypertarget{part-en}{}\zlabel{part-en}
\begingroup
\selectlanguage{english}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\pagestyle{fancy}\fancyhf{}\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{0pt}\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\NoSourceHead}{\fancyhead{}\fancyfoot[L]{}\fancyfoot[R]{}}
\GaussNewcommand{\HistoricalHead}[3]{\NoSourceHead\fancyhead[#2]{\small #1}\fancyhead[C]{\fontsize{7.5}{9}\selectfont #3}}
\GaussNewcommand{\HistoricalFoot}[2]{\fancyfoot[L]{\small #1}\fancyfoot[R]{\small #2}}

\providecommand{\SourceUncertain}[2]{#1}
\providecommand{\AstroFont}{}
\providecommand{\GreekFont}{}
\providecommand{\CyrFont}{}
\providecommand{\SignSerif}{}
\GaussNewcommand{\AstroSign}[1]{\ensuremath{\mathord{\text{\GaussSignCode{#1}}}}}
\providecommand{\Sun}{\AstroSign{2609}}\providecommand{\SunSign}{\AstroSign{2609}}\providecommand{\SignSun}{\AstroSign{2609}}
\providecommand{\Sunsign}{\AstroSign{2609}}\providecommand{\AstroSun}{\AstroSign{2609}}
\providecommand{\MoonSign}{\AstroSign{263E}}\providecommand{\Moon}{\AstroSign{263E}}\providecommand{\SignMoon}{\AstroSign{263E}}
\providecommand{\AstroMoon}{\AstroSign{263E}}
\providecommand{\SignEarth}{\AstroSign{2641}}\providecommand{\AstroEarth}{\AstroSign{2641}}
\providecommand{\Mercury}{\AstroSign{263F}}\providecommand{\PlanetMercury}{\AstroSign{263F}}
\providecommand{\Venus}{\AstroSign{2640}}\providecommand{\PlanetVenus}{\AstroSign{2640}}
\providecommand{\Mars}{\AstroSign{2642}}\providecommand{\PlanetMars}{\AstroSign{2642}}\providecommand{\mars}{\AstroSign{2642}}
\providecommand{\Jupiter}{\AstroSign{2643}}\providecommand{\PlanetJupiter}{\AstroSign{2643}}\providecommand{\jupiter}{\AstroSign{2643}}
\providecommand{\Saturn}{\AstroSign{2644}}\providecommand{\PlanetSaturn}{\AstroSign{2644}}\providecommand{\Saturnsign}{\AstroSign{2644}}
\providecommand{\Uranus}{\AstroSign{2645}}
\providecommand{\Ceres}{\AstroSign{26B3}}\providecommand{\Pallas}{\AstroSign{26B4}}\providecommand{\PallasSign}{\AstroSign{26B4}}
\providecommand{\PlanetPallas}{\AstroSign{26B4}}\providecommand{\Juno}{\AstroSign{26B5}}\providecommand{\Vesta}{\AstroSign{26B6}}
\providecommand{\AscNode}{\AstroSign{260A}}\providecommand{\AscendingNode}{\AstroSign{260A}}\providecommand{\Node}{\AstroSign{260A}}
\providecommand{\Knoten}{\AstroSign{260A}}\providecommand{\DescNode}{\AstroSign{260B}}
\providecommand{\Conjunction}{\AstroSign{260C}}\providecommand{\Opposition}{\AstroSign{260D}}
\providecommand{\VernalEquinox}{\AstroSign{2648}}
\providecommand{\PointingHand}{\AstroSign{261B}}
\providecommand{\Thaler}{{\GaussResponse}}
\providecommand{\Reichsthaler}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\ThalerSign}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\UprightNeq}{\mathrel{\ooalign{$=$\cr\hidewidth$\vert$\hidewidth\cr}}}
\providecommand{\varbeta}{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}
\providecommand{\GreekText}[1]{{\GreekFont #1}}
\providecommand{\CyrText}[1]{{\CyrFont #1}}
\providecommand{\cyrillicfont}{\CyrFont}
\providecommand{\TextFraktur}[1]{\textfrak{#1}}
\providecommand{\SourcePlate}[2]{\begin{center}\includegraphics[width=\linewidth]{#1}\end{center}}

\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or
  heirs. It is in our edition on GitHub.}]}
\ifcsname OtherRights\endcsname\expandafter\RenewEnviron\else\expandafter\NewEnviron\fi{OtherRights}[1]{%
  \ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par
  \else\par\BODY\par\fi}
\providecommand{\OtherRightsInput}[2]{\ifOmitOtherRights\clearpage\par\noindent\OtherRightsOmittedText{#1}\par\else\input{#2}\fi}
\GaussNewcommand{\SourceScope}{2, 4, 6, 8, 10--168, 170--172, 174--176, 178, 180--396, 398, 400--542, 544--660}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}
\OmitOtherRightstrue


\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{2}\NoSourceHead
\begin{center}
{\Huge CARL FRIEDRICH GAUSS WORKS}

\vspace{4\baselineskip}

{\Large\textbf{VOLUME XI\,2.}}
\end{center}
\clearpage\SourceLeaf{4}\NoSourceHead
\begin{center}
{\fontsize{30}{36}\selectfont CARL\ \ FRIEDRICH\ \ GAUSS}\par
\vspace{4.5\baselineskip}
{\fontsize{44}{52}\selectfont\bfseries WORKS}\par
\vspace{5\baselineskip}
{\large\bfseries\textls[120]{ELEVENTH VOLUME, SECOND PART.}}\par
\vspace{4\baselineskip}
\includegraphics[width=.34\textwidth]{orig_XI2_s0004_portrait.png}\par
\vspace{5\baselineskip}
{\footnotesize\bfseries PUBLISHED}\par
\vspace{.8\baselineskip}
{\scriptsize\bfseries BY\ \ THE}\par
\vspace{.8\baselineskip}
{\large SOCIETY\ \ OF\ \ SCIENCES}\par
\vspace{.8\baselineskip}
{\scriptsize\bfseries AT}\par
\vspace{.8\baselineskip}
{\Large\textls[400]{GÖTTINGEN.}}\par
\vspace{.8\baselineskip}
{\large ON\ \ COMMISSION\ \ WITH\ \ JULIUS\ \ SPRINGER\ \ IN\ \ BERLIN.}\par
\vspace{.8\baselineskip}
{\large\bfseries 1924---1929.}
\end{center}
\clearpage\SourceLeaf{6}\begingroup\NoSourceHead
\begin{center}
\vspace*{3\baselineskip}
{\fontsize{30}{36}\selectfont CARL FRIEDRICH GAUSS}\par
\vspace{2\baselineskip}
{\fontsize{36}{42}\selectfont\textbf{WORKS}}\par
\vspace{4\baselineskip}
{\large\textbf{ELEVENTH VOLUME, SECOND PART}}\par
\vspace{.6\baselineskip}
{\normalsize ESSAY 1}\par
\vspace{4\baselineskip}
{\small PUBLISHED}\par
\vspace{1.5\baselineskip}
{\scriptsize BY THE}\par
\vspace{2\baselineskip}
{\Large SOCIETY OF SCIENCES}\par
\vspace{1.5\baselineskip}
{\tiny AT}\par
\vspace{1.5\baselineskip}
{\Large\textls[300]{GÖTTINGEN}}\par
\vspace{5\baselineskip}
{\large ON COMMISSION WITH JULIUS SPRINGER IN BERLIN}\par
\vspace{\baselineskip}
{\large 1924.}\par
\end{center}
\clearpage\endgroup
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{ON THE GEODETIC WORK OF GAUSS BY A. GALLE}{en-div-8-0}\hypertarget{en-div-8-0}{}\zlabel{en-div-8-0}\SourceLeaf{8}\NoSourceHead\HistoricalFoot{XI 2 Abh. \SourceUncertain{1}{1 or a stray mark}}{1}
\begin{center}
{\LARGE ON THE\\[2pt]
GEODETIC WORK OF GAUSS\par}
\vspace{6\baselineskip}
{\small BY\par}
\vspace{6\baselineskip}
{\large A. GALLE\par}
\end{center}
\vfill
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{10}\NoSourceHead\HistoricalFoot{}{1*}
\begin{flushright}\begin{minipage}{.5\textwidth}\small Science should be the friend of practice, but not its slave; it should give to it, but not serve it.\par
\hfill\textsc{Gauss} according to M. \textsc{Stern}.\hspace*{1.5em}\end{minipage}\end{flushright}

\bigskip
\begin{center}\large\textls[200]{Introduction}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\noindent\hspace*{2em}\textls[150]{List of Abbreviations}.\par
\noindent\hangindent=4em\hangafter=1 Werke for C. F. \textsc{Gauss}, Werke, Bd. I—XI.\par
\noindent\hangindent=4em\hangafter=1 G.-\textsc{Sch}. for Briefwechsel zwischen C. F. \textsc{Gauss} und H. C. \textsc{Schumacher}, edited by C. A. F. \textsc{Peters}. 6 volumes, Altona 1860—65.\par
\noindent\hangindent=4em\hangafter=1 G.\,-\,B. for Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}. Published at the instigation of the Royal Prussian Academy of Sciences. Leipzig 1880.\par
\noindent\hangindent=4em\hangafter=1 G.-O. for \textsc{Wilhelm Olbers}, sein Leben und seine Werke. Second volume. Briefwechsel zwischen \textsc{Olbers} und \textsc{Gauss}. First part. Berlin 1900. Second part. Berlin 1909.\par
\noindent\hangindent=4em\hangafter=1 G.-G. for letters from \textsc{Gauss} to \textsc{Gerling} and from \textsc{Gerling} to \textsc{Gauss}, unpublished.}\endgroup.\end{center}

When \textsc{Gauss} was preparing for his university studies at the Collegium Carolinum in Braunschweig, he found the method of least squares in 1794, thus at the age of seventeen. While the construction of the regular seventeen-gon, in which he succeeded two years later, had as its consequence, according to credible reports\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{W. \textsc{Sartorius v. Waltershausen}, \textit{Gauss zum Gedächtnis}, Leipzig 1856.}\endgroup{}, the final decision for the study of mathematics, and thereby gave his life its inner direction, that earlier discovery contributed to influencing the outward course of his life.

\textsc{Gauss} first mentions this procedure in a letter to Baron \textsc{von Zach} in Gotha, with whom, presumably on the advice of Colonel \textsc{von Lecoq} (cf. further below Nr. 8, S. 16), he had entered into a correspondence, in the course of which he asked for permission to observe for some time at the Gotha observatory for his training\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Cf. M. \textsc{Brendel}, \textit{Über Gauss' praktisch-astronomische Arbeiten}, in this volume.}\endgroup. In the »Allgemeine Geographische Ephemeriden«, founded and edited by \textsc{von Zach}, an extract of \textsc{Ulügh Beigh}'s table of the equation of time had appeared\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Allg. Geogr. Ephemeriden Volume 3, 1799 February, S. 182,Werke, Bd. XI 1.}\endgroup, to which \textsc{Gauss} in the spring of
\clearpage\SourceLeaf{11}\HistoricalHead{4}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\noindent 1799 applied his procedure, thereby arriving at »some quite curious results«. He emphasizes that in doing so he had used a method peculiar to him, employed for years, of combining quantities that involve random errors in a consistent manner free of arbitrariness\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{G.-\textsc{Sch}. Nr. 410. Werke VIII, S. 138, cf. G.-O. Nr. 255, Werke VIII, S. 140.}\endgroup.

The method of least squares was at the same time for \textsc{Gauss} one of the bridges that led across from pure to applied mathematics and thereby made possible the many-sided unfolding of his mind, which also worked as a pioneer in all the practical fields to which he turned. \textsc{Gauss} saw his highest ideal in activity in both directions, and in writing to \textsc{Olbers} he clothed this in words restrained in expression but striking to the point, which shine like a heading written in premonition above his life and work: »The finest geometer and the consummate astronomer --- these are two titles which I esteem highly with all my heart, each on its own, and to which I pay homage with passionate warmth when they are united«\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{G.-O. Nr. 1.}\endgroup.

\begin{center}\rule{6em}{0.4pt}\end{center}

\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-11b}{}\HistoricalHead{4}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\begin{center}\textbf{Section I.\quad The Method of Least Squares.}\end{center}

\textbf{1. Time of origin.} By his own testimony, \textsc{Gauss} never attached great value to the procedure he used, for which he later, following \textsc{Legendre}'s lead, introduced the name “method of least squares”, and indeed not insofar as the idea seemed to him from the very beginning so natural, so extremely obvious, that he did not doubt in the least that many persons who had had to deal with numerical calculations, e.g. \textsc{Euler}, \textsc{Lambert}, \textsc{Halley}, must have arrived at such a device on their own and used it, without on that account considering it worth the trouble to make much fuss about so natural a thing. In particular he often declared that he would make the very greatest wager that \textsc{Tobias Mayer} had already applied the same method in his calculations. Later, however, he had to convince himself from papers of \textsc{Mayer} that came into his hands that he would have lost that wager\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{G.-\textsc{Sch}. Nr. 701, Werke VIII, S. 141.}\endgroup.
\clearpage\SourceLeaf{12}\HistoricalHead{5}{R}{THE METHOD OF LEAST SQUARES.}
On the other hand, he emphasized in his letters to his friends that he had found the method earlier than \textsc{Legendre}, who had anticipated him in publication\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. \textsc{v. Lindenau} and \textsc{Bohnenberger}, Zeitschrift für Astronomie, Bd. II, S. 192, footnote.}\endgroup. He mentions in this connection that he had communicated it to several of his fellow students, among others to his friend \textsc{Bolyai}. He had also shown it to \textsc{Klügel}, then sixty years old, whom he seems to have met in Helmstedt in 1799.

\textsc{Gauss}, however, by no means underestimated the procedure with regard to the great usefulness it affords; and it only remains remarkable that he discovered it at an age at which the invention, whose scope an experienced calculator could perhaps survey, would have lain quite remote from others.

\textbf{2. Fundamental idea.}\quad He first arrived at the fundamental idea in the autumn of 1794, when he read, in \textsc{Lambert}'s work “\textit{Beiträge zum Gebrauch der Mathematik und deren Anwendung}”, the considerations on the treatment of a surplus of observations. It is evidently a matter of the article\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Bd. I, Berlin 1765, S. 424.}\endgroup{} “\textit{Theorie der Zuverlässigkeit der Beobachtungen und Versuche}”, in which \textsc{Lambert}, among other examples, calculates the length of the tropical year, for which two observations would suffice, from \textsc{Cassini}'s observations of the times of the equinoxes and solstices, spanning more than half a century. The procedure, which \textsc{Lambert} clothes in geometric form, amounts to the following:

In his example the error equations have the simple form
\[
l_i+v_i=t_ix+y,
\]
\noindent so that the normal equations
\[
[tl]=[t^2]x+[t]y\quad\text{and}\quad[l\SourceUncertain{]}{\}}=[t].x+ny
\]
\noindent read.\quad\textsc{Lambert} now divides the \(n\) observations into two parts and, in place of the last normal equation, puts separately for the two parts
\[
[l_1]=[t_1].x+n_1y\quad\text{and}\quad[l_2]=[t_2].x+n_2y
\]
\noindent or, with the introduction of mean values\SourceUncertain{.}{} \(L,\SourceUncertain{{}^{i}}{}\,T\)
\[
L_1=T_1x+y\quad\text{and}\quad L_2=T_2x+y,
\]
\clearpage\SourceLeaf{13}\HistoricalHead{6}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent from which he
\[
x=\frac{L_1-L_2}{T_1-T_2},\qquad y=L_1-T_1\,\frac{L_1-L_2}{T_1-T_2}
\]
\noindent calculates. In doing so he does not take into account that the values \(x\), \(y\) are obtained from two different series of observations and are therefore not the same in both equations, apart from the fact that the weights are not taken into consideration.

\textsc{Gauss}, although \textsc{Lambert} had obtained a satisfactory result, felt the lack of a fixed principle and, starting from considerations of expediency, arrived at his method.

Possibly some remarks of \textsc{Lambert}, whose manner of writing is not without a stimulating effect, also influenced his train of thought. \textsc{Lambert} already distinguishes the regular and the accidental errors and deals only with the latter, which he calls unavoidable. Of them he states that equally large deviations to both sides are equally possible, that the smaller errors are more frequent, the larger ones rarer, and that a curve which has the probabilities (which he designates as possibilities) as ordinates is similar to itself on both sides (symmetric); the middlemost ordinate (at the origin) is the largest, the curve has a point of inflection on each side, and at the extremes the axis of abscissas is its tangent. If it is further added that \textsc{Lambert} regards the errors as quantities of the first order, whose dignities (powers) can be neglected, and accordingly uses differential formulas for the relations between different errors, then the most essential points that come into consideration have been brought together.

In a lecture notebook on the method of least squares from the winter semester 1852/53, worked out after \textsc{Gauss}'s lectures, the path is indicated by which he arrived at a criterion for the imperfection of a series of observations. He there set up as perfect a series in which all observations are free of error. He rejected the sum of the absolute values of the errors as a measure of the imperfection: 1. because mathematical unity and purity would thereby be contradicted, 2. because the different distribution of the errors would thereby be left out of account, 3. because this principle would in many cases give no decision, 4. because the
\clearpage\SourceLeaf{14}\HistoricalHead{7}{R}{THE METHOD OF LEAST SQUARES.}
\noindent application of the method would be attended with difficulties and 5. because the surplus observations would come into consideration only insofar as they contributed to the decisive choice\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. \textsc{Dedekind}, \textit{Gauss in seiner Vorlesung über die Methode der kleinsten Quadrate.} Festschrift der Königl. Gesellschaft der Wissenschaften zu Göttingen. Berlin 1901, S. 50. On 1. \textsc{Gauss} expressed himself frequently, e.g. in the notice of the \textit{Theoria Combinationis} of 26 February 1821 in the Göttingische gelehrte Anzeigen, Werke IV, S. 97. On 2. he remarks that it would, e.g., make no difference whether an error was made twice, or whether once the error twice as large and the other time the error 0 had been made, in which case evidently the latter observation would be worse. In 3. it would depend, when only one unknown quantity occurs, on whether the number of observations is even or odd. In the latter case the middle one of the observed values would represent the smallest imperfection, while in the other case the same imperfection of the observations would result, whatever value between the two middle ones of the observed values arranged by size one assumes as the true or most accurate one. On 4. cf. Werke VIII, S. 143; the difficulty would also consist in the fact that the errors would have to be introduced into the calculation without regard to their signs. On 5. cf. \textit{Theoria motus}, Art. 186.}\endgroup. None of these defects attached to the principle of representing the imperfection by the sum of the even powers, among which the squares, as the simplest, deserved preference.

According to a remark in the same notebook, \textsc{Gauss} expressly said that he had arrived at his method in the way in which he had presented it. With the exception of the weights and their application, he had already worked everything out in 1795, so that he could apply the method for his private use.

On 17 June 1798 \textsc{Gauss} wrote in his \textit{diary}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. Werke X 1, S. 533 [88].}\endgroup: “The calculus of probability defended against Laplace”. This remark probably referred to the content of a treatise by \textsc{Laplace} in the memoirs of the French Academy of 1789\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Histoire de l'Académie des Sciences, Année 1789, Paris 1793 avec les Mémoires de Mathématique et de Physique pour la même année, tirés des registres de cette Académie (VIII. \textit{Sur les degrés mesurés des Méridiens et sur les longueurs observées du pendule} etc.)}\endgroup. The adjustment procedure given there rests, as \textsc{Gauss} also mentions in the \textit{Theoria motus} (Art. 186 Werke VII, S.254), on a principle introduced by \textsc{Boscovich}, namely to make the sum of the positive and of the negative errors equal to each other and as small as possible. \textsc{Boscovich} first treated this in the work furnished by him with explanations and notes: “\textit{Philosophiae recentioris a Benedicto Stay versibus traditae libri X cum adnotationibus et supplementis P. Rogerii Josephi Boscovich}”
\clearpage\SourceLeaf{15}\HistoricalHead{8}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent in writing\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Bd. II, S. 420---425, Rom 1760.}\endgroup. When then in the year 1770 a French translation (written by the Jesuit P. \textsc{Hugon}) of his report on the measurement of a degree in the Papal States, “\textit{De litteraria expeditione per pontificiam ditionem 1755}”, appeared in Paris under the title “\textit{Voyage astronomique et géographique dans l'état de l'église}”, his method was included there (S. 501---512). Besides the example treating five selected arcs of degree measurement at the first-mentioned place, the French edition contains an application to nine arcs, and in the same year \textsc{Boscovich} published a determination of a comet's orbit in which the procedure served for deriving the orbital elements\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde edited by \textsc{Fr. von Zach} II, S. 306, 1800.}\endgroup. There is, however, no basis for the assumption that \textsc{Gauss} knew the works of \textsc{Boscovich}. Later this adjustment procedure, as the last and preferred of three different ones, was included in the \textit{Mécanique céleste} (tome II, livre III, 1799) of \textsc{Laplace} and used there.

\textsc{Gauss} later, with reference to the diary note, mentioned once more to \textsc{Olbers}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{G.-O. Nr. 255, Werke VIII, S. 140.}\endgroup{} that in June 1798 he had demonstrated the incompatibility of \textsc{Laplace}'s method with the principles of the calculus of probabilities. At the same time one may take this date as the one at which \textsc{Gauss} arrived at the justification of his method by the calculus of probabilities, with the assumption of the arithmetic mean as an axiom\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{This agrees with the statement in a set of lecture notes in which (though probably erroneously) 17 June 1797 (instead of 1798) is named as the date on which this justification arose.}\endgroup.

\textsc{Gauss} also comments on this in a letter to \textsc{Laplace} of 30 January 1812: »I have made use of the method of least squares since the year 1795, and I find in my papers that the month of June 1798 is the time when I adapted it to the principles of the calculus of probabilities. A remark about this is found in a diary which I have kept on my mathematical occupations since the year 1796 and which I showed to Mr. v. \textsc{Lindenau} in these days. However, my \textls[120]{frequent} applications of this method date only from the year
\clearpage\SourceLeaf{16}\HistoricalHead{9}{R}{THE METHOD OF LEAST SQUARES.}\HistoricalFoot{X\,2 Abh. 1.}{2}
\begingroup\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent 1802, from which time on I then used it, so to speak, every day in my astronomical calculations on the new planets«\footnote{The wording of the letter, which is written in French, is found in Werke X\,1, S. 373.}.

In the spring of 1799 \textsc{Gauss} made the already mentioned application of his method to \textsc{Ulugh Beigh}'s table of the equation of time\footnote{A slip of paper with the essential results of the calculation relating to this, which \textsc{Gauss} had mislaid, was later found again and is extant in his posthumous papers. Cf. on this Werke X\,1, S. 445 and XI\,1.}. For the first time, however, something about it was published in print in a note of 24 August 1799 in \textsc{Zach}'s Allgemeine geographische Ephemeriden (Bd. IV, S. 378, Werke VIII, S. 136), where \textsc{Gauss} corrects a misprint in the summary given by \textsc{Zach} of the results of the measurement of the degree of latitude between Dünkirchen and Barcelona (loc. cit., S. XXXV). He used his method to calculate the ellipse from the four measured parts of the meridian arc\footnote{Cf. Werke VIII, S. 136---137.}.

The discovery of Ceres on 1 January 1801 had led \textsc{Gauss} to occupy himself with the orbit determination of the new celestial body, which he repeated several times on improved foundations. The ephemeris which he obtained from his elements VI led to the rediscovery of the planet. Now, as the observations increased in number, there arose for him, besides the problem of finding the orbit that satisfies the three given observations, the further demand of improving the orbit found in such a way that the sum of the squares of the differences between the calculation and the whole stock of observations becomes as small as possible, and it is precisely for this that the method of least squares serves\footnote{While the systems of elements V and VI were again based on three observations, \textsc{Gauss} seems to have applied the method of least squares first for system VII, certainly for VIII (see Werke VIII, S. 140), around February 1802; for \textsc{Zach} writes that \textsc{Gauss} now wished to fit his elements as exactly as possible to the available observations, and \textsc{Gauss} himself says that they represent all the Palermo observations as exactly as possible. Cf. Werke VI, S. 207.}.

\textsc{Gauss} was now repeatedly urged to make his method known; but not in order to keep it secret, rather in order to arrive at complete clarity about its justification, he hesitated over its publication, since he had an aversion to putting preliminary results into print\footnote{He calls it, e.g., his »principle of \textls[120]{not} throwing individual theorems before the public before he has a proper opportunity to develop them appropriately« (G.-G. 13. 12. 1837).}.
\clearpage\endgroup
\clearpage\SourceLeaf{17}\HistoricalHead{10}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent In the year 1805, however, and especially in the following winter, he began to work out the \textit{Theorie der Bewegung der Himmelskörper}, which he completed in 1806 in the German language. The political situation of Germany and his own circumstances, which after his marriage in the year 1805 and before the move to Göttingen (1807) were insecure and unsettled, disturbed his work in many ways, and in addition the difficulty of finding a publisher delayed the printing, until in 1807 \textsc{Perthes} undertook the publication on condition that it be written in the Latin language.

Thus it came about that the little work on the calculation of the orbits of comets published by \textsc{Legendre} in 1806\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{A. M. \textsc{Legendre}, \textit{Nouvelles méthodes pour la détermination des orbites des comètes avec un supplément contenant divers perfectionnemens de ces méthodes et leur application aux deux comètes de 1805.} Paris 1806.}\endgroup, which contains the Méthode des moindres carrés, appeared earlier than the first presentation of the method of least squares given by \textsc{Gauss} in the \textit{Theoria motus corporum coelestium} (Liber II, Sectio III) (Werke VII, S. 236)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Cf. on the various occasions on which \textsc{Gauss} crossed paths with \textsc{Legendre}, \textsc{Stäckel}, \textit{Gauss als Geometer}, Werke X\,2, S. 20, footnote 5).}\endgroup. But while \textsc{Gauss} had at this time already found the justification by the calculus of probabilities\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{In the Theoria motus the law of errors named after \textsc{Gauss} is set up, which was also developed in 1808 by \textsc{Adrain} from a different assumption.}\endgroup, under the assumption of his law of errors and of the arithmetic mean now following from it as a principle, \textsc{Legendre} proceeded only from considerations of expediency, with reference to statical analogies\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{\textsc{Legendre} adds the following remark to the determination of a parabolic orbit of a comet from three observations by his method of indeterminate corrections:\par »One must then, when all the conditions of the problem are suitably expressed, determine the coefficients in such a way that the errors are made as small as possible. The method which seems to me the simplest and most general for this purpose consists in making the sum of the squares of the errors a minimum. One then obtains as many equations as there are unknown coefficients, whereby the determination of all the elements of the orbit is achieved. Since the method, which I call the method of least squares, may perhaps be of great use in all questions of physics and astronomy where it is a matter of obtaining from observation the most exact results that it can furnish, I have added particular details in the appendix (S. (74)---(75)) and given an application to the measurement of the meridian in France«.\par In this appendix \textsc{Legendre} makes the following statements:\par »If the number of (linear) equations exceeds that of the unknowns, an arbitrariness necessarily arises in the distribution of the errors, and one must not expect that all hypotheses will lead to exactly the}\endgroup.
\clearpage\SourceLeaf{18}\HistoricalHead{11}{R}{THE METHOD OF LEAST SQUARES.}\HistoricalFoot{}{2*}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent same results; but one must carry it out in such a way that the extreme errors, without regard to their signs, are enclosed within limits as narrow as possible.\par\indent Of all the principles that one can propose for this, the most general, most exact and most easily applicable, in my opinion, is the one that makes the sum of the squares of the errors a minimum. By this a kind of equilibrium is established among the errors, which prevents the extreme ones from prevailing and is very well suited to revealing the result of the system of equations that comes closest to the truth«.\par\indent After he has then indicated in what way the equations of the minimum (i.e. the normal equations) are formed, he points out that the arithmetic mean is the simplest case of the method. He then continues:\par\indent »In the determination of a point \(x\), \(y\), \(z\) in space, for whose coordinates \(a'\), \(b'\), \(c'\); \(a''\), \(b''\), \(c''\); \(\ldots\) have been found by different observations, the square of the distance for the first observation is
\[
(a'-x)^2+(b'-y)^2+(c'-z)^2;
\]
\noindent from all \(n\) observations one obtains for the minimum of the sum of the squares of the distances
\[
x=\frac{\int a}{n},\quad y=\frac{\int b}{n},\quad z=\frac{\int c}{n},
\]
\noindent from which one sees that the center of gravity of the system has the following general property:\par\indent \textls[120]{If one divides the mass of a body into equal molecules, sufficiently small to be regarded as points, then the sum of the squares of the distances of the molecules from the center of gravity is a minimum.}\par\indent One sees, therefore, that the method of least squares in a certain way reveals the center around which all the results obtained by experience can be arranged in such a way that they depart from it as little as possible.«}\endgroup
The mention of this work in the »Monatliche Correspondenz« (Bd. XIV, S. 70) did not induce \textsc{Gauss} to become acquainted with it, because in his method of orbit determination he wished to remain entirely within the chain of his own ideas. He learned, however, from a remark by \textsc{Lalande} that that method was contained in it, and he soon suspected that it agreed with his principle. How far the feeling of wounded vanity at the priority of \textsc{Legendre}'s publication lay from \textsc{Gauss}, how he rather, in his own words, worked for the sake of the matter and not for his own sake, and that he was, as \textsc{Zimmermann} praised him, a very noble-minded and disinterested young man: of this the transfer of the designation used by \textsc{Legendre} to his own invention is a visible testimony.

On 25 November 1810 \textsc{Gauss} presented to the Society of Sciences in Göttingen the \textit{Disquisitio de elementis ellipticis Palladis} (Werke VI, S. 1), in which he sets up the reduced normal equations and thereby at the same time introduces the notation of the algorithm named after him\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. \textsc{Helmert}, \textit{Die Ausgleichsrechnung usw.} 2. Aufl. 1907. S. 120.}\endgroup{}, and also gives the value for the minimum of the sum of the squares of the errors.
\clearpage\SourceLeaf{19}\HistoricalHead{12}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent In the year 1816 there then followed an essay: »\textit{Bestimmung der Genauigkeit der Beobachtungen«} in the Zeitschrift für Astronomie und verwandte Wissenschaften of \textsc{Lindenau} and \textsc{Bohnenberger}, Bd. I, S. 185 (Werke IV, S. 109), in which \textsc{Gauss} teaches how to find the probable error from a sufficient number of actual errors of observation and, for comparison, also derives it from other sums of powers of true errors of observation.

\textbf{3. Second justification.} Meanwhile \textsc{Laplace}, in the \textit{Théorie analytique des Probabilités}, which first appeared in 1809, had proved that among all linear combinations that one can form with the error equations\footnote{The designation »error equations«, which has become customary especially through W.\,\textsc{Jordan} (\textit{Handbuch der Vermessungskunde}, Vol. I: \textit{Ausgleichungsrechnung} 4. Aufl. 1895, S. 41) and F. R. \textsc{Helmert} (loc. cit. S. 39), already occurs in \textsc{Gauss} (Werke V, S. 632 and IX, S. 290).} the one that is called the method of least squares is the most advantageous in the sense that it yields values for which the smallest possible errors\footnote{By this \textsc{Laplace} means the smallest average error, i.e. the average value of all the errors taken positively.} are to be feared, and this without regard to the form of the law to which the error of the individual observation is subject. His investigation, however, was restricted to two unknowns; he also assumed that positive and negative errors of equal magnitude are equally probable and that the same law of error, though an arbitrary one, holds for all observations, and he assumed moreover that the number of observations is infinitely large, so that it remained entirely in the dark what is to be done with a moderate number of observations.

On 23 January 1812 \textsc{Gauss} received several small papers by \textsc{Laplace} on this subject, which seemed to him to contain much of interest\footnote{G.-O. Nr. 255. Perhaps reference is made here to the first of the papers that appeared as »Additions par M. le Cte. \textsc{Laplace}«: \textit{Du milieu, qu'il faut choisir entre les résultats d'un grand nombre d'observations} in the Connaissance des Tems ou des mouvemens célestes, à l'usage des astronomes et des navigateurs pour l'an 1813; publiée par le bureau des longitudes; Paris, juillet 1811; p. 213---223, in which \textsc{Laplace} refers to a more detailed treatment in his forthcoming work on probabilities.}. Whether \textsc{Gauss} was thereby partly induced to seek a basis other than the one applied in the \textit{Theoria motus} must remain undecided. He himself, apart from the passages of his publications to be mentioned presently, later expressed himself in a letter to \textsc{Bessel} of 28 February 1839 (G.-B.
\clearpage\SourceLeaf{20}\HistoricalHead{13}{R}{THE METHOD OF LEAST SQUARES.}
\noindent Nr. 176) in the following way: »That I later dropped the metaphysics applied in the \textit{Theoria motus corp. coel.} for the method of least squares happened chiefly also for a reason that I myself have not mentioned publicly. For I must in every way consider it less important to determine that value of an unknown quantity whose probability is the greatest, which after all always remains only infinitely small, than rather that value by holding to which one has the least disadvantageous game; or, if \(fa\) denotes the probability of the value \(a\) for the unknown \(x\), it matters less that \(fa\) become a maximum than that \(\int fx\,.\,F(x-a)\,dx\), extended over all possible values of \(x\), become a minimum, where for \(F\) a function is chosen that is always positive and for larger arguments always becomes larger in a suitable manner. That one chooses the square for this is purely arbitrary, and this arbitrariness lies in the nature of the matter. Were it not for the known, extraordinarily great advantages that the choice of the square affords, one could choose any other function satisfying those conditions«\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VIII, S. 147.\quad Cf. Werke IV, S. 97.}\endgroup.

\textbf{4. Third justification.}\quad When \textsc{Gauss} on 15 February 1821 presented to the Royal Society the treatise: »\textit{Theoria combinationis observationum erroribus minimis obnoxiae}, \textit{pars prior}« (Werke IV, S. 1), he had arrived at the third kind of justification, of which he stated on various occasions that in his conviction it was the exclusively sole admissible connection with the calculus of probability\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. G.-\textsc{Sch}. Nr. 955, Werke VIII, S. 147.}\endgroup.

In the author's own notice in the Göttingische gelehrte Anzeigen of 26 February 1821\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Werke IV, S. 95.}\endgroup{} \textsc{Gauss} expressly points out at the end that he had started from a point of view similar to that of \textsc{Laplace}, but had fixed the concept of the mean error to be feared\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{\textsc{Laplace} speaks of the mean value of the error to be feared at most.}\endgroup{} in a different way, and, as it seemed to him, one already more natural in and of itself, and that he hoped that the friends of mathematics would see with pleasure how the method of least squares, in its new justification given here,
\clearpage\SourceLeaf{21}\HistoricalHead{14}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\noindent appears generally as the most expedient combination of the observations, not only approximately but with mathematical rigor --- whatever the function for the probability of the errors may be, and whether the number of observations be large or small.

On 2 February 1823 \textsc{Gauss} presented to the Society a continuation of his investigations under the same title as \textit{pars posterior} (Werke IV, S. 27). He made his contemporaries acquainted with its content through a notice in the Göttinger gelehrte Anzeigen of 24 February 1823 (Werke IV, S. 100). Besides the procedure for determining the weights of all the unknowns, there are also treated the problems of obtaining the changes in the final results without repeating the entire work of elimination, when an observation not yet taken into account is added, and when the weight of an observation already used is changed.

If one may suppose that \textsc{Gauss} was led to these problems by his geodetic activity, the examples in the lecture presented to the Society on 16 September 1826 as \textit{Supplementum theoriae combinationis observationum erroribus minimis obnoxiae} (Werke IV, S. 104) show that the theory of conditioned observations treated there was a fruit of his occupation with the arc measurement. In the Göttingische gelehrte Anzeigen of 25 September 1826 (Werke IV, S. 107) he emphasizes this once more expressly: »Trigonometric measurements belong quite especially to the field where the calculus of probability finds application, and in particular finds application in that form which is developed in the present treatise«.

On this occasion \textsc{Gauss} also pointed out a property of the method of least squares that does not concern its mathematical side but touches upon the moral sphere, in that it has prevented, with ever growing success, the reprehensible practice of selecting and excluding observations, whether from unfamiliarity with the true principles of a correct theory or from the secret wish to give the measurements the appearance of greater accuracy\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup).\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Cf. \textsc{Gaede}, \textit{Beiträge zur Kenntniss von Gauss’ praktisch-geodätischen Arbeiten}, Zeitschrift für Vermessungswesen 1885, S. 53.}\endgroup
\clearpage\SourceLeaf{22}\HistoricalHead{15}{R}{THE BEGINNINGS OF GEODETIC ACTIVITY SINCE 1796.}
\textbf{5. Dissemination.} It was in geodesy, above all with regard to the variety of its applications, that the method of least squares first found acceptance. At first it did not achieve this through the original works of \textsc{Gauss}; rather, it first required an introduction by his pupils to make the new field accessible to wider circles. \textsc{Johann Franz Encke}'s treatises on the method of least squares in the Berliner Astronomische Jahrbücher of 1834, 1835, 1836, the \textit{Grundzüge der Wahrscheinlichkeitsrechnung} of \textsc{Gotthilf Hagen} (1837), and \textsc{Christian Ludwig Gerling}'s \textit{Ausgleichungsrechnungen der praktischen Geometrie} (1843) brought it into general use, and for geodesy in particular the \textit{Handbuch der Vermessungskunde} of \textsc{Wilhelm Jordan} later exerted a beneficial influence\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The history of the new science does not belong within the framework of the biographical portrait of \textsc{Gauss}; \textsc{Hansen}, \textsc{Andrae}, \textsc{Schreiber}, \textsc{Thiele}, \textsc{Helmert}, \textsc{Krüger} have built further on the \textsc{Gauss}ian foundation. --- A German edition of the »Abhandlungen zur Methode der kleinsten Quadrate« by \textsc{Carl Friedrich Gauss} (Berlin 1887) was prepared by \textsc{Börsch} and \textsc{Simon}. Besides the treatises mentioned and their notices, it contains the paper in the Astronomische Nachrichten (Bd. V, S. 227): Chronometrische Längenbestimmungen (1826) and the Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona durch Beobachtungen am \textsc{Ramsden}schen Zenitsektor (1828, Werke IX, S. 1). A French translation had already appeared earlier: \textsc{Gauss}, \textit{Méthode des moindres carrés;} Mémoires sur la combinaison des observations; traduits par J. \textsc{Bertrand}. Paris 1855.}\endgroup.

\begin{center}\rule{6em}{0.4pt}\end{center}

\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-22b}{}\HistoricalHead{15}{R}{THE BEGINNINGS OF GEODETIC ACTIVITY SINCE 1796.}
\begin{center}\textbf{Section II.\quad The Beginnings of Geodetic Activity since 1796.}\end{center}

\textbf{6. A problem of practical geometry.} According to a remark made by \textsc{Gauss} to \textsc{Gerling}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Letter of 22 November 1841.}\endgroup{}, his occupation with a quite peculiar question falls in the years between 1796 and 1801. It is true that it concerns the so-called \textsc{Pothenot}'s problem of practical geometry: to find the position of a point from the angles measured at it between three other points of exactly known position, a problem that tends to hold a special charm for young mathematicians, not least because of the limiting case of the »dangerous circle«, which makes the computation impossible;
\clearpage\SourceLeaf{23}\HistoricalHead{16}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent but \textsc{Gauss} took into view the entirely different physical possibility, probably never yet considered before his investigation of it became known, namely under what condition the angles assumed between the three given points can or cannot have been measured. This consideration, which has no basis at all in measurements actually carried out, may thus become necessary, say, in the case of a slip of the pen in the observed numbers, and, with a frequent application of this method of determining points, which however cannot be assumed for \textsc{Gauss} at that time, could have been occasioned, say, by what would still be a strange oversight. It is more probable that the problem attracted \textsc{Gauss} as an elegant geometric problem, as the symmetry of the treatment and the juxtaposition of the two figures, which correspond to a transformation by reciprocal radii, seem to indicate\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. Werke VIII, S. 309---318, and \textsc{Galle}, \textit{Geodäsie,} Sammlung \textsc{Schubert} XXIII, Leipzig 1907, § 54, S. 209. \textsc{Gauss} later attained a particular elegance here (G.-G. 14. 1. 1842) by the use of complex quantities.}\endgroup.

7. \textbf{Geodetic note.} The first publication of a geodetic note has already been mentioned (S. 9); by applying the method of least squares to the four meridian arcs between Dünkirchen-Pantheon-Evaux-Carcassonne-Barcelona of the meridian of Paris alone (without regard to the degree in Peru), \textsc{Gauss} obtained the flattening 1/187 and, as the length of the whole quadrant, 2565006 moduli (double toises).

8. \textbf{Work for Lecoq\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\mdseries Cf. the essay on \textsc{Gauss}'s practical-astronomical work by M. \textsc{Brendel} in this volume.}\endgroup}. In the same year 1799 \textsc{Gauss} was in correspondence with the then Colonel \textsc{von Lecoq} in Preussisch-Minden, who had undertaken a survey of Westfalen for military purposes. From some letters of \textsc{Lecoq} to \textsc{Gauss} and from a letter of \textsc{Gauss} to \textsc{Lecoq}, at present preserved in the \textsc{Darmstädter} autograph collection of the State Library in Berlin\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Werke X 1, S. 540.}\endgroup{}, we learn more precisely what it was about. On 3 February 1799 \textsc{Lecoq} wrote from Minden: »Should I lack the time for the computation, or encounter difficulties that I cannot remove without your advice, then permit me to remind you of your kind promise«. On 3 March there then followed a direct request: »Since Your Honor has been so obliging as to offer to do astrono-
\clearpage\SourceLeaf{24}\HistoricalHead{17}{R}{THE BEGINNINGS OF GEODETIC ACTIVITY SINCE 1796.}\HistoricalFoot{XI\,2 Abh.\ 1.}{3}
\noindent mical computations, I request you kindly to take on those of the immersion and emersion of the last occultation of a star, of 26 February, which I observed here, and if possible to derive from them the longitude of Minden«. On 22 March \textsc{Lecoq}, together with his thanks for the computation of the occultation, again sent observations of lunar distances. In a subsequent letter he writes: »I have now sent my entire computation, and as much as I have received of yours, to Mr. v. \textsc{Zach} and requested him to decide which seems to him the more correct«. \textsc{Lecoq} mentions that \textsc{Gauss} had evidently used formulas of his own for lunar distances instead of \textsc{Bohnenberger}'s. In a later letter of 29 April he asks \textsc{Gauss} for his opinion and advice on the computation of some azimuths.

The letter of \textsc{Gauss} mentioned above (dated Braunschweig, 17 April 1799) first contains the results of his computations for the »true conjunction of the Moon and 8 Scorpii in mean solar time« from 3 observations in Paris, and from one each in Minden by \textsc{Lecoq}, in Göttingen by \textsc{Seyffer} and in Seeberg by \textsc{Zach}. To these he adds remarks on the good agreement of the immersions and emersions observed in Seeberg and Göttingen, and of the means at Paris and Seeberg, with the meridian differences of the stations. He then speaks of the deviations from the differences of longitude of Göttingen and Seeberg from Paris assumed until then, and continues: »Incidentally, the slight difference of \(7''\)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Gauss} means seconds of time.}\endgroup{} at Paris probably lies in the elements; I should like to have still more obss. of the occultation in order to determine from them the correction of the elements\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{By this a correction of the Moon's place is presumably to be understood.}\endgroup{}; principally from more distant places (e.g. from Wien); Göttingen and Gotha lie too close to each other --- but it is always remarkable that at the easternmost place, Gotha, a later [conjunction] follows from the immersion than from the emersion, at the westernmost, Paris, the latter gives a later one than the former, and at the middle one, Göttingen, the difference is 0. Incidentally, I shall also send the results of my computation at once to Mr. v. \textsc{Zach} and ask him, in case he receives further corr[esponding] obss., to send them to me at once as well«. At Minden he suspects an error of 1 minute. Then
\clearpage\SourceLeaf{25}\HistoricalHead{18}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent he adds something about the computation, on which the passage of this letter printed in Werke, Bd. X 1, S. 539 ff. gives information. \textsc{Gauss} evidently derived the formulas mentioned there independently, and in doing so no longer had in memory what he had found in books. With the computational example, carried out without error, he further remarks that in his own computations he makes use of many artifices\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. \textsc{Galle}, \textit{Gauss als Zahlenrechner}, Nachrichten der Königl. Gesellschaft der Wissenschaften zu Göttingen, Mathematisch-physikalische Klasse, 1917, S. 5/6.}\endgroup.

\textsc{Lecoq} expressed his thanks to \textsc{Gauss} publicly (Monatliche Correspondenz, volume 8, page 139) with the testimony: »In the astronomical part Doctor \textsc{Gauss} has been of great use to me; his computations and letters have contributed much to my instruction«. Indeed \textsc{Gauss} had proved himself the teacher who completely mastered the problems from the theoretical side, even if he did not yet possess the practical experience to judge the uncertainty of the observations to which he applied seven-place logarithmic computations and on which he built far-reaching conclusions.

Like \textsc{Lecoq}, the Councilor of the Higher Court of Appeal v. \textsc{Ende} in Celle\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Died 1816 in Köln. He had set up a small observatory in Celle.}\endgroup{} had also formed the intention of traveling through the country astronomically, since in the whole Electorate of Hannover only 5 points (Göttingen, Hannover, Stade, Lilienthal and Celle) had been determined astronomically. He intended in particular to observe in Braunschweig and Wolfenbüttel, since he did not yet have knowledge of \textsc{Lecoq}'s determination of the polar altitude of Braunschweig. Here, as we shall see, \textsc{Gauss} came into contact with v. \textsc{Ende}.

\textbf{9. First observations and practical activities}. About the beginnings of the practical activity of \textsc{Gauss} we are little informed. From a remark to \textsc{Olbers} (G.-O. Nr. 46) of November 1802 it emerges that during his years of study in Göttingen he received no instruction at all in observing, although Professor \textsc{Seyffer}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textsc{Seyffer} was called from Göttingen to München in 1804 and in 1815, after the dissolution of the old observatory in München, took over the directorship of the royal topographical bureau. See also: \textit{Briefwechsel zwischen C. F. Gauss und W. Bolyai}, Leipzig 1899, S. 178.}\endgroup{}, who after \textsc{Tobias Mayer}'s death had been charged with the care of the observatory, had once called him his pupil. His own exercises had until then been limited to some observations with the mural quadrant and the
\clearpage\SourceLeaf{26}\HistoricalHead{19}{R}{THE BEGINNINGS OF GEODETIC ACTIVITY SINCE 1796.}\HistoricalFoot{}{3*}
\noindent reflecting sextant. That he nevertheless had a certain interest in observations at an early date is indicated by a letter to court councilor \textsc{Zimmermann}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{L. \textsc{Hänselmann}, \textit{Karl Friedrich Gauss} (1878), S. 36.}\endgroup{} of 24 December 1797, in which he mentions that an indisposition had cost him the observation of a lunar eclipse\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{On 4 December 1797.}\endgroup{}.

Only the prospect of an observatory seems to have given the impetus to a livelier practical activity; \textsc{Gauss} recognized with regret (G.-O. Nr. 46) that he was still quite inexperienced not only in observing, but also in drawing, in architecture and in the mechanical arts.

Professor \textsc{Pfaff} had expressed to State Councilor v. \textsc{Fuss} in Petersburg the wish that \textsc{Gauss} might obtain a position suited to his merits and inclinations, and had inquired whether a fitting position might not be open for him at the Academy. \textsc{Fuss} had thereupon proposed him in 1802 for the vacant post of the astronomer \textsc{Henry}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textsc{Henry} had previously worked at the Mannheim observatory and, after his departure from Petersburg, became known as chief of brigade and director of astronomical operations in the survey of Bavaria by the engineer-geographers. Monatl. Corr. VII, S. 358.}\endgroup{}, in case \textsc{Gauss} could resolve to combine practical astronomy with his eminent theoretical knowledge and to take over the observatory in Petersburg. He further mentions in this connection that he might presume an inclination toward observing on the part of \textsc{Gauss}.

His friends, in particular \textsc{Olbers}, succeeded in keeping \textsc{Gauss} from emigrating from Germany. \textsc{Karl Wilhelm Ferdinand}, of whom \textsc{Laplace} said in praise\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{L. \textsc{Hänselmann} loc. cit., S. 52.}\endgroup: »The Duke of Braunschweig has discovered more in his country than a planet: a superterrestrial spirit in a human body«, had long since become acquainted with the mathematical knowledge and merits of \textsc{Gauss} through the reports of Privy State Councilor v. \textsc{Zimmermann} (professor of mathematics, physics and natural history at the Collegium Carolinum in Braunschweig), and had not only once made it possible for \textsc{Gauss} to be admitted to this school through grants from the ducal privy purse, but now also, of his own accord, assured him a considerable improvement of his circumstances, without restricting his leisure by definite
\clearpage\SourceLeaf{27}\HistoricalHead{20}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent duties (G.-O. Nr. 8). At first there opened for \textsc{Gauss} the prospect of an observatory to be erected in Braunschweig with the assistance of v. \textsc{Zach}. \textsc{Gauss} had already once before (1799) turned to the latter with the request to be allowed to come to Seeberg, which \textsc{Zach}, however, had refused him\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{See M. \textsc{Brendel}, \textit{Über Gauss' praktisch-astronomische Arbeiten,} Werke XI\,2.}\endgroup). Now too, when \textsc{Gauss} had asked him for the loan of some instruments, v. \textsc{Zach} in a letter (of 21 February 1802) advised him, in a friendly but energetic manner, against occupying himself with practical astronomy, since he regarded \textsc{Gauss}' shortsightedness as an essential obstacle to it and pointed out the danger of sextant and solar observations to the eyes, as he had experienced himself. Moreover, \textsc{Gauss} would lose in practical astronomy precious time that he could employ a thousand times better and more usefully. He had so preponderant a talent for calculation that he ought to trade on that alone. Nevertheless he declared himself ready to lend him a sextant, an artificial horizon, a clock and a telescope.

With the small telescope belonging to the sextant \textsc{Gauss} then already in 1802 occasionally made time determinations for his pleasure, perhaps by the method indicated by \textsc{Olbers} (Mon. Corr., Volume III, S. 124) by means of disappearances of stars, which he found quite excellent.

\textsc{Gauss} also observed on 8 November 1802 in Braunschweig, with his slender means, the transit of Mercury across the solar disk with a two-foot achromat by \textsc{Baumann}\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{Monatliche Correspondenz, Volume VI, S. 570 and Werke VI, S. 231. In this place it is mentioned that \textsc{Gauss}, since no transit instrument was at his disposal, had to content himself with some single altitudes of the sun taken after 1 o'clock on an uncovered oil horizon for the time determination for the observation of the transit of Mercury, and that this was his first time determination of this kind. Besides for the observation of the egress, he also tried to use the telescope as a circular micrometer and took several differences of right ascension between Mercury and the center of the sun.}\endgroup).

\textbf{10. Prospect of the Göttingen observatory.} Soon, however, through the mediation of \textsc{Olbers}, there opened for him the prospect of being able to live wholly for astronomy in Germany in a manner that corresponded to his wishes and made his future secure. The circumstance that the Göttingen observatory, whose director he was to become, was not yet completed seemed to him precisely desirable, since in the interval he could first properly train himself as a practical astronomer
\clearpage\SourceLeaf{28}\HistoricalHead{21}{R}{THE BEGINNINGS OF GEODETIC ACTIVITY SINCE 1796.}
\noindent For this he considered the assistance of v. \textsc{Zach} indispensable, which, however, did not seem certain to him on account of the dissuasions of the Seeberg astronomer mentioned above.

\textsc{Gauss} pursued the preparations for his future profession with the perseverance and thoroughness peculiar to him. After he had already acquired, in the course of the year 1802, considerable practice in the ordinary observations with the sextant, so that he could hope to find his way well, by personal inspection, into the handling of other instruments too, he wished gradually to provide himself with a good stock of optical instruments. From a remark that he joined to his request to \textsc{Olbers} to help him in this, it appears at the same time, however, that he was not willing to sacrifice his whole time to practical occupations, that, as he expresses it on another occasion\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{G.-O. Nr. 48.}\endgroup), observing would serve him rather as a very pleasant change, but would not hinder him in theoretical work, since he loved this far too much. »Do not believe«, he writes\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{G.-O. Nr. 61.}\endgroup), »that such practical occupations will draw me away from speculation; it will always be with me as with a traveler to whom his homeland, after he has roamed about abroad for a time, has only become doubly dear.« But even if it may be evident from these utterances, especially at the beginning of his activity as an observer, that \textsc{Gauss} felt a different inner calling, the practical was nevertheless not merely a pleasant change for him, in a certain sense a substitute for other diversions foreign to him; rather, in everything he did he had a strong objective interest. Such tasks as others could well have carried out he undertook himself even when they were burdensome and perhaps exhausting for him, if he considered them useful and was convinced that they would otherwise not be carried out at all. Observations were for him the means of arriving at a definite knowledge, just as calculations and formulas were not an end in themselves for him, but the calculus was the garment in which he presented his thoughts on a subject. Through exact elaboration of the method, thorough investigation of the instrument and high exertion of attention he sought to obtain the greatest possible accuracy and certainty
\clearpage\SourceLeaf{29}\HistoricalHead{22}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent of the result, and he felt great inner satisfaction on reaching the goal he had set. The pleasure in observing for its own sake, or the wish to collect observations for the purpose of later use, recedes in the most brilliant period of his work; only later are there echoes in this direction, when he accumulated magnetic observations or when, at an advanced age, the contemplation of the lunar surface attracted him.

\textbf{11. Angle measurements near Braunschweig.} In the following years 1803—1805 we again see \textsc{Gauss} occupied with small measurements, which, to be sure, he for the time being regarded more as exercises and as an occasion for excursions into the surroundings of Braunschweig. They extended, for example, as far as the region of Broizen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Probably identical with the present railway station Broitzen, situated 5 km from Braunschweig on the line leading to Hildesheim.}\endgroup, where on an elevation he sighted all visible points. For the angle measurements he made use of the sextant lent to him by v. \textsc{Zach}. He was himself surprised at the great accuracy attained thereby, notwithstanding that, for want of an instrument for measuring altitudes, he could not reduce his angles to the horizon. Already at that time he was thinking of making more of his measurements: »I have the plan of one day covering the whole country with a triangulation network. A sufficient number of trigonometrically determined points, combined with its detail, must be able to serve for a good map«\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{G.-O. Nr. 61.}\endgroup, for the survey of the Braunschweig territory by Major \textsc{Gerlach} with the astrolabe and the chain, or even merely with plane table and pacing, could not come into consideration for a reliable map.

\textbf{12. Observations of powder flashes. Seeberg baseline.} An article by \textsc{Beigel} on the trigonometric survey in Bavaria in \textsc{Zach}'s Monatliche Correspondenz\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Band VII, Seite 354.}\endgroup{} attracted the attention of \textsc{Gauss}. \textsc{Beigel} hoped that Seeberg might be taken as the center of a comprehensive trigonometric measurement over a large part of Germany, and v. \textsc{Zach} remarked on this that this wish was already close to its fulfillment, about which he would soon make more precise details known. To an inquiry by \textsc{Gauss} relating to this, \textsc{Zach} answered only in riddles, but \textsc{Olbers} was able to
\clearpage\SourceLeaf{30}\HistoricalHead{23}{R}{THE BEGINNINGS OF GEODETIC ACTIVITY SINCE 1796.}
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{On the plan for the Royal Prussian trigonometric and astronomical survey of Thuringia and the Eichsfeld and the Ducal Saxe-Gotha arc measurement for the determination of the true figure of the Earth, compare Monatliche Correspondenz Band IX, Seite 3\,ff.}\endgroup
\noindent inform him that \textsc{Zach} had been asked by the King of Prussia to survey his newly acquired lands, and had accepted this on the condition that the survey could at least rival the latest English and French measurements. Furthermore, the Duke of Gotha had assumed the costs, in order to combine with it a great German arc measurement of 4 degrees of latitude and 6 degrees of longitude, and \textsc{Zach} intended to measure, in the summer of 1803, a baseline of 10\,000 toises in length in the meridian of Seeberg. »I am surprised«, writes \textsc{Olbers}, »that he has not yet reported anything detailed about it to you, since in what will concern theory in these measurements he is counting on your assistance«.

\textsc{Gauss} now soon came into contact with these works through the councilor of the Higher Court of Appeal v. \textsc{Ende}, who, as was already mentioned (cf. S. 18), was making determinations of latitude and longitude in Braunschweig and its surroundings. About v. \textsc{Ende} he once remarked to \textsc{Gerling}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Letter of 21. Febr. 1822. Cf. \textsc{Gaede}, \textit{Beiträge} S. 37, Anm. 85. Original report of 26. 1. 1831.}\endgroup{} that he was not an unskillful observer. The value of amateur observations with inferior instruments was, however, very slight for geography compared with what even a mediocre triangulation could achieve. Almost all the longitudes determined in 1803 by powder signals deviated from the results from \textsc{Müffling}'s triangles by more than could be attributed to the irregularities of the Earth. The polar altitude of the Brocken also came out from the triangles more than \(9''\) smaller than from \textsc{Zach}'s observations: »here, to be sure,« adds \textsc{Gauss} with a brilliant recognition of the true cause, »the Harz mountains, which still present such considerable masses to the south, while to the north there is nothing more, may well have contributed much«.

v. \textsc{Zach} was on the Brocken in August and from there gave signals almost daily for the longitude determinations\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Cf. \textsc{Egen}, \textit{Vorschlag zu einer neuen Methode der Zeitübertragung usw.} Astr. Nachr. Bd. 8, Nr. 171, S. 62\,f.}\endgroup, while the work in Braunschweig, Helmstedt and Wolfenbüttel had been entrusted to v. \textsc{Ende} and \textsc{Gauss}\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{In Braunschweig v. \textsc{Ende} observed with an \textsc{Arnold} chronometer of his own in his residence located in the Steinstrasse, \textsc{Gauss} in the south of the town in the garden of the merchant \textsc{Köppe} from the 9th}\endgroup.
\clearpage\SourceLeaf{31}\HistoricalHead{24}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{to the 18th of August. In Helmstedt both took corresponding altitudes of the sun in the garden of court councilor \textsc{Pfaff} on 19 August and in the evening recorded the Brocken signals. On 21 August the corresponding altitudes were measured at the inn Zum Erbprinzen. In Wolfenbüttel 16 pairs of altitudes of the sun were observed on 25 August in the pavilion of the Drost v. \textsc{Rodenberg}, and then the fire signals. Mon. Corr. X, S. 302--307, Werke XI\,1, S. 261.}\endgroup
\noindent \textsc{Gauss} determined the time from observations of the sun with a chronometer belonging to the Duke of Gotha, which \textsc{Zach} had sent to \textsc{Ende}; he also observed an occultation of a star in Braunschweig for the determination of longitude. Before \textsc{Zach} left the Brocken, \textsc{Gauss} traveled there from Braunschweig on 27 August 1803 and then accompanied him to Gotha, in order to take part, together with v. \textsc{Ende} and Professor \textsc{Bürg} from Wien, in the Seeberg baseline measurement. Only a part of it, about 2000 toises long, north of the observatory, was measured out and back; as is well known, the measurement of the whole line was never completed, and the unusable cannon barrels chosen to mark the endpoints were dug up after the battle of Jena, because it was forbidden to bury or hide weapons, so that, as \textsc{Gauss} once put it, the endpoints were lost in a truly Schilda-like manner (G.-O. Nr. 343).

At that time \textsc{Gauss} was pleased with the agreement of the measurements in the two directions, which after all reductions differed by only a quite insignificant trifle of a couple of lines. Later he became convinced that the measured length, but especially the inadequate connection of the triangulation network, led to triangle sides that were too small. For three months he was a guest of the Seeberg observatory, where manifold occupations fragmented his time and did not permit significant theoretical works. On 7 December he then departed from Gotha with \textsc{Zach}, who came with him to Braunschweig for 10 days in order to select a suitable site for the observatory projected there, and he indeed found one in the former powder magazine. But the construction of this observatory was never to come about.

Rather, the preparations for the construction of the Göttingen observatory were already beginning. In April 1803 the observator \textsc{Harding} from Lilienthal had also come to the Seeberg observatory, since he had been commissioned to lay down the meridian line of the new observatory in Göttingen and for this purpose wished to request from \textsc{Zach}, besides a chronometer, advice on its execution according to a method which \textsc{Zach}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Mon. Corr. XXV, Seite 544.}\endgroup{} had indi-
\clearpage\SourceLeaf{32}\HistoricalHead{25}{R}{THE BEGINNINGS OF GEODETIC ACTIVITY SINCE 1796.}\HistoricalFoot{XI\,2 Abh.\,1.}{4}\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent cated. Presumably this journey brought about the first personal meeting of \textsc{Gauss} with the colleague 12 years older than he\footnote{G.-Sch. Nr. 459.}, to whom (according to the certificate of appointment of 25 July 1807) the direction of the Göttingen observatory was entrusted together with him. This peculiar relationship to a man whom \textsc{Gauss} from the beginning regarded, and had to regard, as a skillful, diligent, obliging and modest \textls[120]{assistant}\footnote{G.-O. Nr. 114.} certainly contributed to the fact that frictions did not fail to occur, however friendly the position of the two was at first\footnote{Monatliche Correspondenz, Band 28, S. 501. When \textsc{Harding} had discovered the planet Juno in Lilienthal in July 1804, \textsc{Gauss} observed it with a reflecting telescope by \textsc{Short}.}, and however fairly \textsc{Gauss} also judged him later. Especially at the time of the arc measurement work this relationship embittered \textsc{Gauss}'s life, and the feeling of not being entirely blameless himself\footnote{According to remarks by \textsc{Encke} in letters to \textsc{Gerling} of 3 August and 4 September 1821.} was not without influence on this.

In the year 1804 v. \textsc{Zach} began publications on the arc measurement, of which the Seeberg baseline had formed the beginning. In them he proposed the acquisition of a zenith sector, although two excellent \textsc{Borda} repeating circles were available for the determination of the difference of latitude of the endpoints of the meridian measurement, and although such a circle, as \textsc{Zach} puts it, »entirely dispenses with the plumb bob, and consequently the effect of the attraction of the mountains on it is entirely eliminated«\footnote{Monatliche Correspondenz, Band 9, 1804, S. 106.}. A zenith sector would, apart from other uses, be of a new utility in the arc measurement, because with it, in combination with the \textsc{Borda} circle, one could ascertain the immediate attractions of the Thuringian and the Harz mountains. \textsc{Gauss} immediately recognized the error of these statements and wrote to \textsc{Olbers}: »I would have wished that the statement, as though only the plumb line on the zenith sector were affected by the attraction of the mountains (and not the spirit level on the \textsc{Borda} circle), had not been made«. (G.-O. Nr. 81).

\textsc{Gauss} also expressed himself to \textsc{Olbers} about the observations in which he had taken part. He was satisfied with the accuracy of the differences of longitude obtained by the powder signals, although differences of
\clearpage\SourceLeaf{33}\HistoricalHead{26}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent 5 seconds of time occurred, since no greater accuracy could be expected in view of the errors of observation. He was especially pleased that the result for the observation site in Braunschweig agreed to within a second with his computation of the difference of longitude with respect to the Brocken from the sufficiently well-known difference of latitude and the azimuth of the Brocken observed by him in Braunschweig. One may suppose that \textsc{Gauss} applied for this the formula\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Cf. \textit{Untersuchungen über Gegenstände der höheren Geodäsie.} First Treatise. Art. 17. Werke IV, S. 287.}\endgroup{} later set up in the solution of the principal problem for the sphere:\enspace \(\mathrm{tang}\,l=\sin b\,\mathrm{tang}\,T\sec\,(B-b)\), where \(l\) and \(b\) denote the differences of longitude and latitude, here \(T\) the azimuth and \(B\) the latitude in Braunschweig.

His interest in this work is also revealed by the fact that he computed, for his own pleasure, most of the observations made by Lieutenant Freiherr v. \textsc{Müffling}. v. \textsc{Müffling}, 2 years older than \textsc{Gauss}, had already taken part in 1797---1802 in the trigonometric survey of Westphalia for the \textsc{Lecoq} map and had now joined \textsc{Lindenau} in the baseline measurement. With two other assistants he then traveled all over Thuringia on \textsc{Zach}'s commission and measured with the theodolite the angles between all visible church towers etc. at a very large number of stations. \textsc{Gauss} connected this triangulation with the sextant to the measured part of the baseline, and his computation gave him a multitude of places from the Brocken into the Franconian Circle, which in his opinion were determined accurately enough for the needs of a map.

Even a short stay in the small »paradisiacal« spa town of Rehburg, about 35 km from Hannover (\textsc{Olbers} gives only 3 miles), where \textsc{Olbers} was often accustomed to strengthen his health with lukewarm baths and Driburg water, and where \textsc{Gauss} visited him for a few days in August 1804, was used by the two friends to measure some angles between Hannover, Brocken and Minden, from whose approximately known geographical position \textsc{Gauss} computed the longitude and latitude of the Georgplatz (a small hill\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{According to information from Professor \textsc{Oertel} in Hannover.}\endgroup) in Bad Rehburg) and demonstrated the inaccuracy of the \textsc{Güssefeld} map. Perhaps at that time he entered the peculiar computational procedure into his logarithm-
\clearpage\SourceLeaf{34}\HistoricalHead{27}{R}{THE BEGINNINGS OF GEODETIC ACTIVITY SINCE 1796.}\HistoricalFoot{}{4*}
\noindent table, the procedure that is printed in Werke IX, S. 238\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{And perhaps also Werke IX, S. 223, Note 2.}\endgroup. These measurements were also of interest to him insofar as Hameln had until then been regarded as the westernmost point from which the Brocken could be seen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Communications concerning the visibility of the Brocken seem to have been of interest to \textsc{Gauss} later as well, cf. G.-\textsc{Sch.} Nr. 318.}\endgroup. \textsc{Zach} received the discovery of the Brocken at Rehburg with great interest and invited \textsc{Gauss}, when the powder signals on the Brocken were repeated in the spring of 1805, to take on the determination of Rehburg, while he himself intended to observe on the Keulenberg near Dresden\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{The Keulenberg (Augustusberg), 443 m high, is located near Königsbrück in the Pulsnitz valley. There in 1803, although the Brocken itself is not visible, the powder flashes were nevertheless perceived.}\endgroup{}. \textsc{Gauss} had himself considered it desirable that corresponding observations should also be made by practiced observers at several more distant points, such as Hameln, in the Lüneburg territory, in the Alt-Mark etc., with the innkeeper on the Brocken to give powder signals. However, these plans seem not to have been realized.

\textbf{13. Contact with Epailly.} In the years 1803---1805 the French colonel \textsc{Epailly} directed the surveys in the occupied territory, and his triangles, especially in the southern part of the Electorate of Hannover, were later of great use to \textsc{Gauss} in the degree measurement for laying out his own triangulation network, though at times they also influenced its configuration unfavorably. The manner in which \textsc{Epailly}, who had at his disposal a large staff of engineers, mounted orderlies, wagons and horses, carried out his work is evident from his own report\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{In the possession of the Trigonometric Division of the Prussian Land Survey is a file on this triangulation. Its main component is a 55-page report by \textsc{Epailly}: »Compte rendu à Monsieur le Général de Brigade du Génie \textsc{Sanson}, directeur du dépot général de la guerre, par le chef de section, directeur du Bureau Topographique de l'armée d'Hanovre, des travaux faits à ce Bureau pendant l'an douze«; \textsc{Gauss} had this file, in particular the Compte rendu, in his hands, compare Werke, Band IV, S. 488 and G.-O. Nr. 427, S. 125.}\endgroup{} \textit{On the means of execution:} »in order to carry forward simultaneously the reconnaissance of the triangles, the arrangement and the erection of the signals and the observation of the angles, it was necessary. . . . . despite the cries and complaints of the peasants, to be able to cut down their woods mercilessly, to pierce windows in the roofs of their church towers, to make observatories there; it was necessary to be able to enjoy everywhere the right
\clearpage\SourceLeaf{35}\HistoricalHead{28}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\noindent of conquest and to have to fear neither refusal nor resistance anywhere; it was necessary that we be able to inspire awe, that even the signals we erected in the wildernesses be respected, where they have no other safeguard than fear.«

In 1805 \textsc{Epailly} also came to Braunschweig in order to take angles with a \textsc{Lenoir} circle on the Andreas tower. \textsc{Gauss} evidently used the opportunity to become acquainted with this work and the instruments, and in doing so he was surprised at the coarse graduation of the circle. He wished, on the other hand, for such a circle by \textsc{Troughton}. Otherwise we learn nothing about these measurements from \textsc{Gauss}, except that \textsc{Epailly} fell ill in Braunschweig.

In the following years his geodetic interests seem to have receded somewhat into the background. In 1805 \textsc{Gauss} married; in the following year his son Joseph was born, who was later to become his assistant in the degree measurement. The political events, which also affected the fate of the Georgia Augusta, occupied his mind a great deal, and the development and the worries of his own circumstances weighed on him. Yet none of this prevented him from gathering the most important fruits of his mind amid the unrest and the turmoil of war. In the astronomical field he composed at this time the \textit{Theoria motus corporum coelestium.}

\vspace{2\baselineskip}
\begin{center}\rule{8em}{0.4pt}\end{center}
\vspace{3\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-35b}{}\HistoricalHead{28}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\begin{center}\textbf{Section III.\quad The First Decade in Göttingen: 1807---1816.}\end{center}

\textbf{14. Azimuth of Clausberg, polar altitude of Freytagswerder.} Soon after his arrival in Göttingen, in November 1807, \textsc{Gauss}, in his endeavor, evident elsewhere as well, to put the fundamental determinations in first place\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{This is also evident in his astronomical works, in which from the outset he had in view the determination of the constants of the solar system. Compare C.~\textsc{Bruhns}, \textit{Johann Franz Encke.} Leipzig 1869. S. 31 (observations of the solstice 1814---15) and G.-Sch. Nr. 98, where arrangements with}\endgroup, seems to have made an azimuth determination at the observatory,
\clearpage\SourceLeaf{36}\HistoricalHead{29}{R}{THE FIRST DECADE IN GÖTTINGEN: 1807---1816.}
\noindent about which he remarks in a letter to \textsc{Olbers}\textsuperscript{1}): »Recently I have made a practical application of the method\textsuperscript{2}) of determining the altitude and azimuth of a terrestrial object by distances from the true sun and from the sun reflected in the mercury horizon; I find that it works quite excellently, and the observations of two days give results in very good agreement. Seen from the center of the observatory\textsuperscript{3}) the azimuth of Clausberg is \(220^0\,24'\,50''\). The direct solution of that problem rests on 3 spherical triangles, but I prefer a kind of indirect procedure. If two measurements of the distance from the true and from the reflected image of the sun are simultaneous (which one easily obtains by inter-

\medskip\noindent\rule{.25\textwidth}{.4pt}\par
\begingroup\small
\noindent\textsc{Nicolai}, \textsc{Soldner} and \textsc{Encke} for corresponding lunar observations for the determination of the differences of longitude between Göttingen and several observatories are mentioned, which (1820) had already been in progress for 5 months. In the same letter aberration and nutation tables computed by \textsc{Gauss} are mentioned.

\indent 1) G.-O. Nr. 207.

\indent 2) If \(OS=d\) and \(OS'=d'\) are the measured distances between the object \(O\) and the sun \(S\) and the sun \(S'\) reflected in the mercury horizon, and if further \(Z\) denotes the zenith, then in the triangle \(ZSS'\):
\[
ZS=90^0-h_1,\quad ZS'=90^0+h_2,\quad\text{angle }Z=a_2-a_1
\]
\noindent\begin{minipage}[t]{.63\textwidth}\setlength{\parindent}{1.2em}
\noindent if \(a_1\,h_1\) are the azimuth and altitude of the sun at the time of the first measurement, \(a_2\,h_2\) at the time of the second measurement. From this one obtains the other parts of the triangle \(SS'=\Delta\), and the angles at \(S\colon S+\alpha\) and at \(S'\colon\beta-S'\), for instance by the equations of art. 54 of the \textit{Theoria motus}.

Then one obtains the angles \(\alpha,\beta,\gamma\) of the triangle \(SS'O\) from the three sides \(d\), \(d'\), \(\Delta\).
\end{minipage}\hfill
\begin{minipage}[t]{.34\textwidth}\vspace{0pt}\centering
\begin{tikzpicture}[line width=0.8pt,scale=0.95]
\coordinate (Z) at (0.3,3.0);
\coordinate (S) at (-0.85,1.05);
\coordinate (O) at (1.55,1.15);
\coordinate (Sp) at (-0.55,0.0);
\coordinate (H) at (1.85,0.55);
\draw (Z) to[bend right=12] (S);
\draw (S) -- (Sp);
\draw (Z) -- (Sp);
\draw (Z) to[bend left=14] (O);
\draw (O) to[bend left=4] (H);
\draw (S) to[bend left=4] (O);
\draw (O) -- (Sp);
\draw[thin] (-1.15,0.55) -- (-0.8,0.55);
\draw[thin,dashed] (-0.8,0.55) -- (2.3,0.55);
\draw[thin] ([shift={(-80:0.25)}]S) arc[start angle=-80,end angle=0,radius=0.25];
\draw[thin] ([shift={(180:0.3)}]O) arc[start angle=180,end angle=215,radius=0.3];
\draw[thin] ([shift={(25:0.3)}]Sp) arc[start angle=25,end angle=100,radius=0.3];
\node[above] at (Z) {\textit{Z}};
\node[above left] at (S) {\textit{S}};
\node[above right] at (O) {\textit{O}};
\node[right] at (1.85,0.8) {\textit{H}};
\node[below] at (Sp) {\textit{S\('\)}};
\node at (-0.55,0.85) {\(\alpha\)};
\node at (1.1,0.95) {\(\gamma\)};
\node at (-0.25,0.5) {\(\beta\)};
\node[left] at (-1.1,0.6) {\textit{Horizon}};
\end{tikzpicture}
\end{minipage}

\indent With these, either from the triangle \(ZSO\), in which \(SZ=90^0-h_1\), \(SO=d\) and the included angle \(S\) are known, the angle at \(Z\), i.e. the difference \(A-a_1\) of the azimuth \(A\) of the object (and at the same time \(ZO=90^0-H\), the zenith distance of the object) and \(a_1\) of the sun, is computed, or from the triangle \(ZS'O\), in which \(ZS'=90^0+h_2\), \(ZS'O=S'\), \(S'O=d'\), \(Z=A-a_2\) (and \(ZO=90^0-H\)).

\indent If several distances from the sun and from its image have been measured alternately in close succession, one can obtain by interpolation distances \(d\) and \(d'\) that belong to the same position of the sun. One obtains \(\alpha\) or \(\beta\) from the three sides \(2h\), \(d\) and \(d'\) of the triangle \(OS'S\), and \(A-a\) (as well as \(H\)) from \(ZS=90^0-h\), \(OS=d\) and \(S=180^0-\alpha\) of the triangle \(ZSO\), or also from \(ZS'=90^0+h\), \(OS'=d'\) and \(S'=\beta\) of the triangle \(ZS'O\).

\indent 3) Here the old observatory is meant, where \textsc{Tobias Mayer} observed. It stood in the street Klein-Paris (now Turmstrasse) on an old fortification tower. \textsc{Gauss} lived at that time in the neighborhood, in the large house at the corner of Klein-Paris and the Kurze Strasse, where he also completed the \textit{Theoria motus}. Cf. W. \textsc{Schur}, \textit{Festschrift der K. Ges. d. Wissensch. zu Göttingen}, 1901, S. 128.
\endgroup
\clearpage\SourceLeaf{37}\HistoricalHead{30}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent polation, if several distances have always been measured alternately), the solution leads at once to very convenient formulas«.

\textsc{Harding} ceded to \textsc{Gauss} a new sextant which Dr. \textsc{Heineken} in Bremen had formerly owned and had left to him. With this 10-inch sextant by \textsc{Troughton}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The remark of \textsc{Gauss} in the paper \textit{Über eine Aufgabe der sphärischen Astronomie} in the Mon. Corr. of October 1808, Volume XVIII, S. 281, Werke VI, S. 131 seems to refer to this new sextant, mentioned in the letter of \textsc{Gauss} to \textsc{Olbers} of 19 April 1808 (G.-O. Nr. 207): »I myself own a 10-inch [sextant] by \textsc{Troughton} No. 420, which is otherwise excellent, but quite decidedly gives the angles from 100 to \(120^0\) too small by 50 to 60 or \(70''\)«.}\endgroup, for which \textsc{Repsold} was still to supply him a stand and which was in several respects better than the old one, \textsc{Gauss} intended in the summer of 1808, on joint excursions with \textsc{Harding}, to cover the region of Göttingen with triangles\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{The angle measurements near Göttingen are mentioned in 1821 in G.-O. Nr. 399, where \textsc{Gauss} recalls that in 1812 on the Hanstein he had determined the angles between Göttingen, Brocken and the Boineburg (two of \textsc{Müffling}'s points).}\endgroup.

The lack of larger instruments and good clocks before the completion of the new observatory, which was delayed until the year 1818, may also have occasioned the program paper published in 1808: \textit{Methodum peculiarem elevationem poli determinandi explicat D. Carolus Friedericus Gauss} (Werke VI, S. 37); with this method, which gives the time and latitude from the observed altitudes of two stars and the interval between the observations, the sextant and a mediocre clock could deliver good results. It did not require as many preparatory computations as the one published by him shortly before in \textsc{Zach}'s Mon. Corr. XVIII, S. 277 (Werke VI, S. 129): \textit{Über eine Aufgabe der sphärischen Astronomie}, in which three equal altitudes of stars are observed.

Connected with these efforts to obtain results as exact as possible with the simple instruments at his disposal is probably also a journey to Münden undertaken in August 1810, in which it was partly a matter of finding the influence of traveling on the rate of a chronometer. On this occasion \textsc{Gauss} determined, on the so-called Freytagswerder at the confluence of the Werra and Fulda, the polar altitude and the difference of longitude from Göttingen by means of the sun (the latter evidently by chronometer transport)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{On 19 and 20 February 1812 \textsc{Gauss} observed occultations of stars for the determination of the longitude of Göttingen (G.-\textsc{Sch.} Nr. 192).}\endgroup.
\clearpage\SourceLeaf{38}\HistoricalHead{31}{R}{THE FIRST DECADE IN GÖTTINGEN: 1807---1816.}
\textbf{15. Schumacher.\quad Invitation to participate in the arc measurement.} In the winter of 1808---1809 another activity began for \textsc{Gauss} through his lectures, toward which he felt an inner reluctance (G.-B. Nr.~143, cf. G.-\textsc{Sch}. Nr.~192 and Nr.~1076), particularly because it fragmented his time and so robbed him of independence, »the great watchword for intellectual work in depth« (G.-O. Nr.~596).\quad Nevertheless, into his old age he fulfilled this academic duty too with great conscientiousness, and the stimulation and instruction that his pupils thereby received and gratefully acknowledged (\textsc{Winnecke}, \textit{Festschrift zu Gauss' hundertjährigem Geburtstage.} Braunschweig 1877, S.~21) bear witness to the great success of precisely this activity as well.

\textsc{Gauss} took more pleasure, to be sure, in instructing such men as came to Göttingen on his account in order to pursue their studies more privately or to perfect their training, and in doing so to avail themselves of his advice and his help\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup).\quad Among them was \textsc{Schumacher}, who arrived in Göttingen in the same winter of 1808/09.\quad He was 3 years younger than \textsc{Gauss}, had originally studied law, but had then turned to mathematics and astronomy and had wanted to be trained under \textsc{Lalande} in Paris, when the outbreak of the war and then \textsc{Lalande}'s death (4 April 1807) prevented this.\quad Alongside the physician and astronomer \textsc{Olbers}, \textsc{Schumacher} soon became one of the favored men who were permitted to call themselves \textsc{Gauss}'s friends.\quad But it is not the intimate and extensive correspondence reflecting their relationship, in which \textsc{Gauss} was the giving party in scientific matters and in practical respects often availed himself of the advice and experience of the sensitive and businesslike intermediary, that gives occasion to mention their acquaintance at this point, but rather the decisive influence that \textsc{Schumacher} exerted on the geodetic career of \textsc{Gauss}.
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Cf. G.-\textsc{Sch}. No.~77, where \textsc{Dirksen} appears to be meant.}\endgroup

In October 1810 \textsc{Schumacher} was appointed extraordinary professor of astronomy at Kopenhagen, from where in 1813 he went to Mannheim as director of the observatory.\quad \textsc{Gauss} was very pleased at the shortening of the distance between their places of residence.\quad He also at once thought of connecting Göttingen and Mann-
\clearpage\SourceLeaf{39}\HistoricalHead{32}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent heim by a triangulation, especially since he had received from \textsc{Reichenbach} an »unsurpassable« eight-inch theodolite\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Gauss} writes about it to \textsc{Gerling} (2 May 1813): »Tomorrow I shall undertake a preliminary reconnaissance on the Hohen Hagen. The theodolite is a splendid instrument; with the small telescope of 1 inch aperture one sees Sirius in bright sunshine so beautifully that one is astonished by it. I do not doubt that almost all stars of the first magnitude can be observed with it in the daytime«.}\endgroup{}, which in the measurement of the angle\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{This gave him occasion to occupy himself with the reduction of obliquely measured angles to the horizon (cf. Werke IX, S. 510).}\endgroup{} between Clausberg and Geismar at the observatory had given a difference of only \(0{,}5''\) from the measurement with the twelve-inch \textsc{Borda} circle. First he wanted, in case \textsc{Gerling} could see the Hohehagen from Cassel, to have powder signals given from there in order to determine the difference of longitude between Cassel and Göttingen. But should the Hohehagen be invisible, \textsc{Gauss} proposed to carry out simultaneous observations of shooting stars for this purpose in the autumn of 1813. Further, in the spring of 1814 he intended first to connect Göttingen and Gotha with each other by triangles, about which he had perhaps already come to an understanding with \textsc{Zach} in the autumn of 1811, when he stayed 14 days at the Seeberg observatory.

The execution of all these plans did not come about, especially since \textsc{Schumacher} returned to Kopenhagen as early as 1815, now as full professor. From there, on 8 June 1816, in a letter that has acquired historical significance (G.-\textsc{Sch.} No. 68), he wrote to \textsc{Gauss} about a matter very close to his heart: »The King has granted me the necessary funds for an arc measurement from Skagen to Lauenburg (4\,\({}^{1}\!/_{3}\) degrees of latitude) and a measurement of a degree of longitude from Kopenhagen to the west coast of Jutland (4\,\({}^{2}\!/_{3}\) degrees of longitude). I would already be at work now if \textsc{Reichenbach} had not, in a truly irresponsible manner, left me in the lurch with the instruments. . . . You can easily imagine that I shall do everything in my power to accomplish something as perfect as possible, and it is here that I ask for your advice. Do tell me in what respect you would wish improvement of the usual methods, and draw up for me the plan of the calculations. Would it not be possible that you or \textsc{Lindenau}, or both of you, carried the meridian on through Hannover as far as Gotha, or as far as the
\clearpage\SourceLeaf{40}\HistoricalHead{33}{R}{THE FIRST DECADE IN GÖTTINGEN: 1807—1816.}\HistoricalFoot{XI\,2 Abh.~1.}{5}
\noindent Bavarian triangles, and that we then jointly measured a baseline in the region of Hamburg? The one baseline near Gotha is, I believe, almost finished already by \textsc{Zach}? If what you have to communicate to me is too much to be settled in writing, then just invite me, by an ostensible letter with which I shall then go straight to the King, to a rendezvous in Hamburg this autumn, where we can agree on our whole plan of operations. I do not doubt that, if you are otherwise inclined to it, your government would give every support to it, and with it you may also freely use the news that the King of Denmark has already granted me all the funds; otherwise, however, I ask you to make nothing public about this arc measurement until you have either decided to take part or until I have carried it out alone. If in your letter to me you would remark on your pleasure that the King has resolved on such a scientific operation, you would give him great pleasure (he expressly asked me what \textls[120]{you} would probably say to it) and would pave for me an all the easier success in similar scientific operations.«

\textbf{16. Reply of Gauss.} \textsc{Gauss} welcomed with great enthusiasm the arc measurement planned by \textsc{Schumacher}, whose continuation to the south, as suggested by the latter, he only did not venture to undertake at the moment. He replied on 5 July 1816\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup):\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{W. IX, 345/6.\quad G.-\textsc{Sch}. No.~69.}\endgroup

»Before all else, dearest friend, my heartfelt congratulations on the splendid great undertaking which you announce to me in your last letter. This arc measurement in the royal Danish states will in itself already give us fine insights into the figure of the earth. I do not at all doubt, however, that in the future it will be possible to continue your measurements southward through the Kingdom of Hannover. At this moment, it is true, I cannot yet raise such a wish in H[annover], since astronomy itself is first still in need of so much support: but I am convinced that our government, which also gladly supports the sciences, will soon follow the glorious example of your excellent
\clearpage\SourceLeaf{41}\HistoricalHead{34}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent King. We would then already have a respectable meridian arc of 6\,\textsuperscript{1}/\textsubscript{2} degrees, and these operations could then easily also be brought into connection with the Bavarian triangles. The latter have certainly been measured with the greatest care, and it is only to be regretted that they are withheld from publicity.

As to the manner of treating the measured triangles in calculation, I have devised a method of my own, which, however, would be much too lengthy for a letter. In the future, in case I should not have already made it publicly known by the time you have measured your triangles, I shall confer with you about it in detail: indeed, I offer to take upon myself the calculation of the principal triangles.

With regard to the second part of your undertaking, the measurement of the degree of longitude, I have only one small doubt. I thought, namely, that the lands of the Danish monarchy are rather to be called \textls[120]{flat}, or at least have no high mountains. If this assumption is well founded, and you are then thereby compelled to take one intermediate point or even \textls[120]{several} for the determination of the astronomical difference of longitude, then a small uncertainty will always cling to that determination, however skillful the assistants and resources you may have.

You have a great advantage in the circumstance that Denmark has already once been surveyed trigonometrically[\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{[Cf. V. H. O. \textsc{Madsen}, \textit{Le Service géodésique du Danemark 1816--1916.} Den Danske Gradmaaling Ny Raekke, Hefte Nr. 16. Kopenhagen 1916.]}\endgroup], I mean of course not in the measured angles themselves, which are far from qualifying for an arc measurement, but because those operations will make the selection of the station points uncommonly easier for you. This searching out would be precisely the most disagreeable part for me in a similar work, because so much time is lost in vain in it. I have taken great pains (with similar regard to future operations) to obtain the angles measured by \textsc{Epailly} in Hanoverian territory, but without success.«

\textbf{17. Irregularity of the French meridian.} The extraordinary interest that \textsc{Gauss} showed in \textsc{Schumacher}'s undertaking becomes comprehensible only when it is traced back to the roots of its origin.
\clearpage\SourceLeaf{42}\HistoricalHead{35}{R}{THE FIRST DECADE IN GÖTTINGEN: 1807---1816.}\HistoricalFoot{}{5*}
\noindent It calls to mind that small correction which the twenty-two-year-old youth sent as his first contribution to \textsc{Zach}'s Allgemeine Geographische Ephemeriden (W. VIII, S. 136). It referred to the introduction that v. \textsc{Zach} had prefixed to the fourth volume of this journal. In it was mentioned the largest arc measurement then in existence, whose 90 triangles spanned the meridian from Dünkirchen to Barcelona. This new measurement of the French meridian, undertaken for the purpose of introducing the decimal system in the reform of measures and weights, had just been completed by \textsc{Méchain} and \textsc{Delambre} with the best aids available at that time\begingroup\GaussNewcommand{\thefootnote}{1}\footnote{\textit{Base du Système métrique décimal, ou mesure de l'arc du méridien compris entre les parallèles de Dunkerque et de Barcelone, exécutée en 1792 et années suivantes par M. M. Méchain et Delambre.} Rédigée par M. \textsc{Delambre}. Suite des Mémoires de l'Institut. Paris 1806, 1807 et 1810. 3 vol. in \(4^0\).}\endgroup). The unfavorable configuration of the \textsc{Cassini} triangles\begingroup\GaussNewcommand{\thefootnote}{2}\footnote{\textit{La méridienne de l'Observatoire royal de Paris vérifiée dans toute l'étendue du royaume par de nouvelles observations} .\ .\ .\ par M. \textsc{Cassini de Thury}. Paris 1744.}\endgroup) had been avoided by an entirely new layout, and the internal agreement of the results fully satisfied the requirements of the time. But the lengths of the degrees of latitude obtained showed, as in the two earlier measurements\begingroup\GaussNewcommand{\thefootnote}{3}\footnote{\textit{De la Grandeur et de la Figure de la Terre} par J. \textsc{Cassini}. Suite des Mémoires de l'Académie royale des Sciences, année 1718 and the measurement by \textsc{Cassini de Thury} mentioned in note 2).}\endgroup) of the Paris meridian, deviations from the regular increase toward the north that could not be ascribed to errors of observation.

When \textsc{Gauss} then applied the method of least squares to the four pieces of the measured arc given in \textsc{Zach}'s paper, in order to determine the meridian ellipse, he obtained, instead of the flattening of 1~:~150 computed by \textsc{Lalande} (A. G. E. IV, S. XXXVII), the value 1~:~50 (cf. the correction which \textsc{Gauss} had follow his own note, W. VIII, S. 137), and thereby noticed a misprint in the table, after the correction of which he found the flattening 1~:~187, whose difference from the French result 1~:~150 he did not consider particularly significant, because the end points lay too close to each other.

But when the whole measured meridian arc was compared with the one in Peru\begingroup\GaussNewcommand{\thefootnote}{4}\footnote{\textit{La Figure de la Terre, déterminée par les observations des M. M. Bouguer et de La Condamine,} par M. \textsc{Bouguer}, Paris 1749. --- \textit{Journal du voyage fait par ordre du Roi, à l'Équateur, servant d'introduction historique à la mesure des trois premiers degrés du méridien.} Par M. \textsc{La Condamine}. Paris 1751.}\endgroup)
\clearpage\SourceLeaf{43}\HistoricalHead{36}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent one obtained, as v. \textsc{Zach} (A. G. E. II, S. XXXVI) states, 1 : 334 for the flattening, a result that agreed far better with the pendulum observations and the astronomical results\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{v. \textsc{Zach}, to be sure, found from the nutation, with the too small lunar mass 1 : 92, the axis ratio 332,8 : 333,9 (M. C. XII, S. 339). From pendulum lengths 1 : 321 was assumed, from lunar equations 1 : 305 (M. C. XXIII, S. 254). The value given in the text deviates from the now accepted 1 : 298 in the direction opposite to that of the value obtained from the French meridian alone.}\endgroup. This value of the flattening was therefore taken as the basis for the computation of the meter as the ten-millionth part of the earth's quadrant\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{The combination of the length of the French meridian arc with the flattening obtained by other means shows the arbitrariness in the fixing of the unit of measure.}\endgroup.

\textbf{18. Irregularity of the figure of the earth.} Certainly \textsc{Gauss}, on the one hand from the unevenness of the degree lengths of the French meridian arcs, on the other hand from the difference in the value of the flattening according as it was derived from the arc comprising a small extent or from the combination of arc measurements in different geographic latitudes, had already at that time gained the insight that the figure of the earth is irregular and that only the multiplication of such operations, as he explained in 1819 in a report (W. IV, S. 482), could bring clarification of the points still obscure. He did recognize, as appears from his remark (mentioned on S. 23) on the determination of the polar altitude of the Brocken in the year 1803, that mountain attractions produce deflections of the vertical, which make themselves noticeable as discrepancies between the differences of latitude obtained from triangle computations and the astronomically observed polar altitudes. What was perhaps still obscure to him at that time was how such differences come about when no visible mountain masses were present. At least one can conclude from the confidential manner of the communication to \textsc{Soldner} [letter of 12. 11. 1823, Werke XI 1] about the relative deflection of the vertical of \(5''\) between Göttingen and Altona obtained by him and \textsc{Schumacher} (cf. G.-\textsc{Sch}. Nr. 195 and 378) that \textsc{Gauss} in 1823/24 did not yet venture to express himself with full certainty about its \textls[120]{cause}. At this later time he himself did indeed see in it a decisive proof of the irregular progression of gravity, even if no indication of it was to be found on the surface of the earth\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{G.-\textsc{Sch}. Nr. 192 (20. 12. 1823).}\endgroup, from which it follows
\clearpage\SourceLeaf{44}\HistoricalHead{37}{R}{THE FIRST DECADE IN GÖTTINGEN: 1807---1816.}
\noindent that on his part there was no distrust of the result of the determination of the difference of latitude. But it was a new insight to him, whose confirmation by observations at other places, as for example in Helgoland, would have been welcome to him, in order to obtain one more empirical datum about suspected irregularities\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{G.-\textsc{Sch.} Nr. 182.}\endgroup. One may go further and assume that \textsc{Gauss} had already found that definition of the figure of the earth which he published in 1828 in the »\textit{Bestimmung des Breitenunterschiedes} etc.« (Werke IX, S. 49). Helgoland in particular had to have special significance for him because at the coast a change of density takes place in the outermost crust of the earth, and hence the sense of the deviation of the plumb line from the normal to the ellipsoid promised to give him a confirmation of his conception.

\textbf{19. Dimensions of the earth}. That \textsc{Gauss} welcomed the Danish arc measurement quite especially for the reason that it would yield fine information about the figure of the earth agrees with his endeavor, mentioned above and particularly prominent since he took over the direction of the Göttingen observatory, to undertake fundamental determinations first of all. Just as he regarded the fixing of the observatory in geographic longitude and latitude as a first requirement (G.-B. Nr. 74, 75, 93, 102, 113, 115, 118, 122, 143, 160), so the fundamental astronomical constants were also close to his heart. He occupies himself\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. the relevant pieces W. XI 1.}\endgroup{} with the proper motion of the solar system (G.-B. Nr. 135, 140), with the obliquity of the ecliptic (G.-B. Nr. 69), with observations of fundamental stars (G.-B. Nr. 102, 118, 120, 124, 127, 128). He constructed aberration tables (G.-B. Nr. 105, G.-\textsc{Sch.} Nr. 63, 94, 98) and took an interest in the constants of precession and nutation (G.-B. Nr. 95), and so forth. His aberration and nutation tables also formed a standing article in the Milan Ephemerides (G.-\textsc{Sch.} Nr. 63). Investigations on the theory of refraction are mentioned G.-\textsc{Sch.} Nr. 59. His efforts here coincided with those of \textsc{Bessel}, who set down in the \textit{Fundamenta astronomiae} (1818) his investigations on the constants of aberration and nutation, on refraction, etc., and thereby relieved \textsc{Gauss} of a part of this work. Furthermore \textsc{Gauss} carried out the testing and
\clearpage\SourceLeaf{45}\HistoricalHead{38}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent investigation of the instruments, as a task to be placed before the observations, with circumspection and perseverance, and in doing so he frequently found new points of contact with \textsc{Bessel}, which likewise brought about a frequent exchange of ideas in the correspondence between the two men.

Among these constants now belong also the dimensions of the earth, the major axis and the flattening. How much importance he attached to their determination appears from the fact that he induced Dr. \textsc{Schmidt}, whom he valued as a reliable computer, to undertake, in place of the values obtained by \textsc{Walbeck}\footnote{\textsc{Walbeck}, \textit{De forma et magnitudine telluris, ex dimensis arcibus meridiani, definiendis.} Ăbo 1819.}, which the latter had derived for the first time according to unobjectionable principles, a new derivation of the dimensions based on seven arc measurements, among them the Hanoverian one (W. IX, S. 56).

It was, however, not only the importance of the knowledge of the figure of the Earth for astronomy that made \textsc{Gauss} attach value to its investigation; he had shown a lively interest in geodesy itself at an early date. The plan\footnote{G.-O. Nr. 61.} he expressed in his Braunschweig period, to cover the country with triangles, may at first have been connected with the wish to pay his prince a tribute of gratitude, because he regarded the prince's grants as unearned so long as he had not yet done anything for the country. But his participation in the Seeberg baseline measurement\footnote{G.-O. Nr. 77.}, the eagerness with which he inquired about the survey\footnote{G.-O. Nr. 63.} of the aquired territories entrusted to \textsc{Zach} by the King of Prussia, and the plan, recurring again and again in the correspondence with v. \textsc{Lindenau}, to connect Göttingen with Gotha by triangles\footnote{Cf. also G.-\textsc{Sch}. Nr. 52.}, are signs of his continued occupation with the idea of a triangulation and of the production of a map\footnote{G.-O. Nr. 81.}.

He was now clear that only an operation on a large scale (W. IV, S. 482) could be of real use, and that isolated arc measurements in Europe, covering only a small extent, could after the
\endgroup
\clearpage\SourceLeaf{46}\HistoricalHead{39}{R}{THE FIRST DECADE IN GÖTTINGEN: 1807---1816.}
\noindent great undertakings in France and England\textsuperscript{1}) have at most a very subordinate value, whereas one or a few more similar measurements of considerable extent would be exceedingly important for the knowledge of the Earth.

Besides the great arc from the Orkney Islands to the Balearic Islands\textsuperscript{2}), two more meridian measurements of similar extent were possible in Europe: the Russian\textsuperscript{3}) and the meridian reaching from Jutland to the island of Elba. The latter covers 16 degrees of latitude. Once the beginning had been made with an arc of 4\,\textsuperscript{1}/\textsubscript{2} degrees in Denmark, this plan had all the more prospect of realization since preliminary work was already actually available in some of the intervening countries, such as Thuringia and Bavaria. The continuation of the Danish triangles through Hannover was the first and necessary condition for it. By this an extension of \(2^0\) was already obtained, and if the triangulation between the observatories in Göttingen and Gotha, desirable for other reasons as well, came about, then an arc of \(7^0\) was realized.

Moreover, \textsc{Gauss} at once also had in view the purpose of a land survey in Hannover, which could easily be connected with the meridian measurement\SourceUncertain{.}{:}

That he did not wish to take this undertaking in hand immediately is quite understandable, since the procurement of the instruments\textsuperscript{4}) for the new observatory required his time and considerable expense on the part of the government.

\par\noindent\rule{.25\textwidth}{.4pt}\par
\begingroup\footnotesize
1) \textit{Exposé des opérations faites en France, en 1787, pour la jonction des Observatoires de Paris et de Greenwich;} par M. M. \textsc{Cassini}, \textsc{Méchain} et \textsc{Le Gendre}, Paris. --- \textit{An account of the operations carried for accomplishing a trigonometrical survey of England and Wales, from the commencement in the year} 1784 \textit{to the end of} 1796. By captain \textsc{William Mudge} and \textsc{Isaac Dalby}. Vol. I. 1799. Cf. G.-O. Nr. 342.

2) The Paris meridian was extended by \textsc{Biot} and \textsc{Arago} to the island of Formentera, partly in order to be more independent of the flattening in the determination of the meter, since after this extension the middle of the arc fell nearly on the 45th parallel. For the meridian arc, with the radius of curvature \(R_{45}\) for the mean latitude, has, up to terms of the fourth order, the length \(m=R_{45}\,\frac{\varphi_2-\varphi_1}{\rho}+a\,(1-e^2)\,\frac{e^2}{8}\left(\frac{\varphi_2-\varphi_1}{\rho}\right)^3\cos\,(\varphi_1+\varphi_2)\). (Cf. \textsc{Jordan-Eggert}, \textit{Handbuch der Vermessungskunde.} Bd. 3 (6. Aufl.). Stuttgart 1916. S. 221). For \(\varphi_1+\varphi_2=90^0\), however, the second term drops out.

3) The Russian-Scandinavian arc measurement of latitude was carried out by F. G. W. \textsc{Struve} 1821---1831 on the 44th meridian from Jakobstadt to the island of Mäki-päälys in the Gulf of Finland. By 1852 it was extended northward to the Arctic Ocean and southward to the mouth of the Danube, so that it attains an amplitude of \(25^0\).

4) On 18 April 1816 \textsc{Gauss}, accompanied by his son \textsc{Joseph}, had set out on a five-week journey to München and Benediktbeurn in order to hold with \textsc{Fraunhofer} and \textsc{Reichenbach} personal
\par\endgroup
\clearpage\SourceLeaf{47}\HistoricalHead{40}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent \textbf{20.. Prize problem.} That he was, however, seriously entertaining the idea of taking part in such an undertaking is evident from the fact that, with a view to such an operation, he had already taken great pains to obtain the angles measured by \textsc{Epailly}\textsuperscript{1}) in the Hannover territory\textsuperscript{2}), whereas \textsc{Schumacher}, as he pointed out, had the advantage that Denmark had already once been surveyed trigonometrically\textsuperscript{3}), so that the time-consuming and tiresome selection of the triangle points was made easier.

\par\vspace{1ex}\noindent\rule{.25\textwidth}{.4pt}\par
{\small
\noindent discussions concerning a transit instrument and meridian circle. A stay of several days on the Seeberg on his return probably also had the purpose of informing himself about the procurement of instruments. See Werke X 1, S. 305.

1) \textsc{Epailly} belonged, like \textsc{Puissant}, \textsc{Tranchot}, \textsc{Bonne}, \textsc{Henry}, \textsc{Brossier}, to the French engineer-geographers, whose activity, following upon the \textsc{Delambre-Méchain} meridian measurement, acquired importance especially under the Consulate and the Empire, in that they surveyed a large part of Europe. After \textsc{Epailly} had already worked on the map of Swabia, the map of Hannover was ordered in 1803; in the years 1804---05, after a reconnaissance of the country, which was supported by plans found by him covering almost the whole of Hannover, he made the surveys himself. In the autumn of 1805 the events of the war interrupted his work. Later the map of Hannover was united with the map of the Empire. Cf. also W. IX, S. 365. \textsc{Gauss} received the copy of \textsc{Epailly}'s triangles in 1816 (G.-O. Nr. 448). A list, written by \textsc{Gauss} himself, of the geographic coordinates of \textsc{Epailly}'s points is found in the file mentioned on page 27 note 4,

2) \textsc{v. Lindenau}, to whom \textsc{Gauss} had accordingly turned in this matter as well, writes on 21 Oct. 1815: »That up to this very moment I have not been able to find even a single line of my correspondence with \textsc{Epailly} makes me most displeased .\,.\,. The place in Paris where all the notes belonging here are kept is called Dépôt de la Guerre de l’Empire français. The director is General \textsc{Sanson}; the deputy chief, who directs the whole, is Colonel \textsc{Muriel}, since \textsc{Sanson} is a gross ignoramus; under these work next \textsc{Puissant} and \textsc{Henry}.« (Nr. 143), and on 31 Dec. 1816: »In searching through my older papers, three letters from \textsc{Epailly} to \textsc{Zach} and me have also fallen into my hands, which I enclose here, although not much of importance can be gathered from them. Heaven knows where the triangle tableau I communicated has ended up. I believe that it is in the hands of \textsc{Gr.} [?] \textsc{Thümmel}, since in 1812 I handed over to him all papers that related to my connection with the Bureau général de la guerre« (Nr. 180).

3) The first more extensive triangulations in Denmark were occasioned by the geographical maps which the Royal Academy of Sciences in Denmark had produced in the course of the second half of the 18th and at the beginning of the 19th century. In order to obtain the reference points needed for the construction of the maps, one began as early as 1765 to measure a series of triangles near Kopenhagen and continued these works without interruption, carrying various chains of triangles from Seeland with the surrounding islands through Fünen and Langeland to the peninsula, where they extended to the south and to the north, so that at the end of the century they reached from Skagen to the Elbe. Since one had likewise measured an arc of nearly \(4^0\) on the meridian of Skagen, it was natural to use it for an arc measurement, for which Bugge, who had himself taken part in the topographical works, submitted a proposal in 1787. However, this was to be called into being only 30 years later by \textsc{Schumacher} (V. H. O. \textsc{Madsen}, Le Service géodésique du Danemark 1816---19. Den Danske Gradmaaling. Ny \textsc{Raekke}, Hefte Nr. 16. Kopenhagen 1916).
\par}
\clearpage\SourceLeaf{48}\HistoricalHead{41}{R}{THE FIRST DECADE IN GÖTTINGEN: 1807—1816.}\HistoricalFoot{XI\,2 Abh. 1.}{6}
But it was not only for the layout of the triangles that \textsc{Gauss} had sought to prepare himself; he had also made the computational treatment of the triangle measurements the subject of thorough study. Some light is thrown on this by the conclusion of the letter to \textsc{Schumacher} communicated in extract above. \textsc{Gauss} writes (cf. W. IX, S. 346): »I have not yet set eyes on the program with the prize question of your Society. With \textsc{Lindenau} I have also conferred about a prize question which is to be set in the new journal\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Lindenau} continued \textsc{Zach}'s Monatliche Korrespondenz der Erd- und Himmelskunde (1807—14) and, together with \textsc{Bohnenberger}, edited the Zeitschrift für Astronomie (6 volumes, Tübingen 1816—18), which is what \textsc{Gauss} means by the new journal.}\endgroup{} with a prize of 100 ducats. An interesting problem had occurred to me, namely: »»\textls[120]{generally} to project (to map) a given surface onto another (given) one in such a way that the image becomes similar to the original in the smallest parts.«« A special case is when the first surface is a sphere and the second a plane. Here the stereographic and the Mercator projection are particular solutions. But one wants the \textls[120]{general} solution, in which all particular ones are comprised, for every kind of surface. It is said that work on this has already been done in the Journal philomathique\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. P. \textsc{Stäckel}, \textit{Gauss als Geometer.} W. X\,2, Abh. 4, S. 90, footnote 1.}\endgroup{} by \textsc{Monge} and \textsc{Poinsot} (as \textsc{Burckhardt} has written to \textsc{Lindenau}); but since I do not know exactly where, I have not yet been able to look for it, and therefore do not know whether those gentlemen's solutions fully correspond to my idea and exhaust the matter. In the contrary case this seemed to me to be, some time, a fitting prize question for a society. With the one here, my turn to set the question comes only every 12 years.«

\textbf{21. The time of origin of the projection method.} \textsc{Gauss} later (13 January 1821) expresses himself most clearly on this to \textsc{Olbers}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{G.-O. Nr. 399.}\endgroup{} (cf. W. IX, S. 368): »For years now\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{\textsc{Krüger} gives as the time of origin of the articles [1] to [15], [21] and [22] in W. IX, S. 143\,ff. the years 1816—20, in which the projection of the Hanoverian land survey had probably already come into being. The occupation with the conformal projection of the spheroid onto the sphere is assigned to the same period (W. IX, S. 115). At the same time \textsc{Gauss} probably also occupied himself with the theory of the geodesic line (articles [1] and [3] in W. IX, S. 72 and 78). Cf. W. IX, S. 96. 204.}\endgroup{} I have worked out a method of my own for how such measurements can be treated most expediently, for everything I have read about it I find utterly worthless. Thus
\clearpage\SourceLeaf{49}\HistoricalHead{42}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\tolerance=9999\emergencystretch=6em
\noindent for example, many mathematicians have taken great pains with the problem of computing the longitudes and latitudes from distances from the meridian and the perpendicular, with regard to the elliptical figure of the earth, whereas, as far as I know, no one has first asked 1) how those distances, understood as they are commonly understood, can be found from the measurements with equally great precision, for it seems that most carry out this computation as in the plane, or else give entirely incorrect or unusable prescriptions for it; 2) whether it is at all expedient to use the \textls[120]{distances} \penalty0 \textls[120]{so} \penalty0 \textls[120]{understood}, since it is settled that, if one wishes to derive them sufficiently precisely from the triangles, this can be done only by extremely laborious computations, just as from them one descends again to the longitudes and latitudes only with much effort. The whole would merely be a »harnessing the horses behind the cart«. \PointingHand\ »»»If something usable is to be placed \textls[120]{between} the triangles and the longitudes and latitudes, it must be something entirely different from those coordinates understood in the usual way.««« How this happens in my theory I cannot, to be sure, set out in detail here; I only remark this much, that what I place between the triangles and the longitudes and latitudes \textls[120]{are} \penalty0 \textls[120]{those} \penalty0 \textls[120]{coordinates} \penalty0 \textls[120]{with} \penalty0 \textls[120]{which} \penalty0 \textls[120]{every} \penalty0 \textls[120]{point} \penalty0 \textls[120]{can} \penalty0 \textls[120]{most} \penalty0 \textls[120]{expediently} \penalty0 \textls[120]{be} \penalty0 \textls[120]{represented} \penalty0 \textls[120]{in} \penalty0 \textls[120]{a} \penalty0 \textls[120]{plane.} \penalty0 \textls[120]{These} coordinates follow most conveniently and easily from the measured triangles, and without presupposing a very precise knowledge of the flattening of the earth; and secondly, from them the longitude and latitude follow again just as easily, naturally in that case one must know the flattening. I intend to make this theory known, if not sooner, then at any rate together with my future measurements, and ask you meanwhile to keep these ideas, merely hinted at here, to yourself. I would very gladly apply it not merely to the Hanoverian triangles but to all others coming into connection with them, and thus give a Description géométrique of a large part of Europe, if I were properly supported by communications. \SourceUncertain{\textls[120]{But}!}{But!}«

It emerges clearly from these passages of the letters that \textsc{Gauss} already possessed the conformal projection for representing the coordinates of the triangulation points in the plane before the proposal of the prize problem. The letters of \textsc{Lindenau} make it probable that the first idea of con-
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{50}\HistoricalHead{43}{R}{THE FIRST DECADE IN GÖTTINGEN: 1807—1816.}\HistoricalFoot{}{6*}
\noindent formal projection in general arose not long before the beginning of the year 1815. Unfortunately the letters of \textsc{Gauss} to v. \textsc{Lindenau} seem to be lost (W. VI, S. 654), and one is dependent on \textsc{Lindenau}'s letters, which at any rate provide some clue.

\textbf{22. Visit at Seeberg. Correspondence with Lindenau}\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup). During the visit of about a fortnight at the Seeberg, which, as it seems, began on 18 September 1812, a conversation about the difference in level of the Red Sea and the Mediterranean Sea had given \textsc{Gauss} the first impetus for working out the attraction of spheroids\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup), which appeared to him an investigation of particular interest for the figure of the earth\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup) (W. V, S. 281).

But a triangulation for connecting the observatories of Seeberg and Göttingen also seems to have come up for discussion there. Following this conversation, \textsc{Lindenau} writes on 24 January 1813: »I shall perhaps receive a theodolite sooner, and then we can at once carry out the geodetic connection of our observatories. As to which
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{v. \textsc{Lindenau} had taken part in the survey of Thuringia mentioned on S. 23. In a letter to \textsc{Gauss} of 3. 7. 1808 he complains that the trigonometric work of this year had detained him seven weeks instead of three weeks; he further mentions a proposal made to him on the part of the French government concerning the triangulation of the river basins of the Werra and Weser, and adds: »If these operations really go ahead, I shall come near you and shall then have the pleasure of visiting you in Göttingen«. In a letter of 2. 11. 1808 he again regrets his long absence from the observatory, during which, by higher order, he had had to occupy himself with a trigonometric connection of the Ochsenkopf with the Seeberg. On 8. 9. 1809 he thanks \textsc{Gauss} for »the so pleasant and instructive hours which he had spent in \textsc{Gauss}'s company during his, alas, only too short stay in Göttingen«, and on 4. 10. 1810 he writes to \textsc{Gauss}: »Not in good spirits did I part from you in Langensalza, my dearest friend, and often that evening I wished myself in Mühlhausen, so as to be there a couple more hours in your company. But still I am very glad not to have accompanied you to Göttingen now«. On 18. 4. 1811 \textsc{Lindenau} again mentions a five-day stay in Göttingen, after which, in the following year, the visit of \textsc{Gauss} to Seeberg brought a reunion.}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{\textsc{Gauss} wrote in his diary: »We have found an entirely new theory of the attraction of an elliptic spheroid on points situated outside the solid. 1812 Sept. 26. At Seeberg“ and somewhat later: »We have also completed the remaining parts of the same theory by a new method of wonderful simplicity. 1812 Oct. 15 Gött[ingen]«. W. X 1, S. 570, [142] and [143]. In the following year the treatise appeared: \textit{Theoria attractionis corporum sphaeridicorum ellipticorum homogeneorum methodo nova tractata societati regiae scientiarum tradita} 18. Mart. 1813. W. V, S. 3. Notice of it in the Göttingische gelehrte Anzeigen: 1813 April 5. W. V, S. 279. \textsc{Maclaurin} had already dealt with this subject in the prize essay on ebb and flow.}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{\textsc{Lindenau} mentions in a letter (19. 10. 1812) that \textsc{Gauss} wanted to investigate to what extent it was possible that the sea might perhaps rise in a spiral.}\endgroup
\clearpage\SourceLeaf{51}\HistoricalHead{44}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\noindent points are to be used for this, we must both go out on reconnaissance about that some time.« On 5 February 1813 \textsc{Lindenau} comes back to it again: »I expect my theodolite in the next few days, and we must necessarily bring about our trigonometric connection in the course of next summer. From my triangles I have the side Hörselberg-Wartburg, and on this, I believe, the other triangles can best be based.«

A letter of 28 May 1813 seems to point to a preceding inquiry by \textsc{Gauss} about the kind of signals used by \textsc{Lindenau}: »I intend soon to make a small reconnaissance expedition for the purpose of our trigonometric connection. My signals were four-sided pyramids 10---12 feet high . . . These signals were visible very far and distinctly.«

On 13 June 1813 \textsc{Lindenau} announces his visit: »I then intend to make my journey on foot and over the Meissner, and at the same time to look around there for triangle points.«

The connecting triangulation did not come about; meanwhile \textsc{Gauss} seems, on this occasion, to have begun in the course of the year 1814 to occupy himself with the computational treatment of the measurements. On 24 November 1814 \textsc{Lindenau} refers to a pertinent remark of his: »With regard to your remark on the erroneousness of deriving the coordinates from terrestrial measurements\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Gauss} probably expressed himself to \textsc{Lindenau} as well in a manner similar to the passage quoted above from the letter to \textsc{Olbers}.}\endgroup, as was done earlier, I take the liberty of making an objection. That the procedure as proposed, e.\,g., by \textsc{Soldner}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Monatliche Correspondenz, Volume XI, page 1. Über die kürzeste Linie auf dem Sphäroide, and in particular S. 11: Perpendiculaire à la méridienne, und Methoden, vermittelst derselben die geographischen Längen und Breiten aus einem Triangelnetze zu berechnen, and page 17: Nähere Bestimmung der Methode, aus Perpendikel und Abstand die Länge und Breite zu finden. [In the index to \textsc{Zach}'s Mon. Corr. this article is missing under \textsc{Soldner}.]}\endgroup{} in the Mon. Corr. and as \textsc{Zach} and others have applied it is erroneous, on that I am in full agreement\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{In his theory of the shortest line \textsc{Soldner} neglects the square of
\[
\varepsilon=\frac{a^2-b^2}{a^2+b^2}=\omega+\frac{\omega^2}{2}-\frac{\omega^4}{4}-\frac{\omega^5}{4}\cdots
\]}\endgroup. But if the coordinates are computed in the way
\clearpage\SourceLeaf{52}\HistoricalHead{45}{R}{THE FIRST DECADE IN GÖTTINGEN: 1807—1816.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{(if, with \textsc{Gauss}, we denote the flattening by \(\omega\)), hence also the square of the flattening. In a somewhat different form he thereby obtains, from the given latitude, longitude and the azimuth at the initial point, the same expressions for the difference of longitude of the end point and the linear length of the geodesic line as \textsc{Euler} (Mémoires de l'Académie de Berlin 1753, S. 258), and further adds the latitude of the end point by inversion of the series obtained through integration of the differential equation of the geodesic line, which \textsc{Euler}, from ignorance of \textsc{Lagrange}'s theorem, could not yet apply. In the application that then follows, to the computation of latitude and longitude from perpendicular and distance, the latter are derived by projection of the sides of the triangles as in the plane, and the expressions found are then applied by substituting the azimuth \(=90^0\) at the foot of the perpendicular. \textsc{Zach} has made investigations »\textit{Über die Vortrefflichkeit der k.\,k. österreichischen und der k. bayerischen Landesvermessung und ihre genaue Übereinstimmung}« (M.\,C. Bd. XXVIII, S. 135). He seems to have used only \textsc{Soldner}'s results, but not his formulas directly; rather, he treats the same problem (M.\,C. Bd. XXVIII, S. 135) on the basis of the method of \textsc{Buzengeiger} (M.\,C. Bd. XXV, S. 478) and compares it with that of \textsc{Oriani} (M.\,C. Bd. XI, S. 557).}\endgroup
\noindent that \textsc{Puissant} (\textit{Géodésie}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{This statement refers to the first edition of L. \textsc{Puissant}, \textit{Traité de Géodésie,} Paris 1805.}\endgroup, p. 122) uses, or if the measured parts of the triangles are reduced to chords and chord angles, or if one takes into account what \textsc{Legendre} (Mémoires de l'institut 1806) has said about it, then it seems to me that one will obtain the distances from the meridian and perpendicular correctly. I am very curious about your new method developed for this purpose and about the way in which you thereby obtain checks for superfluous angles\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{One might think, for instance, of the notes [1] and [2] in Werke IX, S. 245—249; in any case it is probably side condition equations to which \textsc{Gauss} had alluded.}\endgroup. The differences resulting from \textsc{Zach}'s measurements are bad, and from my own experience I can confirm your conjecture that lack of accuracy in centering is the cause of them. . . Incidentally I remark that the method acknowledged by you yourself as the only good one for the determination of longitudes and latitudes from geodetic measurements is by \textsc{Delambre}.«

To this \textsc{Gauss} seems to have replied with some refutations, for \textsc{Lindenau} comes back to it on 6 December 1814: »The passage of \textsc{Puissant}'s that you cite does not speak of \textsc{Delambre}'s method, but gives a way of computing the coordinates which seems to me to yield rigorous results. Several results of national surveys in which coordinates were computed occur in the Mon. Corr. At this moment only two occur to me: the Austrian one and \textsc{Bohnenberger}'s«\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Compare: \textsc{Bohnenberger} »\textit{Berechnung der Länge und Breite der trigonometrischen Vermessungen}«}\endgroup.
\clearpage\SourceLeaf{53}\HistoricalHead{46}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent and „\textit{trigonometrische Vermessung in Süddeutschland}«, in particular: \textsc{Zach}. Monatliche Correspondenz, Volume VII, page 43, 354, 384, 520 and »\textit{trigonometrische Vermessung von Österreich}«, especially Volume VIII, S. 18 and Volume XXVIII, S. 135 in the same journal.\par
\indent In Volume XXVIII, S. 141 the editor, in the article named on S. 44, footnote 3, gives an overview of the procedure: »It is customary as a rule to refer a trigonometric network to the meridian of a place. First, in order to be able, in the survey of a country and the drafting of a map, to put all stations and triangle points onto the paper independently of one another. This is done by computing the abscissas and ordinates of these points from an assumed meridian and its perpendicular, and so putting these points onto the paper sections, perpendicular to these two lines and according to a scale, much more conveniently and more accurately than if one plotted the triangle sides themselves, inclined at various angles. For this a meridian line is not strictly required; any arbitrary line and its perpendicular would render the same service\SourceUncertain{,}{.} as soon as one only knows or assumes an angle which a side of the triangulation network makes with this arbitrary line. But with geographical and topographical maps one wants not merely to have the correct relative position of all localities . . ., but one demands that these maps also be oriented exactly by the four cardinal points . . ., one wants to know the geographical longitude and latitude of all points; for this a correct and exact orientation of the whole triangulation network with respect to the true meridian is required. This is effected by the observation of the azimuth of a triangle side, that is, one determines the angle which one of these sides makes with the meridian of a place, and when one has this, one also has the direction angles with the meridian of all the other connected sides of a triangulation network. With these one computes the abscissas and ordinates, that is, the perpendicular distances of all points from the perpendicular and from the meridian, and from these, further, their differences of longitude and latitude from the principal place through which one has, so to speak, laid the first meridian.\par
\indent In order to convince oneself that a triangulation network has not taken a wrong direction with respect to the meridian at the farthest end of the measurement, it is customary to determine the direction angle of a side with the meridian at the two farthest ends of a long chain of triangles. If the last direction angle, derived through the angles of the triangles and from the first direction angle, is equal to the one observed directly by astronomical means, this is a test that the network has suffered no swing. But this test by no means checks the work of the geodesist, but merely that of the astronomer, and proves only that the latter has not erred in his observations of the two direction angles«.}\endgroup
On a blank page of this letter \SourceUncertain{\textsc{Gauss}}{\textsc{Gaüss}} wrote a small calculation, to which he prefixed as a heading: »Proof that \SourceUncertain{\textsc{Puissant}}{\textsc{Püissant}} is no good«.

This letter shows that at the end of the year 1814 \textsc{Gauss} was occupied with the representation of the triangle points by coordinates. \textsc{Lindenau}'s reference to national surveys for which coordinates had been computed sounds like an answer to an inquiry on the matter from \textsc{Gauss}, who was averse to literary research\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup) and therefore often asked his friends for
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{G.-\textsc{Sch}. Nr. 624: »Wide reading and searching are not my strength. But perhaps you can find something«. --- G.-\textsc{Sch}. Nr. 701: »If my communications were to have the rank of authority, I would first have to make literary researches myself, for which I lack time --- and, I confess, also inclination, since researches of this kind are not exactly to my taste«.}\endgroup
\clearpage\SourceLeaf{54}\HistoricalHead{47}{R}{THE FIRST DECADE IN GÖTTINGEN: 1807---1816.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent the communication of such information. Perhaps he wanted to convince himself whether others had worked out the matter in a way similar to his own, which would then indicate that he had already had in view those coordinates which he mentions in the letter to \textsc{Olbers} as an intermediate link between triangulations and the geographical coordinates (cf. page 42).

His own note on the letter from \textsc{Lindenau} improves the procedure of \textsc{Puissant}, who carried out the calculation as in the plane, by taking account of the spherical excesses, and at the same time characterizes it as a representation by coordinates referred to the meridian and to the perpendicular normal to it at the origin. That this kind of calculation »is no good« is essentially due to the fact that for the large triangles occurring in it the simple calculation of the excesses does not suffice. In contrast to this \textsc{Gauss} sets up as a model the calculation of rectangular spherical coordinates by series expansion. In doing so he arrives, in part even exactly, at the same results that some years earlier\footnotemark\ \textsc{Soldner} had found. These investigations of \textsc{Soldner}'s could not, however, have been known to him\SourceUncertain{,}{;} since they were published much later and only gained recognition and great practical importance through their use in the Bavarian national survey\footnotemark. Also, for those formulas which in \textsc{Gauss}
\addtocounter{footnote}{-1}\footnotetext{On 5 May 1810 \textsc{Soldner} handed to the Royal Tax Survey Commission in manuscript a treatise: »\textit{Über die Berechnung eines geodätischen Dreiecksnetzes und die Ermittlung der sphärischen Koordinaten der Dreieckspunkte}«, which this authority treated as a document not intended for the public, and which was printed for the first time only at the instigation of \textsc{v. Bauernfeind}, in the work »\textit{Die bayerische Landesvermessung}«, which appeared in 1873; cf. F. J. \textsc{Müller}, \textit{Studien zur Geschichte der theoretischen Geodäsie.} Augsburg 1918, page 26. In this place reference is also made to \textsc{Bauernfeind}: \textit{J. G. v. Soldner,} page 21.\par\indent The treatise of \textsc{Soldner} has also appeared in \textsc{Ostwald}'s Klassiker der exakten Wissenschaften Nr. 184, edited by J. \textsc{Frischauf}, Leipzig 1911. There it is further stated, S. 61: In Bavaria the Elector \textsc{Maximilian Joseph} had already in 1801 established a topographical bureau, which was administered by a »Tax Survey Commission«; in 1804 this was united with a second authority, the »Tax Rectification Commission«, into one authority, the »Immediate Royal Tax Cadastre Commission«, whose head \textsc{Joseph v. Utzscheider} appointed \textsc{Ulrich Schiegg} and, in 1808, \textsc{Soldner} for the topographical work.}\stepcounter{footnote}\footnotetext{A discussion of \textsc{Soldner}'s theory is found in an article: \textit{Geschichtliche Nachrichten über die ältere Topographie und die neueren Institute für die Landesvermessung in Bayern} by J.N. \textsc{Aulitscheck} in the Militärische Mitteilungen, edited by J. v. \textsc{Xylander} and L. \textsc{Kretschmer}. 1829. Cf. F. J. \textsc{Müller}, \textit{Johann Georg von Soldner, der Geodät.} Dissertation. München 1914. Page 78. Cf. further E. \textsc{v. Hammer}, \textit{Die Berechnungen der trigonometrischen Vermessungen mit Rücksicht auf die}}
\clearpage\SourceLeaf{55}\HistoricalHead{48}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent and \textsc{Soldner} do not agree, the form that \textsc{Soldner} gave them is the more advantageous, so that one can also infer from this that \textsc{Gauss} arrived at them quite independently. \textsc{Gauss} would probably not have made the statement to \textsc{Olbers} (in the letter of 13 January 1821): »For years I have devised for myself a method of my own for how such measurements (triangulations of the first order) can most suitably be treated; for everything I have read about it I find thoroughly worthless«, if he had known \textsc{Soldner}'s works.

Incidentally, it is worth mentioning about the small calculation that the radius of the earth used by \textsc{Gauss} is the radius of the equator. Unfortunately we do not know how he answered \textsc{Lindenau}'s obvious and justified question as to the latitude for which the example was computed. One may, however, draw the conclusion that \textsc{Gauss} did not use the mean radius of curvature for a definite latitude because at that time he still lacked the concept of the measure of curvature of a surface\textsuperscript{1}).

Finally, it may also be pointed out that the values of the radius of the earth which \textsc{Gauss} used in his calculations can give a clue to the time in which they originated. In many cases one obtains a confirmation of this dating from the values of the geographical latitude of Göttingen used, for which likewise ever new, improved values were introduced\textsuperscript{2}).

\par\vspace{1ex}\noindent\rule{.25\textwidth}{.4pt}\par
{\footnotesize
\noindent\textit{sphäroidische Gestalt der Erde} by J. G. F. \textsc{Bohnenberger}. Stuttgart 1885. Introduction, F. J. \textsc{Müller}, \textit{Studien} etc., page 32.

\textsc{Frischauf} says loc. cit., page 63: Significant was the stimulus that went out from the survey of Bayern to the neighboring states. Württemberg, Baden, Hessen were surveyed almost exactly on \textsc{Soldner}'s model. To him and his eminent successors is owed the high standard of surveying in Bayern. Apart from the few places where generally known matters are communicated for the sake of coherence, \textsc{Soldner} goes his own ways. Originality, thoroughness and exceedingly clear presentation distinguish the \ldots\ treatise.

1) See P. \textsc{Stäckel}, \textit{Gauss als Geometer}. W. X2, Abh. 4, page 96, 103.

2) We give here a compilation of the numerical values used by \textsc{Gauss} for the dimensions of the earth and for the polar altitude of Göttingen.

At first \textsc{Gauss} used the flattening value 1\,:\,310.

Baron v. \textsc{Zach} declared himself in favor of this value (Bibl. Britannique Août 1810; Mon. Corr. XXIII, S. 254/255, cf. S. 156). The same flattening was employed by v. \textsc{Müffling} in all formulas and auxiliary tables for the topographic work of the Prussian General Staff (Instruktion für die topographischen Arbeiten des Kgl. Preuss. Generalstabs of 15 January 1821) and in the measurement of the arc of longitude between
\par}
\clearpage\SourceLeaf{56}\HistoricalHead{49}{R}{THE FIRST DECADE IN GÖTTINGEN: 1807—1816.}\HistoricalFoot{XI\,2 Abh.\ 1.}{7}
On 6 February 1816 \textsc{Lindenau} again recalls the triangulation plan: »In the course of this year we must surely also think seriously of the trigonometric connection of our observatories and ac-

\noindent\rule{.25\linewidth}{.4pt}

{\footnotesize\noindent Dünkirchen and the Seeberg near Gotha (1826, page 19\,ff.), from which, however, he concluded that it was too large and amounted to only 1\,:\,315,2 (page 20/21 and Astr. Nachr., volume 2, Nr. 27, page 37). For the equatorial radius v. \textsc{Müffling} assumed in the topographic work 1\,693\,183,15 Pr. rods, to which value \(\log a=\) 6,8046121 in meters would correspond.

\textsc{Gauss}, on the other hand, computed with the flattening 1\,:\,310, assuming the meridian quadrant \(Q=10\,000\,000\) m, \(\log a=6{,}8045809\) (Werke IX, page 68, 119). He used the same value in the computation on the letter from \textsc{Lindenau} of 6 December 1814 mentioned above (page 46). With the conversion logarithm 9,7101800 (more precisely it is 9,71018007) he obtains from it \(\log a=6{,}5147609\) (Werke IX, S. 118).

In the year 1819 there appeared the \textit{Dissertatio de forma et magnitudine telluris} of \textsc{Walbeck} (Werke IX, S. 71, Zeitschrift für Vermessungswesen 1893, S. 426—434), according to which the flattening is 1\,:\,302,78 and the length of the meridian quadrant is 5\,130\,878,22 toises. \textsc{Gauss} assumes \(Q=5130878{,}3\) toises (Werke IX, S. 69). At the latest in August 1820 (when \textsc{Walbeck} stayed 8 days in Göttingen) \textsc{Gauss} will have become acquainted with \textsc{Walbeck}'s treatise. At the beginning of the work on the arc measurement he then used the numbers (G.-O. Nr. 448)
\[
a=3\,271\,821\qquad b=3\,261\,011\qquad \omega=1:302{,}68,
\]
\noindent where, owing to a slip of the pen, he used 302,68 in place of 302,78 and retained it until 1824.

For \(Q=5130878{,}3\) toises he obtained \(\log a\) (in toises) \(=6{,}5147893106\) and for \(Q=10\,000\,000\) m \(\log a=6{,}8045978348\) (Werke IX, S. 69). The computations and tables in Werke IX, S. 83, 87, 114, 125, 126, 149, 160—162, 172, 173 are carried out with the flattening 1\,:\,302,68, so that their time of origin is to be assumed before 1824.

From 1824 on \textsc{Gauss} used (G.-O. Nr. 523) the flattening 1\,:\,302,78. For \(Q=10\,000\,000\) he computed \(\log a=6{,}804597596978\). Werke 1X, S. 69. This flattening value, or the more precise 1\,:\,302,7827, is used in Werke IX: S. 82, 139, 182, 184, 192, cf. 197 (cf. also Werke X\,1, S. 230).

At the instigation of \textsc{Gauss}, Dr. \textsc{Schmidt} (cf. Astronomische Nachrichten Bd. 7, and J. C. \textsc{Eduard Schmidt}, Lehrbuch der mathematischen und physischen Geographie. Teil I. Göttingen 1829) computed new elements and obtained the flattening 1\,:\,298,39 and the meridian degree 57010,35 toises. According to a new computation \textsc{Schmidt} obtained the flattening 1\,:\,297,732 and 57008,551 toises for the meridian degree (G.-\textsc{Sch}. Nr. 362,378); these values \textsc{Gauss} took as the basis of his new auxiliary tables (Werke IX, S. 213). The length of the meter is accordingly 443,29849 lines (Werke IX, S. 207). These values were put into use about 1830. (In the list of coordinates \textsc{Gauss}, according to a letter of December 1827 (Werke IX, S. 281) to \textsc{Schumacher}, had applied as unit 443,307885 Par. lines, which would correspond to the earlier value of \textsc{Schmidt}'s meridian degree.)

In the »\textit{Untersuchungen über Gegenstände der höheren Geodäsie}« \textsc{Gauss} used the dimensions of the earth derived by \textsc{Bessel} in 1841 (Astronom. Nachr., volume 19, Nr. 438, page 116): \(\log a=6{,}5148235337\) (in toises), \(\log\cos\varphi=\log\sqrt{1-e^2}=9{,}9985458202\) (the flattening according to \textsc{Bessel} loc.\,cit. is 1\,:\,299,1528). If \(a\) is regarded as dependent only on the flattening, i.e. \(Q=10\,000\,000\) m is put, then \textsc{Gauss} finds \(\log a=6{,}8046062999\) and \(a=6376851{,}447\) (Werke IV, S. 330).\par}
\clearpage\SourceLeaf{57}\HistoricalHead{50}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent complish it.« In the letter to \textsc{Schumacher} (S. 41) \textsc{Gauss} had mentioned that he had conferred with \textsc{Lindenau} about a prize question that was to be announced in the new journal. To this \textsc{Lindenau} replies in an (undated) letter: »Your problem on the general theory of projections appeals to me very much and my wish decides for it; I only ask whether you think that the whole 100 ducats (offered by \textsc{Cotta}) should be set on it, or only 50, and the others assigned to two of the best

\par\medskip\noindent\rule{.25\textwidth}{.4pt}\par\smallskip
{\small
\indent Mentioned incidentally, but not used, is also the flattening according to Sabine 1\,:\,289 (Werke IX, S. 378).

Just like the numerical values of the dimensions of the earth, those of the polar altitude of Göttingen come into consideration; up to 1816 they refer to the old observatory, from 1817 on to the new observatory. Since here it is only a matter of establishing the time of origin of computations and computational examples, there is no need to go into the reasons for the differences among the values of the polar altitude, and reference is made to the treatise of M. \textsc{Brendel} \textit{über die astronomischen Arbeiten} (Werke XI\,2).

The first statement appears to be \(51^0\,31'\,55\overset{\prime\prime}{,}61\) in the letter of 8 April 1813 to \textsc{Olbers} (G.-O. Nr. 266).

In the letter of 13 December 1814 the longitude \(30^0\,23'\) and the latitude \(51^0\,31'\,55''\) (G.-\textsc{Sch}. Nr. 64) are given. In letters to \textsc{Olbers} from the same year there are mentioned as results: from observations of southern stars \(52\overset{\prime\prime}{,}5\), from observations of the pole star \(55\overset{\prime\prime}{,}5\), from observations of the sun in summer \(49''\), in winter \(51''\) (G.-O. Nr. 278). In December 1814 the pole star observations gave \(51^0\,31'\,55\overset{\prime\prime}{,}44\) (G.-O. Nr. 287, cf. G.-\textsc{Sch}. Nr. 64). In January 1815 \(55\overset{\prime\prime}{,}31\) from pole star observations and \(50\overset{\prime\prime}{,}47\) from observations of the sun are given (G.-O. Nr. 289). The statement in the letter to \textsc{Schumacher} appears to rest on the pole star results.

In the year 1817 \(51^0\,31'\,49\overset{\prime\prime}{,}3\) is cited in a letter to \textsc{Olbers} (G.-O. Nr. 335) with the remark: The transfer from the old observatory gives just as much. In the following years the following values are given:

\par\smallskip
\noindent\begin{tabular}{@{}l@{\quad}l@{\qquad}r@{\enspace}p{.56\textwidth}@{}}
1820 & Febr. & \(51^0\,31'\,50''\) & (G.-\textsc{Sch}. Nr. 98).\\
\begin{tabular}{@{}l@{}}1820\\1822/3\end{tabular} & \begin{tabular}{@{}l@{}}Oct. 4.\\ \strut\end{tabular} & \begin{tabular}{@{}r@{}}48,7\\48,7\end{tabular} & \(\left.\begin{tabular}{@{}l@{}}(G.-O. Nr. 394)\\(G.-O. Nr. 523)\end{tabular}\right\}\) (G.-B. 143).\\
1824 & Febr. & 46,84 & (G.-O. Nr. 491).\\
 & & \begin{tabular}{@{}r@{}}47,92\\48,03\end{tabular} & 48,0 from circumpolar stars in the year 1820 (G.-O. Nr. 493).\\
 & & 47,92 & agrees with the number for the place of the zenith sector in the »Breitenunterschied«.\\
1824 & May & 51\enspace31\enspace47,638 & (G.-O. Nr. 502).\\
 & & 48,00 & (G.-O. Nr. 523).\\
 & & 48,10 & (G.-\textsc{Sch}. 215).\\
1828 & July & 51\enspace31\enspace47,85 & was obtained from the observations for the determination of the difference of latitude, which had been carried out in 1827, as the polar altitude of the \textsc{Reichenbach} meridian circle.\\
\end{tabular}
\par}
\clearpage\SourceLeaf{58}\HistoricalHead{51}{R}{THE FIRST DECADE IN GÖTTINGEN: 1807---1816.}\HistoricalFoot{}{7*}
\tolerance=9999\emergencystretch=6em
\noindent treatises received on comets and lunar theory. In the Mémoires de l'Institut nothing pertaining to this occurs; but whether \textsc{Monge} might perhaps have treated the subject in the Journal de l'école polytechnique, this I leave undecided, since I do not possess this collection completely. I remember having once, some time ago, read a treatise by \textsc{Euler} on a related subject.«

After there had been talk in several places of the correspondence of the journey\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup) that \textsc{Gauss} intended to undertake to München and Benediktbeuern in order to order instruments, and in which, according to \textsc{Gauss}'s wish, \textsc{Lindenau} was to take part, \textsc{Lindenau} on 31 May 1816 comes back again to the triangulation: »If our long projected connection should still come about in the course of this summer or autumn, we might well meet each other once more on a mountain top. I have instructed Mr. \textsc{von Studtnitz}, who is now making a journey into Hessen, to find suitable triangle points for us.«\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Compare page 39, note 4.}\endgroup

On 18 June 1816 \textsc{Lindenau} writes concerning the subject of the prize question: »\textsc{Burckhardt}, to whom I wrote some time ago asking whether the problem on projections which you communicated to me had perhaps already been treated somewhere in Paris, writes to me that this has essentially been done in the Journal polytechnique by \textsc{Monge} and \textsc{Poinsot}. If this is really the case, I would then rather like to choose for the prize question the solar parallax and the comet of 1680, with consideration of the perturbations.«

This remark of \textsc{Burckhardt}'s, erroneous as already noted (page 41), probably prompted \textsc{Gauss} to ask further, to which \textsc{Lindenau} replied on 28 June 1816: »\textsc{Burckhardt}'s letter does not contain an entirely exact citation, since it only says that the works are in the Journal polytechnique; unfortunately this does not exist in Gotha, so that I have not yet been able to inform myself more closely about the matter.«

After \textsc{Gauss} had communicated the letter from \textsc{Schumacher}, \textsc{Lindenau} replied on 6 July 1816: »The essential thing in \textsc{Schumacher}'s letter for me is the arc measurement announced in it, from which I wish and hope for favorable results. As regards my participation in it I shall answer very
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{59}\HistoricalHead{52}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent laxly, or more correctly, negatively, for, said in confidence, I find that it is a somewhat strange demand to make a journey of about 200 miles at one's own expense in order to see a rocket burst. But I shall not fail to praise and extol in the best way the usefulness of such an expedition in my answer to \textsc{Schumacher}. In this I also speak entirely in accordance with my conviction, since it seems to me very desirable that another northern arc measurement should decide the differences between \textsc{Maupertuis} and \textsc{Svanberg} more satisfactorily than hitherto.«

On 17 July 1816 there followed another letter from Seeberg, in which it says: »I have now answered \textsc{Schumacher}: I wish most keenly that his operation, which can become of great importance for topography and higher geodesy, may come about, and I believe that \textsc{Schumacher} possesses the care and diligence to carry out such an undertaking with success. It would be very interesting if you could connect the Hanoverian triangles with \textsc{Schumacher}'s and thereby determine trigonometrically the difference of longitude and latitude of Göttingen-Copenhagen. As soon as the weather becomes fine, I shall go up the Schneekopf in order to connect Jena-Seeberg. The signals are set up and four triangles will suffice for this connection. If only we too could for once bring about our connection.«

Next, a statement of \textsc{Lindenau}'s of 7 September 1816 may be mentioned: »I have now sent out someone acquainted with the country from here to Göttingen to select triangle points for us; if these were obtained, and the weather then still favorable, I would very much like to make a small excursion for this purpose in the course of this autumn. With \textsc{Nicolai} I am now trying the method of longitude determinations by lunar culminations .\ .\ .; when you are living in the observatory, we must try this for our difference of longitude too.«

Finally \textsc{Lindenaü} writes on 27 September 1816: »Our trigonometric connection, which is surely to be carried out next summer, will have few difficulties: 1st triangle: Seeberg-Inselsberg-Struth. 2nd triangle: Inselsberg-Struth-Meissner. 3rd triangle: Struth-Meissner-Gleichen. From the Meissner and the Gleichen one surely sees the Göttingen tower, and so the con-
\clearpage\SourceLeaf{60}\HistoricalHead{53}{R}{THE FIRST DECADE IN GÖTTINGEN: 1807---1816.}
\noindent nection would be made. Our difference of longitude could perhaps be determined at once by powder signals to be given on the Struth.«

\textsc{Lindenau}, as appears from his letters, knew how to keep alive \textsc{Gauss}'s interest in triangulations. No less may the mutual visits have given both men occasion to discuss geodetic questions. Of the stay on the Seeberg in the autumn of 1812 we know, as already mentioned, that such topics came up for discussion, and \textsc{Gauss}'s work on the theory of the attraction of homogeneous ellipsoids, which appeared in 1813, was a fruit of this visit. Unfortunately \textsc{Encke}, who two years later, on 25 September 1814, accompanied \textsc{Gauss} to Seeberg, mentions nothing of the content of the conversations then held between \textsc{Gauss} and \textsc{Lindenau}, which he followed with the greatest interest. The abundance of ideas that \textsc{Gauss} produced in the second decade is comparable only to that of his youth, roughly the last decade of the preceding century. This mighty stirring of his spirit revealed itself at that time to the young \textsc{Encke}, who clothes his impression in words that would otherwise seem fitting only toward a poet or artist: he had been as if intoxicated by the splendid views that \textsc{Gauss} set forth in the evenings after dinner.

\textbf{23. The mapping problem.} Of the lines of thought that occupied \textsc{Gauss} at that time with regard to geodesy and, in close connection with it, to the theory of surfaces, much came to light only later and some only after 30 years. Only a few clues to the time at which the individual ideas arose can be found. In the \textit{Theoria attractionis} two passages come into consideration here. When in Article 6 a sphere of unit radius is described about the attracted point, and small pieces of surface are cut out on it and on the surface by a cone of rays, projected onto each other and integrated over the surface, it is not far-fetched to compare with this note 2 (Werke VIII, S. 367), in which the element of the surface of an ellipsoid is expressed by the corresponding one on the celestial sphere. The remark [1] (Werke VIII, S. 367), which arose in the same place and probably almost at the same time, in which a surface element and an element of the spherical surface correspond to each other in such a way that the radius of the sphere and the surface normal at the
\clearpage\SourceLeaf{61}\HistoricalHead{54}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent corresponding points are parallel to each other, contains for the first time the measure of curvature, which however is not yet designated as such. (Compare P. \textsc{Stäckel}, \textit{Gauss als Geometer}, Werke X\,2, Abh. 4, S. 86).

\textsc{Gauss} also seems not yet to have known the mean radius of curvature at that time. It would be conceivable that \textsc{Lindenau}'s question (cf. page 48) for which latitude the calculation made by \textsc{Gauss} holds might have led him to this concept; but it is more probable that he arrived at it only after the publication of the prize essay (in the year 1822). For in the mapping of the ellipsoid onto the sphere the prize essay uses the radius of curvature in the prime vertical as the radius of the sphere and not the mean radius of curvature, as in the mapping in the »Untersuchungen«.

P. \textsc{Stäckel} has already drawn attention to another passage of the \textit{Theoria attractionis} (\textit{Gauss als Geometer}, loc. cit. S. 87). It concerns a new conception of the equation of a surface, in that in \(W(x, y, z) = 0\) the coordinates are regarded as functions of two independent variables. However advantageous this device proves for the theory of surfaces in general, its usefulness nevertheless appears quite especially in the mapping problem. For in this way it is readily possible to relate the points of two different surfaces to each other, in that to the same values \(t\), \(u\) of the independent variables there correspond \(x\), \(y\), \(z\) on the one surface and \(X\), \(Y\), \(Z\) on the other (cf. Werke IV, S. 194).

It will hardly be possible to ascertain to what extent \textsc{Gauss}'s theoretical foundations had already been worked out before the beginning of the Danish arc measurement. That he tried out various kinds of mapping is evident from the compilations in Werke IX, S. 107---140, but a part of them certainly arose only in the middle of the third decade of the last century. Without doubt he had from the beginning an angle-preserving mapping in view, in which the similarity of the image to the original holds in the smallest parts.

\medskip
\textbf{23. Various kinds of mapping.} The notes [1] Werke IX, S. 107, [6] S. 112, [10] S. 115, [1] S. 117, [1] S. 123 follow one another immediately in the same handbook (Werke IX, S. 115). Of these, the first three
\clearpage\SourceLeaf{62}\HistoricalHead{55}{R}{THE FIRST DECADE IN GÖTTINGEN: 1807—1816.}
\noindent concern the transfer of the ellipsoid onto the spherical surface\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Here \textsc{Gauss} chooses as the radius of the sphere the radius of curvature in the prime vertical for a given parallel circle.}\endgroup, the fourth and fifth the mapping of the sphere onto the plane by stereographic and \textsc{Merkator}'s projection. Accordingly \textsc{Gauss} seems at first to have intended a conformal double projection.

Regarding the note [1] Werke IX, S. 117, one may suppose that it originated at about the time of the letter from \textsc{Lindenau} of 6 December 1814. For the choice of the example, which refers to Marseille and the island of Planier\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{The numerical values (coordinates of the island of Planier) are taken from \textsc{Zach}'s work \textit{Attraction des montagnes} etc. Avignon 1814, on which \textsc{Gauss} wrote a review in the Gött. gel. Anzeigen of 31 December 1814 (Werke VI, S. 569). This reviewing work supplied him with the example mentioned above, which accordingly, on this ground as well, probably originated in December 1814.}\endgroup{}, points to a time at which no measurements of \textsc{Gauss}'s own were yet available. And in the example of Brocken and Göttingen the latitude of Göttingen is used that occurs in a letter to \textsc{Schumacher} (G.-\textsc{Sch.} Nr. 64) of 13 December 1814 (cf. page 50, footnote). The latitude of Brocken agrees with the statement in the Monatliche Correspondenz volume IX, S. 503 (1804). Furthermore, the flattening 1 : 310 is also used in the calculation on the aforementioned letter from \textsc{Lindenau} (1814) and was in any case no longer employed from 1820 on. Likewise, the logarithm of the semi-major axis in both examples is the same as the one that occurs in that note on the letter (1814) and in Werke IX, page 68 (cf. page 48, footnote).

Among the records found in the posthumous papers (Werke IX), those named are accordingly the earliest. The note Werke IX, S. 117 \textit{(Stereographic projection of the sphere onto the plane)} can be placed with fair certainty in the year 1814; of the others one may assume that they originated only in the winter of 1820/21, when \textsc{Gauss} began to occupy himself with working out the prize problem.

In the projection of the spheroid onto the sphere, as in the prize problem, the radius of curvature in the prime vertical in a principal parallel circle is chosen as the radius of the sphere. \textsc{Gauss} investigates the variation of the magnification ratio with the latitude (Werke IX, S. 108). He then gives formulas for computing the latitude \(\psi\) on the sphere from the latitude \(\varphi\) on the spheroid
\clearpage\SourceLeaf{63}\HistoricalHead{56}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\noindent and conversely, the series expansions proceeding in powers of \(\varphi-P\) or \(\psi-P\) respectively; here \(P\) is the latitude of the principal parallel circle common to spheroid and sphere (Werke IX, S. 112). He then also gives the corrections of the azimuths computed on the sphere, which are to be applied with reversed sign to the observed azimuths (Werke IX, S. 115).

When the stereographic projection is used for mapping the sphere onto the plane, formulas are derived both for computing the latitude on the sphere from the rectangular coordinates and for computing \(x\) and \(y\) from the spherical longitude and latitude. It is remarkable in this note (Werke IX, S. 117) that any echoes of the presentation of \textsc{Lagrange} (cf. \textsc{Ostwalds} Klassiker Nr. 55) are absent. Furthermore, the example for Göttingen and Brocken (where the latitude of Göttingen points to the year 1814 or 1815, with which the value of the flattening also agrees) gives the only calculation carried through for the conformal double projection. The investigation is further completed by the statement of the correction of the azimuth of the straight-line connection of the two projected places, so as to be able to pass over to the spherical azimuth.

In \textsc{Merkator}'s projection (Werke IX, S. 123) longitude and latitude are likewise derived from the plane coordinates and, conversely, the latter from the spherical geographic coordinates, with computation of the meridian convergence. Further, the correction of the azimuth of the direction line and the reduction of lengths are given. In view of what has been said, these notes are in a certain way complete in themselves; those following them in Werke IX, which in part perhaps originated somewhat later, then contain elaborations for more convenient execution of the calculation and tables (in note [2], page 124 they have been omitted) and auxiliary tables. One will also notice that there is as yet no mention of the mapping function, which is placed at the head in the note, written after 1825, on the stereographic mapping of the spheroid in the plane, even though complex quantities are in part used. In the earliest note in particular, the formulas can be derived in an elementary way, just as the conformality can indeed be shown in this way for the stereographic projection.

In brief summary it may be said that \textsc{Gauss}, perhaps prompted by
\clearpage\SourceLeaf{64}\HistoricalHead{57}{R}{1816---1820.\quad BEGINNING OF THE DANISH ARC MEASUREMENT.}\HistoricalFoot{XI\,2 Abh.\ 1.}{8}
\noindent conversations with \textsc{Lindenau}, in the year 1814 contemplated the conformal mapping of the triangle points as a substitute for computing the distances from the meridian and perpendicular, and probably at first had in mind a mapping of the spheroid onto the sphere followed by a further projection of the sphere onto the plane, the latter by the stereographic projection. Only in 1820 does he then seem to have come to a more thorough occupation with the subject and to the testing of various projections.

\bigskip
\begin{center}\rule{.18\textwidth}{.4pt}\end{center}
\vspace{3\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-64b}{}\HistoricalHead{57}{R}{1816---1820.\quad BEGINNING OF THE DANISH ARC MEASUREMENT.}
\begin{center}\textbf{Section IV.\quad 1816---1820.\quad Beginning of the Danish Arc Measurement.}\end{center}

\textbf{25. Preliminary discussion concerning the arc measurement.}\quad In the summer of 1816 \textsc{Gauss} had undertaken the journey to Benediktbeuern already mentioned; in the autumn of the same year he moved into the official residence in the new observatory. Here he could pursue the fitting out of the observation rooms and accomplish the setting up of the instruments. He awaited with impatience the arrival of the instruments ordered from \textsc{Reichenbach} and \textsc{Repsold}, in order to be able to begin his practical work\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Of the instruments of the old observatory, the six-foot mural quadrant by \textsc{Bird} and the ten-foot reflecting telescope by \textsc{Wilhelm Herschel} had come to the new one. With a \textsc{Borda} circle, which he acquired in 1813 together with an eight-inch \textsc{Reichenbach} theodolite (G.-\textsc{Sch.} Nr.~52), he zealously observed from 1813 to 1817 or 1818, in particular the North Star, at the old and the new observatory (G.-\textsc{Sch.} Nr.~920). In 1814 \textsc{Gauss} had then bought the \textsc{Fraunhofer} heliometer, with which, however, he did not observe much. In April 1818 he was able to set up the \textsc{Repsold} meridian circle, bought on the proposal of \textsc{Schumacher}, which the latter had used at his private observatory, since given up. In 1818 and 1819 the \textsc{Reichenbach} transit instrument and the \textsc{Reichenbach} meridian circle then also arrived in Göttingen. Cf. M. \textsc{Brendel} Werke XI\,2.}\endgroup. The time that remained to him for theoretical work besides the demands of his office and the astronomical observations he used to complete the investigations he had begun\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Here the following treatises in particular are to be named: \textit{Theorematis fundamentalis in doctrina de residuis quadraticis demonstrationes et ampliationes novae} (Werke II, S.~47) and \textit{Theoria attractionis, quam in punctum quodvis positionis datae exerceret planeta} etc. (Werke III, S.~331), further the \textit{Bestimmung der Genauigkeit der Beobachtungen} (Werke IV, S.~109).}\endgroup. On the other hand he was occupied with non-Euclidean geometry
\clearpage\SourceLeaf{65}\HistoricalHead{58}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent and he developed transcendental trigonometry (cf. \textsc{Stäckel}, \textit{Gauss als Geometer}, Werke X\,2 Abh. 4, S. 30); the mapping problem, the theory of surfaces and the theory of terrestrial magnetism already occupied his mind keenly. The moment at which \textsc{Schumacher}'s invitation to take part in an entirely new, great undertaking arrived was therefore a very unfavorable one, and it is quite understandable that \textsc{Gauss} did not at once resolve on an acceptance, to which his scientific zeal would gladly have carried him away. Other misgivings were added to this. He lacked experience in practical respects, and for the negotiations with the authorities and the offices concerned he lacked the support of experts; also for taking part in the observations and for their preparation he had no skilled assistants at hand. Then there were also the high costs of the planned survey, for whose grant it was painful to him to apply. When he wished to acquire the \textsc{Repsold} circle for the observatory (G.-\textsc{Sch}. Nr. 59), he had renounced a second transit instrument, because the government, despite the best will, had not always been able to make available in good time the necessary funds for the building of the observatory, indeed even for the salaries. Only just now, in June 1816, \textsc{Gauss} had submitted a promemoria (Werke XI\,1, S. 294) in order to apply for the ordering of a transit instrument and a meridian circle from \textsc{Reichenbach}. To approach the government at once anew with requests for grants for the arc measurement and the instruments needed for it seemed inadvisable to him. \textsc{Schumacher} helped him over these difficulties by turning personally to the minister, the Privy Chamber Councilor v. \textsc{Arnswaldt} in Hannover\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup), who was very obliging and at once asked about all the details, among other things also whether assistants would not be necessary. When in September v. \textsc{Arnswaldt} passed through Göttingen on the return journey from a cure in Wiesbaden, he charged \textsc{Gauss} with drawing up a written petition. Since \textsc{Gauss} needed several particulars from \textsc{Schumacher} for this, and the latter's answer to his inquiry had been lost, the writing back and forth delayed the matter, and only at the beginning of December did he receive from \textsc{Schumacher} the requested information on the economy of the operations in Dänemark, in particular on
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{\textsc{v. Arnswaldt} (\textsc{Schumacher} writes \textsc{Arnswald}) was at the same time Curator of the University of Göttingen.}\endgroup
\clearpage\SourceLeaf{66}\HistoricalHead{59}{R}{1816---1820. BEGINNING OF THE DANISH ARC MEASUREMENT.}\HistoricalFoot{}{8*}
\noindent the duration of the measurements, on the personnel and on the costs in detail. In his answer \textsc{Schumacher} at the same time proposed to measure jointly the southernmost triangle of the Danish triangulation and a baseline near Hamburg. A second base he intended to lay out near Kopenhagen, while \textsc{Gauss} was likewise to envisage a further baseline at the southernmost point of his triangles. As assistants he proposed officers, who would know best how to deal with the rural population.

\textbf{26. Participation in the measurement of the connecting triangle, in the sector observations and in the baseline measurement.} At the end of July 1817 the actual operations in Denmark had begun, and by November 1\,\textsuperscript{1}/\textsubscript{2} degrees of the meridian arc from Hamburg to the island of Alsen had been triangulated. When \textsc{Schumacher} was then able in 1818 to set about measuring his southernmost triangles, he once more asked \textsc{Gauss} to take part in the connecting measurements, if possible in September, and sent him a sketch of the measured triangles and of the projected connection. \textsc{Gauss} had received the letter somewhat too late to be able to discuss this plan with the curator. But he feared becoming a nuisance through a written petition before his memorandum on participation in the arc measurement had been deemed worthy of a reply. Nevertheless he was glad to undertake the connecting measurements, if \textsc{Schumacher} was willing to negotiate with the minister. The latter did at once take the necessary steps, which led to a favorable result, and was at the same time able to report that the continuation of the arc measurement through Hannover had indeed not yet been decided, but that v.~\textsc{Arnswaldt} by no means doubted that this undertaking, important for science, would soon be carried out, and that he would make it his concern to promote it. On 10 September 1818 \textsc{Gauss} was able to report that he himself had received from the minister the commission to carry out the measurements in Lüneburg. He therefore asked \textsc{Schumacher} to send him the description of the signals to be sighted and, if possible, to give the approximate angles at Lüneburg, in order to prevent the objects from being confused. He also asked for advice on the choice of the tower in Lüneburg best suited for setting up the instrument (Werke IX, S. 347, G.-\textsc{Sch}. Nr. 79). \textsc{Gauss} had not been well; but when his health improved, he looked forward most heartily to the journey. He bought a carriage and, in addition to the twelve-inch \textsc{Borda} circle, also took along the eight-inch theodolite,
\clearpage\SourceLeaf{67}\HistoricalHead{60}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent in order to see how the results would agree. As an assistant \textsc{Albers}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{H. C. \textsc{Albers} made himself known through an equal-area conic projection named after him. The letter of recommendation from H. C. \textsc{Albers} to \textsc{Gauss} reads: »Through Prof. \textsc{Schumacher} I have . . . learned that Your Honor has received the commission to come here in order to connect the point Lüneburg to the triangulation which Prof. \textsc{Schumacher} is now carrying out on the special commission of his King. Perhaps you lack a capable assistant, and with this in mind I venture to propose to you a friend, the present artillery captain Dr. \textsc{Müller} (not the engineer captain and assistant quartermaster general of the same name) in Hannover, who is one of your worthiest pupils and who will surely soon acquire, and make up for by diligence, the little that may perhaps still be lacking in his usefulness. He is also \textsc{Schumacher}'s friend, since he stayed with him for a time in Hamburg before the latter's call to Mannheim«.}\endgroup{} had proposed to him the artillery captain \textsc{Müller} (his later collaborator of many years), but for this occasion he accepted \textsc{Schumacher}'s offer, who wished to place his assistant Captain \textsc{Caroc} at his disposal. Since, however, \textsc{Caroc} was at first still occupied with the angle measurement in Lauenburg, \textsc{Ursin} (\textsc{Georg Frederik Krüger}) was charged with assisting \textsc{Gauss}. Afterwards \textsc{Schumacher} himself also came to Lüneburg with an eight-inch \textsc{Repsold} theodolite. The measurements of the two angles Hamburg-Hohenhorn and Hohenhorn-Lauenburg took place on the Michaelisturm in Lüneburg. Its large, beautiful lantern was of quite solid stone, and the centering was easy and secure\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{On \textsc{Albers}' advice \textsc{Gauss} lodged in the Schütting, an inn on the market square at some distance from the Michaelisturm.}\endgroup. During these observations \textsc{Gauss} received, through a window of the Michaelisturm in Hamburg that reflected the sun and disturbed him while observing, the first stimulus toward the invention of the heliotrope made in the autumn of 1820. \textsc{Gauss} communicated the two principal angles, measured on 8 and 9 October 1818, to \textsc{Schumacher} at the end of the month (G.-\textsc{Sch.} Nr. 84). He had also measured the zenith distances of the three points. He had already observed a number of directions to secondary points on 3 October, on which occasion he had also wanted to include Wilsede, which occurred in \textsc{Epailly}'s triangle Hamburg-Wilsede-Lüneburg but was probably not visible. On 9 October, for the purpose of centering, he further determined with the theodolite, on the bastion before one of the gates of Lüneburg, the angles between the various towers and the station of \textsc{Schumacher}'s theodolite. \textsc{Gauss} sent a report on the Lüneburg measurements to Hannover and applied for the grant of a larger theo-
\clearpage\SourceLeaf{68}\HistoricalHead{61}{R}{1816---1820. BEGINNING OF THE DANISH ARC MEASUREMENT.}
\noindent dolite. But for a long time he received no reply to this, as to his memorandum. Then \textsc{Schumacher}, who traveled to England in April 1819 in order to take personal receipt of the \textsc{Ramsden} zenith sector\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{The zenith sector was the last work of \textsc{Ramsden}, which he himself was no longer able to complete. A description of the instrument is found in: »\textit{An Account of the Trigonometrical Survey carried in he Years} 1791, 1792, 1793 and 1794 by W. \textsc{Mudge} and J. \textsc{Dalby}, of which an extract is given in \textsc{Bigourdan}, \textit{Grandeur et figure de la Terre}, Paris 1912, pages 353---356. --- In 1802 General \textsc{Mudge} had observed with this sector in the English arc measurement; in 1818 a series of observations was made with it jointly by English and French scholars in Dunkirk, as the northernmost end point of the French arc measurement. Then it was lent by the English government to the Danish arc measurement for two years, and \textsc{Schumacher} at first intended to collect it from Dunkirk. The sector belonged to the Board of Ordnance; the disposal of it lay with the Duke \textsc{of Wellington} as Great Master of the Ordnance; after the death of \textsc{Mudge} the particular supervision lay in the hands of Lieutenant Colonel \textsc{Colby}.\par \textsc{Gauss} attached importance to making the astronomical observations for the arc measurement in Göttingen, perhaps also in Celle or Hannover, with this same instrument, which had been used for the determinations in Lauenburg, Lysabbel (on Alsen) and Skagen, and also in Copenhagen in 1819 and 1820. Finally the sector served for the determination of the difference of latitude between the observatories in Altona and Göttingen. In 1827 it was brought back to London by Captain \textsc{Müller}.}\endgroup{} at the Woolwich Observatory, used the opportunity in London to commend the Hanoverian arc measurement to Sir \textsc{Joseph Banks}, »who was almost all-powerful«. He further induced the Danish envoy in England, Privy Councilor v. \textsc{Bourke}, to negotiate the matter of the arc measurement with Count \textsc{Münster}, the minister for Hanoverian affairs in London. The latter was a little taken aback that \textsc{Gauss} had not turned to him himself, and wished to have a statement of the costs as soon as possible; if these did not exceed 1500 pounds sterling, the matter would be quickly decided. \textsc{Gauss} consequently set out to Count \textsc{Münster} in a written document the significance and the usefulness of the Hanoverian arc measurement (Werke IV, S. 482/483) and, on \textsc{Schumacher}'s advice\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{In a somewhat far-reaching tutelage \textsc{Schumacher} presented \textsc{Gauss} with a draft of the letter.}\endgroup{}, also informed v. \textsc{Arnswaldt} of this letter, at the same time suggesting that he be enabled to take part in the observations in Lauenburg (Werke IV, S. 484/5). At the beginning of June \textsc{Schumacher} also spoke personally with \textsc{Arnswaldt}, and he succeeded in obtaining a ministerial order according to which \textsc{Gauss} was to go to Lauenburg and to receive all necessary advances. At the end of June the sector was set up in Lauenburg, and \textsc{Gauss} took
\clearpage\SourceLeaf{69}\HistoricalHead{62}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent part in the observations, from which, exhausted by the heat of the summer, he returned home somewhat precipitately on 18 July\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{This is suggested by the articles of clothing left behind in haste (G.-\textsc{Sch}. Nr. 93/4).}\endgroup. It must come almost as a surprise that at the beginning of 1820 he wrote to \textsc{Schumacher} of his own accord that it would give him great pleasure to spend some weeks once more this year in \textsc{Schumacher}'s company and to take part in his work\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{The reasons that guided him in this are evident from the report of 27 February 1820; here a reference to the following passage may suffice: Since the whole arc measurement is to be made known to the learned world in extenso in a separate work, the presence of a witness at some of the most important operations will serve to strengthen its authenticity (Werke IV, S. 487). --- At the baseline measurement there were also present, as it seems, \textsc{Struve} (cf. \textsc{Struve}, \textit{Arc du méridien}), \textsc{Walbeck} and \textsc{Olbers}, and, as collaborators of \textsc{Schumacher}, among others \textsc{Hansen}, who then in 1825 became director of the observatory on the Seeberg near Gotha.}\endgroup. Only the fact that the Hanoverian arc measurement, despite a friendly letter from Count \textsc{Münster}, had still not been approved aroused in \textsc{Gauss} the apprehension of becoming a nuisance through an application for a third undertaking standing only in loose connection with the arc measurement, namely the baseline measurement. Probably not without the intention of seeing his plan furthered from the Danish side, he at the same time declared his readiness to comply with a wish expressed by \textsc{Schumacher} (G.-\textsc{Sch}. Nr. 95) to publish in the Göttinger Anzeigen an article on the Danish arc measurement and in it to commemorate its promotion by King \textsc{Friedrich} VI. To be sure, he wished to avoid mere homage all the more, since in it a veiled pressure on his own government might be seen. The provision of the means for the continuation of the triangulation measurements was to take place voluntarily; only then, but then also quite gladly, would he make in the scientific interest the personal sacrifice as which he regarded the activity that lay before him. After only a few weeks \textsc{Schumacher} was able to report that the King had sent orders to his envoy in London to request from the Hanoverian government the presence of \textsc{Gauss} at the baseline measurement, to which his participation in the observations in Lauenburg was further to be joined. --- In a formal reply, probably addressed at the same time to the King, \textsc{Gauss} made known his readiness: »Above all I must let you know how greatly honored I feel that your excellent King has requested my presence at your
\clearpage\SourceLeaf{70}\HistoricalHead{63}{R}{1816---1820. BEGINNING OF THE DANISH ARC MEASUREMENT.}
\noindent forthcoming baseline measurement and has even deigned to obtain the leave for it for me. If, as is not to be doubted, I receive this, it will be my most agreeable duty to comply with His Majesty's commands« (G.-\textsc{Sch}. Nr. 98). Finally, in a letter of 20 May 1820, \textsc{Gauss} was able to announce that, in consequence of a letter from Count \textsc{Münster} from London in answer to the letter forwarded by \textsc{Schumacher} a year earlier, the King had approved the continuation of the arc measurement through the Kingdom of Hannover (G.-\textsc{Sch}. Nr. 100). The cabinet order of \textsc{Georg} IV, King of Great Britain and Hannover, to the Ministry relating to this had been issued on 9 May 1820; the communication of the Ministry to \textsc{Gauss} followed under the date of 30 June 1820 (Werke IX, S. 431). --- On his participation in the Braak baseline measurement\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Braak lies about 12 km northeast of Hamburg.}\endgroup, which, including the journey, lasted from 12 September to 25 October 1820, \textsc{Gauss} reported to the Ministry on 1 November 1820. Of the \textsc{Repsold} apparatus used on this occasion he judges that it surpassed all those used on other occasions in accuracy, solidity and suitability\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{A definitive determination of the rods never took place, so that the distance Hamburg-Hohenhorn given by \textsc{Caroc}, on which the absolute length of the Danish and of \textsc{Gauss}'s triangulation, as well as of \textsc{Gerling}'s triangles in Kurhessen, rests, can likewise be regarded only as a provisional value. (Compare: Schreiben an den Herrn Doctor W. \textsc{Olbers} in Bremen von H. C. \textsc{Schumacher}, enthaltend eine Nachricht über den Apparat, dessen er sich zur Messung der Basis bei Braak im Jahre 1820 bedient hat, with 2 lithographs engraved by Engineer Captain v. \textsc{Caroc}. Altona 1821.)}\endgroup. \textsc{Gauss} had not waited for the completion of the measurement; he asked \textsc{Schumacher} to inform him of its progress in every detail. On the return journey \textsc{Gauss} learned through v. \textsc{Arnswaldt} that Count \textsc{Münster} intended to arrange what was necessary with the Duke of \textsc{Wellington} concerning the loan of the sector. Before the journey \textsc{Gauss} and \textsc{Schumacher} had agreed to observe the same stars simultaneously in Skagen, where the latter intended to go in May 1820, and in Göttingen. Later Skagen was replaced by Altona. The Danish arc measurement was not completely finished \SourceUncertain{in.}{in} the intended manner during \textsc{Schumacher}'s lifetime; the measurements for connecting the baseline and the triangles took up the following years, and in 1824 an interruption occurred. In 1838 a baseline was then also measured at Amager near Kopenhagen (cf.
\clearpage\SourceLeaf{71}\HistoricalHead{64}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent Den Danske Gradmaaling, Ny Raekke, Hefte 16: \textit{Le Service Géodésique du Danemark} 1816—1916 par V. H. O. \textsc{Madsen}. Kopenhagen 1916).

\bigskip
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-71b}{}\HistoricalHead{64}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\begin{center}\textbf{Section V.\quad Preparations for the Hanoverian Arc Measurement.}\end{center}

\textbf{27. Meridian marks.} At the end of the year 1820 \textsc{Gauss} began various preparations for the arc measurement. They brought him many annoyances and often put him out of humor (G.-\textsc{Sch}. Nr. 106). One important preparation he had accomplished with some effort. After giving up the plan of starting from Hamburg (G.-\textsc{Sch}. N\textsc{r}. 113), he had chosen the observatory in Göttingen as the starting point for the surveys, and he had to set up the arrangements necessary for the observation of an initial azimuth. For this purpose he had at first envisaged two meridian marks, a northern one and a southern one. He succeeded, however, only on the north side in overcoming the difficulties and in securing a view of a hill beyond the village of Weende, which was about 5 km away. The terrain was very well suited to a meridian mark, which projected against the horizon at an altitude of \(42'\)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{A pity, says \textsc{Gauss}, »that \(\alpha\) Lyrae at the lower culmination will still pass several minutes lower; after about 150 years, however, if observations are then still being made here, the star must shine out above it«.}\endgroup. On 14 December the meridian cut was clear, and a provisional mark could be set for the time being.

\textbf{28. Selection of the triangle points.} The difficulties \textsc{Gauss} had in obtaining the 94 triangles measured by \textsc{Epailly} in 1804—05, which connected the southern part of Hannover with Hamburg by a large detour, have already been mentioned (S. 40)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{»The fragments of \textsc{Epailly}'s measurements which I have obtained by various routes put me in a position to restore fairly well a chain of triangles from Herkules to Bentheim and to connect my own with it. At Bentheim the \textsc{Krayenhoff} triangles join on, and to these, at Dünkirchen, the French ones«. (G.-G. 21 February 1822. Cf. G.-O. Nr. 447. 448 and G.-\textsc{Sch}. Nr. 113.)}\endgroup. \textsc{Laplace}, too, could procure for him no complete
\clearpage\SourceLeaf{72}\HistoricalHead{65}{R}{PREPARATIONS FOR THE HANOVERIAN ARC MEASUREMENT.}\HistoricalFoot{XI\,2\textperiodcentered\ Abh.\ 1.}{9}
\noindent list of angles, but only a general map. The selection of the triangle points was greatly hampered by the fact that there was a large gap in the Lüneburg region. Only for the southern part did \textsc{Gauss} obtain individual results by various routes, and he knew all of \textsc{Epailly}'s points. This was one of the considerations that determined him to begin the triangulation from the south, the proximity of Göttingen also being taken into account, because of the easier remedy for difficulties at the beginning of the operations.

He regarded as very essential the connection to those foreign triangulations which touched Hannover in the south, whereby the arc measurement would become capable of extension in this direction. Since 1816 the Prussian General Staff had taken over the surveys for a map, and v.~\textsc{Müffling} had begun a chain of triangles which led through Hessen, Thüringen and Brandenburg, was to connect the French, Bavarian and Austrian networks, and was completed at the end of the twenties. The results already available were readily communicated to \textsc{Gauss}.

\textbf{29. Instruments.} An essential preparation concerned the ordering of the instruments needed for the arc measurement. The efforts concerning the \textsc{Ramsden} sector have already been mentioned (S. 61, footnote); as a portable instrument it was necessary in case an intermediate point, at which the latitude was to be determined, should be inserted as well; further, it was desirable to observe at the southern end point of the arc measurement with the same instrument that had been used at the other end point; finally it seemed important and instructive to test the quality of the instrument with which so many important determinations had been carried out, by comparative observations with this instrument and the \textsc{Reichenbach} meridian circle; the experience gained thereby could then be put to use in the meridian observations of the observatory.

Likewise, already in the summer of 1820, \textsc{Gauss} made suitable arrangements to procure the instruments relating directly to the geodetic part of the arc measurement. For the actual angle measurements he ordered from \textsc{Reichenbach}, whose workshop had just been taken over by his former foreman \textsc{Ertel}, a 12-inch theodolite and a universal instrument\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Gauss} received the universal instrument, ordered chiefly on account of the azimuth measurements, in November 1822 (G.-B. Nr. 135).}\endgroup, which were to be delivered in May and July 1821. In
\clearpage\SourceLeaf{73}\HistoricalHead{66}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent these negotiations, too, he had much vexation, in that he received no answer, although on that account he had also written to \textsc{Soldner} in München (G.-\textsc{Sch.} Nr. 106). His only consolation was that through \textsc{Schumacher}'s agency he would have in hand in March 1821 a small (5-inch) theodolite by \textsc{Troughton} for reconnaissance purposes, and that the latter could also offer him a universal instrument with a broken telescope, the so-called Stutzschwanz, which \textsc{Gauss}, however, afterwards declined.

Much trouble was further caused him by the dilatoriness of \textsc{Repsold}, from whom he wanted a reverberatory lamp in order to make experiments with it. He too gave him no answer, and \textsc{Gauss} received the lamp only in May 1821. The intentions which \textsc{Gauss} had in this will be discussed in context in what follows.

\textbf{30. Assistants.}\quad As an assistant \textsc{Olbers} had proposed a pupil of \textsc{Reichenbach}, \textsc{Treviranus}, but the negotiations did not lead to their goal. As a second collaborator \textsc{Gauss} wanted, for various reasons, to choose an officer. He also had a third in view, for which he thought of G. K. \textsc{Chr.} v. \textsc{Staudt}. Further, he wanted to let volunteers take part as well. At first he had counted on \textsc{Schumacher} letting him have \textsc{Caroc}, »the model of all assistants«\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{»The qualities required for such assistants are not so much especially deep mathematical or astronomical insights as rather lively zeal for the matter, the greatest punctuality and a sense for the greatest accuracy, a certain practical aptitude, some knowledge of building, some acquaintance with the course of business in our country at those authorities with which contacts occur in such matters« (Werke IV, S. 483).}\endgroup{} for the training of his collaborators, but in view of the light work of the first year he dispensed with this support. He finally obtained as assistants two officers of the artillery, Captain \textsc{Müller}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{See S. 60.}\endgroup{} and Lieutenant \textsc{Hartmann} from Hannover (\textsc{Gaede} loc. cit., S. 28 note).

\bigskip
\begin{center}\rule{8em}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{74}\HistoricalHead{67}{R}{THE RECONNAISSANCE OF THE TRIANGLE POINTS AND THE INVENTION OF THE HELIOTROPE.}\HistoricalFoot{}{9*}
\begin{center}\textbf{Section VI.}\\[2pt]\textbf{The Reconnaissance of the Triangle Points\footnotemark[1]) (1821) and the Invention of the Heliotrope.}\end{center}

\textbf{31. Erection of Signals.} After these preparations \textsc{Gauss} began, around the middle of April 1821, the first reconnaissances and preliminary measurements in the surroundings of Göttingen. On the Hohehagen near Dransfeld, about 15 km away, a French signal tower had formerly stood at 508 m above sea level, and the spot, still recognizable, proved exceedingly suitable for a principal triangle point\footnotemark[2]) on account of the very extensive view. On the basis of preliminary measurements made here, \textsc{Gauss} instructed his two assistants, directly on their journey here from Hannover, which they left in the middle of May, to reconnoiter the highest mountain peaks in the Hildesheim region, in order to find a point that could form a triangle with the Hohehagen and the Kötersberg\footnotemark[3]) in the district of Polle, which is visible from it. This, however, did not succeed, and the Kötersberg itself proved unsuitable for the arc measurement. But the Hils near Ammensen and the Kahlberg not far from Gandersheim, which had been a French point, still came into consideration, and the reconnaissance by Captain \textsc{Müller} and Lieutenant \textsc{Hartmann} showed that the Kahlberg, owing to its dense forest cover, which contradicts its name, could be used as a triangle point only with great difficulty, whereas the Hils was very well suited, especially since from it there was a free view northward as far as Hannover, indeed, as later appeared, as far as the Brelinger Berg.

After the arrival of the two collaborators in Göttingen, Lieutenant \textsc{Hartmann}\footnotemark[4]) was entrusted with the construction of the signal on the Hohehagen, while Captain \textsc{Müller}, after one more fruitless visit to the Köters-
\footnotetext[1]{An overview map of the measured triangle systems is found in Werke IX, between S. 434 and 435.}
\footnotetext[2]{Nearly at this spot, in the years 1909---11, a 35 m high Gauss tower of basalt was erected by the Dransfeld Beautification Society, in which there is a bust of Gauss by \textsc{Eberlein}'s hand. The view covers 9000 sq. km.}
\footnotetext[3]{From the Kötersberg the Herkules near Kassel was also visible, which came into consideration for a connection with the Hessian triangles.}
\footnotetext[4]{\textsc{Hartmann} was also charged with clearing a lane through the forest for the southern meridian mark. Of this, however, there is no further mention later.}
\clearpage\SourceLeaf{75}\HistoricalHead{68}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent berg, initiated the construction of the signal on the Hils\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Which an employee of the Karlshütte supervised further.}\endgroup{} and reconnoitered the Kruksberg near Lichtenberg, chosen by \textsc{Gauss} and already lying in the Braunschweig territory. Permission to cut down the high forest located there could easily be obtained.

A uniform reconnaissance of the whole area of the arc measurement did not take place and evidently was not intended either. This omission, which later made itself felt in many respects and caused \textsc{Gauss} many a gloomy hour, is grounded first of all in the difficulties existing at that time: the poor travel connections, the slow transmission of news, the inadequacy of the maps, the difficult lodging in small villages, the costliness and the technical difficulties of building reconnaissance scaffolds, and so on, formed great obstacles. The assistants were little acquainted with the tasks incumbent on them; \textsc{Gauss} first had to instruct them in the use of the scientific aids\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{“While you have in \textsc{Caroc} an assistant on whom you rely completely and to whom you can leave all details, I must first drill my assistants myself, and at least at the beginning involve myself in many details, some of them unfamiliar even to me” (G.-\textsc{Sch}. Nr. 116).}\endgroup{} and took on many things himself that he did not trust them with. Nevertheless, if these reasons had been decisive, \textsc{Gauss} would probably have expressed in letters to his friends his regret at the impossibility case of such systematic preliminary work. There were in any-a also inner reasons that kept him from it. Not so much because he felt himself physically and mentally unequal to the exertions of such an activity lasting several months; rather, still more, the wish to see and to be able to present results of the arc measurement soon will have been alive in him. It was also his working method not to advance a step further before the preceding one was completely secured. This manner, exemplary in theoretical investigations, he also transferred, probably not always to advantage, to the practical geodetic works. In the final analysis, however, it was a new idea that glowed like a spark in his mind and which, kindled into a shining flame, promised to transform entirely the whole procedure of reconnaissance, indeed the layout of the chain of triangles. It was the invention of a new apparatus, the helio-
\clearpage\SourceLeaf{76}\HistoricalHead{69}{R}{THE RECONNAISSANCE OF THE TRIANGLE POINTS AND THE INVENTION OF THE HELIOTROPE.}
\noindent trope, which he long carried within himself before he communicated it even to the closest of his friends.

32. \textbf{Heliotrope.} How long the making visible of the triangle points had already occupied him was shown by the letters of \textsc{Lindenau} (cf. S. 44). He hoped to be able to speak about these things in person with \textsc{Schumacher} in the spring of 1821, when the latter would have come to Göttingen to carry out pendulum observations at the observatory. Through illness and because of the continuation of the baseline measurement this prospect came to nothing. For \textsc{Gauss} it was a matter especially of the question of the design of the signals, whether the same form should be used at all stations, whether the connection of the four pillars at ground level by a cross, customary among the French, was expedient; in short, he wanted to learn of \textsc{Schumacher}'s experiences, whether his signals had proved themselves well with regard to good visibility as well as to stability.

Signal towers seemed to him in general inexpedient in many cases, namely when the objects lie lower than the standpoint and project against the earth, as would be the case, e.g., from the Brocken. Indeed, even the most perfect signal towers, blackened ones that project against the sky, would at very great distances, when one sees one side face illuminated by the sun and one lying in shadow, not be entirely free of a troublesome phase. Therefore he wavered for a time between the choice of day and night observations. The night observations, to be sure, seemed to him to bring great inconveniences, especially if the stations lay on mountains hard of access and far from the quarters. But v. \textsc{Müffling} very urgently advised them and recommended the use of reverberators. \textsc{Repsold} for his part wanted to send him white-fires\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{These are Bengal lights, perhaps through the use of magnesium powder.}\endgroup. At moderate distances the experiments made with the lamps met his expectations\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{At the Beinberg, which \textsc{Gauss}, before the reconnaissance of the Hils, considered as the only possible point from which the Hohehagen, Hannover, Braunschweig and the Brocken could be seen at the same time, a signal visible in the theodolite would, according to his experiments, have had to have very large dimensions. He therefore wanted, with the reverberators (lamps with reflectors) received from \textsc{Repsold} in May 1821 and with two smaller ones ordered from \textsc{Körner} in Jena, to make experiments to make the Beinberg visible on the}\endgroup. But since all the
\clearpage\SourceLeaf{77}\HistoricalHead{70.}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\hspace*{-\parindent}Hohehagen, 70 km away. For the distance Brocken-Inselsberg, however, he believed that this aid would not suffice. See also Appendix.}\endgroup difficulties mentioned in the formation of large triangles were present to his mind from the experiences of others, before he had had his own, he was intent on an entirely new means of remedying them. In measuring the angle Hamburg-Hohenhorn in Lüneburg he had noted in his observation journal: “Hamburg poorly visible, the western window illuminated by the sun hinders the pointing” and later added: “N.\,B. This experience was the first occasion for the invention of the heliotrope made in the autumn of 1820”\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{According to \textsc{Gauss} the instrument is called der (not das) Heliotrop. This name seemed to him especially fitting despite its use in botany and in mineralogy.}\endgroup.

The manner in which he proceeded with this invention is characteristic of his way of working. First he convinced himself, by theoretical investigations resting on photometric foundations, that sunlight reflected even from quite small plane mirrors has sufficient strength to be visible at the greatest distances\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{In the Astronomisches Jahrbuch for 1825 \textsc{Gauss} writes: "With a state of the air that is only somewhat favorable there are now no limits for the size of the sides of the triangles other than those set by the curvature of the earth (Werke IX, S. 466). According to the Göttinger Almanach he is said to have made the remark that this discovery would be greater than that of America if with this instrument we could communicate with our neighbors on the moon. With this agrees the statement: "With 100 mirrors, each of 16 square feet of surface, used together, one would be able to send good heliotrope light to the moon. A pity that we cannot send such an apparatus there with a detachment of 100 men and a couple of astronomers, to give us si[gn]als for determinations of longitude (G.-O. Nr. 446).}\endgroup{} and can be observed much more easily and better than any towers and signals, indeed even better than several \textsc{Argand}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textsc{Aimé Argand} invented in London in 1783 burners with a double air current, on which he wrote the work: \textit{Découverte des lampes à courant d'air et à cylindre,} Genf 1785. The lamps in question were furnished with very accurate parabolic mirrors.}\endgroup{} lamps at night. In order then to make this idea usable, a special instrument was needed by which one can direct the reflected sunlight with the greatest accuracy and reliability, without interruption, toward any point whatever, however distant. He first tried to fasten a mirror to the lid of the telescope of a theodolite and, by means of azimuths and altitudes laboriously computed beforehand, to give it the correct position for throwing the light in a definite direction, but did not reach his goal in this way.
\clearpage\SourceLeaf{78}\HistoricalHead{71}{R}{THE RECONNAISSANCE OF THE TRIANGULATION POINTS AND THE INVENTION OF THE HELIOTROPE.}
In order then to realize his essentially finished design of the heliotrope, he needed a mechanic whose work he could continually supervise, and he found him in the person of Inspector \textsc{Rumpf} in Göttingen, who began the work in the spring of 1821\footnotemark[1]). Further reflection on this subject led him to a second, quite different arrangement of the instrument, on whose construction \textsc{Rumpf} set to work immediately after the completion of an apparatus of the first kind. It is this second construction that one usually has in mind when one speaks of the \textsc{Gauss} heliotrope\footnotemark[2]). (See appendix.)
\footnotetext[1]{\textsc{Philipp Rumpf} was appointed mechanic at the observatory in 1819.}
\footnotetext[2]{Göttinger gelehrte Anzeigen 9 August 1821 (Werke IX, S. 462).}

Even before the completion, \textsc{Gauss} hit upon a third idea: to create, in an admittedly more imperfect way but with an essential saving of cost, a substitute, a vice-heliotrope, as he called it, by fitting up a mirror sextant for the purpose. This device was usable, almost beyond his expectation, at a distance of 2 miles, and made the intended construction of a signal at Lichtenberg unnecessary. The mirrors used for the reflection were 2 inches in width and 1\,\({}^{1}\!/_{4}\) inches in height (5,5 by 4 cm); in the heliotrope of the second construction, "which is actually an instrument quite different from the first", (G.-G. 21. 2. 22) larger mirrors could be mounted (mirror size 6\,\({}^{1}\!/_{4}\) square inches).

In the first experiments with the heliotrope between the observatory and the Hohehagen (15 km), even the light of an illuminated cloud gave the finest target point\footnotemark[3]). Between the Hils and the meridian mark of the observatory (a distance of about 40 km) the light could be seen with the naked eye. \textsc{Encke}, since January 1820 vice-director of the Seeberg observatory\footnotemark[4]), now came to Göttingen in the summer at \textsc{Gauss}'s invitation in order to practice with the vice-heliotrope. While \textsc{Gauss} set himself up with the heliotrope proper on the Hohehagen, \textsc{Encke} went to the Inselsberg, 85 km away from it. The observations and experiments, which lasted from 19 to 29 July, had the most desirable success, and the measured
\footnotetext[3]{In November 1821 \textsc{Gauss} also made a successful experiment with moonlight (G.-\textsc{Sch}. Nr. 130, Werke IX, S. 70). \textsc{Gauss} reported on the first experiments to \textsc{Olbers} (G.-O. Nr. 422, Werke IX, S. 467).}
\footnotetext[4]{C. \textsc{Bruhns}, \textit{Johann Franz Encke}. Leipzig 1869. S. 94.}
\clearpage\SourceLeaf{79}\HistoricalHead{72}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent angles gave such agreement as could hardly have been expected with other signaling.

\textsc{Gauss}, which is no wonder after such successes\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup{}, set a high value on his invention, and indeed he created an aid which has since become indispensable for all daytime measurements of the first rank, since it at the same time lightens the work and increases the accuracy. It is also natural that the great theoretician was filled with pride by his first invention in the practical field, even with greater pride than by the first installation of an electric telegraph\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\endgroup, realized later jointly with \textsc{Wilhelm Weber}, whose significance for posterity has become incomparably greater.\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{On 15 July 1821 \textsc{Gauss} writes to \textsc{Lindenau}: "Yesterday afternoon, since the Amtmannshau lay in shadow and the signal there did not yet appear completed, I began again with the measurement of the angle between the observatory and Hohehagen; while I was occupied with this, a loud cheer suddenly arose among my gunners, and a delicate shining little star showed itself to the naked eye on the ridge 37000 m away. The visibility was afterwards frequently interrupted. . . Yet I obtained 30 angle measurements between Hohehagen, signal, and Amtmannshau, heliotrope, among which precisely those could be made most beautifully where the light could not be seen at all with the naked eyes. Even \textsuperscript{1}/\textsubscript{4} hour before sunset the splendid little star could be seen with the naked eye. Your imagination cannot conceive anything more beautiful than this target point in the late evening hour, when the air was calm and all objects were sharply bounded."\par To \textsc{Bessel} \textsc{Gauss} reports on the favorable experiences with the heliotrope on 26 December 1821 and remarks in this connection: "The heliotrope light has a very essential advantage over every other signal, about which I have often had pretty experiences; namely, the heliotrope light is seen the better the more strongly one magnifies, terrestrial signals on the other hand (at great distances) the worse, for with the latter it is chiefly the paleness that hinders seeing; . . . The matter is easily explained; even with the strongest magnification the heliotrope light remains a point and its light is always the same, but the background is the darker the more strongly one magnifies" (G.-B. Nr. 131).}\endgroup\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Already in connection with the heliotrope \textsc{Gauss} pointed to the "perhaps still more important use of a means that penetrates space so powerfully, for telegraphic signaling in war and peace" (Werke IX, S. 465), and for communication between observer and heliotrope operators he agreed upon and used a sign language (G.-G. 11. 8. 23, Werke IX, S. 382 ff., 395).}\endgroup

If nowadays the \textsc{Gauss} heliotrope is no longer used in its original form but in a simpler construction, the basic principle has nevertheless remained. The simplification would hardly have been feasible at the time when \textsc{Gauss} undertook dic arc measurement, chiefly because of the difficulty of obtaining good mirror glass, of which he himself complains\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\endgroup.\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{G.-G. 19. 5. 1822.}\endgroup

\begin{center}\rule{6em}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{80}\HistoricalHead{73}{R}{THE ACTUAL ANGLE MEASUREMENTS 1821---1823.}\HistoricalFoot{XI\,2 Abh.\ 1.}{10}
\begin{center}\large\textbf{Section VII.\quad The Actual Angle Measurements (1821---1823).}\end{center}

\textbf{33. (1821) Observatory, meridian mark, Hohehagen, Hils, Brocken.} After the signal on the Hohehagen was finished, the actual measurements could begin on 24 June 1821, first at the observatory. Since the \textsc{Reichenbach} theodolite had not yet arrived, \textsc{Gauss} observed with the theodolite borrowed from \textsc{Schumacher}. The second station was the northern meridian mark, where measurements were made from 13 to 17 July. Since \textsc{Rumpf} had meanwhile completed the heliotrope, it could be used for the first time for an angle measurement on a large scale. \textsc{Müller} was sent with it to the Hils. The trial turned out favorably, and there was no longer any doubt that the heliotrope would also be usable for the distance of 85 km between the Hohehagen and the Inselsberg. The Inselsberg, and specifically the triangle point of the Prussian survey, was occupied, as has already been mentioned, by \textsc{Encke} with the vice-heliotrope, while \textsc{Gauss} set himself up with the actual heliotrope on the Hohehagen. From 19---29 July the directions from the Hohehagen to the Inselsberg, the observatory, the meridian mark and a large number of other points were determined. On the Inselsberg \textsc{Encke} was instructed to measure the angle between the Hohehagen and a clearly visible auxiliary point\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{G.-G. 3. 10. 1823. Werke IX, S. 390.}\endgroup{}, which was later to be connected to the Brocken.

The fourth station was the Hils. Since only \textls[120]{one} actual heliotrope was available, \textsc{Müller} had to occupy with it, one after another, the Lichtenberg, the meridian mark, the Brelingerberg\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{The Brelingerberg is not a point of the arc measurement, but was only intersected from the Hils and the Deister. See what follows.}\endgroup{} and the Deister. \textsc{Gauss} for his part used the vice-heliotrope for telegraphic signals when the station was to be changed, and for similar purposes. Before the beginning of the measurements a decision had to be made about the continuation of the work toward the north, since, although all the towers of the city of Hannover were visible from the Hils, it remained doubtful whether one of them would be suitable for the further continuation of well-situated triangles. For this purpose \textsc{Gauss} himself traveled to Hannover
\clearpage\SourceLeaf{81}\HistoricalHead{74}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent and had \textsc{Müller} go still farther north to the highest elevation of this region, the Wohlenberg situated near Meinersen. Since from here only the very top of the market tower in Hannover could be seen, Hannover was given up as a principal triangle point\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{»I remark here that notwithstanding this the position of Hannover will be determined just as precisely as if it were a principal triangle point, just as in general, together with the observations belonging directly to the arc measurement, I always gladly combine at every station, as far as it can be done without considerable loss of time, all those that can be useful for the geography of the Kingdom« (Report to the Cabinet Ministry 7 January 1822).\par
»The supreme purpose of the triangulation as part of the arc measurement is to connect the Göttingen observatory with the Danish triangles, and for this it was most advantageous to make the triangles as large as possible, and therefore to choose the triangle points in general at the highest places, which offer the widest view. These points, however, for the most part have no direct interest for the geography of the Kingdom. Besides the main purpose, however, I have also sought everywhere, as far as possible, to make my operations useful for this. I have determined with care the position of the localities that lie within the range of the principal triangles; some of them with a precision hardly inferior to that of the principal triangle points, but all with such accuracy as can ever be demanded for a survey of the country. Of towns I name Hannover, Braunschweig, Celle, Lüneburg, Neustadt am Rübenberge, Burgdorf. The number of village church towers whose position was precisely determined is very large. The way has been broken to extend this harvest, if it is desired, over a larger part of the Kingdom or over the whole« (Work report for 1822).\par
»Moreover, I also intersected all visible objects as occasion offered, and I must say that I came to love this business with its daily adjustments so much that noticing, ascertaining and computing a new church tower gives me perhaps just as much pleasure as observing a new heavenly body. Before God it is probably all the same in the end whether we have determined the position of a church tower to a foot or that of a star to a second« (G.-B. Nr. 135).}\endgroup. The measurements on the Hils begun thereupon were interrupted by \textsc{Gauss}, in that he returned to Göttingen for one day in order to consult with \textsc{Müller} about the continuation to the north and to inspect the theodolite sent in the meantime by \textsc{Reichenbach}. Then he completed the measurements on the Hils, which had taken up the time from 7 to 27 August.

On 2 September he went, accompanied by \textsc{Hartmann}, to the Brocken, the last triangle point of this year, from which the directions to the Lichtenberg, Hils, Hohehagen and Inselsberg were to be taken. The Hils and the Hohehagen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{The signal on the Hohehagen was set on fire at the end of the year, on which \textsc{Gauss} remarks: »Fortunate that the heliotropes make it dispensable« (G.-G. 15. 11. 21. \textsc{Gaede} S. 82. G.-B. Nr. 131).}\endgroup{} did indeed have signals, but because of the great distances heliotrope light was to be used here too, and \textsc{Müller} was to travel to all four points one after another. However, the weather in the season, which is otherwise
\clearpage\SourceLeaf{82}\HistoricalHead{75}{R}{THE ACTUAL ANGLE MEASUREMENTS 1821---1823.}\HistoricalFoot{}{10*}
\noindent particularly favorable in this region, was so bad that light came only rarely from the Hohehagen, and the Inselsberg had sunshine only once, for a quarter of an hour, within 14 days. Since no better weather could be expected for October, \textsc{Gauss} returned to Göttingen on 3 October, also on account of the expected arrival of the King\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{According to the original program the King wanted to inspect the library, the riding school and the observatory (letter from \textsc{Müller} 19. 8. 1821).}\endgroup. The field work had taken up \(5\,{}^{1}\!/_{2}\) months with slight interruptions and, owing to the relatively cool weather of the summer, had been beneficial to \textsc{Gauss}'s health.

At the end of the year (22 November to 14 December) \textsc{Gauss} traveled to Altona to fetch the \textsc{Ramsden} zenith sector, accompanied by \textsc{Rumpf}, who was to take care of the packing.

\medskip
\textbf{34. (1822) Application of the calculus of probabilities.} That \textsc{Gauss}, amid all the unrest and many-sidedness of his activity, had still occupied himself with theoretical work, in which the only relief that came to his aid was an accidental interruption of the lectures at the beginning of the year (G.-B. Nr. 127), one sees from the publication of the paper: \textit{Anwendung der Wahrscheinlichkeitsrechnung auf eine Aufgabe der praktischen Geometrie} (Werke IX, S. 231). It was, as the choice of the example\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Which used the measurements of \textsc{Caroc} (Werke IX, S. 233).}\endgroup{} suggests, intended in the first place for \textsc{Schumacher} and perhaps prompted by an inquiry from him. It gives the impression that \textsc{Gauss} wanted to show him his condescension in the covering letter accompanying the dispatch, when he remarks in a somewhat brusque form that in writing down such trivial matters he had the same unpleasant feeling that had often accompanied him when giving lectures\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{In June 1821 the Astronomische Nachrichten had been founded by \textsc{Schumacher}. \textsc{Gauss}, invited to collaborate, replies: »If your astronomical weekly comes into being, I shall gladly support it as far as I am able. But of course you can never expect contributions from me that fill much space« (G.-Sch. Nr. 119). This was the external occasion for the paper of \textsc{Gauss}.}\endgroup.

\medskip
\textbf{35. Lüneburg Heath.} The arc measurement had reached its most difficult place, where it approached the Lüneburg Heath. Here heights are almost entirely lacking, and forests prevented distant views. As in the
\clearpage\SourceLeaf{83}\HistoricalHead{76}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent preceding year, \textsc{Gauss} again set out early (28 April) for reconnaissance. In Hannover he did indeed discover that Celle was visible from there, where \textsc{Müller} in the previous year had intersected a wrong tower from the Wohlenberg. But the towers in Celle were completely unusable; on the other hand, \(1\,{}^{1}\!/_{2}\) hours northeast of Celle, on a plateau near Garssen where a French signal tower had stood, he found a usable point that could be connected not only with the Deister but also with the Lichtenberg. In the meantime Captain \textsc{Müller} had visited the Brelingerberg anew and convinced himself that the Lichtenberg could not be reached from it, so that it had to be given up entirely. On the Falkenberg, to which \textsc{Gauss} then turned, not only the Deister and Garssen could be seen, but the Lichtenberg too was recognizable as a narrow fringe above the intervening terrain. With this the Wohlenberg, sighted in 1821 from the Lichtenberg, now also became superfluous; \textsc{Gauss} had chosen it as an \textsc{Epailly} point, just as in general the following of \textsc{Epailly}'s traces often influenced his decisions unfavorably\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Epailly} points were Wohlenberg, Braunschweig, Hannover, Hils, Hohehagen, Deister, Hauselberg, Garssen, Lüneburg, Wilsede, Falkenberg.}\endgroup.

So far everything had gone excellently, but the further continuation to the north from Garssen and Falkenberg caused “unspeakable difficulties”. \textsc{Gauss} had \textsc{Müller} reconnoiter the area west of Falkenberg and north of it, and himself went first to Lüneburg. While \textsc{Müller}'s reconnaissance had no result at all, his own also showed that it would be, if possible at all, enormously difficult to push through southward from Lüneburg, because the Süsing\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{According to \textsc{Andrees} Handatlas and the topographical overview map of the German Reich (1\,:\,200\,000) sheet 58 (Lüneburg) 1904 it must read Süsing; the designation Lüsing, which occurs in various places, perhaps rests on an incorrect reading.}\endgroup{} presented an impenetrable wall. On the other hand he had the satisfaction of establishing the possibility of two triangles right in the heart of the heath: Wulfsode-Hauselberg-Wilsede and Wulfsode-Hauselberg-Falkenberg. But he saw no possibility of a connection with his southern triangles, nor did he find such a link with the northern points as he would have been willing to rest
\clearpage\SourceLeaf{84}\HistoricalHead{77}{R}{THE ACTUAL ANGLE MEASUREMENTS 1821---1823.}
\noindent content with. It was precisely the spot at which \textsc{Epailly} had given up laying a connected triangulation network through the heath\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\textsc{Epailly}, with whom Hauselberg and Garssen remained unconnected, says: “I had the displeasure of losing fifteen days in recognizing the impossibility of carrying a trigonometric network through this part.” “Having been unable to penetrate from Hanovre toward Ulsen, I felt that my only resource was to go down the Weser in order to go back up the Elbe.”}\endgroup.

On 1 June \textsc{Gauss}, his health impaired by the exertions of the journey and by the heat, returned to Göttingen in order to postpone the rest to a time when he would have a larger staff and more complete instruments. He spent 14 days preparing everything for the actual measurement, for which he decided to enlist his sixteen-year-old son \textsc{Joseph} as a third assistant\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Werke IX, S. 411.}\endgroup.

Already on 17 June \textsc{Gauss} arrived in Lichtenberg, in order to begin on the following day the measurements, which were finished on 8 July. The direction to Falkenberg had been greatly disturbed by the moor burning, which lasted a week\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{In the work report for 1824 \textsc{Gauss} complains of the habitually hazy condition of the atmosphere, a consequence of the generally widespread moor burning. In the letter to \textsc{Gerling} of 7. 11. 1822, from which a large part of the above account of the measurements of the year 1822 is taken, \textsc{Gauss} further mentions: “My large mirror, 1 square foot, had even penetrated through the dense smoke of the moor burning, which covered several square miles, from Lichtenberg to Falkenberg, nearly 12 miles, though this smoke had admittedly been too dense for the tiny heliotrope mirrors”.}\endgroup.

From 6 to 16 July the station Deister was occupied. \SourceUncertain{„}{‚}Here the oldest heliotrope, whose rectification had presumably suffered through rough transport, was used to give the heliotrope operator a signal when the direction was good. This summer three heliotropes were always used, and in addition a mirror mounted like a heliotrope for telegraphing. From Garssen \textsc{Joseph} sent the light; the other stations were made visible by \textsc{Hartmann}. During this time \textsc{Müller} had opened the direction from Falkenberg to Wilsede by means of a large cutting\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{“If I count together all the larger and smaller cuttings from the years 1821---1824, from those where perhaps a dozen trees were felled up to the largest, there may have been about 16 or 17 cuttings. The very largest, in extent, was in the Becklinger Holz not far from the road from Bergen to Soltau” (G.-\textsc{Sch}. Nr. 233).}\endgroup{}, whose splendid success gave \textsc{Gauss} all the more satisfaction as he had had to derive the direction in an artificial way from his spring measurements. A
\clearpage\SourceLeaf{85}\HistoricalHead{78}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}%
\noindent signal tree set up on the Wilsederberg he saw in the very middle of the gap when he later came to Falkenberg himself. On 18 July he came to Garssen, where the observations were rendered useless for an entire day by the white tent at Scharnhorst\footnote{G.-G. 5. 9. 1823.\quad Werke IX, S. 389.}, which turned its south side toward him and thereby greatly weakened the heliotrope light. Before he left Garssen, the connection with Hauselberg had to be seriously considered. The direction went through dense woods, partly beeches and oaks, and a cutting would certainly have cost several thousand thalers, and moreover it was not even probable that it would achieve its aim, because the land in between would presumably have been too high or rather not low enough. For the Hauselberg is not a real mountain, but only a somewhat elevated plateau, and even though everything that lies between this point and Garssen lies lower than these two points, in these flat regions the curvature of the earth is in itself an obstacle to the connection. It was therefore indispensable to find an additional intermediate point. After a long search, and when almost all hope had already been given up, the point near Scharnhorst was found, which lies about 40 feet higher than Garssen and from which the Falkenberg could be seen directly, while Garssen could be made visible by means of a couple of cuttings; also, because of the greater nearness and height, there was now more hope that the direction Hauselberg-Scharnhorst could be opened by means of a cutting (through the Haassel, which like a wall cuts off every view on the north side). After \textsc{Gauss} had now also fixed the direction to Scharnhorst at Garssen, he left for Falkenberg on 4 August and lodged in Bergen. The quantity of measurements to be made here, the on the whole not very favorable weather and the necessity of securing the further continuation to the northeast before he left Falkenberg meant that he had to spend five weeks here\footnote{The stay also dragged on longer because \textsc{Gauss} liked to measure all principal angles on at least two different days. The mood he was in is reflected in the letter of 23 August 1822 to \textsc{Schumacher}, to whom he writes: “As yet no definitive plan at all can be made of which it would be \textls[120]{certain} that the difficulties arising in it can be overcome, at least none to which I could already now resolve myself. If only the whole business were over!” (G.-\textsc{Sch}. Nr. 151).}. Given the uncertainty whether Hauselberg-Scharnhorst could be opened through a
\endgroup
\clearpage\SourceLeaf{86}\HistoricalHead{79}{R}{THE ACTUAL ANGLE MEASUREMENTS 1821—1823.}
\noindent cutting, he took the precaution of also fixing at once a direction Falkenberg-Breithorn, namely toward a point found in the meantime, from which Wilsede (but not Wulfsode, which, however, after the opening of Falkenberg-Wilsede was not very essential) was visible; the hope of a connection with Scharnhorst by means of a cutting appeared greater than with Hauselberg.

On 7 September \textsc{Gauss} left Falkenberg and turned to Hauselberg\textsuperscript{1}). Unfortunately he found here in the very first minute that the terrain on which the Haassel wood stands did not have enough depression\textsuperscript{2}) and that bringing in Breithorn became indispensable. Yet he did not want to lose the measurements relating to Hauselberg and therefore decided to retain both points\textsuperscript{3}). But in order to be able to do this, the line Hauselberg-Breithorn, blocked by a forest, also had to be opened. With favorable weather and the most strenuous work, however, in 6 days not only were all measurements on the Hauselberg completed\textsuperscript{4}), but also

\vspace{1ex}\noindent\rule{.25\textwidth}{.4pt}\par\vspace{.5ex}
{\footnotesize
1) On the Hauselberg \textsc{Gauss} could not receive any letters at all. He describes the quarters with humor from Barlhof, his place of residence near Wilsede: “The stay here is not quite so bad as I had feared after all, incomparably better than in Ober Ohe, from where I dealt with the Hauselberg and Breithorn. There lived a family whose head writes himself ‘\textsc{Peter Hinrich von der Ohe zur Ohe}’ (if he can write), whose property is perhaps 1 square mile in size, but whose children herd the swine. Many comforts are entirely unknown there, e.\,g. a mirror, a privy and the like. Thank God that I have survived the 10-day stay there, and, in the cool weather that suits my body, survived it quite well” (G.-\textsc{Sch}. Nr. 157).

2) \textsc{Gauss} remarks on this: “You see that I always let calculation and measurement keep pace with each other, and had procured for myself the means of knowing \textls[120]{exactly} in advance the direction and depression from Scharnhorst to Hauselberg. Without this procedure, which seldom let me get to rest before midnight, I certainly would not have got through” (G.-G. 7. 11. 1822).

3) \textsc{Gauss} consoled himself with the realization: “This gives such manifold invaluable checks, and in the end every measured angle must contribute pro rata” (G.-G. 7. 11. 1822). “It would be desirable to have \textls[120]{such} tests in every measurement. There are measurements in which the sums of the three angles are certainly wrong by \(2''\) to \(3''\). Indeed the test by means of the sum of the angles is within everyone's reach; that by diagonals is less so, however easy it may be for a mathematician, and one cannot resist the suspicion that the former test may sometimes have served, if not to falsify the observations, then at least to \textls[120]{select} somewhat (one notices a tendency to this even in \textsc{Delambre})” (G.-B. Nr. 135).

4) On the Hauselberg \textsc{Gauss} measured only angles between Falkenberg, Wilsede (from where \textsc{Hartmann} sent him heliotrope light) and Wulfsode, and what was required for judging the possibility of the cutting toward Eschede (station Scharnhorst).\par}
\clearpage\SourceLeaf{87}\HistoricalHead{80}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent also during this time a stone pedestal set up on Breithorn\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Owing to the scarcity of stones in the heath, gravestones had to be fetched for this purpose from a distance of several miles. At all triangulation points a built-up stone pedestal about 3\textsuperscript{1}/\textsubscript{2}—4 feet high served for setting up the heliotrope and the theodolite. At the station Garssen, because of the too small dimensions of the pedestal, the theodolite had to be set up somewhat apart from the heliotrope place.}\endgroup{} and at the same time the cutting from Breithorn to Scharnhorst through the Haassel for the most part completed\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Captain \textsc{Müller} had carried out the two cuttings from Breithorn to Hauselberg and from Breithorn to Scharnhorst with so much precision that, as soon as the last tree fell, the already built pedestals appeared in the middle of the narrow gap (G.-\textsc{Sch}. Nr. 155)\SourceUncertain{.}{,}}\endgroup. He therefore went at once to Breithorn, set up his instruments and began the observation immediately after the last tree had fallen. »This cutting has really become a kind of mathematical triumph; when the last tree fell, I had the Scharnhorst pedestal between the two vertical threads« wrote \textsc{Gauss} to \textsc{Gerling}. The one and greater part of the difficulty was thus happily overcome\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Cf. G.-G. 7. 11. 1822.}\endgroup. For the further continuation in the north the Timpenberg had already been found earlier, which could be connected with Wulfsode, Wilsede and Hamburg, so that by this the connection with Hamburg was already entirely possible; yet \textsc{Gauss}, because of the somewhat acute angle at Hamburg, would gladly have taken in the connection Timpenberg-Lüneburg as well (which passes through the end of the Süsing). Now it was indeed possible to observe in Wulfsode from 18—21 September, but unfortunately Lüneburg was not to be seen. Therefore \SourceUncertain{\textsc{Gauss}}{\textsc{Gaüss}} went on 22 September to the intermediate point Timpenberg, where he convinced himself that a cutting toward Lüneburg already begun did not lead to the goal and therefore had to be abandoned. Thus for this year the insertion of a further intermediate point had to be given up; on 23 and 24 September the measurements in Wulfsode were completed. From 26 September to 7 October the measurements in Wilsede, although very numerous, were quickly dispatched, where two of \textsc{Schumacher}'s points, Syk and Hohenhorn, could also be seen and fixed. Light could also be sent from there to Hohenhorn. In Wilsede \textsc{Gauss} measured on one day, in very fine air, 150 angles without heliotrope light, which he succeeded in doing to the same extent only twice more during his entire observing activity. As the ninth and last station of the year 1822 there followed
\clearpage\SourceLeaf{88}\HistoricalHead{81}{R}{THE ANGLE MEASUREMENTS PROPER 1821---1823.}\HistoricalFoot{XI2 Abh. 1.}{11}
\noindent Scharnhorst as well, where, since the days were already shorter and in the mornings as a rule nothing at all could be measured sharply, he postponed the measurement of the angle between Deister and Lichtenberg to the next year and on 13 October, after a stay of three days, broke off the work of this year\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{This angle was not measured later either. On the work of this year \textsc{Gauss} further remarks to \textsc{Gerling} in the letter of 7. 11. 1822, from which the above account is taken in large part and often word for word: »My network could have been arranged somewhat more simply if I had already known last spring what I know now. For Scharnhorst could be connected directly with Deister and Lichtenberg by means of a couple of easy cuttings. In this way Garssen and Hauselberg could thus have been left out entirely. But what would be possible now was as good as impossible then. For how could these quite inconspicuous places near Scharnhorst and Breithorn have been found, their usefulness recognized and their exact position determined for the purpose of the cuttings, if the measurements related had not already gone before? If time and circumstances permit, I should very much like still to measure the angles of the triangle Lichtenberg---Deister---Scharnhorst« (see above). »The whole line Scharnhorst-Breithorn (11218 meters) has no insurmountable obstacles to being measured as a baseline. \textsc{Schumacher}'s baseline (in the enclosed drawing crossing the line from Hamburg-Syk) holds not much over half the length«.}\endgroup.

\textbf{36. Prize problem, Theoria combinationis, Pars II.}\quad After the exertions and the unrest of the nearly half-year absence from Göttingen, \textsc{Gauss} found at home a heap of very disagreeable business, which broke up his time and prevented a free disposition of mind.

All the more admirable is it that he was able to send off the prize problem, with which he had only begun to occupy himself seriously in the preceding winter, to \textsc{Schumacher} already in December. To be sure, he restricted his astronomical observations in this winter, also in order not to endanger his weakened health through the cold.

In consequence of a peculiar misunderstanding of a notice in the Leipziger Literaturzeitung, according to which of two works submitted to the Copenhagen Society none had been found worthy of the prize, \textsc{Gauss} at the beginning of the year 1823 requested the immediate return of his treatise on the transformation of surfaces, as he briefly called his competition paper, especially since he had taken no copy (which \textsc{Schumacher}, however, had at once had made by \textsc{Nehus}). \textsc{Schumacher} was able to explain to him that it had concerned an entirely different prize problem.

\textsc{Gauss} also took up other theoretical investigations again with success and in February was able to let the second part of the \textit{Theoria combinationis} follow the first after
\clearpage\SourceLeaf{89}\HistoricalHead{82}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent an interval of two years. Two problems contained in it were perhaps prompted in part by the practical geodetic work. The one concerns the inclusion of a new observation (Art. 35), the other a subsequent change in the weight of an observation (Art. 36), and shows how the result is improved without repeating the whole computation.

\textbf{37.} (\textbf{1823}) \textbf{Plans for extending the arc measurement}. For the field work\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{On 30 March \textsc{Gauss} wrote to \textsc{Olbers} (G.-O. Nr. 469): »Very little was lacking for my arc-measurement work and everything of the kind to have come to a complete end all at once, through a fall that I took eight days ago from an unbroken horse onto the pavement. This time, however, I have literally got off with a black eye, i.e. with some flesh wounds on the arm, on the nose, and a bruise just under \textls[120]{the} eye which alone I can use for observing. Now my wounds are already completely healed again and only some rainbow colors remain under the eye. The eye itself was not affected at all«.}\endgroup{} two necessary supplements stood in the foreground this year: the connection with the Danish arc measurement and the linking with the Hessian triangles. That the measurements had advanced more rapidly and become better in the past year, \textsc{Gauss} believed he owed to the help of his son alongside that of his older collaborators\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{»The actual measuring work lasted four months this year, namely until the middle of October, and during this time nine principal triangle points were completed: in the year 1821 only five could be taken in hand in a not much shorter time; this so much more rapid progress is chiefly to be ascribed to the increase in the number of assistants and of heliotropes; but still more important is the gain obtained from it in the increase of the accuracy of the measurements themselves.« Werke IX, S. 411. »My eldest son has taken part in the work this year as in the two preceding years, and has acquired so much liking for practical work that he has given up his earlier decision to study law and has entered our artillery corps as a cadet. He has much skill for practical work, but not so ardent a love of abstract speculation that I could have liked to see him devote himself to mathematics ex professo. Now, I think, he is in the right place«. G.-B. Nr. 146.}\endgroup. With a fourth assistant and a further heliotrope he would, in his opinion, have got still farther, but the greatest possible saving of costs had repeatedly been urged upon him. Nevertheless he considered engaging a nephew of \textsc{Olbers}, \textsc{Adolf Kulenkamp}, who had studied under \textsc{Bessel}, in the event that his measurements should be extended further. Indeed he was entertaining the plan of extending his triangulation westward, in order to connect with \textsc{Krayenhoff}'s triangles and in this way to bring about a connection with the Anglo-French
\clearpage\SourceLeaf{90}\HistoricalHead{83}{R}{THE ACTUAL ANGLE MEASUREMENTS 1821---1823.}\HistoricalFoot{}{11\textsuperscript{*}}
\noindent meridian arc. He considered these measurements, in connection with azimuth determinations at Bentheim or another western place, just as important with regard to the highest purpose, namely in respect of the figure of the earth, as the measurement of the degree of latitude. No less highly would the benefit for the geography of the Kingdom of Hannover have to be valued, if the measurements encompassed so much larger a part of it. He set store, however, on being called upon to undertake this extension of his arc measurement, and asked \textsc{Olbers} to set such a proposal in motion through his connections with the Bremen authorities. An acceleration of this matter was all the more desirable to him as he feared that his triangle points, at which almost no stone pedestal had remained undamaged, might be lost\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{\textsc{Gauss} nowhere provided for a fixing or securing of his triangle points. Even on the pedestals the actual triangle points were not fixed. The target points were sometimes recognizable, by means of the circles that \textsc{Gauss} described through the three foot tips of the heliotrope, as the center of the circle. Cf. G.-\textsc{Sch}. Nr. 252.}\endgroup).

\textsc{Olbers} took this up and brought it about that the Bremen Senate, through Burgomaster \textsc{Schmidt}, applied to the Hanoverian government for this survey, since it was also of practical importance in particular for the city of Bremen. Bremen declared itself ready to provide an assistant, and since \textsc{Kulenkamp}'s application was withdrawn, \textsc{Gauss} had in view the student \textsc{Klüver}, likewise named by \textsc{Olbers}, who had already been with \textsc{Gauss} in Göttingen and was favored by the Bremen Senate. To test his usefulness, \textsc{Gauss} proposed to entrust him with the reconnaissance of \textsc{Epailly}'s point Haverloh near Verden. The question was to decide whether the triangle Haverloh-Wilsede-Falkenberg was possible. That Bremen, Asendorf and Wilstädt were visible there, \textsc{Gauss} assumed without further ado. This reconnaissance, in which the hydraulic engineering inspector \textsc{Blohm} from Bremen also took part with his brother, remained insufficient at first. Since, because of \textsc{Schumacher}'s return from Kopenhagen to Altona, which was not due until the end of May, the connecting measurements near Hamburg had to be postponed, \textsc{Gauss} decided to travel to Bremen himself on 15 May. On the way there he learned in Hannover that the ministry was putting nothing
\clearpage\SourceLeaf{91}\HistoricalHead{84}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent in the way of his plans\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{»From the remarks of Privy Cabinet Councilor \textsc{Hoppenstedt} and of the Minister v. \textsc{Arnswaldt}, whom I spoke with today, it emerges that the extension of my measurements westward will probably be left to my own discretion. Although I would prefer to find a real interest in the matter rather than merely that I am allowed to go ahead, I shall nevertheless not withdraw from so useful an undertaking«. G.-O. Nr. 476.}\endgroup. He wanted to fix from a tower in Hannover a large number of points that had been intersected from the Deister, which, however, he carried out only later. He proceeded here from the view that in general it was much shorter, cheaper and more precise to determine the towers lying inside a triangle of the first rank by intersections from the principal points with a »superior« instrument, than by a system of so-called triangles of the second and third rank with a subordinate instrument (G.-O. Nr. 474). On 19 May he set out from there for Bremen and Rothenburg\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Near the Butlerberg.}\endgroup\ where he remained until the 28th. He examined in particular the horizons of the Bremen towers, while \textsc{Müller} followed this with a longer reconnaissance journey between Bremen and Wilsede.

\textbf{38. Timpenberg, Niendorf, Lüneburg, Hamburg, Altona, Hannover, Göttingen, Brocken, Hohehagen.} On 30 May 1823 \textsc{Gauss} began the actual work of this summer, namely on the Timpenberg. At Niendorf, the following station, which could be reached from his place of residence Bäzendorf only by a laborious walk on foot, the connection with Timpenberg first had to be created by a cutting through the wood. There 7 principal triangle points were to be seen, but the more distant among them, such as Hamburg and Syk, were hard to make out. On 11 June, however, he was able to leave for Lüneburg, to which \textsc{Caroc} sent heliotrope light from Lauenburg. Wilsede, Hamburg, Hohenhorn\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{The tower at Hohenhorn had been rebuilt after 1818; all measurements relating to it therefore had to be repeated, since no fixed mark on the tower had been determined. \textsc{Gaede} S. 44, Anm. 108.}\endgroup, Niendorf were sighted. In connection with these observations it is mentioned that with the heliotropes an auxiliary mirror was used in the late afternoon hours, such as is also used nowadays. On 24 June the observations at Lüneburg were concluded, and \textsc{Gauss} could now meet \textsc{Schumacher} in Altona. The Michaelis tower in Hamburg\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{»The Hamburg tower, which at Nindorf, Timpenberg and Lüneburg, owing to the hazy smoke-filled state of the air, almost always}\endgroup\ proved to be a very unsuitable station
\clearpage\SourceLeaf{92}\HistoricalHead{85}{R}{THE ACTUAL ANGLE MEASUREMENTS 1821---1823.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{looked very pale, has plagued me greatly, as has the Lüneburg one at Hamburg, and in general the measurements in those regions are not quite as precise as the earlier ones, to which, moreover, the perpetual swaying of the towers has also contributed. The Michaelis tower in Hamburg was never still as long as I was there; the horizontal pendulum-like swayings often exceed \textsuperscript{1}/\textsubscript{2} minute. Of all my triangle points this tower has been the very worst as a station and (the Brocken excepted) also as a target point«. G.-G. 27. 7. 1823. Werke IX, S. 382.}\endgroup
\noindent because of the uncertain and inconvenient setup, so that \textsc{Gauss} went for one more day (27 June) to Blankenese and sighted 27 points here.

On 21 July a dangerous illness of his wife called him back to Göttingen; on the way he stayed in Hannover on 19 July and on this one day made over 100 pointings on church towers and other points in the Hildesheim region. In the recent period he had corresponded on various occasions with \textsc{Olbers} about the reconnaissances in the west, and had negotiated with \textsc{Schumacher}, whom he very urgently advised to have Niendorf and Wilsede manned with heliotropes from Hohenhorn, which \textsc{Schumacher} had to occupy once more anyway\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\endgroup. In Göttingen \textsc{Gauss} made measurements from 22 August to 3 September, presumably for the determination of the azimuth of the side Observatory (theodolite station 1823) --- Northern meridian mark (Werke IX, S. 318. G.-G. 26. 12. 1823).
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Page 84, footnote 3.}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{»On the stones [in Wilsede and Niendorf] the actual triangle points will still be quite easy to recognize, and at the same time the circles in which the heliotrope tips are to stand. Should this, however, not be the case, then in Wilsede the center of the square stone block is to be taken as the triangle point; in Niendorf, on the other hand, the triangle point is to be put 10,5 mm east and 6,0 mm south of the center, if one regards the side faces as running from N to S or from O to W (which is actually not exact, since the orientation deviates by 20 degrees)«. G.-\textsc{Sch}. Nr. 182.}\endgroup

\textbf{39. Endpoint of the arc measurement.} \textsc{Schumacher} had had a detailed conversation with his King, in which the King spoke much of local attractions and expressed misgivings about Skagen as the endpoint of the arc measurement. To him Helgoland seemed rather more suitable and an excellent astronomical station. \textsc{Gauss} refers to this when he writes to \textsc{Schumacher}: »Although Helgoland would in itself be a good point for astronomical observations, I nevertheless do not quite see that any considerable benefit for the figure of the earth could be drawn from it, at least not that it would make Skagen dispensable. For the polar altitude will be only about 54 degrees 12 minutes, hence the amplitude between Göttingen and Helgo-
\clearpage\SourceLeaf{93}\HistoricalHead{86}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent land 2\textsuperscript{1}/\textsubscript{2} degrees, much too small to be able to decide anything about the figure of the earth, and still less would the comparison with Lauenburg, Altona and Lysabbel lead to anything in this respect, not to mention that it lies all too far from the meridians of these places; but just as little would it give a usable measurement of an arc of parallel, because in this respect the difference of longitude is again too small. But that astronomical observations at this place, once it had been linked to the triangles\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{»As regards the connection of Helgoland with the continent, I almost believe I can spare you the investigation of its possibility. It can not only be connected with Wangeroog and Neuwerk, but has actually already been connected by \textsc{Epailly}, although his measurements themselves are not to be obtained, and so are as good as nonexistent. He has also designated the connection with St. Peter, on the Schleswig coast, as possible, just as that between St. Peter and Neuwerk«. G.-\textsc{Sch}. Nr. 182.}\endgroup{}, would certainly have their value as an accessory to the others, and in order to obtain one more empirical datum about suspected irregularities, I gladly admit.«

On 13 September \textsc{Gauss} went once more to the Brocken\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{»Your expression, if I wished to point from the Brocken at heliotrope light and did not prefer the little house etc., seems to indicate some misunderstanding of the motives for whose sake I might go to the Brocken a second time. The sharp determination of the direction to the Inselsberg is indeed a principal aim. . . . This one reason alone would alone not yet justify me with regard to the renewed visit. My angle measurements of 1821 toward my own principal points had turned out too meager, owing to the itinerant heliotrope and unfavorable weather, and not entirely worthy of the whole, for which reason I wished to repeat these by simultaneous manning with heliotropes, and likewise afterwards to return once more to the Hohehagen and the Hils«. G.-G. 11. 8. 1823. Werke IX, S. 382.}\endgroup, in order to repeat the deficient measurements of 1821, although the discrepancy of \(3\overset{\prime\prime}{,}7\) in the triangle Hohehagen-Hils-Brocken was to be traced back for the most part to the measurements on the Hils. At the same time the connecting measurements to the Hessian triangulation could be carried out\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textsc{Gerling} to \textsc{Gauss}, 4 August 1823. »Through the points Inselsberg, Meissner, Herkules the connection of the Hessian triangles with your arc measurement, and of the latter with the Bavarian side Taufstein-Oberreisig, would then be effected, to which is further added the Feldberg, which, if I am not much mistaken, the Bavarians also have in their system«.\par »Meanwhile in the neighboring Electorate of Hesse a trigonometric survey of the country had been begun under the direction of Professor \textsc{Gerling}, in which the principal triangles were to be measured with exceptionally good means and with all attainable accuracy. A connection of these with the Hanoverian triangles was therefore all the more important, because thereby these had to be brought into connection with the Bavarian triangles, and the triangulations carried out in various parts of Europe}\endgroup, for which purpose \textsc{Gerling} went to
\clearpage\SourceLeaf{94}\HistoricalHead{87}{R}{THE ACTUAL ANGLE MEASUREMENTS 1821---1823.}
\noindent the Inselsberg. The weather, however, was very unfavorable, and \textsc{Gauss} sat in fog for 3 days right at the beginning. On 27 September he left the Brocken and observed only from 5 to 16 October on the Hohehagen, with which he concluded his works, which in this year had kept him away from Göttingen for 2\,\({}^{1}\!/_{2}\) months. Afterwards the weather became more favorable again; but since he had already dismissed \textsc{Hartmann}, he could no longer repeat the measurements on the Hils. Around this time \textsc{Schumacher} too had only just got to completing the station Hohenhorn, where, however, he did not observe Wilsede and Niendorf, because he could send no one there to operate the heliotrope.

The intention which \textsc{Gauss} had had at the beginning of the arc measurement, to connect Göttingen with Hamburg by a chain of triangles as large as possible, could not be realized. On the contrary, the picture of his triangulation network was rather complicated. The check by diagonals, which had at first arisen out of necessity, did indeed bring variety into the adjustment, and satisfaction through the reliability and the agreement of the results. In a time when observers, if they did not falsify their measurements, nevertheless selected them with a view to agreement, it was a model worthy of imitation and showed a new application of the method of least squares. But thereby the work which \textsc{Gauss} had taken upon himself alone was increased. At the stations he was busy at his desk until midnight\textsuperscript{1}), and even in November the adjustment occupied him, which he had already once carried out in vain owing to the inclusion of a faulty station tableau\textsuperscript{2}).

\par\vspace{1ex}\noindent\rule{.3\textwidth}{.4pt}\par\vspace{.5ex}
{\small
\noindent by their linking into one whole obtain a manifoldly increased value in a higher scientific respect. That connection of the Hanoverian and Electoral Hessian measurements was carried out in the late part of the year 1823; the latter, however, have since remained unfinished, although as much as was required for a makeshift connection of the Hanoverian with the Bavarian triangles, namely the measurement of at least two angles in all triangles necessary for the connection, was completed in the year 1823«. (\textsc{Gauss}, \textit{Die trigonometrischen Messungen im Königreich Hannover, c.} 1830, Werke IX, S. 402.)

1) »Almost every evening I make a new edition of the tableau [in the indirect station adjustment], where it is always easy to make improvements. With the monotony of the business of measuring this always provides a pleasant entertainment« (Werke IX, S. 280, G.-G. 26. 12. 1823).

2) »I have in these days carefully adjusted the system of my principal triangles, so that not only the sum of the angles of each individual triangle, but also the ratios of the sides in the\par}
\clearpage\SourceLeaf{95}\HistoricalHead{88}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\hspace*{-\parindent}crossed quadrilaterals and pentagons agree exactly, and this without any arbitrariness, without selecting, without excluding, everything according to the rigor of the calculus of probabilities. There are altogether 26 triangles, in which all the angles have been observed by me myself. The greatest sum of the errors is \(2\overset{\prime\prime}{,}2\) in a triangle where the pointing was very difficult on one side; the next greatest is \(1\overset{\prime\prime}{,}8\). None of the 76 directions that occur has been changed by a whole second in the adjustment; the greatest change amounts to \(0\overset{\prime\prime}{,}813\) for the above-mentioned side from Nindorf to Hamburg. What I call the mean error according to my new theory of probability is, for the directions, \(0\overset{\prime\prime}{,}48\)« (G.-B. Nr. 140. Werke IX, S. 359). Compare the letter to \textsc{Bohnenberger}, Werke IX, S. 366. »I have now completed the laborious adjustment of all my measurements of 1821—1823, as far as it concerns the principal triangles, so that now not only the sums of the angles of the individual triangles, but also the ratios of the sides in the crossed quadrilaterals and pentagons fit one another exactly, and this according to the strict principles of the calculus of probabilities, without anger or partiality, and without any arbitrariness« (G.-O. Nr. 484. Werke IX, S. 319).}\endgroup
\textbf{40. Relative deflection of the vertical of Altona with respect to Göttingen.}\quad After completing his adjustment, \textsc{Gauss} had transferred the geodetic latitude of Altona from Göttingen and communicated the value obtained to \textsc{Schumacher}. \textsc{Schumacher} now compiled his observations of the polar altitude with the \textsc{Reichenbach} circle in Altona and, for comparison, also isolated ones obtained with the Stutzschwanz and with the meridian circle lent by \textsc{Lindenau}, and thereby found that the polar altitude came out \(5\overset{\prime\prime}{,}2\) smaller than followed from the transfer; \textsc{Gauss} comments on this on 20 December 1823 (G.-\textsc{Sch}. Nr. 192): »The difference of your polar altitude found with the meridian circle is very remarkable. If it is confirmed\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{In the \textit{Bestimmung des Breitenunterschiedes zwischen Göttingen und Altona} (1828) the difference came out as \(5\overset{\prime\prime}{,}52\). Werke IX, S. 49.}\endgroup{} shortly after frequent reversing, as I do not doubt, then it gives a proof, decisive for me, of the irregular progression of the direction of gravity, without our being able to point to a cause for it in the visible surface of the earth. But otherwise, it seems to me, we may not state this phenomenon, and I cannot entirely agree with your previous letter\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Schumacher} had written: »I have to communicate to you, my much revered friend, a result that will interest you. Namely, that my observations so far with the \textsc{Reichenbach} meridian circle show that the flattening used by you (derived, I believe, from Walbeck) does not fit the arc between Göttingen and Altona«. G.-\textsc{Sch}. Nr. 190.}\endgroup{} when you say that the cause can be sought nowhere else than in the flattening used by me. The ensemble of all the observations imperiously demands this flattening or one differing little from it, and if, as experience shows, everywhere
\clearpage\SourceLeaf{96}\HistoricalHead{89}{R}{THE ANGLE MEASUREMENTS PROPER 1821---1823.}\HistoricalFoot{XI\,2 Abh. 1.}{12}
\noindent over moderate stretches other curvatures appear, this proves only that on a small scale the earth is not an ellipsoid at all, but deviates, as it were in wave-like fashion, from the ellipsoid that represents the earth on a large scale. If one wishes to represent small pieces by an individual ellipsoid, it is then all the same whether one assumes another flattening or another major axis, since this is always only a kind of makeshift for interpolation«. Following on this, \textsc{Gauss} proposed to determine the latitudes of the two observatories in Altona and Göttingen with the \textsc{Ramsden} zenith sector in late summer 1824. In addition he recommended making simultaneous observations of the same stars with the two \textsc{Reichenbach} circles in the coming winter.

This series, which was to be limited to one hour of sidereal time and placed at a suitable time of observation\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{»On this occasion I remark that in general I dislike observing in the early hours before daybreak; I always find my eyes much weaker then, and would rather stay up until two o'clock, if need be, than get up at 5 or 6 o'clock«. G.-\textsc{Sch}. Nr. 192.}\endgroup, \textsc{Gauss} could not bring about at once, because of the illness of his wife and of his time, which was in any case broken up for his other work by two courses of lectures. Only in January and February of the following year, 1824, did he succeed in carrying out the plan and in obtaining a confirmation of the existing difference between the astronomical and the geodetic connection of the two observatories. The comparison of the Göttingen polar altitude with that observed by \textsc{Zach} on the Brocken with an admittedly inferior \textsc{Lenoir} instrument gave a deviation of \(15''\) in the opposite sense for the arc Göttingen-Brocken, and \textsc{Gauss} could now no longer doubt the irregular progression of the direction of gravity; he even considered it possible that a distance of a couple of hundred paces could already show anomalies\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{A somewhat unclear question from \textsc{Schumacher} prompted \textsc{Gauss} to a more general clarification: »Your question, if several points of a network are determined astronomically and give amplitudes that do not agree with the calculation, which one should then be valid, since local attractions would be possible at A as well as at B etc.? I do not entirely understand. For \textls[120]{each} point \textls[120]{the} polar altitude that has been found astronomically holds, insofar as the observations all deserve confidence. The phenomenon consists, after all, merely in this, that the polar altitudes do not keep pace with the terrestrial distances. By the expression \textls[120]{local} attractions, it seems to me, everything is already placed in a false light. The uniform progression of the polar altitudes presupposes that the earth is regularly formed in its interior, and falls away if this presupposition is incorrect. I find nothing striking at all in this and do not see why one}\endgroup. Apart from the zenith-star observations made in large part by \textsc{Hansen}
\clearpage\SourceLeaf{97}\HistoricalHead{90}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{should want to assume merely \textls[120]{local} disturbances. But if by your question you mean how one should set the polar altitude of \textls[120]{other} points, i.\,e. of those where \textls[120]{no} astronomical observations have been made, then the answer is easy: \textls[120]{We then entirely lack the necessary data for it, and we can do nothing more than apply a suitable interpolation.} Properly speaking, however, the exact astronomical polar altitude interests no one but the astronomer who wishes to make, or has made, observations of adequate fineness at such a place again. For every merely human use where the greatest accuracy is required, i.\,e. a greater one than the astronomical anomalies admit, one should use the geodetic true position of the places relative to one another». G.-\textsc{Sch.} Nr. 197.}\endgroup
\noindent in Altona, \textsc{Schumacher} also communicated the latitude of Lauenburg, which he had obtained from observations with the \textsc{Troughton}(?) sector. \textsc{Nehus} had also used the winter months to make azimuth determinations there with the sun. From these \textsc{Gauss} was able to calculate a difference of azimuth from the geodetic value of \(2\overset{\prime\prime}{,}4\).

\textbf{41. Occupation with Krayenhoff's and other triangulations.} In the winter of 1823/24 \textsc{Gauss}, although he did not yet have in hand any decision of his government on the continuation of the measurements to the west, occupied himself thoroughly with \textsc{Krayenhoff}'s triangles, which to his regret he found to be far from as accurate as he had assumed\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{“Either \textsc{Mr. Krayenhoff} cannot have made his adjustments properly, or his angle measurements involve, in a hidden manner, much greater errors than one should expect from the check by the three triangle angles and the angles of the horizon round, and in the latter case one is justified in believing that the stated observed angles have at least been chosen with partiality, in order to force these closures of the individual triangles and rounds of the horizon. Truly, with geodetic observations it is even much more necessary that the original measurements be laid before us than with astronomical ones, where so easily many volumes full of observations are printed, from whose chaff one will never make use of a single grain of wheat” (G.-\textsc{Sch.} Nr. 192).\par “Even \textsc{Krayenhoff}'s measurements have not yet been made known to me in sufficient detail. The tableau from p. 55 to 86 ought to be more circumstantial and ought to contain all the observations, for it has become almost a certainty to me that \textsc{Krayenhoff} made a selection in order to obtain a good closure of the angles to \(180^0\) and \(360^0\). From this closure one would take the measurements to be much more accurate than they really are, for in order to bring the polygons into agreement \textsc{Krayenhoff} had to apply much larger changes, in part, in the northeastern part, quite barbarous changes. Compare, e.g., the observed angles pg. 83 with those which he takes as the basis in his definitive tableaus .\ .\ .\ .\ Admittedly he observed in the NW part with a small circle, but whence then always the good closures of the individual triangles and of the horizon round. And \textls[120]{such} errors are surely not to be forgiven even with a small circle, which moreover he calls perfectly executed; and most disconcerting is the parallax about which he complains on pag. 17; why then did he not set the threads in the focus, or, if no adjustment of the threads was possible with the instrument, why then did he not have a device made for it? This, it seems to me, is quite unforgivable. In the southern part, it is true, there do not \textls[120]{seem} to occur such large}\endgroup. He had then
\clearpage\SourceLeaf{98}\HistoricalHead{91}{R}{THE ANGLE MEASUREMENTS PROPER 1821---1823.}\HistoricalFoot{}{12\textsuperscript{*}}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent errors, but nonetheless larger ones than one should expect from the closure of the triangles and of the round. It is at least a piece of luck that \textsc{Krayenhoff}'s network offers within itself so many telltale checks. But what is one to think of measurements where, without polygons and without diagonals, merely a chain of triangles runs on, if one has reason to call into doubt the sincerity and impartiality of the observers. The calculation of the spherical excess is all too easy, and it is therefore too tempting, if not to falsify, then at least to \textls[120]{pick out} what suits one's purpose. The connection of my triangles with the French-English ones \textls[120]{only} by way of East Frisia seems to me, after the above, very questionable; it would probably be best to connect at Bentheim and Jever at the same time” (G.-O. Nr. 486).}\endgroup
\noindent also endeavored to obtain the triangle measurements of \textsc{Eckhardt}, \textsc{Bohnenberger}, \textsc{Soldner} and \textsc{Littrow}, in order to be able to compute a connected chain from Lysabbel to Milan or Vienna, or even as far as the Turkish border. But all were very reticent in communicating their results (even \textsc{Gerling} was very cautious in this respect\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{“Even \textsc{Gerling} has, it is true, communicated all his measurements to me, but with great anxiety and with the request by no means to make any number public, or to let it be noticed that he sent them, because that would be taken very ill in Cassel” (G.-.O Nr. 486).}\endgroup). Only Government Councilor \textsc{Eckhardt} sent him the Darmstadt principal triangles, which \textsc{Gauss} at once began to compute. In doing so he obtained a remarkable result, about which he did not yet wish to write anything to \textsc{Schumacher}, while two days later he communicated some details to \textsc{Olbers} in confidence\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{“I have connected the Darmstadt triangles to the points Feldberg-Dünsberg, as they are determined without any interrogation of \textsc{Müffling}'s measurements solely from \textsc{Gerling}'s (always ultimately according to \textsc{Schumacher}'s baseline), and computed them as far as Mannheim. Here now the Darmstadt baseline measured by \textsc{Eckhardt} differs from my computation by only 2 units in the logarithm, whereas \textsc{Müffling} through his triangles found a quite enormous difference from the Seeberg baseline.\par The side Amöneburg-Dünsberg, computed from \textsc{Eckhardt}'s angles, differs by 391 units in the log. from the value which it receives from \textsc{Müffling}'s triangles (the absolute always founded on one and the same baseline). Already in the position of the Herkules there is a difference, noticeable in geodetic (though not in astronomical) respect, according as I base it solely on \textsc{Gerling}'s and my measurements or on \textsc{Müffling}'s, about 2 m. (I ask you to regard the foregoing notes as communicated in confidence.)” (G.-O. Nr. 487.)}\endgroup.

A report and an expert opinion which he sent to Hanover in January were accompanied by \textsc{Gauss} with a map that contained all the previous Danish, Hanoverian and Hessian points, a part of the Prussian points and all of \textsc{Krayenhoff}'s points. 200 points were entered in it according to precisely computed coordinates. \textsc{Gauss} expected from this submission a success for the approval of his further work, the undertaking of which evidently mattered a great deal to him (G.-O. Nr. 487).
\clearpage\SourceLeaf{99}\HistoricalHead{92}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
In July 1823 he had received (through \textsc{Hornemann}) the official notice that the prize of the Copenhagen Society had been awarded to him. The illness of his wife, the changes in his household caused by it and some considerable losses had so deranged his finances that he could not allow himself the luxury of keeping a medal, but asked \textsc{Schumacher} to convert it into cash (G.-\textsc{Sch.} Nr. 180). He had at that time had the prospect of receiving a call to Berlin, which would have brought an improvement of his situation. Thus in the extension of the arc measurement undertaking, too, the motive of a small pecuniary advantage made easier for him the sacrifice as which he always regarded occupation with works that tore him out of the undisturbed state of mind which he needed for theoretical investigations\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{“As matters now stand, I may not decline an undertaking which, although bound up with a thousand hardships and perhaps having a wearing effect on my strength, is nevertheless really useful, which admittedly could also be carried out by others, while I myself under more favorable circumstances would do something better, but which certainly, if I do not take it upon myself, would not be carried out at all; finally, and this too I may not conceal from you, a matter that in some measure evens out the disproportion which exists between my official income — the same in the year 1824 as it was fixed in 1810 under \textsc{Jérome} — and the needs of a numerous family” (G.-B. Nr. 143).}\endgroup.

\bigskip
\begin{center}\rule{8em}{.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-99b}{}\HistoricalHead{92}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\begin{center}\textbf{Section VIII.\quad Extension of the Arc Measurement to the West.}\end{center}
\textbf{42.} (\textbf{1824}) \textbf{Falkenberg, Elmhorst, Bullerberg, Bottel, Brüttendorf, Bremen, Garlste, Brillit, Zeven, Steinberg, Bottel, Litberg, Wilsede.} On 15 February the rescript of Count \textsc{Münster} arrived, and on 8 March \textsc{Gauss} was entrusted by the Cabinet Ministry with the continuation of the arc measurement. Since \textsc{Müller} and \textsc{Hartmann} could not leave Hannover before the end of the military school course, the beginning of the measurements was postponed until after Easter\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{18 April.}\endgroup{}. Also, on \textsc{Olbers}'s advice, a more careful reconnaissance was to precede them, which \textsc{Gauss} at first wanted to entrust to a man who had shown much zeal and skill, Conrector \textsc{Köhler} in Ilfeld, but for which in the end \textsc{Klüver}, who in Bremen had been envisaged for the preparation of the future cadastre,
\clearpage\SourceLeaf{100}\HistoricalHead{93}{R}{EXTENSION OF THE ARC MEASUREMENT TO THE WEST.}
\noindent was designated. Through his admirable agility and great adroitness he was then also useful to \textsc{Gauss}.

On 18 May \textsc{Gauss} set out for Visselhövede in order to connect, on the Falkenberg, where he had already observed in 1822, to the side Falkenberg-Wilsede of his meridian measurement. He had Wilsede occupied by Lieutenant \textsc{Hartmann} with a heliotrope, so as at the same time to send light for \textsc{Schumacher}, in case the latter carried out the intended measurements at Hohenhorn. Since 4 heliotropes were available this year, the work could proceed more rapidly. In the 3 days from 21---23 May Falkenberg was completed, and \textsc{Gauss} could begin at the new point Elmhorst, which was the only one at which Falkenberg and Wilsede were visible at the same time. Since the accursed moor vapor obstructed his view, the observations took up the time from 24 May to 5 June. A wood of tall trees, by which Elmhorst was enclosed and from which it also had its name, made cuttings necessary for all the remaining directions. \textsc{Gauss} was particularly concerned with the clearing of the Litberg; he had been able to indicate to \textsc{Müller} precisely the direction from there to Elmhorst. Afterwards, however, a group of trees at a distance of 3 miles unexpectedly obstructed the view, but \textsc{Klüver}, through his skill at climbing and his sharp eye, quickly found out the obstructing trees. Toward the Bullerberg as well, which \textsc{Gauss} had chosen as the third station, the making of a forest lane was necessary. On this elevation \textsc{Gauss} observed from 7---18 June. He now drew up a sketch which also contained the points Litberg, Brüttendorf and Bottel, of which the latter two could form a triangle with Bremen. But this still depended on a large cutting, --- the largest that had occurred in his measurements up to then, --- which was to connect the points Brüttendorf and Litberg, 27 km distant from each other. Its execution, to be sure, made the Bullerberg superfluous; but since it had once been used, it was to be retained as well. By the side Litberg-Elmhorst a new transition had been gained from the side Falkenberg-Breithorn to the side Hamburg-Hohenhorn, in that the small triangles of the earlier measurement in the west were thereby bypassed\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The 2nd issue of Volume X of the Corr. astr. contained, in an anonymous letter signed M. U. A. d. l. G.,}\endgroup).
\clearpage\SourceLeaf{101}\HistoricalHead{94}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent By means of the three sides Bremen-Brüttendorf, Bremen-Eversen and Brüttendorf-Litberg \textsc{Gauss} hoped to get further, in case the connection Brüttendorf-Eversen should also be possible. A reconnaissance as to whether Bremen and Wilsede could be seen from one and the same point on the Brüttendorf field could not be managed because of the constantly prevailing moor smoke, and \textsc{Gauss} intended to take steps to obtain prohibitions of moor burning\textsuperscript{1)}. He regretted not having chosen Höperhoven in place of the Bullerberger,

\medskip\noindent\rule{.3\textwidth}{.4pt}\par
\begingroup\small
\noindent a passage (p. 164): The trigonometric points between Hamburg and Celle are very badly chosen, although one must admit that this terrain is very troublesome; one ought to have erected observation towers 80 to 100 feet high, as were built on the Ettersberg near Weimar. In my opinion the triangulation of General \textsc{Krayenhoff} seems to me in all respects the most perfect etc. (G.-O. Nr. 508). \textsc{Gauss} could not bring himself to reply to so arrogant a person, »whose entire wisdom seems to consist in judging the value of a system of triangles by the occurrence of acute angles, in the manner of the simple-minded remark of a certain \textsc{Beigel} in the Monatliche Correspondenz VIII, pag. 114« (G.-B. Nr. 147). \textsc{Beigel}'s remark was: »The possibility of a considerable error already lay in the poor triangle which served to connect the measured baseline with the chain of triangles [in \textsc{Maupertuis}] and consisted of the following angles: \(9^0\,22'\,0''\), \(77^0\,31'\,50''\), \(93^0\,6'\,10''\)«.

»It took only slight reflection to see that this reproach is quite absurd. Such a triangle is downright objectionable only when one \textls[120]{must} use it to pass from the small side to one of the large ones or conversely, although the latter in turn is blameworthy only when one afterwards proceeds again from this small side to large ones. --- In all other cases such a triangle is of lesser value only because with it one does not get much further at one stroke. But the disadvantage does not signify much, and everyone will of course of his own accord be clever enough, where he can at once take a large step, not first to take a small one without important reasons. In this way the partly small angles in my system are easily explained. . . . In every case the precision of a transition system is easy to compute. E.g., if one has to pass from \(AB\) to \(AC\) through 3 triangles, put \((\mathrm{ctg}\,a^2+\mathrm{ctg}\,b^2)+(\mathrm{ctg}\,c^2+\mathrm{ctg}\,d^2)+(\mathrm{ctg}\,e^2+\mathrm{ctg}\,f^2)=S\). Then the weight to be assigned to the difference of the logarithms of \(AB\) and \(AC\) is inversely proportional to \(S\), or the precision proportional to \(\sqrt{\dfrac{1}{S}}\). . . . . You see, therefore, that the inserted small triangles increase the precision. If \textls[120]{all} measurements are used together, the precision becomes very much greater, but its determination is then a matter of higher investigation« (G.-O. Nr. 511). »The heavy lines [in a drawing] show how the transition can now be made from my side Falkenberg - Breithorn to the Danish one Hamburg-Hohenhorn, the faint eastern ones how it was made in 1822 and 1823; the precision of the latter is indeed, because of the connection with its many checks, somewhat greater than that of the new one, which could not have been worked out at all had the old one not already preceded it; however, the difference in precision will not be significant, and since naturally the new one is \textls[120]{not} substituted for the old one, but \textls[120]{all} measurements must contribute pro rata to the final results, the precision will be roughly doubled« (G.-O. Nr. 511).

1) \textsc{Gauss} was considering applying to the provincial government in Stade and asked \textsc{Olbers} for an expert opinion on the harmfulness of the moor smoke, which, however, \textsc{Olbers} doubted (G.-O. Nr.509. 510).
\par\endgroup
\clearpage\SourceLeaf{102}\HistoricalHead{95}{R}{EXTENSION OF THE ARC MEASUREMENT TO THE WEST.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{»The passage where I am named as a declared adherent of the opinion that the fog usually designated as haze is nothing other than moor vapor is in \textsc{Oken}'s Isis 1829 S. 343. I will readily admit that fogs that stink can also arise from other causes; but the moor smoke has so peculiar a smell that whoever has long been at its source and has a fine sense of smell (which is \textls[120]{unfortunately} my case, since as a rule more repugnant than pleasant things occur) recognizes it even in greater dilution: moreover I can add with certainty that \textls[120]{I} have had no experience of any other smelling fog, but that every smelling fog that \textls[120]{I} have smelled had this specific smell and was always accompanied by circumstances that not only did not contradict that assumption, but mostly greatly increased its probability, often left hardly any doubt« (G.-G. 6. 5. 1831).}\endgroup
\noindent since the Höpenhoven hill hid Bremen from him on the Bullerberg, while on the other hand Wilsede, contrary to the assurance of \textsc{Müller} and \textsc{Klüver}, was probably also visible there.

Finally a point near Brüttendorf was found where Bremen, Bullerberg and Wilsede could be made visible at the same time, and likewise a point on the Eversen field\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Bottel, designated Eversen in what follows, see also below.}\endgroup, from which the directions to Wilsede, Bullerberg, Brüttendorf and Bremen could be taken. The connection with Bremen was to rest on the side Wilsede-Elmhorst. From this followed Wilsede-Bullerberg; from this the transition to Eversen-Brüttendorf was conceived either by means of Wilsede-Eversen or Bullerberg-Eversen or Bullerberg-Brüttendorf, or rather not by a single one of these four routes, but from the combination of all measurements in the complete quadrilateral. From Brüttendorf-Eversen, Bremen was then to be reached. But if --- as indeed happened --- the cutting from Brüttendorf to Litberg succeeded, a still much simpler connection resulted: Hamburg-Wilsede, Wilsede-Litberg, Wilsede-Brüttendorf, Wilsede-Eversen, Brüttendorf-Eversen etc. By means of the measurements of 1822, 1823, 1824 \textsc{Gauss} was able to indicate the direction of the cutting to within a few seconds\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{G.-O. Nr. 511.\quad G.-\textsc{Sch}. Nr. 215.}\endgroup.

\textsc{Gauss} remained living in Rotenburg when he had finished the measurements on the Bullerberg, and began to observe on the Everser plateau, or more correctly the Ahauser Feld, officially called the Bottel, \(1\,{}^{1}\!/\!_{2}\) miles distant from Rotenburg. He would already then have preferred the far higher Steinberg if he had considered possible the clearing of the direction toward Wilsede that was carried out later.
\clearpage\SourceLeaf{103}\HistoricalHead{96}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
He stayed on the Bottel from 19 to 24 June; \textsc{Müller} was at the same time in Brüttendorf, in order to cut through the forest toward the Litberg\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{»Had such measurements not gone before, such a cutting would have been entirely impossible, or it would have cost in time and money at least nearly as much as those measurements together; quite apart from the fact that without the preliminary work one could not at all have hit upon choosing precisely these places, since in particular the Brüttendorf field is an inconspicuous region not at all especially inviting for the erection of towers 100 feet high. \textsc{Epailly} had not got further from Bremen with his measurements to the E and NE than \textsc{Wilstedt} and \textsc{Haverloh}, and declared the direct connection with Hamburg impossible, although he had the advantage that he had no scruples about observing in the air on high signal towers, whereas I made it my principle from the beginning \textls[120]{not} to do this, or at most to save it for an emergency where there was absolutely no getting through in any other way. Indeed the mode that \textsc{Zach} [or really the anonymous author in \textsc{Zach}'s journal, see above] recommends to me is the easiest insofar as it requires no mental activity at all, but only that one disregards time, money, much money, often money spent entirely in vain, and renounces accuracy. Had I acted on his advice from 1822 on, I would have used up double the time and triple the costs, in order to attain half the accuracy in the end« (G.-O. Nr. 511).}\endgroup; \textsc{Klüver} was to support him and at the same time send heliotrope light to the Bottel. When \textsc{Gauss} came to Zeven on 27 June, he found the cutting already open, its direction differing by only \(2''\) from the advance computation. But toward the west there was poor prospect of getting further, and \textsc{Joseph Gauss} had to reconnoiter with \textsc{Müller} the region from Bremervörde to Hambergen and then toward Worpswede and Wilstadt. \textsc{Gauss} would most have liked to give up Bremen entirely as a principal triangulation point, since the Ansgarius tower would be a poor target and an even poorer station\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{»Presumably several arrangements will first have to be made on the tower itself, a kind of enclosure in the lantern, a kind of cross between the pillars of the lantern, independent of the floor, in order to set the heliotrope and then the theodolite on it. Since the lantern, as far as I remember, is only very narrow, the heliotrope itself will often and for long be in the shade, and therefore double reflection will almost always have to be applied. What infinitely great advantages the places at ground level have!« (G.-O. Nr. 512.)}\endgroup. But in spite of unfavorable visibility he at once, out of curiosity, intersected from Brüttendorf a few times Bremen, which he had previously observed from the Bottel, and thereby found from a provisional computation its position to be about 7 m north and just as much west of the place that he had inferred from his own, \textsc{Epailly}'s and \textsc{Krayenhoff}'s and again \textsc{Epailly}'s measurements. He was not very satisfied with this; but when \textsc{Olbers} had erroneously read \(7''\) instead of 7 m, \textsc{Gauss} was prompted to a detailed exposition
\clearpage\SourceLeaf{104}\HistoricalHead{97}{R}{EXTENSION OF THE ARC MEASUREMENT TO THE WEST.}\HistoricalFoot{XI2 Abh. 1.}{13}
\noindent of his views on the accuracy of astronomical and geodetic measurements (G.-O. Nr. 521):

»Convinced by my examination of the \textsc{Krayenhoff} triangles in the NE of Holland of their badness, and not knowing the accuracy of the \textsc{Epailly} measurements, I had prepared myself for a difference of 30 m—40 m at most. Even the 7 m would still be far too much for me if I had measured the whole chain myself; but had there really been a difference of \(7''\) N and W, so that the position was wrong by over 250 m, I would not hesitate to declare that either \textsc{Krayenhoff}'s or \textsc{Epailly}'s measurements, or both, were not worth a penny. It is not quite clear to me how you set that supposed difference of \(7''\) in comparison with that of \(6''\) at Altona; at the latter place the \textls[120]{astronomical} position of Altona (\(\ast\) position of the vertical there relative to the earth's axis and a definite initial meridian plane) deviated by \(5''\) or \(6''\) from what had been inferred from the astronomical position of Göttingen. At Bremen, on the other hand, the position relative to Göttingen had merely been determined geodetically twice, once by an enormously long route and once by a short one. For greater clarity one could distinguish 3 ways of stating the position of a place:

1) The geodetic, when I say, e.g., that Bremen was found by the long route 173065,8 m north and 76342,5 m west of Göttingen, but by the shorter one, for the time being, 173073,6 m and 76348,5 m. Since the earth is not a plane, it must properly still be explained how this north and west is to be understood. One knows the usual (incorrect) usage: distance from the meridian and perpendicular. My numbers are properly something different, only something analogous, but a thorough explanation is not possible in brief.

2) The geodetic-astronomical or pseudo-astronomical position, when one applies the geodetic measurements to a regular ellipsoid and accordingly states the differences of latitude and longitude. I cannot cite Bremen here as an example, since I do not have with me at all the numbers relating to it in this form. . . .

One can regard these two kinds only as \textls[120]{one}, in which, as it were, only the form is different, but is essentially different.
\clearpage\SourceLeaf{105}\HistoricalHead{98}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
3) The truly astronomical position, which I defined above (at \(*\)). According to all more recent experience this does not keep pace at all with 2), and there is no means of finding it other than actual astronomical observations. In my view, however, it has in return interest only for the astronomer, insofar as at a place actual astronomical observations are also made which are accurate to one second of arc. In every other respect, where one wants to compare the mutual position of points, what matters is not 3) but 1) or 2).

I do not know whether I am mistaken, but it seems to me that until now one has not really known what the best geodetic measurements on a large scale can achieve, roughly as before the discovery of the new planets one had an entirely false idea of what one is entitled to demand of good astronomical observations. I confess that it seems to me to be of a high interest in its own right to determine the mutual position of some 1000 points over all of Europe with all the precision of which the art and science of the 19th century is capable. Because in large geodetic measurements one always directed one's eye only to 3), one has acquired an entirely false point of view and standard. For since the highest art of astronomy can scarcely attain \(1''\) in latitude and 3 times that (or more) in longitude, one thought one had already sufficiently justified geodetic measurements and set them in splendor if in the end one found only differences of a few seconds. More is indeed not possible when, starting from the astronomical position 3) of several points, one came to a point of junction. But entirely barbaric and irresponsible would be such a difference in purely geodetic connections 1), or in 2) when one takes only one point astronomically as the basis, insofar as such measurements have not already encompassed half a continent. . . . Only on the view set out here can I take a true interest in my works, and without it I would regret having spent my time for 4 years on an entirely unworthy object.«

From the Bottel \textsc{Gauss} had seen a distant tower which he took for Ganderkesee. The hope of obtaining a triangle Bottel-Worpswede-Ganderkesee could not, however, be realized, since no point at all in the
\clearpage\SourceLeaf{106}\HistoricalHead{99}{R}{EXTENSION OF THE ARC MEASUREMENT TO THE WEST.}\HistoricalFoot{}{13*}
\noindent northwest could be connected with Brüttendorf. Bremen therefore had to be retained as a principal triangulation point.

In Zeven, with its charming natural surroundings (G.-B. Nr. 151), \textsc{Gauss} at first felt better in the cool weather and the electricity-free air, to which the good lodging in the post house also contributed, and he was often able to cover the 4 km way to the observation station in Brüttendorf on foot (G.-O. Nr. 523). Soon, however, he complained again of sultry heat (G.-O. Nr. 524), and when on 10 July he had finished the observations in Brüttendorf and came to Bremen, the fatigues of the measuring work and the way of life, which did not agree with him here, brought him down so far that he doubted whether he would be able to continue his work (G.-B. Nr. 146). In the triangles of this year he had provisionally left the third triangle points aside, in order first to advance westward. For the side Bremen-Brüttendorf, however, he now found no third point at all, so that the continuation of the measurements was in a very awkward state\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Work report for 1824.}\endgroup. Then a fortunate circumstance occurred, in that \textsc{Gauss} from the Ansgarius tower just barely caught sight of the tip of the tower in Zeven, whereas from Zeven he had not noticed Bremen because of the haze\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. G.-O. Nr. 525.}\endgroup. Now, admittedly, his triangulation network underwent another transformation, in that Brüttendorf, to begin with, became superfluous as an observation point.

\textsc{Gauss} stayed six weeks in Bremen. He found his friend, then in his 66th year, cheerful and in better health than in the previous year, and parted from him in the hope of seeing him again soon in Zeven. He did not, however, go there first, but to the westernmost point of this year, on the Garlster Heide near Vegesack, and thus reached the Weser. Evidently he was guided by the wish first of all to establish the connection with \textsc{Krayenhoff}, and indeed here he could already see the outermost of \textsc{Krayenhoff}'s points, Varel. He took up his residence in Osterholz, which lay one mile southeast of his triangle point. On Sunday, 22 August, he had been able to obtain only an open carriage\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Later he was able to cover the route from Gnarrenburg to Brillit on foot several times.}\endgroup, in which, under apparently favorable auspices, he drove at 1 o'clock to the Garlste site,
\clearpage\SourceLeaf{107}\HistoricalHead{100}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent but already halfway there rain set in, which did not stop again the whole day. Soaked to the skin, he returned at 8\,\(^{1}\!/_{2}\) o'clock without having seen anything. Yet as early as 26 August he was able to move on to the point Brillit near Gnarrenburg, where he likewise finished more quickly than he had expected, on 30 August 1824. During his stay there the air was always most unfavorable for seeing terrestrial objects, so that he could never make out several distant points that \textsc{Müller} had noticed earlier. Things went better, on the other hand, with the heliotrope lights, which were very well visible for 1 or 1\,\(^{1}\!/_{2}\) hours every day, but before and after that shimmered very strongly. Because Brillit could not be connected with Brüttendorf, Zeven was chosen as an observation point. Here it took several hours before \textsc{Gauss} could find a spot on the tower where all the principal directions were open at once or could be opened\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Brillit and Litberg were obtained by opening two cuttings.}\endgroup{} and it could not be helped that some could be observed only in an awkward position. From Bremen, where his assistant \textsc{Baumann}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Baumann} had been taken on as assistant (without daily allowances); he was diligent and had good will, but he entirely lacked judgment, so that the services he was able to render could, in \textsc{Gauss}'s opinion, just as well have been rendered by a noncommissioned officer (G.-O. Nr. 548).}\endgroup{} operated the heliotrope, he at first received no light at all, although there seemed to be sunshine there. The cramped location on the Ansgarius tower may have been to blame, and \textsc{Baumann} did not manage the double reflection. Moor burning also got out of hand again, so that \textsc{Gauss} did not obtain the other directions either. He therefore sent his son to the Steinberg in order to be able to measure at least the one angle Steinberg-Wilsede. On top of this came the dreadful heat, which had an adverse effect on his health, whereas the stay in the country in Osterholz had improved it again. Here he reduced the observations in Bremen, in which the secondary points, which he fixed by the angles measured between them and the principal points, agreed worse than the measurements between the principal points\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{There were 6 principal points: Steinberg, Bottel, Brüttendorf, Zeven, Brillit, Garlste and 6 secondary points: Twistringen, Oldenburg, Hude, Neuenkirchen, Verden, Asendorf (G.-O. Nr. 529).}\endgroup. There even occurred an angle that received a correction of \(3''\) through the adjustment\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Neuenkirchen-Garlste.}\endgroup. Apart from the poor visibility of the terrestrial points, he attributed this discrepancy to the cir-
\clearpage\SourceLeaf{108}\HistoricalHead{101}{R}{EXTENSION OF THE MEASUREMENT OF THE DEGREE TO THE WEST.}
\noindent cumstance that the principal points were observed among themselves with unchanged posture of the body, whereas for the secondary points the comparison was mostly not possible without taking different seats for the two objects. When observing on towers, this very probably produced a considerable reaction on the instrument, so that besides the fluctuating errors constant errors arose as well. He had already noticed something similar on the Brocken, in Lüneburg and Hamburg, just as \textsc{Caroc} had had the same experience in Hohenhorn. In Zeven too he feared similar influences. Although, moreover, the station adjustments showed no worse agreement than elsewhere\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The station adjustments for Zeven and Brillit are printed in Werke IX, S. 263\,ff.}\endgroup, the angle sum in the triangle Zeven-Bremen-Brillit gave an error of more than \(4''\). \textsc{Gauss} believed that the passage of the light rays closely over intervening woodlands had produced lateral refractions, which usually acted in one sense, and for this reason he visited the same stations once more in 1825 (G.-G. 27. 1. 25).

In Zeven \textsc{Gauss} received a simultaneous visit from \textsc{Olbers}, \textsc{Schumacher} and \textsc{Repsold}; he never saw \textsc{Olbers} happier than in the few days at this pleasant place (G.-B. Nr. 146). On 5 September 1824 the measurements were finished. Since Zeven could not be reached from the Bottel, the Steinberg, already intersected from the previous stations, took its place. The observations extended from 17 to 24 September; then \textsc{Gauss} went for one more day (25 September) to the Bottel, evidently to establish the connection with the Steinberg, since he did not discard the observations in Brüttendorf, Bottel and Bullerberg that had become superfluous, but included them in the adjustment. On the following day \textsc{Gauss} went to Apensen\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{»If your assistant prefers a worse but nearer lodging to a somewhat better but more distant one, Sauensiek is only about 15 minutes (on foot) from the Litberg. I myself have not yet been in Sauensiek, but \textsc{Müller} lodged there, as did \textsc{Klüver} and \textsc{Baumann}. I do not know whether the name comes from the sows falling sick there. But there are 2 breweries there, which also supply my quarters with their brew« (G.-\textsc{Sch}. Nr. 221).}\endgroup{} one mile southwest of Buxtehude (where he lodged with a merchant \textsc{Köster}). There he was about 5,3 km away from his observation point Litberg. From there one could see the houses of Altona, and conversely from the city church tower one could make out the tent on the
\clearpage\SourceLeaf{109}\HistoricalHead{102}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent Litberg.\enspace On 3 October the measurements on the Litberg were finished, and \textsc{Gauss} now had to return once more to his point Wilsede, already occupied in 1822, in order to sight the newly chosen points from here.\enspace He lived in Barl, where despite some small privations he felt very well\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Schumacher} supplied him with beer and wine, of which the latter in particular was very welcome to him (G.-\textsc{Sch.} Nr. 225).}\endgroup.\enspace Indeed he was able to write to \textsc{Schumacher}, as he repeated even after the close of the work\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{G.-O. Nr. 146.}\endgroup, that he had not felt so healthy for years as in the last three to four weeks (G.-\textsc{Sch.} Nr. 225. 17. 10. 24).\enspace Nor was this changed by the abominable weather, which in the first 10 days permitted almost nothing at all to be accomplished.\enspace But when better days then came, he was satisfied with the observations, the triangle Wilsede-Hamburg-Litberg closing to within \(1{,}5''\).\enspace The direction between Litberg and Elmhorst and conversely did, however, seem to him to be affected by an error, since it passed closely over trees and was thereby somewhat »biassed«.\enspace \textsc{Schumacher} had detailed two sergeants to operate the heliotropes for \textsc{Gauss}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{The signal that \textsc{Gauss} sent on his departure from the station seems to have gone unnoticed, so that \textsc{Schumacher} was for some time uncertain about the whereabouts of the men.}\endgroup, and in addition \textsc{Gauss} mentions 3 artillerymen who were employed with him\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{The names of two noncommissioned officers, \textsc{Biester} and \textsc{Querfeld}, are mentioned.}\endgroup.\enspace In Barl he made the acquaintance of \textsc{Thomas Clausen}, who brought him a letter from \textsc{Schumacher}.\enspace \textsc{Clausen} then seems also to have taken part in reading the proofs of the prize problem, which was now being printed.

\bigskip
\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-109b}{}\HistoricalHead{102}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\begin{center}\textbf{IX. Section.\quad Zenith Distance Measurements.}\end{center}

\textbf{43. Reciprocal zenith distances.}\enspace So far only the measurement of the angles of the triangles has been mentioned.\enspace But right at the beginning of the arc measurement \textsc{Gauss} also had in view the determination of the heights of the triangle points, and for this purpose he determined, with the twelve-inch repeating circle\begingroup\GaussNewcommand{\thefootnote}{5)}\footnote{Exceptionally he also used the theodolite, from Bottel to Steinberg and from Wilsede to Bullerberg.}\endgroup{}, recip-
\clearpage\SourceLeaf{110}\HistoricalHead{103}{R}{ZENITH DISTANCE MEASUREMENTS.}
\noindent rocal zenith distances between them, and only in a few exceptional cases contented himself with one-sided zenith distances\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Bremen to Bottel and Brüttendorf to Zeven (1824).}\endgroup. If, chiefly because of the poor quality of \textsc{Krayenhoff}'s measurements in their northeastern part, he wavered between a connection to this triangulation at Bentheim or at Jever, then presumably, besides still other reasons, the decisive factor was the wish to carry his chain of triangles to the North Sea by the connection in the north, so as to be able in this way to refer the height determinations to the surface of the sea (Werke IX, S. 438---439).

After he had already completed, in January 1823, a computation of the triangulation carried out in the years 1821 and 1822, in which the connection to \textsc{Zach}'s baseline\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Through the side Brocken-Inselsberg, which belonged to \textsc{Müffling}'s Prussian survey.}\endgroup\ supplied him with a provisional but sufficiently accurate value of the unit of length, he obtained the geographic coordinates of the triangle points with all the accuracy desired for the computation of heights. At first, however, it would only have been possible for him to state the relative heights, and he therefore at first confined himself to determining the terrestrial refraction, by which he wished to be understood the difference of the directions of the light ray at the two end points\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Most writers and astronomers of that time designated half of it as refraction.}\endgroup. In an essay published in the Astronomisches Jahrbuch für das Jahr 1826 (Berlin 1823, pages 89 to 92) he set out together, for the individual lines, the curvature of the terrestrial arc and the observed refraction. The ratio then gave him the coefficient of refraction, as the mean of all determinations of the first two years, as 0,1306. He recognized at the same time that the larger deviations from this value appeared at small distances. Further, he had found by experience that in the morning and early afternoon hours the refraction of light, as long as it passes close above the surface of the earth, was usually negative, and the air shimmered so strongly that no sharp measurements could be made, the heliotrope light often resembling a comet-like disk of sometimes one minute in diameter (Werke IX, S. 440). For this reason, in the years 1821---1823, in order to be able to use the times of good and steady images for the theodolite measurements, he had moved the zenith distance measurements, which he regarded as something more subor-
\clearpage\SourceLeaf{111}\HistoricalHead{104}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\noindent dinate, to the morning hours and the time around noon. In the year 1824, however, when the lines of sight often passed only just above the ground, he gave up the use of the morning hours altogether, and the zenith distances in this year were therefore all measured in the afternoon hours, mostly between 3 and 4 o'clock, earlier as the season advanced; in October the air no longer shimmered noticeably as early as 1\,\({}^{1}\!/_{2}\) or 2 o'clock. He also endeavored to make the measurement at both end points of each line under approximately the same condition of the air. The computation for 1824 corresponding to the earlier computation (including the two lines Falkenberg-Wilsede and Wilsede-Hamburg observed in 1822/23) gave him, as the mean of 22 lines which had been observed reciprocally with 20\,fold repetition on the 12\,inch circle, 0,14778\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Here 7 lines were excluded in which the measurement had not been carried out according to the prescriptions, in particular those determined only one-sidedly.}\endgroup). The numerical values of the individual years showed a steady increase in a later compilation, and \textsc{Gauss} recognized the cause in the time of observation\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{The results were (Werke IX, S. 444):\par\begin{center}\begin{tabular}{@{}lll@{}}
1821/22 & 0,12981 & \\
1823 & 0,12643 & up to Wilsede-Niendorf\\
 & 0,14126 & up to Hamburg\\
1824 & 0,14778 & \\
1825 & 0,15826. & \\
\end{tabular}\end{center}
\indent An essay by \textsc{Gauss} in the \textit{Astronomisches Jahrbuch für 1826} and the passages of letters relating to the coefficient of refraction are printed in Werke IX, S. 434---444. These are followed (S. 445---455) by a theoretical treatise on terrestrial refraction and the adjustment of the height measurements.}\endgroup). While the refraction is smallest at noon, it increases in the later afternoon hours with extraordinary regularity, he wrote in the year 1846 to \textsc{Schumacher} (G.-\textsc{Sch}. \textsc{Nr}. 1130).

\textbf{44. Return to Göttingen}. When \textsc{Gauss} arrived back in Göttingen at the end of October, he learned only then how serious his wife's illness had been in the summer months. And soon his house was again the scene of unrest and worry, when three of his children were stricken with measles and then his wife, weakened by two years of illness, caught the infection and for a time was in the greatest danger.
\clearpage\SourceLeaf{112}\HistoricalHead{105}{R}{ZENITH DISTANCE MEASUREMENTS.}\HistoricalFoot{\SourceUncertain{XI 2}{XI,2} Abh.\ 1.}{14}
A further disturbance of his state of mind was brought about by the Berlin call affair, which was pressing for a decision. Immediately after his return he had received a letter from \textsc{Hoppenstädt} with the offer of a considerable increase in salary if he would decline the call to Berlin. In order not to spoil his hope of a thorough improvement of his situation, he did not accept the offer. But when the matter was further delayed and he learned confidentially that, despite his refusal, the proposal for a truly liberal improvement of his situation had been sent to the King in London, and soon afterward the King's approval also arrived, \textsc{Gauss} decided, after such a proof of goodwill on the part of his government, not to accept the foreign offers, and he held to this, although a withdrawal of his refusal to Berlin was urged upon him from various sides. That the raising of his salary to 2500 thalers was ultimately founded on the successful execution of the arc measurement, and acknowledged the importance for the Hanoverian state of this undertaking, which was close to its completion, justifies its mention in connection with the geodetic work.

On the other hand, the influence of inner agitation never remained entirely unnoticed in his scientific activity. It is reflected in dissatisfaction with what had been achieved and in a reluctance which then gave way again to the endeavor to secure the greatest possible perfection for the work.

A preliminary discussion of the measurements of the year 1824 showed \textsc{Gauss} that much still remained to be desired. --- Of 15 principal triangles, three had an angle sum that was in error by more than \(2''\), and he resolved, should he continue the measurements at all (G.-O. Nr.~540), to measure the least concordant triangle Zeven-Brillit-Bremen once more in the following year. Then he promptly adjusted the zenith distance measurements by the method of least squares, in order to be able to insert the results into the reports to the Hanoverian Ministry and to the Senate of Bremen. For the derivation of absolute heights, to be sure, some figures had to be used that derived from other people's measurements. The mean error of the relative heights, 4,8 feet, would by his estimate have turned out 50~\% larger had he not measured the reciprocal zenith distances exactly simul-
\clearpage\SourceLeaf{113}\HistoricalHead{106}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\noindent taneously\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{By this \textsc{Gauss} evidently means the same time of day, whereas truly simultaneous observation is possible only with two observers.}\endgroup{} and at the same time as far as possible under similar atmospheric circumstances.

\bigskip
\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip\Needspace{6\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-113b}{}\HistoricalHead{106}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\begin{center}\textbf{Section X.\quad Completion of the Arc Measurement.}\end{center}

45. (1825) \textbf{Brüttendorf, Zeven, Bremen, Garlste, Bremerlehe, Varel, Langwarden, Jever, Brillit, Zeven.} \textsc{Gauss} had soon overcome his reluctance to continue the observations. In March 1825 he bought a new carriage in Hannover in place of the worn-out one and resolved to begin the triangulation very early in the year.

\textsc{Schumacher}, who in the past year had been occupied with the chronometer expedition for determining the longitude of Altona and Helgoland relative to Greenwich, now planned to make gravity measurements at various important places. It was very favorable for him that he had the prospect of being able to speak with \textsc{Bessel} in person about these observations, since the latter wanted to collect his pendulum apparatus from \textsc{Repsold} in Hamburg himself. Unfortunately \textsc{Bessel} could not combine this with a visit to Göttingen, and a meeting of \textsc{Gauss} and \textsc{Bessel} in Hamburg also could not be realized. \textsc{Gauss} instead invited \textsc{Schumacher} and \textsc{Bessel} to visit his station Zeven, where he also expected \textsc{Olbers}. However, no firm arrangement came about, and \textsc{Gauss} set out around the middle of the month (probably on the 18th or 19th) via Hannover, Walsrode, Rothenburg for Zeven, which he intended to reach at midday on 25 April. In Hannover, where he stayed on account of various pieces of business, he met at the inn\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{At the Hasenschenke.\quad G.-\textsc{Sch}. Nr. 1192.}\endgroup{} with \textsc{Encke}, who was returning from Hamburg to Seeberg. In those days \textsc{Schumacher}, Professor \textsc{Thune}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textsc{Thune} was professor of astronomy in Copenhagen after \textsc{Schumacher} had given up his teaching post and had received an observatory in Altona.}\endgroup, who was staying with \textsc{Schumacher} as a guest for a long time, \textsc{Bessel}, \textsc{Hansen} and \textsc{Repsold} went to Bremen, \textsc{Schumacher} carrying several
\clearpage\SourceLeaf{114}\HistoricalHead{107}{R}{COMPLETION OF THE ARC MEASUREMENT.}\HistoricalFoot{}{14*}
\noindent chronometers and the repeating circle with him, and \textsc{Bessel} likewise a chronometer, in order to determine the longitude of Bremen, where \textsc{Hansen} then observed the time and circum-meridian altitudes for the latitude. On this occasion they met \textsc{Gauss} by chance in Rothenburg on Sunday, 24 April. \textsc{Gauss} was more surprised than pleased when, on his arrival at \textsc{Ellermann}'s inn, he first caught sight of Professor \textsc{Thune} and then beheld the unexpectedly large traveling party. The last days in Göttingen, where, because of the illness of the inspector \textsc{Rumpf}, he had had to undertake the dismantling and cleaning of the instruments himself, and the strains of the journey and of the errands in Hannover had so worn him out that he could not make use of the only short time. He was therefore dissatisfied with this encounter, in which he had not even been able to speak with \textsc{Bessel} about the Berlin matter, partly also out of regard for the presence of people less close to him. \textsc{Bessel} too regretted the failure of this first reunion after a long time\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\textsc{Gauss} had first become personally acquainted with \textsc{Bessel} in 1807 in Lilienthal. (\textsc{Gauss} to \textsc{Joh. von Müller} 15. 7. 1808, Journal für reine und angewandte Mathematik, Volume 131. G.-B. Nr. 28. 29.)}\endgroup; only the impression that \textsc{Gauss} possessed a very robust appearance, such as he had not expected, remained with him as a pleasant memory (G.-B. Nr. 152).

Already on the 25th \textsc{Gauss} was informed by means of two intermediate telegraphs relayed right into his room that the heliotrope light of the Bremen tower had appeared on the Brüttendorf hill. Although he was still quite exhausted, he drove there at once and obtained some good angles. On the way back, on the road from Ottersberg to Zeven, 500 paces from the spot where it passed close by his Brüttendorf pedestal, he was overturned with his carriage because of a deeply worn rut. The case with the theodolite fell on his thigh, the circle on his right side; he received a slight contusion on the thigh, and he felt pains in his side. Owing to the slow movement of the carriage, the accident had had no worse consequences, and the pains disappeared as early as the next day. The instruments too were not damaged, but \textsc{Gauss} felt a despondency which he otherwise did not know in himself at all (G.-O. Nr. 564). He very urgently invited \textsc{Olbers} to
\clearpage\SourceLeaf{115}\HistoricalHead{108}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\noindent visit him and even wanted, if necessary, to prolong his stay in Zeven, where incidentally he still intended to await the cutting of the sight line between Bremerlehe and Brillit, which \textsc{Müller} and his son were attending to. From about the 6th to the 8th of May \textsc{Olbers} actually paid his visit to Zeven, to the great joy of \textsc{Gauss}. On 10 May \textsc{Gauss} then also left Zeven and went to Bremen, which was decided only at the last moment. Beforehand he communicated to \textsc{Olbers} the telegraphic signals by which he intended to inform \textsc{Hartmann}, who was to show the light from Bremen, and \textsc{Klüver}, who was appointed to operate the heliotrope at Garlste, of his intentions. Captain \textsc{Müller} was sent to Langwarden and Jever in order to prepare these stations. The observations in Bremen took ten days, up to 22 May. \textsc{Gauss} now went once more to Osterholz in order to observe at Garlste. Up to the 28th he obtained nothing because of the thick moor smoke and the incessantly succeeding thundershowers, and he used the first days for the computation of the station observations. The angles were made worse by the new measurements\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{The observations at Garlste also suffered from the fact that the lights of Varel and Lehe usually did not rise above the intervening edges of woods at all before 5 o'clock and were then still so undulating that as a rule no decent measurements could be made before 6 or \(6^{1}/_{2}\) o'clock (G.-O. Nr. 577).}\endgroup. \textsc{Gauss} did not yet express himself at first about the cause, but he seems to have spoken with \textsc{Olbers} in Bremen about the remarkable experiences he had had (G.-\textsc{Sch}. Nr. 257)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Cf. G.-\textsc{Sch}. Nr. 259 and G.-O. Nr. 570.}\endgroup.

On 6 June he departed for Bremerlehe (Lehe), where he completed the measurements in one week (7 to 13 June). Bad quarters\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{He lodged with Madame \textsc{Muhl}.}\endgroup{} had again harmed his health, and he longed for Varel, where the accommodation was said to be very good.

In Varel, however, the weather was not very favorable, and his health also improved only slowly, despite the cold that had set in and the use of a few sea baths at Dangart, an hour away\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{They seem to have been warm sea baths. G.-\textsc{Sch}. Nr. 252.}\endgroup. On the 26th the work there could be completed, and Langwarden now came next, because Neuwerk was to be tied in by measurement, which \textsc{Schumacher} had had occupied with a
\clearpage\SourceLeaf{116}\HistoricalHead{109}{R}{COMPLETION OF THE ARC MEASUREMENT.}
\noindent heliotrope; the connection to the Danish triangles was to be established thereby. \textsc{Gauss} arrived on the 27th at noon and stayed until 12 July. For a long time the measurements tormented him indescribably; discordances such as he had nowhere else confused him completely (G.-\textsc{Sch}. Nr. 256). At last he got on the track of an important source of error\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{»The measurements here« (in Langwarden) »have caused me indescribable torment. Discordances as large as I have never and nowhere had left me in uncertainty as to their sources and confused me completely, so that I could no longer trust a single measurement. What was to blame? Lateral refractions, the instrument, wind, which often acted predominantly on one half of the objective, side refractions« (\textsc{Gauss} overlooked that he had just named them) »cramped posture in the very narrow tower, reaction of the body's weight when during the measurement the position must constantly be changed alternately, etc.? I had long been convinced that the instrument by its nature has a tendency strictly to give all measurements too small; but the trials had always shown that the difference between direct and supplement measurement was hardly noticeable, at most a few tenths of a second, and could at most be ascertained as a mean from a very large number of measurements. Here, now, cases appeared where the round of the horizon amounted to over \(6''\) or \(7''\) and was always too small. The instrument is the same one that was used 1822—24 (not 1821), always carefully cleaned and assembled by myself. Had it deteriorated so much this year? Thorough trials were made almost impossible by unfavorable weather, windstorm and the like, since for them, naturally, many and good measurements are always required. In the not numerous trials, however, neither a significant influence of the measuring too small, when it was tested by supplement measurement, nor one of the body's weight would ever emerge; I took the instrument entirely apart without finding anything faulty, loose, etc., had my son point alternately, and more of the like; the uncertainty only became ever greater and darker. At last, however, I have some hope of being on the track of a circumstance which I had indeed long known, but whose influence I did not consider as great as it seems to be. I found, namely, that all the measurements here, insofar as they had not otherwise been made under suspicious circumstances, e.g. [with] strong wind, unsteady air, which here occurs often or usually even in the late afternoon hours that elsewhere are almost always better, agreed quite well among themselves if only I excluded the measurements on the Bremerlehe heliotrope light (which, to be sure, were precisely the most numerous); but these, though usually harmonizing among themselves in the individual series, did not fit the whole and also at times differed very strongly among themselves when I had measured alone or together with my son by way of trial. This led to the conjecture that (unless mix-ups had otherwise occurred there) the pointing at the heliotrope light in the lantern, less than 3 miles away, which usually appears distinctly along with it, is faulty, in that the eye does not bisect the impure thread interval impartially. It would be too lengthy now to write to you what further strengthened me in this conjecture. Yesterday I now pointed at the Bremerlehe light in another way, namely always \textls[120]{on} one thread, and the very numerous measurements so made now agree very well among themselves and with the others in which this direction does not enter, but not with the earlier ones. The difference in pointing seems able to amount to more than \(2''\) to \(3''\), and indeed precisely in the sense in which I did not expect it, although it may also be psychologically very natural so. The light does not appear in the center of the lantern, which is some \(30''\) wide; according to the measurement made there it should appear about \(1{}^{1}\!/\!{}_{2}{}''\) to the right, but the ensemble of all measurements shows that I must probably always, \(4''\) to the right,}\endgroup. From Langwarden
\clearpage\SourceLeaf{117}\HistoricalHead{110}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent have pointed. One is thus probably aware, though not clearly, that the light is to the side of the center, and, in order to take this surely into account, does more than one should. When, moreover, I said above that the lantern usually appears distinctly, this is nevertheless not to be understood as meaning that this distinctness is always as great as is required for quite sharp seeing. But experience now shows, it seems, that it usually interferes in a detrimental way. In pointing from Brillit at Zeven a quite similar case occurs, and I am now very curious whether there too the future measurements will undergo a favorable change with the other method (which, incidentally, is much more troublesome and tiring for the eye)«. G.-O. Nr. 587.\par
»In my trigonometric angle measurements I have countless times had the experience that I judged the bisection of the thread interval significantly wrongly when symmetry was lacking, e.g. with heliotrope light on a tower at moderate distance; in such cases, in order to make correct measurements, I always had to bring the light \textls[120]{on} a thread«. G.-O. Nr. 631.}\endgroup
\noindent \textsc{Gauss} also took zenith distances of the sea surface at the time of ebb tide and of various points on the dikes, which he fixed by a small triangulation; he did this in order to be able to derive the height above sea level of the Göttingen observatory.

In Jever, where a pulpit-like annex had had to be attached to the tower in order to obtain all directions, \textsc{Gauss} reached the other end point of the connecting side Jever-Varel of \textsc{Krayenhoff}'s survey. He considered continuing the triangulation on a side Varel-Wangeroog and went for two days to Wangeroog, where, however, he saw neither Langwaarden nor Neuwerk. Since, furthermore, it seemed very difficult to obtain a firm setup on the tower there, he gave up the plan entirely, also in consideration of his health, which had again been badly affected by the heat. The angles he had obtained in Varel showed great differences (of \(15''\)) from \textsc{Krayenhoff}'s, which were possibly to be sought in a difference of centering. An inquiry to \textsc{Krayenhoff} was, however, impossible at the time, since he was in Surinam\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Dutch colony in Guiana in South America.}\endgroup.

After he had finished on 19 July, \textsc{Gauss}, passing through, stayed the night of the 23rd to the 24th in Bremen. On this evening the uncertain connection to the English-French arc through \textsc{Krayenhoff}'s triangles also came up for discussion. \textsc{Olbers} proposed, since \textsc{Krayenhoff}'s southern triangles were more accurate than the northern ones, to begin a new chain of triangles that would run from Bremen in a southwesterly direction through the Osnabrück territory and could bring about a new con-
\clearpage\SourceLeaf{118}\HistoricalHead{111}{R}{COMPLETION OF THE ARC MEASUREMENT.}
\noindent nection at Bentheim. He added the assurance that the Senate of Bremen, out of interest in the scientific undertaking, would gladly grant the assistance of \textsc{Klüver} for the remaining time of the year. \textsc{Gauss}, however, had a twofold hesitation about entering into this plan, first because of exceeding his commission, then because of his complete unfamiliarity with the terrain between Bremen and Bentheim.

\textsc{Gauss} now went to Gnarrenburg near Brillit, where he stayed from 29 July to 2 August; he had left this place behind him in the spring because of the moor smoke, but now again had to contend with this obstacle. Owing to the heat that had set in anew, he felt entirely unable to undertake any further measurements, made up only a few directions in Zeven on 4 and 5 August, then wanted to go on from Wilsede to the Kötersberg, but gave this up too and returned directly to Göttingen. He did later still envisage a continuation of his work, but in fact he stood at the end of his arc measurement.

\textbf{46. Recuperative journey to southern Germany.} Toward autumn \textsc{Gauss}, with his wife, for whom a spa cure had been prescribed, made a journey into southern Germany via Marburg and Mannheim to Baden-Baden and back via the Black Forest, the Murg valley, Tübingen, Stuttgart, Würzburg and Gotha\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{G.-O. Nr. 591.}\endgroup), on which occasion he saw \textsc{Gerling}, \textsc{Nicolai} and \textsc{Lindenau} again and became personally acquainted with \textsc{Eckhardt}, \textsc{Bohnenberger} and \textsc{Wurm}. He saw with satisfaction that in the Darmstadt, Baden and Württemberg surveys very many heliotropes were in use, those constructed by \textsc{Baumann} for \textsc{Bohnenberger}, who knew their arrangement only from the most essential indications of \textsc{Gauss}, being more compact, more portable and cheaper with regard to dimensions and shape than those made by \textsc{Rumpf}.

\begin{center}\rule{.27\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{119}\HistoricalHead{112}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}\textbf{Section XI.\quad Theory of Surfaces.}\end{center}

\textbf{47. Strenuous theoretical work.} Owing to the excessively hot late summer, the journey did not have a beneficial effect on the health of \textsc{Gauss}, and he was ailing during the whole of the following winter\footnote{G.-E. 12. 3. 26., G.-B. Nr. 153.}. After the prize essay had appeared in print in the autumn of 1825, \textsc{Gauss} began in October to take up again a part of the general investigations on curved surfaces which were to form the \SourceUncertain{basis}{Gründlage} of his projected work on higher geodesy. This subject, as rich as it is difficult\footnote{»One must follow the tree to all of its root fibers, and some of this costs me weeks of strenuous reflection« (G.-\textsc{Sch}. Nr. 262).}, at first did not let him get to other work at all, and it was very taxing for him, when the hour of the lecture course came in the morning, to think himself with freshness into the matters which he had to present to his listeners, and then again to be at home with liveliness in his meditations. In addition, the nights were for the most part sleepless except for one or two hours, but \textsc{Olbers} was probably not wrong when he compared the complaints which \textsc{Gauss} felt with the labor pains which, however unpleasant and painful they might be, announced the birth of a stately hero. \textsc{Gauss} believed that in his investigations he had to go very far back, since he even intended to set out first his view on the radii of curvature of plane curves. He was in doubt whether he should separate the purely geometric parts from the work and publish them in the Abhandlungen of the Society of Sciences, but decided for the time being to leave the form of publication aside and first to put everything on paper\footnote{G.-O. Nr. 591.}. \textsc{Gauss} confesses that during hardly any period of his life had he worked as strenuously as in this winter, and he believed that, comparatively, he had also never reaped so little pure yield. With mathematical exertions, where the work cannot be completed like the making of a shoe over a given last, this was not to be expected otherwise. For weeks, indeed months, he occupied
\clearpage\SourceLeaf{120}\HistoricalHead{113}{R}{THEORY OF SURFACES.}\HistoricalFoot{XI2 Abh. 1.}{15}
\noindent himself with a problem without being able to solve it to his satisfaction\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{P. \textsc{Stäckel} remarks on this (\textit{Gauss als Geometer}, Werke X2, Abh. 4, S. 104): »As we saw [loc. cit., S. 95], \textsc{Gauss}, in the case of two special forms of the line element [\(ds^2=m(dp^2+dq^2)\) in conformal mapping, and \(ds^2=dp^2+G\,dq^2\) in the representation by geodesic polar coordinates], had been able to express the measure of curvature by the coefficient occurring in it and its first and second partial derivatives. He knew that the measure of curvature is preserved under bendings; consequently, in the general form of the line element [\(ds^2=E\,dp^2+2F\,dp\,dq+G\,dq^2\)] the measure of curvature likewise had to be representable by the coefficients occurring in it and their partial derivatives. But the calculations which had led to the goal there could not readily be transferred to the case of arbitrary determining quantities; it is probably to this that the complaints about the fruitlessness of long efforts in the letter to \textsc{Olbers} of 19 February 1826 refer.«\par In the cited treatise of P. \textsc{Stäckel} the genesis of the \textit{Disquisitiones circa superficies curvas} is treated in detail; a repetition could therefore be dispensed with here all the more, since direct relations to geodesy do not come into question in it.}\endgroup. \textsc{Schumacher}, to whom he expressed himself in this way, asked him not to hold too strictly to the principle that nothing more might be left to be desired, since the matter seemed to him far more important than the most perfect possible form. But \textsc{Gauss}, who had said only in regard to a contribution held in prospect for the Astronomische Nachrichten that he was very reluctant to give something quite insignificant, replies to this advice somewhat agitatedly: »Surely you will not understand it as if I would accomplish more for science if I contented myself more with supplying individual building stones, bricks etc., instead of a building, be it a temple or a hut, since in a certain sense the building, too, is only a form of the bricks. But I am reluctant to put up a building in which principal parts are missing, even though I care little for external ornament. In no case, however, even if you were otherwise right in your reproach, does it fit my complaints about the present work, where only that counts which I call matter; and likewise I can assure you definitely that, even if I like to give a pleasing form as well, this takes, or in earlier works has taken, comparatively only very little time and energy. But in hasty work I feel my external circumstances to be most oppressive«\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{He coined the saying characteristic of him: »Independence is the great watchword for intellectual work that goes into depth.«}\endgroup.

Such gloomy moods were relieved by jubilant exclamations\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{G.-O. Nr. 596.}\endgroup: »I have found out much, much that is beautiful!« Thus, as a fortu-
\clearpage\SourceLeaf{121}\HistoricalHead{114}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent nate find, he succeeded in extending the generalization of \textsc{Legendre}'s theorem, that on the sphere the sides are approximately proportional to the sines of the angles diminished by one third of the spherical excess\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. \textsc{Legendre}, \textit{Éléments de géométrie}, 14. édition.\quad Bruxelles 1832, page 411.}\endgroup, to curved surfaces of \textls[120]{every} kind, where the distribution must take place unequally\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textit{Disquisitiones c.\,s.\,c.} art. 29, Werke IV, S. 285; G.-O. Nr. 593.}\endgroup.

\textbf{48. Adjustment, Krayenhoff's triangulation, Theoria combinationis Pars III.}\par
\noindent Since \textsc{Gauss} at that time hoped to be able to carry out the observations at the zenith sector simultaneously with \textsc{Schumacher} still in the late summer, he was already occupied in the summer of 1826 with preparations for them.

In the spring of 1827 \textsc{Gauss} began the rigorous adjustment of his triangulation network, which contained 32 points, 51 triangles and 146 directions.\quad The adjustment of the heights, as a much easier task, he had already finished in April.\quad But the adjustment of the system of angles, in which all arbitrariness was to be excluded, was a very laborious task.\quad In particular it was tedious to apply the small reductions to all measurements beforehand.\quad This concerned the reduction found by \textsc{Gauss} on account of the height of the object above the surface of the earth, which arises from the fact that the points lying in a vertical line do not appear in a vertical plane, while \textsc{Bessel} had applied the less considerable one on account of the angle of the geodesic line with the vertical section\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{G.-O. Nr. 602.\quad Cf. \textsc{Galle}, \textit{Über die Gauss-Besselschen Azimutreduktionen.\quad Lotabweichungen im Harz.}\quad Veröffentl. des Preuss. Geodätischen Instituts. N.\,F. Nr. 36.\quad Appendix.\quad Berlin 1908.}\endgroup.\quad \textsc{Gauss}'s reduction had its greatest amount (\(-\,0\overset{\prime\prime}{,}041\)) for the direction from Lichtenberg to the Brocken.

Then \textsc{Gauss} undertook anew an examination of \textsc{Krayenhoff}'s measurements in the interior of Holland, which reassured him about his own errors of direction (at most \(1\overset{\prime\prime}{,}3\)).\quad For even if the closing errors of the triangles agreed, an examination of the ratios of the sides showed that, e.g., in a pentagon measured by \textsc{Krayenhoff} the angles at the periphery would have to be changed on average by \(3\overset{\prime\prime}{,}0\), so that errors of the angle sum in the triangle of \(10''\) were to be expected.\quad These anomalies, however, could not be ascribed in Holland, with short sight lines and elevated stations, to the effects of lateral refraction, but had to be charged to the measurements
\clearpage\SourceLeaf{122}\HistoricalHead{115}{R}{PREPARATION FOR THE SECTOR OBSERVATIONS.}\HistoricalFoot{}{15*}
\noindent themselves. \textsc{Krayenhoff}'s \textit{Précis historique des opérations trigonométriques faites en Hollande} (La Haye 1815) he had borrowed from \textsc{Olbers} for these investigations, together with \textsc{Müller}'s map.

Work on the conditions that the measurements in a triangulation network have to satisfy gave \textsc{Gauss} the impetus to set down, in a Supplementum or third part of his theory of the combination of observations\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{This third part concerns the case »where the data of the problem are not present in \textls[120]{the} form that is presupposed in the 1st part. Although one \textls[120]{can} always bring them into this form, it is nevertheless often advantageous not to do so, but to treat the problem in an entirely distinct way«. G.-E. 9. 7. 26.}\endgroup), the adjustment by the method of least squares for conditioned observations. He illustrated it by two examples, of which the first is taken from \textsc{Krayenhoff}'s triangulation\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{»Incidentally, it is also indirectly evident from this how far \textsc{Krayenhoff}'s measurements are removed from the precision that has wrongly been attributed to them.« G.-B. Nr. 154.}\endgroup) and comprises 9 points of it, while the second, the network between the 5 points Falkenberg, Breithorn, Hauselberg, Wulfsode, Wilsede, is taken from his own triangulation. He then also used these triangles to determine the precision with which one side (Falkenberg-Breithorn) can be determined from another (Wilsede-Wulfsode) by means of the adjusted observations. In a short time this work was completed\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\GaussNewcommand{\thefootnote}{3)}\footnotetext{In working it out, it was above all the choice of notation that gave him much trouble. G.-E. 9.7.26. »None of my writings has cost me more time in this respect than the \textit{Suppl. theor. comb.}; in which so many things had to be denoted; for this reason alone (and because in the first working-out one gets stuck, as it were) it probably had to be reworked 3 or 4 times.« G.-G. 29. 12. 1839.}\endgroup); he regarded it as a part of the projected work on higher geodesy, but preferred to publish this part as a separate treatise. On 16 September 1826 he presented it to the Göttingen Society.

\bigskip
\begin{center}\rule{.17\textwidth}{.4pt}\end{center}
\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-122b}{}\HistoricalHead{115}{R}{PREPARATION FOR THE SECTOR OBSERVATIONS.}
\begin{center}\textbf{Section XII.\quad Preparation for the Sector Observations.}\end{center}

\textbf{49. Determination of the instrumental errors.} At the beginning of the year 1827 \textsc{Gauss} himself did not yet know whether he should regard his surveying work as completed or not\begingroup\GaussNewcommand{\thefootnote}{4}\footnotemark\GaussNewcommand{\thefootnote}{4)}\footnotetext{G.-\textsc{Sch}. Nr. 265.}\endgroup). He wanted to establish a second connection via Bentheim only
\clearpage\SourceLeaf{123}\HistoricalHead{116}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\noindent if it were demanded, but not to press himself to do it\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{At about the beginning of April he sent a letter to \textsc{Münster}, in which he wrote that in the future, too, he wished to place his powers at the disposal of the trigonometric measurements if this were required of him.}\endgroup. On the other hand, he regarded the determination of the difference of latitude between Altona and Göttingen as an urgent necessity\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{G.-\textsc{Sch.} Nr. 285. As \textsc{Cato} concluded his speeches with ceterum censeo, so \textsc{Gauss} concluded his letters to \textsc{Schumacher} with a reminder not to forget the difference of latitude.}\endgroup. It was very welcome to him that the Duke \textsc{of Sussex} made the observatory a gift of a good pendulum clock by \textsc{Hardy}.

It gave \textsc{Gauss} pleasure, as he writes to \textsc{Olbers}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{G.-O. Nr. 596.}\endgroup, to have been the first to bring into being an idea that was of infinite importance for the whole of practical astronomy\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{Cf. F. A. L. \textsc{Ambronn}, \textit{Instrumentenkunde,} Part I, Berlin 1899, page 296.}\endgroup. The idea, which \textsc{Rittenhouse}\begingroup\GaussNewcommand{\thefootnote}{5)}\footnotemark\footnotetext{Cf. the remark of \textsc{Kater} in the Astronomische Nachrichten, volume 4 (1826), S. 225.}\endgroup{} and \textsc{Lambert}\begingroup\GaussNewcommand{\thefootnote}{6)}\footnotemark\footnotetext{J. H. \textsc{Lambert}, \textit{Deutscher gelehrter Briefwechsel,} Augsburg 1782---84, volume 3, S. 199, cf. volume 4, S. 209.}\endgroup{} had already had in a similar form, had until then still been a dead one; now it was alive: »It seems that it is only now bringing real clarity into the heads of practical astronomers, so that for every problem of practical astronomy they track down the direct means at once, and thereby in a certain sense first make into a science this field of intellectual activity, which until now was only a dark groping about. The applicability of that idea is of inexhaustible variety; at first I indicated only a couple of cases, and many others occurred to me besides, partly right at the beginning, partly afterwards«\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\endgroup. \textsc{Gauss}, however, published nothing about this thought, which occupied him at that time, and there also seems to be nothing about it in his posthumous papers. Even though, therefore, nothing is available about the original, most general idea\begingroup\GaussNewcommand{\thefootnote}{7)}\footnotemark\footnotetext{The general idea may have consisted in this, that instrumental errors are determined or eliminated without mechanical interventions on the instrument, with the help of purely optical methods. These methods rest, first, on the fact that the light rays issuing from a point of the focal plane of a telescope, made visible by illumination, leave the objective of that telescope parallel and then, entering the objective of the telescope connected with the observing instrument, unite again in the focal plane of this telescope; second, on the fact that the light rays emerging parallel from the vertically placed observing tube are reflected back into the same telescope by a horizontal mirror; finally, on the fact that a star directly}\endgroup{}, nevertheless various forms in which
\clearpage\SourceLeaf{124}\HistoricalHead{117}{R}{PREPARATION FOR THE SECTOR OBSERVATIONS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{and its mirror image in the horizontal mirror are set on. In these ways the zenith point or the nadir or horizon point of the circle, the collimation error, the flexure, the thread distances, the focus etc. can be determined.}\endgroup
\noindent it has appeared have become known through the fact that others, as has often happened, anticipated him in publication. The first was \textsc{Bessel}, who published in the Astronomische Nachrichten\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Volume 3, Altona 1825, Nr. 61. Correspondence \textsc{Olbers-Bessel}, Nr. 382.}\endgroup{} the method of determining the flexure of astronomical telescopes, which agreed with that of \textsc{Gauss}, of which \textsc{Bessel} had informed \textsc{Olbers} in July 1824. Then \textsc{Bohnenberger} wrote about a new method of determining the index error of an altitude circle and of adjusting the horizontal axis of a transit telescope without plumb line or spirit level\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Astronomische Nachrichten, volume 4, 1826, Nr. 89.}\endgroup. \textsc{Gauss} had had the same idea for determining the collimation error right at the beginning, but its practicability had still seemed difficult to him\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{»I did not quite know where I should place the illumination; \textsc{Bohnenberger} has now demonstrated the practical feasibility, although I wish he had been somewhat clearer in his description. With a double eyepiece he places it between the two lenses; but with a single one, between the reticle and the eye cap. But between these two, according to theory, the glass sits almost in the middle; is his illuminator, then, between reticle and eyepiece, or between eyepiece and eye cap? What form does the illuminator have, and roughly what size is the opening? Since \textsc{Bohnenberger} expresses himself so incompletely, I shall now make experiments on this, although it is unpleasant to have to sacrifice, as it were, an eyepiece for the purpose first, since no one here is equipped for such glasswork. It would perhaps be good to make the whole last eyepiece tube of glass.« G.-O. Nr. 596.}\endgroup. Only now did he succeed, as he wrote to \textsc{Olbers} on 14 July 1826, in determining the nadir point by this method\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{G.-O. Nr. 604.}\endgroup, in which he did not bring the threads into coincidence with their mirror image in the mercury horizon, but made two symmetrical settings on the middle between the threads\begingroup\GaussNewcommand{\thefootnote}{5)}\footnotemark\footnotetext{G.-\textsc{Sch.} Nr. 274.}\endgroup.

Another measurement, which was connected with the preparations for the latitude determination, was the determination of the graduation errors of the \textsc{Reichenbach} meridian circle. With this instrument the absolute polar altitude of Göttingen had been obtained in 1824 from 89 observations of the pole star. On the other hand, the zenith distances of the 43 stars that were used at the zenith sector for the relative determination of the polar altitude of Göttingen with respect to Altona were then also measured, as a check, at the \textsc{Reichenbach} meridian circle\begingroup\GaussNewcommand{\thefootnote}{6)}\footnotemark\footnotetext{\textit{Breitenunterschied,} Art. 11, 21, Werke IX, S. 39. 50.}\endgroup, which \textsc{Gauss}
\clearpage\SourceLeaf{125}\HistoricalHead{118}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\noindent had certainly had in view from the outset. With four microscopes supplied by \textsc{Repsold}, 30 division lines at intervals of 12 degrees were each set on almost 200 times in varied combinations. At first \textsc{Gauss} had intended to extend the investigation to twice the number of division lines, but, because of the great expenditure of time this required, he gave up this intention in view of the slightness of the corrections obtained. From this time on he always used two \textsc{Repsold} microscopes for reading the circle.

\textbf{50. Two publications. Catalog of the coordinates.} \textsc{Schumacher} sent \textsc{Gauss} the results of the previous year's chronometer expedition, which showed good agreement\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The chronometer observations were carried out in 1824 on the occasion of the expedition arranged by the English Admiralty for the chronometric determination of the differences of longitude between Altona, Bremen, Helgoland and Greenwich. Astronomische Nachrichten, volume 5, 1827, S. 225. \textsc{Gauss} describes the agreement of the difference of longitude between Altona and Helgoland as admirable. G.-\textsc{Sch}. Nr. 279.}\endgroup, since \textsc{Tiarks} had asked for advice on how he should derive the differences of longitude from these elements. This suggestion gave \textsc{Gauss} occasion to write an article on chronometric longitude determinations for the Astronomische Nachrichten\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Astronomische Nachrichten, volume 5, 1827, S. 227.}\endgroup. In this paper, in which the error equations are set up and the weights are put inversely proportional to the differences of longitude, he further points out in particular that, in solving the equations by the method of least squares, approximate values of the unknowns should be introduced and their corrections regarded as new unknowns.

In October \textsc{Gauss} received a visit from \textsc{Schumacher}, who stopped with him on his journey to and from München. On this occasion \textsc{Gauss} had given \textsc{Schumacher} some instruction on the adjustment of the heliotrope of the second construction. At \textsc{Schumacher}'s request he also sent him an essay on these methods of adjustment, which, after \textsc{Clausen} had made a fair copy of it, then also appeared in print, with explanatory figures, at the beginning of 1827\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Astronomische Nachrichten, volume 5, 1827, Nr. 116.}\endgroup.

A very tiring and time-consuming occupation consisted in the computation of the coordinates of the secondary points; \textsc{Gauss} was able to draw up a catalog
\clearpage\SourceLeaf{126}\HistoricalHead{119}{R}{DETERMINATION OF THE DIFFERENCE OF LATITUDE.}\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent that contained almost 400 points, but in the end he laid this work aside, although the southern part of his survey area was still missing, and at the beginning of the new year he devoted himself to the actual working out of the third geodetic treatise, as he initially called the \textit{Disquisitiones}. Among the theorems that he had already found was the theorem that the line connecting the endpoints of the geodesic lines of equal length issuing from a point is perpendicular to all of them\footnotemark[1]. \textsc{Gauss} then mentions the most elegant relation between the sum of the angles of a polygon bounded by shortest lines and the area that the normals to the curved surface fill out on the celestial sphere\footnotemark[2]. He also intended to include in this treatise the general theory of the reduction of the observed angles to the angles that occur in the conformal projection between the rectilinear connections\footnotemark[3], but then in fact set aside the mapping problems\footnotemark[4].

\begin{center}\rule{6em}{0.4pt}\end{center}

\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-126b}{}\HistoricalHead{119}{R}{DETERMINATION OF THE DIFFERENCE OF LATITUDE.}
\begin{center}\textbf{XIII. Section.\quad Determination of the Difference of Latitude.}\end{center}

\textbf{51. The Observations with the Sector.}\quad\textsc{Schumacher} had asked Sir \textsc{Edward Sabine} to order an invariable pendulum for him and to observe with it at the place where \textsc{Kater} had made a gravity measurement. \textsc{Sabine} thereupon held out the prospect of his visit to Altona, to which he wanted to bring the pendulum himself. This seemed to \textsc{Schumacher} a favorable opportunity to send the
\footnotetext[1]{\textit{Disquisitiones circa superficies curvas} Art. 15. Werke IV, S. 239.}
\footnotetext[2]{This presumably refers to a remark that stands on the same sheet from which note [8] in Werke IX, S. 113 is taken. It reads:\par »This theorem, integrated and combined with \(dr\cdot\mathrm{tang}\,i-d\varphi=0\), which contains the characteristic condition for the representation of the shortest line, since \(90^0-i\) contains the inclination of an element of the representation to the line of constant \(n\), serves for the simple proof of the beautiful theorem that the excess of the angles of a polygon bounded by shortest lines over \(360^0\) is always equal to the area of the corresponding figure on the celestial sphere, radius \(=1\).«\par For the triangle the theorem is given in Art. 20, Werke IV, S. 244, of the treatise.}
\footnotetext[3]{Thus roughly that which is contained in Art. 12 of the first treatise of the \textit{Untersuchungen über Gegenstände der höheren Geodäsie}, Werke IV, S. 275.}
\footnotetext[4]{G.-O. Nr. 607.}
\clearpage\SourceLeaf{127}\HistoricalHead{120}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\noindent \textsc{Ramsden} sector back to England after its use in Göttingen and Altona. He therefore proposed to \textsc{Gauss} that the latitude observations be undertaken in March and April, in which, however, he himself was then prevented from taking part to the full extent by a necessary journey to Copenhagen, and he recommended employing the engineer lieutenant v. \textsc{Nehus}, at the expense of the Danish government, as assistant in these observations, praising him as a capable observer and an agreeable companion. Although \textsc{Gauss} would have preferred that \textsc{Schumacher} himself had come to Göttingen, he nevertheless declared himself agreed also to the assistance of \textsc{Nehus}. He counted on \textsc{Schumacher}'s making in good time the necessary arrangements for setting up the sector in his garden in Altona, in which the observatory also lay, where the observations were to be made under the same observing tent that \textsc{Mudge} had used in England. \textsc{Gauss} now proceeded to the selection of the stars, for which he had to ask the advice of \textsc{Schumacher}, since he was not informed about the light-gathering power of the sector, whereas \textsc{Schumacher} already knew it from the observations in Copenhagen. After \textsc{Nehus} had come to Göttingen in March, where \textsc{Gauss} had procured lodging for him near the observatory, the observations began in the first days of April; in them \textsc{Gauss} made the settings and observed the contacts with the meridian wires, while \textsc{Nehus} attended to the reading of the micrometer screws and the setting of the plumb line, and also saw to it that the water vessel in which the plumb bob was immersed was always properly filled. On 16 May the sector could leave Göttingen for Altona, whither \textsc{Rumpf} transported it, and \textsc{Gauss} began there again to observe the same 43 stars that had been used in Göttingen. At first the weather was so unfavorable that he feared he would not be able to obtain the corresponding observations for a part of the Göttingen observations; in addition he lacked the help of \textsc{Nehus} until the end of the month\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Gauss}'s state of health was further affected by vexations »in which he could only behave passively«; among these were difficulties that were made for his son \textsc{Joseph} on entering the officer's career because of slight nearsightedness. After taking part in the arc-measurement work, \textsc{Joseph} had lost all inclination toward jurisprudence and had applied to the artillery.}\endgroup. Around 20 July the measurements in Altona were also finished, where \textsc{Gauss} had enjoyed the hospitality of \textsc{Schu}-
\clearpage\SourceLeaf{128}\HistoricalHead{121}{R}{DETERMINATION OF THE DIFFERENCE OF LATITUDE.}\HistoricalFoot{XI 2 Abh. 1.}{16}
\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote})}%
\noindent \textsc{macher}. In Göttingen and Altona together \textsc{Gauss} had made about 900 observations, each star being set, as far as possible, 12\,times. The mean error of one observation was approximately the same as with the meridian circle. The observations had been especially strenuous also because they had often lasted until 4 or 5 o'clock in the morning\footnote{G.-O. Nr. 164.}.

Since the arrival of \textsc{Sabine}, who upon an inquiry from \textsc{Gauss} had declared himself ready to undertake the transport of the sector, was delayed, \textsc{Gauss} entrusted this to Captain \textsc{Müller}, who was able to carry out the conveyance to England without meeting with difficulties.

\textsc{Gauss} had also asked \textsc{Hansen}; to observe the stars observed in Göttingen and Altona also with \textsc{Ertel}'s two-foot meridian circle of the Seeberg observatory, since the difference of latitude between Göttingen and Seeberg claimed an even greater interest because of the trigonometric connection of the two observatories on the basis of \textsc{Gauss}'s and \textsc{Müffling}'s triangles. \textsc{Hansen}, too, determined the collimation error daily, mostly twice, by setting on the nadir point, after he had become acquainted with this procedure in practice in Göttingen in the autumn of 1826. The difference of latitude between Seeberg and Göttingen came out \(0\overset{\prime\prime}{,}73\) smaller than from the triangle connection, while, as already mentioned\footnote{Page 88.}, the polar altitude of Altona followed \(5\overset{\prime\prime}{,}52\) smaller from the astronomical observations than from the measured meridian arc, for whose computation, however, the provisional value of the Braak baseline had to be adopted.

\textsc{Gauss} had indeed already completed the treatise on curved surfaces in March, but had not yet presented it to the Society, because no volume of the memoirs came out for the Easter fair. Only in October did he hand it over to the Society\footnote{Werke IX, S. 377.} and on 5 November had an author's own notice of it published\footnote{Werke IV, S. 341.\quad Göttingische gelehrte Anzeigen, issue 177, pages 1761---1768.\quad 1827 Nov. 5.}.

After the deflection of the vertical between Göttingen and Altona had been confirmed by the sector observations, \textsc{Gauss} thought of inserting a further intermediate
\clearpage\SourceLeaf{129}\HistoricalHead{122}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\noindent point. With the sector this was not possible under the prevailing circumstances; \textsc{Schumacher} was therefore to begin first in Altona with a transit instrument to be set up in the prime vertical, then \textsc{Gauss} wanted to observe jointly with him in Celle\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{He probably also had Celle in view because his son \textsc{Eugen} was staying there.}\endgroup{}; finally \textsc{Gauss} himself wanted to make a new determination of the polar altitude in Göttingen. However, \textsc{Schumacher} could not, at least not in the current year, engage in these observations\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{G.-\textsc{Sch.} Nr. 305.}\endgroup.

At the end of the year the printing of the \textit{Supplementum theoriae combinationis} could begin, after the lecture on the quadratic residues had come out.

The \textit{Breitenunterschied} appeared only in the following year (1828), published by Vandenhoek \& Rupprecht in Göttingen; at first a publication in the astronomical treatises edited by \textsc{Schumacher} as supplementary issues of the Astronomische Nachrichten had been intended. \textsc{Gauss} had, namely, proposed a treatise on the mathematical theory of refraction by Dr. J. C. \textsc{Eduard Schmidt}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{I. C. E. \textsc{Schmidt} had already occupied himself with cometary computations (comet of 1823, Nr. 165 in J. G. \textsc{Galle}'s catalogue, Astr. Jahrbuch 1827, 129). At the instigation of \textsc{Gauss} he undertook an extended and improved adjustment of the arc measurements for the determination of the dimensions of the earth, in which the polar altitudes observed at the intermediate points were also taken into account and in particular the Hanoverian arc measurement was also drawn upon. In his Lehrbuch der mathematischen und physischen Geographie, Göttingen 1829---30, the results of computations carried still further are communicated. Cf. \textsc{Jordan}, \textit{Handbuch der Vermessungskunde}, Volume III (1916), S. 8.}\endgroup, whose talents he held in very high esteem\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{G.-\textsc{Sch.} Nr. 316.}\endgroup, for the fourth issue of the Astronomische Abhandlungen, because \textsc{Schmidt} had until then not succeeded in finding a publisher. But when he did succeed in this after all, which was meant to relieve his straitened circumstances by a small fee, \textsc{Gauss} offered the zenith sector measurements, which would take up nearly the same space, to \textsc{Schumacher} for publication in the same place, since he was disinclined to their incorporation into the \textit{Commentationes} of the Göttingen Society because he was reluctant to let anything appear in a foreign language\begingroup\GaussNewcommand{\thefootnote}{5)}\footnote{Only on 27 June 1837 did O. \textsc{Müller} put forward the motion for the admission of the German language in the proceedings and publications of the Society of Sciences in Göttingen. Among the votes, all of them in favor, was also that of \textsc{Gauss}. Göttinger Festschrift, Berlin 1901, S. 210 Anm.}\endgroup.
\clearpage\SourceLeaf{130}\HistoricalHead{123}{R}{THE FIGURE OF THE EARTH.}\HistoricalFoot{}{16*}
\noindent\textsc{Schumacher} counted this offer a great honor to himself and had a portrait of \textsc{Gauss} lithographed, which then, when \textsc{Gauss} withdrew\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{G.-\textsc{Sch}. Nr. 332, 333. \textsc{Gauss} gave five reasons for giving the work to a bookseller for publication: »1) that I thereby gain the advantage that the work can be printed under my eyes, hence, since in the manuscript much always escapes me that strikes me at once in print, much more correctly; 2) that the printing of the beginning can then already start before the whole is completed; 3) that it is indeed more fitting that the results of a work carried out on public authority and at public expense should appear not as an article in an issue of a periodical collection, but as an independent work; 4) that distribution through the book trade usually knows how to procure an easier circulation for itself; 5) that you [\textsc{Schumacher}] yourself have no further interest whatever in it, but that, just as your King sacrifices costs for the good of science, you for your part sacrifice time and trouble solely in order to further the appearance of works that might otherwise have to remain unprinted«.}\endgroup, appeared as a supplement to the Astronomische Nachrichten.

\bigskip
\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-130b}{}\HistoricalHead{123}{R}{THE FIGURE OF THE EARTH.}
\begin{center}\textbf{Section XIV.\quad The Figure of the Earth.}\end{center}
\textbf{52. Definition of the figure of the earth, Laplace's equation.} The \textit{Bestimmung des Breitenunterschiedes} etc., printed in Volume IX of the Werke, may be regarded as a model of concise presentation of the observations and of comprehensive consideration of all sources of error in the treatment by the method of least squares. Besides the results of the observations and the comparison with the terrestrial arc, and additions on the difference of latitude between Göttingen and Seeberg and on the dimensions of the earth, it contains in Article 20, for the first time, the clear definition of the figure of the earth, which has become the foundation for the further development of geodesy\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Heinrich Bruns}, in his treatise »\textit{Die Figur der Erde}« (Publikation des Kgl. Preussischen Geodätischen Instituts, Berlin 1878), took as his starting point the definitions of \textsc{Gauss} and \textsc{Bessel} (Astronomische Nachrichten 14, S. 269). He, however, set forth as the task of geodesy the determination of the force function, in place of the development of a particular level surface distinguished from the others by the designation »mathematical figure of the earth«. Page 4: »According to the \textsc{Gauss}-\textsc{Bessel} definition the mathematical figure of the earth is one of the level surfaces, namely that one of which the surface of the oceans forms a part. Here it is tacitly assumed that the sea surface is a level surface, an assumption which is evidently not correct in all rigor«. Page 5: »First, quite apart from the more rapid and transient barometric fluctuations, the mean}\endgroup:
\clearpage\SourceLeaf{131}\HistoricalHead{124}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
»What we call the surface of the earth in the geometric sense is nothing other than that surface which everywhere intersects the direction of gravity perpendicularly, and of which the surface of the ocean forms a part. The direction of gravity at each point, however, is determined by the shape of the solid part of the earth and its unequal density, and on the outer crust of the earth, of which alone we know anything, this shape and density show themselves to be highly irregular\,: the irregularity of the density may well extend rather deep below the outer crust, and it entirely escapes our calculations, for which almost all data are lacking. The geometric surface is the product of the total effect of these unequally distributed elements, and instead of finding the unambiguous proofs of irregularity that occur strange, it seems rather to be wondered at that it is not still greater. .\ .\ .\ .\ In this state of affairs, however, nothing yet prevents us from regarding the earth as a whole as an elliptical spheroid of revolution, from which the actual (geometric) surface everywhere deviates in now stronger, now weaker, now shorter, now longer undulations.«

For the sake of context, a review that appeared in 1830 in the Göttinger gelehrten Anzeigen (Werke IV, S. 370) shall be discussed at this point. \textsc{Gauss} had followed with lively interest the plan for the continuation of the measurement of the arc of longitude Brest-Vienna to the Austrian border and beyond it through Russia to the Urals. The still older arc measurement along the 45th parallel of latitude, initiated by \textsc{Laplace}, had in 1821---23\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent annual air pressure at sea level is not constant. Second, it can be shown that the oscillations of the sea produced by the sun and moon do not in general balance out to the amount zero in the mean sea level«. Page 6\,: »Third, the existence of the permanent ocean currents shows that the mean sea level cannot be a level surface«. »One must therefore drop, in the \textsc{Gauss-Bessel} definition, the condition by which one of the level surfaces is characterized as the mathematical figure of the earth«. Page 7\,: »If, however, in order to be able to speak of a definite mathematical figure of the earth in the sense of the \textsc{Gauss-Bessel} definition, one wishes to neglect the differences between the individual geoids, which are slight in comparison with the dimensions of the body of the earth, then, with the reservation resulting from the foregoing, there is evidently nothing to be objected to«. \textsc{Gauss} did not always attach particular importance to the manner of expression, but only to the mathematician's remaining conscious of the things themselves (G.-\textsc{Sch}. Nr. 381), and if it is self-evident that he had a mean level surface in view, then one may assume with equal right that he likewise excluded temporal changes.}\endgroup
\clearpage\SourceLeaf{132}\HistoricalHead{125}{R}{THE FIGURE OF THE EARTH.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent been completed by the astronomical-geodetic works of \textsc{Carlini} and \textsc{Plana} in the Kingdom of Sardinia, which were set down in two volumes in 1825 and 1827\footnotemark[1].

\textsc{Gauss}'s report on this work is distinguished by its exact attention to the methods of observation and to the errors arising in them, in which doubts are at times hinted at between the lines, but still much more by the far-sighted geodetic points of view expressed in it. He points to the check equation set up by \textsc{Laplace} in 1799\footnotemark[2]: »According to a theorem set up by \textsc{Laplace}, to be sure, únder special restrictions\footnotemark[3], but capable of a great generalization\footnotemark[4], the convergence of the meridians stands in a necessary connection, independent of the figure of the earth\footnotemark[5], with the difference of longitude\footnotemark[6], so that the irregularity of the one\footnotemark[7] can be inferred a priori from those of the other\footnotemark[8] when proceeding along a chain of geodesic lines«\footnotemark[9]. He applies this to the observations, obtaining the following numbers:

\begin{center}
\begin{tabular}{@{}l@{\qquad\quad}r@{\qquad\quad}c@{\qquad\quad}c@{}}
 & & Computed & Difference from the\\
 & & anomaly & observed anomaly\\[2pt]
Turin & \(-\ \ 5\overset{\prime\prime}{,}5\) & \(+0\overset{\prime\prime}{,}52\) & \(+2\overset{\prime\prime}{,}60\)\\
Mont Cénis & \(-51{,}2\) & \(+4{,}81\) & \(+4{,}11\)\\
Colombier & \(-25{,}2\) & \(+2{,}34\) & \(+1{,}95.\)
\end{tabular}
\end{center}
\footnotetext[1]{\textit{Opérations géodésiques et astronomiques pour la mesu\SourceUncertain{re}{e} d'un arc du parallèle moyen exécutées en Piémont et en Savoie par une commission composée d'officiers de l'état major général et d'astronomes Piémontais et Autrichiens en} 1821, 1822, 1823. Milan. Tome I, 1825, tome II, 1827.}
\footnotetext[2]{\textsc{Laplace}, \textit{Mécanique céleste} T. II, L. III, 1799, p. 117.}
\footnotetext[3]{\textsc{Laplace} at first set up the equation only for the endpoints of a meridian arc.}
\footnotetext[4]{The extended check equation now finds extensive application in the computation of systems of deflections of the vertical, following \textsc{Helmert}'s procedure.}
\footnotetext[5]{Here \textsc{Gauss} is presumably thinking first of the irregularities of the earth, as in the passage quoted further below, but the extended equation, too, is almost independent of the size of the axis and of the flattening of the earth.}
\footnotetext[6]{The equation holds also for finite lines, as long as one may neglect the squares of the differences of longitude and latitude of the endpoints.}
\footnotetext[7]{Of the convergence of the meridians.}
\footnotetext[8]{From the irregularities of the differences of longitude.}
\footnotetext[9]{If the deflections of the vertical in azimuth are given along a chain, the deflections of the vertical in longitude can be computed from them.}
\endgroup
\clearpage\SourceLeaf{133}\HistoricalHead{126}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent The third column ought to give zero\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The three columns correspond to the values: \(T'-T\), \(-\dfrac{T'-T}{\sin B}\), \(\lambda-\dfrac{T'-T}{\sin B}\). The numbers of the second and third columns are to be understood in seconds of time, that is, obtained with \(15.\sin B\) in the denominator. For \(B\) the latitude of Milan is used.}\endgroup. \textsc{Gauss} expresses himself on this in the following way (Werke IV, S. 377): »In our view these 3 numbers\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Of the third column. In fact, apart from the insignificant influences just mentioned, \textsc{Laplace}'s equation depends not on the length of the geodesic line, but only on the deflections of the vertical at the initial point, the azimuths at the initial and end point, and the angles at the break points of the chain. \textsc{Gauss} thus completely surveyed these facts, which result from the differential equations of the geodesic line.}\endgroup{} are of the greatest importance, since they give us an irrefutable measure of the accuracy of the operation itself, as they (errors of calculation set aside) can be nothing other than the aggregates of the errors committed in the astronomical longitude determinations, the azimuth determinations and the measurements of the angles in the triangulation network. One cannot, to be sure, separate these influences, but the existence of the total error, independent of the irregularities of the figure of the earth, is an undeniable fact, even if the opinion that one may otherwise have had of the absolute accuracy attained in all three operations must be noticeably lowered. Presumably each has contributed its share, although we are inclined to ascribe the greater half to the measured angles of the triangles«\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{In the present case this is perhaps not as securely founded as \textsc{Gauss} assumes, because the longitude determinations were obtained by time signals and, in addition, by chronometer transfer, and deserve little confidence. At the present time, when telegraphic longitude determinations are nearly equal in rank to latitude determinations, one will indeed attribute the occurrence of an absolute term in \textsc{Laplace}'s equation primarily to errors of the angle measurements.}\endgroup.

What aroused \textsc{Gauss}'s chief interest was the difference, derived by him, between the terrestrial arc and the astronomical difference of longitude, which at nearly 48\(''\) represented the most remarkable fact of this kind that had occurred up to that time in the annals of higher geodesy. \textsc{Gauss} attributed it to the attraction of the Alpine chains bounding the region of the measurement to the north and south; but he considered it just as probable that the unequal density of the lower strata of the earth, perhaps down to a great depth, had no less a share in it. At least similar differences, occurring at points lying entirely in the plain, of
\clearpage\SourceLeaf{134}\HistoricalHead{127}{R}{THE TIME OF THE HANOVERIAN LAND SURVEY.}
\noindent very considerable magnitude (e.g. an anomaly of \(21\overset{\prime\prime}{,}9\) between Milan and Parma) could hardly be explained otherwise\textperiodcentered{} “We add,” he continues, “that the more the carefully executed arc measurements are multiplied, the more the conviction gains ground that such deviations may be regarded as exceptions only with respect to their magnitude, but not in themselves, and that they show themselves everywhere on a larger or smaller scale”\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Werke IV, S. 379.}\endgroup).

At the end of the detailed discussion \textsc{Gauss} mentions the approximation formulas used by the authors for transferring the geographic coordinates along a side of a triangle, and adds that with a different form of the calculation the terms up to the fourth order could be taken into account by very flexible methods, a testimony that he had at that time already set up the method given in the second treatise of the \textit{Untersuchungen über Gegenstände der höheren Geodäsie}, perhaps in the form in which it is communicated in Werke IX, S. 80/81.

\bigskip
\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-134b}{}\HistoricalHead{127}{R}{THE PERIOD OF THE HANOVERIAN LAND SURVEY.}
\begin{center}\textbf{Section XV.\quad The period of the Hanoverian land survey.}\end{center}

\textbf{53. Plan.}\enskip Since the letter from \textsc{Gauss} to Count \textsc{Münster} mentioned on page 114, footn. 4 (G.-O. Nr. 599) had not yet been answered, Captain \textsc{Müller} used the occasion of the return of the zenith sector to present a promemoria in which the extension of the triangulation over the entire kingdom was proposed\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{\textsc{Müller} writes from Hannover on 13 November 1827 : »Count \textsc{Münster} has asked me to apologize to you most earnestly for not answering a letter of yours; on account of the interesting communications it contained he had given it to Lord \textsc{Fitzroy Sommerset}, then Secretary of the Master General; the latter had soon afterwards, in the well-known change of ministry, left the Board of Ordnance, and he, Count \textsc{Münster}, had not been able to get the letter back again. With regard to your authorization I handed Count M. a few lines whose purpose was to set forth the usefulness of a further extension of the arc-measurement work, insofar as it was required for completing the geography of the country and for serving as a basis for topographic surveys, and I then added the assurance that you would be willing, as far as your health permitted, to occupy yourself further with it«.}\endgroup).
\clearpage\SourceLeaf{135}\HistoricalHead{128}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
In what manner \textsc{Gauss} conceived this extension of the arc-measurement work appears from his report of 21 November 1827 (Werke IX, S. 413). He first compiles the costs of the arc measurement, which in the years 1821—23 had required around 11000 thalers for the meridian measurement and in 1824—25 about 7000 thalers for the arc of parallel\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{As personal »defrayal« \textsc{Gauss} had received 5 Rtlr. daily; further, as per diem allowances, Captain \textsc{Müller} 4 Rtlr., Lieut. \textsc{Hartmann} and \textsc{Joseph Gauss} 3 Rtlr. each; further, the non-commissioned officer Bombardier \textsc{Max} (a young, strong, resolute man), the cannoneer \textsc{Luwes} (a young, handy and obliging fellow), the cannoneer \textsc{Landers} (also a carpenter and wheelwright) and the attendant \textsc{Teipel} received 16 Ggr. each. After the completion of the arc-measurement work \textsc{Gauss} also received a personal gratuity of 1000 thalers in gold. \textsc{Gaede}, \textit{Beiträge} etc., S. 29, letter from \textsc{Müller} of 1 May 1821.}\endgroup. Of this, about 2500—3000 thalers had been spent on the purchase of instruments and on fetching the English zenith sector. Accordingly \textsc{Gauss} believed he might estimate the costs of the forthcoming operations, which were to serve chiefly the improvement of the geography of the country, at 12000 thalers, since they would not require the same degree of utmost precision as the arc measurement. — There still remained three separate parts of the kingdom not touched by the triangulations: A. the northern part of the Lüneburg territory, B. the northernmost part of the Bremen territory and C. the part of the country lying west of the great chain of triangles, containing in particular the Hoya territory, Diepholz, Osnabrück as far as Bentheim, Lingen and Meppen.

In the triangulation one would not restrict oneself merely to laying networks of principal triangles of the first order over these parts of the country, but would combine with it the determination of the position of as large a number as possible of secondary points, especially of church towers, as over 500 such points had already been determined in the arc measurement. The statement of these points in numbers would then form a secure basis\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Gauss} had already in the spring of 1821 communicated to Lieutenant Colonel \textsc{Prott} more than 50 sharply determined points for his detailed survey.}\endgroup{} for all detailed surveys. Each plane-table sheet would then be worked independently of the others, and a propagation of errors to other sheets would be eliminated. These sheets could then be united into an exactly oriented whole that fits together everywhere\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{In a later report (of 22 April 1828) \textsc{Gauss} remarks: »In the older incom-}\endgroup. At the same time the production of a
\clearpage\SourceLeaf{136}\HistoricalHead{129}{R}{THE PERIOD OF THE HANOVERIAN LAND SURVEY.}\HistoricalFoot{XI\,2 Abh. 1.}{17}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent plete methods of detailed survey, not based on a preceding precise triangulation, the joining of the individual sheets into One map was always a task as tedious as it was slippery, with which the engineers were fully occupied during a large part of the winter. It remained unavoidable that now here, now there something did not fit together; one then had to attempt arbitrary, uncertain adjustments, to clip off everywhere or to pull and twist, so as to bring the sheets, on a Procrustean bed, into connection after a fashion. Of our older land survey, too, I have been told many things of this kind, which however are to be blamed less on the workers than on the method«. \textsc{Gaede}, \textit{Beiträge} etc., S. 61.}\endgroup
\noindent map was envisaged\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cabinet order of \textsc{Georg} IV. of 25. 3. 1828. Cf. what follows.}\endgroup. \textsc{Gauss} estimated the duration of the land survey\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{According to the report of 26. 6. 1828.}\endgroup{} at about 10 years; in fact it required 17 years and was completed only in 1844.

Already in the summer of 1827, on the basis of a resolution of the Cabinet Ministry, a detailed survey had begun in which officers of the General Staff Academy practiced surveying. For most regions maps existed, which were kept in England. On Captain \textsc{Müller}'s proposal the region around Hildesheim was chosen first, in order to show the advantages that the existence of the coordinates obtained through the arc measurement would offer. \textsc{Hartmann} then reported in detail on the work carried out and mentioned that warping of the plane tables had occurred, and that in place of the wooden rulers first used he had had strong rulers of glass employed This remark prompted \textsc{Gauss} to inquire of \textsc{Schumacher} whether in Denmark, too, effects of sunshine on the plane-table boards had appeared; \textsc{Schumacher}, with whose plane tables brass rulers and telescopes were used, had however had no unfavorable experiences.

For surveys for the map of Denmark were then in progress, and supplementary measurements were taking place, which \textsc{Peters} carried out on the Elbe islands and near Hamburg (G.-\textsc{Sch.} Nr. 318) with an 8-inch theodolite. For this \textsc{Schumacher} requested communication of the coordinates of the points that \textsc{Gauss} had measured in, and he was particularly concerned to be able to compare the azimuths measured by \textsc{Peters} with the computed ones. \textsc{Gauss} complied with this request by communicating to him the plane coordinates of more than 50 points (G.-\textsc{Sch.} Nr. 321) and adding in several successive letters detailed rules of computation, which are significant particularly
\clearpage\SourceLeaf{137}\HistoricalHead{130}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\noindent because they reveal the formulas actually used by \textsc{Gauss}. As a model he gave a fully adjusted table of the azimuths for a station with 93 directions. At the same time he offered to work up the detailed survey and derived from the measurements of \textsc{Nehus} and \textsc{Peters} the coordinates of 76 points (G.-\textsc{Sch}. Nr. 334). He would also have very much liked to make the connection between his and the Danish triangles still closer, and he proposed measuring the angles precisely in a polygon around Hamburg. However, \textsc{Schumacher}, who kept postponing such work because of his other occupations, seems not to have found time for it.

On 25 March 1828 the cabinet order of King \textsc{Georg} IV. was issued, which ordered an extension of the triangulation over the entire Kingdom of Hannover under the direction of \textsc{Gauss}. At the same time a special survey to be based on this triangulation and the publication of a map were to take place. In this the use of General Staff officers was recommended, in order at the same time to achieve savings. The total costs were not to exceed 5000 thalers annually.

\textsc{Gauss} then every year in spring submitted a plan for the work to be carried out in summer, and in autumn delivered a report on the progress achieved. For the first year, 1828, he proposed some preliminary trigonometric work for the detailed survey of the Hildesheim territory and of the Eichsfeld (G.-O. Nr. 629), which was also begun in late summer.

He had requested from \textsc{Schumacher} a cost estimate for the survey of one square mile and considered it advisable in the first years to spend about two thirds of the available funds on the triangulation and one third on the detailed survey, in order to avoid stoppages in the latter. He himself did not intend to take part in the measurements, but planned to come to Hannover for a few days at the beginning, whither other business also called him.

The direction of the operations required, especially at the beginning, an almost daily and extensive correspondence. After the completion of the field work \textsc{Gauss} then immediately devoted himself to the computation, in which he had no help and which occupied him entirely for several weeks. The coordinates
\clearpage\SourceLeaf{138}\HistoricalHead{131}{R}{THE PERIOD OF THE HANOVERIAN LAND SURVEY.}\HistoricalFoot{}{17*}
\noindent were entered in registers, of which there are 16 in all, together containing over 3000 determinations. These coordinates formed the basis of the detail surveys and of the maps of \textsc{Papen}'s atlas. Finally \textsc{Gauss} merged them into a general register comprising about 2600 points, since a part of them was present several times in the partial registers\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The completion of the computational treatment of the land survey was delayed until 1848. A part of the observation journals and the general register of coordinates were copied by the attendant of the observatory \textsc{Schlüter} and collated by Professor \textsc{Goldschmidt}. In the year 1859 the Ministry of the Interior wished them to be published in print, which, however, was declined by the chief of the Hanoverian general staff, Major General v. \textsc{Sichart}. He justified this by saying that the coordinates contained in the register not only had an extraordinarily relative value, but also that many of them, apart from those expressly designated as uncertain, were unreliable and even wrong. It would therefore first have to be cleansed of such. Later the general register of coordinates was printed twice, just as it stood: in 1868 by \textsc{Wittstein} for use in the cadastral survey, in 1873 in Volume IV of the Werke. In the latter place the station sketches of the arc measurement are also published completely, the others in extracts. \textsc{Gaede}, \textit{Beiträge} etc., S. 72---74.}\endgroup.

\textbf{54. Observers. Instruments.} The triangulation work lay in the hands of his three collaborators; \textsc{Gauss} himself visited a station only a single time, on 7 September 1828, on the Hohehagen. As instruments, three theodolites other than those of the arc measurement were used. \textsc{Hartmann} observed with the 8-inch \textsc{Reichenbach} instrument, which had belonged to the observatory since 1812; the 12-inch \textsc{Ertel} theodolite which \textsc{Müller} used belonged to the Hanoverian general staff and was similar to the former, but had no altitude circle and no check telescope; \textsc{Joseph Gauss} used an 8-inch \textsc{Ertel} theodolite, likewise without altitude circle and check telescope, but optically of the same quality as the 12-incher. The observers, however, could not devote their whole time to the business of surveying. A closer discussion of the annual progress of the work can be dispensed with, since it stands only in an external connection with the geodetic activity of \textsc{Gauss}. Nevertheless there will be occasion to mention details in connection with the report on the activity of \textsc{Gauss}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{In the \textit{Beiträge} etc., S. 56---78, \textsc{Gaede} devoted a special section to \textsc{Gauss}'s share in the Hanoverian land survey, basing it on some forty unprinted original reports by \textsc{Gauss}. A historical report several sheets long on all the measurements in the Kingdom of Hanover partly carried out, partly directed by him, occasioned by the separation of England and Hanover after}\endgroup.
\clearpage\SourceLeaf{139}\HistoricalHead{132}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent the death of \textsc{Georg} IV. which occurred in 1837, is dated 8 February 1838 (Werke IX, S. 418---425). --- An overview of the annual work can be taken from the general map of \textsc{Papen}'s atlas, which has also been included in Werke IX after page 434.}\endgroup
In the spring of 1828 \textsc{Gauss} had in addition made a new extensive series of observations for determining the absolute polar altitude of Göttingen, which was based on microscope readings of only 8 different graduation lines of the circle and showed an excellent agreement. In the summer \textsc{Sch\SourceUncertain{u}{ü}macher} visited him for a few days, being on his way to Königsberg to take delivery of \textsc{Bessel}'s pendulum apparatus. On 14 August 1828 \textsc{Gauss} submitted a request for leave on the grounds that his health was in need of strengthening after the sustained exertions, and immediately after the ascent of the Hohehagen mentioned above he traveled to Berlin to the meeting of natural scientists, where he stayed for three weeks as a guest of \textsc{Alexander v. Humboldt}. There he became acquainted with \textsc{Wilhelm Weber}, who was then extraordinary professor at Halle and was called to Göttingen in 1831 as full professor of physics.

This journey was a turning point in the life of \textsc{Gauss}, insofar as from then on physical interests came to the fore with him. Together with \textsc{Wilhelm Weber} he devoted himself to the investigations of terrestrial magnetism, which may well mark the third high point\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The first epoch can be reckoned from 1791---1805, the second roughly from 1815---1825. What \textsc{Goethe} says to \textsc{Eckermann} (Gespräche, Part III, section 1828) of natures of genius, with which there is a peculiar circumstance, applies to \textsc{Gauss}: »they experience a repeated puberty, while other people are young only once.«\quad»In exceptionally gifted people we perceive, even during their old age, ever fresh epochs of particular productivity.«}\endgroup{} in his scientific activity.

\textsc{Gauss} had also allowed yet another task to be loaded upon him, in that he had been appointed a member of a commission on measures, which was to reorganize the system of measures and weights for Hanover. In March 1829 he went to Hanover to take part in a conference of this commission, and in May he traveled there once more in order to discuss the triangulations to be carried out in that year. According to this, the three officers were to lay out a triangulation network of the first and second order in the Westphalian parts of the country; namely, \textsc{Müller} was first to travel through the country and make preparations, \textsc{Hartmann} in the Hildesheim district and \textsc{Joseph Gauss} in the Eichsfeld were still to complete some
\clearpage\SourceLeaf{140}\HistoricalHead{133}{R}{THE PERIOD OF THE HANOVERIAN LAND SURVEY.}
\noindent detail surveys, and only then were all three to operate simultaneously in Westphalia. \textsc{Gauss} at that time intended to go into the field himself for a month in September and to use the proximity of Bremen for a visit to \textsc{Olbers}. But because of manifold obstacles everything turned out differently. \textsc{Joseph Gauss} was able to complete his task in fourteen days. He traveled after \textsc{Müller}, but could no longer catch up with him. He then began on his own initiative to measure on the Dörnberg, one of \textsc{Epailly}'s sites and a principal triangle point, but was called away by \textsc{Müller} to Twistingen, where both observed together. In the meantime \textsc{Müller} received another commission from the Ministry and could no longer take part in the measurements in this year. Since \textsc{Hartmann} was still far from finished with his task in the Hildesheim district, \textsc{Joseph Gauss} consequently remained as the only one for the triangulation work. The weather was very bad, and he had almost no practice at all in independent work with a \textsc{Reichenbach} theodolite. Nevertheless he completed 8 principal points and 6 points of the II. order, apart from various secondary points. The whole network adjoining the side Bremen-Steinberg, with the exception of the Knickberg near Üchte, which \textsc{Hartmann} was still able to take over in August, was his work, and his father was very pleased with it, since the measurements proved to have been carried out very carefully and the whole layout proved to be expedient.

\textsc{Gauss} himself gave up his journey and devoted himself with great self-sacrifice to the working up of the measurements, which comprised 200 pages each from his son and from \textsc{Hartmann}; he would have liked best to give up the whole surveying business, with its vexations and negotiations, then and there.

At the beginning of the year 1830 there appeared, besides the review already cited (page 124), which is a testimony to \textsc{Gauss}'s genius, another one on the \textit{Mémorial du dépôt général de la guerre}, about which one may at first be puzzled as to what could have induced \textsc{Gauss} to write about the content of this work (Werke IV, S. 381). Perhaps he was concerned to emphasize what considerable sums were at the disposal of the engineer-geographers in producing the map of France, in contrast to the small means that were claimed in Hannover for this purpose. For the historical notes, e.g. the conversation of Count \textsc{de Gisors} with \textsc{Friedrich} the Great
\clearpage\SourceLeaf{141}\HistoricalHead{134}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent and letters of \textsc{Ludwig} XIV., which he had evidently read with much interest, to be sure, and in mentioning which he takes the opportunity to oppose French presumption, can hardly have been the occasion for this report. Rather, the considerations on the map scale will have been of importance to him; one may assume that these questions occupied him at that time\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Gaüss}, as may be mentioned at this point, occupied himself, by a method of his own, with the calculation of areas on the earth's surface and, e.g., determined the size of the Great Ocean and of the most important countries of Australia on the basis of maps. Cf. E. A. W. v. \textsc{Zimmermann}, \textit{Australien in Hinsicht der Erd-, Menschen- und Produktenkunde nebst einer allgemeine Darstellung des grossen Ozeans}, Hamburg 1810, Preface S. XV: »Professor \textsc{Gaüss}, whose name makes any further praise superfluous, undertook, out of a friendship of many years, the calculation of the size of several of the most important countries of Australia according to some of the newest maps. For this he created his own methods, about which he will on occasion make something definite known«. Already in a review, written in 1814, of \textsc{Fr. Kries}, \textit{Lehrbuch der mathematischen Geographie}, \textsc{Gauss} attaches value to such calculations (Werke IV, S. 363).}\endgroup, which became important for him in the year 1832, when the engineer lieutenant \textsc{Papen} undertook, with \textsc{Gauss}'s collaboration, to publish a map of Hannover at the scale 1\,:\,100000. At the end \textsc{Gauss} added the demand he had often raised, that the triangle measurements be published in detail, whereby it must remain an open question whether the appearance of \textsc{Puissant}, \textit{Nouvelle description géométrique de la France} (Paris 1832) was hastened by it.

At the end of this year \textsc{Gaüss} obtained for his son a leave of 6 weeks\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{The letter of 1 October 1830 is printed in more detail by \textsc{Gaede}, \textit{Beiträge}, S. 69. Here some passages may be reproduced: »In other countries where similar operations have been or are being carried out, as in Bavaria, France, Prussia, Austria, Denmark etc., special topographical bureaus have been established, where the raw materials are concentrated, and where, for the purpose of the second business (their working up into results), special verifiers, calculators etc. are employed, or else the personnel that has been occupied with the measurements in the summer months is, insofar as it is fit for it, also used for these tasks in the winter months. In the trigonometric survey here I have hitherto taken this part of the business entirely upon myself alone. . . Without entering here into lengthy details, I must nevertheless not leave unremarked that this processing has been possible for me only because I have devoted to it all the time left to me by my immediate official duties.\par\indent However gladly I shall again sacrifice my time and strength to the processing of the raw materials obtained in the past summer, since so useful a purpose is concerned, it can nevertheless already be foreseen with certainty that, without being able to make use of at least some help, it will not be possible to finish this processing in the course of the winter. . . Owing to the treatment of the whole business, which in almost every respect is}\endgroup{} until 20 December, so that he might take over from him much of what served for the processing
\clearpage\SourceLeaf{142}\HistoricalHead{135}{R}{THE PERIOD OF THE HANOVERIAN LAND SURVEY.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{peculiar to me and which it would be unsuitable to develop here, I can expect real help in this processing only from such persons as are already familiar to a certain degree with that peculiarity: anyone else, even a calculator already very practiced, would first need longer instruction, and thereby the saving of time intended for me would be absorbed. Among the three artillery officers mentioned, who are acquainted with this spirit, my son, Lieutenant \textsc{Gauss}, is the only one presently available, since the two others cannot get away because of the instruction they have to give at the military school and the General Staff Academy.\par\hspace*{\parindent}Under these circumstances I am therefore compelled to make the most humble request: that the Royal Cabinet Ministry would arrange that the artillery lieutenant \textsc{Gauss} be placed at my disposal for the time being for two more months for the purpose of assisting in the processing of the measurements.«}\endgroup
\noindent of the measurements. One of the officers had continued the triangles carried by his son in the preceding year as far as Bentheim on into East Frisia; Captain \textsc{Müller} and his son had begun to work on the part lying east of the arc measurement; therefore the help --- which was granted to him only in this one year --- was very welcome to him.

The domestic circumstances at this time were very distressing: \textsc{Eugen Gauss} had fallen out with his father and had emigrated to America; after an agonizing illness \textsc{Gauss}'s second wife died on 13 September 1831, and the lament burst from his heart: »We are masters of our actions, but not of the effects that the circumstances of life produce on our mind« (G.-O. Nr. 666). The energy of his will sought an outlet in occupation with crystallography, until the arrival of \textsc{Wilhelm Weber} directed him onto new paths.

\textbf{55. Continuation of the Hanoverian land survey}. The land survey work was hindered in several successive years by other demands on the officers; the danger of cholera also restricted the choice of the survey area. In 1831 \textsc{Müller} deputized for Lieutenant Colonel \textsc{Prott}, and in the following year he took a cure in Karlsbad; \textsc{Hartmann} had to give lessons at the polytechnic school, but he succeeded in closing at the side Varel the polygon around Oldenburg, which \textsc{Joseph Gauss} had carried in 1829 as far as the sides Mordkuhlenberg-Queckenberg-Kirchhesepe and which he himself had continued in 1830\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. the overview map in \textsc{Papen}'s atlas or Werke IX, S. 434: Messungen in Westphalen, further the adjustment of the ring of triangles that surrounds the Oldenburg territory: Werke IX, S. 331--342.}\endgroup. Lieutenant \textsc{Gauss} was able to carry out a supplementary round of his observations in Lüneburg.
\clearpage\SourceLeaf{143}\HistoricalHead{136}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\textbf{56. Gaussian coordinate computation.} In the letters to \textsc{Schumacher}, \textsc{Gauss} continued the explanation of his methods, treating step by step the calculation of the coordinates from the longitudes and latitudes (G.-\textsc{Sch}. Nr. 391), the way of obtaining from the actual (linear) length the distance in the representation (G.-\textsc{Sch}. Nr. 394), and further the problem of finding from a measured angle the one corresponding to it in the mapping (G.-\textsc{Sch}. Nr. 394)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Gauss} published nothing about the formulas he used. In a transcript of the lecture on higher geodesy, worked out by \textsc{Goldschmidt}, the working formulas are given but not developed. Only through the letters to \textsc{Schumacher} did they come to more general knowledge. From these the hydraulic engineering inspector \textsc{Taaks}, who also corrected several printing or writing errors, compiled them clearly in: \textit{Geodätische Tafeln für die Nord- und Ostseeküste berechnet nach Gaussschen Formeln.} Aurich 1865. A derivation and also a further development of \textsc{Gauss}'s formulas was first given by O. \textsc{Schreiber} in: \textit{Theorie der Projektionsmethode der Hannoverschen Landesvermessung.} Hannover 1866. Approximation formulas for \textsc{Gauss}'s projection of the Hanoverian land survey were published by F. R. \textsc{Helmert} in the Zeitschrift für Vermessungswesen, Band 5 (1876), S. 238—253. A detailed presentation of \textsc{Gauss}'s method, taking into account the formulas found in the posthumous papers, and an extension for the purpose of use in representing larger areas, is contained in the publication of the Royal Prussian Geodetic Institute. N. F. Nr. 52: L. \textsc{Krüger}, \textit{Konforme Abbildung des Erdellipsoids in der Ebene}, Potsdam 1912. In it the mapping equation Werke IX, S. 144 is regarded as the basis of \textsc{Gauss}'s method.}\endgroup.

\textbf{57. Improvement of the dimensions of the earth.} \textsc{Gauss} then encouraged Dr. \textsc{Schmidt} to a further improvement of the dimensions of the earth, by drawing his attention to the piece of the East Indian arc from Namthabad to Dasmerjidda, measured as early as 1815 by \textsc{Lambton}, and to \textsc{Everest}'s continuation as far as Kullianpoor.

\textbf{58. Survey of Braunschweig.} At the instigation of \textsc{Gauss}, or at least with his participation, a survey of Braunschweig was brought about in 1833, with which Professor \textsc{Spohr} of the Collegium Carolinum was charged\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Gauss} writes to the husband of a friend of his first wife, \textsc{Gerhard Schneider}, on 6 March 1829: »You probably already know that the Duchy of Braunschweig is now also being surveyed trigonometrically. I am very glad that in this way a map of my native country suited to present-day requirements will be carried out, and in accordance with the request addressed to me on this account I shall very gladly before long communicate everything from my own measurements that can be conducive to it. At special request I have already ordered a twelve-inch theodolite in München for these measurements«. L. \textsc{Hänselmann}, \textit{Karl Friedrich Gauss}, \textit{Zwölf Kapitel aus seinem Leben}, Leipzig 1878, S. 98.}\endgroup. But the works directed by him also took on a
\clearpage\SourceLeaf{144}\HistoricalHead{137}{R}{THE PERIOD OF THE HANOVERIAN LAND SURVEY.}\HistoricalFoot{XI2 Abh. 1.}{18}
\noindent new impetus, insofar as \textsc{Hartmann} was charged with the survey of the Harz. In the laying out of the Köln-Berlin line of the optical telegraph, \textsc{Müller} was assigned by the government to Major \textsc{O'Etzel} for the stretch from Hornburg to Höxter, but was also still able to take up work with \textsc{Joseph Gauss} on the middle Weser.

59. \textbf{Working up of the land survey}. In 1834 \textsc{Gauss} occupied himself with the computation of the Harz observations in four months of strenuous work, without quite finishing; his son was indeed able to come to Göttingen at the end of the year, but seems to have taken part only in the magnetic observations.

Incidentally, in working up the land survey in Westfalen, the Lüneburg district, the Harz, the Weser region and in the triangle measurements of the year 1836, \textsc{Gauss} did not proceed with the same rigor as with the 40 triangles between the 33 points of his arc measurement, but in such a way that he first took the angle measurements alone into consideration and adjusted them rigorously, then added to these adjusted numbers the new adjustment which the ratios of the sides require. An alternating repetition, until stationary results appear which lead to the same result as the adjustment in a single cast, he on the other hand omitted for these purposes.

After \textsc{Harding} had died on 31 August 1834, \textsc{Goldschmidt}, who in the year 1831 had solved the prize problem set by \textsc{Gauss}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The prize problem which \textsc{Gauss} set in 1830 read: »Let there be determined, among the lines joining two given points, the one which, revolved about a given axis, generates the least surface«. H. A. \textsc{Schwarz} expresses himself on this as follows: »In consequence of a proposal originating with \textsc{Gauss}, the philosophical faculty of the university here set for the year 1831 a prize problem concerning the surface of revolution of least area, for the treatment of which \textsc{Goldschmidt} received the prize offered. In the crowned prize essay the minimal surface arising from the rotation of a \textls[120]{catenary} about its directrix as axis, which, following a proposal originating with \textsc{Plateau}, has received the name \textls[120]{catenoid}, is examined more closely. In particular the question is settled which condition must be satisfied in order that it be possible to lay through two parallel circles of a surface of revolution \textls[120]{two} mutually distinct catenoids, and under which conditions only \textls[120]{one} catenoid or \textls[120]{no} catenoid at all can be laid through both circles. \textsc{Goldschmidt} does not enter into those questions whose discussion is connected with the investigation of the sign of the values which the \textls[120]{second} variation of the area of a zone of a catenoid bounded by two parallel circles can take.« (H. A. \textsc{Schwarz}, \textit{Gesammelte mathematische Abhandlungen}, Bd. 1 (Berlin 1890), S. 271--272.)}\endgroup, became observer at the observatory at Easter 1835 and in the summer went to Osnabrück in order to give \textsc{Joseph Gauss} assistance with the measurements.
\clearpage\SourceLeaf{145}\HistoricalHead{138}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
In a letter of the following year (G.-\textsc{Sch}. Nr. 521) \textsc{Gauss} mentions a problem already treated by \textsc{Tobias Mayer}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. Astronomische Nachrichten, Volume 13, 1836, S. 354.}\endgroup{}, namely to find the flattening from the geographical latitudes of two places and their mutual azimuths, which in the state of the art of observation at that time could not have yielded any usable results. He points out that the problem becomes indeterminate if both points have either equal longitudes or equal polar altitudes.

In the year 1836 the measurements did not entirely rest; \textsc{Joseph Gauss} had, to be sure, gone to America in order to get to know the railways there, but Captain \textsc{Müller} devoted himself to the triangulation of the tract of land on the upper Weser between Uslar, Göttingen and Münden and in the following year (1837) made further preparations for the detailed survey in the Osnabrück district. He also reconnoitered the Aller region for future trigonometric measurements. For his works \textsc{Gauss} hoped for a cooperation with \textsc{Gerling}, who in the year 1835, after an interruption of eleven years, had taken up the Hessian land survey anew, and \textsc{Müller} and \textsc{Gerling} also succeeded in connecting their points with each other. \textsc{Goldschmidt} likewise took part by heliotroping from Göttingen to the Hohehagen.

\begin{center}\rule{6em}{0.4pt}\end{center}

\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-145b}{}\HistoricalHead{138}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\begin{center}\textbf{Section XVI.\quad Determination of Longitude between Göttingen and Mannheim.}\end{center}

\textbf{60. Observation of the powder flashes and heliotrope signals.\ \ Completion of the land survey.}\ \ \textsc{Gerling} also inquired of \textsc{Gauss} whether he considered a determination of longitude between Göttingen and Mannheim important, and \textsc{Gauss} gladly held out the prospect of his participation through observation of the powder flashes\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{On this occasion \textsc{Gauss} gave \textsc{Gerling} advice on how to fill the spirit level on the instrument when the bubble had become too long. He himself had always needed only \({}^{1}\!/\!{}_{4}\) to \({}^{1}\!/\!{}_{2}\) hour for it.}\endgroup.

This determination of longitude was accomplished in 1837, after \textsc{Gerling} had completed the Hessian land survey. Before that, it was still possible to finish in time the renovation of the observatory rooms made necessary by
\clearpage\SourceLeaf{146}\HistoricalHead{139}{R}{DETERMINATION OF LONGITUDE BETWEEN GÖTTINGEN AND MANNHEIM.}\HistoricalFoot{}{18*}
\noindent the Göttingen university jubilee\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{The jubilee of the Georgia Augusta was celebrated from 17 to 19 September 1837; \textsc{A. v. Humboldt} took part in it and stayed nine days in Göttingen.}\endgroup{}. For the signals had to be observed from the hall, because the available chronometer was too unreliable for the transfer of time to the roof, and fortunately a spot was found in the observatory where the summit of the Meissner was just barely visible. On 22 August 1837 the signals began, and on 9 September the last ones were given. Besides powder flashes, signals by simplified heliotropes were also used, which were given from the Meissner and the Feldberg and received in Göttingen, Frauenberg and Mannheim\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{From the Meissner 179 heliotrope signals and 92 powder flashes were sent, from the Feldberg 58 heliotrope and 83 powder signals.\par\indent In reply to a question from \textsc{Gerling} concerning the adjustment of the signals, \textsc{Gauss} answers on 29 December 1839:\par\indent »I now come to your question regarding the geodetic problem where the lengths of lines have been measured in redundant number and it is asked how one could make the method of least squares applicable to it. Such questions can indeed be posed in a few words, whereas a thorough answer requires a small treatise. My head is now full of many kinds of ticklish matters, so that, to my great distress, I cannot yet return at all, e.g., to a scientific work which I have had to lay aside since May of this year, since it requires a mind free for a longer time. But to prove my good will to you, I will make an attempt to collect myself for a few hours for your question, and I therefore ask your pardon in advance if my attempt does not satisfy you completely.\par\indent [\textit{Problem where the lengths of lines have been measured in redundant manner and it is asked how one could make the method of least squares applicable to it.}] The matter, considered from a higher general standpoint, always comes down first to this, that certain quantities \(\ldots P,\ Q,\ R\ldots\) are linked by a connection lying in the nature of the matter, so that, when all but one are given, this one can be calculated a priori from the others. Such a connection can be reduced to an equation \(V=0\), where \(V\) is a given function of \(\ldots P,\ Q,\ R\ldots\). Let us assume that the complete differential of \(V\) is
\[
\cdots p\,.\,dP+q\,.\,dQ+r\,.\,dR+\cdots
\]
\noindent and let us denote this polynomial for brevity by \(\omega\). It is clear that if, instead of that system of values which is the true one, another \(\ldots P+dP,\ Q+dQ,\ R+dR\ldots\) is considered, it still remains undecided whether these are compatible with one another. If they are, then necessarily \(\omega=0\) must result; if they are not, \(\omega\) acquires a value different from \(0\), which, however, will always be very small if the new values are, e.g., \textls[120]{observed} values, and thus affected by small errors, in general if they all differ only very little from values \textls[120]{compatible among themselves}. Their substitution in \(V\) will give not \(V=0\) but \(V=u\), where \(u\) is nothing other than the value of \(\omega\) if, in place of}\endgroup.
\clearpage\SourceLeaf{147}\HistoricalHead{140}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
At the end of 1838 \textsc{Gauss} was occupied with the reduction of \textsc{Müller}'s measurements on the Aller. In 1839 \textsc{Müller} then also worked up the western part of the region around Bremen, and in 1841 he laid out the network in East Frisia which connected the North Sea islands with the mainland. After \textsc{Müller}'s death (1843)

\par\vspace{1ex}\noindent\rule{.25\textwidth}{.4pt}\par\vspace{.5ex}
\begingroup\small
\noindent\(\ldots dP,\ dQ,\ dR\ldots\), the errors of the observations or the required corrections with opposite signs were substituted (or could be substituted). In \textls[120]{practical respect} it is, further, immaterial whether, for the calculation of the coefficients of \(\ldots dP,\ dQ,\ dR\ldots\), i.e. of the quantities \(\ldots p,\ q,\ r\ldots\), which are in themselves functions of \(\ldots P,\ Q,\ R\ldots\), one takes as basis the true values of these quantities or the observed ones \(\ldots P+dP,\ \ Q+dQ,\ \ R+dR\ldots\).

For the application of the method of least squares evidently nothing further is required than to know the values of \(\ldots p,\ q,\ r\ldots u\), by whatever route one may arrive at them. For in individual cases it may be inconvenient first to work out the finite equation \(V=0\) and to differentiate it; if one can arrive by another route at those quantities or »\textls[120]{at such as are respectively proportional to them}«, this is just as good. In fact their absolute values are also entirely indifferent, since instead of the equation \(V=0\) countless others, equivalent to it, could be set up, which would give other values of \(\ldots p,\ q,\ r,\ldots u\), but necessarily such as remain proportional to those.

This being well understood, everything now depends each time on two things:

\hspace*{\parindent}1) to determine the ratio of the \textls[120]{coefficients} \(\ldots p,\ q,\ r\ldots\) \textls[120]{to one another},

\hspace*{\parindent}2) the ratio of the quantity \(u\) to one of these coefficients,

\noindent and indeed both \textls[120]{without possessing the finite equation} \(V=0\).

As regards the first problem, no general rules can indeed be given for it, but in individual cases one will usually be able to manage easily. (More correctly I should perhaps express myself thus: that I do not now have the time to clothe in words, fully generalized, the principle underlying the individual case.) Let us consider, e.g., the case of a polygon in which \textls[120]{all} lines have been measured, so that one redundant line is present. Here the equation \(\cdots+p\cdot dP+q\cdot dQ+r\cdot dR\cdots=0\) must fit every system of changes \(\ldots dP,\ dQ,\ dR\ldots\) that are compatible with one another, and hence the system in which \textls[120]{only} two lines, e.g. only \(P\) and \(Q\), are changed. Here one can therefore assume all points except \(*\) to be fixed and may admit only such an alteration of the position of \(*\) in which \(R\) remains unchanged. You then find that \(dP:dQ=\sin PR:\sin QR\) must hold; consequently necessarily \(p\,.\sin PR+q\,.\sin Qr=0\), or \(p:q=\sin QR:-\sin PR\). In the same way one finds the ratio \(q:r=-\sin PR:\sin PQ\), and by proceeding thus through the whole figure,\vadjust{\smallskip\hbox{\begin{tikzpicture}[x=0.7cm,y=0.7cm,line width=1pt]
\coordinate (T) at (1.75,3.0);
\coordinate (UR) at (3.2,2.7);
\coordinate (LR) at (3.2,1.1);
\coordinate (B) at (1.6,0);
\coordinate (LL) at (0.1,0.7);
\coordinate (UL) at (0,2.3);
\coordinate (C) at (1.6,1.65);
\draw (T)--(UR)--(LR)--(B)--(LL)--(UL)--cycle;
\draw (C)--(T); \draw (C)--(UR); \draw (C)--(LR); \draw (C)--(B); \draw (C)--(LL); \draw (C)--(UL);
\node at (1.75,3.35) {\large$*$};
\node at (0.55,2.85) {\sffamily P};
\node at (2.55,3.1) {\sffamily R};
\node at (1.35,2.35) {\sffamily Q};
\end{tikzpicture}}\smallskip} you obtain the ratio of all the coefficients to one another. Indeed, if after completion you were to proceed again from the last to the first, you would merely obtain the \textls[120]{confirmation} of what you already have, insofar as you took as basis the \textls[120]{true} values of the angles (since this confirming is nothing other than the trivial condition equation of the ratios of the sides). Numerically, to be sure, you can carry out the calculation only by computing the individual triangles from the observed sides according to the usual rules of trigonometry, so that at the end you would find a small difference, which, however, insofar as we are here concerned only with the ratio of the coefficients \(\ldots p,\ q,\ r,\ldots\), is to be regarded as 0 in consequence of the remark made above.

As regards then the second problem, consider that the equation
\[
\cdots+p\cdot dP+q\cdot dQ+r\cdot dR+\cdots=u
\]
\endgroup
\clearpage\SourceLeaf{148}\HistoricalHead{141}{R}{INVESTIGATIONS ON SUBJECTS OF HIGHER GEODESY.}
\noindent \textsc{Joseph Gauss} remained as the only one, to whom the completion of the work fell, in that he advanced from the side Hamburg-Litberg to the side Silberberg-Bardahl.

\bigskip
\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-148b}{}\HistoricalHead{141}{R}{INVESTIGATIONS ON SUBJECTS OF HIGHER GEODESY.}
\begin{center}\textbf{Section XVII.\quad Investigations on Subjects of Higher Geodesy.}\end{center}

\textbf{61. First Treatise.}\quad When \textsc{Wilhelm Weber} was called to Leipzig in 1843, \textsc{Gauss} lost the chief incentive to occupy himself with magnetism, and in that same year he published the first treatise of the \textit{Untersuchungen über Gegenstände der höheren Geodäsie} (Werke IV, S. 259---300).\quad In it he treats in greater detail a special case of the mappings given in his prize essay, which he now for the first time called conformal, namely the conformal mapping of the ellipsoid onto the sphere. While the assumption \(f(v)=v\) for the mapping function is the most suitable for the projection of the entire surface of the ellipsoid, for the mapping of a smaller region he took as basis the function \(f(v)=av-i.\log k\),
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent is satisfied if \(\cdots-dP,\ -dQ,\ -dR\cdots\) denote only such corrections of the observations as make them mutually compatible, even if they are not the reductions to the values that are \textls[120]{true} in the concrete case. The simplest system of such corrections is the one in which all but one are set equal to 0, and so this system too must satisfy the above equation. But that is quite easy, if in the present example you compute this one, e.\,g. the \(R\), from the observed values of the others according to the ordinary rules of trigonometry and compare it with the observed value; the difference, when the former is subtracted from the latter, is the \(dR\) now in question, and in this whole computation \textls[120]{all} precision must of course be applied, whereas for the operations relating to the above first problem (insofar as they are not themselves parts of the present operation) much less precision suffices. Since now from 1) the \textls[120]{ratio} of all \(\ldots p\)\SourceUncertain{,}{.}\(\,q,\ r\ldots\) was known, one of them could be assumed quite arbitrarily, and consequently \textls[120]{all} are known, you now have \(u=r.dR\), \(dR\) taken in the meaning stated above.\par
I hope that this will suffice for you. Had I been able to spend more time on it, everything could have been expressed more elegantly, especially in the arrangement of the notation. But [in order] to write elegantly in this respect, it is usually necessary to work out the matters \textls[120]{at least} \textls[120]{twice}, since only when everything already stands on paper once can one judge how it might have been presented more clearly. None of my writings has cost me more time in this respect than the \textit{Suppl. Theor. Comb.}, in which so many things had to be denoted; merely for this reason (and because in the first working out one gets stuck, as it were) it probably had to be reworked 3 or 4 times.}\endgroup
\clearpage\SourceLeaf{149}\HistoricalHead{142}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent in which, therefore, two constants \(a\) and \(k\) were available for pressing the deviation of the magnification ratio from the value 1 in the middle parallel circle down to a quantity of the third order (apart from the factor \(e^2\)). Besides an example, a table is also added\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{In the edition in \textsc{Ostwalds} Klassiker Nr. 177 the editor, J. \textsc{Frischauf}, omitted the tables in both treatises for the reasons given there on page 89.}\endgroup{} (Werke IV, S. 293).

\textbf{62. Second Treatise.} The second treatise followed in 1846 (Werke IV, S. 301—340). The problem of transferring the geographic coordinates along a side of a triangle, which was treated spherically in the first, is treated here on the ellipsoid. The most important advance in this is the introduction of the mean values of the latitudes and of the azimuths of the two end points of the geodesic line, and there arose those formulas for the indirect solution of the problem, with six coefficients to be taken from auxiliary tables, which with slight modifications are still applied today, in particular for the other problem, that of computing the linear length and the azimuths from the coordinates of the end points.

Whether \textsc{Gauss}, when on 30 December he mentioned to \textsc{Gerling} that he lacked the possibility and the courage to carry out a larger work that he had in mind, was thinking of his planned work on the trigonometric measurements in Hannover remains doubtful\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Possibly it concerned the investigations of the planet Pallas.}\endgroup. In his posthumous papers only a plan for it (Werke IX, S. 401), the introduction and the beginning of the first section have been found.

With that perseverance which, in his own words, is the infallible sign of genius, not to leave a subject until he had fathomed it, he returned again and again to investigations meant to clarify what cause underlay the angle errors that had affected his observations in a disturbing way, especially towards the end. He gave a detailed report on this to \textsc{Gerling}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textsc{Gauss} to \textsc{Gerling}, 15 January 1844: »On the theodolite with which my son measured last summer (after \textsc{Müller}'s death), and which had acquired to a shameless degree the annoying fault of giving all angles too small, I have now had \textsc{Meyerstein} make alterations, on whose effectiveness I am very curious. They consist chiefly in devices by}\endgroup).
\clearpage\SourceLeaf{150}\HistoricalHead{143}{R}{INVESTIGATIONS ON SUBJECTS OF HIGHER GEODESY.}
\textbf{63. Change of the Polar Altitude with Height.} The last remark of importance that concerns a geodetic question is found in a letter to General \textsc{Baeyer} of 22 June 1853 (Werke IX, S. 99). It concerns the\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent which one can let the springs that support the pivots from below act strongly, weakly or not at all, as one pleases, and can change this quickly and easily«.\par
8 April 1844: »I now come to the theodolite. You find especially puzzling the cases in which the measured angles show the tendency of a positive error (whereas my experiences always yield negative errors, i.e. too small results), and you speak of 3 such cases. . . . But I must congratulate you on having discovered [the] source of the error so quickly. I have not fared so well; with the fault of the 3 theodolites of giving the angles too small to a lesser or greater degree I have been tormenting myself for almost 20 years now, and to this very hour I still cannot master it. Causes so close at hand as a loose screw or lack of grease are certainly not to blame. I will now give you a short report of my experiences so far and of the experiments made in the last months.\par
I first discovered the existence of this error on my 12-inch theodolite in the year 1825. The measurements made in the preceding years had shown no trace of it. At the last station of 1825 I helped myself in this way: if the angle is set equal to \(A\), I made one series of measurements as usual, the other in about as many repetitions in such a manner that the alidade was turned from right to left, thus through the arc \(-(360^0-A)\); the second kind then naturally gave the \(A\) too large, and I took the mean of the two for the correct angle. The error seemed not to depend at all, or not noticeably, on the size of the angle; the mean value of the error was about \textsuperscript{3}/\textsubscript{4} second.\par
\textsc{Müller} used another theodolite, but of the same dimensions. Here too the error did not show itself at once, but unmistakably in the later years. I instructed him to apply the same palliative, which, however, may not have been followed quite consistently, since the large alidade movements always cause somewhat longer delay. A numerical mean value of the error I cannot give now; in any case it was at least twice as large as with my theodolite.\par
My son used an 8-inch theodolite, but with a telescope as strong as that of the 12-inch one. In the earlier years the error was not present, but last summer, when my son after an interval of almost 10 years again operated with this theodolite (which \textsc{Meyerstein} had previously cleaned and carefully examined), it appeared as well, only at first combined at the same time with great irregularity of the results. But he soon recognized that the cause of this lay in the circumstance that he had used merely more or less the last threads of the lower adjusting screw, which, as usual, were heavily worn. Later he screwed this screw much further through the nut, and the great irregularity almost ceased, but all angles [were] again too small. I induced him to measure the angles all in two ways 1) the usual one, where one begins from the object on the left, the alidade is thus moved through \(+A\), and then the whole circle through \(-A\), 2) beginning from the object on the right and turning the alidade through \(+(360^0-A)\), the circle through \(-(360^0-A)\). The means then give a tolerable agreement in the general adjustment, but the errors of the one-sided measurement went up to \(3''\), \(4''\), and probably even \(5''\).\par
Now, after the theodolite had come back, I have drawn the following conclusions and made the following alterations.\par
I. Since with all three theodolites the error was at first not present at all, or not noticeably, wear must in any case be involved. I have therefore had entirely new upper and lower adjusting screws made, together with the nuts. \textsc{Meyerstein} found the old ones heavily and unevenly worn. The new ones have a very fine, light, even motion.}\endgroup
\clearpage\SourceLeaf{151}\HistoricalHead{144}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent change of the polar altitude with the height above sea level. From the formula which \textsc{Gauss} gives for this, and whose conditional validity owing to the neglect of the local attraction he emphasizes, it follows with probability that he a
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\hspace*{\parindent}II. For errors that act in a constant sense I can conceive of only the single explanation that either\par
A) the circle does not remain entirely immovable during a time interval in which its immovability is presupposed, or\par
B) the alidade does not retain its relative position with respect to the circle during a time in which this unchanged position should obtain.\par
Bending of the spokes could be thought of as comprised under this. But I prefer to consider this bending from the following point of view. In the 8-inch theodolite, where the telescope supports stand not on the rim of the alidade but on its center (an arrangement which, incidentally, has some things against it), a bending of the spokes is actually almost entirely irrelevant. It actually has a detrimental effect only insofar as an unequal bending of the spokes takes place at the initial reading and at the final reading, and the amount of this inequality is then divided by the number of all repetitions, and is therefore in any case all the more imperceptible since, as experiments have taught me (in that I bring the object onto the thread once merely by screwing in one sense, and afterwards by screwing from the other side, and read off both times), the whole amount is so small that it is lost in the uncertainty of the reading. There thus remain only A and B to be considered.\par
As regards B, such a change during the rotation of the whole circle (insofar as this is done not in an unreasonable flinging manner but very slowly) can find an explanation only in the friction of the pivot on the supporting spring. But this now falls away, since I have had this spring arranged quite differently, as I shall explain further on.\par
But such a harmful change can also take place while one is reading off, I mean while one turns the magnifier carrier through \(90^0\) in order to bring it over the two other verniers. This error has certainly occurred, since the magnifier carrier really ran somewhat stiffly; but I have now made it run so easily that a perceptible influence is no longer to be thought of. Moreover, no constant error can arise from this, but at most alternately one measurement too large, the following one too small, etc. For I always read off thus: at the beginning I, III; rotation; II, IV; then the following reading II, IV; rotation; I, III, and so forth.\par
It thus appears that we have to deal only with A. I had imagined that, when the alidade is turned, as a result of the friction of the pivot in the socket, the socket and with it the circle will always turn a little along with it in the same sense, if there is some play for this anywhere; the alidade thus traverses relative to the circle a smaller arc than in space, and this explains why all angles turn out too small.\par
There are thus always two things to be considered: the force which the alidade motion exerts toward moving the circle, and the susceptibility of the latter to follow the impulse of the force. I therefore endeavored, if not to remove both, at least to diminish them. \textls[120]{One} means to the latter end were the new faultless screws. The second means is the new arrangement of the supporting springs. These are now arranged so that, at pleasure, they carry the entire weight, any part of it, or none at all, and so that one can change between these easily and quickly at pleasure. The description of the very well executed arrangement employed for this I pass over for now. The use is as follows: during the reading the alidade spring does not carry at all, or the alidade rests with its whole weight in the socket;}\endgroup
\clearpage\SourceLeaf{152}\HistoricalHead{145}{R}{INVESTIGATIONS ON SUBJECTS OF HIGHER GEODESY.}\HistoricalFoot{XI2 Abh. 1.}{19}
\noindent expression for the level surface, the geoid as \textsc{Listing} named it (thus a formula for the earth's potential), from which \textsc{Clairaut}'s theorem is then also deduced.

\par\noindent\rule{.25\textwidth}{.4pt}
{\footnotesize
\noindent the circle spring, on the other hand, carries completely, so that I turn the circle with great ease in order to read each index in the same illumination. Now, with the same state of the springs, the first object is brought very nearly onto the thread by turning the circle, then the clamping screw is tightened\,*), the circle spring released and the free setting made, for which the tangent screw then seldom needs to be called upon for more than about \(15''\). Now the alidade clamp is slightly loosened, the supporting spring released, the clamp loosened completely and \textbf{\textsf{quite properly}} (*), and then the telescope is brought very nearly onto the second object; then the supporting spring is again tensioned (i.e. brought to carrying), the clamp tightened a little, the supporting spring released again, the clamp fully tightened, the setting made finer, i.e. accurate to about \(10''\), the spring tensioned again and the setting completed quite finely. Now the circle spring is again released, the clamp loosened, and either the reading is taken or one proceeds to a second measurement. The whole game, which at first seems complicated (and probably costs some tuition fees), becomes quite mechanical to one in a short time.

I have now made a considerable number of angle measurements with this; the number must always be large in order to render the reading errors harmless, since these are fairly large. The division lines are not as fine as on the other theodolites, and in estimating I often remain uncertain by \(5''\)---\(10''\). I have therefore used 50 or more repetitions for \SourceUncertain{each}{jedein} angle. The objects were 1) Geismar 2) Rosdorf 3) Hohehagen signal 4) Sesebühl, which I see from one place in the observatory. There lies there a large stone set on a foundation, intended to give the 6-foot Merz a fixed position for microm[eter] measurements; through the window I see about \(90^0\) in azimuth; Geismar becomes visible through the door, which is opened at the same time. The theodolite remains standing here continuously, and on account of the levelling only a \textls[120]{very} small readjustment has always been found necessary. To be sure, the theodolite stands in the first instance on a wooden tripod; but for the present no other mounting could be achieved at all. In the open I could have had a mounting on a stone, but there not so many good objects would have been visible, and the necessity of first setting up the instrument anew each time would have made obtaining many repetitions in the unfavorable season quite impossible. The following 650 repetitions cost 5 weeks; in a more favorable season they could have been obtained in one.

By I I understand here the measurement \(A\), \(-A\), i.e. where the alidade is turned from the left to the right by \(A\), the circle [by] as much from the right to the left; by II, on the other hand, \(360-A\), \(-(360-A)\), where both are turned through the supplement. In I one thus begins with those lying to the left, in II with those lying to the right; in I the readings form increasing numbers, in II decreasing ones. In the last column I put down the adjustment of the means, in order to bring them into agreement.

\begin{center}\begin{tabular}{@{}c@{\qquad}r@{\qquad}r@{\ }r@{\ }r@{\qquad}r@{\ }r@{\ }r@{\quad}r@{\qquad}r@{\ }r@{\ }r@{\quad}l@{}}
 & each & \multicolumn{3}{c}{I} & \multicolumn{3}{c}{II} & & \multicolumn{3}{c}{Mean} & \\
1.2 & 50 & \(72^0\) & \(51'\) & \(42\overset{\prime\prime}{,}800\) & \(72^0\) & \(51'\) & \(46\overset{\prime\prime}{,}100\) & 100 & \(72^0\) & \(51'\) & \(44\overset{\prime\prime}{,}450\) & \(+\,0\overset{\prime\prime}{,}136\)\\
1.3 & 60 & 89 & 23 & 24,292 & 89 & 23 & 26,646 & 120 & 89 & 23 & 25,469 & \(+\,0{,}014\)\\
1.4 & 50 & 98 & 31 & 21,850 & 98 & 31 & 24,225 & 100 & 98 & 31 & 23,037 & \(-\,0{,}154\)\\
2.3 & 55 & 16 & 31 & 40,000 & 16 & 31 & 41,787 & 110 & 16 & 31 & 40,864 & \(+\,0{,}033\)\\
2.4 & 55 & 25 & 39 & 37,841 & 25 & 39 & 38,568 & 110 & 25 & 39 & 38,205 & \(+\,0{,}092\)\\
3.4 & 55 & 9 & 7 & 56,386 & 9 & 7 & 58,318 & 110 & 9 & 7 & 57,352 & \(+\,0{,}048.\)\\
\end{tabular}\end{center}
}
\par\noindent\rule{.25\textwidth}{.4pt}
{\footnotesize
*) I.e. pressed down, so that it does not carry at all; strictly speaking this is actually a stronger tensioning. The releasing thus refers to the socket, against which the spring previously pressed.
}
\clearpage\SourceLeaf{153}\HistoricalHead{146}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent\hspace*{\parindent}\textbf{64. Summary.}\quad In looking back on the geodetic activity of \textsc{Gauss} one thinks first of all of his arc measurement. It had a
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent The adjusted azimuths are (of course saving the \textls[120]{common} correction)
\begin{center}\begin{tabular}{l@{\qquad}r@{\ }r@{\ }r}
1 & $334^0$ & $37'$ & $50\overset{\prime\prime}{,}817$\\
2 & $47$ & $29$ & $35{,}403$\\
3 & $64$ & $1$ & $16{,}300$\\
4 & $73$ & $9$ & $13{,}700$\rlap{.}
\end{tabular}\end{center}
\noindent It is thus evident that despite the changes made, the angles still come out too small, on average by \(1\overset{\prime\prime}{,}194\), but that the means from I and II can already be reconciled as well as one could wish, and better than was ever achieved with the 12-inch one. In your notation I find \(m=\sqrt{\frac{\Sigma pvv}{3}}=1\overset{\prime\prime}{,}360\) Even if something here may be accidental, one can nevertheless conclude with much certainty that every angle in which the alidade is moved from \(L\) to \(R\) and the circle from \(R\) to \(L\) appears too small, on average \(1\overset{\prime\prime}{,}194\), and if one thus measures in the same way from the first object to the second and from the second to the first (always turning the alidade from \(L\) to \(R\) and the circle from \(R\) to \(L\)), then the sum of both results is \(360^0-2\overset{\prime\prime}{,}388\) and the mean between the first angle and the supplement of the second is very nearly the correct value. 1) Given the precautions I had used, it did not seem probable to me that friction of the alidade pivot in the socket alone could still produce on average \(1''\). I first considered that there is a second cause acting in entirely the same way, namely the friction of the alidade clamp dragging around the limb circle. 2) It is possible that this second cause also contributed a little, since before this reflection care was not always taken equally to open the alidade clamp \textsf{\textbf{really properly}} (see above [S 145]) before the free movement of the alidade. 3) But further consideration taught me that there exists yet a third cause, which may well have fully as much effect as the first two. This is the force that one exerts with the fingers in clamping the alidade fast. By this one certainly also turns the limb circle somewhat in the sense \(\nearrow\!\bigcirc\), provided only there is some play for turning. One easily convinces oneself that this third cause acts in the same sense as the first two whenever one carries out the movement of the alidade from left to right, but in the opposite sense when one turns the alidade backward. The latter had not occurred in the above measurement. I have therefore tried to measure the angle 3.4 also in the manner \(-A\), \(+A\), i.e. starting from Sesebühl I turn the alidade from right to left, and afterward the circle from left to right; this gave me
\begin{center}3.4\qquad 60\qquad \(9^0\,7'\,57\overset{\prime\prime}{,}292\)\end{center}
\noindent thus almost exactly equal to the mean of I and II, so that one might conclude that cause 3) has nearly as much effect as 1) and 2) together, and that while in measurements I and II the causes conspire, in III they destroy one another. Here now arises the regret that time does not permit trying out all the combinations. I would represent them symbolically as follows.
\begin{center}\begin{tabular}{l@{\qquad\qquad\qquad}c}
1. & \(+A,\ -A\)\\
2. & \(+A,\ 360^0-A\)\\
3. & \(-A,\ +A\)\\
4. & \(-A,\ -(360^0-A)\)\\
5. & \(360^0-A,\ +A\)\\
6. & \(360^0-A,\ -(360^0-A)\)\\
7. & \(-(360^0-A),\ -A\)\\
8. & \(-(360^0-A),\ +(360^0-A).\)
\end{tabular}\end{center}}\endgroup
\clearpage\SourceLeaf{154}\HistoricalHead{147}{R}{INVESTIGATIONS ON SUBJECTS OF HIGHER GEODESY.}\HistoricalFoot{}{19*}
\noindent was to have become part of a great meridian measurement. The other parts were not completed and the connections were not sufficient. The baselines
{\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent Here the movement of the alidade always stands first and afterward the movement of the circle. \(+\) always means from left to right. The above designations were thus
\begin{center}
I\ .\ .\ .\ .\ .\ .\ 1\\
II\ .\ .\ .\ .\ .\ .\ 6\\
III\ .\ .\ .\ .\ .\ .\ 3.
\end{center}
\noindent But time has so far permitted going through only these three, and III~\(=\)~3 also only on One of the angles. The remaining time has been spent on experiments with the \textls[120]{old} screws and on all sorts of other modifications. Not all of the latter have proved their worth. In particular I had tension springs fitted to the lower and upper tangent screws in order to eliminate the backlash, but had to reject them again, since very bad results came from them. The cause is that through these tension springs the open clamp too always presses against the limb in such a way that the free rotation (of the alidade or of the whole circle), which (especially the former, according to (*) [above S. 145] ought to go \textls[120]{very easily}, becomes \textls[120]{very stiff} in going. I have therefore put the upper tension spring \textls[120]{entirely} out of action and let the lower one act only weakly.\par
\indent One might ask to what extent a difference between 1. and 2. or between 3. and 4. etc. can possibly arise from the sense of the movement of the circle? I answer, such an effect is indeed conceivable, although on my part in fact only in 5. and 6., and that with the \textls[120]{old} screws and while the tension spring just mentioned was still acting on the lower screw. From 6. the value of \((360^0-A)\) was found considerably smaller than from 5., or in other words: from 6. the value of \(A\) follows considerably (several seconds) larger than from 5., while both 5. and 6. actually give \(A\) too large (I found from 5. \(A=9^0\,7'\,58\overset{\prime\prime}{,}542\) with 60 repet[itions], from 6. \(A=9^0\,8'\,2\overset{\prime\prime}{,}000\) from 15 repet[itions]). I explain this thus: in both cases (5. and 6.) the too large value of \(A\) arises from the untimely forward movement of the circle, but in 6. the whole circle, through the preceding (moreover fairly steady) backward turning, has been made much more disposed afterward again to have harmful play for forward movement than in 5. I regret that time does not permit going through all the combinations really thoroughly. The most difficult thing is always to decide \textls[120]{where} the play actually is. Presumably there is here a combined action of many causes: some backlash of the tangent screw, however slight, some malice in the foot screws, although of course after leveling (or during the last touch-up of the leveling) the foot screws are always firmly braked, perhaps even the points in the openings of the plates, or also something of the wooden tripod. Who is able to [de]cide it? The fact is established firmly enough that still, whenever the above causes 1., 2., 3. act in One sense, the angles come out too small. With different instruments and with different observers the effect of 1. \SourceUncertain{2,}{2.} 3. may be very unequal. If one clamps the alidade only lightly, the effect of 3. seems to diminish greatly; but I have made only few experiments on this, since there is always the anxiety whether one is not doing \textls[120]{too} little? on the contrary I have usually tightened the clamp fairly hard. If \textsc{Brandt} perhaps used the above manner 3. for all his angles on the Knill, and if on his instrument the effect of cause 3. considerably outweighs causes 1., 2., this would explain why all his angles came out too large. . . . But it is probably time to close this long letter. In order not to make it still longer, I have had to abridge many things and leave out the reasons for many, which you will, I hope, easily supply yourself if you will deem the subject worthy of your own further reflection.«}}
\clearpage\SourceLeaf{155}\HistoricalHead{148}{L}{A. GALLE, ON THE GEODETIC WORK OF GAUSS.}
\noindent were not definitively determined and not adjusted with one another. Since

\noindent\rule{.3\textwidth}{.4pt}

{\small
\textsc{Gauss} to \textsc{Gerling}, 14. 7. 1844. »Today I limit myself, with regard to the one passage [of your letter]: »»As regards your new spring arrangement, I must confess that I have so far [not] been able to make the maneuvers with it entirely clear to myself, but rather believe that \textls[120]{either} I misunderstand you \textit{when I call carrying spring both the one spring that carries the limb circle and the one that carries the alidade circle, and imagine that for both, \textls[120]{independently} of one another, being tensioned} (brought into carrying action) \textit{and being released} (put out of action) \textit{is possible,} and then conceive the maneuvers as indicated more precisely below; \textls[120]{or} that in your letter a tensioning was forgotten to be noted etc., whereupon there then follows a symbolic designation of the operations«« to reply that I am gladly prepared to try to clear up what is unclear to you, as soon as you only indicate to me \textls[120]{what} it actually is that is unclear to you, which in fact I cannot guess from the above passage. For my part I do not understand how you can still present, as it were as \textls[120]{hypothetical}, the existence of two carrying springs, one for the alidade, the other for the limb circle, and the independence of the action of the one from the action of the other in the passage underlined in red [here printed in italics], since I believed that I had myself said both in express words in my last letter or already in an earlier one. A misunderstanding was thus not possible on that point, and likewise I afterward find your transfer of the operating instructions into a symbolic form essentially (i.e. with some quite inessential modifications) entirely in agreement with the instruction which I sent to my son. I therefore ask you very much to indicate to me \textls[120]{what} has remained obscure to you in this. I should not think that the three operations
\begin{center}\begin{tabular}{l}
\(+\) l[imb] \(+\;a\)\\
\hspace*{1.6em}\(a\) somewhat clamped\\
\(+\) l[imb] \(\;-\;a\)
\end{tabular}\end{center}
\noindent can have caused you difficulty, which have obviously been inserted for \textls[120]{the} purpose that, with an extremely mobile alidade, the clamping should not again considerably disturb the close pointing obtained before, and thus (which I always avoid) too much would afterward have to be demanded of the tangent screw. But that similar 3 operations are not inserted before in the movement of the circle obviously has its reason in that it is \textls[120]{not necessary} there; also with \(-\)l the clamping does not appreciably shift the direction of the telescope. I have read through the passage of your letter perhaps 8 times, but find myself entirely unable to guess the object of your doubt.«

\textsc{Gauss} to \textsc{Gerling}, 30 July 1844: »According to the explanations you have now given, the misunderstanding regarding the play of the supporting springs seems to have arisen only from my having once written \textls[120]{slackened} (now the supporting spring is slightly loosened, the supporting spring slackened etc.) instead of tensioned; such a confusion can easily occur when one uses a terminology that is perfectly suitable from one point of view, while another point of view requires precisely the opposite, as long as one has not yet made such a terminology entirely mechanical for oneself. In that passage the spring is to be tensioned \textls[120]{on}, on or against the alidade pivot, \SourceUncertain{namely}{nàmlich} it is to be brought into the state in which its tension acts against the alidade pivot; but compared with the preceding state this is a slackening insofar as one has \textls[120]{reduced} the tension. In the instruction given to my son the words tension and slacken are not used at all, but rather circle light \(=\) circle supporting spring bearing, and circle heavy, alidade light, alidade heavy, and my son has nowhere found any difficulty; also the success of his measurements with the theodolite continues to be very satisfactory.«

Cf. \textsc{Ambronn}, \textit{Der zwölfzöllige Theodolit, welchen Gauss bei seinen Messungen zur hannoverschen Triangulation in den Jahren} 1822 \textit{und} 1823 \textit{benutzt hat.} Zeitschr. f. Vermessungswesen, Bd. 29, S. 177—180.
\par}
\clearpage\SourceLeaf{156}\HistoricalHead{149}{R}{INVESTIGATIONS ON SUBJECTS OF HIGHER GEODESY.}
\noindent the Hanoverian arc measurement also rests on the provisional result of the Braak baseline, it cannot be regarded as a fully valid contribution to the determination of the size of the earth. The configuration of \textsc{Gauss}'s triangles is unfavorable and complicated. It could not be used as the basis of the cadastral survey, still less its extension, the national survey, whose accuracy was lower. One main reason was that already one generation after the death of \textsc{Gauss} the trigonometric points, apart from a few church towers and the like, no longer existed on the ground. The Land Survey could therefore make no use of these points for the Hanoverian triangulation network either. The great care in the measurements and the enormous computational work, which by \textsc{Gauss}'s own estimate dealt with more than a million numbers, have thus not been exploited to the extent they would have deserved.

While the coordinates of \textsc{Gauss}'s triangle points thus sufficed only for topography, the essential significance of the practical activity of \textsc{Gauss} lies in the transformation of the methods. which was brought about by the invention of the heliotrope and by the procedure of angle measurement. In the latter respect \textsc{Gauss}, who measured the angles by repetition, set up no weight equations, but introduced the resulting direction values into the adjustment of the system as of equal weight and independent of one another. At each station he measured »until every angle had received its due«. As the ideal he regarded the method of angle observation in all combinations (Werke IX, S. 288, 289), which was then developed and rigorously carried out in the Prussian Land Survey (and in the Reich Office for Land Survey).

Besides these improvements of the mode of observation, a new era begins with \textsc{Gauss} for the computation of triangulations. The method of least squares has indeed been applied in many fields, but in geodesy it has found a special home. Precisely the complicated Hanoverian triangle system gave its originator the occasion for its many-sided development.

Closely connected with the arc measurement are theoretical works of \textsc{Gauss}, which in turn not only benefited geodesy but also fertilized mathematics. The theory of conformal map-
\clearpage\SourceLeaf{157}\HistoricalHead{150}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent pings forms the beginning of the creative activity of \textsc{Gauss} stimulated by the arc measurement; this activity finds its conclusion and its crown in the theory of surfaces. On the way there, the investigations on higher geodesy, published only later, already arose at that time in their main outlines.

The field work and the reduction of the measurements, by claiming precious time, did not allow a connected presentation of the theoretical foundations of the arc measurement to come about. But \textsc{Gauss}, as one of the first, showed geodesy its proper goal by defining the figure of the earth and making clear the causes of its irregularities. The International Geodetic Association has carried the theory of the deflections of the vertical further for the investigation of the figure of the earth in a way that \textsc{Gauss} could hardly have hoped.

Finally, the period of \textsc{Gauss}'s life in which he turned away from geodesy and chose terrestrial magnetism as his field of work also became beneficial to astronomical-geodetic work through the most influential of his practical inventions, the electro-magnetic telegraph. Through the application of telegraphy the accuracy of the determination of differences of longitude has been brought considerably closer to the accuracy of the latitude determinations.

\begin{center}\rule{0.18\textwidth}{0.4pt}\end{center}

\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-157b}{}\HistoricalHead{150}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\begin{center}\textbf{Appendix.}\\\textbf{On the Invention of the Heliotrope.}\end{center}
After \textsc{Gauss} had entered into relations with \textsc{Repsold}, he was urged by \textsc{Repsold} and \textsc{Schumacher} (Werke XI 1, S. 142, G.-\textsc{Sch}. Nr. 19) to occupy himself with dioptric investigations, for which he had already laid the foundation earlier; a further occasion for such investigations arose when \textsc{Gauss} had received the instruments for the new observatory. But he also invented smaller devices in the field of catoptrics. On \textsc{Repsold}'s circle he improved the illuminating arrangement, so that the extremely fine threads could be made out (G.-O. Nr. 380). In the transit telescope, in order to strengthen the illumination, he had from the outset fitted polished brass
\clearpage\SourceLeaf{158}\HistoricalHead{151}{R}{ON THE INVENTION OF THE HELIOTROPE.}
\noindent tubes (G.-B. Nr. 127). With \textsc{Reichenbach}'s circle he observed the North Star in a water mirror and in this way could observe it quite well by day at upper culmination, and could even see stars of the third magnitude by day, when the trembling motion of the water did not frustrate this (Werke V, S. 432, G.-O. Nr. 386). About the new idea of using reflected light for making out the trigonometric points, he writes to \textsc{Olbers} (G.-O. Nr. 396): “The first occasion for it was the recollection of an experience I had in 1818 in Lüneburg, where at a distance of 6 miles I saw the window of the uppermost chamber in the Michaelisturm in Hamburg, accidentally [struck by a sunbeam], as an exceedingly brilliant point of light”. \textsc{Bessel} made the following remark on this original idea: “How often has everyone noticed the windows of houses miles away by the reflection of the evening sun, without thinking of the application of the same principle by which you now confer a new perfection on geodetic surveys” (G.-B. Nr. 130). But \textsc{Gauss} (as we gather from a notebook of G. \textsc{Stisser} on the lecture course “Higher Geodesy” given by \textsc{Gauss} in the summer semester of 1848, on which the following remarks are also based) attached no significant weight at all to this idea itself, but only to the execution of the instrument. Before he set about the construction, he calculated according to photometric principles, as they are treated especially in the work of \textsc{Bouguer}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Bouguer}, \textit{Essai d'optique sur la gradation de la lumière.} Paris 1729. \(12^0\). \textit{Traité d'optique sur la gradation de la lumière}, ouvrage posthume de M. \textsc{Bouguer}, publié par \textsc{De la Caille}, Paris 1760. \(4^0\). \textsc{Bouguer} states that a mirror 1 line thick weakens the light at an angle of incidence of \(15^0\) in the ratio of \(1000:628\), and that a layer of air of 200 toises absorbs the 100th part of the light.}\endgroup{}, how large the mirror would have to be so that the light, at the greatest distance that would occur in his measurements, and which he estimated at 15 miles, would be clearly visible but also not too dazzling. He found that a mirror about the size of a visiting card\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{The mirrors used for the reflection had a width of 2 inches and a height of 1\(^1\!/_2\) inches.}\endgroup{} would suffice to make the image of the sun appear by day with the brightness of stars of the first magnitude, if a mean absorption of the air were assumed. Apart from taking this absorption into account, the calculation would be very simple. But since it acts, and indeed, with an arithmetic progression of the distance, increases in geo-
\clearpage\SourceLeaf{159}\HistoricalHead{152}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent metric ratio, it must be very much taken into account. In different states of the air the coefficient itself is very different, and the brightness depends on it; moreover, the mirror can be reduced more or less by disks placed in front of it, if the excessively bright light should be unpleasant to the observer. “On the other hand,” says \textsc{Gauss}, “nothing prevents taking the mirrors even larger, if it is necessary. An error of \(5'\) in the direction, or strictly speaking one that is not larger than \textsuperscript{1}/\textsubscript{4} solar diameter, does not impair the usefulness” (G.-O. Nr. 396).

\textsc{Gauss} mentions the photometric calculation also in a letter to \textsc{Olbers} (G.-O. Nr. 420): “According to a rough calculation, which is based in large part on your data[\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\GaussNewcommand{\thefootnote}{[1)}\footnotetext{Probably in the treatise of \textsc{Olbers}, \textit{Mars und Aldebaran am 23. Februar 1801} (\textit{Wilhelm Olbers, Sein Leben und seine Werke,} Volume I, S. 122. Berlin 1894).]}\endgroup], the brightness at the distance \(\Delta\) meters\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{With the dimensions that \textsc{Rumpf} gives the mirrors.}\endgroup{} will be
\[
=\Bigl(\frac{620\,000}{\Delta}\Bigr)^{2}\cdot\Bigl(\frac{1}{2}\Bigr)^{\frac{\Delta}{25457}}
\]
\noindent where that of Aldebaran by day, if it stood as high as the sun stands just when it illuminates the heliostat, is regarded as unit. The altitude of the sun, however, will have little influence here, since, when it stands low, the eye is also more susceptible to weaker light. At the distance 50\,000 meters (about the greatest that was used in the French and the Swedish arc measurements) we would therefore still have the brightness about \(=36\); at the distance 105\,000, approximately the very greatest that could occur in \textls[120]{my} operations, Brocken-Inselsberg, still about \(=2\); but the brightness 1 is still quite considerable for the theodolite telescopes.”

\textsc{Olbers} remarked on this that a factor was still missing in the formula on account of the apparent angular distance of the sun from the place to which the light is reflected. To this \textsc{Gauss} replied (G.-O. Nr. 424): “I did not add the factor cosine of half the elongation because I only wanted to estimate the maximum of the effect to be obtained, for which one can choose the hour at which the sun stands in the vertical of the point to which one wishes to send the light, and whereby that cosine does not become so very much smaller than 1. Otherwise it is understood that with very oblique incidence
\clearpage\SourceLeaf{160}\HistoricalHead{153}{R}{ON THE INVENTION OF THE HELIOTROPE.}\HistoricalFoot{XI 2 Abh. 1.}{20}
\noindent the effect becomes much weaker. The constant number 25427 m\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Olbers}, in repeating the formula for the brightness (G.-O. Nr. 243), wrote 25\,427 instead of 25\,457. \textsc{Gauss} evidently had this value before his eyes in his reply.}\endgroup{} I have adopted following \textsc{Bouguer}, but it is certainly very different in different states of the air, and perhaps \textls[120]{sometimes} still much larger. For otherwise I would hardly comprehend the possibility that the French still made out their reflector lamps on Formentera at the distance 160\,000 m.”

The small size that had resulted for the mirror surprised \textsc{Gauss} at first, but then proved to be completely sufficient; indeed, the expectations were even surpassed (Werke VI, S. 462).

The autumn of 1820 brought \textsc{Gauss} the opportunity, at the Braak baseline measurement, to speak with \textsc{Repsold}, \textsc{Schumacher}, \textsc{Struve} and others about the various means of making his triangle points visible. On 4 October \textsc{Gauss}, writing from Altona, mentions the experiments that were made with lighted \textsc{Argand} lamps with reflectors and that gave very good visibility by day at a distance of 3\,\(^1\!/_2\) miles. On the next day a lamp was to be set up in Lübeck and observed from the Michaelisturm in Hamburg at a distance of more than 8 miles. If this succeeded (which does not appear to have been the case), \textsc{Gauss} intended to use no other signals than such lamps in his entire future triangulation (G.-O. Nr. 390).

The beginning of the baseline measurement was delayed, and the involuntary leisure presumably allowed \textsc{Gauss} to ponder the arrangement of a heliostat. This assumption suggests itself because he gives the autumn of 1820 as the time of his invention (Werke IX, S. 483).

On 25 October he returned to Göttingen; on 3 December he writes to \textsc{Olbers} (G.-O. Nr. 396): »I have been pondering a machine by which the position of the mirror can easily be obtained everywhere and, with due attentiveness, also maintained, without clockwork and polar axis, in short a kind of portable heliostat\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Gauss} thus did not have in mind a heliostat such as \textsc{Fahrenheit} or \textsc{S'Gravesande} (\textsc{Poggendorff} Annalen, 17, S. 572) first invented. Rather, the following description fits the first form of the heliotrope constructed by him.}\endgroup. It seems to me that the shape at which I have arrived after several modifications is surely the simplest.
\clearpage\SourceLeaf{161}\HistoricalHead{154}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent It is based on the fact that, if a mirror is to reflect the sun's rays in a prescribed direction, its surface must be perpendicular to the base of an isosceles triangle, while the direction of the one side is turned toward the sun, that of the other toward the object to be illuminated (the two sides understood in opposite directions, i.\,e. the one from the apex of the triangle to the base, the other from the base to the apex). . . . Do be so kind as to tell me your opinion of it and also to consult Mr. \textsc{Treviranus}\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup), who perhaps will devise still more advantageous modifications, and also to ask him for what price \textls[120]{approximately} such a machine could be supplied. I should like first to have one made as a trial; but if it proved serviceable, I would have to have at least 2 or 3. The dimensions would not need to be large if the work were quite accurate. I think a telescope of about 9 inches would be sufficient. The mirror and the crosshairs of the telescope would probably each need 2 corrections, so that one would not depend too much on the perfect execution of the artist.«\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{\textsc{Treviranus}, a pupil of \textsc{Reichenbach}, was a mechanician in Bremen.}\endgroup

\textsc{Treviranus} proposed small modifications, which \textsc{Gauss} appears to have taken into account in part. But \textsc{Gauss} also wrote to \textsc{Repsold}, whom he reminded of the dispatch of the lamps: »Whether you have after all made new experiments as to how far lamplight is visible by day at a great distance, \textsc{Schumacher} has not written to me. Should this perhaps not succeed as well as would be desirable, I have yet another idea, of which, as I believe, one could make advantageous use, even if only for individual cases. Namely, I believe that one can use the reflected sunlight itself, and that, if the mirror is well polished and plane, and also sufficiently \textls[120]{accurately directed}, one will see a very brilliant point even at a distance of ten and more miles, even if the mirror were only 1---2 inches in diameter. Everything depends on keeping the mirror, by means of a machine, always easily and accurately in the proper direction during the constant advance of the sun. I have devised such a machine, by which, as I believe, this is easily accomplished if it is made with accuracy and used with
\clearpage\SourceLeaf{162}\HistoricalHead{155}{R}{ON THE INVENTION OF THE HELIOTROPE.}\HistoricalFoot{}{20*}
\noindent attentiveness. I enclose a drawing of it[\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\GaussNewcommand{\thefootnote}{[1)}\footnotetext{No longer extant.]}\endgroup], which represents the essentials and which I submit to your examination. You will certainly know how to arrange many things in it more advantageously. But I would regard it as a very great service of friendship if you yourself were willing to take upon yourself the making of such an apparatus. . . Even if the use is restricted only to the cases where very large sides of triangles occur, this would nevertheless already be worth much«.

Only in May 1821 did \textsc{Gauss} receive, through a traveling Hamburg man, the reply to this that one of the ordered instruments was finished and the other would be taken in hand at once. \textsc{Gauss} replied that this was very welcome to him if by the second instrument the transportable heliostat was meant, and reserved to himself the right to write about it in more detail.

It would have mattered to him to have an apparatus already at his disposal when selecting the stations for the southern half of his triangulation in April and May, to which the remark in a letter to \textsc{Bessel} refers: »I am thinking of making in addition a special experiment on this occasion, of which I shall give you more detailed news if the result confirms the applicability of my idea« (G.-B. Nr. 127).

\textsc{Gauss} had meanwhile commissioned Inspector \textsc{Rumpf} in Göttingen with the making of an apparatus, which was finished in July. A heliotrope of this form is in the Geophysical Institute of the Göttingen University. The descriptions of this form of the heliotrope in \textsc{Poggendorff}'s Annalen, volume 17, S. 83, footnote, and in Werke IX, S. 483 mention a circular disk, which however is not present on the Göttingen instrument. The circle drawn in the figure loc.\,cit. is nevertheless suitable for illustrating the geometric relations. Another representation has been given by \textsc{Helmert} in the \textit{Berichte über die wissenschaftlichen Apparate auf der Londoner internationalen Ausstellung im Jahre 1876} (edited by A. W. \textsc{Hofmann}, Braunschweig 1878, S. 169), which is accurate but not entirely clear.

On a tripod with foot screws rises a column (see the figure Werke IX, S. 483), which at \(C\) carries an axis normal to it., hence approximately hori-
\clearpage\SourceLeaf{163}\HistoricalHead{156}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent zontal, \(AB\), which is rotatable about its center \(C\) and in its bearings. A telescope \(HD\) is attached to it in such a way that it turns about an axis normal to \(AB\) at \(C\), and can thus form any angle with \(AB\), in particular can also coincide with the direction of this axis, which serves to point the latter at a distant point. The rotation of the axis \(AB\) in its bearings makes it possible to tilt the plane in which the telescope moves, so that the telescope can be brought into any direction and set on the sun. At the end \(A\) of the axis \(AB\) there is at \(F\) a mirror which is rotatable about an axis which itself in turn, on rotation of \(AB\) in its bearings, describes a plane normal to \(AB\). On the back of the mirror a stem \(FG\) is attached normal to the mirror surface, which slides in a sleeve \(E\) firmly connected to the telescope, the distance \(EC=EA\) remaining invariable. \(ACE\) is therefore an isosceles triangle, to whose plane the mirror axis is perpendicular. A sunbeam falling on the mirror parallel to the telescope direction \(DC\), whose angle of incidence is \(=CEA\), is therefore reflected in the direction \(CA\), which forms the angle \(DCA=2CEA\) with \(DC\). The mirror \(F\) is mounted somewhat to the side on a ring attached to the axis \(AB\), in order to leave the view free.

Even before the completion of the apparatus, \textsc{Gauss} also used a simple sextant for heliotroping. If it is mounted on a fixed stand and the angle sun-object is set, it is only necessary to turn the alidade forward by twice the sharpening angle in order to throw the light toward the object. A simplification was achieved by mounting a third mirror (like the others perpendicular to the plane of the sextant), turned by the sharpening angle relative to the large mirror. The letter printed in Werke IX, S. 467 gives information about the experiments that were made with it.

Meanwhile \textsc{Gauss} had hit upon a quite different, very much simpler arrangement, which he communicated to \textsc{Repsold} after he had received the lamps: »As regards the heliostats, further consideration has given me the conviction that, if such an apparatus is to have a reliable effect, the various axes of rotation must be worked with very great accuracy and stability, and that the various con-
\clearpage\SourceLeaf{164}\HistoricalHead{157}{R}{ON THE INVENTION OF THE HELIOTROPE.}
\noindent ditions of parallelism and perpendicularity must thereby be carried out with greater precision than can be expected of the artist alone, so that the necessary correction screws must be added as well. In consequence of this consideration the construction of the instrument has received the arrangement which the enclosed [no longer extant] drawing shows . . . . and Mr. \textsc{Rumpf} had, even before I knew from you that you would be willing to undertake the execution, begun such an instrument, which is now almost completed. I do not at all doubt, however, that your reflection would still suggest many kinds of improvements. --- Meanwhile, in these last days I have hit upon a quite different idea, which is by far simpler, so that I should consider it better in future to arrange the heliostats only according to this idea, where the construction and adjustment are much easier, and where if necessary a larger mirror and a stronger telescope can also be used. This idea, however, has not yet been brought entirely to maturity with regard to the mechanical arrangement; but with you only a hint is needed, so that you will be able to carry out the latter much more perfectly than I should be able to.

\noindent\begin{minipage}[t]{.44\textwidth}\hspace*{\parindent}The main thing is this: Two mirrors \(A\), \(B\) are connected to an axis \(CC\) in such a way that their surfaces are parallel to this axis and perpendicular to each other. The bearings of the axis \(CC\) are connected to the telescope \(E\), and all this together turns about\end{minipage}\hfill\begin{minipage}[t]{.54\textwidth}\vspace{0pt}\centering
\begin{tikzpicture}[x=0.0085cm,y=-0.0085cm,line width=0.8pt]
\draw (1000,1243) -- (1535,1243) -- (1535,1275) -- (1555,1275) -- (1555,1320) -- (1535,1320) -- (1535,1350) -- (1000,1350);
\draw[densely dotted] (1000,1243) .. controls (984,1260) and (984,1333) .. (1000,1350);
\draw (1000,1243) .. controls (1016,1260) and (1016,1333) .. (1000,1350);
\fill (1565,1298) circle (5);
\draw (1560,1268) -- (1560,1280); \draw (1560,1316) -- (1560,1328);
\draw (870,1228) -- (1105,1228) -- (1105,1243);
\draw (860,1235) .. controls (865,1226) and (880,1226) .. (890,1235);
\draw (1045,1222) -- (1045,1252); \draw (1036,1222) -- (1054,1222);
\draw (1085,1220) -- (1085,1252); \draw (1076,1220) -- (1094,1220); \draw (1076,1252) -- (1094,1252);
\draw[densely dotted,line width=1.2pt] (880,1240) -- (880,1418);
\draw (870,1415) -- (990,1415) -- (990,1358) -- (1012,1358);
\draw (870,1425) -- (1000,1425) -- (1000,1368) -- (1012,1368);
\draw (835,1255) -- (940,1215) -- (940,1300) -- (835,1335) -- cycle;
\draw[dashed] (840,1300) -- (885,1305);
\draw (835,1295) -- (815,1295) -- (815,1375) -- (960,1415) -- (965,1330) -- (885,1305);
\draw (1015,1358) -- (1080,1358) -- (1080,1345) -- (1135,1345) -- (1135,1355);
\draw (1015,1372) -- (1085,1372) -- (1085,1360);
\draw (1045,1362) rectangle (1062,1370);
\draw (1100,1335) -- (1100,1362); \draw (1118,1335) -- (1118,1362);
\draw (1280,1350) -- (1340,1350) -- (1340,1372) -- (1440,1372);
\draw (1280,1360) -- (1330,1360) -- (1330,1380) -- (1440,1380);
\draw (1380,1362) rectangle (1398,1370);
\draw (1295,1338) -- (1295,1362); \draw (1325,1338) -- (1325,1368);
\draw (1010,1365) .. controls (1050,1450) and (1150,1520) .. (1190,1560) -- (1185,1585);
\draw (1440,1365) .. controls (1400,1460) and (1260,1520) .. (1235,1560) -- (1245,1585);
\draw (1040,1385) .. controls (1100,1470) and (1170,1525) .. (1210,1525) .. controls (1260,1525) and (1350,1460) .. (1395,1392);
\draw (1185,1585) -- (1245,1585);
\foreach \x in {1192,1202,1212,1222,1232} {\draw (\x,1580) -- (\x,1590);}
\draw (1205,1352) -- (1205,1475); \draw (1215,1352) -- (1215,1475);
\draw (1160,1422) rectangle (1255,1475);
\node at (880,1192) {\(C\)};
\node at (885,1455) {\(C\)};
\node at (803,1250) {\(A\)};
\node at (783,1355) {\(B\)};
\node at (1258,1280) {\(E\)};
\node at (1095,1392) {\(D\)};
\node at (1455,1392) {\(D\)};
\node at (1280,1440) {\(F\)};
\end{tikzpicture}
\end{minipage}

\noindent the axis \(DD\), which makes a right angle with \(CC\), and to which the optical axis of the telescope is parallel. The system of the mirrors \(A\), \(B\) can be taken out of the bearings with ease and put back in securely and accurately. The prolongation of the axis \(DD\) passes through the center of the mirror \(B\). --- \(F\) is a counterweight. The whole stands on a foot, by means of which the telescope can be brought into any direction which, however, never deviates very greatly from the horizontal.

The use is as follows: the mirrors having been removed, the telescope is directed exactly toward the place to which one wishes to re-
\clearpage\SourceLeaf{165}\HistoricalHead{158}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent flect sunlight, and is securely fixed in this position. Then the mirrors are inserted and (by rotation about the axis \(DD\)) the axis \(CC\) is brought approximately into a direction that is perpendicular to the line toward the sun. One already recognizes this roughly from the shadow of the mirrors, since the sun must be in the plane that passes through the lower edge of the mirror \(A\) and through the upper edge of the mirror \(B\).

Thereupon the mirror system is turned about \(CC\) so that the sunlight reflected by \(A\) comes into the line of sight of the telescope. (One also easily obtains this approximately already by merely turning until the objective is best illuminated by the reflected sunlight.) One now assists by combining the rotation about the axes \(CC\) and \(DD\), until the center of the sun (or really only a point of the solar disk) is \textls[120]{exactly} on the line of sight. Then one is sure that the mirror \(B\) reflects the sunlight in the desired direction.

It would be very agreeable to me if you would reflect further on this idea and give thought to the most convenient mechanical arrangement of the parts. Meanwhile I hope that I shall soon be able to make experiments on the strength of the sunlight with the first arrangement, after \textsc{Rumpf}'s specimen, which may be used to advantage in this new arrangement. --- As soon as the reflected sunlight is once in the optical axis of the telescope, I shall easily keep it in the same, and, I believe, freehand, at least without fine screws«\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{The letter is printed in the article: \textit{Über J. G. Repsolds Heliotropen} by J. A. \textsc{Repsold}, Zeitschrift für Instrumentenkunde XVII, 1897, S. 1 ff.}\endgroup).

The apparatus described here does not differ essentially from the final second form of the heliotrope (Werke IX, S. 477, Figure 2), in which one mirror is divided into two parts, so that the mirrors interpenetrate.

At the beginning of July \textsc{Rumpf} essentially completed the heliotrope of the first construction, in which, to be sure, the provisional telescope and also the mirror were very poor, whereby its use was made extraordinarily difficult. Nevertheless some experiments succeeded, and when Captain \textsc{Müller} once directed the mirror at a bright cloud, this gave an exceedingly beautiful image at a distance of 1800 m, so that \textsc{Gauss} did not doubt that, by choosing a very brilliant
\clearpage\SourceLeaf{166}\HistoricalHead{159}{R}{ON THE INVENTION OF THE HELIOTROPE.}
\noindent cloud, he could still sight the light at a distance of a mile with a good telescope (G.-O. Nr. 424). Around this time \textsc{Gauss} also decided on the name heliotrope, after he had still spoken on July 1 in a letter to \textsc{Olbers} of the »heliostat or heliotrope or sun mirror«.

\textsc{Gauss} preferred the heliotrope of the second construction, since its use would be more convenient, its adjustment somewhat simpler, the larger mirror surface more agreeable in many cases, and finally the cost of manufacture somewhat lower (G.-\textsc{Sch}. Nr. 171). Yet this second heliotrope, too, is a rather complicated instrument, whose adjustment requires 8 operations (Werke IX, S. 472, 479). \textsc{Helmert} has moreover shown (\textsc{Hofmann}, Bericht S. 165) that deviations from the required perpendicularity of the mirror axis to the line of sight of the telescope and from the mutually normal position of the planes of the two mirrors appear as errors of the first order.

It seems remarkable that \textsc{Gauss} paid hardly any attention to that form of heliotrope which is described as the invention of the engineer-geographer \textsc{Bertram} (cf. C. \textsc{Hoffmann} and G. \textsc{Salzenberg}, \textit{Trigonometrisches Nivellement der Oder.} Berlin 1841, S. 11), and which, introduced into geodetic practice through \textsc{Bessel}'s \textit{Gradmessung in Ostpreussen} (1838) and through \textsc{Baeyer}'s \textit{Küstenvermessung} (1849), has in fact displaced \textsc{Gauss}'s constructions.

Whether \textsc{Bertram} arrived at his form of heliotrope independently may be left undecided; in any case \textsc{Repsold}, immediately after \textsc{Gauss}'s request to think about improvements of the heliotrope, found the same simple construction with the eye of the practical mechanic, as the \textsc{Repsold} instruments preserved in Copenhagen at the Danish arc measurement show. \textsc{Schumacher} mentions briefly on November 16, 1821 that in the alignment and connection of his baseline he had used small heliotropes with the greatest advantage (G.-\textsc{Sch}. Nr. 131). \textsc{Gauss} himself comments on them to \textsc{Olbers} and adds a drawing, so that he has perhaps also seen them. He writes (G.-O. Nr. 434): »\textsc{Schumacher} has used a quite crude kind of heliotrope in aligning his baseline. On a board about 2\,\(^{1}\!/_{2}\) feet long stands a mirror stand, which allows the mirror to be brought into any position. The image of the mirror is caught on
\clearpage\SourceLeaf{167}\HistoricalHead{160}{L}{A. GALLE, ON THE GEODETIC WORKS OF GAUSS.}
\noindent a second small vertical board, so that the center of the former coincides with the center of a hole which, together with the (stationary) center of the mirror, has previously been brought into the direction in which one wishes to reflect the light. A secure and uninterrupted direction of the light is, to be sure, not readily obtained in this way, yet \textsc{Schumacher}'s experience shows that it is nevertheless not unusable, and I shall therefore have a similar, somewhat modified arrangement made for a large mirror of at least 1 or 2 square feet of surface, which will be of much use for reconnoitering or for the first daily setting«.

Whether a later remark (G.-O. Nr. 439) of January 22, 1822 refers to the intention indicated here is not certain: »The apparatus for my large heliotrope will soon be finished, and I am very curious about the first experiments with it. The mirror has a surface of 145 Par. square inches, thus 58 times as much as the oldest or 23 times as much as the second. The adjustments will be very simple.«

A notice by \textsc{Schubach} probably also refers to the simple \textsc{Repsold} construction. About this \textsc{Gauss} writes to \textsc{Schumacher} (G.-\textsc{Sch}. Nr. 159): »For you the remark is superfluous that the account of the arrangement of the heliotropes given by Mr. \textsc{Schubach} in the Astronom. Jahrbuch of 1825 rests entirely on an error and has nothing at all in common with \textls[120]{my} heliotrope«.

That \textsc{Repsold} was clear about the advantages of his heliotropes over those of \textsc{Gauss} is shown by the answer that he gave in 1825 to General \textsc{Baeyer}, when the latter complained that the mirrors of \textsc{Gauss}'s heliotropes got out of adjustment with every transport and that the people charged with the heliotroping did not know how to correct them: ``My God! just take a small board and at one end set up a mirror that can be turned about a vertical and a horizontal axis, so that it can be brought into any plane. In the middle of the mirror you make a small hole, and at the other end of the small board you set up a crosshair. Now if you point the crosshair at an object through the hole in the mirror and turn the mirror so that the shadow of the hole in the mirror falls on the crosshair, then the object has light''. (The communications of \textsc{Repsold} are taken from the essay by J. A. \textsc{Repsold} named on p. 158.)
\clearpage\SourceLeaf{168}\HistoricalHead{161}{R}{ON THE INVENTION OF THE HELIOTROPE.}
In any case \textsc{Repsold} would not have dared to make a similar remark to \textsc{Gauss}, and the reticence of \textsc{Gauss}'s friends and acquaintances with regard to written communications about the use of the simple heliotropes is unmistakable.

\textsc{Gauss}'s invention, although it is no longer used at present in its original form, has brought geodesy a lasting benefit. The instruments, thought through down to the details in scientific but also in mechanical respects, are an enduring monument to the creative power and the acuity of mind of their originator. If one wished to leave the invention of the heliotrope aside, it would not be possible to obtain a complete picture of the many-sided gifts of \textsc{Gauss}.

\vspace{18\baselineskip}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{170}\NoSourceHead\HistoricalFoot{}{21\(^{*}\)}
\begin{center}{\Large\textbf{Contents.}}\end{center}

\noindent\hspace*{2em}Introduction\dotfill\makebox[2.6em][c]{Page}\makebox[1.6em][r]{3}\par
\noindent\textit{Section I.\quad The method of least squares}\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{4}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{1.}\ Time of origin\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{4}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{2.}\ Basic idea\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{5}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{3.}\ Second justification\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{12}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{4.}\ Third justification\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{13}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{5.}\ Dissemination\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{15}\par
\noindent\textit{Section II.\quad The beginnings of geodetic activity from 1796}\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{15}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{6.}\ A problem of practical geometry\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{15}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{7.}\ Geodetic note\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{16}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{8.}\ Work for \textsc{Lecoq}\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{16}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{9.}\ First observations and practical activities\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{18}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{10.}\ Prospect of the Göttingen observatory\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{20}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{11.}\ Angle measurements near Braunschweig\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{22}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{12.}\ Observations of powder flashes.\quad Seeberg baseline\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{22}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{13.}\ Contact with \textsc{Epailly}\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{27}\par
\noindent\textit{Section III.\quad The first decade in Göttingen; 1807---1816}\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{28}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{14.}\ Azimuth of Clausberg, polar altitude of Freytagswerder\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{28}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{15.}\ \textsc{Schumacher}.\quad Invitation to take part in the arc measurement\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{31}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{16.}\ Reply of \textsc{Gauss}\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{33}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{17.}\ Irregularity of the French meridian\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{34}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{18.}\ Irregularity of the figure of the earth\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{36}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{19.}\ Dimensions of the earth\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{37}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{20.}\ Prize problem\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{40}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{21.}\ The time of origin of the projection method\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{41}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{22.}\ Visit to Seeberg.\quad Correspondence with Lindenau\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{43}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{23.}\ Mapping problem\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{53}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{24.}\ Various kinds of mapping\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{54}\par
\noindent\textit{Section IV.\quad 1816---1820.\quad Beginning of the Danish arc measurement}\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{57}\par
\noindent\hspace*{2em}\makebox[1.6em][r]{25.}\ Preliminary discussion concerning the arc measurement\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{57}\par
\noindent\hangindent=4.1em\hangafter=1\hspace*{2em}\makebox[1.6em][r]{26.}\ Participation in the measurement of the connecting triangle, in the sector observations and in the baseline measurement\dotfill\makebox[2.6em][c]{---}\makebox[1.6em][r]{59}
\clearpage\SourceLeaf{171}\HistoricalHead{164}{L}{CONTENTS.}
\noindent\adjustbox{max totalheight=.97\textheight}{\begin{tabular}{@{}p{0.80\textwidth}@{\ }c@{\ \ }r@{}}
\textit{Section V.\quad Preparation for the Hanoverian arc measurement} \dotfill & Page & 64\\
\hspace*{2.2em}27. Meridian mark \dotfill & --- & 64\\
\hspace*{2.2em}28. Selection of the triangulation points \dotfill & --- & 64\\
\hspace*{2.2em}29. Instruments \dotfill & --- & 65\\
\hspace*{2.2em}30. Assistants \dotfill & --- & 66\\[3pt]
\textit{Section VI.\quad The reconnaissance of the triangulation points (1821) and the invention of the heliotrope} \dotfill & --- & 67\\
\hspace*{2.2em}31. Erection of signals \dotfill & --- & 67\\
\hspace*{2.2em}32. Heliotrope \dotfill & --- & 69\\[3pt]
\textit{Section VII.\quad The angle measurements proper (1821---1823)} \dotfill & --- & 73\\
\hspace*{2.2em}33. (1821) Observatory, meridian mark, Hohehagen, Hils, Brocken \dotfill & --- & 73\\
\hspace*{2.2em}34. (1822) Application of the calculus of probability \dotfill & --- & 75\\
\hspace*{2.2em}35. Lüneburg Heath \dotfill & --- & 75\\
\hspace*{2.2em}36. Prize problem, Theoria combinationis, Pars II \dotfill & --- & 81\\
\hspace*{2.2em}37. (1823) Plans for extending the arc measurement \dotfill & --- & 82\\
\hspace*{2.2em}38. Timpenberg,\,\allowbreak Niendorf,\,\allowbreak Lüneburg,\,\allowbreak Hamburg,\,\allowbreak Altona,\,\allowbreak Hannover,\,\allowbreak Göttingen,\,\allowbreak Brocken,\,\allowbreak Hohehagen & --- & 84\\
\hspace*{2.2em}39. Terminal point of the arc measurement \dotfill & --- & 85\\
\hspace*{2.2em}40. Relative deflection of the vertical of Altona with respect to Göttingen \dotfill & --- & 88\\
\hspace*{2.2em}41. Work on \textsc{Krayenhoff}'s and other triangulations \dotfill & --- & 90\\[3pt]
\textit{Section VIII.\quad Extension of the arc measurement to the west} \dotfill & --- & 92\\
\hspace*{2.2em}42. (1824) Falkenberg, Elmhorst, Bullerberg, Bottel, Brüttendorf, Bremen, Garlste, Brillit, & & \\
\hspace*{4.2em}Zeven, Steinberg, Bottel, Litberg, Wilsede \dotfill & --- & 92\\[3pt]
\textit{Section IX.\quad Measurements of zenith distances} \dotfill & --- & 102\\
\hspace*{2.2em}43. Reciprocal zenith distances \dotfill & --- & 102\\
\hspace*{2.2em}44. Return to Göttingen \dotfill & --- & 104\\[3pt]
\textit{Section X.\quad Completion of the arc measurement} \dotfill & --- & 106\\
\hspace*{2.2em}45. (1825) Brüttendorf, Zeven, Bremen, Garlste, Bremerlehe, Varel, Landwarden, Jever, Brillit, & & \\
\hspace*{4.2em}Zeven \dotfill & --- & 106\\
\hspace*{2.2em}46. Recuperative journey to southern Germany \dotfill & --- & 111\\[3pt]
\textit{Section XI.\quad Theory of surfaces} \dotfill & --- & 112\\
\hspace*{2.2em}47. Strenuous theoretical work \dotfill & --- & 112\\
\hspace*{2.2em}48. Adjustment, \textsc{Krayenhoff}'s triangulation, Theoria combinationis Pars III \dotfill & --- & 114\\[3pt]
\textit{Section XII.\quad Preparation for the sector observations} \dotfill & --- & 115\\
\hspace*{2.2em}49. Determination of the instrumental errors \dotfill & --- & 115\\
\hspace*{2.2em}50. Two publications.\quad Catalog of the coordinates \dotfill & --- & 118\\[3pt]
\textit{Section XIII.\quad Determination of the difference of latitude} \dotfill & --- & 119\\
\hspace*{2.2em}51. The observations with the sector \dotfill & --- & 119\\[3pt]
\textit{Section XIV.\quad The figure of the earth} \dotfill & --- & 123\\
\hspace*{2.2em}52. Definition of the figure of the earth, \textsc{Laplace}'s equation \dotfill & --- & 123\\[3pt]
\textit{Section XV.\quad The period of the Hanoverian land survey} \dotfill & --- & 127\\
\hspace*{2.2em}53. Plan \dotfill & --- & 127\\
\hspace*{2.2em}54. Observers.\quad Instruments \dotfill & --- & 131\\
\hspace*{2.2em}55. Continuation of the Hanoverian land survey \dotfill & --- & 135\\
\hspace*{2.2em}56. \textsc{Gauss}'s coordinate computation \dotfill & --- & 136\\
\end{tabular}}
\clearpage\SourceLeaf{172}\HistoricalHead{165}{R}{CONTENTS.}
\noindent\hspace*{2.5em}57.\ Improvement of the dimensions of the earth\dotfill Page\ \ 136\par
\noindent\hspace*{2.5em}58.\ Survey of Braunschweig\dotfill ---\ \ \ 136\par
\noindent\hspace*{2.5em}59.\ Working up of the land survey\dotfill ---\ \ \ 137\par
\smallskip
\noindent\textit{Section XVI. Longitude determination between Göttingen and Mannheim}\dotfill ---\ \ \ 138\par
\noindent\hspace*{2.5em}60.\ Observation of the powder flashes and heliotrope signals. Completion of the land survey\hfill ---\ \ \ 138\par
\smallskip
\noindent\textit{Section XVII. Untersuchungen über Gegenstände der höheren Geodäsie}\dotfill ---\ \ \ 141\par
\noindent\hspace*{2.5em}61.\ First treatise\dotfill ---\ \ \ 141\par
\noindent\hspace*{2.5em}62.\ Second treatise\dotfill ---\ \ \ 142\par
\noindent\hspace*{2.5em}63.\ Change of the polar altitude with height\dotfill ---\ \ \ 143\par
\noindent\hspace*{2.5em}64.\ Summary\dotfill ---\ \ \ 146\par
\smallskip
\noindent\textit{Appendix. On the invention of the heliotrope}\dotfill ---\ \ \ 150\par

\bigskip
\begin{center}\rule{8em}{0.4pt}\end{center}

\vspace{3\baselineskip}
\begin{center}{\Large\bfseries Corrections.}\end{center}
\begin{center}
\begin{tabular}{@{}l r l l l l l l@{}}
Page & 9, & \multicolumn{2}{l}{signature} & read & XI\,2 & instead of & X\,2.\\
» & 54, & line & 3 from below & » & 24 & » & 23.\\
» & 68, & » & 18 & » & einer & » & falls.\\
» & 68, & » & 19 & » & falls & » & einer.\\
» & 72, & » & 15 & » & die & » & dic.\\
\end{tabular}
\end{center}

\vspace{5\baselineskip}
\begin{center}\rule{10em}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{174}\NoSourceHead
\begin{center}
\includegraphics[width=.42\textwidth]{orig_XI2_s0174_gauss_medaille.png}
\end{center}

\bigskip
\begin{center}{\LARGE GAUSS MEDAL.}\end{center}

The Göttingen Society of Sciences still possesses 12 pieces (diam. 7 cm) of the bronze medal that it had struck in 1877 on the occasion of the 100th anniversary of \textsc{Gauss}'s birthday. It would not like to see these very last specimens disappear in the trade, but would rather know them to be in the hands of those who have an inner and scientific relation to our great mathematician. It therefore announces the opportunity here in this place and asks those who wish to receive a specimen upon remittance of 25 Rentenmark to apply as soon as possible to the undersigned.

\medskip
\textls[120]{Göttingen}, September 1924.

\medskip
\begin{flushright}The presiding secretary:\hspace*{2em}\\
H. \textls[120]{Thiersch}.\hspace*{5em}\end{flushright}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{175}\NoSourceHead
\begin{center}
{\Large\bfseries C. F. GAUSS WORKS}\\[.6ex]
PUBLISHED BY THE ROYAL SOCIETY OF SCIENCES\\
AT GÖTTINGEN.\\[.6ex]
{\small ON COMMISSION WITH JULIUS SPRINGER IN BERLIN.}\\[.4ex]
\rule[.5ex]{6em}{.4pt}\\[1ex]
{\large A.\enspace EDITION ON PRINTING PAPER.}
\end{center}
{\small\noindent\begin{tabular}{@{}l@{\ }r@{\quad}p{0.78\textwidth}@{}}
Volume & I & DISQUISITIONES ARITHMETICAE\quad Second impression.\enspace 1870.\\
 & II & HIGHER ARITHMETIC.\enspace Second impression.\enspace 1876.\\
 & & SUPPLEMENT to the first impression of the second volume.\enspace 1876.\\
 & III. & ANALYSIS.\enspace Second impression\enspace 1876.\\
 & IV & PROBABILITY CALCULUS AND GEOMETRY.\enspace Second impression.\enspace 1880.\\
 & V & MATHEMATICAL PHYSICS\quad Second impression.\enspace 1877.\\
 & VI & ASTRONOMICAL TREATISES AND ESSAYS.\enspace 1874.\\
 & VII & THEORIA MOTUS AND THEORETICAL-ASTRONOMICAL POSTHUMOUS PAPERS.\enspace (Parabolic motion, \SourceUncertain{perturbations}{perturbations} of Ceres and of Pallas, theory of the moon.)\enspace 1906.\\
 & VIII & ARITHMETIC, ANALYSIS, PROBABILITY CALCULUS, GEOMETRY. (Supplements to Volume I---IV.)\enspace 1900.\\
 & IX. & \SourceUncertain{GEODESY}{GEODESY}\enspace (Continuation of Volume IV.)\enspace 1903.\\
 & X & Part 1\quad POSTHUMOUS PAPERS AND CORRESPONDENCE ON PURE MATHEMATICS. Supplements to Vol. I---IV and VIII.\enspace DIARY.\enspace 1917.\\
 & X & Part 2\enspace ESSAYS \SourceUncertain{ON}{ON} GAUSS'S SCIENTIFIC ACTIVITY IN THE FIELDS OF PURE MATHEMATICS.\enspace 1st and 5th essay.\enspace 1922.\\
 & X. & Part 2, 4th essay.\enspace 1923.\\
 & XI & Part 1.\enspace POSTHUMOUS PAPERS AND CORRESPONDENCE ON PHYSICS, ASTRONOMY AND CHRONOLOGY (Supplements to Vol. V---VII).\enspace VARIA\quad In press.\\
 & XI. & Part 2\enspace ESSAYS \SourceUncertain{ON}{ON} GAUSS'S SCIENTIFIC ACTIVITY IN THE FIELDS OF APPLIED MATHEMATICS (Geodesy, Physics, \SourceUncertain{Astronomy).}{Astronomy .}\enspace 1st essay\enspace 1924.\enspace 2nd essay and following in preparation.\\
 & & {\leftskip=1.5em\relax\noindent Volumes X\,2 and XI\,2 consist of individual treatises (essays), which are paginated separately and are also issued separately in the order of their completion.\enspace With the last treatise of each volume the title page and table of contents are supplied.\par}\\
 & XII & BIOGRAPHICAL MATERIAL TOGETHER WITH A GENERAL INDEX.\enspace In preparation.\\
\end{tabular}}
\begin{center}
{\large B.\enspace EDITION ON WRITING PAPER.}\\[.6ex]
{\small Volume I---VI (to be supplied only complete).}\\[1ex]
\rule[.5ex]{6em}{.4pt}
\end{center}
Reports on the state of the publication of \textsc{Gauss}'s Works are published regularly, beginning in 1898, in the Nachrichten der Kgl. Gesellschaft der Wissenschaften zu- Göttingen (business communications).

\noindent\rule{\textwidth}{.4pt}\\[-.8ex]
\rule{\textwidth}{.4pt}
\begin{center}
{\small GÖTTINGEN, \textsc{printed at the dieterich university printing office (w. fr. kaestner).}}
\end{center}
\clearpage\endgroup

\ifOmitOtherRights\else
\fi
\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{Clemens Schaefer}\par\else\input{parts/title_II_176.tex}\fi
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{396}\NoSourceHead
\begin{center}
\vspace*{3\baselineskip}
{\fontsize{30}{36}\selectfont\bfseries CARL FRIEDRICH GAUSS}\par
\vspace{2\baselineskip}
{\fontsize{40}{48}\selectfont\bfseries WORKS}\par
\vspace{4\baselineskip}
{\Large\bfseries ELEVENTH VOLUME, SECOND PART}\par
\medskip
{\large TREATISE 3}\par
\vspace{3\baselineskip}
{\small\bfseries PUBLISHED}\par
\vspace{1.5\baselineskip}
{\scriptsize\bfseries BY THE}\par
\vspace{1.5\baselineskip}
{\LARGE\bfseries SOCIETY OF SCIENCES}\par
\vspace{1.5\baselineskip}
{\scriptsize\bfseries IN}\par
\vspace{1.5\baselineskip}
{\LARGE\bfseries\textls[400]{GÖTTINGEN}}\par
\vspace{5\baselineskip}
{\large ON COMMISSION WITH JULIUS SPRINGER IN BERLIN}\par
\medskip
{\large 1929}\par
\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{ON THE ASTRONOMICAL WORKS OF GAUSS BY MARTIN BRENDEL}{en-div-398-0}\hypertarget{en-div-398-0}{}\zlabel{en-div-398-0}\SourceLeaf{398}\NoSourceHead\HistoricalFoot{XI2 Treat.\ 3.}{1}
\begin{center}
{\LARGE\bfseries ON THE\par ASTRONOMICAL WORKS OF GAUSS\par}
\vspace{6\baselineskip}
{\small BY\par}
\vspace{6\baselineskip}
{\large MARTIN BRENDEL\par}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{400}\NoSourceHead\HistoricalFoot{}{1*}
\begingroup\makeatletter\GaussNewcommand\@makefntext[1]{\noindent\hspace*{2.4em}\@thefnmark)\ #1}\makeatother\setcounter{footnote}{0}
\vspace*{6\baselineskip}
\begin{center}{\large\textbf{First Section.}}\\[.6ex]{\large\textbf{Practical and Spherical Astronomy.}}\end{center}
\begin{center}\large\textls[200]{Introduction.}\end{center}

In the fields of practical and spherical astronomy \textsc{Gauss} did not publish works as comprehensive as in other fields. Besides the two treatises that appeared in the year 1808, »\textit{Methodus peculiaris elevationem poli determinandi}«\footnote{Werke VI, S. 37---49.}) and »\textit{Über eine Aufgabe der sphärischen Astronomie}«\footnote{Ibid., S. 129---140.}), he published a series of auxiliary tables, namely »\textit{Allgemeine Tafeln für Aberration und Nutation}« (1808)\footnote{Ibid., S. 123---128.}), \textit{Tafeln für die Mittags-Verbesserung}« (1811)\footnote{Ibid., S. 166---171.}), »\textit{Tafel für die Sonnen-Coordinaten}« (1812)\footnote{Ibid., S. 172---180.}), \textit{Refractionstafeln} (1822)\footnote{Ibid., S. 185---190.}). To these are added many smaller papers and communications, as well as observations and computations of planets, comets, occultations of stars, etc.

Completed investigations with his fundamental instruments, in particular \textsc{Reichenbach}'s Borda circle, \textsc{Repsold}'s meridian circle, \textsc{Reichenbach}'s transit instrument and \textsc{Reichenbach}'s meridian circle, such as he had originally planned them, we do not possess; we do, however, have very detailed descriptions of these instruments and reports on the methods of observation applied with them\footnote{Cf. in particular Werke VI, S. 404 (\textsc{Borda} circle), S. 410 (\textsc{Repsold} meridian circle), S. 422 f. (\textsc{Reichenbach} transit instrument), S. 429 f. (\textsc{Reichenbach} meridian circle), S. 472 (nadir observations).}). That the inves-
\clearpage\endgroup
\clearpage\SourceLeaf{401}\HistoricalHead{4}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL \SourceUncertain{ABBEITEN}{WORKS} OF GAUSS.}
\noindent tigations did not reach completion is explained by the many-sided and frequently fragmented activity after he took over the direction of the Göttingen observatory, about which \textsc{Gauss} himself so often complained and which prevented so many of his scientific plans from being carried out.

One will not, in accordance with the well-known principle that he himself laid down, »Few, but ripe«, assess the value of \textsc{Gauss}'s works, especially in these fields, by the absolute number of published observations. As everywhere, so here too we see the creator of new methods, as well as the deeply penetrating critic who strives to give everything the greatest possible precision and perfection.

The number of observations actually made by \textsc{Gauss} is by no means small; but they served first and foremost the aforementioned purposes of creating new methods and attaining the greatest precision, and by far the greatest part of them was never published. Here he met with \textsc{Bessel}. At that time, when the need for fundamental observations for a more accurate determination of the constants of precession, nutation, aberration and other quantities was strongly felt, great hopes were placed in the simultaneous works of \textsc{Gauss} and \textsc{Bessel}. The latter, in his reduction of \textsc{Bradley}'s observations, had first shown how the art of astronomical observation could be refined and perfected, and in the coming together of the two scholars in particular one saw a new era for observational astronomy approaching. Nevertheless it was left almost to \textsc{Bessel} alone to create the foundations for an art of observation standing on a higher level. \textsc{Gauss}'s participation in it was broken off almost abruptly, shortly after its beginning, by his taking on other great works, and his not inconsiderable contributions made up to that point were not carried further and still less published. A part of these observations made by \textsc{Gauss} is printed from the posthumous papers in volume XI, 1 of the Werke. On the other hand, the center of gravity of \textsc{Gauss}'s practical and observational activity lies not in the astronomical field but in related fields; one need only think of his dioptric investigations, of the invention of the heliotrope, of his extensive geodetic measurements and of his magnetic investigations and observations. It should not be surprising that practical occupations of this kind, through
\clearpage\SourceLeaf{402}\HistoricalHead{5}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. INTRODUCTION.}
\noindent which new paths were opened to science, exerted more attraction on him than the collecting of long series of observations; moreover, given his enormous fertility in new ideas, no opportunity remained for this collecting. That \textsc{Gauss} in himself did not shrink from long, laborious practical work is already proved by the fact that he devoted an almost too large part of his time to the adjustments for the Hanoverian land survey, to the testing of the Hanoverian standard measures and weights, and to other similar tasks.

One will ask the reason why \textsc{Gauss}, whose chief inclination was after all directed in the first place to the deepest problems of pure mathematics, ultimately became an astronomer in his public position. In view of the external circumstances the answer will not be particularly difficult. He was without means and had to think of the future. To the pure mathematician only the profession of a teacher, either at a school or at the university, was open, and it is very well known that \textsc{Gauss}, from his youth into his old age, felt an aversion to teaching which he could not overcome and which he never took the trouble to conceal. When he entered the University of Göttingen in the autumn of 1795, he is said to have still been undecided whether he should study philology or mathematics. Even if as a pupil he already showed a high talent in the study of the ancient languages and all his life gladly occupied himself with the living languages, one may nevertheless well assume that the idea of studying philology had been conceived by him only with regard to his later livelihood. He certainly thought of securing for himself an adequate position in life in which he could also carry out his mathematical investigations in accordance with his inclinations. Now mathematics in itself led him to the applied fields, in particular to astronomy, and the prospect of advancement as an astronomer, without having to teach at the same time, may not have been unfavorable at that time.

In the correspondence with v. \textsc{Zach}\textsuperscript{1})\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{\textsc{Franz Xaver Freiherr} v. \textsc{Zach}, the well-known and influential director of the Seeberg observatory, editor of the Allgemeine Geographische Ephemeriden, of the Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde and of the Correspondance astronomique. --- Of the correspondence only the letters from \textsc{Zach} to \textsc{Gauss} are preserved in the \textsc{Gauss} Archive.}\endgroup{} from \textsc{Gauss}'s Braunschweig period\textsuperscript{2})\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{See further below, in particular S. 15.}\endgroup{} 1799
\clearpage\SourceLeaf{403}\HistoricalHead{6}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent to 1804 and in contemporaneous letters to \textsc{Olbers}, the deliberations and thoughts about taking up the astronomical career are clearly reflected, until the decision was made by \textsc{Gauss}'s appointment to Göttingen in 1807. That he thus took over the direction of an observatory at which he was nevertheless not entirely free from having to teach was brought about by the circumstances.

It was, to be sure, especially in \textsc{Gauss}'s later years, not the teaching duties alone that robbed him of the leisure for scientific work, although he constantly complained about these duties. Rather, his time was taken up precisely by the other occupations mentioned above, which, admittedly, on account of their scientific character were more attractive to him than the holding of elementary lectures. Through the correspondences with \textsc{Olbers}, \textsc{Bessel} and \textsc{Schumacher} run frequent complaints about the nature of his occupation and about the burden of the business imposed on him.

The offers that came to him several times, in particular from Petersburg 1802---1804, from Hamburg 1821 and from Berlin 1822---1825, he probably always regarded from the point of view of obtaining the greatest possible freedom for scientific work. Even at a later time\footnote{Letter to \textsc{Olbers} of 14 May 1839.} the 62-year-old complains about the restriction of his time, which hardly allows him to think of scientific work at all. There are also indications\footnote{Letter to \textsc{Olbers} of 16 January 1838.} that he, though probably prompted chiefly by the dismissal of the seven Göttingen professors and the impending departure of \textsc{Wilhelm Weber}, entertained the idea »of seeking an \textls[120]{independent} position for the last part of his life and for that purpose of taking up his residence in a country where one can maintain such a position with moderate financial means.« Newspaper notices had reported that \textsc{Gauss} intended to move to Paris; however, the rumor had arisen only from the fact that he was planning a temporary stay there\footnote{Cf. the letter from \textsc{Olbers} to \textsc{Gauss} of 8 January 1838 and the one mentioned before, as well as the one to \textsc{Olbers} of 4 March 1838.}.

Within the framework of this essay several periods of \textsc{Gauss}'s
\clearpage\SourceLeaf{404}\HistoricalHead{7}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad 1. PERIOD, BRAUNSCHWEIG.}
\noindent practical-astronomical activity emerge, which, admittedly, cannot always be sharply separated from one another.

1. Braunschweig period up to the move to Göttingen (1807); individual observations of planets, comets, etc.

2. Göttingen period up to the arrival of \textsc{Reichenbach}'s \textsc{Borda} circle (1813); observations with the mural quadrant and ring micrometer observations at the old observatory.

3. Observations with the \textsc{Borda} circle until the completion of the new observatory (1813---1816); investigations on the polar altitude and on the obliquity of the ecliptic; first observations with the heliometer.

4. Observations at the new observatory, in particular continuation of the observations with the \textsc{Borda} circle until the arrival of the \textsc{Repsold} meridian circle (1817---1818).

5. Observations with the \textsc{Repsold} circle until the arrival of the \textsc{Reichenbach} transit instrument and the \textsc{Reichenbach} meridian circle (1818).

6. Investigations with the \textsc{Reichenbach} instruments; observations of fundamental stars and others (1818---1820).

7. Period of lesser astronomical activity; Hanoverian land survey, investigations in terrestrial magnetism and other physical investigations (from 1820).

\bigskip
\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-404b}{}\HistoricalHead{7}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad 1. PERIOD, BRAUNSCHWEIG.}
\begin{center}1.\ \textls[200]{The Braunschweig Period} (\textls[200]{until 1807}).\end{center}

During his years as a student in Göttingen (1795---1798) \textsc{Gauss} began to occupy himself with the study of astronomy, for which he appears to have attended lectures by \textsc{Seyffer}; the mathematical lectures of \textsc{Kästner} attracted him little, and even if \textsc{Seyffer} could offer him no substitute for these, he nevertheless entered into a closer personal relationship with him\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{In the correspondence between \textsc{Gauss} and \textsc{Wolfgang Bolyai} from the time (1798---1799) when \textsc{Gauss} was already back in Braunschweig but \textsc{Bolyai} was still in Göttingen, the name of \textsc{Seyffer} recurs frequently, partly because \textsc{Bolyai} reports to \textsc{Gauss} about him, partly because \textsc{Gauss} has greetings conveyed to \textsc{Seyffer}. Thus, e.g., a letter from \textsc{Gauss} to \textsc{Bolyai} of 22 April 1799 (\textit{Briefwechsel Gauss-Bolyai}, Leipzig 1899, S. 22) says: »You will have the kindness to deliver the enclosed letter (it is of purely astronomical content) to Mr. \textsc{Seyffer} and to commend me to him«.}\endgroup. In the letter to \textsc{Olbers} of 18 November 1802 he writes:
\clearpage\SourceLeaf{405}\HistoricalHead{8}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent »Of oral instruction in observing I have so far had \textls[120]{none at all}, although Mr. \textsc{Seyffer} once called me his pupil; all my exercises so far are limited to a few observations at the mural quadrant and with the reflecting sextant. My sight is fairly sharp, but \textls[120]{very} short-sighted.« That \textsc{Gauss} took part in astronomical observations in Göttingen is also evident from a letter to \textsc{Zimmermann} of 24 December 1797, which is kept together with other letters in the Braunschweig Main State Archive, in which he says that owing to an illness he had had to miss the observation of the last lunar eclipse. From the records of the Göttingen University Library it has been possible to determine, at least in part, which books he borrowed from the library during his years as a student. Among them are, besides various academic writings:

\begin{list}{}{\setlength{\leftmargin}{4em}\setlength{\topsep}{2pt}}\item[]
\textsc{Lalande}, \textit{Astronomie} (in November 1795);\\
\textsc{Séjour}, \textit{Traité analytique des mouvements célestes};\\
\textit{Sammlung astronomischer Tafeln der Berliner Akademie};\\
\textsc{Hell}, \textit{Ephemeriden für 1796};\\
\textsc{Cousin}, \textit{Introduction à l'Astronomie physique};\\
\textit{Berliner Astronomisches Jahrbuch für 1788---89}, \textit{1791---94}, \textit{1799}.
\end{list}

In the years 1798---1801 the Royal Prussian Colonel and Quartermaster General with the Army of Neutrality, \textsc{von Lecoq}, carried out a trigonometric survey in Westphalia, on which he reports in the Monatliche Correspondenz\textsuperscript{1})\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{M.\,C. VIII (1803), page 136\,ff. and at other places in the same work.}\endgroup{}. He says there (page 139): »In the astronomical part Dr. \textsc{Gauss} has been of great use to me. His calculations and letters have contributed much to my instruction, and I gladly express my thanks to him here\textsuperscript{2})\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Of the letters of \textsc{Gauss} to \textsc{Lecoq}, four have been found so far, namely\\
\hspace*{2em}Letter of 17 April 1799 (\textsc{Darmstädter} autograph collection of the State Library in Berlin)\\
\hspace*{2em}Letter of 24---27 April 1799 (Professor Dr. \textsc{Steinacker}, Braunschweig)\\
\hspace*{2em}Letter of 4 September 1800 (Reich Office for Land Survey)\\
\hspace*{2em}Letter of 25 September 1800 (Reich Office for Land Survey).\par\noindent Photographic reproductions of these are in the \textsc{Gauss} Archive; the first is reproduced in extract in Werke X, 1, pages 540, 541. The letters of \textsc{Lecoq} to \textsc{Gauss} are present in the \textsc{Gauss} Archive and seem to be complete.}\endgroup.« On \textsc{Zach}'s advice \textsc{Lecoq} made use chiefly of the reflecting sextant and
\clearpage\SourceLeaf{406}\HistoricalHead{9}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad 1. PERIOD, BRAUNSCHWEIG.}\HistoricalFoot{XI2 Abh.\ 3.}{2}
\noindent with it determined astronomically, besides the angles of the triangles, also the polar altitude of several places, and observed some lunar distances and occultations of stars for the determination of differences of longitude\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. v. \textsc{Zach}, \textit{Allgemeine Geographische Ephemeriden}, Volume III (1799), page 201\,f., at which place \textsc{Lecoq}, in a letter from Braunschweig, reports to \textsc{Zach} on his first observations with the sextant; these concerned the determination of the polar altitude of Minden.}\endgroup. In December 1798 he observed in Braunschweig, »more in order to have an opportunity to practice himself in these calculations than in the belief of determining Braunschweig better than it already is«, as he wrote to \textsc{Gauss} on 3 February 1799 from Minden. On this occasion he was probably introduced by \textsc{Zimmermann} to \textsc{Gauss}, by whom he let himself be helped and advised in many questions. \textsc{Gauss} also wrote to \textsc{Seyffer} in order to have the necessary data from the Nautical Almanach sent to him for the computation of \textsc{Lecoq}'s observations, and thus brought about the connection between \textsc{Lecoq} and the latter. \textsc{Seyffer} likewise took part in the computations and drew on his Göttingen observations of occultations of stars for the longitude determinations. Since \textsc{Gauss} had promised to help \textsc{Lecoq} with the further computations of the observations, he found here an opportunity to remain in touch with practical astronomy, even if only with elementary problems, without, however, being able to observe himself, since he had no instruments. In this he found occasion to derive for himself the rigorous formulas for the lunar parallax, which he mentions in the diary note No. 97 (cf. Werke XI,\,1, S. 539).

It seems to have been \textsc{Lecoq} who brought about \textsc{Gauss}' acquaintance with \textsc{Zach}. He writes to \textsc{Gauss} on 13 April 1799: »both for Your Honor's sake and for that of Mr. v. \textsc{Zach} I am glad that I have contributed something to furthering your acquaintance. If only you had a good sextant and a pendulum clock, you would be able to make observations in Braunschweig, since to my knowledge a fine telescope is available at the Carolino, with which you could observe the transit of Mercury« (cf. below\SourceUncertain{,}{} page 31).

On 29 April 1799 \textsc{Lecoq} then writes to \textsc{Gauss}: »I am glad that you have formed the intention, and already have the permission of your sovereign for it, to travel to Gotha«. At this time \textsc{Gauss} had asked \textsc{Zach}
\clearpage\SourceLeaf{407}\HistoricalHead{10}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent whether he could train himself in practical astronomy with him, and \textsc{Lecoq}, as is evident from his letters to \textsc{Gauss}, seems to have interceded on his behalf with \textsc{Zach} in this matter too. \textsc{Gauss} waited a long time for an answer from \textsc{Zach}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{As a characterization of this man the following passage from the letter of \textsc{Lecoq} to \textsc{Gauss} of 17 May 1799 may be cited: »Do not be surprised at Mr. v. \textsc{Zach}'s silence; this extremely obliging man, endowed with the delicacy of the finest feeling, is overwhelmed with business and has, as you know, an extensive correspondence. He therefore does not write often, but then all the longer letters. I certainly write to him 3 or 4 times for one answer from him, which, however, is then mostly 3 sheets long and often contains a treatise.»}\endgroup; finally on 24 September 1799 the latter replied:

»Most earnestly must I beg Your Honor's forgiveness for not having answered several of your most esteemed letters and for not having rendered my most humble thanks for the writings you so kindly communicated to me. But if you knew my situation, my dear Doctor, surely you would more than forgive me, --- you would pity me very much ---. My entirely shattered and ruined health, which I have not restored since my last severe illness, and the circumstance that I wished to write you a long and detailed answer to all your letters, were the reasons why I put this off from one day to the next. Of necessity I can now only have the honor of answering in haste the most important point of your letter. --- I am heartily sorry that I must declare to Your Honor that, for more than one reason, all of which it would take too long to set down here, I \textls[120]{cannot possibly} comply with your request to stay with me at the Seeberg observatory. In future I can and may take \textls[120]{no one} to stay with me at the observatory any more. For one thing, my constantly ailing health no longer permits me this inconvenience; for several years I have felt it only too much and too oppressively; my way of thinking does not permit me to take in boarders, I cannot possibly make an inn of my house; \textsc{Nieuwland}, \textsc{Calkoen}, \textsc{Bohnenberger}, \textsc{Camerer}, \textsc{Burckhardt}, \textsc{Horner} and many others all lived with me free of charge and shared all the comforts of my life with me without payment. My present manner of living and the arrangement of my household are now such that I can no longer take anyone in. But this is not the only and by far not
\clearpage\SourceLeaf{408}\HistoricalHead{11}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad 1.\ PERIOD, BRAUNSCHWEIG.}\HistoricalFoot{}{2*}
\noindent the principal reason for this decision. Since my excessive obligingness has been too much abused, some accidents have occurred, instruments have been damaged, and only recently considerable and irreparable damage was caused by the clumsiness of an untrained person, His Serene Highness our Duke does not like beginners to use for practice His instruments, which He acquired at great expense for His own pleasure. The astronomical establishment here is not a public one, not an institution of the state, belongs to no academy, university etc.; it is merely a private hobby of our Duke, paid for out of his privy purse; His Serene Highness has never liked, never permitted, that strangers should practice with His own instruments and thereby expose them to all the dangers of clumsiness and wear. What I have done so far was only ever done wrongfully; the Duke's kindness ignored this. But some recent incidents tried the Duke's patience and brought vexation upon me, so that it becomes utterly impossible for me to receive anyone, be he who he may, at the ducal observatory and to permit the use of the Duke's private instruments, which are only entrusted to my care. This, most highly esteemed Doctor, I therefore have the honor of making known to you. I reserve to myself to answer other points of your letters in more detail another time, in particular to communicate to you something from Dr. \textsc{Burckhardt} in Paris as an answer to your remarks concerning \textsc{Ulugh-Beigh}'s tables.«

In the same letter in which \textsc{Gauss} asks \textsc{Zach} for permission to come to Gotha, he communicated to him, as appears from the above answer preserved in the \textsc{Gauss} archive, some remarks on \textsc{Ulugh Beigh}'s solar tables, which \textsc{Burckhardt}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Joh. Karl Burckhardt}, born 1773 in Leipzig, pupil of \textsc{Zach} and recommended by him to Paris, where he became friend and assistant of \textsc{La Lande} and \textsc{La Place} and died in 1825 as director of the observatory at the Ecole militaire.}\endgroup{} had printed and discussed in the »Allgemeinen geographischen Ephemeriden« edited by \textsc{Zach} (Bd. III, 1799, page 179). This communication of \textsc{Gauss} is noteworthy because in it he applied the method of least squares\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. on this also A. \textsc{Galle}, \textit{Über die geodätischen Arbeiten von Gauss,} Abh. I of this volume, Introduction and Section I.}\endgroup{}, which he had found a considerable time before;
\clearpage\SourceLeaf{409}\HistoricalHead{12}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent compare in this connection the note printed in Werke XII, S. 64: \textit{Equation of the center according to Ulughbe in thirds of time}«.

The participation in the computations of \textsc{Lecoq}'s observations lasted until May 1799; in the following period \textsc{Gauss} seems to have had no opportunity to occupy himself with observational astronomy. He advanced his purely mathematical investigations and later, from 1801 on, was occupied with computing the orbits of the newly discovered planets. In February 1802, however, he seems once again to have asked \textsc{Zach}, with whom he had entered into a lively correspondence on the occasion of the discovery of Ceres, for advice on how he might become active in the field of practical astronomy.

\textsc{Zach} replies to this on 21 February 1802:

»I now come to the article of instruments. But what short sight you have, my dearest Doctor! That is very bad for a practical astronomer. My experience, which I have gathered with many astronomers and amateurs of this science, tells me that such short sight causes great and almost insurmountable difficulties in practical astronomy. With the condition of your eyes, as you have described it to me, you cannot read off any instrument sharply at night. What a great optical parallax you must have! Will you not strain your eyes with such an exertion, make them still more shortsighted and ruin them entirely, especially if for the present you must restrict yourself to the use of a sextant? Take an example from me, what terrible eye ailments I go through; I ascribe them all to the reflecting sextant and to the frequent observations of the sun to which one is restricted with this instrument. Just read what I said about it in the May issue 1801, S. 500. \textsc{Herschel} and \textsc{Schröter} have the eyes of a falcon. You are an excellent analyst, you have so preeminent a \textls[120]{talent for calculation} that you must make your profit with this alone. In practical astronomy you will lose precious time which you can employ a thousand times better and more usefully. How my old friend \textsc{La Lande}, who wants nothing but practical astronomy, would scold me if he knew that I am giving you such a lecture and advising you against practical astronomy! But my principle is that a man who can do something better,
\clearpage\SourceLeaf{410}\HistoricalHead{13}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad 1. PERIOD, BRAUNSCHWEIG.}
\noindent and what only few men can do, must not wish to do what so many men can do. It would be just as bad as if I now wished to give up my 30\,years of experience, practice and habits in practical astronomy and work only in the study, like a \textsc{Hennert}, at \textls[120]{school exercises}. You have, most highly esteemed Doctor, a precious talent; with it you can be of so much use that it would be irresponsible to wish to weaken or divide it. But do understand me rightly. It is not that I wish to deny you a talent for observation. How could I; I do not have the honor of knowing you personally, and I know nothing at all of your mechanical dexterity. My only concern is that practical astronomy would distract you too much and divert you from studies for which it is proven that you have a \textls[120]{decided} talent. What kind of practical astronomer you will become, you do not yet know yourself and must first find out. Meanwhile, so that you may see that my good will is not lacking, that I do not wish to be the cause of letting a talent lie dormant in you which you wish to awaken, I make you the following proposal.

I will lend you for this summer a sextant, an artificial horizon, a clock and a telescope. With these you can then determine polar altitudes and longitudes. The sextant will also serve you for corresponding altitudes of the sun, with which you can correct the clock; the telescope should be sufficient for observing occultations of stars. I will try to send you these instruments as soon as possible, so that you can still observe the occultation of Jupiter next month, on 16 March; but you shall certainly be able to undertake with them that of 13 April, as well as the occultation of the Pleiades on 5 April. I expect daily a good \textsc{Auch} clock from Weimar; only this and the artificial horizon are still missing, otherwise I would have everything together.

See now how far you get with your first exercises, whether they serve you as recreation. With them you can make several determinations of position in the territory of Braunschweig; Helmstedt, a university, would particularly deserve it. Terrestrial measurements will cause you still more difficulties because of your short sight; meanwhile, keep to the astronomical ones. If you find that you get on well with them, and that
\clearpage\SourceLeaf{411}\HistoricalHead{14}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORK OF GAUSS.}
\noindent observing gives you a pleasant diversion, then I will make you other proposals regarding the acquisition of instruments of your own. Would your Duke then not wish to do something for practical astronomy in Helmstedt? If he, or the university, only gave 500 Rtlr. for it every year, then in 6 years there would be a fine observatory in Helmstedt, or in Braunschweig. That would certainly attract many. Then too, at which German university are practical astronomy and the art of navigation taught? Not even in Holland is it done. The Dutch, the people of Hamburg, Bremen and Lübeck would all come to Helmstedt if they knew that practical teaching in the handling of the reflecting sextant, in observations with it, in the method of lunar distances and in astronomical navigation generally, instruction was to be had there. Helmstedt would thereby gain a great reputation and an undivided, brilliant advantage over all other German universities. Did not the late Prof. \textsc{Nieuwland}, who was teacher of navigation in Amsterdam and had already written on the sextant, come to Gotha chiefly for this reason, to learn the use of this instrument properly; he could not handle it at all. So it was with his successor \textsc{van Beek Calkoen}. I can speak best from experience about how great the influx to Helmstedt would be if such an establishment existed there. For no one, unfortunately, experiences more importunately than I how greatly and how many people wish this instruction from me; but for more than one reason I am now compelled to refuse it everywhere. Only recently I have had to refuse similar requests from the Elector of Bavaria and the Prince of Würzburg. My business, my situation no longer permits this at all. I can only send such enthusiasts \textls[120]{away}; how excellent would it be if in future I could send them \textls[120]{to} Helmstedt.

If you find that practical astronomy takes too much of your time, becomes harmful to your eyes, gives you only thankless labor and little pleasure: well then, send my instruments back to me, and thus you will have incurred no unnecessary expenses.«

With regard to these remarks of \textsc{Zach}'s, \textsc{Gauss} wrote, after he had received the call to Petersburg\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup) and when \textsc{Olbers} was trying to propose him for the Göttingen professorship, on 3 December 1802 to \textsc{Olbers}:\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Compare below, page 20.}\endgroup
\clearpage\SourceLeaf{412}\HistoricalHead{15}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad 1ST PERIOD, BRAUNSCHWEIG.}
»If it should turn out in future that no other unforeseen obstacles\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Namely to the appointment to Göttingen. --- \textsc{Brdl.}}\endgroup{} exist, then the circumstance that the observatory is not yet completed would be just what I should wish, since in the interval I could then first properly prepare myself to be a practical astronomer. Very disquieting to me in this respect is the uncertainty in which I find myself as to what v.~\textsc{Zach} thinks about it, and whether it would be quite after his heart to know the post filled by me, since his assistance would be so very indispensable to me in it. He has long been informed of my great inclination toward practical occupations. Immediately after the improvement of my outward circumstances by our Duke I asked Mr. v.~\textsc{Zach} to help me obtain a sextant of the best quality; I said I found exceedingly great pleasure in observing and had long cherished the wish to possess a sextant, and hoped also to be able to provide myself with several instruments in the course of time; at the same time I informed him that my sight was good, although very myopic. In his answer to this letter he did advise me against practice, partly because he thought that I could occupy myself with more benefit with theoretical investigations, partly because the solar observations in particular might be harmful to my eyes and perhaps make them still more short-sighted, but at the same time he offered most obligingly to lend me a sextant, pendulum clock and artificial horizon, so that I could first try myself without the risk of an unnecessary expense. Now as regards those two reasons, with respect to the first I believed that observing would serve me as a very pleasant change and would not exactly hinder me in theoretical work, because I am far too fond of it; that it is often of great importance even for the theoretician if he is also versed in practice; and finally, when it is a question of being a practitioner ex officio and not merely as a dilettante (which, to be sure, I was not yet thinking of at that time), it seems to me a very relevant consideration that in all of Europe there are perhaps scarcely half a dozen salaried \textls[120]{pure} mathematicians. With respect to the second point I have not found so far that my solar observations, which have often been very diligent, have had any harmful effect on my eyes, and an astronomer at a well-appointed observatory surely needs to ob-
\clearpage\SourceLeaf{413}\HistoricalHead{16}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORK OF GAUSS.}
\noindent serve the sun much less than a mere sextant observer. Nor do I find that short-sightedness makes observing particularly difficult, except perhaps when something telescopic is to be sought in the sky with a telescope held freehand, and even against that there would probably be various aids. In the ordinary observations with the sextant I have now practiced a good deal, and so I hope that through personal inspection I shall also find my way well into the handling of other instruments.

I have likewise informed v. \textsc{Zach} of the call to Petersburg, told him the reasons why I had scruples about accepting it on the conditions offered, asked him for his advice in case they should be inclined to make the conditions more advantageous, and at the same time expressed the hope that, should the necessity arise, he would not refuse to take me on as a pupil for a time. To this letter, which was sent off on 26 October, I have had no answer up to today. \textsc{Zach}'s last letter is of 25 October. Also of the M. C., which he otherwise always had the kindness to send me himself, I received the last issue through another hand. Whether v. \textsc{Zach} is away traveling or ill, or whether he perhaps wishes himself to make me some proposition about which he first wants to gather information himself, on that I await information with impatience by every post.«

It may seem striking that v. \textsc{Zach} so urgently advises \textsc{Gauss} against observational astronomy and describes to him, on account of his short-sightedness, difficulties that must be called unfounded. Possibly the following circumstances contributed to this. In Göttingen the construction of the new observatory was being planned, and \textsc{Zach} had been commissioned with drawing up the plans. It seemed to be his wish that the direction of this observatory be entrusted to his pupil \textsc{Burckhardt}, and therefore he perhaps already feared that this hope would be dashed by the appointment of \textsc{Gauss}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. also \textsc{Gauss} to \textsc{Olbers} of 18 November 1802.}\endgroup. One can perhaps also read this conjecture out of the following letter.

In the reply to the communication of the first elements of Ceres computed by \textsc{Gauss}, \textsc{Zach} had expressed himself as follows in the letter to \textsc{Gauss} of 10 November 1801:
\clearpage\SourceLeaf{414}\HistoricalHead{17}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 1ST PERIOD, BRAUNSCHWEIG.}\HistoricalFoot{XI2 Abh.\ 3.}{3}
»Meanwhile Your Honor will see of your own accord that in the determining elements of your ellipse there is still very much that is hypothetical, and that, e.g., the aphelion and the eccentricity may still be very far from the truth. Dr. \textsc{Burckhardt} could have fitted his ellipse to the observations just as exactly if he had wanted to; he did not consider it worth the trouble, and it should not be difficult to find an equally well-agreeing ellipse for the case where one wished to put the perihelion on 11 Febr. Caution is therefore always to be recommended, and in order not to mislead anyone, one must not deny the possibility that more than one ellipse can be passed through \textsc{Piazzi}'s points. E.g., Your Honor finds a great proof, or at least great weight and confidence in your elements, in the fact that you do not admit the enormous observational error of \(20''\) conjectured by Dr. \textsc{Olbers}; but Dr. \textsc{Piazzi} himself admits an error of \(15''\) in his observation of 11 February (November issue, p. 572\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{M. C. IV (1801). --- \textsc{Brdl.}}\endgroup). But since you yourself took these erroneous observations as the basis of your computations, it was natural that you found this error \(0''\); your reasoning in this case was a Petitio Principii. This trifle does not change your ellipse much and is hardly worth talking about; your work always remains fine and meritorious, first because your elements represent \textsc{Piazzi}'s observations so beautifully, second because it shows a \textls[120]{possible} orbit in which the new guest can travel just as well as in \textsc{Burckhardt}'s or another orbit, and consequently can serve the observer as a guide, all the more so since all our preceding reasonings had to a certain extent (wrongly, to be sure) made us feel secure, and perhaps without your computation it would not have occurred to any astronomer to extend the region of the sky further to the east in his search.«

Yet one would go too far if one wished to conclude from this that \textsc{Zach} was, say, not well disposed toward \textsc{Gauss}. When \textsc{Olbers}, soon afterwards, on the basis of \textsc{Gauss}'s precomputation, had at once found Ceres again, he wrote to \textsc{Zach}\,:

"You will have noticed with pleasure how exactly Dr. \textsc{Gauss}'s ellipse agrees with the observations of Ceres. Do report this to this
\clearpage\SourceLeaf{415}\HistoricalHead{18}{L}{MARTIN \SourceUncertain{BRENDEL}{BRBNDEL}, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent worthy scholar together with the assurance of my very particular esteem. Without his laborious investigations of the elliptic elements of this planet we would perhaps not have found it again at all. I at least would not have searched for it so far to the east." \textsc{Zach}'s mood seems after this to have turned more in \textsc{Gauss}'s favor; he printed this passage of the letter in the Monatliche Correspondenz, Bd. V, S. 181 and added: "We shall therefore leave the complete correction of this ellipse to the skillful Dr. \textsc{Gauss} alone; for it would be very ill-mannered to wish to set in order with little effort what this meritorious scholar has drafted with so much effort. To him are due honor and thanks for having guided us so well up to now; we shall therefore also remain indebted to him for this further thanks, that he is to lead us to the final goal, which, as we hope, will perhaps already happen in the next issue of the M. C." After this success of \textsc{Gauss}, which, as is well known, caused a sensation everywhere, the Duke increased the support granted to him, about which \textsc{Gauss} writes to \textsc{Olbers} on 23 February 1802:

"I hope in future soon to be able to devote myself with more energy to my favorite sciences. Until now I was in a very needy situation, almost entirely deprived of all literary resources. Our noble Prince, to whom in any case I owe everything that I am, has, after he had seen the latest news about our Ceres in the February issue of the M. C., of his own accord assured me of a considerable improvement of my situation, without restricting my leisure by specific duties. I feel keenly how much of this happy turn I have to put to the account of your generous remarks, and this effect will surely give you joy, given your friendly sentiments toward me."

At the same time \textsc{Zach} wrote to \textsc{Gauss} in the letter of 21 February 1802, already partly printed above:

"How much it has pleased me that your noble Duke has now placed you so that you can now devote yourself, free from cares, entirely to the most sublime science, I need not first tell you in many words. The Duke has rendered a true benefaction not only to you but also to the sciences. The mathematical sciences are on the whole little encouraged in Germany now. But one also sees the fruits of this.
\clearpage\SourceLeaf{416}\HistoricalHead{19}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad 1ST PERIOD, BRAUNSCHWEIG.}\HistoricalFoot{}{3*}
\noindent The famous University of Göttingen has had no mathematician since \textsc{Kästner}'s death. Let \textsc{Klügel} in Halle and \textsc{Hindenburg} in Leipzig pass away, and our German mathematicians are at home nowhere else than in the Braunschweig territories. \textsc{Stahl}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Konrad Dietrich Martin Stahl} (1771---1833) was later professor in Würzburg, Landshut and München. --- \textsc{Brdl.}}\endgroup{} in Jena shows himself to be good, but he is about to die of hunger; I have not yet been able, \textls[120]{with all my efforts}, to obtain for him what your excellent Duke has done for you \textls[120]{of his own accord}. Our worthy \textsc{Burckhardt} had to expatriate himself to make his fortune; in Leipzig he would have rotted away in a garret. \textsc{Töpfer}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Heinrich August Töpfer} (1758---1833) was professor at the Landesschule in Grimma. --- \textsc{Brdl.}}\endgroup{} is going sour in Grimma; this excellent mind has to catechize such boys. In present-day France the mathematicians are senators and councilors of state. In England they hold the highest financial posts. Only in Germany do they starve. This really deserved to be said publicly for once, that the Duke of Braunschweig takes the mathematical sciences so much under his protection and patronage. He has given us \textsc{Klügel}, he keeps \textsc{Pfaff} for us, and now he gives us \textsc{Gauss}. If only the gentleman knew how deeply I thank him for it in my heart. That he deems this science worthy of his special favor comes from his being a great general and seeing of what use these sciences are in war, for the engineer, the artilleryman, the sapper and the general staff. The great \textsc{Friedrich} understood nothing of mathematics and yet he took care, anxiously so to speak, to have capable mathematicians at his Academy. But he also had the best minds of this kind that existed in all Europe. He had an \textsc{Euler}, a \textsc{La Grange}, a \textsc{Lambert}. One finds in the great King's writings that he sometimes mocked mathematics! But no, it was not mathematics that he mocked, but the mathematicians; but that was not it either, it was not mathematicians but \textsc{Euler} that he mocked, because at bottom he was piqued and it vexed him that the latter left him and went to Russia. Hence the eternal sarcasms that \textsc{Euler} had gone off to observe the Great Bear of the North. How well, by contrast, the King treated \textsc{Maupertuis} and \textsc{La Grange}. Just read his letters to \textsc{d'Alembert}, how eagerly he negotiates for \textsc{La Grange},
\clearpage\SourceLeaf{417}\HistoricalHead{20}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent how much he cared to bind this great geometer to his Academy. After the death of this great King, His Excellency the Corporal Prof. \textsc{Hertzberg}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Ewald Friedrich Graf v. Hertzberg} (1725---1795), statesman and historian, became minister in 1763 and after the death of \textsc{Friedrich} the Great (1786) "curator" of the Berlin Academy; on his reorganization of the Academy see A. \textsc{Harnack}, \textit{Geschichte der Königlich Preussischen Akademie der Wissenschaften}, edition in one volume, Berlin 1901, S. 361---381. --- \textsc{Brdl.}}\endgroup, who wanted to run the Academy like a regiment, drove this great man away to France, where \textsc{Bonaparte}, who also greatly protects the mathematical and especially the astronomical sciences, has made him a senator. \textsc{La Grange} and \textsc{La Place} are now great lords, keep carriages in Paris and have revenues of nearly 8000 Rtlr. The German mathematicians would count themselves happy if they had only a tenth of that. But enough of this jeremiad! Nevertheless: Long live the Duke of Braunschweig!"

\textsc{Zach}, as he had promised, sent \textsc{Gauss} in March 1802 a 10-inch \textsc{Throughton} sextant, an artificial stone horizon with spirit level and an \textsc{Auch} 10-thaler clock, and promised him a better pendulum clock as soon as he should have received it from \textsc{Auch}. With these simple means \textsc{Gauss} practiced observing and carried out with the sextant a series of determinations of position in the surroundings of Braunschweig, and also made regular time determinations.

In September 1802 \textsc{Gauss} received the already mentioned call to Petersburg as astronomer of the Academy of Sciences and director of the observatory. State Councilor v. \textsc{Fuss} had consulted several German scholars, among them \textsc{Zach}, about filling the post; here too Zach had not proposed \textsc{Gauss} straight away, but \textsc{Fuss} seems to have had his attention drawn to him by \textsc{Pfaff}, as one can conclude from the letters of \textsc{Fuss} to \textsc{Gauss}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{These letters are in the \textsc{Gauss} archive.}\endgroup. In April or May \textsc{Fuss} had thereupon asked \textsc{Pfaff} to find out \textsc{Gauss}'s views on a possible appointment to Petersburg. But he received no answer to this, so that on 5 September 1802 he writes directly to \textsc{Gauss} and asks him whether he would be prepared to accept a call. \textsc{Gauss} informed \textsc{Olbers} of this confidentially in the letter of 12 October 1802 and asks for his advice; he thinks that for his part he has little prospect of obtaining in Germany a congenial
\clearpage\SourceLeaf{418}\HistoricalHead{21}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad 1ST PERIOD, BRAUNSCHWEIG.}
\noindent position, since he has not the slightest inclination toward a teaching post; on the other hand, however, he indicates that he would leave Germany very reluctantly, especially since the conditions offered to him from Petersburg were not very favorable. \textsc{Olbers} at once resolves to do his utmost to keep \textsc{Gauss} in Germany, and asks \textsc{Gauss} for permission to write confidentially to \textsc{Zach} and to Göttingen. \textsc{Olbers} thought that the direction of the new observatory in Göttingen might perhaps be entrusted to \textsc{Gauss}, while the professor of astronomy \textsc{Seyffer} would keep the professorship. In this sense he wrote to the Göttingen professor of history \textsc{Heeren}, and probably also to the permanent secretary of the Society of Sciences, the professor of classical philology \textsc{Heyne}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{\textsc{Olbers} to \textsc{Gauss}, 25 December 1802.}\endgroup. In Göttingen \textsc{Olbers}'s suggestion was received very kindly, so that he seemed to expect that an offer from the government in Hannover would soon be made to \textsc{Gauss}. \textsc{Gauss} had meanwhile declined the Petersburg call, but expected it to be renewed under improved conditions. In this he was not mistaken either, for in December 1802 v. \textsc{Zimmermann} received a letter from \textsc{Fuss}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{\textsc{Gauss} to \textsc{Olbers}, 21 December 1802.}\endgroup, in which the latter writes that further attempts would be made to win \textsc{Gauss} for Petersburg. \textsc{Schubert}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\GaussNewcommand{\thefootnote}{3)}\footnotetext{The letters of \textsc{Schubert} to \textsc{Gauss} are in the \textsc{Gauss} archive.}\endgroup{} also wrote to \textsc{Gauss} in a similar sense. The circumstances in Göttingen were now such that for the moment nothing positive could be achieved for \textsc{Gauss}, although the idea of calling him there later was evidently being pursued. This put \textsc{Gauss} in an unpleasant state of wavering, and he seems to have been close to accepting the Petersburg call, especially with the thought that he could, after all, return from there to Göttingen as well. But yet another obstacle stood in the way of accepting the Petersburg call: the thought of leaving his Duke, who had done so much for him and to whom he did not wish to show himself ungrateful. As was to be expected, the Duke too did not want to let him go, but in January 1803 once more substantially improved his situation, so that \textsc{Gauss} now definitively declined the Petersburg call. In response to a suggestion by \textsc{Gauss} that in Braunschweig some astronomical instruments
\clearpage\SourceLeaf{419}\HistoricalHead{22}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent be procured, the Duke also promises him the construction of a small observatory. \textsc{Gauss} writes about this to \textsc{Olbers} on 1 March 1803:

"That I am now staying here, that I shall live here in complete independence at my ease (our Prince has raised my pension to 600 Rthl. and has also promised me free lodging), this news I could indeed have written to you a couple of weeks ago; but I wished to be able to write you still more, and this I can do now. Our noble Prince has, namely, shown himself inclined to do something here for practical astronomy. I had represented to him that a stock of suitable instruments, an astronomical salon or a kind of small observatory, would be an ornament to the city, a means of spreading the taste for astronomy more widely, a means of being useful to the science itself, and this idea met with his approval. Our friend \textsc{Zach} has already shown by a small estimate how a suitable collection could be made at moderate cost, and has himself offered to come here in person in the summer, to look for a suitable site and to help us with his advice; and just yesterday the Duke, in a note to v. \textsc{Zimmermann}, made known his wish that this offer should be put into effect. If, then, heaven is favorable to my prospects and no other obstacles arise, \textsc{Zach} will come to us after St. John's Day, when our Duke's spring journeys are over; I shall go to Gotha for a time to practice myself in practical astronomy, and in a short time we shall have a small observatory here, whereby all my wishes will be fulfilled."

At the same time \textsc{Gauss} wrote to \textsc{Zach}; this letter, however, is no longer extant. In his answer of 27 January 1803 \textsc{Zach} says: "I cannot sufficiently express to Your Honor how much the content of your last letter has delighted me. Now you are secure, and my wishes too are fulfilled. Now there can be no more talk either of St. Petersburg or of Dorpat. In neither place would you have been independent and free, any more than in Helmstedt; everywhere you would only have had to \textls[120]{struggle}, but not to \textls[120]{work}. \textls[120]{I am an old sparrow}; I know how such things stand. What, after all, came of the observatories of Leipzig and Halle in the end? There too there were too many cooks! And precisely
\clearpage\SourceLeaf{420}\HistoricalHead{23}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\ \ 1ST PERIOD, BRAUNSCHWEIG.}
\noindent for this reason I showed myself so lukewarm about Helmstedt, because there too people wanted to meddle who have no business there. Where has anything been done for astronomy? Where \textls[120]{one} man could work alone. In Seeberg, in Palermo, in Neapel, in Lilienthal, in Slough; now you, my most venerable friend, have been brought to the point where I wished you to be; now look up S. 83 of my January issue\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{M.~C. VII (18), where the founding of observatories by patrons of astronomy is discussed. --- \textsc{Brdl}.}\endgroup; when I wrote this down, I had you and your noble great Prince in mind. At that time I did not yet hope that my allusion would be fulfilled so soon; let us therefore summon all our strength to confirm this truth in Braunschweig as well. Show the world that your Duke and you have understood the true secret of how one can actively promote the sciences. Into what a fortunate position has your magnanimous Duke not placed you? Surely he will reap the greatest honor and the greatest glory from it. You will certainly take care that his great name is also written in the heavens. Now, my dearest friend, you can work unhindered, and therefore purposefully and calmly, for the good of science. The Duke is building you a small observatory in Braunschweig according to the needs that the most recent state of this science demands; wholly devoted to it, you will work at will on whatever your genius drives you to. With my advice and with my accumulated experience in practical astronomy I will faithfully assist, as far as my abilities reach. In the name of His Serene Highness the Duke you request of me a plan and cost estimate for a small observatory. Here it is. Lay me together with them most humbly at his feet.

Your Honor is quite right in saying that you do not need a large and stately observatory in order to contribute much to the advancement of science. In this I am entirely in agreement with you; I therefore also believe that it will not be necessary to erect a separate building for it. Surely some building \textls[120]{can} be found in Braunschweig, perhaps the palace, an old tower, which could be fitted up very suitably and at little cost as a neat little observatory, just as I have built one in the palace at Gotha and another in the garden of Her Serene Highness the
\clearpage\SourceLeaf{421}\HistoricalHead{24}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent Duchess here. Should His Serene Highness the Duke come to a decision, I would count it the greatest favor to pay my most humble court to this lord in person in Braunschweig, to choose the site and to estimate the cost of the building. This could take place next spring, when I would at the same time come to fetch you and take you with me to Gotha.

\hspace*{2.5em}As regards the instruments, I would make the following proposals.
\begin{list}{}{\setlength{\leftmargin}{5.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.6em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] A four-foot transit instrument, made by our \textsc{Schröder} here in Gotha after the model of the large \textsc{Ramsden} one at the Seeberg observatory, such as this artist has likewise made under my supervision for the Councilor of the Higher Court of Appeal v.~\textsc{Ende} .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\hfill 500 Rtlr.\ (800)
\item[2)] A full circle of 3 feet, like the \textsc{Piazzi} one in Palermo, made by v.~\textsc{Baumann} in Stuttgart, would come to about\newline\hspace*{\fill}1000 Rtlr.\ (1500)
\item[3)] A \textsc{Borda} repeating circle for geodetic surveys\newline\hspace*{\fill}300 Rtlr.\ (600)
\item[4)] An astronomical pendulum clock, made after the \textsc{Arnold} pattern, with zinc and iron pendulum, by \textsc{Auch} .\ .\ .\ .\ .\ .\hfill 400 Rtlr.\ (700)
\item[5)] An achromat of 3 feet, parallactically mounted, with micrometer, by v.~\textsc{Schröder} .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\hfill 400 Rtlr.\ (600)
\item[6)] A reflector of 7 feet from \textsc{Lilienthal}, fully mounted, mahogany\newline\hspace*{\fill}300 Rtlr.\ (600)
\item[7)] Comet seeker, barometer, thermometer etc.\ .\ .\hfill 50 Rtlr.\ (150)
\end{list}

Accordingly one may for the present set the first cost estimate of the instruments at 3000 Rtlr. The red numbers\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Here placed in parentheses. --- \textsc{Brdl}.}\endgroup\ indicate what these instruments would cost in England. Apart from the fact that they would probably come to about 2000 Rtlr. more, there is no telling when they would be delivered.

With \textsc{Schröder}, with \textsc{Baumann} there is more hope, and these artists will certainly deliver within a short time instruments just as good as the English ones. \textsc{Schröder} already has a 4\,inch transit instrument in hand, which is fairly far advanced. If the Duke is willing to give the artist an advance of 200 Rtlr.,
\clearpage\SourceLeaf{422}\HistoricalHead{25}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 1ST PERIOD, BRAUNSCHWEIG.}\HistoricalFoot{XI2 Abh.\ 3.}{4}
\noindent which he requests, and for which, as for the quality of the instrument, I vouch, then the instrument is at once destined for your observatory, and you can yourself press for its completion in Gotha.«

To \textsc{Olbers}' inquiry, in March 1803, whether \textsc{Gauss} now felt himself bound to Braunschweig forever, and whether Göttingen could no longer count on him, \textsc{Gauss} replies that it is above all his Prince through whom he feels bound to Braunschweig, and who has a lofty sense for the cultivation of science. He adds, however, »but of those who have this sense there are not many; not all are warm toward the patronage of such sciences. Circumstances of this kind are better suited to an oral conversation than to the pen.« It appears that certain influences had become noticeable in Braunschweig which regarded the binding of \textsc{Gauss} to his native city, and the financial sacrifices thereby made for science, as less desirable\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{See in what follows S.~29 and 31.}\endgroup).

\textsc{Gauss}' wish to practice further in observing, and in particular to do so under \textsc{Zach}'s direction, was finally fulfilled in the summer of 1803. \textsc{Zach} received from the King of Prussia the commission for an arc measurement which was to run from the Bavarian border over the Seeberg near Gotha as far as Westfalen. At the beginning of August 1803 he went up the Brocken, from where he gave powder signals almost daily, which were observed from other points for the purpose of longitude determinations, and in the same year he began the measurement of a baseline of 10000 toises in the meridian of the observatory on the Seeberg. In a letter of 29 July 1803 he asks \textsc{Gauss} to take part in the baseline measurement. \textsc{Gauss} was, together with the Councilor of the Higher Court of Appeal Baron v. \textsc{Ende}\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{He had set up a small private observatory in Celle, on which \textsc{Zach} reports in detail in the M.~C. XXXIII, S.~29.}\endgroup), to observe the powder signals from Braunschweig, for which purpose \textsc{Zach} sent him an \textsc{Arnold} chronometer; then he was to visit him on the Brocken and go with him to Gotha. \textsc{Zach} reports on the arc measurement in the M.~C. 1804, and in particular on the determinations of longitude and latitude in the issues of July to November, on the baseline measurement in the December issue. In the September issue, page 201, it says »the privy councilor and vice-president of the government Baron v. \textsc{Ende}
\clearpage\SourceLeaf{423}\HistoricalHead{26}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent and Dr. \textsc{Gauss} »observed« in Braunschweig, Wolfenbüttel and Helmstedt«. Further details on this are found in the October issue 1804 of the M. C. (reprinted Werke XI, 1, S. 261\,f.); \textsc{Gauss} also writes to \textsc{Olbers} on 12 August 1803: »My time, especially in the last eight days, has been so fragmented that I have almost never been master of a few connected hours. The main cause of this is my present practical astronomical occupations. Von \textsc{Zach}, namely, is now on the Brocken and gives signals there almost daily for longitude determinations; he has entrusted the observations here to Mr. \textsc{von Ende} and me, and for this purpose has sent me a special \textsc{Arnold} chronometer. The very unfavorable weather and the circumstance that I cannot observe solar altitudes in my lodging make the time determination very difficult for me. From the signals observed on the 9th and 10th, which at night (from 9 to 10 o'clock, from \(10^{\mathrm{m}}\) to \(10^{\mathrm{m}}\)) can be seen extremely well with the naked eye, I can draw no conclusion for our longitude; according to a printed schedule of the signals they were to fall at \(9^{\mathrm{h}}\,0^{\mathrm{m}}\,0^{\mathrm{s}}\), \(10^{\mathrm{m}}\,0^{\mathrm{s}}\) etc. mean Brocken time, or according to v. \textsc{Zach}'s statement at \(8^{\mathrm{h}}\,59^{\mathrm{m}}\,32^{\mathrm{s}}\), \(9^{\mathrm{h}}\,9^{\mathrm{m}}\,32^{\mathrm{s}}\) etc. (by my estimate perhaps more exactly \(8^{\mathrm{h}}\,59^{\mathrm{m}}\,37^{\mathrm{s}}\)) mean Braunschweig time; but I observed them on the 9th at \(9^{\mathrm{h}}\,0^{\mathrm{m}}\,12^{\mathrm{s}}\) etc. and on the 10th at \(9^{\mathrm{h}}\,0^{\mathrm{m}}\,8^{\mathrm{s}}{,}5\) (von \textsc{Ende} \(1\tfrac{1}{2}^{\mathrm{s}}\) later still). --- On the 9th I also observed the emersion of \(\varepsilon\) Arietis\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .

This afternoon at 9 o'clock we have the first day signals, but just now it is raining in torrents, and I doubt that we shall be able to see anything of them. The night signals are given 12 times in all, the day signals 6 times, both each time 7 in number, with \(\tfrac{1}{2}\) pound of ignited powder. Probably v. \textsc{Ende}, or the two of us, will also go to Helmstedt in order to fix its longitude and latitude. Toward the time of \textsc{Zach}'s departure from the Brocken I shall travel to him and with him to Gotha in order to attend the baseline measurement.«

On the Brocken \textsc{Gauss} made \textsc{Zach}'s personal acquaintance. About his activity in Gotha, from where he returned to Braunschweig only in December 1803, hardly anything can be learned. He gives only brief hints about it in his letters to \textsc{Olbers} and \textsc{Harding} from December 1803 to February 1804, and mentions that he is occupied with the
\clearpage\SourceLeaf{424}\HistoricalHead{27}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad 1ST PERIOD, \SourceUncertain{BRAUNSCHWEIG}{BRAUNS[..]WEIG}.}\HistoricalFoot{}{4*}
\noindent problem of the zodiacs\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. Werke VII, S. 313 f.}\endgroup{} of the small planets, but otherwise does not get to theoretical work. At the beginning of December \textsc{Gauss}, accompanied by \textsc{Zach}, traveled from Gotha back to Braunschweig, where »a massive building that had formerly been used as a powder magazine« was »found out to be an excellent place for an observatory«. \textsc{Zach} promised »soon to draft a detailed plan for the fitting out of the observatory«. (Letter to \textsc{Olbers} of 18 December 1803.)

Meanwhile in Petersburg not all hope had yet been given up of winning \textsc{Gauss} after all; he writes to \textsc{Olbers} on 17 June 1804: »From Petersburg, by the way, I have repeatedly had the most friendly offers; but at present, for more than one reason, it actually suits me myself that no decision is yet needed for the time being. All this in strict confidence. I am glad that the construction of the Göttingen observatory, notwithstanding the unhappy circumstances of the times, is nevertheless gradually going forward.«

On the other hand nothing was done for the fitting out of the planned small observatory in Braunschweig, and \textsc{Zach} too let nothing be heard from him; finally on 15 September 1804 he wrote to \textsc{Gauss} that he wished to repeat his measurements in the following year and in this counts on \textsc{Gauss}' »kindness and assistance«; he wishes to »provide him amply with instruments, chronometers, sextants, astronomical telescopes etc.«. Cf., however, S. 29 below.

For \textsc{Gauss} the uncertainty about his future remained. On the one hand there was for him the hope of obtaining in Braunschweig a small observatory and a permanent and adequate position, in which he would be free of obligations, in particular of teaching, and could live for his purely scientific work. On the other hand several calls presented themselves to him to a more prestigious activity elsewhere, but one leaving less leisure; for the attempts to win him were also continued from Petersburg, and besides he had received a call to Landshut, which, however, hardly came into consideration. The uncertainty about his future, which lasted into the year 1807, combined with the wish to be able to devote himself above all to research, may often have oppressed and
\clearpage\SourceLeaf{425}\HistoricalHead{28}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent disquieted him, all the more as he had married \textsc{Johanne Osthoff} in October 1805.

On 29 September 1804, thus only 14 days after the letter cited above in which \textsc{Zach} had invited him to take part in the surveys, the latter wrote:

»There can be no further talk of the Braunschweig observatory between your Duke and me; for:

1. The Duke never gave me a \textls[120]{definite} and \textls[120]{formal} commission for it; so what has happened has happened indirectly.

2. I know from a reliable source that my visit to Braunschweig was very unwelcome to the Duke.

I also know several more things which it is unnecessary to mention here. But this much is certain, that your Duke sought me just as little as I sought him, and that it was only through a misunderstanding that I came to Braunschweig \textls[120]{at that time}. To you, dearest friend, I must disclose in confidence that I, \textls[120]{as matters stand}, cannot possibly concern myself with your observatory, nor may I. It is not my way to thrust myself upon the great, especially in matters that are disagreeable to them; my principle is rather to keep myself at a distance from them. But I never formulate other people's intentions. I believed I owed you, most venerable friend, this confession; I held it back for ten months and already believed that we had guessed and understood each other. But since you mention it to me in your last letter, I believed I had to give you this explanation as a friend and to you alone. Perhaps it will astonish you just as much as the discovery astonished me that I came to Braunschweig uninvited and \textls[120]{like a dog in a game of skittles}. Such a thing happens only once. The second time one is already more cautious!!«

Thereupon \textsc{Gauss} wrote to \textsc{Olbers} on 16 October 1804:

»In a conversation recently held with Mr. v. \textsc{Zimmermann}, our Duke, entirely of his own accord, still expressed very definitely and firmly the intention and wish to establish an observatory here, and showed himself very much offended at the complete silence of Mr. v. \textsc{Zach}, and could hardly believe the assurance of Mr. v. \textsc{Zimmermann} that I
\clearpage\SourceLeaf{426}\HistoricalHead{29}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 1ST PERIOD, BRAUNSCHWEIG.}
\tolerance=9999\emergencystretch=6em
\noindent had reminded Mr. v. \textsc{Zach} repeatedly. I myself am in a strange position in this, for Mr. v. \textsc{Zach} for his part has given me to understand not indistinctly that he harbors the suspicion of having come here without the Duke's prompting. I am almost compelled to assume \textls[120]{that} \penalty0 \textls[120]{an} \penalty0 \textls[120]{unauthorized} \penalty0 \textls[120]{two-faced} \penalty0 \textls[120]{man} \penalty0 \textls[120]{has} \penalty0 \textls[120]{made} \penalty0 \textls[120]{this} \penalty0 \textls[120]{insinuation} \penalty0 \textls[120]{from} \penalty0 \textls[120]{impure} \penalty0 \textls[120]{motives.} You at least, my dear friend, will believe me simply on my word that that notion is entirely groundless, that at bottom I have taken no active part whatever in the whole affair beyond having put forward the first idea, and that everything that has happened originates \textls[120]{solely} from Mr. v. \textsc{Zach} himself and from the Duke. Of course I cannot yet foresee with certainty what outcome this vexatious matter will have.

The best thing seems to me to be if it dragged on until something definite can be offered from Göttingen; but Mr. v. \textsc{Zach} I must necessarily undeceive about his suspicion; this I owe to my own honor. I hope, however, that our Duke, when the matter is properly represented to him, will finally give his consent and will not compel me to renounce a far more opulent, more secure position, connected with a larger and more useful sphere of activity, than I could possibly have here.«

\textsc{Gauss} accordingly now seemed to have lost interest in the building of the observatory and to be placing his hope in the call to Göttingen. In June 1804 \textsc{Seyffer} had been called to Landshut; therefore it was intended to call \textsc{Harding} to Göttingen as extraordinary professor and as inspector of the observatory, which indeed happened in the autumn of 1805. It was intended to entrust the direction of the observatory to \textsc{Gauss}; its construction, however, was, if not entirely broken off, nevertheless unduly drawn out by the political circumstances.

The correspondence with \textsc{Zach} rested entirely until the end of 1805; \textsc{Zach}'s measurements were indeed continued, but he gave no powder signals on the Brocken, and \textsc{Gauss} did not take part in the measurements. A large part of his time was taken up by the lengthy calculations of the perturbations of Ceres (Werke VII, S. 402 f.).
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{427}\HistoricalHead{30}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
After it had in fact become clear in a new conversation between the Duke and \textsc{Zimmermann}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. letter from \textsc{Gauss} to \textsc{Olbers} of 21 December 1804.}\endgroup, that an unauthorized person, whose name is not given, had interfered and made \textsc{Zach} distrustful, the question of the building of the Braunschweig observatory got moving once more, as appears from a letter of \textsc{Zach}'s to \textsc{Gauss} of 28 May 1806, in which it says: »Probably all my plans and proposals for your new observatory will now be in your hands. I only wish that everything may meet with your approval. The main thing seems to me at present to be this, that your Serene Duke should for the time being simply approve the construction and assign the necessary funds for it. Once the building estimates have been made according to the plans I sent and the construction has actually been decreed, one can still, even during the construction, make those modifications which you might have to propose. For the arrangement of the ground floor and for the laying out of the staircase a separate plan must in any case be drawn up, which depends entirely on the conveniences you wish to have installed there; for which reason I have not gone into this detail at all, just as I have also passed over entirely the point concerning your residence, which must after all either be built for you near the observatory, or some private house standing nearby must be fitted out and designated for it, so that the observer may have his \textls[120]{permanent} annexed residence and not depend on the caprice of his landlord, who can give him notice to quit this residence at his discretion. In my opinion this residence ought to be a princely property belonging to the observatory, which should be designated as the permanent quarters of the observer: just as it is, e.g., in Berlin, where Mr. \textsc{Bernoulli}, and afterwards Mr. \textsc{Bode}, live in a royal house opposite the observatory. Perhaps your Duke has a house on the Gänsewinkel that is suitable for this; if not, then this rich Duke will buy or build one. It contributes to the embellishment of the town, and he founds an eternal memorial of his great name in heaven as well as on earth. Amen, so shall it be!«

The following passage from a letter to \textsc{Harding} of 30 July 1806, which was probably written under the impression of the prospect of the call to Göttingen, gives information about the actual state of affairs:
\clearpage\SourceLeaf{428}\HistoricalHead{31}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad 1ST PERIOD, BRAUNSCHWEIG.}
»As regards our new observatory, you have an incorrect idea of it. To give you a complete explanation about it would be better suited to an oral conversation than to a letter. Here, therefore, I will touch on only two facts:

1) As regards the \textls[120]{construction}, which you believe to have been decreed and perhaps already begun, this is by no means the case. A \textls[120]{plan} has indeed been drawn, this has been handed over to the master builder, altered by him in architectural respects, and the costs estimated. But what has happened \textls[120]{besides} is merely something negative, namely the statement \textls[120]{that} the construction, because of many other necessary buildings, would probably \textls[120]{not} be able to begin before next spring (without thereby promising \textls[120]{that} it will begin then; those who do not want such a building will easily know of other necessary buildings again next spring).

2) As regards the \textls[120]{instruments}, an order has indeed been given to enter into negotiation with the heirs of Count \textsc{Hahn}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{On the valuable collection of Count \textsc{Friedrich Hahn}, which was for sale in July 1806, see Monatl. Corr. 1806, S. 285. --- From it the Königsberg observatory received, on \textsc{Bessel}'s appointment (1810), the 25-inch circle by \textsc{Cary} and other instruments; cf. \textsc{Joh. A. Repsold}, \textit{Zur Geschichte der astronomischen Messwerkzeuge}, Volume I, Leipzig 1908, S. 118. --- \textsc{Brdl.}}\endgroup{}; but this, as I can assure you with the highest probability, will lead to \textls[120]{nothing}. For \textls[120]{first}, all the instruments are to be sold together, and even all the physical and chemical ones are to remain included. But all this stuff is of no use whatever, and there are really only a couple of items among them that I would like to have; \textls[120]{second}, the only instrument whose possession would really matter much to me, namely the 3\,foot Dollond, is \textls[120]{not at all} to be sold with them; \textls[120]{third}, Mr. v. \textsc{Zach} has also strongly advised against it. --- But there has as yet been no talk at all of the intention to order new instruments in England; I have indeed ordered a 5\,foot achromat through Mr. v. \textsc{Zach}, but on my own account.

In general I shall let this whole affair, in whose initiation I have no part whatsoever, take its course, without either hindering it or pressing it; for I have little hope that the whole would turn out as would \textls[120]{entirely} correspond to my wishes; I mean that the observatory be furnished with \textls[120]{all} the instruments necessary for present-day astronomy
\clearpage\SourceLeaf{429}\HistoricalHead{32}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent of the \textls[120]{first} quality, and that a decent permanent residence be built for the director directly at the observatory, in short, that it would turn out as the plan was to do it in Göttingen. Meanwhile, let all the above, which I wrote to you only in the strictest confidence, remain entirely between the two of us; only to \textsc{Heyne} may you on occasion give a hint of it sub rosa.

The one whom you believed already assigned to me as assistant is Mr. \textsc{Bartels}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The former assistant teacher at \textsc{Büttner}'s school, which \textsc{Gauss} attended, who supported \textsc{Gauss} in his first mathematical studies. Cf. \textsc{Hänselmann}, \textit{K. F. Gauss, Zwölf Kapitel aus seinem Leben,} Leipzig 1878, S. 18. L. \textsc{Schlesinger}, \textit{Der junge Gauss,} Nachrichten der Giessener Hochschulgesellschaft, Bd. 5, issue 3, 1927, S. 30. --- \textsc{Brdl}.}\endgroup, a native of Braunschweig, who had received a call to Kasan.”

In the further course of the calamitous year 1806 all negotiations rested; in October 1806 the Duke succumbed to the wounds he had received in the field.

At the beginning of the year 1807 a renewed attempt was made from Petersburg to win \textsc{Gauss}, and in April of this year he received from \textsc{Heyne} the inquiry\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Letter from \textsc{Heyne} to \textsc{Gauss} of 12 April 1807, extant in the \textsc{Gauss} Archive.}\endgroup{} whether he “would regard Göttingen as a place of refuge until the terrible times, which threaten still more terrible things,” that made a regular appointment impossible, had passed. He holds out to him the prospect of a position and a salary of about 600 Rtl., until he should either receive a more advantageous call or order be restored in Hanover, so that the salary could be raised to 1000 Rtl. \textsc{Gauss} took \textsc{Olbers} into his confidence about this in a letter which is lost, and \textsc{Olbers} answers him in a letter of 21/22 April that he must not accept with a salary below 1000 thalers. Finally, in August 1807, the decision came, as \textsc{Gauss} received the definitive call to Göttingen, which he accepted.

\begin{center}\rule{6em}{0.4pt}\end{center}

In detail, the following is to be reported about \textsc{Gauss}'s observing activity in Braunschweig and the instruments he used: On 10 August 1802 \textsc{Zach} wrote to \textsc{Gauss}, to whom he had lent a sextant in March of that year (see page 20): “In the next issue I should like to communicate in extract some things from your letters about your observations with the sextant, comparison of the clocks, etc. In particular I should like to communicate your clock reg-%
\clearpage\SourceLeaf{430}\HistoricalHead{33}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad 1ST PERIOD, BRAUNSCHWEIG.}\HistoricalFoot{XI\,2 Essay 3.}{5}
\noindent ister of the \textsc{Auch} clock, so that other amateurs may also hear a third judgment on it and so that it may serve as a recommendation for the worthy artisan. If you therefore still have at hand some observations of polar altitudes or a continuation of the rate of the clocks during the present great heat, I most obediently ask you for them.” \textsc{Gauss}, who seems frequently to have reported on his observations in the lost letters to \textsc{Zach}, did not, however, comply with this wish; at least the first observation of \textsc{Gauss} published in the Monatl. Corresp. is that of the transit of Mercury of 9 Nov. 1802 (astronomically Nov. 8, Werke VI, S. 231, where the date is misprinted). He made these observations with “a two-foot achromat made by \textsc{Baumann}”; this is probably the telescope of the Carolinum mentioned above on page 9 in the letter from \textsc{Lecoq} of 13 April 1799, since in December 1803 \textsc{Gauss} did not yet possess an achromatic telescope of his own\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. letter to \textsc{Olbers} of 18 December 1803 on page 34.}\endgroup. He writes to \textsc{Olbers} on 8 April 1803: “I grow ever fonder of practical astronomy and what is connected with it. During this time I have made on Mars some trial experiments in circle-micrometer\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{At that time the edge of the field of view served as circle micrometer, according to the method of \textsc{Boscovich} or \textsc{Lacaille}. Cf. R. \textsc{Wolf}, \textit{Geschichte der Astronomie}, S. 591, where, however, it is overlooked that \textsc{Gauss} and still far more \textsc{Olbers} made ample use of this method; \textsc{Ambronn}, \textit{Handbuch der astronomischen Instrumentenkunde}, Bd. II, page 513; see also below S. 40. --- \textsc{Brdl.}}\endgroup{} determinations, which to be sure have so far turned out only mediocre; but I do see that with a better and more firmly standing telescope than the one I used, and after sufficient practice, one can make quite good observations in this way. I suspect, however, that you must have many peculiar artifices and advantages in this. In recent days, with the present clear weather, I have made various angle measurements around Braunschweig with my sextant (friend \textsc{Zach} has left it to me entirely), and have already laid down a large number of points of this region; I am myself astonished at the great accuracy that is attained thereby, although for want of an instrument for measuring altitudes I do not reduce my angles to the horizon at all, and have many stations where there is no object on which I can sight back. I
\clearpage\SourceLeaf{431}\HistoricalHead{34}{L}{MARTIN BRBNDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent have the plan of one day covering the whole country with a triangulation network, for which my present measurements are only a preliminary exercise. The Braunschweig territory has, to be sure, already been surveyed formerly by the late Major \textsc{Gerlach}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Friedrich Wilhelm Anton Gerlach} (1728---1802) was last a teacher at the Austrian Engineering Academy at Gumpendorf near Vienna. --- \textsc{Brdl.}}\endgroup{}, but of what accuracy his map, hitherto unengraved, can be capable, one will be able to infer from the fact that he used only an ordinary astrolabe and chain, or, as some assert, not even this, but only a plane table and paces. A sufficient number of trigonometrically determined points, combined with his detail, must be able to serve for a good map. I very much wish to provide myself gradually with a good stock of optical instruments. In a place like Bremen an opportunity for such things probably arises rather often, and you would greatly oblige me if you would then think of me. I do not look at the price at all. In particular I should wish to acquire 1. a good astronomical achromat, sufficient for observing occultations of stars, eclipses etc. and for serving circle-micrometer measurements, 2. a good terrestrial achromat, in order to be able to recognize and distinguish distant objects that one can only \textls[120]{see} in the telescope of the sextant, 3. a comet seeker, in order to be able to orient oneself more easily in a region of the sky, 4. in addition a \textls[120]{small} sextant of about 4 or 5 inches, which can easily be transported without outside help.” And on 18 Dec. 1803: “From the excellent artisan \textsc{Schröder} in Gotha I have received a (non-achromatic) comet seeker which, as far as I can judge from the cursory examination that the sky, almost constantly overcast for three weeks, has permitted, is very good. I am now so arranged in my present dwelling that I shall be able to take part in most of the current observations. Only an achromatic telescope of my own is still lacking; but for the present I hope to be able to remedy this want by a borrowed\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Presumably that of the Carolinum already mentioned on S. 9 and 33. --- \textsc{Brdl.}}\endgroup{} one. In an observation room I have at least a splendid view to the east and south.”

In February 1804 an opportunity arose for \textsc{Gauss} to acquire a fine reflecting telescope.
\clearpage\SourceLeaf{432}\HistoricalHead{35}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 1ST PERIOD, BRAUNSCHWEIG.}\HistoricalFoot{}{5*}
In Lilienthal, namely, \textsc{Schröter} had had his gardener \textsc{Gefken} instructed by \textsc{Schrader}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\textsc{Johann Gottlieb Friedrich Schrader}, born at Salzdahlum near Wolfenbüttel, 1762 or 63, died in St. Petersburg after 1819. On his longer stay in Lilienthal, where he made several mirrors, cf. \textsc{Joh. A. Repsold}, \textit{Zur Geschichte der astronomischen Messwerkzeuge}, Volume I, S. 93.}\endgroup, the well-known maker of mirrors for reflectors, in the grinding of these. In a letter of 28 January 1804 \textsc{Harding} drew \textsc{Gauss}'s attention to a mirror which \textsc{Gefken} had just made and which he was prepared to sell. The Duke approved the purchase of the mirror with regard to the observatory to be established in Braunschweig. \textsc{Harding} expressed himself about it in a letter to \textsc{Gauss} of 9 March 1804 as follows: “You are receiving the beautiful 10-foot mirror for your future observatory! I had long since bought it for myself; but since your Duke has destined it for so fine an institution, I willingly cede it for that purpose. In no other case would I give it up, for it is truly a masterpiece and deserves to be displayed in your future temple. You could not obtain a better one from \textsc{Herschel}. With a focal length of only 10 feet it has a relatively very large diameter of 11 inches, and therefore belongs among the rarities, since such proportions are only rarely chosen, as obtaining the correct figure with them is a difficult problem. You will certainly enjoy a thousandfold pleasure through this telescope, on which I congratulate you in advance.”

The mirror arrived in Braunschweig at the end of April 1804, but it became a source of much vexation for \textsc{Gauss}. \textsc{Gauss} had commissioned the mounting from the instrument maker \textsc{Rudloff} in Wolfenbüttel, and the making of the eyepieces and of the finder from \textsc{Schröder} in Gotha. Both delayed their work for an unusually long time, and the excessive price demanded by \textsc{Rudloff} put him in an embarrassing position with respect to the Duke.

When the mirror finally seemed ready for use in May 1806, \textsc{Gauss} noticed that it gave very poor images\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Letter from \textsc{Gauss} to \textsc{Harding} of 25 May 1806; the \textsc{Gauss-Harding} correspondence is preserved in the original in the \textsc{Gauss} archive.}\endgroup{}, the cause of which \textsc{Harding}, on a visit to Braunschweig in September of the same year, established to be that the mirror had warped. \textsc{Harding} therefore took it back with him once more to Lilienthal, where this fault was remedied without difficulty. But
\clearpage\SourceLeaf{433}\HistoricalHead{36}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent before it came back from there, \textsc{Gauss}' appointment to Göttingen had been settled, and he finally had the further annoyance that the fine instrument, upon a request by \textsc{Gelpke}\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup) of 10 October 1807, was assigned to the Collegium Carolinum for use in teaching. In response to the curt order to deliver the instrument, which reached him from the Ministry on that same day, \textsc{Gauss} reported as follows in a letter addressed to Privy Councilor von \textsc{Wolffradt}:\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{\textsc{Hänselmann} reports on this man in \textit{K. F. Gauss, Zwölf Kapitel aus seinem Leben,} S. 83. For some time Dr. \textsc{August Heinrich Christian Gelpke}, subconrector of the Martineum, had been giving astronomical lectures at the Collegium Carolinum. A comical gentleman: when in later years his listeners tirelessly put to him the teasing question about the three greatest astronomers, he named \textsc{Keppler} and \textsc{La Place}; his modesty forbade him to name the third. It was this man who on 10 October 1807 turned to a member of the interim provincial government, Privy Councilor v. \textsc{Wolffradt}, with the request that, for the benefit of those lectures of his, the ten-foot \textsc{Newton}ian telescope be given to him »which Dr. \textsc{Gauss} possesses only as property lent by His Serene Highness the late Duke, as I have heard, and who is departing from here for Göttingen in these days«.}\endgroup

»Yesterday a rescript reached me on the part of the High Ministry, according to which I am to hand over the reflecting telescope that is in my hands to the person to be named to me by the council of the Collegium Carolinum. I am ready to comply with the orders of the High Ministry; meanwhile I would believe that I was acting contrary to my duties both toward my fatherland, forever dear to me, and toward the sciences, if I omitted most humbly to draw Your Excellency's attention to some circumstances which could not have been known to the High Ministry and which otherwise might perhaps have modified its intentions regarding the future use of that instrument, all the more so since I personally have no interest whatever in the matter. I therefore take the liberty of claiming Your Excellency's precious time for a few minutes concerning this subject; in order to be entirely clear, I must also touch upon some earlier circumstances.

In the year 1804 I received word from Lilienthal that a 10-foot telescope mirror, whose excellence was extraordinarily praised, was for sale there; His Serene Highness the late Duke of most blessed memory, who happened to hear of it, gave orders to purchase it for the observatory then intended. This was done, the mirror arrived here, and I was given the commission of arranging for
\clearpage\SourceLeaf{434}\HistoricalHead{37}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 1ST PERIOD, BRAUNSCHWEIG.}
\noindent its mounting. I had this carried out partly by the instrument maker \textsc{Rudloff} in Wolfenbüttel, partly by \textsc{Schröder} in Gotha; the work of both has turned out to my satisfaction.

This work, delayed by various obstacles, was only completely finished in the summer of 1806. However, I then did \textls[120]{not} find in the instrument the great effect that had been hoped for, and only after many vain and laborious trials did I at last have to come to the conviction that the mirror in its condition at that time did not perform what it should, and necessarily had to pass once more through the hands of the artist if the instrument was to be usable and worthy of the name of its famous maker. But since the well-known events occurred soon afterwards, I did not believe that that was the moment to raise this matter, partly because I feared that it would still cause considerable costs, partly also because the prospect that the instrument would soon come to its proper place had vanished. Thus this matter has rested until a month ago, when Professor \textsc{Harding} from Göttingen --- the very one who 3 years ago had recommended the mirror to us from Lilienthal and sent it --- visited me here and convinced himself of the imperfection of the mirror at that time. Its cause has also been ascertained; I would become too lengthy and tire Your Excellency if I wished to set it forth here; I therefore only remark that the mirror had \textls[120]{warped}, and indeed as a result of an arrangement whose harmfulness the maker did not yet know to that degree 3 years ago, for which reason he must also be regarded as entirely blameless, just as the assurance of men such as \textsc{Schröter} and \textsc{Harding} leaves no doubt that the mirror was at first really as excellent as they praised it. Since Professor \textsc{Harding} was just then travelling from here to Lilienthal, I believed that a more desirable opportunity could never arise for the artist to correct the fault under Mr. \textsc{Harding}'s eyes, and for me thus to be put in a position to deliver a perfect instrument upon my departure from here. I therefore had all the fewer misgivings about sending the mirror to Lilienthal for regrinding at this moment, since Professor \textsc{Harding} believed that the artist would undertake this work as a matter of honor.

A couple of days ago I have now received, through a letter from Professor
\clearpage\SourceLeaf{435}\HistoricalHead{38}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent\textsc{Harding}, the pleasant news that the artist has completely succeeded in restoring to the mirror its original perfection; trials have also been made with it at the famous Lilienthal observatory which seem to prove that the instrument will now be of such perfection that few in Germany will equal it. Such an instrument would adorn the foremost observatory. Since the artist, taught by harm, will also not again install the faulty arrangement mentioned above, a renewed warping of the mirror will not be to be feared. In a couple of weeks the mirror will be here again, perhaps even in a few days.

Your Excellency sees from this that at this moment I am not yet in a position to deliver the instrument; I give my word, however, that it can and shall be done in any case before my departure. \textls[120]{My} idea was, once I had the mirror back and had seen trials of the value of the instrument myself, to make the proposal that so splendid and rare an instrument, far too magnificent for the first instruction of ignorant beginners, whose like in all Germany might well exist only in Lilienthal, be given to the University of Helmstedt, where, with the most laudably known Court Councilor \textsc{Pfaff}, it would come into \textls[120]{worthy} hands and on suitable occasions could also be used for the benefit of science itself. How much depends, with so precious an instrument, on careful and cautious handling I need not mention.

I have considered it my duty to draw Your Excellency's attention to the high value which this instrument will now, I hope, have acquired: I would reproach myself if \textls[120]{I}, by keeping silent, were in a certain sense to blame for its not being used as it should be, and as the scientific public, which knows of the existence of such an instrument, expects. For the rest, however, I submit the whole matter to the wise judgment of a High Ministry and will conscientiously hand over the instrument to whoever presents proper authorization for it. Should Your Excellency wish to make any further oral arrangement about it, I am gladly at your command.«

However, this report submitted by \textsc{Gauss} was filed ad acta, and
\clearpage\SourceLeaf{436}\HistoricalHead{39}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 1ST PERIOD, BRAUNSCHWEIG.}
\noindent the instrument was apparently delivered to the Collegium Carolinum after all, since this had perhaps already been promised. One may further compare the letters of \textsc{Gauss} to \textsc{Bessel} of 24 July 1807 and to \textsc{Olbers} of 2 July 1805, 6 and 29 October 1807; in the last of these \textsc{Gauss} says: »It is quite possible that after my departure this instrument will come into very bad hands here.«

Besides the instruments already named, \textsc{Gauss} mentions in the letter to \textsc{Olbers} of 21 September 1804 (cf. also Werke VI, S. 248, 251 and 270) a \textsc{Short} reflecting telescope, described by him as very good, which he used from the 15th of that month onward and about whose origin nothing can be established; in addition, in the year 1805 he acquired a \textsc{Ramsden} telescope of somewhat more than \(2\frac{1}{2}\) feet focal length (cf. letter to \textsc{Olbers} of 10 May 1805). He also reports to \textsc{Olbers} on 30 July 1806 that through \textsc{Zach} he had ordered a five-foot achromat in England at his own expense, whereupon \textsc{Olbers} answered him that he should not count too much on \textsc{Zach}'s ordering of the telescope; he himself had already ordered one 4 years earlier and received nothing.

In detail he writes to \textsc{Olbers} about these instruments on 16 October 1804: "I observe \textls[120]{far} better by moonlight than on entirely dark nights. With the light-strong \textsc{Short} I see stars of the 9th magnitude without effort even in the brightest moonlight; and when I see the field of view with its boundaries before me, the eye seems to tire much less than when I merely look into black darkness. Have you not made this observation, or do you perhaps, with your splendid \textsc{Dollond}, see the circumference of the field of view even on moonless nights?" and on 25 September 1804: "My comet seeker, with which I now again see it\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The planet Juno. --- \textsc{Brdl}.}\endgroup{} very well, since the Moon is farther away (only on the 17th, 18th and 21st was it not possible), serves me excellently in pointing the telescope, whose finder is entirely useless and whose field of view holds only \(25'\,50''\). I need hardly more time to get the small star into the field than if it were the Moon."

With the instruments at his disposal \textsc{Gauss} observed, besides the transit of Mercury in the year 1802 already mentioned above S. 9 (Werke
\clearpage\SourceLeaf{437}\HistoricalHead{40}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent VI, S. 231) and individual occultations of stars (Werke VI, S. 258), frequently the planets Ceres, Pallas, Juno, Vesta, as well as the comet 1806 I (\textsc{Biela}).

At that time, following the proposals made by \textsc{Lacaille} and \textsc{Boscovich} (around 1740)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\textsc{Wolf}, \textit{Handbuch der Astronomie}, Zürich 1892, Bd. II, S. 129; \textsc{Ambronn}, \textit{Handbuch der astronomischen Instrumentenkunde}, Bd. II, Berlin 1899, S. 513.}\endgroup{} the edge of the field of view served as circle micrometer. About 60 years later \textsc{Köhler} and J. G. \textsc{Repsold} improved the method of observation by a brass ring stretched in the focal plane\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup. The method was especially developed through the numerous observations of \textsc{Olbers}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Cf. \textsc{Bessel}, \textit{Über das Kreismikrometer}, M. C. Bd. XXIV, November 1811, S. 446, as well as the letters of \textsc{Bessel} to \textsc{Gauss} of 10 December 1807, of \textsc{Olbers} to \textsc{Gauss} of 12 March and 27 May 1807, of 16 February 1821 and especially the letters of \textsc{Olbers} to \textsc{Bessel} of 5 January 1807 and of 9 March 1812.}\endgroup. who, besides the ring fastened to four threads, also made use of a bar passing through the circle\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\endgroup{}. The first micrometer in the form customary today was made\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup{} by \textsc{Fraunhofer} in 1821. --- \textsc{Gauss}, however, seems to have used the edge of the field of view in his observations until a later time, as the notes in the posthumous papers and in other places confirm. Only at a later time, January 1844 or somewhat earlier, did the Göttingen observatory receive a 6-foot \textsc{Merz} telescope with a ring micrometer with several rings. Notes on this are found in the posthumous papers in the observation book Pf, S. 59.

\textsc{Gauss} succeeded for the first time in a circle-micrometer observation of Ceres on 29 August 1804 (cf. letter to \textsc{Olbers} of 7 September). Besides this he observed in September of the said year the Juno just discovered by \textsc{Harding}, and indeed very diligently, at first until the 28th of this month. Then he desisted from it, because besides those of \textsc{Olbers} good meridian observations, notably by \textsc{Zach}, were also available. Only when in November the observations of Juno became scarcer did he observe it on 4 December and later several times until 20 February, when it was already very faint. \textsc{Zach} mentions in the Monatl. Corresp. (Werke VI, S. 263) that this observation was altogether the last in the opposition; on the same day, however, Juno was also observed by \textsc{Olbers}. Of Vesta \textsc{Gauss} received, immediately after the discovery, some observations, which
\clearpage\SourceLeaf{438}\HistoricalHead{41}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 2ND PERIOD, GÖTTINGEN 1807---1813.}\HistoricalFoot{XI\,2 Abh. 3.}{6}
\noindent he used for his first orbit determination. His Braunschweig observations of Pallas fall in the years 1806 and 1807.

\textsc{Gauss}'s tables for nutation and aberration originated in the year 1804, as he writes to \textsc{Olbers} in September; they are printed in the Monatl. Corresp. Volume XVII (Werke VI, page 123) in the year 1808, but recomputed for the printing according to new values of the constants.

\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-438b}{}\HistoricalHead{41}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 2ND PERIOD, GÖTTINGEN 1807---1813.}
\begin{center}2.\ \textls[120]{(first Göttingen) Period 1807---1813.}\end{center}

In November 1807 \textsc{Gauss} moved to Göttingen, where at first the old observatory was at his disposal, while the construction of the new observatory, begun in the year 1803, had come to a standstill as a result of the political circumstances and in the first years after \textsc{Gauss}'s move to Göttingen progressed only slowly. The old observatory\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Cf. the site plan overleaf, taken from the 2nd part of the work named in the following footnote, as well as the illustration at the end of this essay, made after an engraving held at the Göttingen observatory; also W. \textsc{Schur}, \textit{Beiträge zur Geschichte der Astronomie in Hannover} (Festschrift zur Feier des 150jährigen Bestehens der Göttinger Gesellschaft der Wissenschaften, Berlin 1901, S. 103/104). --- The legend to the site plan is, after \textsc{Pütter}:\par\smallskip\noindent\hspace*{2em}\begin{tabular}{@{}r@{\ }l@{\hspace{6em}}r@{\ }l@{}}
1. & The observatory. & 10. & The Catholic church.\\
2. & The economic garden. & 11. & The Grohnde Gate.\\
3. & The chemical laboratory. & 12. & The commandant's house.\\
4. & The university church. & 13. & The Marienkirche.\\
5. & The council house. & 14. & The Johanniskirche.\\
6. & One of the two town mills. & 15. & The meat shambles.\\
7. & The university pharmacy. & 16. & The town hall.\\
8. & One of the two brewhouses. & 17. & The merchants' hall.\\
9. & The Nikolaikirche & 18. & The council pharmacy.
\end{tabular}}\endgroup\ had been built in 1734 for \textsc{Joh. Andreas v. Segner} and lay on the old town wall, of which the corresponding piece is still preserved in the present Turmstrasse, formerly called »Klein Paris«, near the Nikolaistrasse. No remains of the old observatory exist, but a piece of the town wall that has been renewed seems to mark its former location; it was situated \(6\overset{\prime\prime}{,}11\) north and \(28\overset{\prime\prime}{,}43\) west of the new observatory (center of the large dome, in which the large heliometer is at present set up), thus in \(51^0\,31'\,54\overset{\prime\prime}{,}3\) N.\,lat. and \(39^{\mathrm{m}}\,44\overset{\mathrm{s}}{,}35\) east of Greenwich. In the year 1755 \textsc{Tobias Mayer} received, in 1762 \textsc{Lowitz} and
\clearpage\SourceLeaf{439}\NoSourceHead
\begin{center}
\includegraphics[width=\textwidth]{orig_XI2_s0439_lage_der_sternwarte_1788.png}
\end{center}

\begin{center}
\textit{Location of the observatory}\\
\textit{in Göttingen\quad 1788.}
\end{center}

\begin{center}
{\small 10\qquad 20\qquad 30}\\
\textit{Calenberg rods}
\end{center}

\begin{center}\small
Petersilienstrasse\quad Neustadt\quad Paulinerstrasse\quad Gothmarstrasse\quad Weenderstrasse\quad Barfusserstr.\\
Grohnder strasse\quad Anger\quad Anger\quad Anger\quad Johannisstrasse\quad Markt\quad Rothe Strasse\\
Grohnder strasse\quad Zindelstrasse\quad Kornmarkt\quad Güldenstrasse\\
Düstere Strasse\quad Nicolai Strasse\quad Kurze Strasse\quad Kurze neue Strasse
\end{center}

\begin{center}\small
1\quad 2\quad 3\quad 4\quad 5\quad 6\quad 7\quad 8\quad 9\quad 10\quad 11\quad 12\quad 13\quad 14\quad 15\quad 16\quad 17\quad 18
\end{center}
\clearpage\SourceLeaf{440}\HistoricalHead{43}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 2ND PERIOD, GÖTTINGEN 1807---1813.}\HistoricalFoot{}{6*}
\noindent in 1764 \textsc{Kästner} »the supervision of it«\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\textsc{Pütter}, \textit{Versuch einer akademischen Gelehrtengeschichte}, 1st part Göttingen 1765, S. 238. --- 2nd part Göttingen 1788. --- 3rd part by F. \textsc{Saalfeld}, Hannover 1820. --- 4th part by \textsc{Oesterley}, Göttingen 1838. The latter two under the title »\textit{Geschichte der Universität Göttingen}«.}\endgroup. The last-named gave, for \textsc{Pütter}'s \textit{Göttinger Gelehrtengeschichte}, which appeared in 1765, the following description of the observatory and the instruments:

»The observatory is situated at the southern end of the town, so that its view toward the south is bounded only by the distant hills, which take away about three degrees from the horizon. Toward the north it has no tall houses nearby, so that in that direction too the view is as free as one can require for the observations needed on this side. As is well known, one does not ordinarily observe the celestial bodies when they are very near the horizon, and the cases where one is compelled to do so occur very seldom; this will answer the question that is sometimes put by curious persons who view the observatory: whether it is high enough? Because of the location mentioned, the observatory is also free from the inconvenience of other observatories that lie on the north side of towns, which sometimes find smoke and similar hindrances in the region of the sky where the celestial events ordinarily take place.

»As the foundation of the observatory one has chosen one of the round towers in the town wall, which formerly served for defense. Upon it a hall has been built, where the instruments for observing are located, and where one can also observe. If one wishes to carry out anything of the kind under the open sky, the instruments can be brought straight out of the hall onto a gallery that surrounds it all round. Above the hall there is also a loft under the roof, where a window toward the south gives a still wider view. Below the hall a small room has been fitted, which could serve the convenience of the observer when he must wait for the time of a celestial event. For a proper dwelling the place was not accessible.

»The principal instrument is a mural quadrant, made by \textsc{John Bird} in London and entirely similar to the one at Greenwich, as it is described in \textsc{Smith}'s \textit{complete System of optick's} (B. III, ch. 7). It has eight English feet
\clearpage\SourceLeaf{441}\HistoricalHead{44}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORK OF GAUSS.}
\noindent in radius and is fastened to a single large stone in such a way that its telescope, which has about the same length, turns in the meridian plane; the telescope is of exceptional quality. It takes in over 1 degree. In the common focus of both glasses a thread runs perpendicular to the meridian plane, and on this five others stand perpendicular, which thus represent pieces of hour circles, just as the former represents a piece of a circle perpendicular to the meridian plane. The middle one of the five lies in the meridian plane; the distance of each thread from the next amounts to \(7\frac{1}{2}\) minutes. Thus at the passage of the sun through the meridian plane one can conveniently observe ten contacts, five of each limb, at each thread, and at the same time the altitude of the sun. For stars one has five such observations together with the altitude. The times are given by a clock that stands right by the quadrant, so that the observer can see and hear the beats of the pendulum. For great altitudes a hatch above the quadrant can be pushed open by means of a rod, which the observer can grasp right by the quadrant, so that one uncovers the sky directly overhead, and closed again in the same way. For low altitudes a window serves. By means of this quadrant the late Prof. \textsc{Mayer} prepared a very complete and accurate catalogue of the fixed stars in the zodiac. It is among the still unprinted treatises of the Royal Society of Sciences.

»Since in its present position the quadrant can be used only toward the south, a stone has also been set at the opposite end of the hall with the intention that the quadrant could be brought onto it, in order to take northern altitudes with it. In the same place there also stands a further pendulum clock. Both clocks were made by the skilled artist, the local town councilor \textsc{Kampe}, after the manner in which \textsc{Marinoni} \textit{de Spec. Dom.}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Joh. Jacob von Marinoni}, \textit{De astronomica specula domestica et organico apparatu domestico libri duo}, Viennae 1745. --- \textsc{Brdl}.}\endgroup{} describes his own. They run for 4 weeks. Another, somewhat inferior pendulum clock is also present.

»Further there is here a movable brass quadrant, 1 foot in radius, with a telescope by Mr. \textsc{Kampe}. In the telescope there is a
\clearpage\SourceLeaf{442}\HistoricalHead{45}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\ \ 2ND PERIOD, GÖTTINGEN 1807---1813.}
\noindent micrometer made by the late Prof. \textsc{Mayer} after his own invention (\textit{Cosmogr. Nachr.} 1748\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Joh. Tobias Mayer} (the elder), \textit{Beschreibung eines neuen Mikrometers}, \textit{Cosmographische Nachrichten und Sammlungen auf das Jahr 1748}, edited by \textsc{Joh. Tobias Mayer}, Nürnberg 1750. --- \textsc{Brdl.}}\endgroup).

»The largest astronomical telescope on hand is 12 English feet. The lenses together with their mountings were made in England. There is another one of 6 feet, which has a tin tube widened at the rear, in order to hold the enlarged micrometer according to Mr. \textsc{von Segner}'s specifications, Comm. soc. reg. scient. Goett. tom. I p. 27. At present, however, there is no micrometer with it. A very fine micrometer of \textsc{de la Hire}'s type is by \textsc{John Bird}, also with the addition which \textsc{Smith}, \textit{System of opticks} art. 87 §. \textit{Lehrbegriff der Optik} III B. 8, C. 138 §., ascribes to \textsc{Bradley}, but which Mr. \textsc{de la Lande} saw at \textsc{Bevis}'s in London on an old \textsc{Hevel}ian micrometer (\textit{Astronomie} art. 1878\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{In the 3rd edition, 1792, art. 2364 (volume 2, S. 603). --- \textsc{Brdl.}}\endgroup). It can be fitted to the twelve-foot telescope. For terrestrial use there are two excellent telescopes by \textsc{Guiseppe Campani}; the longest of 30 Roman palms (about 20\(\frac{1}{2}\) Paris feet), the shorter of 7 feet; likewise 2 binocular tubes. Besides the necessary stands for the use of the long telescopes, there are also two parallactic machines.

»The late Prof. \textsc{Mayer}, as is well known, had occupied himself a great deal with the moon and had even undertaken to make a lunar globe himself. Its basis was to be a planisphere of the moon which he had drawn from his observations, and from it the segments for covering the globe were to be drawn. He left most of these segments drawn; some have also already been engraved in copper. All of this was purchased by the royal government after his death and is kept at the observatory. The drawings of the moon surpass in accuracy and beauty all those published so far. At the same time, through the same gracious provision, many volumes of manuscripts of the late \textsc{Mayer} have also been retained for use at the observatory, which contain partly his own observations or observations collected for a particular purpose, partly astronomical and also other mathematical investigations.«

In the second part of \textsc{Pütter}'s \textit{Göttinger Gelehrtengeschichte} (1788), S. 266,
\clearpage\SourceLeaf{443}\HistoricalHead{46}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent it is reported that on the south side of the observatory, and later also on the north side, an annex was built for setting up the quadrants, which could be turned for observation in the south and in the north. About the observing instruments acquired in the years 1765—1788 we read in \textsc{Pütter}, in essence:

»1) A \textsc{Gregori}an reflecting telescope by \textsc{James Short}, 20 inches long, with two kinds of eyepiece tubes; besides the small mirror attached to it there is also a second one for stronger magnifications; a gift of His Royal Highness the late Duke \textsc{von York}.

»2) A clock with a gridiron pendulum, after \textsc{Harrison}'s invention, by \textsc{John Shelton} in London. That this clock\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{On this clock cf. the footnote S. 52.}\endgroup{}, in accordance with its purpose, does not noticeably change its rate through heat and cold has been confirmed by continual observations. (\textsc{Kästner}, \textit{Über die Änderungen des Ganges der Pendeluhren im Sommer und im Winter}, Göttingen 1778).

»3) A clock for counting the seconds while observing, when one is too far away from the first one to hear its pendulum beats; at every minute it strikes a small bell as a reminder that one must write down the minute; made by the same maker.

»4) A movable quadrant by J. \textsc{Sisson} in London; it has a radius of two English feet and is arranged both for measuring altitudes and for measuring angles on the earth; for the latter purpose it can be set horizontal by means of screw threads and an arc; with it there are also three achromatic telescopes. When it is set horizontal, the telescope that serves for measuring altitudes must be removed, and another, which can be inclined on its rule, must be attached to it. The limb of the quadrant is divided from 10 to 10 minutes, the vernier gives 20 seconds, and by the micrometer screw one can read from 4 to 4 seconds. The azimuth circle has a radius of 7 inches and is divided into half degrees; by the vernier one obtains the angles from 3 to 3 minutes. (Mr. \textsc{Demainbray}, who had the supervision of the royal observatory at Richmond, arranged for this quadrant on court councilor \textsc{Kästner}'s
\clearpage\SourceLeaf{444}\HistoricalHead{47}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 2ND PERIOD, GÖTTINGEN 1807---1813.}
\noindent representation, when the geographical position of some places in the King's German lands was to be determined by astronomical observations. Thus Professor \textsc{Lichtenberg} has made use of it. See his account of it, Novi Commentarii Societ. Reg. Scient. T. VII ad. 1776, p. 210)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Georg Christoph Lichtenberg}, \textit{Observationes astronomicae per annos 1772 et 1773} . . . . . . . . \textit{institutae.} --- \textsc{Brdl.}}\endgroup.

»5) A compound microscope, solar microscope and camera obscura, by G. \textsc{Adams} in London. This collection of optical instruments is described by its maker \textsc{George Adams}, Mathematical Instrumentmaker to his Majesty, in his \textit{Micrographia illustrata; or the microscope explained}, fourth edition, London 1771.

»6) A precious clock by \textsc{Just. Vulliamy} et Son. It has 4 pairs of hands; each pair shows minutes and seconds belonging together; to the last pair there belongs in addition a third hand, which indicates eighths of a second. If all the hands are set to 60 and the clock is set in motion, all hands of the same kind will go uniformly. The clock is then to be regarded as if it were four minute-and-second clocks, of which the fourth also indicates eighths of a second. One can now stop each of these pairs without the others being disturbed in their going, and thereby indicate the instants of four observations one after another, without counting or writing down the numbers.

»7) A \textsc{Newton}ian reflecting telescope made by \textsc{Herschel}. The large mirror has a focal length of 10 feet and an aperture of 9\(\frac{1}{2}\) inches; it weighs 18 pounds. Besides the eyepiece tube for terrestrial use, there are 8 eyepieces with it for astronomical use; the strongest magnification is about 1000 times in diameter. The mechanism of the stand is quite extraordinarily ingenious; by it the instrument can be directed very easily and precisely, which makes the use of this large instrument very convenient. Tube and stand are of mahogany. When not in use, the large mirror is taken out of the tube and placed in a special case, in which there is a brass box into which it fits so exactly that the air is driven out through valves, and it is thus kept in the best way. Their Royal Highnesses the Princes had in July 1786 brought this telescope
\clearpage\SourceLeaf{445}\HistoricalHead{48}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent with them, and Mr. \textsc{Herschel}, during his stay here in 1786, himself gave instructions for its setting up and use.

»All these pieces from No. 2 on are royal gifts; No. 2, 3, 4, 5, 7 from His Majesty the King, No. 6 from Her Majesty the Queen.

»8) A clock for thirds, invented and made by J. A. \textsc{Klindworth} in Göttingen. It has three hands, one for the minutes, one for seconds and one that indicates the thirds. One can set it in motion at the beginning of an observation and stop it at the end and thus indicate the time very precisely.

»9) A movable quadrant by the late master builder L. \textsc{Kampe} in Göttingen. It has a radius of three feet; on the limb there are two kinds of division, one into 90 degrees, the other into 96 parts; each degree is divided into 6 parts; by the vernier one obtains single minutes and by the micrometer screw single seconds. Of the 96 parts each is divided into 8 parts; 17 of these parts are divided on the vernier into 16 parts. The azimuth circle has a radius of 5 inches and is divided into whole degrees; by the vernier one obtains single minutes.

»10) An achromatic tube of 4 feet with a double objective by \textsc{Dollond}, with a brass stand.

»11) An excellent achromatic tube of 4 feet with a triple objective, whose aperture is 4 inches, by \textsc{Dollond}. This tube was owned by the late Privy Secretary \textsc{Schernhagen} in Hannover, who had the stand belonging to it made for it. After his death this instrument was purchased by the royal government for the observatory.

»The observatory owes the instruments No. 8---11 to the royal government. . . . . . . . .«

From this one may see approximately the state in which \textsc{Gauss}, on his arrival in Göttingen, found the old observatory, which he may still have remembered well from his student days. He writes on 5 January 1808 to \textsc{Olbers}: »I must agree in full measure with your complaints about the weather, so unfavorable to observations; yet in Bremen you seem to be considerably more favored than we are here, where, e.g.,
\clearpage\SourceLeaf{446}\HistoricalHead{49}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 2ND PERIOD, GÖTTINGEN 1807---1813.}\HistoricalFoot{XI\,2 Abh.\ 3.}{7}
\noindent from 23 November to 17 December there has not been even a single evening on which observations could have been thought of. What I have been able to do here with regard to the comet\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Comet 1807. --- \textsc{Brdl.}}\endgroup{} is therefore so far only very little; in addition, I have found the state of most of the instruments here still below my expectation. The larger \textsc{Dollond}, in itself a fine one, is, as you will yourself remember, quite wretchedly mounted; moreover there is no eyepiece for it that would be usable for circular-micrometer observations; until now only a \textls[120]{very} strong magnification was left. \textsc{Harding} has had a weaker one made for it, whose field of view, however, has been left too large; already near the edge the fixed stars become long spikes. The \textsc{Herschel} telescope does indeed produce a splendid effect, our comet still has much light in it, but I do not trust the stability of its stand; I also believe I have a noticeable parallax; my observation of 17 December was made with it. On 29 December I tried a \textsc{Short} reflecting telescope, which is \textls[120]{almost} as good as the one I always used in Braunschweig\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Compare above page 39.}\endgroup; the field of view is fairly clean, but the mounting is so extremely shaky that the slightest wind already moves it. Finally I have now taken refuge in a smaller \textsc{Dollond}, with which I am very satisfied both with regard to the mounting and to the cleanly bounded field of view, only it is now almost somewhat too weak for the comet; the field of view is \(47'\), which makes the observation much easier for me, since in Braunschweig I always had to make do with one of \(25'\); for the asteroids this instrument will serve me very well in future, only it is a pity that it has no finder. Yet I find the objects easily if I can see any guide star with the naked eye.«

A survey, though not a complete one, of the observing activity at the Göttingen observatory is given, besides the observation books still present today in the inventory of the observatory (compare the remarks Werke XI\,1, S. 507, as well as further below), by the handwritten »\textit{Diary of the astronomical observations at the observatory in Göttingen}«, which is among the posthumous papers in two volumes and a small quarto booklet and in which the
\clearpage\SourceLeaf{447}\HistoricalHead{50}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent greater part of the observational results are entered in continuous chronological order, for the most part also with the associated reductions. While the booklet covers only the period from 1 January to 31 July 1808, the first volume begins only with 3 November 1808; altogether the \textit{Diary} extends, with gaps in the last years, to April 1822. For his observations with the fundamental instruments acquired at a later time, the meridian circles and the transit instrument, as well as for most of the planet and comet observations, \textsc{Gauss} kept separate records, which are preserved at other places in the posthumous papers, mostly on slips of paper, likewise not completely.

As a regular observer \textsc{Harding} must be named above all; he had already been called to Göttingen in 1805 as extraordinary professor and inspector of the observatory and, besides his observing activity, gave lectures on the elements of astronomy, but in particular on navigation.

Entered in the \textit{Diary} with particular regularity are the observations of the sun and of fixed stars with the mural quadrant, which were mostly made by \textsc{Harding}. They served for time determination and for the determination of star positions, which \textsc{Harding} used for producing his celestial chart\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\footnotetext{\textsc{Harding}, \textit{Atlas novus coelestis}, Göttingen 1822, new edition by \textsc{Jahn} 1856. First published in installments; see also the repeated communications about it in the Monatl. Corr. 1807---1811.}\endgroup) and the star catalogues. A report by \textsc{Harding} on this is found in the Monatl. Corr. 1810 August; it says there:

»It was hardly to be expected otherwise than that the Paris astronomers, who amassed the immense treasure of stars in the \textit{Histoire céleste française}\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\footnotetext{\textsc{Jos. Jerôme de la Lande}, \textit{Histoire céleste française, contenant les observations faites par plusieurs astronomes français}, Paris 1801. --- \textsc{Brdl.}}\endgroup), should still have missed many a star of not inconsiderable magnitude, and indeed one finds in the sky, besides those recorded by them, such a great number more of the 6th, 7th, 8th and 9th magnitude that an observer who wished to resolve to determine these as well could find a rich gleaning that would resemble a new harvest. Gladly as I would undertake this useful work myself, all the more must I regret that the observatory here is not provided with the instruments necessary for this undertaking. For although it possesses an excellent mural quadrant, whose value is sufficiently established by
\clearpage\SourceLeaf{448}\HistoricalHead{51}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 2ND PERIOD, GÖTTINGEN 1807---1813.}\HistoricalFoot{}{7*}
\noindent the works of the immortal \textsc{Tobias Mayer}, it is nevertheless not quite suited precisely to this undertaking, since the telescope on it, of only 1\(\frac{1}{4}\) inch aperture\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{In the letters exchanged between \textsc{Gauss} and \textsc{Harding} in May and June 1805 there is talk of replacing the telescope of the quadrant by another with an objective of \(3^1\!/_2\) inches. The latter also seems to have been ordered from \textsc{Dollond} (\textsc{Harding} to \textsc{Gauss}, 20 June 1805); however, the old objective is still on the mural quadrant today. --- \textsc{Brdl}.}\endgroup{} hardly shows stars of the 8th magnitude, and these too only in the clearest air; one knows how seldom the atmosphere in our regions is in such a state. ---

»Meanwhile I have done what this quadrant makes possible for me, and have sought to determine more closely those stars of the sixth and seventh magnitude, hitherto passed over, that I came across in my searches in the sky. The following small catalogue contains those that are located on the four sheets belonging to the first installment of my celestial atlas. To the owners of these charts it might perhaps be agreeable to learn the more exact position of these stars even earlier than I shall be able to make it known in the preliminary report to this atlas, and therefore I take the liberty of asking you for a place in the Mon. Cor. for them. If you approve, I shall soon submit for the same purpose a similar small catalogue of such stars as are located on the sheets of the second installment, which appeared a short time ago. The stars of this catalogue have almost all been observed four to five times, only a few once«\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{At this point it may be mentioned that \textsc{Auwers} has newly reduced the observations of \textsc{Tobias Mayer} at the mural quadrant for the compilation of his star catalogue (\textsc{Auwers}, \textit{Tobias Mayers Sternverzeichnis nach den Beobachtungen auf der Göttinger Sternwarte in den Jahren 1756 bis 1760}, Leipzig 1894).}\endgroup.

Several of these observations were made by \textsc{Gauss}, in particular those in the months of March to June 1811, during which time \textsc{Harding} was in Paris in order to fill the gaps in his star charts, since he had received for this purpose a gift of 4000 francs from the King of Westphalia\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Cf. the letters of \textsc{Gauss} to \textsc{Olbers} of 24 October 1810, of \textsc{Olbers} to \textsc{Bessel} of 15 September 1810, \textsc{Gauss} to \textsc{Bessel} of 21 October 1810 and \textsc{Gauss} to \textsc{Schumacher} of 10 March 1811.}\endgroup.

Besides these, the major planets, the moon, Vesta and occasionally also Ceres were observed at the mural quadrant, Vesta indeed frequently by \textsc{Gauss}. Of all these observations, however, only those of Vesta seem to have been published, and these too not completely. Individual observations
\clearpage\SourceLeaf{449}\HistoricalHead{52}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent also come from \textsc{Schumacher} (1809), \textsc{Bessel} (1810), \textsc{Gerling} (1810---1813), and \textsc{Wachter} (1811); besides those named, the names of \textsc{Tiarks} (1808), \textsc{Nicolai}, \textsc{Seeber} (1811), \textsc{Encke}, \textsc{Hanbury}, \textsc{Wachter} (1813), \textsc{Möbius} (1814), \textsc{Tittel} (1815), \textsc{Westphal} (1816), \textsc{Dirksen}, \textsc{Merian} (1817), \textsc{Posselt} (1817--1818) may also be mentioned on this occasion, who stayed in Göttingen as pupils of \textsc{Gauss}.

Apart from Vesta, Ceres could be observed at the mural quadrant only under quite especially favorable conditions, and the other small planets not at all, because the telescope was too weak in light. \textsc{Gauss} still complains of this in the letter to \textsc{Olbers} of 20 June 1814 in the following words: »I shall probably have to postpone the serious observation of sunspots after all . . . . At the mural quadrant nothing \textls[120]{worthwhile} can be done. The small spot that I observed often last week I could not see at all with the wretched telescope of the quadrant; also the time is always too short to observe both limbs and the spot with proper accuracy during the transit. It is true that I could use the circle in more than one way for determinations of declination; but observations and calculations take away \textls[120]{far} too much time in doing so, and yet the result cannot by far have the degree of accuracy that the heliometer\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{\textsc{Gauss} had received one in this year (1814); cf. Werke XI 1, S. 290 as well as further below. --- \textsc{Brdl}.}\endgroup) gives.«

The \textsc{Selthon} clock served as the main clock; it is a gift of \textsc{Georg} III., King of Great Britain and Elector of Hannover, and has been in use since the year 1770 (letter to \textsc{Bessel} of 12 May 1820). It still runs today and stands in the observatory in the eastern meridian room\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{\textsc{Gauss} praises this clock in the reports to the Curatorium 1816 (Werke XI 1, S. 295 and 310), as well as in the Gött. Gel. Anz. of August 1818 (Werke VI, S. 413), but later, in the letter to \textsc{Olbers} of 23 August 1819, as well as in the above-mentioned letter to \textsc{Bessel}, shows himself highly dissatisfied with it; cf. also below: 6th period, \textsc{Reichenbach} instruments.}\endgroup). On the first page of the second volume of the \textit{Diary of the Observatory} there is a »Register of the correction and rate of the clocks« written in \textsc{Gauss}'s hand; it concerns the \textsc{Shelton} regulator and a chronometer not further specified, probably the \textsc{Berthoud} one. The register covers the period from August 1812 to April 1818. For the correction of the transit times observed at the mural quadrant for azimuth and inclination of the
\clearpage\SourceLeaf{450}\HistoricalHead{53}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 2ND PERIOD, GÖTTINGEN 1807—1813.}
\noindent quadrant, there is on the first page of the \textit{Diary of the Observatory} a table »valid from 1808 Nov. to 1810 Jan.« in \textsc{Gauss}'s hand and a later one »valid from May to 1810 Sept.« entered by \textsc{Harding}.

\textsc{Gauss} attached great value to time determination by corresponding altitudes of the sun; according to the \textit{Diary}, such observations can be ascertained, e.g., for the period Nov. 1808 to Jan. 1813 on no fewer than 212 days.

In general the sextant was an instrument that \textsc{Gauss} liked to use; he had indeed already observed with it in Braunschweig and devoted special care to obtaining observations with it as sharp as possible. He determined the place of the comet 1811 I on a number of days by distances from two or more stars (Werke VI, S. 335).

\textsc{Gauss} also spent many an hour determining the altitude and azimuth of terrestrial objects »by distances from the true sun and the sun reflected in the mercury horizon«\textsuperscript{1})\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Letter of \textsc{Gauss} to \textsc{Olbers} of 19 April 1808.}\endgroup{}. He intended, with \textsc{Harding}, »to use small excursions and pleasure trips also for covering the region of Göttingen with triangles«\textsuperscript{1}).

In this connection the following entry in \textsc{Gauss}'s hand in the \textit{Diary of the Observatory} of 20 September 1811 may also be mentioned:

»Professor \textsc{Harding} drove today to the Meissner, taking with him the \textsc{Berthoud} chronometer, his \textsc{Troughton} sextant and my glass horizon. The intention was to give powder signals there, which I was to observe here, Mr. v. \textsc{Lindenau} on the Seeberg and Mr. \textsc{Pabst} on the Inselberg. According to the agreement, Professor \textsc{Harding} was to give 5 signals this evening, at \(9^{\mathrm{h}}\,30^{\mathrm{m}}\), \(9^{\mathrm{h}}\,35^{\mathrm{m}}\), \(9^{\mathrm{h}}\,40^{\mathrm{m}}\), \(9^{\mathrm{h}}\,45^{\mathrm{m}}\), \(9^{\mathrm{h}}\,50^{\mathrm{m}}\) mean Göttingen time. I had the pleasure of observing them with the naked eye at the \textsc{Shelton} clock as follows . . . . . .«

In 1808 \textsc{Gauss} bought a new sextant from the possession of Dr. \textsc{Heinecken} in Bremen, as he writes in the already mentioned letter to \textsc{Olbers}\textsuperscript{1}).

In October 1810 he traveled to Gotha for a chronometric determination of longitude.

Ring-micrometer observations of the planets Ceres, Pallas, Juno, Vesta and some comets are likewise recorded in the \textit{Diary of the Observatory},
\clearpage\SourceLeaf{451}\HistoricalHead{54}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent most of which are due to \textsc{Gauss}; they appear not all to have been published (cf. Werke XI, 1). The same holds for occultations of stars and eclipses of Jupiter's moons.

\textsc{Harding} is known as an occasional observer of variable stars; his notes on this are also found in the said \textit{Diary.}

In the letter to \textsc{Olbers} of 5 January 1808 (above S. 49) \textsc{Gauss} complains that no eyepiece suitable for ring-micrometer observation was available, from which it follows that for these observations he used the edge of the field of view; cf. above S. 33.

For the rest, \textsc{Gauss}'s time in this period (1808---1813) was taken up by the printing of the \textit{Theoria motus} (published 1809) and by his extensive investigations on the perturbations of Pallas (see the second section of this essay, theoretical astronomy); in July 1813 he completed his calculation of the general perturbations of Pallas.

Yet he also occupied himself with a number of problems of spherical astronomy, and the following papers appeared:

\textit{Methodus peculiaris elevationem poli determinandi} (1808, Werke VI, S. 37).

\textit{Über eine Aufgabe der sphärischen Astronomie} (1808, Werke VI, S. 129).

\textit{Tafeln für die Mittagsverbesserung} (1811, Werke VI, S. 166).

\textit{Tafeln für die Sonnenkoordinaten} (1812, Werke VI, S. 172),

\noindent as well as the tables computed by him already earlier,

\textit{Tafeln der Nutation und Aberration} (1808, Werke VI, S. 123).

\textsc{Gauss} complains in his letters to \textsc{Bessel} (7 January 1810) and to \textsc{Olbers} (beginning of April 1810) about his state of mind in the winter of 1809---10, which allowed no real desire for scientific work to arise in him. He had lost his wife in October 1809 and his son \textsc{Louis} in March 1810; in August 1810 he married again, \textsc{Minna Waldeck}, the youngest daughter of Court Councilor \textsc{Waldeck}.

\bigskip\bigskip\Needspace{6\baselineskip}
\clearpage\endgroup

\GaussFitTablestrue
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-451b}{}\HistoricalHead{54}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\begin{center}3. \textls[120]{(second Göttingen) period}, \textls[120]{1813---1816}.\end{center}

The second period of \textsc{Gauss}'s astronomical activity at Göttingen is ushered in by the arrival of two new instruments ordered from \textsc{Reichenbach}, the repeating circle and the repeating theodolite. The repetition
\clearpage\SourceLeaf{452}\HistoricalHead{55}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 3RD PERIOD, GÖTTINGEN 1813---1816.}
\noindent or reiteration method was first proposed around 1752 by \textsc{Tobias Mayer}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup{}, who also proposed it for a nautical reflecting instrument\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup{}; \textsc{Borda} was the first to have such an instrument made, around 1775, by \textsc{Le Noir} in Paris\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\textsc{Joh. A. Repsold}, \textit{Zur Geschichte der astronomischen Messwerkzeuge}, Volume 1, S. 77 and Figures 122---124.}\endgroup. Soon, however, the mirrors were omitted and two separate telescopes were attached\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Ibid. S. 78 and Fig. 125.}\endgroup. With such an instrument one could measure and repeat not only zenith distances but also, as with an ordinary sextant, by inclining the circle, distances in any direction. The name \textsc{Borda} circle was retained even after the mirrors had been dropped. \textsc{Le Noir}'s instruments left much to be desired, and two observers were also needed in using them. v. \textsc{Zach} says about this, following \textsc{Schiegg}'s communications on his survey of Bavaria (M. C., Bd. 10, S. 353, October 1804):

»I had long since expressed the opinion that, if English artists could resolve to make \textsc{Borda} multiplying circles, they would not only build these instruments in a more solid and accurate manner, but would certainly also add a great deal to their perfection. If one compares the works of a \textsc{Le Noir} with those of a \textsc{Ramsden}, \textsc{Troughton}, \textsc{Berge}, \textsc{Carry}, then even the most prejudiced, as well as the most inexperienced observer cannot fail to see what a great difference still prevails in the mechanical work of the artists of these two nations. I was always of the opinion that observations made in the spirit of the \textsc{Mayer}-\textsc{Borda} method ought to have come out much more accurately than I have so far obtained them with \textsc{Le Noir} circles, with so much caution, effort and multiplication; evidently this was chiefly to be ascribed to the imperfections of the instrument, which could only be combated by the most anxious care and by the multitude of observations; but I was also convinced that, if this instrument had come from the hands of a \textsc{Ramsden}, one would very soon have obtained, with much less trouble and with a much smaller number of observations, the exact result which the method of multiplication so precisely promises in theory«, and S. 355---356: »since for the
\clearpage\SourceLeaf{453}\HistoricalHead{56}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent present no \textsc{Borda} circles are to be had from English artists, I have resolved to have such an instrument made for me by German artists who have worked for a long time in England, especially with \textsc{Ramsden}. There was no choice to be made here; I therefore ordered such a circle from the skillful and most honorably known mechanic \textsc{Baumann} in Stuttgart, and I expect this instrument, which is near its completion, shortly. . . . . .

»Germany now counts yet another skillful artist, a pupil of \textsc{Ramsden}. From the May issue of the M.\,C. 1804, S. 377 our readers have already learned what the art of the artillery captain \textsc{Reichenbach} in Munich is capable of achieving: everything that is stated and documented there about his instruments, and in the letter of Prof. \textsc{Schiegg} printed in the previous issue about his \textsc{Borda} circle, surpasses everything that has so far come to our knowledge about the capability of instruments of this kind. How far the observations of Professor \textsc{Schiegg} leave behind those made with \textsc{Le Noir} circles!«

Accordingly, then, \textsc{Reichenbach}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Page 99/109 and Figures 141 a and \SourceUncertain{b}{b.} in the work of \textsc{Repsold} cited on the preceding page.}\endgroup{} was also already building such circles at that time; \textsc{Gauss} ordered one in the year 1811 and received it at the end of 1812. It \SourceUncertain{is}{is,} described by him in the G.\,G.\,A. of 1813, May (Werke VI, S. 365). Further details are given by \textsc{Gauss} in \textsc{Lindenau} and \textsc{Bohnenberger}'s Zeitschrift für Astronomie, Volume V, March-April 1818 (Werke VI, S. 404). To \textsc{Olbers} he writes the following in the letter of 8 April 1813: »The most interesting thing I can report to you of Göttingen astronomy is the acquisition of two \textsc{Reichenbach} instruments, a 12-inch circle and an 8-inch theodolite. You know the Paris 3-foot circle, so I need not tell you that these are true marvels. The circle (price 830 gulden) arrived at the end of November, the theodolite (price 400 gulden) in the middle of January. But apart from the measurement of some terrestrial angles I was not able to observe with the circle before the middle of March. First, the main spirit level had been damaged in transport, and \textsc{Reichenbach} had first to send another. Then it turned out that our observatory was nowhere firm enough for the delicate instrument, and I first had to have a
\clearpage\SourceLeaf{454}\HistoricalHead{57}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 3RD PERIOD, GÖTTINGEN 1813—1816.}\HistoricalFoot{XI\,2 Abh.~3.}{8}
\noindent special foundation built, where, however, I command only the northern meridian. Bad weather then caused new delay, and then \textsc{Harding} first had to acquire some practice in setting the spirit level. For some weeks now, however, I have made some fine observations. In 5 nights I have observed the pole star in its lower culmination. Here.the results for the polar altitude\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup):
\begin{center}
\begin{tabular}{@{}r@{\ }r@{\ }r@{\quad}l@{\ }c@{\ }r@{\ }l@{\qquad}c@{}}
[1813] & March & 20. & \(51^0\,31'\,54\overset{\prime\prime}{,}86\) & \(=\) & 10 & obss. & \\
 & » & 22. & \(51^0\,31'\,55\overset{\prime\prime}{,}74\) & \(=\) & 18 & \quad» & Mean of 82\\
 & » & 26. & \(51^0\,31'\,57\overset{\prime\prime}{,}40\) & \(=\) & 18 & \quad» & observations\\
 & » & 31. & \(51^0\,31'\,56\overset{\prime\prime}{,}25\) & \(=\) & 18 & \quad» & \(51^0\,31'\,56\overset{\prime\prime}{,}25\)\\
 & April & 3. & \(51^0\,31'\,56\overset{\prime\prime}{,}39\) & \(=\) & 18 & \quad» & \\
\end{tabular}
\end{center}
Here the distance of the pole star from the north pole for 1812 was assumed \(=1^0\,41'\,41\overset{\prime\prime}{,}74\). Your statement, communicated to me just at the right moment, is however
\begin{center}
\begin{tabular}{@{}l@{\quad}r@{\quad}l@{}}
Paris & .\ .\ .\ .\ .\ .\ .\ . & \(1^0\,41'\,41\overset{\prime\prime}{,}19\)\\
Greenwich & .\ .\ .\ .\ .\ . & \(1^0\,41'\,41\overset{\prime\prime}{,}00\)\\
\hspace*{2.5em}» & .\ .\ .\ .\ .\ .\ . & \(1^0\,41'\,41\overset{\prime\prime}{,}60\).\\
\end{tabular}
\end{center}
If I therefore take \(1^0\,41'\,41\overset{\prime\prime}{,}26\), the polar altitude of Göttingen becomes \(51^0\,31'\,55\overset{\prime\prime}{,}77\); from this \(0\overset{\prime\prime}{,}16\) is still to be subtracted as reduction to the center of the observatory, thus:
\begin{center}
Polar altitude of the Göttingen observatory \(51^0\,31'\,55\overset{\prime\prime}{,}61\),\\
greater by \(1\overset{\prime\prime}{,}61\) than \textsc{Mayer}'s determination.
\end{center}
Before that I had also observed:
\begin{center}
\begin{tabular}{@{}r@{\ }r@{\quad}l@{\ \ }p{0.55\textwidth}@{}}
 & & \multicolumn{2}{@{}l@{}}{Polar altitude (of the place where the circle stands)}\\
March & 14. & \(51^0\,31'\,56\overset{\prime\prime}{,}57\) & from 4 altitudes of the pole star outside the culmination, where the declination had little influence,\\
» & 15. & \(51^0\,31'\,56\overset{\prime\prime}{,}14\) & from 4 altitudes of \(\beta\) Cephei in the lower culmination,\\
» & 17. & \(51^0\,31'\,54\overset{\prime\prime}{,}77\) & from 6 altitudes ditto,\\
\cline{3-3}
 & & \(51^0\,31'\,55''68\) & only \(0\overset{\prime\prime}{,}09\) smaller than the above determination.\\
\end{tabular}
\end{center}
What an instrument such a circle is! The theodolite is an equally
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{These are also in the Handbuch Ba, S. 25 and are printed with slight changes in the G.\,G.\,A. 1813, S. 747 (Werke VI, S. 366). — \textsc{Brdl.}}\endgroup
\clearpage\SourceLeaf{455}\HistoricalHead{58}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent great masterpiece. With it I determine single seconds. I am waiting with impatience for the time when the pole star can be observed in the upper culmination. By day, according to my trial, it is not possible, but of course one could not demand this of a telescope of 16 lines, however fine it may be.«

In the same sense he wrote briefly about this to \textsc{Schumacher} on 3 March 1813. The entry in the \textit{Tagebuch der Sternwarte} relating to both instruments reads:

1812, Nov.\ 26.\quad »Today the repeating circle, ordered more than a year ago from \textsc{Reichenbach} in Munich, finally arrived. The two spirit levels are not yet in a state ready for observation, since they have too much air; one tube also has a crack at the end. \textsc{Reichenbach} has therefore been written to.«

1813, January 13.\quad »Arrival of the \textsc{Reichenbach} theodolite.«

1813, January 14.\quad »On account of the measurements to be made in future with the theodolite at the observatory, the center of the building was determined by a small pit in one of the stone slabs. It is the slab whose north corner adjoins the eastern end of the stair opening. On this slab the center of the building is at the following distances:

\medskip
\noindent\begin{minipage}[c]{0.66\textwidth}\centering
\begin{tabular}{@{}c@{\quad}c@{\quad}l@{}l@{\qquad}c@{\qquad}c@{\qquad}l@{\ \ }l@{}}
from & the & \multicolumn{2}{l}{SW edge\ \ of the\ \ plate} & & & $335\frac{1}{2}$ & mm\\[2pt]
» & » & NW- & \ » & » & » & $235\frac{1}{2}$ & »\\[2pt]
» & » & NE- & \ » & » & » & 228 & »\\[2pt]
» & » & SE- & \ » & » & » & 328 & »
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{0.3\textwidth}\centering
\begin{tikzpicture}[scale=0.9]
\draw[line width=1pt] (0,0) -- (1.4,-1.25) -- (0.15,-2.65) -- (-1.3,-1.3) -- cycle;
\draw[line width=0.8pt] (-0.07,-0.95) circle (0.2);
\draw[line width=0.8pt] (-0.07,-0.95) circle (0.11);
\fill (-0.07,-0.95) circle (0.04);
\node[above] at (0,0) {\textsf{\textit{N}}};
\node[left] at (-1.3,-1.3) {\textsf{\textit{W}}};
\node[right] at (1.4,-1.25) {\textsf{\textit{E}}};
\node[below] at (0.15,-2.65) {\textsf{\textit{S}}};
\end{tikzpicture}
\end{minipage}
\medskip

1813, February 14.\quad »Arrival of the small box with the new spirit levels.«

At present (since 1899) the repetition circle is in the geophysical institute on the Hainberg, the theodolite still at the observatory in Göttingen.

The arrival of the said instruments caused \textsc{Gauss} now to develop a livelier observing activity. Here too his endeavor was directed less toward collecting an extensive body of observational material than toward bringing the individual observations to the most perfect degree
\clearpage\SourceLeaf{456}\HistoricalHead{59}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 3RD PERIOD, GÖTTINGEN 1813---1816.}\HistoricalFoot{}{8*}
\noindent of sharpness. Hence his attention was directed especially to the exact investigation and testing of the instruments and methods of observation. In the \textit{Tagebuch der Sternwarte} the newly acquired instruments come to the fore from this time on, and almost all entries come from \textsc{Gauss}'s hand. The mural quadrant is mentioned less frequently; it appears, however, that the observations of \textsc{Harding} were for the most part no longer entered at all in the \textit{Tagebuch der Sternwarte}, so that an overview of the entire observing activity at the observatory cannot be obtained from it. For time determination, as before, corresponding altitudes of the sun also served.

The first observations with the \textsc{Reichenbach} repetition circle (cf. the letter to \textsc{Olbers} printed on S. 56---58) concern the determination of the polar altitude from the pole star at lower culmination in March and April 1813, which showed extraordinarily well-agreeing results. The uncertainty that could arise from a correction of the declination of the star \textsc{Gauss} intended to eliminate later by observing the upper culmination, which, however, he only came to in January 1815 (letter to \textsc{Olbers} of 7 January 1815 and to \textsc{Bessel} of 30 January 1815).

\textsc{Gauss}'s further investigations with the \textsc{Reichenbach} »\textsc{Borda} circle«, as well as with the \textsc{Repsold} and \textsc{Reichenbach} meridian circles acquired later, stand under the influence of a constant correspondence with \textsc{Bessel} going into details. Already in a letter to \textsc{Gauss} of 18 March 1808 \textsc{Bessel} had reported on his treatment, carried out with unsurpassable thoroughness,\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnote[1]{\textit{Fundamenta astronomiae p. a. 1755 ex observationibus incomparabilis J. Bradley deducta}, Königsberg 1818.}\endgroup{} of the \textsc{Bradley} observations at the mural quadrant, out of which, among other things, his investigations on refraction, precession and nutation, which became so famous, have grown.

From the observations of \textsc{Maskelyne} (1790---1799) and of \textsc{Piazzi} (1792---1803) striking irregularities resulted in the values of the obliquity of the ecliptic, in that the determinations from the summer solstices deviated constantly from those from the winter solstices\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnote[2]{v. \textsc{Zach} reports on this M. C. XVI, 1807 September, S. 124 ff.}\endgroup. On average
\clearpage\SourceLeaf{457}\HistoricalHead{60}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent\textsc{Maskelyne}'s observations gave from the summer solstices a value larger by \(4\overset{\prime\prime}{,}6\) than from the winter solstices, with the exception of the year 1798. \textsc{Piazzi} too found a difference in the same sense, but much larger, namely \(8\overset{\prime\prime}{,}3\). Meanwhile considerable jumps appeared in the observations, which did not allow any definite law to be recognized. One searched in vain for an explanation of this remarkable phenomenon. Other observers also came to a different result. \textsc{Piazzi} expressed the conjecture that the cause of this phenomenon might be sought in atmospheric conditions (M. C. Bd. XVI, S. 129).

\textsc{Bessel} writes about this already from Lilienthal\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Bessel} had moved at the beginning of 1806, as successor to \textsc{Harding}, to the Lilienthal observatory of the magistrate \textsc{Schroeter}.}\endgroup{} in a letter to \textsc{Gauss} of 20 July 1808: »I am now of the opinion, prompted by the \textsc{Bradley} observations, that the differences between the obliquities of the ecliptic which one finds from the two solstices are only apparent, and that one comes nearer to the truth if one takes not the summer solstice alone but the mean of both. I find for example\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{From \textsc{Bradley}'s observations. --- \textsc{Brdl}.}\endgroup{} for 1 January 1755:
\begin{center}\begin{tabular}{l@{\quad}l}
from 7 summer solstices & \(23^0\,28'\,15\overset{\prime\prime}{,}59\)\\
from 8 winter solstices & \(23^0\,28'\,15\overset{\prime\prime}{,}27.\)
\end{tabular}\end{center}
\noindent At both solstices there occur some that depart \(2''\) from the mean, so that the difference of \(0\overset{\prime\prime}{,}32\) actually means nothing. The difference of my refractions from \textsc{Bradley}'s is not (at least for these altitudes) of importance, and it can by no means explain why \textsc{Maskelyne} now finds other results with the same instrument; to me this seems to furnish a proof of the mortality of mural quadrants. To be sure, in order to gain acceptance for my opinion, one must assume that the differences which \textsc{Piazzi} finds stem in part from an incorrect assumption of the polar altitude, but those found by French astronomers from the poor condition of the instruments used by them. It could, e.g., be \textls[120]{possible} that the \textsc{Borda} circles, perhaps because of a springiness, or because of the lost motion of a screw, gave all zenith distances
\clearpage\SourceLeaf{458}\HistoricalHead{61}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 3RD PERIOD, GÖTTINGEN 1813---1816.}
\noindent too small by a few seconds, and that these errors, which in the \textls[120]{differences} between the two solstices are \textls[120]{quadrupled}, contained the real solution of the riddle. I have found errors in astronomical instruments which perhaps lie still more hidden, and of which I cannot tell you today, for lack of time. Meanwhile this conjecture perhaps deserves that one pay attention to it; but in order to decide the question I shall probably order a circle myself from \textsc{Reichenbach}, who is said to work excellently and relatively cheaply.« He found the opportunity to make observations on this himself after he had been called to Königsberg (May 1810) to build and take over the new observatory there. His first attempt to determine the winter solstice of 1813 with the 25\,inch meridian circle by \textsc{Cary} failed because the readings, owing to the effect of the sun's heat, deviated by up to \(10''\), for which reason he procured a kind of screen against the action of the sun\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Letter to \textsc{Gauss} of 30 December 1813.}\endgroup.

\textsc{Gauss} too was attracted by the problem of finding an explanation for these discrepancies; having already, as stated above, determined the polar altitude from the pole star, he determined the obliquity of the ecliptic from observations of the sun at the \textsc{Reichenbach} repetition circle during the summer and winter solstice of 1813, for which he had in the meantime carried out many careful preliminary investigations with the circle. The reductions of the first summer observations carried out in the \textit{Tagebuch der Sternwarte} gave\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{From the reduction of the observations carried out in the \textit{Tagebuch der Sternwarte} it does not, to be sure, follow with certainty whether these are the final values.}\endgroup:
\begin{center}
\begin{tabular}{@{}llr@{\quad}r@{\qquad\qquad}lr@{\quad}r@{}}
1813 & June & 18. & \(23^0\,27'\,52\overset{\prime\prime}{,}09\) & June & 26. & \(23^0\,27'\,47\overset{\prime\prime}{,}56\)\\
 & & 19. & 52,23 & & 27. & 52,82\\
 & & 23. & 52,78 & & 29. & 52,78\\
 & & 25. & 52,18 & & 30. & 49,73.
\end{tabular}
\end{center}

He then writes to \textsc{Olbers} on 2 July 1813: “The results of my first observations of the pole star made with the \textsc{Reichenbach} circle\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{See also above S. 57. --- \textsc{Brdl}.}\endgroup\ you will have read in No. 75 of our Gel. Anzeigen\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{Werke VI, S. \SourceUncertain{366}{368}. --- \textsc{Brdl}.}\endgroup\ .\ .\ .\ .\ .\ .\ .\ Recently I have, with the circle, observed the solstice.
\clearpage\SourceLeaf{459}\HistoricalHead{62}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent It is strange, though, that from these observations too, taking as basis the polar altitude determined from \(\alpha\) Ursae min., the obliquity of the ecliptic follows roughly as Mr. v. \textsc{Zach} found it from the summer solstices, about \(6''\) greater than one usually assumes it on average. I shall, however, not lay weight on my observations until they have acquired their independence, that is, until I have at least also observed the upper culmination of the pole star and the winter solstice. It is strange, though, with this phenomenon. Every negligence of the observer acts in this direction: if the plane of the instrument is not properly vertical, or the line of sight is not properly adjusted, or the observation is made too far from the vertical thread, or if in reducing the zenith distances to those at culmination one neglects the terms of the 4th order. But none of this applies to the observations here. \textsc{Bessel}, it is true, finds summer and winter solstices in agreement from \textsc{Bradley}'s observations, but mural quadrants can hardly decide anything in so delicate an investigation. If the fact were certain and independent of refraction, one would have to conclude that the center of gravity of the sun lies about \(\tfrac{1}{360}\) of the solar diameter below the center of the sun, a very easily possible thing if the sun consists to any extent of heterogeneous parts\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{In the letter to \textsc{Olbers} of 13 September 1813 \textsc{Gauss} seems to abandon this conjecture again, because otherwise the values of the longitude of the node of Mercury's orbit following from the transits of Mercury would also have to show differences; in a letter to \textsc{Olbers} of May 1819, printed further below, however, he comes back to it. --- Cf. also Werke VI, S. 395---396. --- \textsc{Brdl.}}\endgroup. What disclosures might not a \textsc{Reichenbach} circle in the southern hemisphere be able to yield!”

On his winter observations he then reports to \textsc{Olbers} on 20 January 1814: “The winter solstice has given me a greatest declination of the sun smaller by \(14''\) than the summer solstice; the observations agree excellently among themselves. If this lies in the instrument, I can only attribute it to the sun's \textls[120]{heat}, which next summer I shall try to keep entirely away from the instrument; it is always strange that the influence is so constant. In \textsc{Zach}'s observations, between ourselves, I suspect that part of the differences lies in the fact that he has not made the line of sight of the telescope
\clearpage\SourceLeaf{460}\HistoricalHead{63}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 3RD PERIOD, GÖTTINGEN 1813---1816.}
\noindent parallel with the plane of the instrument; I conclude this from remarks of Mr. v. \textsc{Lindenau}, according to which \textsc{Zach} is under the error that this adjustment is not necessary in astronomical observations; on my circle, as I received it, the correction was \textls[120]{large}, and that v. \textsc{Zach}'s circle also requires a considerable correction seems probable to me from the fact that he has found the declination of \(\alpha\) Bootis \(5''\) greater than \textsc{Pond}.”

To which \textsc{Olbers} replies on 26 February: “The solstices are a peculiar matter, though I am still inclined to believe that the winter and summer obliquities of the ecliptic are equal. Still less do I believe with \textsc{Lindenau} in a difference between the southern and northern inclinations of the planetary orbits, independent of the perturbations. The differing temperature of individual parts of our measuring instruments will, I fear, always set limits above all to observations of the sun. --- In Paris, with the \textsc{Reichenbach} circle, at first one could not manage the observations of the sun at all, until all rays that did not fall on the objective were kept off as far as possible. But can all particular heating of individual parts of the instrument really be avoided entirely?”

If \(z_s\) and \(z_w\) denote the zenith distances of the sun at the summer and winter solstice, \(\varphi\) the polar altitude and \(\varepsilon\) the obliquity of the ecliptic, then, as is well known,
\[
\begin{aligned}
z_s&=\varphi-\varepsilon\\
z_w&=\varphi+\varepsilon,
\end{aligned}
\]
\noindent so that the observations of the sun alone yield \(\varphi\) and \(\varepsilon\). But if one put for \(\varphi\) the value found from observations of fixed stars, especially of the pole star, the difference in \(\varepsilon\) mentioned above resulted. Hence \textsc{Gauss} writes to \textsc{Bessel} on 18 (28?) May 1814: “Time is too short for me today to talk with you about some matters concerning the repeating circle. My observations too give the summer obliquity greater than the winter obliquity, or, if you prefer, the sun always (even at the equinoxes) gives the polar altitude smaller than the pole star does. If the fact were certain and independent of refraction, it would follow that the center of gravity of the sun does not coincide with the center\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{See also S. 62.}\endgroup; but I do not trust the
\clearpage\SourceLeaf{461}\HistoricalHead{64}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent observations as long as the parts of the instrument are constantly affected by the sun's heat. Do give me a short description of your screen. It is always strange that the effect should be so uniformly in one direction; but of my observations at least I can assure you that other sources of error which would likewise always act in this direction (e.g. nonparallelism of the line of sight with the plane, biquadratic part of the reduction to culmination) are excluded. But more of this another time.”

The clarification of this circumstance occupied \textsc{Gauss} (and others) for several years and gave him occasion to occupy himself also with the theory of refraction, all the more so as the determinations of the polar altitude from fixed stars also showed differences; thus he writes to \textsc{Olbers} on 23 April 1814: “It is strange that our circle, also by means of fixed stars on the south side of the zenith, if I adopt their declinations according to \textsc{Pond}, gives a few seconds less for the polar altitude than the pole star. \(\alpha\) Orionis, \(\alpha\) Canis min. and \(\alpha\) Leonis gave, in good agreement, \(51^0\,31'\,52\overset{\prime\prime}{,}5\), the pole star \(51^0\,31'\,55\overset{\prime\prime}{,}5\) (sun in summer about \(49''\), in winter \(51''\)). I shall soon begin to make a series of observations in order to derive the refraction independently of other people's determinations. There still seems to be a gleaning to be had here. That \textsc{Bessel} holds only to \textsc{Mariotte}'s law, without taking account of the decrease of heat, which is after all an undoubted fact, does not entirely please me.”

In the letter to \textsc{Olbers} of 31 December 1814 \textsc{Gauss} says that he has “now fitted a very suitable screen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Likewise in the letter to \textsc{Bessel} of 30 January 1815, as well as Werke VI, S. 383---384.}\endgroup{} by which all light except that falling on the objective is completely kept off.” But the result remained exactly the old one and was further confirmed, according to a further letter to \textsc{Olbers} of 7 January 1815.

\textsc{Reichenbach}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Letter from \textsc{Gauss} to-\textsc{Olbers} of 27 November 1815.}\endgroup{} thought that the flexure of the telescope could have a noticeable influence on the observations; \textsc{Gauss} made corresponding investigations by attaching a weight\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Cf. Werke VI, S. 400.}\endgroup; but by this too at most a part of the difference could be explained (cf. the letters
\clearpage\SourceLeaf{462}\HistoricalHead{65}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 3RD PERIOD, GÖTTINGEN 1813—1816.}\HistoricalFoot{XI\,2 Abh.~3.}{9}
\noindent to \textsc{Olbers} of 15 February and 28 April, as well as to \textsc{Bessel} of 5 September, printed S. 67, and the letter from \textsc{Bessel} to \textsc{Olbers} of 25 June 1817.)

On the other hand \textsc{Bessel}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. also \textit{Auszüge aus mehreren Briefen des H. Prof. Bessel} \ .\ .\ .\ .\ .\ . Zeitschrift für Astronomie, 1. Bd., S. 161 (\textsc{Bessel}'s Werke III, S. 297) and 2. Bd., S. 130 (not reprinted in the Werke).}\endgroup{} holds, in his letter to \textsc{Gauss} of 16 February 1815, that according to his rigorous reductions, especially for refraction, the observations of \textsc{Bradley}, \textsc{Maskelyne}, \textsc{Piazzi}, \textsc{Pond} and himself yield concordant values of the obliquity from the summer and winter solstices, and he adds: »\textls[120]{Against this \SourceUncertain{stands}{stands} only} the testimony of the repeating circles, and, as I believe, only that of the smaller ones.« In the letter of 17 July 1815 \textsc{Bessel} gives the mean for the mean obliquity from 15 observations of the summer solstice as \(23^0\,27'\,46\overset{\prime\prime}{,}95\) and adds: »Last year I found
\begin{center}
\begin{tabular}{l@{\qquad}r@{\ \ }r@{\ \ }l}
at the time of the summer solstice & \(23^0\) & \(27'\) & \(47\overset{\prime\prime}{,}65\)\\
»\qquad»\qquad»\ \ winter solstice & 23 & 27 & 47,35.
\end{tabular}
\end{center}
\noindent I confess to you that an agreement to within a fraction of a second was not unexpected to me.« \textsc{Bessel}'s later observations also showed agreement. As late as 1 March 1818 he writes to \textsc{Gauss}: »Striking, after all, is the \textls[120]{constancy} of my circle\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Cary}'s. — \textsc{Brdl}.}\endgroup; the greatest difference of \textls[120]{any one} of the eight observed solstices from the mean of all is not even \(0\overset{\prime\prime}{,}4\).«

The discussion between \textsc{Gauss} and \textsc{Bessel} on this question dragged on until the spring of 1818; the observations of both constantly showed the same contradictory results, without anyone succeeding in solving the riddle. \textsc{Gauss} still reports on it frequently to \textsc{Olbers}, while the correspondence with \textsc{Bessel} becomes somewhat sparser. \textsc{Bessel}'s observations gave the same result later on as well.

Here we anticipate the later development of this matter. After \textsc{Gauss}'s observations with the repeating circle at the new observatory had again led to the earlier result, he wrote to \textsc{Olbers} on 2 August 1817: »I am entirely in agreement with your judgment on the absolute accuracy of \textsc{Pond}'s observations. It seems to me that your remark also applies in part to the observations of our \textsc{Bessel}, and it seems to me at least very bold when he holds his polar altitude to be, to within \(0\overset{\prime\prime}{,}25\),
\clearpage\SourceLeaf{463}\HistoricalHead{66}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORK OF GAUSS.}
\noindent reliable. If, instead of saying: I know of no definite error in my instrument that I can demonstrate, we want to say: the instrument has no error whatsoever, then, if the observers with \textsc{Reichenbach} repeating circles now speak in the same tone, we have sharp contradictions and an astronomical schism. In fact my circle continually and decidedly gives the polar altitude from solar observations \(4''\)--\(5''\) smaller than from observations of the North Star, and I am now entirely unable to discover in the instrument a constantly acting cause that would produce a diminution of the zenith distances. (My observations made with the new weight screwed on\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{See S. 64 and elsewhere.}\endgroup{} give from the pole star, 158 observations, polar altitude \(51^0\,31'\,49\overset{\prime\prime}{,}3\); exactly the same is given by the transfer from the old observatory, although there the observations had been made with the slipped-on weight; over 200 solar observations at the solstices give, with \textsc{Carlini}'s obliquity, \(4''\) less, with \textsc{Bessel}'s obliquity \(5\tfrac{1}{2}''\) less.) From the Ofen observations there follows, in the same sense, about half as much, from the Königsberg ones nothing; \textls[120]{one} of the three instruments simply cannot be right without \textls[120]{two} being wrong. In weighing the probability subjective considerations will always exert influence, and indeed very naturally, since one knows one's own instrument best and perceives the impossibility of explaining the differences by this or that cause more vividly in one's own instrument than in another's. It would surely be worth the trouble for a practiced observer with \textsc{Reichenbach} circles to observe the sun and southern circumpolar stars diligently for a year at the Cape. This would perhaps give us much enlightenment. In general the governments are indeed now doing much for astronomy by building observatories; but the equipping of astronomical expeditions has for a considerable time gone entirely out of fashion«, to which \textsc{Olbers} replies on 16 August: »That the observations of our \textsc{Bessel} too, notwithstanding their fine agreement with one another, nevertheless remain doubtful with regard to their absolute accuracy, in this I agree with you completely. You probably already know that \textsc{Littrow} has derived the declination of 23 stars from \textsc{Bessel}'s observations and finds them all about \(3''\) more southerly than the mean of \textsc{Piazzi}, \textsc{Oriani} and \textsc{Pond}, who agree closely with one another. Either
\clearpage\SourceLeaf{464}\HistoricalHead{67}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 3RD PERIOD, GÖTTINGEN 1813---1816.}\HistoricalFoot{}{9*}
\noindent then the instruments of these astronomers all gave the zenith distances too small, or \textsc{Bessel}'s circle all of them too large. Should these differences lie \textls[120]{solely} in errors of the measuring instruments? Or can \textls[120]{something} also depend on the meteorological instruments, the manner of their setting-up and their use in the refraction correction? Could it even be possible that local conditions of the observatories and their surroundings had an influence on the constant of refraction?«

In the autumn of 1817, after \textsc{Gauss} had published a longer article on this subject in the Zeitschrift für Astronomie (Werke VI, S. 393), \textsc{Gauss} and \textsc{Bessel} expressed themselves further on this subject as follows. \textsc{Gauss} writes on 5 September 1817: ». . . . . . thus all my observing is confined to the 12-inch repeating circle. With it I have observed the summer solstice entirely as I wished; earlier I already had a fine series of observations of the lower culmination of the pole star. In all the observations the weight had been removed from the telescope and another screwed onto the alidade circle instead; but in the results this produced no change at all. A noticeable flexure of the telescope therefore does not take place, and the prospect of explaining thereby the much-discussed difference between the circumpolar and solar observations thus falls away. I am entirely unable to point to a cause in the instrument that would necessarily always produce a diminution of the zenith distances. The main points of my observations are the following; a somewhat more detailed account you will soon find in the Zeitschrift. . . . .«

In the letter to \textsc{Olbers} of 2 August 1817 \textsc{Gauss} had remarked that it seemed to him very bold if \textsc{Bessel} held his polar altitude reliable to \(0\overset{\prime\prime}{,}25\) (above, S. 65). \textsc{Olbers} believed he had to inform \textsc{Bessel} confidentially of the content of this letter; he did so on 2 November and added: »You will, dear \textsc{Bessel}, not let anything be noticed of this communication, since I have no permission for it; but I have made it chiefly because it perhaps gives you a hint as to where a silence of \textsc{Gauss} about your latest works, hitherto quite unknown to me, of which you complain, may come from. I would be very sorry if between two men whom I love and honor most and whom, without
\clearpage\SourceLeaf{465}\HistoricalHead{68}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORK OF GAUSS.}
\noindent hesitation, I consider the greatest German astronomers and mathematicians, any lasting coolness should arise.«

Thereupon \textsc{Bessel} wrote to \textsc{Gauss} on 18 November of the same year: »Your letter judges the disputed point \textls[120]{rightly and fairly}. I too do not deny the subjective judgment, insofar, namely, as it does not rest on the presupposition that others who find something different are to blame for this. This presupposition, as I hardly need to assure you, dearest friend, has never been mine when it was a matter of comparing the observations of \textls[120]{yourself}, \textsc{\textls[120]{Pond}} and others with one another or with mine. Of this sin I can declare myself free, even though I am convinced that not \textls[120]{all} observers are able to apply the \textls[120]{proper} caution. --- When at first, as I did not yet know the strong differences of my observations from others, I stated without any further remark that my polar altitude seemed to be correct to within \(0\overset{\prime\prime}{,}25\), this rested only on the perfect harmony among themselves of all the conclusions drawn from \textls[120]{my} observations, as I also believe I indicated. In this harmony among themselves my observations also do \textls[120]{not stand alone}, but they stand beside \textsc{Bradley}'s, and I believe it was not entirely without reason when, in a letter which \textsc{Lindenau}, if I am not mistaken, has had printed\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{See footnote 1) on page 65. --- \textsc{Brdl}.}\endgroup{}, I said that I trust \textls[120]{agreement} rather than \textls[120]{deviation}, and therefore assumed the distances of the two tropics from the equator to be equal. --- Now, however, such strong differences have appeared that we would be very wrong if we wished to rest content. It is not so much a dispute of the observers as a dispute of the instruments; that \textls[120]{these} alone are to blame for the difference is clear when one sees that all small repeating circles, all large ones, and \textsc{Bradley}'s quadrant and my circle form separate classes. Your judgment that the small circles are not to be ranked below the larger ones because they are smaller is indisputable; if I ranked them lower, it was only because those came nearer to agreement. But I also know well that the agreement of two instruments, and still less, then, that of one instrument with an assumed hypothesis, is not \textls[120]{decisive}. --- Time must and will surely clear up the riddles, which cannot be denied.
\clearpage\SourceLeaf{466}\HistoricalHead{69}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 3RD PERIOD, GÖTTINGEN 1813---1816.}
\noindent That your hope regarding the counterweight has been disappointed is to be regretted, since the matter thereby becomes still more complicated. Should \textsc{Bohnenberger} be right, as would not exactly be improbable if a small mobility of the axis really took place, then this, provided I have otherwise understood his remark correctly, could be settled very easily if one read the verniers before each observation or --- but you yourself possess a circle and I none!

»We obviously gain if we test the instruments ever more sharply in certain respects; we shall thereby exclude ever more of the possible sources of error. For this reason I have not shrunk from spending some weeks in order to examine the divisions of my circle \textls[120]{anew}.«

The allusion to \textsc{Bohnenberger} in this letter refers to his conjecture that an eccentricity of the repeating circles caused by the action of gravity could produce the difference\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Bohnenberger}, \textit{Zusatz zu dem Schreiben des Herrn Hofrat Gauss}, Zeitschrift für Astronomie, Bd. 4, July-August 1817, S. 141. --- Cf. also \textit{Auszug aus einem Schreiben des Hrn. Prof. Bessel}, ibid. Bd. 5 (1818), S. 267 (\textsc{Bessel}'s Werke II, S. 8).}\endgroup. This indeed seemed to explain the differences; at least it first established a source of error that might be regarded as their cause. After further careful investigations \textsc{Gauss} writes to \textsc{Bessel} on 25 March 1818: »For the observations of the last winter solstice I have had the clamp on the circle attached on the objective side\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{To test \textsc{Bohnenberger}'s hypothesis. --- \textsc{Brdl.}}\endgroup; the observations are admittedly not numerous, but they do seem to indicate that the circumstance pointed out by \textsc{Bohnenberger} is not without foundation. I give you my observations for your own reduction according to any elements you like, and add only the result which I myself have obtained with \textsc{Carlini}'s refraction and solar tables« . . . . the observations follow . . . . . »With \textsc{Carlini}'s obliquity of the ecliptic, and on the assumption that the zenith distances require the correction \(Q\sin z\) in the old position of the clamp and \(-Q\sin z\) in the new one, my results stand thus:
\begin{center}
\begin{tabular}{@{}l@{\ \ }l@{\quad}r@{}}
Polar altitude & North Star (according to your tables) & \(51^0\,31'\,49\overset{\prime\prime}{,}30-0{,}644\,Q\phantom{{}+d\varepsilon.}\)\\
 & Summer solstice of 1817 & \(45{,}21+0{,}472\,Q+d\varepsilon\phantom{.}\)\\
 & Winter solstice of 1817 & \(48{,}26-0{,}966\,Q-d\varepsilon.\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{467}\HistoricalHead{70}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORK OF GAUSS.}
\noindent My winter solstice of 1814 you have computed yourself, but, as I believe, with other refraction tables. If one might assume that \(Q\) had the same value \textls[120]{then} as in 1817 (the circle, however, has meanwhile been taken apart), the comparison of the two winter solstices seems to give approximately \(Q=2\overset{\prime\prime}{,}5\) (but I shall first have to carry out this calculation exactly). Then the North Star would still give about \(1\frac{1}{2}\) seconds more than the sun. This agrees closely with what \textsc{Oriani} and \textsc{Littrow} have found with three-foot circles.«

The interesting discussion between the two on this subject closes with this letter; only on 1 April 1819 does \textsc{Bessel}, in a letter to \textsc{Gauss}, once more put together his concordant results from 1814 to 1818. In the letter to \textsc{Olbers} of 31 March 1818 \textsc{Gauss} states that his observations of the last winter solstice are favorable to \textsc{Bohnenberger}'s hypothesis, but that this explains only a part of the observed difference in the polar altitude from star and sun altitudes.

\textsc{Bessel}'s now published reduction of \textsc{Bradley}'s observations\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{See footnote 1) on page 59.}\endgroup{} and \textsc{Gauss}'s occupation with the \textsc{Repsold} meridian circle, which had meanwhile (April 1818) arrived in Göttingen, now gave a new and important subject for their exchange, and in the correspondence with \textsc{Olbers} too the question of the solstices, treated for so long, recedes into the background. \textsc{Gauss} now seems also to have given up his observations with the Borda circle. Here, probably for the first time, it happened to him that an investigation begun by him failed, while it was carried through successfully by another party. The reason lay in the deficiency of his instrumental resources, and he may have felt it keenly that his observatory was still far from being so equipped that he could fulfill, in the field of observational astronomy as well, the hopes which the scientific world was accustomed to place in him. In the end, after all, \textsc{Bohnenberger}'s hypothesis had to be regarded as the true reason for the discrepancies\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. on this question also the letters of \textsc{Olbers} to \textsc{Bessel} of 20 April 1820, 2 December 1823 and of \textsc{Bessel} to \textsc{Olbers} of 25 April 1822.}\endgroup{}. \textsc{Gauss} himself expresses this view in the G. G. A., June 1820 (Werke VI,
\clearpage\SourceLeaf{468}\HistoricalHead{71}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 3RD PERIOD, GÖTTINGEN 1813---1816.}
\noindent S. 431), and so does \textsc{Bessel} in an article\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textit{Über die Abweichung der Fixsterne,} submitted on 29 August 1822.}\endgroup{} in \textsc{Bode}'s Astronomisches Jahrbuch für 1825, S. 208.

At about the same time\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{In the \textit{Diary of the Observatory} the day of the arrival of the heliometer is given unambiguously as 23 May 1814, whereas according to the following letter to \textsc{Bessel} it must already have arrived before 18 May. Perhaps the date of this letter is a slip of the pen and should read 28 May.}\endgroup{} as the two \textsc{Reichenbach} repetition instruments arrived, \textsc{Gauss} also received a heliometer\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Cf. also Werke VI, S. 377. It is the first heliometer made by \textsc{Fraunhofer}; it had a single divided objective, whereas \textsc{Dollond} had placed a cut lens in front of the objective proper. Cf. also the letter to \textsc{Bessel} of 13 November 1814.}\endgroup{} from \textsc{Fraunhofer}, which had been ordered more than a year before. He writes about it to \textsc{Bessel} on 18\,(28?) May 1814: “As for smaller things that can already be used at the old observatory, I have meanwhile acquired over the past \(1\frac{1}{2}\) years various valuable pieces, masterly in their kind . . . .\SourceUncertain{,}{;} a few days ago also, from the same institute, a splendid achromatic heliometer, 43 Paris inches focal length, 34 lines aperture. The ingenious artist has given this instrument several peculiar features; particularly important is the arrangement by which the measurements made with it can be multiplied by repetition and thereby made independent of the local imperfections of the screw. The precision of the telescope is uncommonly great. So far I have made only a couple of test observations on terrestrial objects, the sun, Jupiter and the moon. When I set the repetition aside and determined the index error in the ordinary way, the greatest differences \textls[120]{among themselves} amounted to only \(\frac{1}{2}\) second. I look forward especially to the observations of comets and asteroids when they come into the region of well-determined stars. Allow me a question here. Your heliometer rests, I believe, on an equatorial; but you determined the position of the comet of 1811 only by distances from two stars, or the moving comet by various distances from one star. Do you not find it feasible, then, to observe the position angle directly on the instrument? Provided that the graduation on the rotation circle is of sufficient accuracy, one cannot easily err by more than \(3'\) in reading, although there is no vernier and the graduation is only in whole degrees, and at a distance of \(19'\) this can produce an error of only \(1''\).
\clearpage\SourceLeaf{469}\HistoricalHead{72}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORK OF GAUSS.}
\noindent It seems to me that in this way one must also be able to determine the position angle of a double star with much accuracy; only, for this purpose one should not so much bring the two images into coincidence, but rather, with an increased distance of the objective halves, bring the four images onto a straight line. I am thinking of having a parallactic stand made for our heliometer too, also with the intention of facilitating and making possible the finding of smaller stars, or of larger ones in daytime.” An older heliometer was already present at the observatory. In the letter to \textsc{Olbers} of 15 June 1814 \textsc{Gauss} announces the arrival of the heliometer to him as well and remarks on it: “I have never seen a \textsc{Dollond} heliometer; but I believe that these are mostly arranged so that in front of a \textls[120]{complete} achromatic telescope two (non-achromatic) objective halves of considerable focal length are placed, whose distance between centers is measured by scale and vernier; at least the Seeberg heliometer is so according to \textsc{Nicolai}'s description; for he (who had only looked at it superficially) told me yesterday that they seemed to be only plane glasses; the Königsberg one will probably be the same, since it belongs as an accessory to a complete equatorial. Such a heliometer, considered as an optical instrument, can therefore achieve no more than an ordinary telescope of great focal length. In ours there is only \textls[120]{one} cut achromatic objective of 43 Par. inches focal length, 34 lin. aperture, 4 magnifications of 50, 70, 100, 150. This telescope, when the two objective halves are brought together, is of uncommon perfection; I have never seen either the moon or the sun more beautifully. On the moon the corporeality of the mountain regions forces itself upon me \textls[120]{involuntarily}; on the sun there now appear, besides a small spot together with three or four \textls[120]{very} small others near it, inequalities everywhere; in particular I noticed today in the northeast a place very strikingly, which looks just like a whitish little cloud in the orange evening sky soon after sunset; surely you will still be able to perceive it with your fine \textsc{Dollond} after receiving this letter. I have not yet seen Saturn. --- The distance of the centers of the objective halves is measured by revolutions and parts (\(\frac{1}{1000}\) easily read) of an excellently made screw; one revolution amounts to \(56''\). Various determinations of the index error, inferred from large and small objects, celestial and terrestrial,
\clearpage\SourceLeaf{470}\HistoricalHead{73}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 3RD PERIOD, GÖTTINGEN 1813—1816.}\HistoricalFoot{XI\,2 Abh.\ 3.}{10}
\noindent rarely differ by \(\frac{1}{2}\) second. But there should really be no talk of the index error at all, for the instrument is arranged for \textls[120]{repeating}, so that any local inequalities of the screw are entirely eliminated. This afternoon at \(4\frac{1}{2}\) o'clock the distance of the largest spot from the nearest limb was \(5'\,52\overset{\prime\prime}{,}3\). I have arranged observations of the sunspots with \textsc{Nicolai}; he is to observe the right ascensions at the transit instrument, I shall measure the distances from the limb and, to complete them, the declinations, as well as it will go, at the mural quadrant. This is admittedly a poor makeshift; the best would be a filar micrometer on a parallactic machine. Meanwhile I have ordered a parallactic stand for our heliometer in Munich and hope, once I have it, to be able at once to measure the position angles \textls[120]{directly} with considerable sharpness, so that \textls[120]{time} need no longer help in the measuring at all. For the present the heliometer lies only on a wretched stand. What beautiful comet observations I shall then be able to make in future. Just discover one for us soon.”

When \textsc{Olbers} thereupon asked what had become of the \textsc{Dollond} heliometer formerly at the Göttingen observatory, \textsc{Gauss} answers on 7 July 1814: “That in my remark that I had not yet seen a \textsc{Dollond} heliometer I ignored the one you mention, which was indeed purchased for the observatory after \textsc{Kaestner}'s death together with other mostly unusable things, has its reason in the fact that it is neither by \textsc{Dollond} (but by \textsc{Baumann}), nor has it the \textsc{Dollond} arrangement (but the \textsc{Bouguer} one). You can see from the test of it that \textsc{Kaestner} gives that he measured wrongly with it by as much as \(11''\), so that this unwieldy thing achieves hardly as much as a good reflecting sextant. That remark of mine referred only to the fact that I did not know how \textsc{Dollond} arranged his heliometers \textls[120]{after} the invention of achromatic glasses. In the papers on his invention which this artist first gave in the Philosophical Transactions, before the invention of achromatic glasses, he speaks of a threefold arrangement, 1. a cut objective alone, 2. such a one of long focal length in front of a whole ditto of shorter, 3. such a one in front of a reflecting telescope. The \textsc{Fraunhofer} arrangement, to use a cut achromatic objective \textls[120]{alone}, seems
\clearpage\SourceLeaf{471}\HistoricalHead{74}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORK OF GAUSS.}
\noindent not to have been carried out by \textsc{Dollond}; he always seems to place a cut one of long focal length in front of the complete objective. Now I did not know whether \textls[120]{this one} was again achromatic or simple. But \textsc{Nicolai} writes to me today that at the Seeberg observatory there are two \textsc{Dollond} heliometers, of which the one is really achromatic (strangely enough, moreover, of negative focal length or concave; from his data I infer \(-30\) feet). In this way \textsc{Dollond} indeed gains a scale eight times as large as mine has; the reading can therefore be done with the vernier; nevertheless I believe that on mine the extremely excellent screws give, if anything, \textls[120]{greater} accuracy, even without repeating. But the \textsc{Dollond} arrangement indisputably has an important advantage in the greater speed in measuring large angles; with the sun it is always tiresome to make 70 turns, and so with \textbf{very} frequent use the \textsc{Dollond} arrangement may well also have the advantage of greater durability. On the other hand, with it one must lose a great deal as regards seeing, enormously in brightness, probably also in distinctness. At least I suspect that the cut objective at the Seeberg observatory is not quite perfect, since \textsc{Nicolai} remarks that on drawing out the eyepiece tube further, images that previously touched separate, as was noticed long ago with the ordinary glasses (though with convex objectives in the opposite sense), about which \textsc{Kaestner} too, who judged \textsc{Lalande}'s correct prescriptions quite wrongly, writes at great length and breadth. With our heliometer this phenomenon does not occur. But I see that I myself am going on at length and breadth and can only tire you.”

\textsc{Gauss}, however, soon complained of the poor mounting of the heliometer; he had no usable stand for it and applied for the purchase of one in a submission to the Ministry of May 1814, in which he expresses himself as follows:

»I must most humbly report to Your Excellencies that a few days ago there arrived from Munich, ordered already a year and a half ago from the Royal Bavarian Councilor of Salt Works \textsc{von Reichenbach} --- who, as is well known, has established there, in association with Privy Councilor \textsc{von Utzschneider} and the optician \textsc{Fraunhofer}, an institute for the manufacture of astronomical and optical instruments that has become famous through admirable works --- for the
\clearpage\SourceLeaf{472}\HistoricalHead{75}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 3RD PERIOD, GÖTTINGEN 1813---1816.}\HistoricalFoot{}{10*}
\noindent local observatory, a \textls[120]{heliometer}. The circumstances of this order are as follows.

»In the year 1810, when a special fund had been established for the local university institutions, 1750 francs of it were assigned annually to the observatory. The current expenses, including my lodging allowance, which was charged to it, absorbed about half of this. The most appropriate use of the surplus seemed to me to be to prepare with it the future equipment of the new observatory with such instruments as the present state of practical astronomy demands. Of course, from that surplus only such pieces could be acquired whose price stood in proportion to its limited size, especially since my wish to be able occasionally to collect the surpluses of several years for one instrument, although approved by the Directorate of Studies of that time, afterwards met with obstacles in its execution. Nevertheless my principle remained that everything to be acquired must be of the first perfection in its kind, in order to be fully worthy of the new observatory as well; moreover, I considered it necessary to direct my choice to such instruments whose design already permitted a useful employment in the premises of the old observatory. In this way (not to mention various small items) a twelve-inch repeating circle was acquired in the year 1812, and in the year 1813 an eight-inch theodolite, both by \textsc{Reichenbach}; both instruments have already afforded manifold use and are, in their kind, true ornaments of the observatory. For the year 1814 the 43-inch heliometer now completed had already been ordered toward the end of the year 1812; its price, according to a letter of Privy Councilor von \textsc{Utzschneider}, is 420 gulden on the 24 fl. standard, or \(233\tfrac{1}{3}\) thalers in convention currency. I doubt all the less that Your Excellencies will approve the acceptance of this instrument, since

1) a heliometer constitutes an essential requirement of a properly equipped observatory and can also be used already at the old observatory just as well as in the future at the new one, and

2) the one now in question has turned out such that it can be regarded as a masterpiece, as was indeed to be expected of the great artist.
\clearpage\SourceLeaf{473}\HistoricalHead{76}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
»As regards, moreover, the payment, which cannot conveniently be made by sending cash, I merely remark that for the two instruments acquired earlier it was made by bills of exchange on Augsburg, which, since the local money dealers do no business with Augsburg, were at that time procured from Kassel by the then cashier of the university treasury, \textsc{Kienitz}.

»I must further remark that this heliometer does not yet have a stand of its own. None has yet been sent along from Munich, because none had been expressly ordered and the artist did not know whether a more or less elaborate stand was desired. I have therefore provisionally set the heliometer on the stand of one of the telescopes that are at the observatory, which can of course serve as a makeshift for the moment, but is wholly unworthy of the excellence of the instrument itself. The latter can only then achieve everything of which it is capable when it has a special, suitable stand. One has the choice between an ordinary telescope stand and a so-called parallactic stand; the former would be somewhat cheaper, but the latter affords such manifold and important advantages that I can vote only for it, especially since its price can in any case not be a very large item. I therefore ask Your Excellencies for permission to order a special parallactic stand for the instrument in Munich. It is, moreover, already known, and the three instruments delivered here give striking proofs of it to every connoisseur, that the mathematical-optical institute there sets its prices uncommonly moderately; with regard to this stand I can also first inquire beforehand, if this is desired.«

For the reason mentioned and because of its troublesome use, \textsc{Gauss} at first confined himself to making some preliminary investigations with this instrument; thus he determined the magnifications (entry in the \textit{Diary of the Observatory} of 8 June 1814) and, with the help of \textsc{Reichenbach}'s theodolite, produced a drawing of the outline of the tower of the Jakobikirche (entry in the \textit{Diary} of 20 August), in order to be able to use it for determining the scale value; occasionally he measured the diameters of the sun and of Jupiter, also of Saturn's ring and of Uranus.

In April 1815 he finally received the new stand, but even after this
\clearpage\SourceLeaf{474}\HistoricalHead{77}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 3RD PERIOD, GÖTTINGEN 1813---1816.}
\noindent he did not have much joy of the instrument. An exchange of opinions with \textsc{Bessel} on this matter also began. The latter at first possessed an old \textsc{Dollond} heliometer and later (1829) received a large \textsc{Fraunhofer} one\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\textsc{Wolf}, \textit{Handbuch der Astronomie}, Volume II, S. 140. --- Cf. also letters of \textsc{Bessel} to \textsc{Olbers} of 13 January 1820 and of 4 June 1829.}\endgroup{} of 5 inches aperture. After the new mounting, according to the evidence of the \textit{Diary of the Observatory}, \textsc{Gauss} attempted some measurements of the diameter of Venus\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Letter to \textsc{Olbers} of 29 May 1815, Werke XI, 1, S. 293.}\endgroup, and of that of Mars, as well as of Saturn's ring (1815 May --- October). He also observed the comet 1815\,II; only the last of these observations did he publish himself\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Werke VI, S. 388.}\endgroup. His plan to measure sunspots jointly with \textsc{Nicolai}, about which he reports to \textsc{Olbers} on 15 June 1814 (see above page 73), he finally gave up entirely, and wrote about it to \textsc{Olbers} in June 1815: »I have lost all desire for the observation of sunspots. 10 days ago I had sharply observed a remarkably beautiful spot; a couple of days afterwards the group had changed so much that I no longer knew at all what I should observe. \textls[120]{Isolated} spots I had already begun to observe several times last year, which soon afterwards had completely vanished in the middle of the sun. Setting up the heliometer, the observing itself etc. cost too much effort for me to squander it on so deceptive and thankless a business. Only when I can once give the heliometer a permanent place shall I begin such observations again«. He complains similarly in a letter to \textsc{Bode} printed in the astronomical yearbook for 1818 (Werke VI, S. 388---389), in which he says that he would prefer good circular-micrometer observations.

In May 1817, following a decision already taken in June 1816\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{Letter to \textsc{Olbers} of 4 June 1816.}\endgroup{}, he sent the heliometer back to \textsc{Fraunhofer} to have some improvements made, and also received it again in November 1817 with a new objective\begingroup\GaussNewcommand{\thefootnote}{5)}\footnotemark\footnotetext{Letter to \textsc{Bessel} of 5 September 1817 and to \textsc{Olbers} of 2 December 1817.}\endgroup. But even at the new observatory he did not get around to making real use of it, as he writes to \textsc{Bessel} on 25 March 1818: »At present I can make no use of it at all as yet, because of the premises; the rooms where it will have its place in future will
\clearpage\SourceLeaf{475}\HistoricalHead{78}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent be finished only this summer. The two rooms finished so far cannot accommodate it, since they are now crammed with reflecting telescopes etc. like a warehouse.«

In his letter of 5 February 1818 \textsc{Bessel} asked whether \textsc{Gauss} »would not wish to make known an instruction for the \textls[120]{correct} use of the heliometer« --- for which no proper theory yet existed at that time ---, whereupon \textsc{Gauss} replies on 25 March: »I am indeed not disinclined to write something on the use of the heliometer at some time in the future; but I shall have to wait with it until I have first gathered sufficient experience myself.« It did not come to that, however, since his time was taken up by other occupations.

Later, in 1827, \textsc{Hansen} gave a theory of the heliometer\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textit{Ausführliche Methode, mit dem Fraunhoferschen Heliometer Beobachtungen anzustellen}. Gotha 1827.}\endgroup, and in 1841 \textsc{Bessel} published the results of his investigations\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textit{Besondere Untersuchung des Heliometers der Königsberger Sternwarte}, Astronom. Untersuchungen, page 55 ff.}\endgroup. In doing so \textsc{Bessel} had also arrived at the dioptric investigations required for it, at exactly the same time as \textsc{Gauss}, who presented his treatise \textit{Dioptrische Untersuchungen} to the Göttingen Society in December 1840\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Werke V, S. 243.}\endgroup{}. \textsc{Bessel} therefore writes to \textsc{Gauss} on 20 January 1841: »I acknowledge with the liveliest thanks the kind and prompt sending of your treatise on dioptrics. I received it yesterday and --- being fairly familiar with its subject --- was able to read it through quickly. I need not stress your masterly treatment; it is in the order of things, for no one has yet been able to decide whether the essential content or the form in which it appears stands out \textls[120]{most} in your works. --- This treatise arouses my interest from yet a third side; for it so happened that I myself had the misfortune, three weeks ago, of sending a paper on the same problem to \textsc{Schumacher}\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{\textit{Über die Grundformeln der Dioptrik}, A.\,N. Bd. 18, S. 97 (1841). --- \textsc{Brdl}.}\endgroup{}. --- Many years ago I had already noticed the \textls[120]{order} which the exploitation of the simple properties of continued fractions brings into this subject. A treatment of it written at that time was waiting for an \textls[120]{opportunity} for publication, which the necessity of making applications of dioptrics was to
\clearpage\SourceLeaf{476}\HistoricalHead{79}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 3. PERIOD, GÖTTINGEN 1813---1816.}
\noindent bring about. In the meantime \textsc{Möbius}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textit{Kurze Darstellung der Haupteigenschaften eines Systems von Linsengläsern}, \textsc{Crelle}'s Journal, Bd. 5 (1830), S. 113 ff.; \textsc{Moebius} Werke, Bd. IV, S. 477 ff. --- \textit{Beitrag zur Lehre von den Kettenbrüchen nebst einem dioptrischen Anhang}, \textsc{Crelle}'s Journal, Bd. 6 (1830), S. 215 ff.; \textsc{Moebius} Werke, Bd. IV, S. 503 ff. --- \textsc{Brdl}.}\endgroup{} took up the same subject and thereby took from my paper its chief interest; for although he unnecessarily followed his predecessors in neglecting the \textls[120]{individual} construction elements of the lens system, this nevertheless seemed to me so obviously unnecessary that I believed I ought not to spoil his pleasure in his work by a cheap addition. Instead I drew his own attention to this addition; but he did not act on my communication, perhaps so as not to take from me what was still left to me of the matter. A few months ago, however, I came to work out a \textls[120]{special} theory of my heliometer, which has now become necessary, since I am about to edit a series of results that rest on observations with this instrument. There dioptric theorems had to be applied, and so I took up again the form I had given them. When I showed \textsc{Jacobi} the paragraphs containing my presentation of them, he was of the opinion that I could publish them separately without disadvantage, which, in agreement with this opinion, occasioned their being copied for the Astronomische Nachrichten. Perhaps you will have read my paper even before this sheet reaches you. It is not good to coincide with you!«

At the beginning of the year 1816 or the end of 1815 the Göttingen observatory received a number of astronomical instruments from Lilienthal, about which \textsc{Saalfeld} reports the following in the \textit{Geschichte der Universität Göttingen}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textit{Geschichte der Universität Göttingen 1788---1820} (Hannover 1820), S. 487, cf. footnote S. 43.}\endgroup{}: »Since the year 1815 the observatory has also possessed the collection of instruments of the late Councilor of Justice \textsc{Schroeter} at Lilienthal, purchased for it by \textsc{Georg} III. in April 1799, to which belong a telescope of 4, one of 13 and one of 15 feet, two of 7 feet, an achromat of 3, and a 10-foot one by P. \textsc{Dollond} of 3,9 inches aperture, as well as various further clocks, micrometers and other machines. In addition, two large metal mirrors of 10 English inches diameter together with the machinery for a 27-foot telescope are still
\clearpage\SourceLeaf{477}\HistoricalHead{80}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent on hand, which will one day be erected beside the observatory.«

The purchase of these instruments\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Letter of \textsc{Olbers} in the Berliner astronomisches Jahrbuch for 1820, S. 242.}\endgroup{} had been made on the condition that \textsc{Schroeter} might use them until the end of his life. After the incorporation of Lilienthal into the Kingdom of Westphalia, however, \textsc{Schroeter} seems to have regarded this purchase as void. \textsc{Gauss} writes about it to \textsc{Olbers} on 10 March 1812: »Do you know anything more precise about \textsc{Schroeter}'s démarche to break the contract by which the instruments became the property of our university, and to sell them to France? \textsc{Laplace} has written me something about it which I cannot quite explain to myself, but from which it nevertheless seems to follow that the French would indeed like to have some of these instruments, but still regard a second disposition of them as unlawful. What I think about it I believe I told you orally during your stay here.«

In the letter of \textsc{Laplace} of 25 November 1811\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Manuscript in the \textsc{Gauss} archive.}\endgroup{} mentioned by \textsc{Gauss} it says; »If Mr. \textsc{Gauss} has occasion to see or to write to Mr. \textsc{Schroeter}, I ask him to tell him that I am by no means losing sight of his affair, that I have spoken of it several [times] to Mr. de \textsc{Ferment}, intendant general of the extraordinary domain, who is full of good will and who is held back only by the consideration that, since the contract of purchase of Mr. \textsc{Schroeter}'s instruments by the king of England carries the obligation that they would at his death be given to the university of Göttingen, these instruments are a property of the king of Westphalia, who must consequently fulfill the conditions of the contract. But since things have changed since Mr. \textsc{Schroeter} became French, I hope that all this can be arranged to his advantage, and I shall do my utmost in this.«

For the time being, however, nothing seems to have happened in this matter. On 12 December 1812 Lilienthal was raided and sacked by the French; \textsc{Schroeter} himself had to flee\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Cf. letter from \textsc{Olbers} to \textsc{Gauss} of 6 July 1813.}\endgroup{} and was never again able to recover fully from this blow. The instruments, however, seem to have been saved. After the restoration of the Kingdom of Hanover, \textsc{Schroeter}, still before his death, arranged for the transfer of the instruments to Göttingen.
\clearpage\SourceLeaf{478}\HistoricalHead{81}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 4. PERIOD, GÖTTINGEN 1816---1817.}\HistoricalFoot{XI 2 Abh. 3.}{11}
\textsc{Bessel}, who knew these instruments from his Lilienthal days, gives more detailed information about them in his letter of 14 February 1816, in reply to an inquiry from \textsc{Gauss}.

The entries in the \textit{Diary of the Observatory} from the period 1813 to 1816 are almost exclusively in \textsc{Gauss}'s hand. Besides the observations with the \textsc{Borda} circle and the heliometer, they concern those at the mural quadrant, with which the sun was observed for time determination, as well as the moon, Jupiter, Vesta and the comet 1813 II\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Partly by \textsc{Gauss}, partly by \textsc{Harding}; only the observation of Vesta has been published (Werke VI, S. 377).}\endgroup{}. Here too corresponding altitudes of the sun are very numerously represented, as are measurements of terrestrial points. Alongside these one finds a series of ring-micrometer observations of the planets Pallas, Juno, Vesta and of comets, and observations of eclipses\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{The ring-micrometer observations of planets and comets have for the most part been published and are reprinted in Werke VI.}\endgroup. Only rarely do fixed-star observations at the mural quadrant by \textsc{Harding} occur in the \textit{Diary}; he had brought the series of observations for his star charts close to completion. From January to July 1816 the \textit{Diary} is entirely interrupted.

\bigskip\bigskip
\clearpage\endgroup
\GaussFitTablesfalse
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-478b}{}\HistoricalHead{81}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 4TH PERIOD, GÖTTINGEN 1816---1817.}
\begin{center}4. (\textls[120]{third Göttingen}) \textls[120]{Period}, 1817---1818.\end{center}

In October 1816 \textsc{Gauss} finally moved into the new observatory, whose construction had dragged on over so many years. The construction had already been approved in 1802 by the King of Hanover, as is evident from a letter from v. \textsc{Zach} to \textsc{Gauss} of 27 April 1802\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Manuscript in the \textsc{Gauss} archive.}\endgroup{}, in which the latter says that he has been commissioned to draw up the plan for it; also, in March 1803 \textsc{Harding} had been called to Göttingen\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Cf. letter from \textsc{Gauss} to \textsc{Olbers} of 23 March 1803.}\endgroup{} in order to fix the meridian for the new observatory. In the \textit{Geschichte der Universität Göttingen} 1788 bis 1820, S. 481, by F. \textsc{Saalfeld}, already mentioned on page 79, the fate of the construction of the observatory is described as follows:

“Since the observatory erected soon after the founding of the university (Part 2, \S\ 189. 190, S. 266f.), which had been set up on an old fortress tower of the
\clearpage\SourceLeaf{479}\HistoricalHead{82}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent city wall, was not suited to receive any of the more perfect instruments by which astronomical observations have been so greatly refined in the last 30 years, the need for a new observatory became ever more perceptible and necessary, if Göttingen's merits in astronomy were not to cease altogether and if prospective astronomers were henceforth to find an opportunity to train here. Already in the last decade of the previous century, therefore, the royal government resolved to erect a new observatory, arranged entirely according to the needs of the present state of this science. To this end, proposals for the most perfect arrangement and expert opinions on a suitable site were obtained from the most celebrated practical astronomers, and after these preparations the royal approval for the execution of this construction was requested. \textsc{Georg} III., as an exalted connoisseur of astronomy in his own right and a liberal protector and promoter of the sciences in general, deigned not only to approve the plan in its full extent, but also to order that the construction begin as soon as possible and to grant for it, for the time being, the sum of 23\,500 Rtlr.

“Among several sites proposed for the new building, the judgment of the experts decided in favor of one situated southeast of the town outside the Geismar Gate, which, at a moderate distance from the town, has a fairly open view for this Leine valley and --- the principal requirement of an observatory --- very firm ground. Already in the spring of 1802 the land required for this new establishment was purchased, a beginning was made with bringing in the building materials, and the foundation of the main building was actually laid in April 1803. The plan was to complete the whole construction within 4 to 5 years; but the French invasion that followed immediately thereafter caused the construction just begun to be halted again when the foundation walls had been raised scarcely 3 feet high. The Prussian taking possession of the Hanoverian territory in 1806 did, it is true, give some hope that the construction could shortly be continued; but the catastrophe that followed in the autumn of that same year, which once again brought about a new disastrous upheaval, once more completely dashed all hopes regarding this building for some years. Only in the year 1810 did the
\clearpage\SourceLeaf{480}\HistoricalHead{83}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 4TH PERIOD, GÖTTINGEN 1817—1818.}\HistoricalFoot{}{11*}
\noindent Westphalian government approve the continuation of this construction and assign a sum of 200\,000 Fr. to it. With this the construction was actually begun again in the spring of 1811, but the walls of the main building were scarcely half finished when at the end of the year 1813 the dissolution of the Westphalian state and the restoration of the former order of things took place. Already in the following spring, therefore, by order of the royal Hanoverian government, this so often interrupted construction was begun again and pursued with such vigor that the magnificent building was already almost entirely finished in the autumn of 1816 and the astronomical observations could be begun in it.”

The plan of the new observatory\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{See the illustration at the end of this essay.}\endgroup{} was laid out in such a way that the central building consisted of a rotunda, over which a rotating dome was erected, and to which on each side an observation room with a meridian opening was attached. The two side wings built on further out served as work rooms and living quarters. For its equipment with observing instruments \textsc{Gauss} at first planned, besides the acquisition of the necessary clocks, that of a large and a small transit instrument, a large meridian circle and an equatorial\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{See \textsc{Gauss}'s report of 9 February 1815, Werke XI, 1, S. 294 ff.}\endgroup. As regards the meridian circle, he wavered at first whether one by \textsc{Repsold}, \textsc{Reichenbach} or \textsc{Troughton} should be chosen, which three he describes as the most excellent makers; he places them, as to their quality, in the reverse order, because the circle made by \textsc{Troughton} for Greenwich appears to him the most perfect. Finally, in order to spread the costs of the instruments to be acquired over several years, he proposes first to order a transit instrument and at once to purchase a \textsc{Repsold} meridian circle\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Cf. the letter from \textsc{Schumacher} to \textsc{Gauss} of 30 December 1809, in which letter there was a drawing of the circle with which \textsc{Schumacher} frequently observed.}\endgroup{} from the latter's observatory, which was in the process of being dissolved. Since, however, he cherishes the hope that through the generosity of the Prince Regent, King of England, it might be possible to obtain a \textsc{Troughton} circle, the \textsc{Repsold} circle to be purchased is to take the place of the small transit instrument, since in any case no room for the installation of several instruments was
\clearpage\SourceLeaf{481}\HistoricalHead{84}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent provided at the observatory. \textsc{Repsold} had erected a small observatory on the part of the Hamburg rampart that was later called the Elbhöhe. Already at the beginning of the year 1810 he was considering closing it down and selling the instruments\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. the letters \textsc{Gauss} to \textsc{Schumacher} of \SourceUncertain{10.}{10,} February 1810, \textsc{Schumacher} to \textsc{Gauss} of \SourceUncertain{16}{26}. February 1810.}\endgroup.

On 10 June 1812 \textsc{Schumacher} writes to \textsc{Gauss}, after the latter had inquired whether \textsc{Schumacher} would “not also this year supply” him “with some good observations of the new planets with Mr. \textsc{Repsold}'s excellent circle”: “\textsc{Repsold}'s circle would probably have passed the test with Pallas if it were still standing, but the observatory is now the place where Troy was. This spring people began first to steal the fence, then chairs and tables, so that \textsc{Repsold} hastily removed the instruments so as not to lose those as well. The circle stands behind the stove in \textsc{Repsold}'s room. Now they want to give him a safeguard if only he puts everything in order again. But there are good reasons not to do so.” \textsc{Sch\SourceUncertain{ü}{u}macher} proposed to \textsc{Gauss} in a letter of 20 March 1811 that he buy the circle, to which \textsc{Gauss} replied on 25 April: “Your idea of buying \textsc{Repsold}'s circle in future for the new observatory (on which construction is now going on again) is very good; but it is still too early to apply for it, one must first let the construction advance further; for in Kassel they think that the \textsc{Schroeter} instruments\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{See above \SourceUncertain{S.}{S,} 80. --- \textsc{Brdl}\SourceUncertain{.}{,}}\endgroup{} are already a complete equipment and have as yet no idea of what will be necessary; once one has only gone deep enough into the construction, one will surely also buy instruments”, and on 13 September 1814: “I should very much like to acquire \textsc{Repsold}'s circle for our new observatory. According to the plan two transit instruments were to be installed; I find the second quite superfluous, and the place intended for it could very well carry the circle. If only there were more money again. The government has the best will, but there is a lack in every corner. For the construction no more than 1500 have been granted this year! For the institutes nothing has yet been paid out since the beginning of the year. Salaries, for half a year now.”

The \textsc{Repsold} circle was also acquired. It was to be delivered in January 1816, but did not arrive until April 1818, since \textsc{Repsold} needed a long time
\clearpage\SourceLeaf{482}\HistoricalHead{85}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 4TH PERIOD, GÖTTINGEN 1817---1818.}
\noindent to get it into working order. \textsc{Gauss} writes to \textsc{Bessel} on 23 December 1816: “Unfortunately the moment for an appropriate practical activity has once again been pushed further off. In the hope of now receiving the \textsc{Repsold} circle at least this autumn, I had brought myself to move into the new residence, even though it was still partly unfinished, and despite the thousandfold inconveniences that living in such a house in winter, cut off from the town, with a large family entails. But recently \textsc{Repsold} finally declared that it would now take at least another four months until the completion of the instrument. So I have made that sacrifice in vain. The observatory itself is also only half finished, but observations could be made in two rooms. Most of the instruments have been brought out from the old observatory, and I intend at least to make a number of further observations with the repeating circle. Yesterday and today I observed the sun with it; but the observations will hardly be usable, because they all lie rather far on one side of noon, and a good time determination was lacking. What slavery, to have to compute always only single altitudes of the sun for the time determination! You will not hold it against me that under such circumstances I prefer to occupy myself with other things.”

The hope of obtaining a \textsc{Troughton} circle from the King of England was fulfilled just as little; nor has any note been found that an attempt in this direction was made at all. \textsc{Gauss} rather intended to order a second meridian circle from \textsc{Reichenbach}, and for this purpose he conceived the plan of his journey to Munich in the Easter vacation of 1816. He submitted a request relating to this to the Board of Curators on 24 March of that year\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup, which was also granted. \textsc{Gauss} began his journey on 18 April and was absent from Göttingen for 5 weeks in all, of which 12 days were taken up by the stay in Munich and Benediktbeuren, where the optical work was carried out under \textsc{Fraunhofer}'s direction.

He made a detailed report on his journey to the Board of Curators in June 1816\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Printed in Werke XI, 1, S. 302 and 305.}\endgroup; he proposes ordering the meridian circle and the transit instru-
\clearpage\SourceLeaf{483}\HistoricalHead{86}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent ment from \textsc{Reichenbach}, and one of the two pendulum clocks still needed from \textsc{Liebherr}, who had joined in business with \textsc{Reichenbach} and \textsc{Utzschneider}, but deferring for the time being the equatorial or parallactically mounted telescope, as well as the second clock. To \textsc{Olbers} he writes on 4 June 1816: “That I have had the most manifold enjoyment on this five-week journey you will readily believe. . . . . \textsc{Reichenbach} has informed me confidentially of his method of graduation. A very happy, ingenious idea lies at its basis. Strictly speaking, only the method by which he graduated his dividing engine is the secret, not the graduation of the instruments on the engine. Instruments larger than the dividing engine could also be graduated directly by the method without it; \textsc{Reichenbach}, however, is not in favor of going beyond a certain dimension, and chiefly because of the flexibility of metals. On the latter we made several interesting experiments together; it is astonishing with what degree of precision they can be carried out; \textsc{Reichenbach} will also make them known in a special article in the A.\,Z.\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Zeitschrift für Astronomie. --- \textsc{Brdl.}}\endgroup{}

“Equally remarkable is the precision with which the surfaces of the glasses are given the spherical shape in Benediktbeuren. \textsc{Fraunhofer} assures me that in testing them \(\frac{1}{10000000}\) of an inch can still be made perceptible. For an achromat of 160 inches focal length and 9 inches aperture the glasses were finished, only they had for the time being been set in a poor tube, so that, on a dull day, the effect could be seen only on terrestrial objects. A somewhat smaller achromat of 9 Par. feet focal length, \(7\frac{1}{4}\) Bavar. inches aperture, and magnification up to 700 times, has gone to Naples and cost 4500 gulden. What is told of still larger apertures is fable for now; it will first cost infinite labor before one can pass from 9 inches to 10 inches.”

\textsc{Gauss} received the \textsc{Reichenbach} transit instrument in November 1818, the meridian circle in August 1819; the acquisition of the equatorial, however, never came about. Instead, in 1886 the large heliometer, which is still in use today, was set up in the rotating dome, which had later been rebuilt.
\clearpage\SourceLeaf{484}\HistoricalHead{87}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 4TH PERIOD, GÖTTINGEN 1817---1818.}
In the first 1½ years after moving into the new observatory, \textsc{Gauss} therefore, to his regret, had no larger usable instrument at his disposal, about which he often complained. The uncertainty as to when the construction of the observatory would be finished had led him to postpone ordering the instruments; he had written to \textsc{Bessel} about this on 18 (28?) May 1814: “The main building is almost finished except for the interior fitting-out; the side wings have not yet been begun at all. It will therefore still take a little while until I am as fortunate as you in this respect. For you it was so advantageous that the instrumental equipment was already there in advance; for me, on the other hand, it is disadvantageous that everywhere the prejudice prevails that the case here is similar. The ordering of those instruments through which the observatory will first acquire its value has not yet even been thought of. I have deliberately taken no specific steps about it yet, partly so as not to deter by too large a sum (for the building alone about 25\,000 thalers will still be needed from now on), partly because, given the uncertainty how long the completion of the building might still be delayed, I did not want to put myself in the position of perhaps having the main instruments standing in their crates for many years, especially at a time when astronomical instruments receive such manifold improvements from year to year.”

The last note entered at the old observatory in the \textit{Diary of the Observatory} is of 13 June, and the first at the new observatory of 13 October 1816. Since already from 27 February 1814 onward the \textit{Diary} shows no more regular fixed-star observations at the quadrant by \textsc{Harding}, because his observations for his star charts had presumably been concluded, and contains for the time determinations almost only observations of the sun at the quadrant, as well as corresponding and circum-meridian altitudes of the sun in \textsc{Gauss}'s hand, the entries at the new observatory likewise stem almost exclusively from \textsc{Gauss}'s hand. Apart from the current observations just named, the investigations, continued until 1818 and already discussed above, of the polar altitude and the obliquity of the ecliptic with the \textsc{Reichenbach} \textsc{Borda} circle, and the measurements with the heliometer, they concern only isolated observations of comets, planets and other celestial phenomena, but along-
\clearpage\SourceLeaf{485}\HistoricalHead{88}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent side these a long series of determinations of terrestrial points with the \textsc{Reichenbach} theodolite and the sextant, among them also some in preparation for setting up the northern meridian mark. Into the \textit{Diary} \textsc{Gauss} then also entered his “Measurements on the Michaelis tower in Lüneburg for connecting a Lüneburg tower to the Danish triangles” of 1818 October 3—9, with which the entries cease for the time being; only from 30 October 1820 to 15 April 1822 are there found in it, besides observations of the comets 1818 II and 1821, terrestrial measurements again in connection with the observatory. With these it ends entirely.

For his observations with the meridian instruments of \textsc{Repsold} and \textsc{Reichenbach}, \SourceUncertain{\textsc{Gaüss}}{\textsc{Gauss}} set up special observation books.

\bigskip\bigskip\Needspace{6\baselineskip}
\clearpage\endgroup

\GaussFitTablestrue
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-485b}{}\HistoricalHead{88}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\begin{center}\textls[200]{5th Period.}\quad\textls[200]{The \textsc{Repsold} Meridian Circle (1818 and later).}\end{center}

After the arrival of the \textsc{Repsold} meridian circle in April 1818, \textsc{Gauss} devoted a large part of his time to this instrument. Here too he strove, as always, to give his investigations the highest degree of reliability and not to amass a large number of observations at the cost of greater care. That he nevertheless observed a great deal, and that he also made longer series of observations with this instrument which were not published, is evident from what follows. On the arrival of the circle in Göttingen the following note is found in the often-mentioned \textit{Diary of the Observatory}: »1818 April 10. (Friday), arrival of the \textsc{Repsold} circle. On \SourceUncertain{11:}{11.} April the artist himself arrived and stayed with me until the evening of the 19th. During this time the circle was set up, and the \textsc{Shelton} clock was also cleaned. The latter had thereby acquired an acceleration of ca. \(25^{\mathrm{s}}\) daily. On the 20th it was regulated more precisely; its error at noon on the 20th was, as followed from the later observations at the circle, \(-2\overset{\mathrm{s}}{,}51\) and its daily rate \(+1\overset{\mathrm{s}}{,}01\)«.

\textsc{Gauss} entered his observations at this circle in a special book, begun on 1 May 1818, which he entitled \textit{Diary of the Observations at the Repsold Meridian Circle} and on which he reports in his letter to \textsc{Bessel} of 10 May printed on S. 91. This \textit{Diary} is at the Göttingen observatory, but was found there only after the completion of
\clearpage\SourceLeaf{486}\HistoricalHead{89}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 5TH PERIOD, REPSOLD CIRCLE.}\HistoricalFoot{XI2 Abh.\ 3.}{12}
\noindent Volume XI, 1 of the Werke (see the remark Werke XI, 1, S. 507). It contains the neatly entered observation records together with the first reductions; the notes made directly at the instrument are, with few exceptions, no longer extant. \textsc{Gauss} entered some results of observation in the \textit{Handbooks} Ba (15) and Bc (17) among other notes. In addition there is in the posthumous papers a large number of loose slips which, apart from the few still extant observation records, mostly contain preparatory calculations for the observations, in particular reductions of star places, auxiliary tables for the thread intervals and other reductions, instrumental errors, clock comparisons. The telescope of the meridian circle had at first\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark[1]\footnotetext[1]{On 1 June 5 new threads were inserted; see S. 92.}\endgroup{} three vertical threads, whose intervals are given on the first page of the \textit{Diary}, on which notes on the reduction formulas are also found, as \(16\overset{\prime\prime}{,}397\) and \(16\overset{\prime\prime}{,}085\) (to be adopted provisionally). From 1 to 31 May\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark[1]\endgroup{} \textsc{Gauss} observed on 21 days, on most of them some principal stars, on some the sun. The two following passages from letters give the best information about these first observations and investigations of his at the instrument.

\textsc{Gauss} writes to \textsc{Olbers} on 4 May 1818: »I long all the more for better weather, since for a fortnight I have been in possession of the \textsc{Repsold} circle, with which, however, I have as yet been able to do little. The first days passed with the first adjustments, and since then it has been somewhat clear only exceptionally. As yet I have not been able to obtain a single complete observation of the pole star, although I was at my post every time. I can, however, already write you something about it. The readings are made with extraordinary precision by means of the microscope micrometers. The circle is divided directly from \(5'\)\,---\,\(5'\); each line appears greatly magnified in the focus of the compound microscope; the micrometer screw moves over it a round hole, about \(20''\) in diameter (each line may be about \(7''\) wide), whose bisection one judges very exactly; by day I read off to one second, by lamplight to \(\frac{1}{2}\) second, quite reliably. Since three readings are placed at right angles to one another (a fourth the construction of the instrument did not well permit), I have already once tested their agreement from 15 to 15 degrees,
\clearpage\SourceLeaf{487}\HistoricalHead{90}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent whereby it turned out that a small eccentricity of \(0\overset{\prime\prime}{,}8\) is present, and that otherwise everything could be explained without assuming an accidental division error above \(1''\). An absolute determination of the division errors cannot, of course, be obtained in this way; for this purpose I am still to receive a movable testing microscope\footnote{See on this S. 103. --- \textsc{Brdl}.}. The microscopes do not seem to be quite immovable (they are, by the way, fixed not directly to the stone, but to the movable part of the bearing); the following are the results of the spirit level, which leveled a cylinder connecting two spokes of the circle to within \(1''\) (reliably exact), since the time when I adjusted the microscopes myself\footnote{These data correspond to the entries in the \textit{Handbook} Ba, S. 71, 73, 76. --- \textsc{Brdl}.}:

\begin{center}
\begin{tabular}{@{}l@{\ \ }r@{\ \ }l@{\quad}r@{\qquad}r@{\qquad}r@{}}
 & & & \multicolumn{1}{c}{A} & \multicolumn{1}{c}{B} & \multicolumn{1}{c}{C}\\
April & 30. & & \(3'\,22\overset{\prime\prime}{,}9\) & \(3'\,31\overset{\prime\prime}{,}6\) & \(3'\,14\overset{\prime\prime}{,}0\)\\
May & 1. & a.m. & \(3\phantom{'}\,21{,}3\) & \(3\phantom{'}\,31{,}0\) & \(3\phantom{'}\,13{,}1\)\\
\hspace*{1em}» & 1. & p.m. & \(3\phantom{'}\,22{,}1\) & \(3\phantom{'}\,31{,}7\) & \(3\phantom{'}\,15{,}5\)\\
\hspace*{1em}» & 3. & a.m. & \(3\phantom{'}\,18{,}9\) & \(3\phantom{'}\,29{,}6\) & \(3\phantom{'}\,11{,}1\)\\
\hspace*{1em}» & 3. & p.m. & \(3\phantom{'}\,20{,}4\) & \(3\phantom{'}\,30{,}0\) & \(3\phantom{'}\,12{,}0\).
\end{tabular}
\end{center}

»In pointing at stars which are taken \textls[120]{between two} horizontal threads, I believe that in calm air I cannot err by more than \(1''\). The observations with the instrument as a circle are as yet far too few in number to be able to give results; the transit \textls[120]{times} of fundamental stars according to \textsc{Bessel}'s catalog gave on 1 May the following agreement\footnote{These data correspond to the entries in the \textit{Handbook} Ba, S. 63, where, however, the numbers have subsequently been somewhat altered; the corresponding observations are recorded in the \textit{Diary} of the \textsc{Repsold} circle. On page 65 of the \textit{Handbook} Ba is found the heading »First observations with \textsc{Repsold}'s circle«; these begin with 20 April, and thus lie in part before the beginning of the \textit{Diary}. --- \textsc{Brdl}.}:
\[
\left.\begin{tabular}{@{}r@{\,}l@{\quad}r@{}}
 & Capella & \(-\,0\overset{\mathrm{s}}{,}49\)\\
 & Sirius & \(-\,0{,}70\)\\
 & Castor & \(-\,0{,}48\)\\
 & Procyon & \(-\,0{,}65\)\\
 & Pollux & \(-\,0{,}53\)\\
\SourceUncertain{\(\alpha\)}{\(a\)} & Hydrae & \(-\,0{,}77\)\\
 & Regulus & \(-\,0{,}55\)
\end{tabular}\right\}\quad
\begin{minipage}{.42\textwidth}Error of the clock relative to sidereal time; the rate is still unknown, since the lens was adjusted somewhat beforehand, and since then no observation has yet been possible.\end{minipage}
\]
\clearpage\SourceLeaf{488}\HistoricalHead{91}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 5TH PERIOD, REPSOLD CIRCLE.}\HistoricalFoot{}{12*}
»The axis can be leveled to within \(1''\) by means of an extremely fine spirit level. The illumination still has a small imperfection, which, however, \textsc{Repsold} will remedy after his return (he has traveled from here to München and Zürich).\ .\ .\ .\ .\ .\ .\ . Just now I have leveled the circle once more and found:
\[
\text{May 4.}\quad 3'\,18\overset{\prime\prime}{,}7\qquad 3'\,28\overset{\prime\prime}{,}2\qquad 3'\,10\overset{\prime\prime}{,}4.
\]
»It therefore becomes very probable to me that the mutual position of the microscopes is far more invariable than I thought at first; for otherwise the microscope C would hardly have sunk by just as much as B has risen and A has shifted southward. Perhaps the small differences are due rather to my not having carefully wiped the cylinder to be leveled each time; a couple of small specks of dust can already make some difference. An instrument like this wants to be handled extremely delicately in all its parts, and only longer use can teach all the rules of precaution.

»I too (like \textsc{Bessel}) like reading with microscopes better than with verniers; I doubt whether with this radius the latter can give such precision. An advantage of the former also consists in this, that one reads \textls[120]{quite without bias}, since, once the mean difference of the verniers is known or is extremely small, one is involuntarily always already somewhat preoccupied at the following verniers by those already read.«

Further, \textsc{Gauss} writes to \textsc{Bessel} on \textls[120]{10 May 1818}: »Since the first of May I have begun my \textit{diary}, but have so far obtained only two pages full of observations\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup). The few earlier observations I leave out, since they served only for the preliminary adjustments of the clock, the mounting, the line of sight and the microscopes. As far as I can judge so far, a great deal can be accomplished with this instrument. It is a bad thing that the site chosen for the observatory will hardly permit me to erect a meridian mark quite as I wished. In the north the meridian line runs through countless gardens, which with their fruit trees cut off a couple of degrees for me, and in the south my horizon is bounded by a hill which is densely overgrown with woodland. \textls[120]{Perhaps} I can bring it about that this
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Notes on this are in \textit{Handbuch} Ba, S. 74--78. --- \textsc{Brdl}.}\endgroup
\clearpage\SourceLeaf{489}\HistoricalHead{92}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent is cut through; for the time being, therefore, I shall have to erect my mark at the foot of this hill, where it can never be seen as well as if it were projected against the sky in the north. Meanwhile I promise myself a good effect from the arrangement that I intend to choose; namely, I intend to set two marks a couple of feet apart from each other, so that my field, when the instrument is set, looks like this:

\begin{center}
\begin{tikzpicture}[scale=0.75]
\begin{scope}
\clip (0,0) circle (1);
\draw[line width=.4pt] (-0.6,1) -- (-0.6,-0.5);
\draw[line width=.4pt] (0,1) -- (0,-0.5);
\draw[line width=.4pt] (0.58,1) -- (0.58,-0.5);
\draw[line width=.4pt] (-1,0.08) -- (1,0.08);
\draw[line width=.4pt] (-1,-0.06) -- (1,-0.06);
\foreach \yy in {-0.55,-0.66,-0.77,-0.88,-0.99}
  \draw[line width=.4pt] plot[domain=-1:1,samples=80] (\x,{\yy+0.035*sin(\x*1400+\yy*500)});
\end{scope}
\draw[line width=1pt] (-0.31,0.27) -- (0.27,0.27);
\draw[line width=.8pt] (-0.08,0.27) -- (-0.08,-0.23);
\draw[line width=.8pt] (0.04,0.27) -- (0.04,-0.23);
\draw[line width=1.3pt] (0,0) circle (1);
\end{tikzpicture}
\end{center}

\noindent The bisection can be made with great sharpness. A meridian mark is all the more necessary for me since the climate here is so extremely unfavorable. In the lower culmination I have already observed the Pole Star completely 5 or 6 times; in the upper I have been able to see it only 2 times, and then only for single moments, so that I did obtain the zenith distances, but not a single thread transit. A right ascension, therefore, I have not yet observed at all. In all observations I feel the high value of your tables for the right ascensions of the fundamental stars, and only wished to have similar ones for the declinations as well. . . . . . .«

A description of \textsc{Repsold}'s meridian circle, together with reports on observations of the Pole Star, is also given by \textsc{Gauss} in the Göttinger Gelehrte Anzeigen (Werke VI, S. 410) and in a letter to \textsc{Bode} printed in the Astronomische Nachrichten (Werke VI, S. 415). \textsc{Repsold} speaks of it in his \textit{Geschichte der astronomischen Messwerkzeuge}, S. 112—113, and there refers to a letter from \textsc{Gauss} to \textsc{Zach}, which is printed in \textsc{Zach}'s Correspondance astronomique, géographique etc., Volume II, page 55, and is a French translation of the aforementioned letter to \textsc{Bode}.

On his first observations after the insertion of the new threads \textsc{Gauss} reports to \textsc{Olbers} on 24 June 1818: »In the meantime I have already observed quite a lot with my \textsc{Repsold} circle. In the first days of this month \textsc{Repsold} came back here from his journey and inserted new spider threads for me, 5 vertical ones instead of the previous 3, and 2 horizontal ones \(12\overset{\prime\prime}{,}7\) apart from each other instead of the previous ones standing \(21\overset{\prime\prime}{,}1\) apart from each other\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The corresponding entry is in the \textit{diary}, S. 8. — \textsc{Brdl}.}\endgroup). . . .
\clearpage\SourceLeaf{490}\HistoricalHead{93}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 5TH PERIOD, REPSOLD CIRCLE.}
\noindent Since then the observations have gained still very much in accuracy. In particular, the instrument as a transit telescope already now fulfills and exceeds all my wishes. The agreement of my North Star right ascensions among themselves is indeed so great and \textls[120]{so much greater than with other astronomers} that it arouses my own admiration; at the same time it proves the great solidity of the mounting. Here you see my results so far\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup) since the insertion of the new threads (June 3,25 means \(6^{\mathrm{h}}\) after the lower culmination)
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{The corresponding observations are in the \textit{diary}, fol. 8---14. --- \textsc{Brdl}.}\endgroup

\begin{center}
\begin{tabular}{@{}l@{\qquad}r@{}l@{\qquad\qquad\qquad}r@{\,}r@{\,}r@{\qquad}c@{}}
 & \multicolumn{2}{c}{} & \multicolumn{3}{c}{Obs. AR} & Difference from \textsc{Bessel}'s tables\\
June & 3 & ,25 & \(0^{\mathrm{h}}\) & \(55^{\mathrm{m}}\) & \(58\overset{\mathrm{s}}{,}65\) & \(+2\overset{\mathrm{s}}{,}93\)\\
 & 4 & ,25 & & & 58,18 & \(+2{,}80\)\\
 & 5 & ,25 & & & 58,56 & \(+2{,}45\)\\
 & 6 & ,25 & & & 58,91 & \(+2{,}22\)\\
 & 8 & ,5 & & 56 & 1,14 & \(+2{,}97\)\\
 & 10 & ,25 & & & 2,58 & \(+3{,}20\)\\
 & 11 & ,25 & & & 2,68 & \(+2{,}59\)\\
 & 12 & ,5 & & & 3,31 & \(+2{,}36\)\\
 & 16 & ,75 & & & 6,11 & \(+2{,}13\)\\
 & 18 & ,25 & & & 7,31 & \(+2{,}26\)\\
 & 19 & ,25 & & & 8,29 & \(+2{,}51\)\\
 & 21 & ,25 & & & 10,31 & \(+3{,}08\)\\
\end{tabular}
\end{center}

»In \textsc{Bessel}'s tables, \textit{Jahrbuch} 1817, the correction in \textit{Jahrbuch} 1818 has already been taken into account. The lower culmination of 3 June was observed only at two threads and somewhat uncertainly; it deviates most from the others; the others, however, agree \textls[120]{almost} as well as one is otherwise accustomed to with stars on the equator. The considerable difference from \textsc{Bessel}'s table is striking; \textls[120]{a part} of it will be removed by \textsc{Lindenau}'s reduction of the nutation. I always use the 96-fold magnification.

»The declinations, to be sure, mostly give an agreement no less satisfactory, as the following sample from \textls[120]{Regulus} shows:
\clearpage\SourceLeaf{491}\HistoricalHead{94}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent\hfill reduced to the beginning of 1818\par
\noindent\makebox[7.4em][l]{Circ.\ in the east}$\left\{\begin{tabular}{@{}l@{}}
\makebox[2.2em][l]{June}\makebox[1.6em][r]{4.}\makebox[8.4em][r]{$12^0\,51'\,12\overset{\prime\prime}{,}5$}\makebox[3em][l]{}\makebox[8.4em][r]{$12^0\,51'\,10\overset{\prime\prime}{,}1$}\makebox[3em][l]{}\\
\makebox[2.2em][c]{»}\makebox[1.6em][r]{6.}\makebox[8.4em][r]{14,1}\makebox[3em][l]{}\makebox[8.4em][r]{11,7}\makebox[3em][l]{}
\end{tabular}\right.$\par
\noindent\makebox[7.4em][l]{Circ.\ in the west}$\left\{\begin{tabular}{@{}l@{}}
\makebox[2.2em][c]{»}\makebox[1.6em][r]{7.}\makebox[8.4em][r]{15,5}\makebox[3em][l]{$\,-\delta$}\makebox[8.4em][r]{13,0}\makebox[3em][l]{$\,-\delta$}\\
\makebox[2.2em][c]{»}\makebox[1.6em][r]{8.}\makebox[8.4em][r]{14,7}\makebox[3em][l]{$\,-\delta$}\makebox[8.4em][r]{12,2}\makebox[3em][l]{$\,-\delta$}\\
\makebox[2.2em][c]{»}\makebox[1.6em][r]{9.}\makebox[8.4em][r]{12,0}\makebox[3em][l]{}\makebox[8.4em][r]{9,5}\makebox[3em][l]{}\\
\makebox[2.2em][c]{»}\makebox[1.6em][r]{10.}\makebox[8.4em][r]{15,0}\makebox[3em][l]{}\makebox[8.4em][r]{12,4}\makebox[3em][l]{}\\
\makebox[2.2em][c]{»}\makebox[1.6em][r]{12.}\makebox[8.4em][r]{15,1}\makebox[3em][l]{}\makebox[8.4em][r]{12,4}\makebox[3em][l]{}\\
\makebox[2.2em][c]{»}\makebox[1.6em][r]{13.}\makebox[8.4em][r]{13,7}\makebox[3em][l]{}\makebox[8.4em][r]{11,0}\makebox[3em][l]{}
\end{tabular}\right.$\par
\noindent\makebox[7.4em][l]{Circ.\ in the east}$\left\{\begin{tabular}{@{}l@{}}
\makebox[2.2em][c]{»}\makebox[1.6em][r]{18.}\makebox[8.4em][r]{17,1}\makebox[3em][l]{}\makebox[8.4em][r]{14,2}\makebox[3em][l]{}\\
\makebox[2.2em][c]{»}\makebox[1.6em][r]{21.}\makebox[8.4em][r]{18,0}\makebox[3em][l]{$\,-\delta$}\makebox[8.4em][r]{12,0}\makebox[3em][l]{$\,-\delta$.}
\end{tabular}\right.$\par
\medskip
»The comparison was always made with the Pole Star, on whose declination the result does not depend if the preceding upper and the following lower culmination could be observed; on three days the latter was lacking, hence the correction \(\delta\) of \textsc{Bessel}'s tables still occurs here, which on average, according to my observations, is about \(+\,1''\). The mean of these results agrees closely with \textsc{Pond}, \textsc{Oriani}, \textsc{Piazzi} and deviates considerably from the one which Mr.\ \textsc{Littrow} has drawn from \textsc{Bessel}'s observations. You see that the position of the circle in the east and in the west also made no difference at all, although the readings are then taken at quite different places; these are, so to speak, observations with two different instruments. A proof of the excellence of the graduation. You see that I have used the circle here in \textsc{Pond}'s manner\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{See above S. 95---96. --- \textsc{Brdl.}}\endgroup{}. But although this goes well in most cases, I have nevertheless already met with exceptions a couple of times, which prove that one cannot rely unconditionally on the instrument remaining undisturbed even for only 12 hours. The declination of the North Star itself I have found in this way a couple of times \(4''\) greater than from \textsc{Bessel}'s table, which, even if these give it \(1''\) too small, presupposes a displacement of \(6''\) in 12 hours (it was certainly not due to the pointing and reading; moreover, at each culmination the zenith distance was in fact observed \textls[120]{three times}); the microscopes also agreed well among themselves; there are thus only three possibilities:
\clearpage\SourceLeaf{492}\HistoricalHead{95}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 5TH PERIOD, REPSOLD CIRCLE.}
1. either the stone has turned slightly (about a horizontal axis from east to west, i.\,e. one side has sunk slightly in the south or north);

2. or the bearing which carries the microscopes has turned slightly;

3. or the connection of the circle or of the telescope with the axis has been slightly altered during the night.

»Had case 1. or 2. occurred, this would also have had to show itself in the spirit level; I am thereby led to the necessity of leveling immediately after every observation of the pole star and of the sun, or every very important observation, which is admittedly somewhat troublesome, especially now, when the spirit level does not yet have a scale (which \textsc{Repsold} will send me); but this cannot be changed, and I would like to find in it a confirmation of what I have always believed, that the lack of a spirit level or plumb line on \textsc{Pond}'s circle is a great defect; of course it must be a spirit level like \textsc{Repsold}'s, with which one cannot err by even half a second. But had No.\ 3 been the case (which, however, I can believe all the less, since I myself did not observe at all in the nights in question, and \textsc{Harding} also assures me that he did not touch the instrument at that time), this could not be detected by the spirit level as it is now attached, but it could with a new spirit level, which \textsc{Repsold} will still supply to me at my request, and which is placed directly on the telescope. This new spirit level and its comparison with the old one, which is suspended between two spokes of the circle, will be very essential in giving information about this circumstance; for in fact the connection of the circle with the axis is perhaps, if the instrument is once handled roughly, indeed subject to a slight variability, since that connection depends only on a small radius; however, experience alone can decide this. Moreover, all connections are made by brass screws, and on the whole instrument there is almost no steel at all (excepting only the microscope screws and the adjusting screw of the circle for the altitude --- but not the adjusting screw for the two bearings)«.

The \textsc{Pond} manner mentioned in this letter consisted in determining the declinations not from the zenith distances in combination with the polar altitude, but from the place of the pole (as \textsc{Gauss} calls it), which
\clearpage\SourceLeaf{493}\HistoricalHead{94}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\begin{center}
\begin{tabular}{@{}l@{\ }l@{\qquad}l@{\qquad\qquad}l@{}}
 & & & \hspace*{-2em}reduced to the beginning of 1818\\
Circ.\ in the east & $\left\{\begin{tabular}{@{}r@{\ \ }r@{}}June & 4.\\ » & 6.\end{tabular}\right.$ & \begin{tabular}{@{}r@{}p{3em}@{}}$12^0\,51'\,12\overset{\prime\prime}{,}5$ & \\ $14{,}1$ & \end{tabular} & \begin{tabular}{@{}r@{}p{3em}@{}}$12^0\,51'\,10\overset{\prime\prime}{,}1$ & \\ $11{,}7$ & \end{tabular}\\[1ex]
Circ.\ in the west & $\left\{\begin{tabular}{@{}r@{\ \ }r@{}}\phantom{June} » & 7.\\ » & 8.\\ » & 9.\\ » & 10.\\ » & 12.\\ » & 13.\end{tabular}\right.$ & \begin{tabular}{@{}r@{}p{3em}@{}}$15{,}5$ & $\;-\;\delta$\\ $14{,}7$ & $\;-\;\delta$\\ $12{,}0$ & \\ $15{,}0$ & \\ $15{,}1$ & \\ $13{,}7$ & \end{tabular} & \begin{tabular}{@{}r@{}p{3em}@{}}$13{,}0$ & $\;-\;\delta$\\ $12{,}2$ & $\;-\;\delta$\\ $9{,}5$ & \\ $12{,}4$ & \\ $12{,}4$ & \\ $11{,}0$ & \end{tabular}\\[1ex]
Circ.\ in the east & $\left\{\begin{tabular}{@{}r@{\ \ }r@{}}\phantom{June} » & 18.\\ » & 21.\end{tabular}\right.$ & \begin{tabular}{@{}r@{}p{3em}@{}}$17{,}1$ & \\ $18{,}0$ & $\;-\;\delta$\end{tabular} & \begin{tabular}{@{}r@{}p{3em}@{}}$14{,}2$ & \\ $12{,}0$ & $\;-\;\delta.$\end{tabular}
\end{tabular}
\end{center}

»The comparison was always made with the pole star, of whose declination the result is independent when the preceding upper and the following lower culmination could be observed; on three days the latter was missing, hence the correction \(\delta\) of \textsc{Bessel}'s tables still occurs here, which on average according to my observations is about \(+\,1''\). The mean of these results agrees closely with \textsc{Pond}, \textsc{Oriani}, \textsc{Piazzi} and deviates considerably from that which Mr. \textsc{Littrow} has derived from \textsc{Bessel}'s observations. You see that the position of the circle in the east and in the west also made no difference at all, although the readings are then taken at entirely different places; these are, so to speak, observations with two different instruments. A proof of the excellence of the graduation. You see that I have used the circle here in \textsc{Pond}'s manner\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{See above S. 95--96. --- \textsc{Brdl}.}\endgroup{}. But although this works well in most cases, I have nevertheless already met a couple of times with exceptions which prove that one cannot rely unconditionally on the instrument remaining undisturbed even for only 12 hours. The declination of the North Star itself I have found in this way a couple of times \(4''\) greater than from \textsc{Bessel}'s table, which, even if the latter gives it \(1''\) too small, presupposes a displacement of \(6''\) in 12 hours (it certainly was not due to the pointing and the reading; also the zenith distance was actually observed \textls[120]{three times} at each culmination); also the microscopes agreed well among themselves; there are thus only three possibilities:
\clearpage\SourceLeaf{494}\HistoricalHead{97}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 5TH PERIOD, REPSOLD CIRCLE.}\HistoricalFoot{XI 2 Abh. 3.}{13}
\noindent 1818, to which I add \textsc{Pond}'s polar distances and the polar altitude following from them. Naturally this procedure is unworthy of the \textsc{Repsold} circle, and conversely, once the polar altitude has first been derived from circumpolar stars, the declinations will have to be inferred from it. Meanwhile it can be gathered provisionally from this that my declinations will probably differ only very little from \textsc{Pond}'s. For \(\alpha\) Librae the agreement with the others would be still greater if I had used the same refraction as \textsc{Pond} (I have applied \textsc{Bessel}'s table). The observations of several other stars I have not yet reduced. The number of observations is computed by the formula \(\frac{4ab}{a+b}\), where \(a\) denotes the number of observations in which the circle was in the east, \(b\) the number in which it was in the west (in accordance with my theory of probability).

Day observations only:

\begin{center}
\begin{tabular}{l|c|r|r|r}
\hline\hline
 & & & \textsc{Pond}'s & \\
 & Obss. & \multicolumn{1}{c|}{Z.-D.} & \multicolumn{1}{c|}{Polar distance} & \multicolumn{1}{c}{Polar altitude} \\
\hline\hline
North Star\ \ L.\,C. & \(16{,}5\) & \(-\,40^0\;\;7'\,53\overset{\prime\prime}{,}60\) & \(1^0\,39'\,44\overset{\prime\prime}{,}35\) & \(51^0\,31'\,50\overset{\prime\prime}{,}75\) \\
\(\beta\) Ursae\ \ min.\ \ U.\,C. & \(13{,}7\) & \(-\,23\;\;22\;\;\;7{,}18\) & \(15\;\;\;\;6\;\;\;\;2{,}50\) & \(50{,}32\) \\
Capella\ \ U.\,C. & \(\phantom{1}8{,}9\) & \(+\;\;5\;\;43\;\;46{,}87\) & \(44\;\;11\;\;57{,}65\) & \(49{,}22\) \\
Arcturus & \(18{,}5\) & \(+\,31\;\;23\;\;43{,}25\) & \(69\;\;51\;\;53{,}95\) & \(49{,}30\) \\
\(\beta\) Leonis & \(14\phantom{,5}\) & \(+\,35\;\;56\;\;26{,}01\) & \(74\;\;24\;\;37{,}50\) & \(48{,}51\) \\
\(\alpha\) Orionis & \(\phantom{1}8{,}9\) & \(+\,44\;\;\;\;9\;\;57{,}13\) & \(82\;\;38\;\;\;\;8{,}85\) & \(48{,}28\) \\
\(\alpha^2\) Librae & \(13{,}7\) & \(+\,66\;\;48\;\;30{,}11\) & \(105\;\;16\;\;38{,}70\) & \(51{,}41\) \\
\end{tabular}
\end{center}

To \textsc{Bessel} \textsc{Gauss} writes on the same subject on 5 December 1818: »My first observations with the \textsc{Repsold} circle, the right ascensions of the Pole Star and the opposition of Uranus, . . . . you will probably have found in our Gelehrte Anzeigen\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VI, S. 410 f. --- \textsc{Brdl.}}\endgroup. Since then the instrument has also proved itself an extremely perfect transit telescope; with the declinations, on the other hand (which I always determined in \textsc{Pond}'s manner by comparison with the nearest or second-nearest culmination of the North Star), differences larger than I had expected often appeared. I
\clearpage\SourceLeaf{495}\HistoricalHead{98}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent\parshape 21 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0pt \linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0.24\linewidth 0.76\linewidth 0pt \linewidth\rlap{\smash{\raisebox{-10.3\baselineskip}{\begin{tikzpicture}[x=0.85cm,y=0.85cm,baseline={(0,4.31)}]\foreach \a/\b/\c/\d/\s in {0/0/2.82/0.45/1, 0/0.45/2.82/1.02/-1, 0.07/1.02/2.75/1.50/1, 0.24/1.50/2.64/1.92/-1, 0.37/1.92/2.50/2.22/1}{\begin{scope}\clip (\a,\b) rectangle (\c,\d);\foreach \t in {-1.0,-0.94,...,3.8}{\draw[line width=.2pt] (\t,\b) -- ++(\s*0.6,0.6);}\end{scope}\draw[line width=.5pt] (\a,\b) rectangle (\c,\d);}\draw[line width=.5pt] (0.75,0)--(0.75,0.45) (2.15,0)--(2.15,0.45) (1.02,0.45)--(1.02,1.02) (1.82,0.45)--(1.82,1.02) (0.75,1.02)--(0.75,1.50) (2.15,1.02)--(2.15,1.50) (1.02,1.50)--(1.02,1.92) (1.82,1.50)--(1.82,1.92);\draw[line width=.5pt] (0.67,2.22) rectangle (0.94,3.70);\draw[line width=.5pt] (1.97,2.22) rectangle (2.24,3.70);\foreach \x in {0.71,0.75,...,0.91}{\draw[line width=.2pt] (\x,2.22)--(\x,3.70);}\foreach \x in {2.01,2.05,...,2.21}{\draw[line width=.2pt] (\x,2.22)--(\x,3.70);}\draw[line width=.5pt,fill=white] (1.38,4.26) -- (1.33,3.55) -- (1.40,2.62) -- (1.48,2.62) -- (1.55,3.55) -- (1.50,4.26) -- cycle;\draw[line width=.2pt] (1.44,4.26)--(1.44,2.62);\fill (1.32,4.26) rectangle (1.65,4.31);\fill (1.41,2.55) rectangle (1.47,2.62);\draw[line width=.5pt,fill=white] (0.94,3.50)--(1.44,3.43)--(1.97,3.50)--(1.97,3.56)--(1.44,3.63)--(0.94,3.56)--cycle;\draw[line width=.5pt] (1.38,3.40) rectangle (1.50,3.66);\draw[->,line width=.5pt] (2.95,0) -- (2.95,2.18);\node[rotate=90,font=\scriptsize\itshape] at (3.17,1.05) {12 feet};\node[font=\scriptsize\itshape] at (0.12,2.22) {A};\end{tikzpicture}}}}have finally convinced myself that this manner, with my instrument at least, is to be rejected. I have found by experience that the microscopes shift noticeably within a few hours, in 12 hours often by \(4''\), \(5''\) and even \(6''\), but after 24 hours always return fairly closely to the previous point. Most remarkable is 1) that this shift is very nearly the same for all 3 microscopes, 2) that from noon until late at night it goes without exception in one sense, 3) that this sense, with respect to the graduation, is opposite after the circle has been brought from the eastern position into the western one, but otherwise has approximately the same magnitude. The phenomenon is thus quite as if the two piers had a common oscillating motion, so that a couple of hours after noon they are inclined farthest over to the north at the top, and late at night farthest to the south. I cannot yet make the cause really clear to myself. The temperature of the stones, or perhaps of the stone (A) on which both piers jointly rest, may play a part, but usually the change proceeds with the change of temperature in the room in such a way that I must reckon almost \(2''\) of oscillation per \(1^0\) Reaumur, which does seem somewhat much. On the instrument, moreover, everything is of brass and all steel has been entirely avoided, with the sole exception of the micrometer screws, whose different expansion, however, could explain only a \textls[120]{very} small part of the phenomenon, and also only in the one position of the instrument, while in the other position they are in contradiction with it. Since then I refer everything to the zenith, but am of course compelled to level much more often than before, which is very burdensome. I have therefore had to reject most of my older observations. Here are some zenith distances reduced to the beginning of 1818\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. also the letter to \textsc{Gerling} on the preceding page. --- \textsc{Brdl}.}\endgroup. Many others have not yet been computed:

\begin{center}\begin{tabular}{@{}l@{\,}l@{\quad}l@{\quad}l@{\qquad}r@{\ \ }r@{\ \ }r@{\qquad\qquad}r@{}}
&&&&&&& \multicolumn{1}{c}{Weight}\\
\(\alpha\) & Ursae & minoris & L. Culm. & \(-40^0\) & \(7'\) & \(53\overset{\prime\prime}{,}62\) & 18,2\\
\(\beta\) & \quad» & \quad\ » & U. Culm. & \(-23\) & 22 & 7,17 & 16,0\\
\multicolumn{3}{@{}l}{Capella} & & \(+\phantom{0}5\) & 43 & 46,87 & 8,9\\
\end{tabular}\end{center}
\clearpage\SourceLeaf{496}\HistoricalHead{99}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 5TH PERIOD, REPSOLD CIRCLE.}\HistoricalFoot{}{13\(^*\)}
\begin{center}
\begin{tabular}{l@{\hspace{6em}}r@{\ \ }r@{\ \ }r@{\hspace{3em}}r}
 & & & & Weight\\
Arcturus & \(31^0\) & \(23'\) & \(43\overset{\prime\prime}{,}10\) & 19,8\\
Aldebaran & 35 & 23 & 43,50 & 6,9\\
\(\beta\) Leonis & 35 & 56 & 26,01 & 14,0\\
\(\alpha\) Orionis & 44 & 9 & 57,13 & 8,9\\
\(\alpha\) Serpentis & 44 & 31 & 25,55 & 10,7\\
\(\alpha\) Librae & 66 & 48 & 30,11 & 13,7\\
Sirius & 68 & 0 & 14,39 & 6,0\\
\end{tabular}
\end{center}

»The observations are all daytime observations and are reduced with your refraction. The number of upper culminations of the North Star since I have always been leveling immediately before or after is still very small. I shall therefore know my polar altitude only after a year's time. I must also first await the apparatus for the determination of the graduation errors\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Cf. S. 103. --- \textsc{Brdl}.}\endgroup.«

Information on \textsc{Gauss}'s actual observing activity with the \textsc{Repsold} circle is given first and foremost by the following passages from letters:

\textsc{Gauss} to \textsc{Olbers}, 24 September 1818. --- »Until now I have used the \textsc{Repsold} circle mainly for declinations of principal fixed stars\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{The corresponding observations are entered in the \textit{diary} of the \textsc{Repsold} circle. In a letter to \textsc{Bode} of 7 September 1818, which is printed in the Berliner Astronomisches Jahrbuch (Werke VI, S. 414), \textsc{Gauss} says: »Of my numerous observations of fixed stars only a part has so far been reduced, and I reserve the communication of the results for the future.« --- \textsc{Brdl}.}\endgroup{}; however, since, taught by experience, I invariably refer the observations to the zenith and not, in \textsc{Pond}'s manner, to the pole, results can come from them only after a year's time, and these can become definitive only when I have received the apparatus for the determination of the graduation errors\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup{}.«

\textsc{Gauss} to \textsc{Bessel}, 27 January 1819. --- »The great stability of the \textsc{Repsold} circle in azimuth and in horizontality I attribute chiefly to the precaution that both piers stand on \textls[120]{one} large foundation. Is this the case with yours as well? --- My declination observations have really been reliable only since the time when I refer them to the zenith and level every hour or two hours\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Cf. S. 95---96 and S. 97---98 (\textsc{Pond}'s manner). --- \textsc{Brdl}.}\endgroup. From Hamburg I have brought back a new
\clearpage\SourceLeaf{497}\HistoricalHead{100}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent spirit level, which \textsc{Repsold} made at my request and which almost surpasses even the first (\textls[120]{between ourselves}, I find that \textsc{Repsold}'s spirit levels surpass the \textsc{Reichenbach} ones). This spirit level is placed directly on the cube to which the two parts of the telescope are screwed. My experience so far \rotatebox[origin=c]{180}{i}ndicates, however, that the difference between this one and the old spirit level, suspended between the spokes of the circle, is almost entirely constant; the latter I sent back once more to \textsc{Repsold} in order to have a scale fitted, which it lacked at first, and only recently have I received it back. The two spirit levels are of almost equal sensitivity, \(2\tfrac{1}{4}\) millimeters of single displacement per second. Since the end of October\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Since 25 October, according to the evidence of the \textit{diary}. --- \textsc{Brdl}.}\endgroup, when I have been using the new spirit level, I have made the observation of 80 to 100 selected circumpolar stars my principal occupation. I intend, where possible, to observe each 12 times in each culmination, namely 6 times in the one and 6 times in the other position of the circle. So far I have about 500 to 600 observations, of which, however, many drop out, because bad weather often prevented me from observing the stars observed in one position sufficiently often in the other position as well before daybreak overtook me. The collimation error\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{So \textsc{Gauss} calls the error of the zenith point. --- \textsc{Brdl}.}\endgroup{} seems indeed to be almost absolutely constant (with respect to time), but it is not the same for all altitudes. Most remarkable to me, however, is that this collimation error, variable with the altitudes, which shows \textls[120]{no regularity whatever} when it is arranged according to the zenith distances themselves, shows a quite striking regularity when it is arranged according to the differences of the altitudes from the nearest \(5^0\), so that I hold myself convinced that it has its cause in the \textls[120]{manner} of the graduation. \textsc{Repsold}, namely, first divided the circle into 72 parts from \(5^0\) to \(5^0\), and afterwards made the subdivisions with a micrometer screw. He believed that, according to theory, no error of \(\tfrac{1}{2}\) second could arise from this method, but I believe he was mistaken. Unfortunately I did not notice that so remarkable circumstance before I traveled to Hamburg, which I very much regret, since otherwise I could have learned orally the details bearing on it. I shall now try to ascertain from him in writing what is possible, the dimensions of his apparatus etc. This much he had earlier
\clearpage\SourceLeaf{498}\HistoricalHead{101}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 5TH PERIOD, REPSOLD CIRCLE.}
\noindent already told me orally, that he could no longer identify those 72 lines which he had divided first. In order to give you a clear idea of this matter, I set down the collimation errors from the stars reduced so far in a twofold arrangement. It seems to me that this tableau proves most beautifully the excellence of the first division into \(5^0\) .\ .\ .\ .\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Here follows a table of the values of the zenith point as they result from the observations of 38 stars. --- \textsc{Brdl.}}\endgroup).

»The predominance of the larger collimation errors in the first third of this second tableau is so striking that one cannot refrain from considering it real. If the source indicated above is the true one, then the 72 lines of the first division were probably at about \((n\times5^0)+(0^0\,40')\) or at \((n\times5^0)-(0^0\,40')\). You will easily find that the collimation error then forms a curve such as this

\begin{center}
\begin{tikzpicture}[x=0.55cm,y=0.55cm,line width=0.8pt]
\draw (0,0) -- (0,2.3);
\draw (5,0) -- (5,2.3);
\draw (0,2.3) to[out=0,in=-130] (0.79,2.75) to[out=-50,in=180] (2.5,1.85) to[out=0,in=-130] (4.21,2.75) to[out=-50,in=180] (5,2.3);
\draw[dashed] (5,2.3) to[out=0,in=-120] (5.9,2.83);
\draw[line width=0.4pt] (2.5,1.75) -- (2.5,1.95);
\node[below] at (0,0) {\(\mathit{0}^0\)};
\node[below] at (2.5,0) {\(\mathit{2}\tfrac{\mathit{1}}{\mathit{2}}^0\)};
\node[below] at (5,0) {\(\mathit{5}^0\)};
\end{tikzpicture}
\end{center}

»That a few stars, especially 34 Cephei, deviate somewhat may be due to the errors of observation (or in part to local errors of graduation), for among a great number of observations there will always occasionally be some in which a less perfect compensation has taken place in the means. I await with longing the apparatus for testing the graduation, on which \textsc{Repsold} is still working\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{See S. 103. --- \textsc{Brdl.}}\endgroup).

»Results from the observations I shall not give you yet; I must wait until the opposite culminations can first be observed. I shall soon begin with that. Unfortunately I too already feel at times the sufferings of the practical astronomers. Just now I have been plagued with inflamed eyes, and even now I may not well observe more than 2 hours daily.«

To this letter \textsc{Bessel} replies on 1 April 1819, among other things: »How much gratitude I owe you for your so very instructive letter of 27 January! What all must be noticed before our observations really become certain down to small parts. Your remarks on the \textsc{Rep}-
\clearpage\SourceLeaf{499}\HistoricalHead{102}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent\textsc{sold} circle are in this respect the finest we have, and well suited to make astronomers aware that not everyone who can turn a circle around is able to observe a single second. If we advance along this path, we shall soon enough learn what the riddles in practical astronomy are really about. But how many astronomers are there, then, who would be capable of a similar attentiveness? --- I have often thought that all is not gold that glitters.«

Finally, the following passage from a letter of \textsc{Gauss} to \textsc{Olbers} of May 1819 may find a place here: »In recent days I have discussed some new observations at the \textsc{Repsold} meridian circle in order to determine the probable error of the observed transits across the individual threads. \textsc{Littrow}'s procedure (Zeitschrift V, S. 12) is incorrect; after correction of his errors one finds from the data given there that the probable error of a transit observed by \textsc{Bessel} is not \(=0\overset{\mathrm{s}}{,}10\), but \(=0\overset{\mathrm{s}}{,}130\). From my observations which I have discussed there follows:
\begin{center}
\begin{tabular}{@{}r@{\quad}l@{\quad}l@{\quad}c@{\quad}c@{\quad}r@{}}
\(0\overset{\mathrm{s}}{,}087\) & from & \multicolumn{2}{l}{Arcturus observations,} & weight & 35\\
\(0{,}114\) & from & \(\alpha\) Persei & » & » & 55\\
\(0{,}137\) & from & \(\alpha\) Cassiopeiae & » & » & 29\\
\(0{,}115\) & from & \(\varkappa\) Draconis & » & » & 44.
\end{tabular}
\end{center}
\noindent\textls[120]{My} probable error therefore seems somewhat smaller than \textsc{Bessel}'s. I do not quite know how this comes about. \textsc{Bessel} has longer practice than I; his clock presumably beats somewhat more sharply than mine. Nor can my stronger magnification be the cause \textls[120]{of this}. The comparison of my stars among themselves shows that the declination plays only a \textls[120]{weak} part in it, and the probable error does not have the form \(\alpha\sec\delta\) (as \textsc{Bohnenberger} seems to believe), but the form \(\sqrt{\alpha^2\sec^2\delta+\beta^2}\), where \(\alpha\) depends on the error of seeing, \(\beta\) on the error of the ear, and where, as the comparison of my stars shows, \(\alpha\) must be \textls[120]{much} smaller than \(\beta\). In order to determine \(\alpha\), one must make the same experiment with stars standing \textls[120]{very} near the pole, which, however, I have not yet investigated particularly exactly; yet my \(\alpha\) may perhaps be only half as large as \textsc{Bessel}'s, which is very explicable by the stronger magnification and finer threads.
\clearpage\SourceLeaf{500}\HistoricalHead{103}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad 5TH PERIOD, REPSOLD CIRCLE.}
\noindent But that my \(\beta\) is also somewhat smaller than \textsc{Bessel}'s surprises me somewhat, as I said. It would be interesting to discuss these quantities for many observers and instruments. Since I can expect that with \textsc{Reichenbach}'s transit telescope \(\alpha\) and \(\beta\) will at least not turn out larger for me than with \textsc{Repsold}'s instrument, and the former has 7 threads, a one-year course will, if that instrument has the same stability as this one, certainly produce results just as reliable as a three-year course of Königsberg observations. I have no doubt that \textsc{Bessel} will lower his opinion of his instruments somewhat once he is in possession of the \textsc{Reichenbach} meridian circle.

»Soon I shall now also set the apparatus in operation in order to determine the graduation errors of the \textsc{Repsold} circle. On this I have already had several most remarkable experiences\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Notes on this are found in the \textit{Handbuch} Ba (15), S. 100—107. — \textsc{Brdl}.}\endgroup. I have not yet made very many solar observations, but all concur in giving \textls[120]{the same} result that the repetition circles\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. the observations with the \textsc{Borda} circle discussed above. — \textsc{Brdl}.}\endgroup{} have given. The polar altitude from solar observations is about \(5''\) smaller than from circumpolar stars; likewise my declinations of southern stars agree not with \textsc{Bessel}'s, but very closely with \textsc{Pond}'s, and if anything fall even beyond them. Meanwhile all this still proves nothing decisively. No one has yet undertaken investigations of the constant errors of the altitude-measuring instruments, not even \textsc{Bessel}. My opinion is that in this respect every instrument is an individual, and that we do not yet know the truth at all. Every instrument, by its construction as well as on account of the \textls[120]{flexures} of its parts, will have errors of the measured zenith distances of the form \(\alpha\sin z+\beta\cos z\); the second part drops out for instruments that can be reversed, thus not for \textsc{Pond}'s circle, but in all probability it is imperceptible. The first part alone, in my opinion, cannot be removed with certainty by any amount of equilibrating, and \textls[120]{I see absolutely no means of investigating it other than by the mercury horizon}. Unfortunately these observations are very laborious, and so far I have made only a couple, which show that \(\alpha\) can be only very small for \textsc{Repsold}'s circle. If \textsc{Bessel}'s circle were free of error, then, to judge from the re-
\clearpage\SourceLeaf{501}\HistoricalHead{104}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent sults, \(a\) would have to be about \(=-3\overset{\prime\prime}{,}3\) for \textsc{Pond}'s circle and \(=-4\overset{\prime\prime}{,}8\) for \textsc{Repsold}'s circle, which I find hard to assume; I should rather be willing to grant that \textsc{Pond}'s circle is free of error, and that \(a=-1\overset{\prime\prime}{,}5\) with me and \(=+3\overset{\prime\prime}{,}3\) with \textsc{Bessel}. Some difference between the center of the solar figure and the center of gravity always remains very probable to me\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. above S. 62 and 63. --- \textsc{Brdl.}}\endgroup. Unfortunately the uncertainty of the refraction is added to this; the solar observations may not be drawn in as well without a \textls[120]{petitio principii}, and with the circumpolar stars an uncertainty of 1 percent will probably always remain. My own observations would even show \textls[120]{very decisively} that \textsc{Bessel}'s refraction must be somewhat \textls[120]{diminished}, if the graduation errors did not first still have to be investigated. Until then I must still suspend my judgment.«

We see from the correspondence and from the material still extant that \textsc{Gauss} had drawn up an extensive plan of observations, of which he also carried out a large part, without, however, bringing it to completion and without publishing the results, with the exception of the planetary observations occasionally made in the meridian. In the inventory of the Göttingen observatory there is, besides the often mentioned \textit{diary} of the \textsc{Repsold} circle and the two \textit{diaries} of the \textsc{Reichenbach} meridian instruments, also a book with the title \textit{Rechnungen und Notizen, die Beobachtungen an den Meridiankreisen betreffend.} On its first pages this book contains, under the heading »List of stars to be observed«, a list of 316 stars, not completely filled in, by the way, in which the circumpolar stars predominate and are, moreover, listed and counted twice, corresponding to the observation in both culminations. The book further contains a very few notes and individual reductions of the observations at the \textsc{Repsold} circle and a compilation of the results up to the end of 1818 under the heading »Results of the observed zenith distances up to the end of 1818«. Here the polar altitude following from them is given under the assumption of the declinations according to \textsc{Bessel}, \textsc{Piazzi}, \textsc{Pond} and \textsc{Oriani}. Further, there are also found in the book some notes on the \textsc{Reichenbach} transit instrument and a compilation of reduction formulas.

According to the \textit{diary}, \textsc{Gauss}, in the period from 3 June 1818, after the in-
\clearpage\SourceLeaf{502}\HistoricalHead{105}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 5TH PERIOD, REPSOLD CIRCLE.}\HistoricalFoot{XI 2 Abh. \SourceUncertain{3}{s}.}{14}
\noindent sertion of the new threads, to 27 September, observed various principal stars on 83 days, and on some days only the sun or the pole star. The observations fall almost without exception in the time from noon or early afternoon until the late evening hours and usually concern 10 to 15 stars daily. In the period from the end of September to the end of October \textsc{Gauss} was in Lüneburg in order to carry out the measurements on the Michaelisturm mentioned on page 88. After his return he turned almost exclusively to the observation of circumpolar stars (cf. the letter to \textsc{Bessel} printed above on page 100). From 23 October 1818 to 21 August 1819 the \textit{diary} shows 141 days of observation in all, on which, besides the circumpolar stars, only occasional southern stars and the sun, and in July and August Jupiter and the comet 1819\,II, were observed. These observations too, which are particularly numerous in the period from April to May and comprise up to 30 stars daily, always fall in the hours from early afternoon to late evening.

On 23 August 1819 the circle was taken down, about which the following note is found in the \textit{diary}: »The circle was taken down on 23 August in order to prepare the piers for receiving the apparatus for examining the graduations, and to make other arrangements in the room. At the beginning of October the circle was set up again. Since the illumination of the threads, especially for small stars, had always been difficult so far, the illuminating mirror was ground plane anew and given a matt silvering. Since this too was found not yet sufficient to illuminate the extremely fine threads well at all times, I took them out and drew in stronger ones in their place, namely now 7 vertical ones«.

At the same time the serious observations also began at the \textsc{Reichenbach} transit instrument, which had already been set up in September 1818 (cf. further below), and \textsc{Gauss} now turned his chief attention to this instrument. After the circle had been set up again, the observations at the two instruments at first ran side by side. With the circle \textsc{Gauss} still frequently observed various principal stars in October; in November the observations become sparser, and with 20 January 1820 the \textit{diary} ends entirely; in this period only 24 days of observation can be established. The occasion for \textsc{Gauss}'s restricting his observa-
\clearpage\SourceLeaf{503}\HistoricalHead{106}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent tions with the \textsc{Repsold} circle and finally discontinuing them entirely was given by the arrival of the \textsc{Reichenbach} meridian circle, which was set up in October 1819.

He writes to \textsc{Olbers} on 1 May 1820: »But for the present I have little desire to observe much with the latter\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The \textsc{Repsold} circle. --- \textsc{Brdl}.}\endgroup{}, since the observations agree among themselves far worse than with the \textsc{Reichenbach} one, so that with the former I must always first make a much larger number of observations. According to the experience I have now gained, I ascribe this chiefly to the type of clamp, and I shall therefore in future also have a modified clamp fitted to the \textsc{Repsold} circle, with which the circle itself remains entirely free.«

A part of the observations at the circle \textsc{Gauss}, as already mentioned (see the footnotes above, pages 90, 91 and 103), reduced in the \textit{Handbuch} Ba (15) on pages 44---50, 63---85, 93---107. The reduction of the observations of the circumpolar stars from the period from 27 October 1818 to 27 June 1819 he carried out in the \textit{Handbuch} Bc (17), pages 147---182. In agreement with the \textit{diary} and with the letter to \textsc{Bessel} of 27 January 1819 (printed above on page 100), these records comprise, up to the last-named date, about 400 to 500, and in the whole period about 1000 observations of the stars named in the letter to \textsc{Bessel} and of some others, about 50 in number.

It will be noticed that \textsc{Gauss} made the observations at the \textsc{Repsold} circle, as also earlier those with the \textsc{Borda} circle and later those at the \textsc{Reichenbach} instruments, exclusively himself; only in the simultaneous observations of Jupiter and of the comet 1819\,II (Werke VI, S. 424) at the \textsc{Repsold} circle and at the transit instrument did \textsc{Harding} observe at the former, and also a few times at the latter; likewise, by way of exception, \textsc{Encke} in October 1819 and \textsc{Struve} in August 1820 observed some transits at the transit instrument together with \textsc{Gauss}. Nowhere else, except in the later years in which \textsc{Gauss} no longer observed regularly, is there any indication that \textsc{Gauss} left these instruments to anyone else for observing. \textsc{Olbers} makes an allusion to this effect in the letter of 2 June 1818; he writes: »You were so kind as to ask me recently
\clearpage\SourceLeaf{504}\HistoricalHead{107}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 5TH PERIOD, REPSOLD CIRCLE.}\HistoricalFoot{}{14*}
\noindent to propose to you, besides the usual ones, some further objects of observation. I know of nothing special just now. . . . . . . But could not an observatory so richly endowed with instruments, where, besides Professor \textsc{Harding}, you will seldom lack other skilled and zealous assistants either, besides the current usual observations also at once begin a great work, which indeed can only be completed in several years, but will afford a lasting benefit and promises many more discoveries? I mean a \textls[120]{revision} and \textls[120]{completion} of the French \textit{Histoire Céleste} of \textsc{Lalande}. You see that in this I count only on your assistants. For it would be inexcusable if you yourself wished to spend your time, so precious for science, on observations of the appulses of small stars to the threads of the telescope.« \textsc{Gauss} replies on 24 June: »I agree with you in regarding a revision of the \textit{Histoire Céleste} as a useful undertaking. But much \textls[120]{brilliant} yield is probably not to be expected from it, since most of that kind has been, or could have been, found already through \textsc{Harding}'s revision. . . . . . . Moreover, I have at present no young people here at all whom I could employ in such a task. It seems to me it would go most easily if many astronomers shared in it, and I would then gladly offer to undertake the revision of one or a few thousand stars.« \textsc{Wolf} says in his \textit{Geschichte der Astronomie}, page 522: »when, for example, the \textsc{Reichenbach} multiplying circle\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{The \textsc{Borda} circle is meant. --- \textsc{Brdl}.}\endgroup{} had been set up in Göttingen in 1812, \textsc{Encke} and \textsc{Nicolai} were indeed permitted, when \textsc{Gauss} observed, to hold the light and write down observations, but no one except \textsc{Gauss} was permitted to touch the instrument, and once \textsc{Encke} writes\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{C. \textsc{Bruhns}, \textit{Joh. Franz Encke,} Leipzig 1869.}\endgroup: »The circle by \textsc{Reichenbach}\textsuperscript{1)} is wonderfully beautiful, and even now \textsc{Gauss} puts on gloves when he touches it«.

On the occasion of the Hanoverian survey of the country, too, \textsc{Bessel} laments that \textsc{Gauss} loses a great part of his time in carrying out subordinate tasks; he writes in an undated letter at the beginning of 1823, after having spoken of the advantages of the survey of the country: »This, now, is the good, very good side of your undertaking, but the bad side I felt long before you complained about it; such a loss of time is not
\clearpage\SourceLeaf{505}\HistoricalHead{108}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent for you, and you should submit to it only insofar as is necessary for completing the theory of the subject. This can never be carried out as well in the study as in practice, since the needs present themselves only in practice; but one triangle or two would be enough to become acquainted with everything that might have escaped notice, and the rest should be done by N.\,N. and not by \textsc{Gauss}.« On the other hand it must be taken into account that \textsc{Gauss} did not dare to entrust the finer observations to \textsc{Harding} and had no other assistant. Remarks on the difficulties arising from this and from \textsc{Harding}'s position are found several times in the correspondence, in particular in the letter from \textsc{Gauss} to \textsc{Schumacher} of 4 March 1821 and in that from \textsc{Olbers} to \textsc{Bessel} of 26 April 1816.

\bigskip
\clearpage\endgroup
\GaussFitTablesfalse
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-505b}{}\HistoricalHead{108}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\begin{center}6. \textls[120]{Period}, \textsc{Reichenbach}\textls[120]{'s} \textls[120]{Instruments} 1818---1820.\end{center}
After the arrival of \textsc{Reichenbach}'s instruments, the transit instrument and the meridian circle, \textsc{Gauss} set about using both with his customary care; but here too his thorough occupation with them lasted only a comparatively short time, since the preparations for the Hanoverian land survey already began in the year 1820.

A description of the transit instrument\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Cf. also \textsc{Joh. A. Repsold}, \textit{Zur Geschichte der astronomischen Messwerkzeuge}, Bd. I, S. 102 and figure 144.}\endgroup{} is given by \textsc{Gauss} in the Göttingische Gelehrte Anzeigen of October 1819 (Werke VI, S. 422) and in the Berliner Astronomisches Jahrbuch for 1822 (Werke VI, S. 425); there he praises the excellent optics of the instrument, in which it is said to be superior to \textsc{Repsold}'s meridian circle. The probable error of the observation of a thread transit near the equator he finds, from almost 300 observed stars, to be \(0\overset{\mathrm{s}}{,}095\). He also emphasizes the device for reversing, which, by an arrangement made by the mechanic \textsc{Rumpf} in Göttingen, could be accomplished in about 5 minutes, whereas with \textsc{Reichenbach}'s circle it took about 8 minutes and with \textsc{Repsold}'s over half an hour.

To \textsc{Olbers} he writes on September 24, 1818: »I have now also set up \textsc{Reichenbach}'s transit telescope, but all sorts of things are still missing, so
\clearpage\SourceLeaf{506}\HistoricalHead{109}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 6. PERIOD, REICHENBACH INSTRUMENTS.}
\noindent that my observations actually have no value yet and are to be regarded only as provisional. I therefore now actually observe only the Pole Star by day, in order to obtain the thread intervals. These are only \(10\overset{\mathrm{s}}{,}3\) at the equator and the number of threads is 7. The threads themselves are, it is true, also from my antagonists, the spiders, but \textls[120]{much} coarser than \textsc{Repsold}'s; moreover the illumination is more uniform and the optical power of the telescope considerably greater. There is therefore no particular difficulty in observing Pallas, as well as the Nebulosa Aquarii (which is not possible in \textsc{Repsold}'s instrument, or at least failed several times for my eyes). On several evenings I have also observed the 4/6 satellite of Saturn with the transit instrument under good illumination; the optical effect of this instrument is truly magnificent. \(\beta\) Ursae minoris appears by day roughly as \PlanetVenus{} appears to the naked eye in the evening twilight; \(\alpha\) Librae I still observe now by day, whereas with \textsc{Repsold}'s circle I stopped this already four weeks ago; \(\alpha\) Herculis still shows itself very beautifully as a double star etc. For setting there is the same arrangement as on the Greenwich transit instrument, namely a circle with a spirit level on the telescope; so far, however, I find this arrangement more time-consuming than the usual one, where one has only One operation, as against two here. Small stars by day with the strongest magnification, which has a field of only \(9'\), I still often miss. Practice will probably help here« —

\noindent and in May 1819:

»My splendid \textsc{Reichenbach} transit telescope I have so far actually not been able to use in earnest at all, because the machine for reversing was still missing. This has now been completed by the local mechanic \textsc{Rumpf} and will be mounted in the next few days. Unfortunately I still lack only a second clock that could be compared with \textsc{Shelton}'s«

\noindent — and finally on September 16, 1819:

»You will recognize the harmony of the observations even better from the comparisons of \(\gamma\) and \(\beta\) Aquilae with \(\alpha\) Aquilae; it is the correction of the relative positions with respect to \(\alpha\) taken from \textsc{Bessel}'s tables that I present in the following table:
\clearpage\SourceLeaf{507}\HistoricalHead{110}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\begin{center}
\begin{tabular}{r@{\ \ }c@{\ \ }r@{\qquad}r@{\qquad\qquad}r@{\ \ }c@{\ \ }r@{\qquad}r}
& & \multicolumn{1}{c}{$\gamma$\hspace*{1.2em}} & \multicolumn{1}{c}{$\beta$\hspace*{1.2em}} & & & \multicolumn{1}{c}{$\gamma$\hspace*{1.2em}} & \multicolumn{1}{c}{$\beta$\hspace*{1.2em}}\\
July & 27. & $-0\overset{\mathrm{s}}{,}09$ & $+0\overset{\mathrm{s}}{,}03$ & August & 23. & $-0{,}04$ & $-0\overset{\mathrm{s}}{,}01$\\
» & 28. & $-0{,}08$ & $-0{,}03$ & » & 25. & $-0{,}01$ & $+0{,}17$\\
» & 29. & $-0{,}19$ & $+0{,}01$ & » & 26. & $+0{,}02$ & $-0{,}05$\\
» & 30. & $-0{,}17$ & $-0{,}11$ & » & 27. & $-0{,}06$ & $-0{,}08$\\
August & 1. & $-0{,}03$ & \multicolumn{1}{c}{$0$} & » & 28. & $-0{,}17$ & $-0{,}13$\\
» & 3. & $+0{,}05$ & $-0{,}05$ & September & 4. & $-0{,}01$ & $-0{,}22$\\
» & 4. & $-0{,}06$ & $+0{,}12$ & » & 5. & $-0{,}06$ & $-0{,}13$\\
» & 5. & $-0{,}06$ & $+0{,}01$ & » & 7. & \multicolumn{1}{c}{$0$} & $+0{,}01$\\
» & 11. & \multicolumn{1}{c}{---} & $+0{,}02$ & » & 8. & \multicolumn{1}{c}{---} & $-0{,}09$\\
» & 12. & $-0{,}14$ & \multicolumn{1}{c}{---} & » & 9. & $-0{,}13$ & $-0{,}11$\\
» & 13. & $-0{,}16$ & \multicolumn{1}{c}{---} & » & 10. & $-0{,}03$ & $-0{,}08$\\
» & 18. & $+0{,}01$ & $+0{,}02$ & » & 11. & $-0{,}08$ & $-0{,}13$\\
» & 19. & \multicolumn{1}{c}{---} & $-0{,}04$ & » & 12. & $-0{,}04$ & $-0{,}07$\\
» & 21. & $+0{,}09$ & $-0{,}08$ & & & &
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{r@{\quad}l}
In the mean, 24 observations of $\gamma$ & $-0\overset{\mathrm{s}}{,}061$\\
25 observations of $\beta$ & $-0{,}041$\\
\textsc{Bessel}'s new catalog gives for $\gamma$ & $-0{,}076$\\
for $\beta$ & $-0{,}032$.
\end{tabular}
\end{center}
»From this my theory of probability gives the probable error of One comparison
\begin{center}
\begin{tabular}{r@{\quad}l}
from $\gamma$ & $0\overset{\mathrm{s}}{,}048$\\
from $\beta$ & $0{,}055$\\
\hline
in the mean & $0{,}052$.
\end{tabular}
\end{center}
»Since this error is composed of the errors in two observed stars, the probable error of the observation of One star becomes
\[
=0\overset{\mathrm{s}}{,}037.
\]
»This agrees very closely with my result for the probable error of One appulse, which I have found \(=0\overset{\mathrm{s}}{,}095\).«

Not without interest is what he writes to \textsc{Olbers} about the reticle, namely on July 24, 1818: »The nebula in Aquarius I shall shortly
\clearpage\SourceLeaf{508}\HistoricalHead{111}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 6. PERIOD, REICHENBACH INSTRUMENTS.}
\noindent try to observe\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup{}. I only fear that with faint objects my threads are too \textls[120]{fine}. With the illumination that stars of the 8th and 9th magnitude tolerate, the eye already cannot see these threads without effort. And yet I would be reluctant to do without these fine threads, since the observations themselves, especially those by day, gain much in accuracy thereby. If I find that the observations of Pallas, e.g., will not go well, I may myself draw new, stronger threads in between my net, roughly according to the following figure:

\begin{center}
\begin{tikzpicture}[x=0.8cm,y=0.8cm,line cap=round]
\draw[line width=0.6pt] (0,0) -- (5.43,0);
\draw[line width=0.6pt] (0,-0.15) -- (5.43,-0.15);
\foreach \x in {0.45,1.55,2.67,3.82,4.95} \draw[line width=0.5pt] (\x,0.9) -- (\x,-1.0);
\foreach \x in {1.0,2.1,3.28,4.4} \draw[line width=1.2pt] (\x,0.9) -- (\x,-1.0);
\draw[line width=1pt,dash pattern=on 12pt off 4pt] (0.32,1.15) .. controls (-0.1,0.4) and (-0.1,-0.6) .. (0.3,-1.25);
\draw[line width=1pt,dash pattern=on 12pt off 4pt] (5.11,1.15) .. controls (5.53,0.4) and (5.53,-0.6) .. (5.13,-1.25);
\end{tikzpicture}
\end{center}

»The horizontal threads are in themselves already somewhat thicker and become clearly recognizable even with weaker illumination.«

Further on October 16, 1819, where he likewise speaks of \textsc{Repsold}'s circle: »Also, since the extremely fine threads\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{On \textsc{Repsold}'s circle. --- \textsc{Brdl}.}\endgroup{} could not well be illuminated so as to allow small stars to be observed too, I first took out the mirror and had it ground quite flat and silvered matt. But since even this would not help, I tore out the threads and drew in other, thicker ones. The arrangement of \textsc{Reichenbach}'s transit telescope has become so agreeable to me that I have \SourceUncertain{nachgeabmt}{imitated} it here and instead of the previous 5 threads have now drawn in 7 with narrower intervals (between \(10^{\mathrm{s}}\) and \(11^{\mathrm{s}}\) for the equator). Unfortunately at this time of year I no longer had much choice among spider threads, yet I have succeeded to my satisfaction. I think that there will now be no difficulty in observing the small planets too with this beautiful instrument.« In the letter to \textsc{Olbers} of May 1, 1820, \textsc{Gauss} expresses himself in great detail about the drawing-in of the threads, which, as we have seen in the foregoing, he carried out himself.

The \textit{Diary of the observations at the Reichenbach transit telescope}, still extant at the Göttingen observatory, begins with 26 August 1819. The observations made before this time are entered in the \textit{observation book} Pg (31\,b), S. 14\,---\,28; the latter cover the period from 27 July to
\clearpage\SourceLeaf{509}\HistoricalHead{112}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent 29 August\SourceUncertain{.}{\textperiodcentered}\quad The entries from 26 to 29 August are found in identical wording in both books. The records made directly at the instrument are probably not to be found here either. The first observations mentioned concern about 30 principal stars; besides these, the Sun, the Moon, Jupiter, Venus, Uranus and Comet 1819 II were observed. From 26 August to 27 December 1819 the \textit{diary} shows 53 days of observation. Then, according to a note in the \textit{diary}, it was taken down to improve the illumination and set up again on 31 December. From 1 January 1820 to 16 May 1821, 151 days of observation can be documented. In the summer of 1821 a long pause ensued, because \textsc{Gauss} was already occupied with the triangulation for the land survey. After the resumption of the observations on 23 October, the observations gradually become sparser. After March 1822 one finds in the \textit{diary} only isolated observations in November and December 1822, a single observation of the Moon in December 1823, and finally, after a long interruption, isolated observations in February and March 1851!

Under the date of 10 September 1827 there is an entry in the \textit{diary} on the measurement of the wire intervals of the transit telescope with the heliometer. In the \textit{handbook} Ba (15), S. 153, the stars observed from 26 August to 25 September 1819 are compiled under the heading “Fundamental stars at the transit telescope,” with data that apparently concern the clock error.

The observations of Saturn and Vesta of September 1819 and of Pallas and Mars of January 1820, made in between, have been published (Werke VI, S. 428). On the other hand, the observations of Mercury, Venus and Ceres, which can likewise be documented from the \textit{diary} (cf. Werke VI, S. 429), seem not to have been reduced.

Here too, as with the \textsc{Repsold} circle, the times of observation fall in the afternoon and late evening hours, only a very few in the morning hours.

Under the date of 8 May 1821, in connection with a note on the \textsc{Liebherr} clock, \textsc{Gauss} refers in the \textit{diary} to a “reversal book,” from which it may be supposed that he used still other notebooks in his observations, of whose whereabouts nothing has become known. Likewise the four
\clearpage\SourceLeaf{510}\HistoricalHead{113}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 6TH PERIOD, REICHENBACH INSTRUMENTS.}\HistoricalFoot{XI\,2 Abh.\ 3.}{15}
\noindent \textit{diaries} found subsequently at the Göttingen observatory have not been incorporated into the \textsc{Gauss} archive and were therefore overlooked in the preparation of Volume XI, 1.

In the years 1819—1822, at \textsc{Gauss}'s suggestion, the right ascensions of the Moon and of some moon stars were also observed by himself, by \textsc{Nicolai} in Mannheim, \textsc{Soldner} in München and \textsc{Encke} in Seeberg for the determination of the differences of longitude\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. the article by \textsc{Nicolai}, Astron. Nachr. 1, S. 7 and 2, S. 17 (also \textsc{Gauss}'s Werke VI, S. 443).}\endgroup{}, and \textsc{Bessel} and \textsc{Struve} later took part as well. The observations were continued for a number of years, but \textsc{Gauss} took part in them only until July 1820\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. the letter from \textsc{Gauss} to \textsc{Bessel} of 17 August 1820.}\endgroup{}.

On this occasion \textsc{Bessel} writes to \textsc{Gauss} on 10 January 1820: “Your proposal for joint observations of the Moon is excellent in every respect: first, it will provide us with the determination of the meridian differences; second, it will show most clearly how accurately one can observe the places; third, it will bring about a connection between the astronomers and observatories which can abolish much that is now no good and that is most repugnant to me, who would gladly live to see a truly active and vigorous cooperation. If \textls[120]{you} bring forward more things of this kind, an intimate connection will soon arise in place of the present foolish egoism; the time will return when the one takes pleasure in the work of the other. — It is a pity that I have not been able to take part in these observations; but do make such an arrangement once more, and indeed for the summer months, when the weather is more reliable,” to which \textsc{Gauss} replies on 5 March: “I have also sent \textsc{Struve} the list of the stars for comparison with the Moon. Since these observations are to be continued without interruption for the time being, the connection among the participants may perhaps lead further in other respects as well. In your last letter you denounce the foolish egoism of the present astronomers; I do not entirely understand this, nor some other things in the same letter. But I believe that at least most German astronomers do not deserve such a reproach; at any rate, those with whom I am in contact all seem to me to wish nothing more than to work with united efforts for the good of sci-
\clearpage\SourceLeaf{511}\HistoricalHead{114}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\begingroup\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent ence, just as they all painfully feel the demise of the journal\footnote{The “Zeitschrift für Astronomie,” founded by \textsc{Lindenau} and \textsc{Bohnenberger} in 1816 as a continuation of the defunct “Monatliche Korrespondenz,” appeared only until 1818, in which year v. \textsc{Zach} in Genua founded a new journal under the title “Correspondance astronomique.” — \textsc{Brdl}.}, which is naturally not replaced by the journal appearing in Genua. Whether foreign astronomers too might be equally inclined to connect their work with that of the German astronomers, I will not venture to decide; but in this respect it has surely not been much different at other times than it is now.”

\bigskip
\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip

\textsc{Gauss} felt the lack of a good clock particularly keenly. Already in the letter to \textsc{Olbers} of May 1819 he remarks (above S. 109) that he lacks “a second clock” “that could be compared with the \textsc{Shelton} clock.” Of the latter, which had been in use since 1770\footnote{Cf. above S. 52.}, he still says in his report to the board of curators of 9 February 1815\footnote{Werke XI, 1, S. 295.} that it was still good, but that two more were needed for the new observatory, which, however, were not among the most urgent needs. The two older pendulum clocks by \textsc{Kampe}\footnote{Above S. 44.} had long since ceased to come into consideration.

On 23 August 1819 he writes to \textsc{Olbers}: “Unfortunately things simply will not go any more with the \textsc{Shelton} clock; yesterday I had it cleaned, but at least for the first 18 hours afterward it has run just as irregularly as before. I shall watch it for a few more weeks and then try whether a regrinding of the teeth of the anchor, which, as has now become apparent, are after all considerably worn (in 48 years), will help. The excellence of the \textsc{Reichenbach} transit instrument is for the most part lost if the clock is not worthy of it.”

For this reason \textsc{Gauss} first borrowed one of \textsc{Repsold}'s clocks from him. At the beginning of May he received a \textsc{Liebherr} clock, as is evident from a letter to \textsc{Bessel} of 12 May 1820. The relevant passages of the letters may find a place here on account of their interest.
\clearpage\endgroup
\clearpage\SourceLeaf{512}\HistoricalHead{115}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 6TH PERIOD, CLOCKS.}\HistoricalFoot{}{15*}
\textsc{Bessel} wrote to \textsc{Gauss} on 30 April 1820: “My clock\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The \textsc{Repsold} one. --- \textsc{Brdl}.}\endgroup{} has been at \textsc{Repsold}'s, who has improved it very well. The anchor was worn down by grinding, for which reason \textsc{Repsold} has made a new one of oriental garnets, which, as is well known, are very hard stones. At my request he has also enclosed the whole movement in a tightly closing box of brass, so that there is an opening only at the bottom, through which hardly any dust will get into the clock, since the case is firmly glued and, besides its door, also has a frame covered with silk cloth. As a result of these improvements the clock ran perfectly well, so that for almost two months I saw it agree with sidereal time to within less than \(1^{\mathrm{s}}\); but with April it began to gain, so that in the end it gained almost half a second daily. The cause soon showed itself in a \textls[120]{very audible} friction at the anchor, which finally forced me to take the clock down. Viewed through a magnifying glass, one of the stones already seems to be a little worn again; I cannot explain this eternal grinding and rubbing at all, but I have tried yet another remedy, which may perhaps cure the evil. For it evidently comes from a lack of oil, and yet, when I took the clock down, I found that \textsc{Repsold} had put some on the anchor; I now believe that one must only try to \textls[120]{keep} the oil on the anchor, and that this will happen if one takes only an \textls[120]{extremely} small amount of it and applies it in such a way that it cannot leave the tooth; --- accordingly I have removed all the old oil and instead put a very small droplet on the middle of the teeth of the anchor, so that it can spread neither under the setting of the stones nor sideways. If the escape wheel does not gradually distribute it, this remedy must help. You would do me a great service if you could suggest to me a sure remedy for this evil; I am thereby risking the clock, which is after all one of the finest I know, and which, if its good rate could be made lasting, would leave nothing at all to be desired. Now that this clock has been set up again without any change to the pendulum, it follows sidereal time exactly, just as after its regulation in winter.”

\textsc{Gauss} replied to this on May 12, 1820: »As regards your clock, it seems
\clearpage\SourceLeaf{513}\HistoricalHead{116}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent to me almost as though you are now demanding somewhat too much of it. If in future my clock shows no greater anomalies than that, after it has remained within one second for 2 months, it gradually changes its daily rate by \(\frac{1}{2}\) second, I shall be very content. The \textsc{Repsold} clock, which I have used until now (as a makeshift, since the \textsc{Shelton} one is now quite useless for fine observations), shows far greater irregularities, just as yours did earlier. In that one the provisional wooden pendulum may be the main cause, which I shall have replaced by a compensation pendulum if the clock stays here (\textsc{Repsold} had lent it to me provisionally only as a favor). For ten days now I have also had the new \textsc{Liebherr} clock set up, but since its rate was adjusted to below one second the weather has been unfavorable, so that not many observations could be made. The few that I have made do indeed point to some irregularities, but I can as yet conclude nothing at all from this, especially since this clock does not yet have a case of its own. For the present only another one has been put in front of it, where I have often been obliged to open the upper door in order to hear the beat amid the noise in the daytime, so that frequent changes of temperature and perhaps other disturbances play a part. Yet even so, it seems, it runs considerably more uniformly than the \textsc{Repsold} one in its condition up to now.

»The \textsc{Shelton} clock, when I was restricted to it, showed certain irregularities which I cannot quite explain to myself; namely, it divided the day unequally; the error of the clock relative to sidereal time was often constant to within \(0\overset{\mathrm{s}}{,}1\) to \(0\overset{\mathrm{s}}{,}2\) during all the observations of one day, and according to the observations of the next morning it had then lost \(1^{\mathrm{s}}\), or even \(2^{\mathrm{s}}\), during the night; had it always been \(2^{\mathrm{s}}\) (or an even number), I would think it had once (or several times) failed to release, but, as I said, sometimes only \(1^{\mathrm{s}}\); moreover never a gain. This fault, whatever its cause may be, and which also remained after the clock had been cleaned, made it quite useless; moreover, on cleaning, the teeth of the anchor proved to be considerably worn, which is hardly surprising after it has run uninterruptedly for 50 years. I shall now have these teeth ground down and polished anew.«
\clearpage\SourceLeaf{514}\HistoricalHead{117}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 6TH PERIOD, CLOCKS.}
The following passages from the correspondence with \textsc{Bessel} may also be quoted:

\textsc{Bessel} to \textsc{Gauss} on June 1, 1820: »My clock continues to run excellently, and I do not doubt that it will remain so until an audible friction sets in again. Here you have the record since the anchor was last supplied with oil:

\begin{center}
\begin{tabular}{@{}r@{\ }r@{\quad}r@{\ \ }r|l@{\qquad\qquad\qquad}r@{\ }r@{\quad}r@{\ \ }r|l@{}}
April & 25. & $18^{\mathrm{h}}$ & $32^{\mathrm{m}}$ & $\;-4\overset{\mathrm{s}}{,}07$ & May & 11. & $14^{\mathrm{h}}$ & $55^{\mathrm{m}}$ & $\;-4\overset{\mathrm{s}}{,}30$ \\
 & 26. & 10 & 49 & $\;-4{,}04$ & & 12. & 5 & 9 & $\;-4{,}31$ \\
 & 28. & 10 & 4 & $\;-3{,}96$ & & 13. & 8 & 24 & $\;-4{,}30$ \\
 & 29. & 9 & 34 & $\;-3{,}92$ & & 14. & 9 & 24 & $\;-4{,}14$ \\
 & 30. & 6 & 59 & $\;-3{,}88$ & & 15. & 14 & 48 & $\;-4{,}21$ \\
May & 2. & 7 & 16 & $\;-3{,}64$ & & 16. & 4 & 5 & $\;-4{,}28$ \\
 & 3. & 13 & 15 & $\;-3{,}72$ & & 17. & 6 & 39 & $\;-4{,}52$ \\
 & 4. & 12 & 2 & $\;-4{,}10$ & & 18. & 10 & 9 & $\;-4{,}76$ \\
 & 8. & 14 & 47 & $\;-4{,}37$ & & 19. & 11 & 7 & $\;-5{,}04$ \\
 & 9. & 9 & 47 & $\;-4{,}55$ & \multicolumn{5}{l}{} \\
\end{tabular}
\end{center}

»Since the exact regulation of the rate fell in the cold season (February) and the rate then held good for a long time, the equality of this rate in the great heat of May is a very striking confirmation of the correctness of the compensation. --- So do not let \textsc{Repsold}'s clock out of your hands again! for one may presume of \textsc{Repsold} that he makes everything that follows even more perfect than what went before. --- It was interesting to me to learn of the fault of your old \textsc{Shelton}; the principle which I have laid down and followed a hundred times is confirmed more and more: a fundamental determination is good only if it is derived from observations covering at least one year; night and day and summer and winter often bring forth something of which we do not think, and also much that we do not recognize at all«.

\textsc{Gauss} to \textsc{Bessel} on March 11, 1821: »Unfortunately the astronomer always has nothing but trouble with clocks. My \textsc{Liebherr} clock ran excellently at first, but now it gains enormously in a way inexplicable to me; already some five or six times its daily rate had gained more than 2 seconds; when the pendulum had been screwed down somewhat, it ran
\clearpage\SourceLeaf{515}\HistoricalHead{118}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent slower at first, but soon accelerated again step by step more and more. Now I want to let it run for once, to see how far it goes. The temperature in the case, incidentally, has not been subject to any significant changes during the whole time, and the size of the oscillations has become only barely perceptibly smaller. Unfortunately my mechanic \textsc{Rumpf} has already been absent for four months; as soon as he returns, I will see whether cleaning etc. helps.«

Likewise \textsc{Gauss} writes to \textsc{Olbers} in April 1821: »I am in great trouble at my observatory with the \textls[120]{clocks}. I really have not a single one that is worth anything. The new \textsc{Liebherr} one ran excellently for half a year, but since then ever worse, and is now quite useless. It runs ever faster, so that its daily rate increased by \(15^{\mathrm{s}}\) during March; afterwards \textsc{Rumpf} cleaned it somewhat and made a small alteration, after which it again ran better for a short time, but soon it began the old game again, and now it again gains \(14^{\mathrm{s}}\) daily. I cannot guess the reason; the oscillations have become only a little smaller. As I hear, things have gone no better with \textsc{Soldner}'s clock, and he has thrown away the new escapement, from which so much was promised at first, and had an ordinary anchor made. How it has gone since then I do not know, but it is probable that it will in any case not run exquisitely, since the workmanship is only mediocre and only the escapement, ingenious in itself but artificial, was meant to render the mediocre workmanship harmless. The 50-year-old \textsc{Shelton} clock has also been thoroughly bad for 2 years. In the end there will probably be no remedy but to have a clock sent from England. Since you correspond a great deal with \textsc{Young}, you would perhaps have the kindness to inquire of him some time which artist now works best, what the price approximately is, and how long one must wait approximately after ordering?«

Even in February 1826 \textsc{Gauss} still complains in the letter to \textsc{Olbers} of February 19: »The indescribable badness of my clocks now spoils all observing here for me; but I have news that a regulator by \textsc{Hardy}, which H. R. H. the Duke of \textsc{Sussex} intends to present to the observatory as a gift, is to be dispatched shortly. With the greatest
\clearpage\SourceLeaf{516}\HistoricalHead{119}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 6TH PERIOD, REICHENBACH CIRCLE.}
\noindent reluctance I otherwise spend my time on work from which, for all the effort applied, nothing proper can come.«

On the \textsc{Hardy} pendulum clock, which he received soon afterwards, he reports in the Göttingische Gelehrte Anzeigen of June 1826 (Werke VI, S. 453).

\begin{center}\rule{6em}{0.4pt}\end{center}
\bigskip

On the 10th or 11th of August 1819 the \textsc{Reichenbach} meridian circle arrived in Göttingen, on the same day on which \textsc{Olbers} had just departed after a \(4\frac{1}{2}\)-day visit to \textsc{Gauss}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textsc{Gauss} to \textsc{Olbers} 23 August 1819, to \textsc{Bessel} 9 December 1819.}\endgroup. A note on the arrival of the circle is found in \textsc{Gauss}'s records of his observations with the transit instrument in the notebook Pg (31\,b), S. 19. The setting up, however, was delayed until about the beginning of October. For the period from 3 October to 27 December the said notebook, S. 33---42, contains notes on the preparatory investigations, the leveling of the axis, the determination of the thread distances and of the inequality of the pivots, and the adjustment of the azimuth and of the zenith point. \textsc{Gauss} writes to \textsc{Bessel} on 9 December 1819\,: »Now, it is true, the circle has been set up for some weeks, but the weather was so unfavorable that I have been able to make only a few observations and have not yet been able to put the finishing touch to the adjustments either. On such occasions as this, when the weather is so unfavorable, I feel very painfully the lack of a meridian mark, which in continued favorable weather I miss little or not at all, since all my piers show an almost absolute invariability with respect to their azimuthal position. I am still undecided what I shall do in this regard, and in this respect old \textsc{Schröter} could hardly have chosen the site of the observatory worse. The meridian line runs to the north and to the south through gardens which are thickly overgrown with trees. In the south there is indeed only one garden, which belongs to \textsc{Harding}'s father-in-law, a circumstance, however, which is rather disadvantageous, since he neither likes to do without the trees nor is willing to accept monetary compensation. With an entire stranger the dozen trees could long since have been removed for a compensation of about a hundred thalers. Meanwhile there is also the question whether much would be gained. The
\clearpage\SourceLeaf{517}\HistoricalHead{120}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent horizon there is bounded by a hill with dense (private) woodland; a meridian mark would therefore not be projected against the sky, and since in any case in this hilly region, where the air in the valleys is usually full of vapors, seeing toward the south is almost always worse, weeks, if not months, would often pass in which the mark could not be used even once. To the north, if an avenue were cut through, I would find a very fine terrain, where at a distance of one hour a mark on a bare hill would be projected against the sky. But by the standard of the south, where one garden cut across will cost about a hundred thalers, the compensation of the garden owners in the north would certainly amount to at least several thousand thalers, and then there is the negotiation with so many individuals, especially since, given the mild procedure of our government, absolutely everything would have to be done by way of amicable agreement. In this state of affairs I have yet another idea for the \textsc{Reichenbach} instruments, with which I intend shortly to make experiments, and I shall inform you of the result in the future.

»I shall be very glad if in future you will communicate to me frankly your experiences concerning the meridian circle, just as I shall with pleasure inform you of mine. So far there are still too few of them for much to be concluded from them, and because of the alterations, of which \textsc{Reichenbach} will also have informed you, I must now once more do without the use of the instrument for some time. Meanwhile I cannot refrain from conversing with you a little more about it.

»The telescope is very fine and seems to be only a little inferior to that of the transit telescope. Only I do not like the arrangement for correcting the line of sight. The adjustment \textls[120]{in the plane}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Index error of the zenith point, otherwise designated by \textsc{Gauss} as collimation error. --- \textsc{Brdl.}}\endgroup{} of the meridian we would gladly have spared \textsc{Reichenbach}; I shall never use it; had \textsc{Reichenbach} omitted it, the other adjustment \textls[120]{perpendicular} to the plane\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Correction in azimuth. --- \textsc{Brdl.}}\endgroup{} of the meridian would have become simpler and more independent. Admittedly, at least with my manner of observing, this matters chiefly only for the first time; neither on the \textsc{Repsold} circle nor on the transit telescope have I touched these
\clearpage\SourceLeaf{518}\HistoricalHead{121}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 6TH PERIOD, REICHENBACH CIRCLE.}\HistoricalFoot{XI 2 Abh. 3.}{16}
\noindent screws again since the first adjustment, since I prefer to take their change, which is in any case extremely insignificant, into account in the calculation. I feel painfully the great difference between reading the verniers\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnote[1]{Cf. above S. 91. In the year 1889 the verniers on the \textsc{Reichenbach} circle were replaced by reading microscopes. Cf. footnote 3). --- \textsc{Brdl}.}\endgroup{} and the microscopes. The former give (unless longer experience makes me judge otherwise in future), with greater exertion and greater expenditure of time, nevertheless much lower accuracy. Admittedly, with a meridian circle of this construction, which after all cannot be reversed every day, the use of microscopes would have been more questionable, because one would have had to be able to rely on their unchanged relation to the alidade for several weeks. Still, I should think the microscopes could magnify more. In the end this also holds of the spirit level, and perhaps with this circle the plumb line would have been preferable.«

After the building of the Königsberg observatory \textsc{Bessel} had at first observed with a 25-inch \textsc{Cary} Transit Circle; in October 1819, almost at the same time as \textsc{Gauss}, he received a \textsc{Reichenbach} meridian circle; he writes to \textsc{Gauss} on 5 March 1820 that this instrument was now in a condition fit for observing\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnote[2]{In 1842 \textsc{Bessel} received a circle by \textsc{Repsold}.}\endgroup.

Both now begin, as also on earlier occasions, to exchange their experiences in a lively correspondence, of which the most essential parts are printed in Werke XI, 1, S. 317---342.

A detailed report on the Göttingen circle\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnote[3]{Cf. also \textsc{Repsold}, \textit{Geschichte der astronomischen Messwerkzeuge}, S. 104. On the alterations made to the \textsc{Reichenbach} circle in the years 1887---1889 cf. E. \textsc{Grossmann}, \textit{Beobachtungen des Mondkraters Mösting}, Astron. Nachr., Bd. 137, S. 113 f.}\endgroup{} is given by \textsc{Gauss} in the Göttingische Gelehrte Anzeigen of June 1820 (Werke VI, S. 429). \textsc{Bessel} describes his own in the \textit{Königsberger Beobachtungen}, 6th section, S. III (\textsc{Bessel}'s Werke II, S. 34), in which his observational results are also recorded.

The \textit{Diary of the Observations at the Reichenbach Meridian Circle}, found subsequently at the Göttingen observatory, contains first the neatly entered records of a series of observations from 8 December 1819 to 4 January 1820 and then the following note: »Since the original clamp
\clearpage\SourceLeaf{519}\HistoricalHead{122}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent of both the circle and the alidade gave occasion to several misgivings, it was found necessary to prepare a modified clamp. For this purpose Mr. \textsc{von Reichenbach} needed the two adjusting screws, which I therefore sent off to Munich on 31 December 1819 together with the other necessary measurements. From the beginning one of the horizontal threads had also not been quite taut, and the slackness increased more and more. I therefore took out the reticle on 2 February in order to insert new threads. I wished to use this opportunity also to increase the number of vertical threads; but through contact with the wax with which the old threads were fastened, these too became partly slack, and I was therefore compelled to renew the whole reticle.

»The new reticle, consisting of seven vertical and two horizontal threads, was completed on 9 February; the horizontal ones are considerably closer together than before.

»The new clamp arms arrived on 14 February and were attached by Mr. \textsc{Rumpf} on 17 February. On the 18th additional lead was poured into the counterweight of the alidade and the instrument was set up. Some other small items forgotten by \textsc{Reichenbach}, which first had to be prepared here, delayed its readiness for use until the 21st.«

There then follows in the \textit{Diary} a series of observations from 21 February to 9 September 1820. Besides the determination of the polar altitude, it concerns the declinations of 34 circumpolar stars, which were observed in both culminations, and of 35 more southerly fundamental stars. The right ascensions of the latter had nearly all been determined by \textsc{Gauss} in the previous year with the transit instrument (cf. above S. 112); some of the circumpolar stars had been observed by him with the \textsc{Repsold} meridian circle (cf. above S. 105).

Besides this he simultaneously observed, as \textsc{Bessel} also did in August 1820, 20 zenith stars which \textsc{Schümacher} had observed in the previous year in Lauenburg for the determination of the polar altitude in connection with the Danish arc measurement\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Letters from \textsc{Gauss} to \textsc{Bessel} of 17 August and 7 December 1820, from \textsc{Bessel} to \textsc{Gauss} of 11 September and 20 November 1820.}\endgroup. In a letter to \textsc{Bode} of 3 September 1820 (printed in the \textit{Berliner Astron. Jahrbuch} for 1823, Werke VI, S. 433) \textsc{Gauss} states that the number of his observations since 21 February amounts to about 1200.
\clearpage\SourceLeaf{520}\HistoricalHead{123}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 6TH PERIOD, REICHENBACH CIRCLE.}\HistoricalFoot{}{16*}
\textsc{Gauss} reports on the observations of the circumpolar stars up to 19 March 1820 in the Göttingische Gelehrte Anzeigen of June 1820 (Werke VI, S. 431), but without giving the declinations; the declinations of \textsc{Schumacher}'s stars, of the Sun and of Mars from this period are found in the Berliner Astronomisches Jahrbuch for 1823 (Werke VI, S. 432 and 434). Otherwise he published nothing of this. His results, however, could for the most part be taken from the posthumous papers and from the correspondence with \textsc{Bessel} and worked up for Volume XI, 1. For in book Pe (27), under the title \textit{Resultate der Beobachtungen am Reichenbachschen Kreise für die einzelnen Sterne}, the results for the declinations of the fundamental stars (Werke XI, 1, S. 346---347) and of circumpolar stars (Werke XI, 1, S. 343---345) are contained, and in book Pf (28), under the title \textit{Resultate aus den Beobachtungen am Reichenbachschen Meridiankreise und am Mittagsfernrohr}, the \textit{Scheinbaren Zenitdistanzen des Äquators aus beobachteten Zirkumpolarsternen}. Besides these, there are found at the places named and in the booklet Pg (31\,b) notes on leveling, graduation errors and other matters.

The reversal of the meridian circle took place six times during this series of observations, and \textsc{Gauss} accordingly divided the series into seven periods, namely\textsuperscript{1}):\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{1) Cf. also the letters to \textsc{Bessel} of 12 May 1820 (Werke XI, 1, S. 320) and of 7 December 1820 (ibid. S. 329).}\endgroup
\begin{center}
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{\quad}l@{\quad}r@{\quad}c@{\quad}l@{\quad}r@{}}
I. & Period & 1820 & February & 21 & to & March & 19,\\
II. & » & & March & 20 & » & April & 12,\\
III. & » & & April & 12 & » & May & 27,\\
IV. & » & & May & 27 & » & July & 18,\\
V. & » & & July & 18 & » & August & 10,\\
VI. & » & & August & 11 & » & August & 18,\\
VII. & » & & August & 19 & » & September & 9.
\end{tabular}
\end{center}

Of his observations after September 1820, which will be discussed further below, \textsc{Gauss} reduced only a few. Already in the letter to \textsc{Bessel} of 7 December 1820 he says that for a long time he could not get to the reduction of the observations from the last three of the periods mentioned here; cf. the remarks Werke XI, 1, S. 357.
\clearpage\SourceLeaf{521}\HistoricalHead{124}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\textsc{Gauss} and \textsc{Bessel} first exchanged their results for the declinations of some of the 36 stars of the catalogue of \textsc{Maskelyne} published in 1805, cf. the letter from \textsc{Gauss} to \textsc{Bessel} of 1 June 1820 (Werke XI, 1, S. 323). In the further correspondence it turned out that the determinations of the two agreed to within a few tenths of a second, cf. the letter from \textsc{Gauss} to \textsc{Bessel} of 11 March 1821 (Werke XI, 1, S. 332), in which the former gives the declinations of 35 fundamental stars. The observations made by both of the zenith stars that \textsc{Schumacher} had observed in Lauenburg were also brought into agreement after some difficulties, and \textsc{Gauss} writes about this to \textsc{Bessel} on 7 December 1820: »I do not yet venture to express any judgment on the differences of our declinations; we must first compare much more experience. How fortunate one would have considered oneself only a few years ago with such an agreement, especially with an instrument of such small dimensions, which does not repeat and where the reading is really still the weak part.«

Meanwhile this agreement later proved to be illusory. When \textsc{Bessel} published his star positions in the year 1822 in the 7th section of the \textit{Königsberger Beobachtungen}\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Also \textit{Berliner Astron. Jahrbuch} for 1825 (\textsc{Bessel}'s Werke II, S. 248).}\endgroup), he placed them, on the basis of a new reduction, noticeably farther south than in his earlier communications to \textsc{Gauss} by letter, and now believed that from the Göttingen observations previously communicated to him by \textsc{Gauss} he had to conclude a diminution of the Göttingen polar altitude, which \textsc{Gauss} took as \(48\overset{\prime\prime}{,}7\)\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{Letter from \textsc{Gauss} to \textsc{Bessel} of 17 August 1820 (Werke XI, 1, S. 328).}\endgroup), by \(1\tfrac{1}{2}''\). This at first escaped \textsc{Gauss}, since in the following period he was occupied with the preparation for the Hanoverian arc measurement and the correspondence with \textsc{Bessel} had become sparser, and because he had also been reassured by the agreement with \textsc{Bessel} found earlier. To be sure, he had not yet got around to investigating the flexure of his instrument thoroughly; he intended to make up for this.

When he was finally made aware by \textsc{Olbers} in January 1824 (Werke XI, 1, S. 333) that \textsc{Bessel} thought \textsc{Gauss} had taken the Göttingen polar altitude \(1\tfrac{1}{2}''\) too large, he establishes that \textsc{Bessel}'s new declinations deviate from his own in the sense mentioned. He consequently investigates the flexure of his instrument by comparing his decli-
\clearpage\SourceLeaf{522}\HistoricalHead{125}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 6TH PERIOD, REICHENBACH CIRCLE.}
\noindent nations with the new ones of \textsc{Bessel} (Werke XI, 1, S.~338 and 348). Applying the flexure following from this, he again obtains agreement; his value of the polar altitude is confirmed and receives only a diminution of a few tenths of a second\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Letter to \textsc{Bessel} of 14 March 1824 (Werke XI, 1, S.~338).}\endgroup{} and thereby, incidentally, an almost perfect agreement with more recent determinations.

The difficulties that presented themselves to \textsc{Gauss} as to \textsc{Bessel} in taking account of refraction and of the flexure of the instruments led to many doubts in the reductions. The uncertainty of the former was almost entirely removed by \textsc{Bessel}'s new refraction tables\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{In the \textit{Fundamenta Astronomiae} (cf. above S.~59); brought by \textsc{Gauss} into a somewhat more convenient form (H. C. \textsc{Schumacher}, \textit{Sammlung von Hülfstafeln} 1822) and improved by \textsc{Bessel} in the \textit{Berliner Astron. Jahrbuch} for 1826 (cf. the letter from \textsc{Bessel} to \textsc{Gauss} of 7 November 1822).}\endgroup{}. In order to determine the influence of the flexure, \textsc{Bessel} had hit upon the idea of observing, besides the direct star image, the image reflected by an artificial horizon, (cf. letter to \textsc{Gauss} of 20 March and letters to \textsc{Olbers} of 11 May and of 3 August 1820, Werke XI, 1, S.~318f.) and \textsc{Gauss} had almost simultaneously likewise observed the image of the pole star in the water horizon (cf. letter to \textsc{Bessel} of 12 May 1820, Werke XI, 1, S.~323 and VI, S.~432). However, \textsc{Gauss} already says in the letter to \textsc{Olbers} of May 1819 (cf. above S.~103) that »every instrument, by its construction as well as on account of the flexures of the parts, will have errors of the measured zenith distances of the form \(\SourceUncertain{\alpha}{a}\sin z+\beta\cos z\)«, and that he sees »no means whatever« to »investigate« the coefficient \(\SourceUncertain{\alpha}{a}\) »other than by the mercury horizon«\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{The \textit{diary} of the \textsc{Repsold} circle first shows an observation of the pole star in the mercury horizon on 28 January 1819.}\endgroup{} (also Werke VI, S.~427). The proposal to escape the uncertainty in the determination of the zenith point by observation of the reflected image had already been made by \textsc{Bessel} in 1809 in the Berliner Astronomisches Jahrbuch for 1812\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{\textsc{Bessel}'s Werke II, S.~3 and 4.}\endgroup).

\textsc{Gauss}'s observations of the direct and of the reflected image of the pole star for the determination of the polar altitude, taking account of the flexure, from the years 1820 and 1824 are recorded in the treatise \textit{Bestimmung des Breitenunterschiedes zwischen den Sternwarten Altona und Göttingen} (Werke IX, S.~40
\clearpage\SourceLeaf{523}\HistoricalHead{126}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent to 47); they finally led to the value \(51^0\,31'\,47\overset{\prime\prime}{,}85\) for the Göttingen polar altitude (position of the \textsc{Reichenbach} meridian circle).

During the first series of observations with the \textsc{Reichenbach} meridian circle from February to September 1820, discussed in the foregoing, the first preparations for the Hanoverian arc measurement began; in May 1820 the King granted the means for the continuation of the Danish arc measurement through the Kingdom of Hanover and, after the news of this grant was already generally known, a ministerial decree of 30 June 1820 requested \textsc{Gauss} to submit, »on the manner and on the time at which this work can be undertaken, as well as on the costs that may be required and the other arrangements to be made«, a report\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. the essay by \textsc{Galle}, Paper 1 of this volume.}\endgroup{}; cf. letter to \textsc{Olbers} of 8 July 1820.

On 28 June 1820 \textsc{Gauss} writes to \textsc{Bessel}: “In general, much as I love astronomy, I nevertheless often feel only too keenly the burdensome side of the life of a practical astronomer without assistance, most painfully, however, in that because of it I can hardly ever get to any coherent larger theoretical work. My treatise on the application of the calculus of probability to the natural sciences, which will contain a new foundation of the method of least squares and a great deal else that is new, has been lying half-finished for more than a year already. I therefore hardly know whether I should be glad that the King has approved the continuation of the Danish arc measurement through the Kingdom of Hannover, with respect to which, incidentally, nothing definite has yet been decreed about the when and how of its execution.” Also in the letter to \textsc{Olbers} of 13 February 1821 he complains of the fragmentation of his time; he writes: “Until the end of January the sky here was almost continuously overcast, so that there is a large gap in my \textit{diary}. But even afterwards I have confined myself only to the comet observations and the transits of a couple of stars, having used the chance interruption of one of my lecture courses to take up again a theoretical work which I had already begun in 1818, but which, given my fragmented time and occupations so manifold, in part disagreeable and not always leaving the free serenity of mind needed for \textls[120]{such} work,
\clearpage\SourceLeaf{524}\HistoricalHead{127}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 6TH PERIOD, REICHENBACH CIRCLE.}
\noindent I had often laid aside again for long stretches of time. It is the new foundation of the so-called method of least squares, or rather a fairly extensive, more general investigation of which this is only One part. The first half is now completely finished, which I intend to submit to the Society shortly; the second, which is likewise finished except for a few things still to be reworked, can probably also be printed with it before Easter. You will find many a nice thing in it. With sorrow I feel how little, in my situation with \textls[120]{all} its incongruities, I can accomplish of what I might perhaps have accomplished under happier circumstances, and that probably even the greater part of my earlier \textls[120]{lucubrations} will perish with me. --- Forgive me, dearest \textsc{Olbers}, the outburst of a feeling which has become quite vivid in me again just now upon receiving a letter written with youthful fire by an 18\,year-old Florentine named \textsc{Libri}, who sent me a small, very promising treatise on higher arithmetic.”

His series of observations at the \textsc{Reichenbach} meridian circle discussed above ends on 9 September 1820; already on 12 September he traveled to Altona in order to confer with \textsc{Schumacher} about the choice of the baseline for the measurements and about the other arrangements. On 29 October he resumed his observations; in the period that followed, however, they were frequently interrupted and only partly reduced.

Whereas until then he had taken part in the arc measurement only insofar as he had sent his memorandum\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{This memorandum appears not to have been published anywhere; cf. also the letter to \textsc{Schumacher} of 12 August 1818 and the essay by \textsc{Galle}, S. 58.}\endgroup{} on the continuation through Hannover to the Privy Chamber Councilor v. \textsc{Arnswaldt}, Curator of the University of Göttingen, in August 1818, had taken part in \textsc{Schumacher}'s measurements near Lüneburg in October of the same year, had traveled once more to Lauenburg in June 1819 on the occasion of the setting up there of the \textsc{Ramsden} zenith sector, and had undertaken in September the journey to Altona just mentioned, and had also observed \textsc{Schumacher}'s zenith stars for comparison at the \textsc{Reichenbach} circle in August 1820 simultaneously with him, he now had to give up the main part of his time for this purpose.
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{525}\HistoricalHead{128}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\begin{center}\textls[120]{7. Period.}\quad\textls[120]{Lesser astronomical activity.}\end{center}
In the years 1821---1825 we see \textsc{Gauss} away from home for a large part of the summer and autumn months, occupied with reconnaissances and measurements for the arc measurement and the adjoining triangles. Alongside this go his reduction of the measurements and his theoretical investigations, from which there arose in December 1822 the prize paper \textit{Allgemeine Auflösung der Aufgabe, die Teile einer gegebenen Fläche auf einer anderen gegebenen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten Teilen ähnlich wird} and later, in October 1827, the \textit{Disquisitiones generales circa superficies curvas}. The composition of the \textit{Theoria combinationis observationum erroribus minimis obnoxiae} also falls in the first part of this period.

If \textsc{Gauss} had already complained earlier about the fragmentation of his time, the wish to exchange Göttingen for another place, where he could be more the master of his time, may now have stirred in him especially often. When \textsc{Bessel}, in his letter of 11 December 1823, expressed his joy that »now the greatest part of the loss of time« (the triangulation for the arc measurement proper) »has been overcome«, and in the same letter speaks of \textsc{Gauss}'s call to Berlin\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The negotiations about \textsc{Gauss}'s call to Berlin, which were first initiated in 1809 and taken up again in 1821 and 1824, dragged on until the year 1826. In the year 1821 \textsc{Schumacher} also made an attempt to draw \textsc{Gauss} to Hamburg. --- \textsc{Brdl.}}\endgroup{}, \textsc{Gauss} replies on 14 March 1824: »But do not by any means believe that I do not attach enough weight to your letter when I now inform you that I shall probably now engage in new surveying operations, which will not be completed in less than several years. In fact I shall not be bound by them for a moment, should a realization of the Berlin plans or other suitable invitations come about. But, dearest \textsc{Bessel}, this is not yet enough: you have expressed yourself in several letters so strongly about the slight value that you place on the results of the measurements, have in a certain measure reproached me for losing my time with them, have congratulated me that the loss of time was over. Great God, how wrongly you judge me. But it matters too much to me not to be wrongly judged by \textls[120]{you} for me not to
\clearpage\SourceLeaf{526}\HistoricalHead{129}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 7. PERIOD, ARC MEASUREMENT.}\HistoricalFoot{XI2 Abh. 3.}{17}
\noindent wish to justify myself to you. Truly, regarding the matter itself I think just the same. All the measurements in the world do not outweigh \textls[120]{one} theorem by which the science of eternal truths is truly carried further. But you should judge not the absolute but the relative value. A value of \textls[120]{this kind} the measurements undoubtedly have by which my triangle system is to be connected with \textsc{Krayenhoff}'s and thereby with the French and English ones. And however low you may rate this value, in my eyes it is nevertheless higher than those occupations which are interrupted by it. After all, I am \textls[120]{here} so far from being master of my time. I must divide it between lecturing (against which I have always had an aversion which, if not caused, has at least been increased by the feeling that always accompanies me in doing so, of throwing my time away) and practical astronomical work. However much joy I have always had in the latter, you will nevertheless grant me that when, amid the countless small and petty occupations involved, one lacks all real help, the feeling of losing one's time can be removed only if one is conscious of pursuing a \textls[120]{great important} aim thereby. But you have made this hard for the rest of us, since you have anticipated us and have already remedied most of the desiderata in so exemplary a manner. Little more now remains for the rest of us than to glean here and there.

»What, then, remains to me for such works, on which I myself could set a higher value, other than fleeting \textls[120]{spare hours}? A character other than mine, less sensitive to unpleasant impressions, or I myself, if many other things were different from what they are, might perhaps be able to gain even more from such spare hours than I can in \textls[120]{general}. As matters stand, I may not reject an undertaking which, although connected with a thousand hardships and perhaps wearing on my strength, is nevertheless really useful; which, to be sure, could also be carried out by others, while I myself under more favorable circumstances would do something better, but which certainly, if I do not take it upon \textls[120]{myself}, would \textls[120]{not} be carried out at all; finally, and this too I may not conceal from you, a matter which to \textls[120]{some} extent
\clearpage\SourceLeaf{527}\HistoricalHead{130}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent redresses the disproportion that exists between my official income — the same anno 1824 as it was fixed in 1810 under \textsc{Jérôme} — and the needs of a large family. But now not a word more about this \textls[120]{confidential} communication, to which I was compelled because it pained me to be wrongly judged by \textls[120]{you}.«

In this letter \textsc{Gauss} states clearly that observational astronomy was in the best hands with \textsc{Bessel}, and that his own work in other fields therefore seemed more important to him.

The \textit{diary} of the \textsc{Reichenbach} meridian circle shows in the period that followed the following number of days of observation, with the interruptions lying between them:

\noindent\hspace*{1.5em}\begin{tabular}{@{}c r@{\ }l l c r@{\ }l l r c@{}}
from & 29. & October & 1820 & to & 29. & May & 1821: & 55 & days of observation .\\
» & 2. & January & 1822 & » & 6. & February & 1822 & 4 & »\\
» & 19. & December & 1822 & » & 8. & January & 1823 & 7 & »\\
» & 7. & April & 1823 & » & 12. & April & 1823 & 6 & »\\
» & 6. & August & 1823 & » & 24. & August & 1823 & 6 & »\\
» & 17. & October & 1823 & » & 9. & December & 1823 & 15 & »\\
» & 5. & January & 1824 & » & 9. & May & 1824 & 42 & »\\
» & 5. & January & 1825 & » & 10. & April & 1825 & 26 & »\\
» & 1. & October & 1825 & » & 8. & November & 1825 & 10 & »\\
» & 2. & January & 1826 & » & 26. & November & 1826 & 91 & »\\
» & 22. & January & 1827 & » & 16. & May & 1827 & 19 & »\\
» & 13. & July & 1827 & » & 17. & December & 1827 & 54 & »\\
\end{tabular}

After this the observations become sparser. In May and June 1828, as well as in March 1829 and in April and May 1830, there are still some longer series of observations, in 1828 in all 34, in 1829 in all 29, in 1830 in all 31 days of observation; after that only isolated observations are entered: the years 1831 with 17, 1832 with 8, 1833 with 7, 1834 with 18, 1835 with 5 days of observation. After this there follows a long interruption; only in 1843 is there a single observation, in 1844 in all 3 and in 1846 in all 21 days of observation.

These observations are for the most part connected with the arc measurement.

Thus in the letter of 20 December 1823 \textsc{Gauss} proposes to \textsc{Schumacher} the
\clearpage\SourceLeaf{528}\HistoricalHead{131}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 7TH PERIOD, MEASUREMENT OF A DEGREE.}\HistoricalFoot{}{17*}
\noindent simultaneous observation of zenith stars in Altona and Göttingen, in order to compare the polar altitudes of the two places directly, provisionally by observing 11 stars with the meridian circles and later on a larger scale with the zenith sector; for \textsc{Schumacher} had found a difference of \(5''\) between the directly determined astronomical polar altitude of Altona and that transferred geodetically from \textsc{Gauss}'s Göttingen polar altitude, in which \textsc{Gauss} at once sees »a decisive proof of the irregular progression of the direction of gravity«\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup). The observations were begun at once in January 1824 at both places with the meridian circles, which explains the larger number of observing days in this period (see the preceding page); \textsc{Gauss} reports on them to \textsc{Olbers} on 28 February 1824: »A series of observations of zenith stars, made here and in Altona (January and February of this year) with the meridian circles, give the amplitude of the arc, independently of all absolute polar altitudes, \(=2^0\,0'\,58\overset{\prime\prime}{,}77\), thus \(4''\) smaller than the geodetic measurement with \textsc{Walbeck}'s dimensions of the earth. We find almost exactly the same difference at Lauenburg, where the zenith stars, observed there with the zenith sector and in Göttingen with the meridian circle, give the amplitude \(1^0\,50'\,29\overset{\prime\prime}{,}98\) and the geodetic measurement \(1^0\,50'\,33\overset{\prime\prime}{,}93\). I now no longer doubt at all the irregular progression of the direction of gravity and regard the agreement of Lauenburg and Altona as something accidental. Indeed, from Göttingen to the Brocken the deviation is in the opposite sense and more than twice as large; the geodetic measurement gives the amplitude \(0^0\,26'\,13\overset{\prime\prime}{,}99\), while the comparison of the astronomically determined polar altitudes (\(51^0\,31'\,48\overset{\prime\prime}{,}00\) and \(51^0\,58'\,11\overset{\prime\prime}{,}65\)) gives \(0^0\,26'\,23\overset{\prime\prime}{,}65\), or properly somewhat more still, since \textsc{Zach}'s place of observation was noticeably south (easily \(1''\)) of the triangulation point. Between the Brocken and Lauenburg the difference will therefore amount to almost \(15''\), and one cannot possibly attribute so much error to the \textsc{Lenoir} instrument, poor though it is.« \textsc{Gauss} pointed out how important it would be to repeat these observations at the same places with other instruments (the zenith sector). The observations with the sector that he had suggested were often postponed and finally, in the
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{In the letter to \textsc{Schumacher} of 7 November 1823.}\endgroup
\clearpage\SourceLeaf{529}\HistoricalHead{132}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent year 1827 (in April in Göttingen and in June in Altona), carried out by himself, and the results were made known in the \textit{Bestimmung des Breitenunterschiedes zwischen den Sternwarten Göttingen und Altona} (Werke IX, S. 5\,ff.). \textsc{Gauss} moreover determined the zenith distances\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke IX, S. 39.}\endgroup{} of the 43 stars used for this purpose, as well as their right ascensions, in the period from April to August 1927 with the \textsc{Reichenbach} meridian circle\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Ibid., S. 8. --- Cf. also the essay by A. \textsc{Galle}, treatise 1 of this volume, S. 120.}\endgroup. At times Lieutenant \textsc{Nehus} took part in these observations.

When \textsc{Gauss} showed in 1823 in his paper \textit{Neue Methode die gegenseitigen Abstände der Fäden in Meridianfernrohren zu bestimmen} (Astronomische Nachrichten 43, Werke VI, S. 445) that the crosshairs of a telescope can be observed through a second telescope placed opposite it, \textsc{Bessel} too had used the method of collimators in 1824 in order to determine the flexure at the horizon (Astr. Nachr. 3, S. 209, \textsc{Bessel}'s Werke II, S. 43). He writes about this to \textsc{Gauss} on 23 October 1824: »That you too have had the same idea by which I determined the horizontal flexure of the telescope of the meridian circles, I have heard through \textsc{Schumacher}; it is indeed not very encouraging that of so much of what I undertake I later become convinced that it would have happened without me as well; but I have long been at one with myself about this, and am also not able on that account to leave undone what seems useful to me«, to which \textsc{Gauss} replies on 20 November: »If in the coincidence of our ideas on the determination of the flexure of telescopes one of us two has lost something, then by ordinary views it would probably be I. But it fully suffices me that the procedure is now the property of astronomers, and I sincerely rejoice that it is you who has anticipated me in the \SourceUncertain{Bekanutmachung}{publication}. I myself have not yet made a serious application, for the two telescopes that are employed as aids should in my opinion not be too greatly inferior to the one to be tested, and I possess no two such; at least, given the location of my observatory, I could not mount the one properly without first having complicated devices made.«

\textsc{Gauss} made detailed investigations of the graduation errors of the \textsc{Reichenbach} meridian circle in July 1826, on which he reports in the letter to
\clearpage\SourceLeaf{530}\HistoricalHead{133}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad 7TH PERIOD, NADIR OBSERVATIONS ETC.}
\noindent\textsc{Bessel} of 20 November 1826 and in the \textit{Bestimmung des Breitenunterschiedes} (Werke IX, S. 46) (cf. also the undated letter to \textsc{Schumacher} of August 1826, as well as the letters from \textsc{Schumacher} to \textsc{Gauss} of 8 September 1826 and from \textsc{Gauss} to \textsc{Olbers} of 14 January 1827). In the posthumous papers the corresponding calculations are found in the book Pe (27), S. 28---37.

In the year 1826 \textsc{Bohnenberger}, in his paper \textit{Neue Methode den Indexfehler eines Höhenkreises zu bestimmen und die Horizontalaxe eines Mittagsfernrohrs zu berichtigen, ohne Lot und ohne Libelle} (Astron. Nachr., Bd. 4, S. 327), made his well-known proposal to determine the nadir point by means of the mercury horizon. \textsc{Gauss} used this method at once, and in order to obtain as level a mercury surface as possible, he had the vessel turned so that it tapered obliquely upward\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. the undated letter to \textsc{Schumacher} of July 1827 (Werke XI, 1, S. 342) and that to \textsc{Olbers} of 31 January 1829 (Werke XI, 1, S. 20).}\endgroup; he also later improved the illumination by removing the second eyepiece lens, so that there is no glass between the mirror inclined at \(45^0\) and the wire system (Werke VI, S. 472, cf. also Werke IX, S. 47). To \textsc{Bessel} he writes on 12 March 1826: »I too had had at the very beginning the same idea for determining the collimation error, which suggests itself so readily, but did not well see how it would be practicable. \textsc{Bohnenberger} has now proven it in practice, but I would have wished that he had been more detailed about the particulars of the arrangements. Indeed, to this very hour I still do not properly see its practicability with larger instruments. With strong magnifications I see no room for attaching the illuminator, and without using strong magnifications one does not, after all, obtain an adequate precision. By way of trial I have had a glass mirror inserted into the weakest magnification of the telescope of the meridian circle and an opening made at the side, but in the first trials, made yesterday, I did not succeed here either in obtaining a usable illumination of the reticle. No less difficult, it seems to me, is to procure the means for fine motion«, and on 20 November 1826: »Since moreover I now determine the collimation error daily by observing the nadir point in the mercury mirror (a method which gives an incomparable precision, and which I consider one of the most important ad-
\clearpage\SourceLeaf{531}\HistoricalHead{134}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent vances of practical astronomy), the observations obtain an agreement that considerably surpasses all earlier ones.« \textsc{Gauss} in fact seems to have expressed himself on the method of determining the nadir already in a letter, no longer extant, to \textsc{Reichenbach} of 11 January 1813, to which the latter replied on 23 January\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{\textsc{Repsold}, \textit{Geschichte der astronomischen Messwerkzeuge}, I, S. 119.}\endgroup): »The application of the artificial horizon to the vertical setting of the circle and to the rectification of the small transverse spirit level is a very good and applicable idea.« At that time \textsc{Gauss} had just begun his observations with the \textsc{Borda} circle, to whose spirit level \textsc{Reichenbach}'s remark undoubtedly refers, and had in any case arrived at this idea in the course of them.

During the period of the observations with the \textsc{Reichenbach} meridian circle \textsc{Gauss} also undertook some investigations on the \textls[120]{proper motion of the solar system}, of which he likewise published nothing. His first attempts at this fall in the year 1819, in which at his instigation this problem was set as a prize question by the Göttingen Society\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{Werke XI, 1, S. 405.}\endgroup). Of these attempts, however, nothing has been preserved, as \textsc{Gauss} himself says in the letter to \textsc{Olbers} of 18 December 1821\,\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\GaussNewcommand{\thefootnote}{3)}\footnotetext{Ibid., S. 408.}\endgroup). He seems in this to have confined himself to some preliminary investigations according to the general principle by which, through the assumed direction of the solar motion, one can »explain away as much as possible of the observed proper motions of the stars«\,\begingroup\GaussNewcommand{\thefootnote}{4}\footnotemark\GaussNewcommand{\thefootnote}{4)}\footnotetext{Ibid., S. 409.}\endgroup).

His investigations in the winter of 1821---22 were prompted by the letter from \textsc{Olbers} of 25 November 1821, in which \textsc{Olbers} reports on his own attempts. Already \textsc{Herschel}\begingroup\GaussNewcommand{\thefootnote}{5}\footnotemark\GaussNewcommand{\thefootnote}{5)}\footnotetext{Three papers in the Philosoph. Transactions, London, 1783, 1805, 1806; see the exact citation Werke XI, 1, S. 449 footnote.}\endgroup) had found, from the proper motions established by \textsc{Maskelyne}, a point in the constellation of Hercules for the apex. \textsc{Bessel} too had made some attempts of this kind on the occasion of his determination of the proper motion of stars\,\begingroup\GaussNewcommand{\thefootnote}{6}\footnotemark\GaussNewcommand{\thefootnote}{6)}\footnotetext{\textit{Fundamenta Astronomiae}, 1818, S. 308\,f. --- On the occasion of his investigation of the proper motions, \textsc{Bessel} had computed the poles of proper motion for the 71 stars with the largest motions, in order to establish a parallelism in these motions. He did not find \textsc{Herschel}'s result confirmed thereby.}\endgroup). He
\clearpage\SourceLeaf{532}\HistoricalHead{135}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 7TH PERIOD, MOTION OF THE SUN.}
\noindent writes about this to \textsc{Gauss} in the undated letter of December (?) 1822\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Werke XI, 1, S. 427.}\endgroup: "It is indeed not difficult to find the point which gives the maximum of the projections of the motions onto the great circles drawn to the stars; but without having investigated it more closely, I do not believe, after plotting on a globe the determination of the poles given in the \textit{Fundamentis}, that the maximum would differ so much from the minimum that motion in \textls[120]{one} direction would follow from it with great probability."

If one projects the annual proper motion of a star onto the great circle passing through the star and the apex, that is, if one constructs the triangle with the vertices initial position \(P\), final position \(P'\) of the star, foot \(Q\) of the perpendicular, then according to \textsc{Gauss}'s first definition in the letter to \textsc{Olbers} of 18 December 1821, \(\Sigma\,\overline{P'Q}^2\) is to be a minimum. He adds, however, that this definition, in which magnitude \textls[120]{and} direction of the proper motion are taken into account and in which therefore the stars with large proper motion receive too great a weight, "if it is the right one at all, is so only in the present state of our knowledge, where only for a smaller number of proper motions \textls[120]{observed} on the celestial sphere do we know the \textls[120]{direction} with some accuracy." He improves it at once, in the following letter of 15 January 1822, into another one, in which only the directions of the proper motions are taken into account. Namely, he projects the arc of the great circle between the present position of the star and the antiapex \(P\) onto the great circle of the proper motion. If \(T\) is the foot of the perpendicular, then \(\Sigma\sin^2\overline{PT}\) is now to be a minimum. This is the same condition that \textsc{Kobold} and \textsc{Harzer} later took as the basis of their investigations.

In both of the definitions mentioned, however, \textsc{Gauss} excludes the "unfavorable" stars, i.e. those that move away from the antiapex. He computes by the latter formula and so finds from the proper motions of 70 of \textsc{Bessel}'s stars\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Of the 71 stars of \textsc{Bessel} mentioned on the preceding page, \textsc{Gauss} omits the star 42 Comae, which has the smallest proper motion, because he divides the stars according to their proper motion into groups of ten each, presumably because different weights might be due to these groups; cf. the division into groups below S. 139, as well as Werke XI, 1, S. 453--454 and note 12), ibid. S. 487.}\endgroup{} for the apex the value: \(259^0\,40'\), \(-3^0\,49'\),
\clearpage\SourceLeaf{533}\HistoricalHead{136}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent as well as the point \(180^0\) away from it, since the equation entails such a double solution. He decides for the former value, because of the 30 stars with the largest proper motions 19 approach this point. This result, however, seems suspicious to him, because of the 71 stars of \textsc{Bessel} 48 move toward the south and only 23 toward the north, and therefore the apex can hardly lie so far south.

He therefore tries another method\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{In the letter to \textsc{Olbers} of 22 January 1822, Werke XI, 1, S. 419.}\endgroup{} according to the principle that as few stars as possible should be "unfavorable", by choosing the points \(Q\) which lie on the great circle of the proper motion at \(90^0\) from the present position of the star in the sense of the proper motion. For all stars approaching the antiapex the distance of the points \(Q\) from it is smaller, for all unfavorable ones greater, than \(90^0\). If one then determines a great circle such that as many points \(Q\) as possible lie in the one hemisphere and as few as possible in the other, then apex and antiapex form the poles of this great circle. He simplifies the computation by seeking "only the common center of gravity of all the \(Q\)'s (in the interior of the sphere)"; "the radius drawn through it, extended, will give, if not exactly, yet very nearly the most advantageous \(P\) on the sphere". After correcting a small computational error he thus finds for the apex the position: \(266^0\,18'\), \(+34^0\,48'\). The apparent paradox that his computation by the earlier formula yields so considerably different a value he explains by the fact that in the successive approximations more and more stars are excluded as apparently unfavorable. He therefore begins the computation anew, regarding as unfavorable only those 12 stars which had turned out to be such by the center-of-gravity computation, whereas their number in the first computation was 23. He expresses the corresponding condition in the equation \(\Sigma\sin^2\overline{PT}+n=\) minimum, where \(n\) denotes the number of unfavorable stars. In the next letter to \textsc{Olbers}, of 29 January 1822\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke XI, 1, S. 423 f.}\endgroup{}, he improves this formula into
\[
\Sigma\sin^2\overline{TP}+\Sigma\sin^2\overline{SP},
\]
\noindent where the first term holds for the favorable stars and has the same meaning as before, while in the second, which holds for the unfavorable stars, \(\overline{SP}\) denotes the
\clearpage\SourceLeaf{534}\HistoricalHead{137}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 7TH PERIOD, MOTION OF THE SUN.}\HistoricalFoot{XI{\scriptsize 2} Abh.\ 3.}{18}
\noindent distance of the star from the antiapex. The sum of the squares of the sines of the distances of the unfavorable stars from the antiapex is thus to be as small as possible, evidently because for a star standing nearer to the antiapex the unfavorable proper motion is more probable.

A principal difficulty in the problem remained the question which stars are to be regarded as favorable and which as unfavorable. In order to reach as good a decision as possible here, \textsc{Gauss}, as his letter to \textsc{Olbers} of 29 January 1822 and a drawing extant among the posthumous papers\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke XI, 1, S.~451 and 452.}\endgroup{} show, used a graphical method. He seeks to determine first, approximately and graphically, the point on the celestial sphere from which as few stars as possible move away. The region in which this point lies he determines in the following way\,:

If one passes through the position of a star a great circle perpendicular to its proper motion, this circle divides the sphere into two hemispheres, of which that one is favorable for the position of the antiapex into which the star passes over by its proper motion. If one now draws on a globe the said circles for all the stars used, these divide the whole surface of the sphere into triangles, quadrilaterals and other polygons. The sides of these polygons divide the celestial sphere in such a way that the interior of each polygon, with respect to each star, belongs either to the favorable or to the unfavorable hemisphere. If one then seeks out that polygon whose interior is least unfavorable, i.e. from whose interior the fewest stars move away, this forms the most probable region for the antiapex. To carry out the drawing for the whole globe is impossible even with a not very large number of stars\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. the letter to \textsc{Argelander} of 16 February 1838, Werke XI, 1, S.~435.}\endgroup. \textsc{Gauss} carried it out on a sheet of paper for the region of the sky in which, according to his earlier computations, the antiapex had to lie approximately. He thus finds as the most probable region for the antiapex the quadrilateral with the vertices\,:
\[
\begin{array}{r@{\,}r@{}c@{}r@{\,}r}
78^0 & 40\rlap{$'$} & {}-{} & 30^0 & 40\rlap{$'$}\\[2pt]
78 & 42 & {}-{} & 30 & 57\\[2pt]
79 & 13 & {}-{} & 31 & 9\\[2pt]
80 & 4 & {}-{} & 30 & 32.
\end{array}
\]
\clearpage\SourceLeaf{535}\HistoricalHead{138}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent From the points lying within this quadrilateral only 11 stars move away, while the remaining 60 approach them.

On the basis of this finding, \textsc{Gauss} could now have computed by his last-mentioned formula. He does not do so, however, although in a note apparently dating from the year 1838\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke XI, 1, S. 438.}\endgroup{} he calls that formula the »best method«. Rather, he now intends to compute by another method, which corresponds to those later applied by \textsc{Bravais} and \textsc{Airy}. It rests on making the sum of the squares of the peculiar motions of the stars a minimum. He gives the corresponding formula in the already mentioned letter to \textsc{Olbers} of 29 January 1822\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Ibid., S. 424.}\endgroup, where he calls this method a perfecting of his method of the last letter and says that it will thereby »probably in the end be the \textls[120]{true} one and the one most naturally to be connected with the calculus of probabilities.« No note on the derivation of the formulas is found in the posthumous papers; they can, however, be derived in the same way that \textsc{Airy} used. Nor did \textsc{Gauss} at first compute by these formulas, because he first wanted to obtain more accurate values for the proper motions. He says in his letter to \textsc{Bessel} of 15 November 1822\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Ibid., S. 426.}\endgroup: »In the future I shall therefore take up this work again, but only when I have more time, and then I also wish first to determine anew all the observed proper motions, for which I must first get back into continuous observing, which can hardly happen before 1824. A great deal, to be sure, is already found in my observations of 1820\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Ibid., S. 343 and 346. --- \textsc{Brdl}.}\endgroup, most of which, however, has not yet been computed.«

He did not, however, return to this subject until he was sent \textsc{Argelander}'s treatise \textit{Über die eigene Bewegung des Sonnensystems}\begingroup\GaussNewcommand{\thefootnote}{5)}\footnote{Mémoires présentés à l'Académie de St. Pétersbourg, 1837, S. 561\,ff.}\endgroup{}. In the years 1827 to 1830, at the Åbo observatory, with the \textsc{Reichenbach} meridian circle set up there in 1827, \textsc{Argelander} had observed chiefly the stars with larger proper motion and thereupon published his catalog\begingroup\GaussNewcommand{\thefootnote}{6)}\footnote{560 \textit{stellarum fixarum positiones mediae ineunte anno} 1830, Helsingfors 1835.}\endgroup{} of 560 stars. He based his investi-
\clearpage\SourceLeaf{536}\HistoricalHead{139}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 7TH PERIOD, MOTION OF THE SUN.}\HistoricalFoot{}{18*}\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent gations of the proper motion of the sun on those stars whose annual proper motion he found, from the comparison of his catalog with the star places derived by \textsc{Bessel}\footnote{\textit{Fundamenta}, S. 137 f,} from \textsc{Bradley}'s observations, to be greater than \(0\overset{\prime\prime}{,}1\). In this way 390 stars resulted.

After receiving \textsc{Argelander}'s treatise, \textsc{Gauss} wrote to him on 16 February 1838\footnote{Werke XI, 1, S. 433.} and described to him his graphical method, by which he had sought the polygon (quadrilateral) from whose interior the fewest stars depart. He remarks that his determination from 71 stars agrees closely with \textsc{Argelander}'s result and adds that it would be more natural to make a minimum not the number of unfavorable stars but the sum of the squares of the sines of their apex distances, a principle that he had already stated in the letter to \textsc{Olbers} of 29 January 1822.

\textsc{Gauss} does not mention in the letter to \textsc{Argelander} his method given last in the just-mentioned letter to \textsc{Olbers} of 29 January 1822\footnote{Ibid., S. 424.}; but he now computes by this method, using the 390 stars also used by \textsc{Argelander}, but determines their proper motions himself by comparing \textsc{Argelander}'s catalog with the \textsc{Bessel-Bradley} catalog, because he had discovered several computational errors\footnote{\textsc{Gauss} expresses himself on \textsc{Argelander}'s treatise, besides in the passages from letters to \textsc{Olbers} printed in Werke XI, 1, also in the letter to \textsc{Schumacher} of 30 March 1838, Werke XII, S. 273, which became known only after the appearance of Volume XI, 1.} in \textsc{Argelander}. He arranges the stars by the size of their proper motions and sets up a ranked list\footnote{Werke XI, 1, S. 462---465.} in groups of 10 stars each. He then computes the apex first from groups of 10, then from groups of 30, 60 and more stars, and finally the overall result from all of them\footnote{Cf. the treatment of the corresponding notes from the posthumous papers by O. \textsc{Birck}, Werke XI, 1.}. From the groups of 60 each, the last group having 90 stars, he finds, e.~g., the following values\footnote{In the letter to \textsc{Olbers} of 5 April 1838, Werke XI, 1, S. 443 and 444.} for the apex (equinox 1792,5):
\clearpage\SourceLeaf{537}\HistoricalHead{140}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\begin{center}
\begin{tabular}{c@{\qquad}r@{\enspace}l@{\qquad}r@{\enspace}l}
Group & \multicolumn{2}{c}{\(\alpha\)} & \multicolumn{2}{c}{\(\delta\)}\\
I. & \(251^0\) & \(58'\) & \(+37^0\) & \(50\)\\
II. & \(260\) & \(10\) & \(+33\) & \(45\)\\
III. & \(256\) & \(53\) & \(+41\) & \(46\)\\
IV. & \(273\) & \(47\) & \(+16\) & \(56\)\\
V. & \(248\) & \(54\) & \(+16\) & \(17\)\\
VI. & \(270\) & \(46\) & \(+11\) & \(45\)
\end{tabular}
\end{center}
\noindent and as the final result\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote}}\footnotemark[1]\footnotetext[1]{Werke XI, 1, S. 444.}\endgroup): \(261^0\,51'\), \(+27^0\,6'\).

He repeats the computation, now arranging the stars in 5 classes according to the sines of their apex distances, and thereby obtains the following values\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote}}\footnotemark[2]\footnotetext[2]{Ibid., S. 479.}\endgroup) (equinox 1792,5):
\begin{center}
\begin{tabular}{c@{\qquad}r@{\enspace}l@{\qquad}r@{\enspace}l}
Class & \multicolumn{2}{c}{\(\alpha\)} & \multicolumn{2}{c}{\(\delta\)}\\
I. & \(272^0\) & \(36'\) & \(+33^0\) & \(11'\)\\
II. & \(261\) & \(17\) & \(+36\) & \(26\)\\
III. & \(249\) & \(19\) & \(+21\) & \(18\)\\
IV. & \(258\) & \(2\) & \(+24\) & \(17\)\\
V. & \(272\) & \(38\) & \(+23\) & \(11.\)
\end{tabular}
\end{center}
\noindent The overall result following from this, \(261^0\,31'\), \(+27^0\,20'\), deviates somewhat from the previous one, presumably owing to minor computational errors. In his letter to \textsc{Olbers} of 5 April 1838\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote}}\footnotemark[3]\footnotetext[3]{Ibid., S. 441.}\endgroup) he remarks on the striking fact that, in the division into groups, the last groups, those of the less strongly moving stars, yield a considerably more southerly apex: »This, to be sure, differs little from \textsc{Argelander}'s final result. However, the combining of the last three groups into one is not really admissible, first because in themselves the small motions give lesser reliability, and therefore unequal weight would have to be assigned to the following groups, whose correct estimation, however, has peculiar difficulties. But secondly, and this is infinitely more important, because (cf. the above 6 groups) the latter groups so unmistakably indicate a more southerly point, which arouses the well-founded suspicion that a \textls[120]{constant} cause is at play. Such a con-
\clearpage\SourceLeaf{538}\HistoricalHead{141}{R}{PRACTICAL AND SPHERICAL ASTRONOMY. 7TH PERIOD\SourceUncertain{,}{.} MOTION OF THE SUN.}
\noindent stant cause would exist if \textls[120]{on average} \textsc{Bradley}'s declinations were too southerly, or \textsc{Argelander}'s too northerly, or if both occurred at once. Evidently the results are thereby falsified (in the sense of declination), and the more so the smaller the observed proper motion is. From an admittedly very rough and very precarious estimate I judge that, to remove this discordance, one would have to assume that the observed 75\,year motion in declination is on average about \(4''\) too large (too northerly). I would not absolutely deny the possibility of \(-2\overset{\prime\prime}{,}5\) with \textsc{Bradley} and \(+1\overset{\prime\prime}{,}5\) constant average error with \textsc{Argelander}. Also a more rigorous computation, which however would require almost insurmountable labor, might \textls[120]{perhaps} give somewhat less than \(4''\). If the explanation were the correct one, the true declination might well reach \(40^0\).«

In the winter of 1825/26, after his return from his last journey, undertaken for the purpose of his geodetic measurements, \textsc{Gauss} writes on 12 February \SourceUncertain{1826}{1826} to \textsc{Schumacher}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{He expresses himself similarly in the letter to \textsc{Olbers} of 19 February 1826.}\endgroup: »I have hardly during any period of my life worked so strenuously and yet produced comparatively so little net yield as in this winter. But so it often goes with mathematical exertions, where the work cannot be completed like the making of a shoe over a given last. At times this winter I have occupied myself for weeks, for months with a problem without being able to solve it to my satisfaction. I was somewhat surprised at your remark, as though my fault consisted in subordinating the matter too much to the finished form. During my whole scientific life I have always had the feeling of precisely the opposite, i.e. I feel that the form could often have been more finished and that negligences have remained in it. For surely you will not understand it as though I would accomplish more for science if I contented myself more with supplying individual building stones, bricks etc., instead of a building, be it a temple or a hut, since in a certain sense the building too is after all only a form of the bricks. But I am reluctant to put up a building in which principal parts are missing, even though I care little for the outer finery. In no case, however, even if you were otherwise right with your
\clearpage\SourceLeaf{539}\HistoricalHead{142}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent reproach, does it fit my complaints about the present work, where only what I call matter counts; and likewise I can assure you definitely that, though I like to give a pleasing form as well, this takes, or in earlier works took, comparatively only very little time and strength. But I feel my external circumstances most oppressive in urgent work, and lecturing, for example, has been indescribably exhausting for me this winter, and things that are easy in themselves often become very hard for me in the process. Whether I should regard my survey work as finished or not, I myself do not yet know.«

In the period that now followed, \textsc{Gauss} also occupied himself again with number-theoretic investigations and had thereby returned to an occupation which for several years he had had to forgo or at least greatly restrict. Until the year 1832, mathematical and mathematical-physical investigations now stand in the foreground. In 1828 there appeared, besides the \textit{Disquisitiones generales circa superficies curvas}\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Werke IV, S. 217.}\endgroup{}, his papers \textit{Theoria residuorum biquadraticorum, Commentatio} I\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Werke II, S. 65.}\endgroup, and the \textit{Supplementum Theoriae combinationis observationum}\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{Werke IV, S. 55.}\endgroup, which he had already presented to the Göttingen Society in 1825 and 1826; finally in 1829 the \textit{Principia generalia theoriae figurae fluidorum in statu aequilibri}\begingroup\GaussNewcommand{\thefootnote}{4}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotetext{Werke V, S. 29.}\endgroup{} and in 1832 the \textit{Theoria residuorum biquadraticorum, Commentatio} II\begingroup\GaussNewcommand{\thefootnote}{5}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{5)}\footnotetext{Werke II, S. 93.}\endgroup.

Alongside these there still continued his computations for the survey of the country, which essentially extended into the year 1838, even though he himself no longer took part in the practical measurements; also in 1829 he was appointed a member of the commission for the Hanoverian regulation of weights and measures.

Astronomical works thus recede entirely into the background, and the large instruments of the Göttingen observatory were little used by him. The series of observations after the year 1827 given above on page 130, since
\clearpage\SourceLeaf{540}\HistoricalHead{143}{R}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad 7. PERIOD, LAST OBSERVATIONS.}
\noindent the determination of the difference of latitude between Göttingen and Altona, were perhaps meant to serve for a sharper determination of the proper motion of some stars, since in the letter to \textsc{Bessel} of 15 November 1822 he remarked that he would take up his investigations on the motion of the sun again only when he himself had determined anew all the observed proper motions\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. above S. 138.}\endgroup. But this plan too was not carried out. The correspondence with \textsc{Bessel} rested for months, at times entirely for over a year. Yet from this period too there are observations of planets and comets which \textsc{Gauss} carried out occasionally, and which were partly published by himself and are reprinted in Werke VI, partly made known only in Werke XI, 1 from the posthumous papers or the correspondence. He frequently observed Ceres, Pallas and most of the comets.

Even if this period on the whole yielded a very rich harvest of important investigations, nevertheless his dissatisfaction is expressed again and again in the letters to \textsc{Schumacher} and \textsc{Olbers}, as already earlier, probably caused by the fact that, owing to the fragmentation of his efforts, no calm undisturbed work was possible and so much had to be left lying. In addition, his mood was weighed down by the illness of his second wife, who had already been sickly in the year 1823 and had been gravely ill since 1826; she died in September 1831.

In March 1832 \textsc{Gauss} writes to \textsc{Schumacher} that he is occupying himself with the theory of terrestrial magnetism, and it is this field that now claims him, in collaboration with \textsc{Wilhelm Weber}, in the following years. There is therefore even less to report from this period about \textsc{Gauss}'s astronomical activity. In 1836/37 the Hanoverian regulation of weights and measures robbed him of a large part of his time. The correspondence, in particular with \textsc{Olbers}, now deals chiefly with personal matters, all the more as \textsc{Olbers}, who died in 1840, also no longer observed on account of his advanced age.

On 31 August 1834 \textsc{Gauss}'s longtime assistant \textsc{Harding} died; his successor was Dr. \textsc{Goldschmidt}, who had already taken part in the magnetic observations and later also carried out a series of observations of planets and comets at the observatory.
\clearpage\SourceLeaf{541}\HistoricalHead{144}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
In his old age \textsc{Gauss} returned once more to the use of the \textsc{Reichenbach} meridian circle. The \textit{diary} of the \textsc{Reichenbach} circle shows, from 6 March to 28 June 1846, another 21 days of observation, on which \textsc{Gauss} undertook a new investigation of the instrumental errors of the circle\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. Werke XI, 1, S. 351 f.}\endgroup{} and very frequently observed the pole star for a new determination of the wire intervals, as well as a very few principal stars. With the latter date the \textit{diary} closes. However, according to the evidence of the \textit{observation book} Pc (24), from 4 July 1846 to 27 June 1851, at last 74 years old, he observed once more most of the fundamental stars observed earlier --- several of them 10 to 20 times --- and some other stars. In addition he tied in the planets Venus and Mercury and observed the newly discovered planets Metis (\textsc{Graham}'s planet), Parthenope, Victoria, Iris, Flora and Neptune. The latter observations he also published; they are reprinted in Werke VI.

He also still observed the solar eclipses of 8 October 1848 and of 28 August 1851; the latter\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Ibid., S. 479.}\endgroup{} was probably his last observation.

\begin{center}\rule{12em}{0.4pt}\end{center}
\clearpage\SourceLeaf{542}\NoSourceHead\HistoricalFoot{\textbf{Gauss' Werke XI/2, Abh. 3.}}{}
\begin{center}
\includegraphics[height=.36\textheight,keepaspectratio]{orig_XI2_s0542_alte_sternwarte_1773.png}\\[6pt]
The old observatory in Göttingen in the year 1773.\\
{\small After an engraving by J. P. \textsc{Kaltenhofer}.}
\end{center}
\vfill
\begin{center}
\includegraphics[height=.36\textheight,keepaspectratio]{orig_XI2_s0542_neue_sternwarte_1816.png}\\[6pt]
The new observatory in Göttingen, completed 1816.\\
{\small After an engraving by E. \textsc{Wagner} (drawing by E. \textsc{Hornemann}).}
\end{center}
\vfill
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{544}\NoSourceHead\HistoricalFoot{XI\,2 Abh.\ 3.}{19}
\begin{center}\textbf{Second Section.}\end{center}
\begin{center}\textbf{Theoretical Astronomy}\footnotemark[1]\textbf{).}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnotetext[1]{Revised reprint from Part VII of the \textit{Materialien für eine wissenschaftliche Biographie von Gauss}, 1918.}\endgroup
\begin{center}\textls[120]{Introductory}.\end{center}
\textsc{Gauss}'s endeavor "to give his investigations the form of finished works of art" and "never to publish a work before it had received a thoroughly finished form"\footnotemark[2]) is also the reason why, of the numerous fundamental astronomical works he planned, which were to exhaust their subject, he presented only one to his contemporaries, the \textit{Theoria motus corporum coelestium in sectionibus conicis solem ambientium}, Hamburg 1809. In it he treats exclusively elliptic and hyperbolic motion, insofar as the determination of an orbit from the observations is concerned. Perhaps, in view of the fact that \textsc{Olbers}\footnotemark[3]( had successfully solved the problem of determining a parabolic orbit, he may have postponed for the time being the further carrying out of his investigations on this subject. In any case he published on it only the paper \textit{Observationes cometae secundi A. 1813 in observatorio Gottingensi factae, adiectis nonnullis adnotationibus circa calculum orbitarum parabolicarum}, Göttingen 1813\footnotemark[4]), in which he refers expressly to \textsc{Olbers}'s work. And yet he intended to create a great fundamental work here too, as is evident, among other things, from the introduction written by \textsc{Lindenau} in November 1815 to the "Zeitschrift für Astronomie, herausgegeben von \textsc{Lin}-
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnotetext[2]{\textsc{Sartorius v. Waltershausen}, \textit{Gauss zum Gedächtnis}, Leipzig 1856, S. 82.}\footnotetext[3]{\textit{Über die leichteste und bequemste Methode, die Bahn eines Kometen zu berechnen}, Weimar 1797 (\textsc{Wilhelm Olbers}, \textit{Sein Leben und seine Werke}, Volume I, edited by C. \textsc{Schilling}, Berlin 1894).}\footnotetext[4]{Werke VI, S. 25.}\endgroup
\clearpage\SourceLeaf{545}\HistoricalHead{146}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS}
\noindent\textsc{denau} und \textsc{Bohnenberger}, Erster Band", where it says (S. 46): "\textsc{Gauss} has recently reworked almost the entire theory of comets, drawn up new tables, and we are to expect from him an original work on it which will surely leave nothing to be desired." The preliminary work for this work that was found among the posthumous papers is compiled in Werke VII, 1906, S. 323---373.

Likewise, the enormous labor that \textsc{Gauss} performed in computing the perturbations of Pallas could only be made accessible to the astronomical world with the publication of volume VII of his Werke in 1906. Despite careful examination and working-up of the posthumous papers, it naturally cannot be expected that the whole wealth of ideas and devices that \textsc{Gauss} applied here has thereby been brought to light, all the more so since, apart from the text of the \textit{Exposition d'une nouvelle méthode de calculer les perturbations planétaires} printed in volume VII, S. 439f., the entire posthumous material relating to Pallas consists almost solely of a nearly unsurveyable number of sheets of computations, without any explanatory text. The actual computation of the perturbations, which was carried out completely by \textsc{Gauss} except for a small remainder of the perturbations by Mars, could indeed be fully elucidated and published; but about \textsc{Gauss}'s deeper-lying considerations and about the reasons why he carried out his developments everywhere in precisely the present manner, as well as about other details, no conclusions can be drawn with certainty. Hence, as in many in other fields, so here too, one can gain a picture of the development of \textsc{Gauss}'s works only with the aid of the posthumous papers, and not from the printed papers alone. What can be conjectured about this will be said further below in the detailed discussion of these works.

\begin{center}\rule{.2\textwidth}{.4pt}\end{center}

The beginning of the period of \textsc{Gauss}'s most intensive occupation with astronomical investigations is marked by the discovery of the planet Ceres in the year 1801. But he had already occupied himself earlier in many ways with smaller or larger astronomical problems; his astronomical observations, made at an early date, were reported on in the first section of this essay, \textit{Practical and Spherical Astronomy}.
\clearpage\SourceLeaf{546}\HistoricalHead{147}{R}{THEORETICAL ASTRONOMY. INTRODUCTORY.}\HistoricalFoot{}{19*}
In the \textit{Scheda} Aa of the year 1798, which begins with the \textit{Scheda prima de curva lemniscata}, there stands on S.~16 the heading \textit{Scheda secunda de motu cometarum.} But there then follow the differential equations of the two-body problem, with notation referring to the Earth, from which \textsc{Gauss} derives the area integral and some further relations, without entering into the theory of cometary orbits. Since, however, in the \textit{diary} entry No. 94 of July 1798\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup) he says "I have rendered the theory of comets more perfect", he may at that time have made some further-reaching developments on parabolic motion, which he then did not elaborate further and of which no records have survived. In the \textit{Scheda} Ac we see him at the end of 1799 or the beginning of 1800 occupied with the study of the above-mentioned paper of \textsc{Olbers} on the determination of the orbits of comets, and in the \textit{Scheda} Ae of the summer of 1800 one finds several quite isolated notes which indicate that already at that time he had occupied himself with the study of individual works of theoretical astronomy, in particular also of celestial mechanics. During his student years in Göttingen 1795---1798 he had, according to the registers of the Göttingen University Library, borrowed from it, besides those already given above on S.~8, the following further astronomical works: \textsc{Clairaut}, \textit{Théorie de la Lune}; \textsc{Lagrange}, \textit{Mécanique analytique}; \textsc{Newton}, \textit{Opera omnia}\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup).
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Werke X, 1, S. 536.}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{\textsc{Gauss} had already acquired \textsc{Newton}'s \textit{Principia} in 1794.}\endgroup

\bigskip\Needspace{6\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-546b}{}\HistoricalHead{147}{R}{THEORETICAL ASTRONOMY. INTRODUCTORY.}
\begin{center}\textbf{1. Theory of the Moon.}\end{center}

The first larger work in the field of astronomy that \textsc{Gauss} undertook is the treatment of the theory of the Moon, which is found in the posthumous papers on sheets stitched together, is printed in the Werke, Volume VII, 1906, S.~613f., and according to the \textit{diary} entry No. 120\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup) (»We have attacked the theory of the motion of the Moon«) dates from August 1801.
\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{Werke X, 1, S. 562.}\endgroup

Until the year 1788 \textsc{Mayer}'s lunar tables\begingroup\GaussNewcommand{\thefootnote}{4}\footnotemark\endgroup) were in use for computing the ephemerides of the \textit{Nautical Almanac}. Meanwhile \textsc{Mason}
\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotetext{\textit{Tabulae motuum Solis et Lunae novae et correctae,} London 1770. --- \textsc{T. Mayer} had first published his \textit{Novae tabulae motuum Solis et Lunae} in the Comm. Soc. scient. Gott., Göttingen, 1752, had then improved these}\endgroup
\clearpage\SourceLeaf{547}\HistoricalHead{148}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}%
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent further and in 1755 sent the improved tables to London for the competition for the prize offered by the Board of Longitude for the determination of longitude. The decision on the prize dragged on; T. \textsc{Mayer} died in 1762 and his widow likewise sent his manuscripts, which contained a further improvement of the tables, to London. There his \textit{Theoria Lunae iuxta systema Newtonianum} was printed in 1767, and the tables proper, \textit{Tabulae motuum Solis et Lunae novae et correctae}, in 1770. The widow received a part of the prize. --- Cf. R. \textsc{Wolf}, \textit{Geschichte der Astronomie,} München 1877, S. 497.}\endgroup
\noindent had been commissioned by the Board of Longitude to improve them further, and from 1789 onward \textsc{Mason}'s tables\footnotemark[1]\footnotetext[1]{\textsc{Charles Mason}, \textit{Tob. Mayers Lunar tables improved,} London 1787. --- Cf. also \textsc{Lalande}, \textit{Astronomie} II, 3rd edition, Paris 1792, S. 175.} therefore took the place of the original tables of \textsc{Mayer}. Since the need for a further improvement of the tables soon made itself felt, the Paris Academy in the year 1798 set the prize question\footnotemark[2]\footnotetext[2]{Monatl. Corr. 1800, May, S. 541.}:

»From a large number of the best, most reliable old and new observations of the Moon, at least 500 in number, to determine the epochs of the mean longitude of the apogee and of the ascending node of the lunar orbit.«

\textsc{Bürg} worked on\footnotemark[2] this problem, using more than 3000 observations, which he compared with \textsc{Mayer}'s lunar tables, and going beyond the frame of the prize question set in other respects as well. He received the prize in the year 1800, as did \textsc{Bouvard}, who had also submitted a memoir. \textsc{Bürg} continued his investigations on the motion of the Moon, and \textsc{Laplace} too began at about this time to create his lunar theory. In the year 1800 the Paris Bureau des Longitudes offered a new prize\footnotemark[3]\footnotetext[3]{Ibid., August, S. 165.} for the fulfillment of the following conditions:

»1) From the comparison of a large number of good observations to determine the value of the coefficients of the lunar inequalities as precisely as possible, and to give for the longitude, for the latitude and for the parallax of this body more accurate and more complete formulas than those on which the lunar tables used hitherto are based.

2) From these formulas to construct lunar tables with sufficient convenience and reliability for computation.«

The award of the prize was not tied to any date.
\endgroup
\clearpage\SourceLeaf{548}\HistoricalHead{149}{R}{THEORETICAL ASTRONOMY.\quad THEORY OF THE MOON.}
Perhaps the occasion for \textsc{Gauss}'s taking up the treatment of the lunar theory is to be sought here. As fundamental equations he derived the differential equations of the reciprocal curtate radius vector, of the mean longitude (or of the time) and of the tangent of the latitude, and he used the true longitude as independent variable. His fundamental equations are thus similar to those of \textsc{Clairaut}\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{\textsc{Clairaut}, \textit{Théorie de la Lune,} St.\,Petersburg 1752, 1765.}\endgroup, d'\textsc{Alembert}\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{D'\textsc{Alembert}, \textit{Recherches sur différents points importants du système du monde,} Paris, Volumes I.---III., 1754---1756.}\endgroup{} and to those set up later by \textsc{Laplace}\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{\textsc{Laplace}, \textit{Mécanique céleste,} Tome III., Livre VII, Paris 1802.}\endgroup, \textsc{Plana}\begingroup\GaussNewcommand{\thefootnote}{4}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotetext{\textsc{Plana}, \textit{Théorie du mouvement de la Lune,} Turin 1832.}\endgroup{} and others, but not to \textsc{Euler}'s\begingroup\GaussNewcommand{\thefootnote}{5}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{5)}\footnotetext{\textsc{Euler}, \textit{Opuscula varii argumenti,} Berlin 1746\,; \textit{Theoria motus Lunae exhibens omnes eius inaequalitates,} Petersburg 1753 and \textit{Theoria motuum Lunae nova methodo pertractata,} Petersburg 1772.}\endgroup.

The integration is carried out by approximations in which the expansions proceed by powers of the eccentricity and of the tangent of the inclination. \textsc{Gauss} expands the integration divisors in powers of the ratio of the mean motions of the Moon and the Earth. The form which the results thereby acquire thus agrees essentially with those of the later theory of \textsc{Plana}\begingroup\GaussNewcommand{\thefootnote}{4}\footnotemark\endgroup). \textsc{Gauss} compares the result of the first approximation with the values of \textsc{Tobias Mayer}. However, he soon gave up the whole work again and carried through only the computation of the perturbations in latitude; it was evidently broken off suddenly, for which the explanation follows from the introduction to the \textit{Theoria motus} and from a letter to \textsc{Schumacher} of 23 January 1842, in which it says: »Precisely in the summer of 1801 I had resolved to carry out similar work on the Moon; but hardly had I begun the theoretical preliminary work (for it is this that is alluded to in the preface of my \textit{Theoria motus Corporum Coelestium}), when the becoming known of \textsc{Piazzi}'s observations of Ceres drew me in an entirely different direction.« For the passage from the preface to the \textit{Theoria motus} mentioned in this letter, see the printing of the \textit{diary} at No. 119, Werke X, 1, S. 561.

Detailed reports on the progress of the investigations of \textsc{Laplace} and \textsc{Bürg} are found in the Monatl. Corr. 1800---1802, and this may have contributed to \textsc{Gauss}'s apparently
\clearpage\SourceLeaf{549}\HistoricalHead{150}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent not having taken up his work again later either. \textsc{Laplace}'s results appeared in 1802 in the third volume of the \textit{Mécanique céleste}; \textsc{Bürg} received the new prize in 1803, while the printing of his lunar tables\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{J. T. \textsc{Bürg}, \textit{Tables de la Lune in the Tables astronomiques publiées par le Bureau des Longitudes de France}, Prémière Partie, à Paris, chez Courcier, 1806.}\endgroup{} dragged on until the year 1806. In the year 1803 \textsc{Gauss} copied out in the \textit{Scheda} Am the results of \textsc{Laplace}'s investigations from the \textit{Mécanique céleste} (Volume III) and made some notes on them, which appear to refer to the tables of \textsc{Mason} and to the results of \textsc{Bürg}'s investigations that had become known up to then.

\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-549b}{}\HistoricalHead{150}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent\textbf{II. Orbit determination from three or four observations (in particular Theoria motus).}
\begin{center}1. \textls[120]{The discovery of Ceres.}\end{center}
The discovery of Ceres made by \textsc{Piazzi} in Palermo on 1 January 1801 became known only in May through the German newspapers, and the first more precise reports about it were given by the June issue of the \textit{Monatlichen Correspondenz zur Beförderung der Erd- und Himmelkunde}, which v. \textsc{Zach}, lieutenant colonel and director of the Seeberg observatory near Gotha, had been publishing since the year 1799 and which served as a gathering point for important new geographical and astronomical reports. On 24 January 1801 \textsc{Piazzi} had addressed a letter to Professor \textsc{Bode}, director of the Berlin observatory, and at the same time to \textsc{Oriani} in Milan and also to \textsc{Lalande} in Paris, in which he reports that he had discovered a very small comet without nebulosity and tail in the constellation of Taurus\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Monatl. Corr. 1801, June, S. 604.}\endgroup. In February \textsc{Lalande} did report about it to v. \textsc{Zach}, but without giving the more precise place in the sky, so that v. \textsc{Zach} waited for further news. The letters of \textsc{Piazzi} to \textsc{Oriani} and \textsc{Bode} reached their destinations only in April --- the one to \textsc{Bode} was 71 days on the way ---, while \textsc{Piazzi} had been able to follow the object only until 11 February. In his letters \textsc{Piazzi} gave only two observed places, of 1 and 23 January, roughly rounded to whole minutes, and remarked only further that from the 10th to the 11th of January the retrograde motion had changed into direct motion; for the rest, he added in his letter to
\clearpage\SourceLeaf{550}\HistoricalHead{151}{R}{THEORETICAL ASTRONOMY.\quad DISCOVERY OF CERES.}
\noindent\textsc{Oriani} that he had the conjecture that it was a planet, whereas in the letters to \textsc{Bode} and \textsc{Lalande} he speaks only of a comet.

Both, \textsc{Bode} as well as \textsc{Oriani}, at once passed the news on to v. \textsc{Zach}, who then brought out in the mentioned issue of the Monatlichen Correspondenz a detailed article \textit{Über einen zwischen Mars und Jupiter längst vermuteten, nun wahrscheinlich entdeckten neuen Hauptplaneten unseres Sonnensystems}, while \textsc{Bode} communicated the discovery to the Royal Prussian Academy of Sciences and saw to its announcement in some newspapers.

v. \textsc{Zach} had, just in September 1800, on the occasion of a »small astronomical journey to Celle, Bremen and Lilienthal«, about which he published a detailed \textit{diary} in the issues of the Monatlichen Correspondenz of the years 1800 to 1801, resolved with five other astronomers (\textsc{Schröder}, \textsc{Harding}, \textsc{Olbers} and probably v. \textsc{Ende} and \textsc{Gildemeister}), who met in Lilienthal, to found »a closed society of 24 practical astronomers spread throughout all of Europe«\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Monatl. Corr. 1801, June, S. 602.}\endgroup, who were to make it their concern to search for the planet presumed between Mars and Jupiter while at the same time improving the star catalogs. \textsc{Piazzi} too was among the 24 chosen astronomers, but had not yet received the invitation to take part in the society\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Ibid., S. 603.}\endgroup. \textsc{Bode} as well as \textsc{Oriani} therefore held at once to the view that the new object was a planet moving between Mars and Jupiter, and v. \textsc{Zach} too naturally adopted this view, all the more as the cursory computation of a circular orbit pointed to it. v. \textsc{Zach} attempted a somewhat sharper computation of a circular orbit, which seemed to him to show a remarkable similarity to the orbit of the comet of 1770\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{Ibid., S. 614; it concerns the comet 1770 I (No. 102 of \textsc{Galle}'s catalog); the semimajor axis, however, is the only element that shows similarity in the two orbits.}\endgroup, so that he asked himself whether the two objects might not perhaps be identical; certain doubts about the nature of the new planet thus still existed: \textsc{Piazzi} speaks of it in a later letter as a comet, and the Paris astronomers too seem to have been of the same opinion and therefore to have attached less value to the discovery\begingroup\GaussNewcommand{\thefootnote}{4}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotetext{Monatl. Corr. 1801, July, S. 56---57.}\endgroup.
\clearpage\SourceLeaf{551}\HistoricalHead{152}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\textsc{Bode} had meanwhile written to \textsc{Piazzi} with the request for an exact communication of his observations, but at first received no satisfactory answer. A thorough correspondence about \textsc{Piazzi}'s discovery developed between \textsc{Bode}, v. \textsc{Zach}, \textsc{Olbers}, who had learned the news from the newspaper, and \textsc{Burckhardt} in Paris, to which \textsc{Piazzi} had finally communicated his observations more precisely in a further letter to \textsc{Lalande}, which arrived in Paris on 31 May, but with the request not to publish them for the time being; \textsc{Burckhardt} communicated them to the German astronomers under the same condition. On the basis of the more precise observations \textsc{Burckhardt} also already computed an ellipse; his attempts to represent the observations by a parabola failed. The corresponding elements are communicated in the July issue of the Monatlichen Correspondenz, in which v. \textsc{Zach} gave \textit{Fortgesetzte Nachrichten über einen} .\ .\ .\ .\ \textit{neuen Hauptplaneten} in all the monthly issues.

The complete observations of \textsc{Piazzi} from 1 January to 11 February 1801 were finally published in the September issue of the Monatl. Correspondenz, after \textsc{Piazzi} had sent them with some corrections to \textsc{Bode}, \textsc{Lalande} and \textsc{Oriani}, and thus came also into the hands of \textsc{Gauss}.

In the October issue of the Monatl. Corr. v. \textsc{Zach} says that from about the middle of August to the end of September 1801 attempts had now been made by almost all astronomers to find the planet emerging again from the rays of the sun, but without success; bad weather also prevailed generally at this time. The elliptic orbit computed by \textsc{Burckhardt} was uncertain, not so much because the observed arc of the orbit was rather small, which at that time was felt by the astronomers to be the main difficulty\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. \textit{Theoria motus}, Introduction, Werke VII, S. 7.}\endgroup{}, but because he proceeded from an arbitrary assumption about the position of the perihelion. The problem of determining an entirely unknown planetary orbit from the observations had so far arisen only with Uranus, and there one could first compute a circular orbit and then determine the orbit more precisely with the help of distant earlier observations by \textsc{Flamsteed} 1690 and \textsc{Tobias Mayer} 1756, which \textsc{Bode} found. \textsc{Olbers}, who likewise, with little prospect of success, had begun the computation of an
\clearpage\SourceLeaf{552}\HistoricalHead{153}{R}{THEORETICAL ASTRONOMY.\ \ DISCOVERY OF CERES.}\HistoricalFoot{XI\,2 Abh.\ 3.}{20}
\noindent elliptic orbit, recommends basing the precomputation on a circular orbit, whose elements he also gives; for: »If the new planet had passed through its aphelion before 1 January, its heliocentric velocity increases continually, and its geocentric longitudes too must be greater in August and September than according to the circle hypothesis. But if it passed through its perihelion in February, the heliocentric velocity has since decreased, and its geocentric longitudes must be smaller in August and September than according to the circle hypothesis. Since one cannot know which of the two cases occurs, it is safer for the future search for the star to take as basis the places derived from the circle hypothesis, which cannot deviate much from the true ones, and which hold the mean between the two possible cases«\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Monatl. Corr. 1801, October, S. 367.}\endgroup. \textsc{Olbers}, as well as \textsc{Burckhardt}, wrongly assumed that at the time of its discovery the planet had stood not far from either the perihelion or the aphelion, whereas \textsc{Gauss} later showed that it had been nearly midway between the two\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Loc. cit., 1801, December, S. 639, Werke VI, S. 201.}\endgroup.

\textsc{Piazzi} wrote a small treatise\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textit{Risultati delle Osservazioni della nuova Stella scoperta il di’ 1 Gennajo all’ Osservatorio Reale di Palermo,} Palermo 1801.}\endgroup, in which he gave detailed reports about the first discovery and the further observations and also states, besides a circular orbit computed by himself, the orbits computed by the other astronomers and sent to him by \textsc{Oriani}. A once more corrected list of his observations is also appended to the treatise. In the November issue of the Monatl. Corr. v. \textsc{Zach} gives a detailed extract from this treatise, »which would probably not reach the German \SourceUncertain{book trade}{book trade} so easily and so soon«, and also prints the corrected observations, which, apart from minor changes, contain a correction of the right ascension of 11 February by \(15''\) relative to the observations printed in the September issue\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Cf. above, S. 17.}\endgroup.

In view of \textsc{Olbers}’s aforementioned proposal to base the advance computation for the rediscovery of the planet on a circular orbit,
\clearpage\SourceLeaf{553}\HistoricalHead{154}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent v. \textsc{Zach} computed an ephemeris\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Monatl. Corr. 1901, November, S. 578---581.}\endgroup{} for November and December, in order »thereby to render a small service to all astronomers and amateurs of astronomy who wish to occupy themselves with the search for the heavenly body.«

\bigskip
Meanwhile \textsc{Gauss}, who received the Monatl. Corr. in Braunschweig\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textsc{Gauss}'s copies of the Monatl. Corr. from the years 1800---1813 are in the \textsc{Gauss} Library at the Göttingen Observatory and contain a number of handwritten entries in his hand.}\endgroup, had quietly set to work; his interest in the new planet induced him to set aside his lunar theory and his purely mathematical investigations\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Cf. the printing of the \textit{diary}, Werke X, 1, S. 561---563 and above S. 149.}\endgroup. In his \textit{diary} there are, from the year 1801, the entries No. 119: »A new, most simple, most expeditious method of investigating the elements of the orbits of celestial bodies; --- Brunsv[igae, 1801]«, Sept. m[iddle] and No. 121: »We have derived very many new formulas, most useful in theoretical astronomy. --- 1801 in the month of Octob.«

The oldest records concerning Ceres present in the posthumous papers (\textit{Schedae} Ag, Ah, \textit{Handbuch} Bb) date only from the beginning of November, and therefore no full clarity can be gained about \textsc{Gauss}'s investigations in the first weeks. A reflection of the »very many formulas« named in \textit{diary} entry No. 121 may be given by the piece from the \textit{Handbuch} Bb (November 1801) printed in Werke XI, 1, S. 221\,ff.

But this much can be seen: that \textsc{Gauss} at once formed the plan of creating genuinely new, usable methods for orbit determination, and that in doing so he started from the idea of not confining himself to trials in one direction or another and to any hypothetical assumptions whatever, but of finding systematically an orbit that fits the observations as well as possible: even if \textsc{Piazzi}'s observations cover only 41 days, there must nevertheless be an ellipse which represents them best and which is suited to give as closely as possible the places computed in advance for the rediscovery. It was therefore a matter of finding an ellipse that was free of all arbitrary assumptions, and on the first pages of the above-mentioned \textit{Handbuch} Bb of November 1801 we find this problem already completely solved, though in a less perfect form than in the \textit{Theoria motus}.
\clearpage\SourceLeaf{554}\HistoricalHead{155}{R}{THEORETICAL ASTRONOMY. GAUSS'S FIRST METHODS OF ORBIT DETERMINATION.}\HistoricalFoot{}{20*}
In a small manuscript \textit{Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Planeten angewandten Methoden} \textsc{Gauss} compiled his earliest methods, and he sent this manuscript on 6 August 1802 to \textsc{Olbers}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Cf. the letters of 6, 18 August, 11, 14, 21 September, 10 October 1802, 29 October, 2 November 1805 from the correspondence between \textsc{Gauss} and \textsc{Olbers}.}\endgroup, from whom he received it back in November 1805. Shortly after the appearance of the \textit{Theoria motus}, v. \textsc{Lindenau} got to see it, presumably during a visit to \textsc{Gauss}, and published it with \textsc{Gauss}'s consent in the Monatl. Corr. in September 1809\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Werke VI, S. 148.}\endgroup.

\bigskip
\begin{center}2. \textls[200]{Introductory remarks on \textsc{Gauss}'s methods of orbit determination.}\end{center}

Although the determination of the orbit of a celestial body from three given observations is a sharply defined problem, an explicit solution is nevertheless, as is well known, not feasible, because the observed places and the elements of the orbit to be determined stand in very intricate relations to one another. One is dependent on solving the problem by approximations, and therefore it is possible to set up an almost unlimited number of methods, which are characterized by more or less thoroughgoing differences.

One will expect that \textsc{Gauss} explored in all directions the field within which these methods can move; but one will also understand that he could not carry this out at once in his first orbit computations, since here the numerical treatment of the individual case was pressing, so that the orbit of the new planet might become known as soon as possible with sufficient accuracy for the purpose of its rediscovery in the sky. This explains why \textsc{Gauss}'s first orbit computations, though they rest on an important new fundamental idea to which the arbitrariness of older methods no longer adheres, do not yet show in their detailed execution the perfection and refinement of the methods of the \textit{Theoria motus}.

This first fundamental idea consists in setting up an equation between the distances of the planet from the sun and from the earth at the middle observation; this is the equation designated in what follows by 3).
\clearpage\SourceLeaf{555}\HistoricalHead{156}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent It stands as equation I on the first pages of the \textit{Handbuch} Bb, printed in Werke XI, 1, S. 222, and is found again as equation (7) of Article 6 in the \textit{Summarische Übersicht}\footnote[1]{Werke VI, S. 158---159.} just mentioned. \textsc{Gauss} says of it there: »This formula . . . is the most important part of the whole method and its first foundation« and writes in the letter of 6 August 1802 accompanying the consignment to \textsc{Olbers}: »The most essential point is the formula (7) in the 6th article, which I arrived at almost a year ago by an entirely different route. It is in a certain sense the counterpart to yours\footnote[2]{Namely the well-known relation of \textsc{Olbers} between the distances from the earth at the first and the third place, equation 6) on S. 160. --- \textsc{Brdl}.} and one could say that both need a second differential; yours needs the change of the geocentric velocity in order to find the ratio of the distances, mine needs the change of direction in order to find the distances themselves. That besides your formula there must be yet another similar one, I had suspected five years ago, when I read your determination of the orbit of a comet for the first time; I said something about it at that time to the late \textsc{Lichtenberg}, who greatly encouraged me to engage in the investigation, but my very zealous occupations at that time with higher arithmetic, as well as with investigations from another branch of analysis\footnote[3]{Presumably the investigations on lemniscatic functions dating from the year 1797 are meant; cf. in general the numbers 50---82 of the \textit{diary} Werke X, 1, S. 509---525, in which \textsc{Gauss}'s mathematical investigations during the year 1797 are reported. --- \textsc{Brdl}.}, about which I shall write to you some time in the future, soon put the subject out of my mind again. When last year I quite unexpectedly hit upon the formula, I saw at once of what value it must be for shortening the first attempts at approximation in a determination, meant to be independent of hypotheses\footnote[4]{These words confirm the conjecture expressed above that \textsc{Gauss} at once thought of finding a method of orbit determination free of arbitrary assumptions. --- \textsc{Brdl}.}, of the orbit of a celestial body. Fortunately, just at that time I received \textsc{Piazzi}'s observations in the September issue of the Monatl. Corr., on which I at once resolved to make a trial of the method. The difference of my results from the preceding ones determined me to make them known, and the
\clearpage\endgroup
\clearpage\SourceLeaf{556}\HistoricalHead{157}{R}{THEORETICAL ASTRONOMY. GAUSS'S FIRST METHODS OF ORBIT DETERMINATION.}
\noindent further computations in which I thereby became entangled gave occasion to the further development of the method.«

In the letter to \textsc{Olbers} of 25 May 1802 \textsc{Gauss} says that he arrived at his fundamental formula by a bizarre route. From this one may perhaps conjecture that he first set up the rigorously valid equations which are found in the \textit{Handbuch} Bb\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke XI, 1, S. 222.}\endgroup{} alongside the approximately valid ones.

One will hardly go wrong in assuming that the discovery of this equation gave occasion to the \textit{diary} entry\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke X, 1, S. 561.}\endgroup{} No. 119 »A new, most simple, most expeditious method of investigating the elements of the orbits of celestial bodies, Brunsv[igae, 1801] Sept. m[iddle]«, with which the date given in the above letter also agrees.

\textsc{Olbers}, after he had read the \textit{Summarische Übersicht}, addressed some questions relating to it to \textsc{Gauss} and remarks in the letter of 11 September 1802: »Incidentally, the great analogy of your principal equation (7) with that of \textsc{La Place} (\textit{Mechanik des Himmels,} translated by \textsc{Burckhardt}, Part I, S. 279 or Mém. de l'Acad. Roy. de Paris 1780, S. 31) will no doubt be known to you«\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\textsc{La Place}, \textit{Mécanique céleste,} First Part, Book I, No. 31 (Volume I, S. 207 of the original edition of 1799).}\endgroup. \textsc{Gauss} replies on 14 September: »\textsc{La Place}'s formula, which I had seen many years ago in his \textit{Théorie du Mouvement Elliptique}, had gone completely out of my memory until quite recently I received the \textit{Mécanique Céleste}. It seems to me that it must be derivable very easily from (7).«

In the \textit{Theoria motus} we no longer find \textsc{Gauss}'s principal equation in the same form; here he has gone one step further by introducing the quantities designated by him \(P\) and \(Q\), which will be discussed further below.

Moreover, all of the first computational methods of \textsc{Gauss}, which rest more on interpolation, are replaced in the \textit{Theoria motus} by systematically proceeding ones, which he created only in the years 1805---1807; to these refer the \textit{diary} notes\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Werke X, 1, S. 564---565.}\endgroup{} No. 125, 126, 127, 129. On this \textsc{Gauss} says in the letter to \textsc{Olbers} of 3 February 1806: “This year I have worked diligently on my method of determining the orbits of planets; although so far not
\clearpage\SourceLeaf{557}\HistoricalHead{158}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent so much on its elaboration as on the greater perfection of individual parts of it. Some things, I believe, have turned out well for me and have at least acquired a form entirely different from the earlier one”, and in the preface to the \textit{Theoria motus} itself: “For the methods employed at the beginning have again and again undergone so many and such great changes that between the manner in which the orbit of Ceres was formerly calculated and the treatment given in this work hardly any trace of similarity remains”\footnote{Werke VII, 1906, S. 8—9.}.

However, \textsc{Gauss} occasionally mentioned one or another part of his older methods in the \textit{Theoria motus} as well\footnote{Cf. the introduction, Werke VII, 1906, S. 9.}.

As \textsc{Gauss} also emphasizes in art. 2 of the \textit{Summarische Übersicht}, the first computation of the completely unknown orbit of a celestial body from three observations rests on the solution of two different problems:

First: \textls[120]{to find in some way an approximate orbit.}

Second: \textls[120]{to “improve” this orbit so that it satisfies the observations as well as possible.}

If the orbit is already approximately known in some way, the first problem falls away.

In particular, one arrives at the solution of the first problem by using, in place of the two data supplied by the middle observed geocentric place, two others\footnote{Cf. \textit{Theoria motus}, art. 119.}; as such one most simply takes the distances of the planet from the Earth at the first and third place. The most important thing is therefore, first of all, to find approximate values of these two quantities, and this is possible in two essentially different ways, either by a pure method of trial, which at bottom rests on guessing, or by systematic procedure.

The pure method of trial consists in some arbitrary assumption about the two quantities, on the basis of which one computes the orbit and determines the deviation from the observations; by further trials one can arrive at usable approximate values of the two quantities and thereby of the orbital elements. But since the hypothesis to be assumed extends to two quantities, the trials will as a rule prove to be
\clearpage\SourceLeaf{558}\HistoricalHead{159}{R}{THEORETICAL ASTRONOMY. GAUSS’S FIRST METHODS OF ORBIT DETERMINATION.}
\noindent practically unfeasible; therefore one endeavors to find an approximate relation between the two quantities, expressed by known quantities, so that one needs to choose only one of them arbitrarily.

Thus \textsc{Olbers}, in his method of determining the orbits of comets, derives the approximate equation\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Here denote: \begin{tabular}[t]{@{}c@{\quad}l@{}}\(\delta,\ \delta''\) & the curtate distances from the Earth at the first and third place,\\ \(\alpha,\ \alpha',\ \alpha''\) & the three observed geocentric longitudes,\\ \(\beta,\ \beta',\ \beta''\) & the three observed geocentric latitudes,\\ \(t,\ t',\ t''\) & the three times of observation,\\ \(L'\) & the heliocentric longitude of the Earth at the middle place.\end{tabular}}\endgroup
\par\medskip
\noindent\makebox[\linewidth]{\rlap{\hspace*{1.5em}1)}\hfill\(\delta''=M\delta\)\hfill}
\par\medskip
\noindent where
\par\medskip
\noindent\makebox[\linewidth]{\rlap{\hspace*{1.5em}2)}\hfill\(\displaystyle M=\frac{\mathrm{tg}\,\beta'\sin(\alpha-L')-\mathrm{tg}\,\beta\sin(\alpha'-L')}{\mathrm{tg}\,\beta''\sin(\alpha'-L')-\mathrm{tg}\,\beta'\sin(\alpha''-L')}\cdot\frac{t''-t'}{t'-t}\)\hfill}
\par\medskip
\noindent is known from the observations. This formula rests on the approximately valid assumption that the chords between the two places of the observed body, and likewise those between the two places of the Earth, are cut by the radius vectors of the middle observation in the ratio of the intervals of time, and \textsc{Olbers} derives it from this assumption\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{\textsc{Wilhelm Olbers}, \textit{Sein Leben und seine Werke}, edited by C. \textsc{Schilling}, Volume I, Berlin 1894, S. 30.}\endgroup.

\bigskip\bigskip
\noindent\textls[200]{3. Survey of \textsc{Gauss}’s methods for the approximate determination of the distances from the Earth (\(\delta\) and \(\delta''\)) at the first and third place.}

\medskip
We also find \textsc{Olbers}’s equation in the repeatedly mentioned note of the \textit{Handbuch} Bb; there it is designated II by \textsc{Gauss}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Werke XI, 1, S. 222.}\endgroup.

Likewise we find it in the 5th article of the \textit{Summarische Übersicht}\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{Werke VI, S. 157.}\endgroup, where, however, it is derived only incidentally and is not used. In the \textit{Handbuch} Bb, too, \textsc{Gauss} does not use this equation as \textsc{Olbers} does, who assumes an arbitrary value of \(\delta\), computes \(\delta''\) from it and then determines the orbit on the basis of these two hypothetical values. \textsc{Gauss} rather proceeds, already in his first orbit determinations, along the second, systematic way mentioned, by trying to find directly from the observations approximate values for \(\delta\)
\clearpage\SourceLeaf{559}\HistoricalHead{160}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent and \(\delta''\), on which he then builds the orbit determination. And indeed he finds approximate values for these two quantities by first seeking one for the curtate distance \(\delta'\) of the planet in the middle observation.

For this purpose he uses precisely his approximately valid principal equation\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Here denote: \begin{tabular}[t]{@{}r@{\quad}l@{}}\(R'\) & the distance of the Earth from the Sun in the middle observation,\\ \(r'\) & the distance of the planet from the Sun in the middle observation,\\ \(M, M', M''\) & the mean longitudes of the Earth in the three observations.\end{tabular}\\ On the derivation of the equation see S. 162 f.}\endgroup
{\footnotesize \begin{flalign*}
&\text{3)}&&\frac{R'}{\delta'}\left(1-\frac{R'^3}{r'^3}\right)=\frac{\mathrm{tg}\,\beta\sin(\alpha''-\alpha')-\mathrm{tg}\,\beta'\sin(\alpha''-\alpha)+\mathrm{tg}\,\beta''\sin(\alpha'-\alpha)}{\mathrm{tg}\,\beta\sin(L'-\alpha'')-\mathrm{tg}\,\beta''\sin(L'-\alpha)}\cdot\frac{2}{(M'-M)(M''-M')}.&&
\end{flalign*}}

In the \textit{Handbuch} Bb \textsc{Gauss} places beside it the relation between \(\delta'\) and \(r'\) that results immediately from the triangle Sun-Earth-planet, namely
\begin{flalign*}
&\text{4)}&&\frac{r'}{\delta'}=\sqrt{1+\mathrm{tg}^2\beta'+\frac{R'^2}{\delta'^2}-2\,\frac{R'}{\delta'}\cos(L'-\alpha')}.&&
\end{flalign*}

From the two equations he determines \(\delta'\) by trials, which very quickly lead to the goal, while \(r'\) is of no further concern. In order to find from this approximate values for \(\delta\) and \(\delta''\), he starts in the \textit{Handbuch} Bb from the assumption that the logarithms of the three distances from the Earth change proportionally to the intervals of time, that is, from the relation
\[
\frac{\log\delta''-\log\delta'}{t''-t'}=\frac{\log\delta'-\log\delta}{t'-t},
\]
\noindent from which it follows
\begin{flalign*}
&\text{5)}&&\begin{aligned}\log\delta\ &=\log\delta'-\frac{t'-t}{t''-t}\log\frac{\delta''}{\delta}\\ \log\delta''&=\log\delta'+\frac{t''-t'}{t''-t}\log\frac{\delta''}{\delta}.\end{aligned}&&
\end{flalign*}

Since the quotient \(\frac{\delta''}{\delta}\) from \textsc{Olbers}’s equation:
\begin{flalign*}
&\text{6)}&&\frac{\delta''}{\delta}=\frac{\mathrm{tg}\,\beta'\sin(L'-\alpha)-\mathrm{tg}\,\beta\sin(L'-\alpha')}{\mathrm{tg}\,\beta''\sin(L'-\alpha')-\mathrm{tg}\,\beta'\sin(L'-\alpha'')}\cdot\frac{t''-t'}{t'-t}&&
\end{flalign*}
\noindent is known, the values of \(\delta\) and \(\delta''\) can be computed.

This is the oldest procedure of \textsc{Gauss}, as it meets us in the note of the posthumous papers from the \textit{Handbuch} Bb. In the \textit{Summarische Übersicht} he has already refined this method by putting, in place of the preceding equation,
\clearpage\SourceLeaf{560}\HistoricalHead{161}{R}{THEORETICAL ASTRONOMY.\quad GAUSS'S FIRST METHODS OF ORBIT DETERMINATION.}\HistoricalFoot{XI 2 Abh. 3.}{21}
\noindent the two equations\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VI, S. 156, equations (5) and (6).}\endgroup

\medskip\noindent\makebox[2.5em][r]{7)}\hfill$\displaystyle\begin{aligned}
\delta\; &= -\frac{f'}{f}\cdot\frac{\mathrm{tg}\,\beta'\sin(L'-\alpha'')-\mathrm{tg}\,\beta''\sin(L'-\alpha')}{\mathrm{tg}\,\beta\sin(L'-\alpha'')-\mathrm{tg}\,\beta''\sin(L'-\alpha)}\,\delta'\\
\delta'' &= -\frac{f'}{f''}\cdot\frac{\mathrm{tg}\,\beta\sin(L'-\alpha')-\mathrm{tg}\,\beta'\sin(L'-\alpha)}{\mathrm{tg}\,\beta\sin(L'-\alpha'')-\mathrm{tg}\,\beta''\sin(L'-\alpha)}\,\delta'
\end{aligned}$\hfill\hspace*{2.5em}\medskip

\noindent to use\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Here denote: \(f,\ f',\ f''\) the triangular areas between the radius vectors of the second and third,\\\hspace*{8em}of the first and third, of the first and second observation,\\\hspace*{4em}\(g,\ g',\ g''\) the corresponding sectors.}\endgroup.

Here, however, he writes \(\frac{g}{f}\cdot\frac{f'}{g'}\cdot\frac{t''-t}{t''-t'}\) for \(-\frac{f'}{f}\) and \(\frac{g''}{f''}\cdot\frac{f'}{g'}\cdot\frac{t''-t}{t'-t}\) for \(-\frac{f'}{f''}\), and takes \(\frac{f}{g}\), \(\frac{f'}{g'}\), \(\frac{f''}{g''}\) equal to one as long as he has no better approximate value for these ratios. To an inquiry from \textsc{Olbers} as to why he does not here put directly
\[
f:f':f''=(t''-t'):(t''-t):(t'-t)
\]
\noindent he replies in the letter to him of 21 September 1802:

»The coefficient \(-\frac{f'}{f}\) I would put into the form
\[
-\frac{f'}{f+f''}\cdot\frac{f+f''}{f}=\frac{1}{1-\frac{f+f'+f''}{f'}}\cdot\frac{f+f''}{f}
\]
\noindent. The first factor can be determined very closely\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Namely, one has approximately \(\dfrac{f+f'+f''}{f'}=-\frac{1}{2r'^3}(M'-M)(M''-M')\). --- \textsc{Brdl.}}\endgroup{} and the second one may, in the case where the intervals are equal, be set without hesitation \(=\frac{t''-t}{t''-t'}\). It seems to me that in this case one thereby comes one dimension closer to the truth than if one set directly \(-\frac{f'}{f}=\frac{t''-t}{t''-t'}\). I confess, however, that so far I have not yet made use of that correction, and have also fared just as well without it.«

The quotient of the two equations, incidentally, yields \textsc{Olbers}'s equation, as \textsc{Gauss} also mentions in the \textit{Summarische Übersicht}.

In the \textit{Theoria motus}, as already said above, we no longer find the fundamental equation 3) in the same form. \textsc{Gauss} here no longer places the initial values of the curtate distances \(\delta\) and \(\delta''\) at the head, but introduces as such the quantities designated by him \(P\) and \(Q\), for which, with a hypothesis about the ratio of the sector to the
\clearpage\SourceLeaf{561}\HistoricalHead{162}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\tolerance=9999\emergencystretch=6em
\noindent triangle that is identical in content with the one used in setting up equations 7), he takes the approximate values
\[
P=\frac{\theta''}{\theta},\quad Q=\theta\theta''
\]
\noindent as a basis; their explanation is given in what follows (S. 163, footnote). From \(P\) and \(Q\) \textsc{Gauss} then finds the two quantities \(\delta\) and \(\delta''\), so that one can, to be sure, also view the matter as if he took these latter values as the basis of his orbit determination.

\bigskip\bigskip
\begin{quote}\noindent\textls[120]{4.} \penalty0 \textls[120]{Derivation} \penalty0 \textls[120]{of} \penalty0 \textls[120]{\textsc{Gauss}'s} \penalty0 \textls[120]{main equation} \penalty0 \textls[120]{for the} \penalty0 \textls[120]{approximate} \penalty0 \textls[120]{determination} \penalty0 \textls[120]{of} \penalty0 \textls[120]{\(\delta'\)} \penalty0 \textls[120]{and} \penalty0 \textls[120]{connection} \penalty0 \textls[120]{with} \penalty0 \textls[120]{the} \penalty0 \textls[120]{\textit{Theoria motus}.}\end{quote}

Here, then, we encounter in all three methods of orbit determination, in particular of the determination of \(\delta\) and \(\delta''\): that of the \textit{Handbuch} Bb, that of the \textit{Summarische Übersicht}, and the perfected one of the \textit{Theoria motus}.

In order to show the connection of the older methods with those of the \textit{Theoria motus}, let the fundamental equations for the determination of the distance \(\delta'\) from the earth, on which on the one hand the two older methods rest directly and on the other hand that of the \textit{Theoria motus} rests indirectly, be developed side by side. We here use the notation of the \textit{Theoria motus} and also follow the latter in the development; the derivation which \textsc{Gauss} gives in the \textit{Summarische Übersicht} appears more involved.

In the \textit{Theoria motus}, art. 112, \textsc{Gauss} derives the well-known equations\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The symbols denote: \begin{tabular}[t]{@{}r@{\enskip}p{22em}@{}}\(x,\ y,\ z\) & etc. the heliocentric coordinates of the planet in the three places,\\
\(n,\ n',\ n''\) & twice the areas of the triangles between the radius vectors of the second and third, of the first and third, of the first and second place,\\
\multicolumn{2}{@{}l@{}}{\(X,\ Y,\ Z\) etc., \(N,\ N',\ N''\) the corresponding quantities for the earth,}\\
\(D,\ D',\ D''\) & the curtate distances of the earth from the sun,\\
\(L,\ L',\ L''\) & the heliocentric longitudes of the earth,\\
\(B,\ B',\ B''\) & the heliocentric latitudes of the earth.\end{tabular}}\endgroup:
\[
\text{8)}\hspace{10em}
\begin{aligned}
0&=nx-n'x'+n''x''\\
0&=ny-n'y'+n''y''\\
0&=nz-n'z'+n''z''
\end{aligned}
\hspace{12em}
\]
\noindent; we also find their derivation in the \textit{Summarische Übersicht}, art. 4, but there
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{562}\HistoricalHead{163}{R}{THEORETICAL ASTRONOMY.\quad GAUSS'S FIRST METHODS OF ORBIT DETERMINATION.}\HistoricalFoot{}{21*}
\noindent also the corresponding equations for the earth:
\begin{flalign*}
&\text{9)}&
\begin{aligned}
0&=NX-N'X'+N''X''\\
0&=NY-N'Y'+N''Y''\\
0&=NZ-N'Z'+N''Z'',
\end{aligned}
&&&
\end{flalign*}
\noindent which are not employed in the \textit{Theoria motus}; herein lies the essential difference between the two methods.

If one substitutes in equations 8) the values
\begin{flalign*}
&\text{10)}&
\begin{aligned}
x&=\delta\cos\alpha+D\cos L\\
y&=\delta\sin\alpha+D\sin L\\
z&=\delta\,\mathrm{tg}\,\beta+D\,\mathrm{tg}\,B
\end{aligned}
&&&
\end{flalign*}
\noindent and correspondingly those of \(x', y', z', x'', y'', z''\), then the equations (1)---(3) of art. 112 of the \textit{Theoria motus} follow:
\begin{flalign*}
&\text{11)}&
\begin{aligned}
0&=n(\delta\cos\alpha+D\cos L)-n'(\delta'\cos\alpha'+D'\cos L')+n''(\delta''\cos\alpha''+D''\cos L'')\\
0&=n(\delta\sin\alpha+D\sin L)-n'(\delta'\sin\alpha'+D'\sin L')+n''(\delta''\sin\alpha''+D''\sin L'')\\
0&=n(\delta\,\mathrm{tg}\,\beta+D\,\mathrm{tg}\,B)-n'(\delta'\,\mathrm{tg}\,\beta'+D'\,\mathrm{tg}\,B')+n''(\delta''\,\mathrm{tg}\,\beta''+D''\,\mathrm{tg}\,B'').
\end{aligned}
&&&
\end{flalign*}
If one eliminates \(\delta\) and \(\delta''\) from these by multiplying in turn by
\[
-\,\mathrm{tg}\,\beta\sin\alpha''+\mathrm{tg}\,\beta''\sin\alpha,\quad\mathrm{tg}\,\beta\cos\alpha''-\mathrm{tg}\,\beta''\cos\alpha,\quad\sin(\alpha''-\alpha)
\]
\noindent and adding, one obtains:
\begin{flalign*}
&\text{12)}&
a\delta'=b+\tfrac{n}{n'}c+\tfrac{n''}{n'}d,
&&&
\end{flalign*}
\noindent where
\begin{flalign*}
&\text{13)}&
\begin{aligned}
a&=\mathrm{tg}\,\beta\sin(\alpha''-\alpha')+\mathrm{tg}\,\beta'\sin(\alpha-\alpha'')+\mathrm{tg}\,\beta''\sin(\alpha'-\alpha)\\
b&=\phantom{-}\;D'\{\mathrm{tg}\,\beta\sin(L'-\alpha'')-\mathrm{tg}\,\beta''\sin(L'-\alpha)+\mathrm{tg}\,B'\sin(\alpha''-\alpha)\}\\
c&=-D\;\{\mathrm{tg}\,\beta\sin(L-\alpha'')-\mathrm{tg}\,\beta''\sin(L-\alpha)+\mathrm{tg}\,B\sin(\alpha''-\alpha)\}\\
d&=-D''\{\mathrm{tg}\,\beta\sin(L''-\alpha'')-\mathrm{tg}\,\beta''\sin(L''-\alpha)+\mathrm{tg}\,B''\sin(\alpha''-\alpha)\}
\end{aligned}
&&&
\end{flalign*}
\noindent are known.

This equation 12), derived in art. 132 of the \textit{Theoria motus}, is the rigorous equation of determination for \(\delta'\), in which the still unknown quantities \(n, n', n''\) are replaced for the first determination by approximate values. \textsc{Gauss} shows\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textit{Theoria motus,} art. 132---133.}\endgroup{} that one can write, correctly up to quantities of the 4th order\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Here \(\theta\), \(\theta'\), \(\theta''\) denote the intervals between the second and third, the first and third, the first and second observation, multiplied by the \textsc{Gauss}ian constant \(k\).}\endgroup
\clearpage\SourceLeaf{563}\HistoricalHead{164}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\begin{flalign*}
\hspace{2em}14)&&a\delta'=b+\frac{c\theta+d\theta''}{\theta'}\Bigl(1+\frac{\theta\theta''}{2r'^3}\Bigr),&&\phantom{14)}
\end{flalign*}
\noindent since the relations
\[
\frac{cn+dn''}{n+n''}=\frac{c\theta+d\theta''}{\theta'},\quad\frac{n+n''}{n'}=1+\frac{\theta\theta''}{2r'^3}
\]
\noindent are correct up to quantities of the 4th order. Now from equation 14), by drawing in the similar equation for the motion of the earth, the fundamental equation of the \textit{Summarische Übersicht} and of the posthumous note from \textit{Handbuch} Bb can be derived. For equations 9) become
\begin{flalign*}
\hspace{2em}15)&&\begin{aligned}
&ND\cos L-N'D'\cos L'+N''D''\cos L''=0\\
&ND\sin L-N'D'\sin L'+N''D''\sin L''=0\\
&ND\operatorname{tg}B-N'D'\operatorname{tg}B'+N''D''\operatorname{tg}B''=0.
\end{aligned}&&\phantom{15)}
\end{flalign*}
\noindent If one multiplies these by the same quantities as the equations 11) above and adds, one obtains, similarly to equation 12):
\begin{flalign*}
\hspace{2em}16)&&b=-\frac{N}{N'}c-\frac{N''}{N'}d.&&\phantom{16)}
\end{flalign*}
\noindent Here too one can put approximately
\[
b=-\frac{c\theta+d\theta''}{\theta'}\Bigl(1+\frac{\theta\theta''}{2R'^3}\Bigr)
\]
\noindent or, with the same accuracy,
\[
\frac{c\theta+d\theta''}{\theta'}=-b\Bigl(1-\frac{\theta\theta''}{2R'^3}\Bigr),
\]
\noindent and this value, substituted in 14), gives, again accurate up to the 4th order,
\begin{flalign*}
\hspace{2em}17)&&a\delta'=-b\,\frac{\theta\theta''}{2}\Bigl(\frac{1}{r'^3}-\frac{1}{R'^3}\Bigr)&&\phantom{17)}
\end{flalign*}
\noindent or
\[
\frac{R'}{\delta'}\Bigl(1-\frac{R'^3}{r'^3}\Bigr)=\frac{a}{b}\cdot\frac{2R'^4}{\theta\theta''};
\]
\noindent this equation finally passes into the fundamental equation 3) if one neglects the latitude of the earth, that is, puts
\[
B'=0,\quad R'=D'
\]
\noindent and bears in mind that
\clearpage\SourceLeaf{564}\HistoricalHead{165}{R}{THEORETICAL ASTRONOMY.\ \ METHOD OF THE THEORIA MOTUS.}
\begin{align*}
M'-M&=\frac{k}{R'^{\frac{3}{2}}}(t'-t)=\frac{\theta''}{R'^{\frac{3}{2}}}\\
M''-M'&=\frac{k}{R'^{\frac{3}{2}}}(t''-t')=\frac{\theta}{R'^{\frac{3}{2}}}
\end{align*}
\noindent can be taken.

\bigskip\Needspace{6\baselineskip}
\begin{center}5.\ \textls[200]{Method of the} \textit{Theoria motus} \textls[200]{for the approximate determination of the distance \(\delta'\) in the middle place.}\end{center}
\GaussNewcommand{\thefootnote}{\arabic{footnote}}
As already mentioned, \textsc{Gauss} in his older methods places beside the main equation 3) the relation 4) and determines \(\delta'\) from both by trials or, as he calls it, by the indirect method. He says in art. 6 of the \textit{Summarische Übersicht} »The indirect method is here by far the most convenient; after a few trials, for which suitable rules can easily be given, one reaches the goal very quickly.«

In the \textit{Theoria motus}, however, he abandoned this indirect method. There art. 139---141 deal with the determination of \(\delta'\), or rather with that of \(r'\), since here the distances from the sun are used in place of those from the earth; and indeed we find here a geometric solution of the problem in which the connection with the original principal equation 3), and even that with the corresponding equation 14) occurring in the \textit{Theoria motus}, can no longer be recognized. For this reason \textsc{Encke}\footnotemark[1]) and \textsc{Klinkerfues}\footnotemark[2]) have already given a derivation differing from \textsc{Gauss}'s.

In order to show the connection, we shall derive the equations of the \textit{Theoria motus} art. 141 as briefly as possible from the principal equation, and indeed in its rigorous form 12). With \textsc{Gauss}'s notations \(P\) and \(Q\)\footnotemark[3]) the former reads

\medskip
\noindent\hspace*{\parindent}18)\hfill\(\displaystyle a\delta'=b+\frac{c+dP}{1+P}\Big(1+\frac{Q}{2r'^3}\Big),\)\hfill\mbox{}

\noindent where

\noindent\hspace*{\parindent}19)\hfill\(\displaystyle P=\frac{n''}{n},\quad Q=2\Big(\frac{n+n''}{n'}-1\Big)r'^3.\)\hfill\mbox{}
\medskip

\footnotetext[1]{\textit{Über die Bestimmung einer elliptischen Bahn aus drei vollständigen Beobachtungen,} art. 9---10. Berliner Astronomisches Jahrbuch für 1854.}
\footnotetext[2]{\textsc{Klinkerfues}, \textit{Theoretische Astronomie,} 48th lecture, Braunschweig 1871, second edition, edited by H. \textsc{Buchholz}, Braunschweig 1899.}
\footnotetext[3]{\textit{Theoria motus,} art. 134.}
\clearpage\SourceLeaf{565}\HistoricalHead{166}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
If in the triangle sun-earth-planet, whose three sides are \(R'\), \(r'\), \(\Delta'\), one calls the angle at the planet \(z\) and the angle at the earth, known from observation, \(180^0-\lambda\), then
\[
\Delta'=\delta'\cos\beta'=\frac{R'\sin(\lambda-z)}{\sin z},\quad r'=\frac{R'\sin\lambda}{\sin z}.
\]
\noindent The principal equation thus becomes
\[
\frac{aR'}{\cos\beta'}\sin(\lambda-z)=\Bigl(b+\frac{c+dP}{1+P}\Bigr)\sin z+\frac{c+dP}{1+P}\,\frac{Q\sin^4z}{2R'^3\sin^3\lambda}
\]
\noindent or
\[
\frac{aR'}{\cos\beta'}\sin\lambda\cos z-\Bigl(b+\frac{aR'}{\cos\beta'}\cos\lambda\Bigr)\sin z=\frac{c+dP}{1+P}\Bigl(\sin z+\frac{Q\sin^4z}{2R'^3\sin^3\lambda}\Bigr).
\]
\noindent If one sets
\[
-\frac{aR'}{\cos\beta'}\sin\lambda=g\sin\sigma,\quad-\Bigl(b+\frac{aR'}{\cos\beta'}\cos\lambda\Bigr)=g\cos\sigma,
\]
\noindent then
\[
g\cdot\frac{1+P}{c+dP}\sin(z-\sigma)=\sin z+\frac{Q\sin^4z}{2R'^3\sin^3\lambda},
\]
\noindent which equation is identical with that of art. 141 of the \textit{Theoria motus}
\[
\sin z+\frac{Q\sin^4z}{2R'^3\sin^3\lambda}=b\frac{P+1}{P+a}\sin(z-\sigma)
\]
\noindent where, however, the quantities denoted by \(a\), \(b\) are not equal to those denoted in the same way above and in art. 132 of the \textit{Theoria motus}. \textsc{Gauss} set up the preceding equation in the year 1806; it is found, namely, in the \textit{Handbuch} Bd, S. 92. By introducing the angle \(\sigma\) the two quantities \(\delta'\) and \(r'\) disappear from the principal equation, and the problem reduces to the determination of this angle, for which purpose \textsc{Gauss} in art. 141 gives the equation the still more convenient form

\medskip\noindent\hspace*{2em}20)\hfill\(cQ\sin\omega\sin^4z=\sin(z-\omega-\sigma)\)\hfill\hspace*{4em}\par\medskip
\noindent where
\[
c=\frac{1}{2R'^3\sin^3\lambda\sin\sigma}\quad\text{and}\quad\operatorname{tg}\omega=\frac{\sin\sigma}{b\,\dfrac{P+1}{P+a}-\cos\sigma}
\]
\noindent has been set. In equation 20) \(z\) alone is unknown, if one disregards the quantities \(P\) and \(Q\), which are to be determined in the course of the approximations, the former of which occurs in the angle \(\omega\), and for which \textsc{Gauss} in the
\clearpage\SourceLeaf{566}\HistoricalHead{167}{R}{THEORETICAL ASTRONOMY.\quad METHOD OF THE THEORIA MOTUS.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent first approximation sets:
\[
P=\frac{\theta''}{\theta},\qquad Q=\theta\theta''.
\]
Then \(r'\) results from the equation

\medskip
\noindent\makebox[3em][l]{\quad 21)}\hfill\(\displaystyle r'=\frac{R'\sin\lambda}{\sin z}.\)\hfill\mbox{}

\bigskip\bigskip
\begin{center}6.\ \textls[120]{Determination of} \(\delta\) \textls[120]{and} \(\delta''\) \textls[120]{from} \(\delta'\) \textls[120]{resp. of} \(r\) \textls[120]{and} \(r''\) \textls[120]{from} \(r'\).\end{center}

After \(r'\) resp. \(\delta'\) have been found, one now has to compute \(r\) and \(r''\) resp. \(\delta\) and \(\delta''\). In the oldest note of the posthumous papers \textsc{Gauss} makes use of the relations 5) and of \textsc{Olbers}'s equation 6) in order to find \(\delta\) and \(\delta''\) from \(\delta'\); in the \textit{Summarische Übersicht} he makes use of the already refined equations 7). In the \textit{Theoria motus}, where the \(r\) are used instead of the \(\delta\), the further improved procedure appears more complicated: \textsc{Gauss} here first computes the expressions (art. 143---144)

\medskip
\noindent\makebox[3em][l]{\quad 22)}\hfill\(\displaystyle \frac{n'r'}{n}=\frac{(P+a)\,R'\sin\delta'}{b\sin(z-\sigma)},\quad \frac{n'r'}{n''}=\frac{1}{P}\,\frac{n'r'}{n},\)\hfill\mbox{}

\medskip
\noindent\makebox[3em][l]{\quad 23)}\hfill\(\displaystyle
\begin{aligned}
r\ \sin\zeta\ &=\frac{n'r'}{n}\,\frac{\sin\varepsilon}{\sin\varepsilon'}\sin(z+A'D-\delta')=p\\
r\cos\zeta\ &=\varkappa(\lambda p-1)=q\\
r''\sin\zeta''&=\frac{n'r'}{n''}\,\frac{\sin\varepsilon''}{\sin\varepsilon'}\sin(z+A'D''-\delta')=p''\\
r''\cos\zeta''&=\varkappa''(\lambda''p''-1)=q'',
\end{aligned}\)\hfill\mbox{}

\medskip
\noindent where the quantities \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\), \(A'D\), \(A'D''\), \(\delta'\) are known from the preceding computation\footnote{\textit{Theoria motus}, art. 136---137.}, and \(\varkappa\), \(\varkappa''\), \(\lambda\), \(\lambda''\) are also expressed by known quantities.

He thus finds, besides \(r\) and \(r''\), also the two angles \(\zeta\) and \(\zeta''\), which by means of the relations\footnote{Here \(f'=\dfrac{v''-v}{2}\) denotes half the difference of the anomalies (or longitudes in the orbit) at the first and third place.\par The angles \(\zeta\), \(\zeta''\), \(u\), \(u''\) are auxiliary angles whose geometric meaning appears from Figure 4 and from art. 149 of the \textit{Theoria motus}.}
\endgroup
\clearpage\SourceLeaf{567}\HistoricalHead{168}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\[
\text{24)}\qquad
\begin{aligned}
\sin f'\sin\frac{u''+u}{2}&=\sin\frac{\varepsilon'}{2}\sin\frac{\zeta+\zeta''}{2}\\
\sin f'\cos\frac{u''+u}{2}&=\cos\frac{\varepsilon'}{2}\sin\frac{\zeta-\zeta''}{2}\\
\cos f'\sin\frac{u''-u}{2}&=\sin\frac{\varepsilon'}{2}\cos\frac{\zeta+\zeta''}{2}\\
\cos f'\cos\frac{u''-u}{2}&=\cos\frac{\varepsilon'}{2}\cos\frac{\zeta-\zeta''}{2}
\end{aligned}
\]
\noindent at once also yield \(f'\) and the angles \(u\), \(u''\); \(f'\) serves to improve the values of \(P\) and \(Q\), while \(u\) and \(u''\) are needed only later, in the more exact determination of the orbit. Preliminary work for this is found in the \textit{Handbuch} Bd, S. 92.

\bigskip
\begin{center}\textls[120]{7. Determination of an approximate orbit from hypothetical values of \(\delta\) and \(\delta''\) or of \(i\) and \(\AscNode\), according to the older methods.}\end{center}

Once, besides the observed places, two data, and in particular two distances of the planet from the earth (or the sun), are approximately known, one can compute an approximate orbit from them and either attach to this the solution of the second problem, namely to “improve” this orbit, or also combine it directly with it. Here too one can take two fundamentally different paths, by either using a pure method of trial or proceeding systematically.

\textsc{Gauss} always uses the former path in his first orbit determinations, and indeed in such a way that he computes an approximate orbit not only from the hypothetical values of the distances that were found, but also from two further neighboring pairs of values, and then interpolates those values which represent the observations. He thus starts from three assumed pairs of values, say: 1. \(\delta\), \(\delta''\); 2. \(\delta+\varepsilon\), \(\delta''\); 3. \(\delta\), \(\delta''+\varepsilon''\), and computes an orbit from each of the three. The comparison of this orbit with the observations supplies the means for inferring the correct orbital elements\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. \textit{Theoria motus}, art. 120---122.}\endgroup. The details of the procedure can be chosen very differently, and in various places \textsc{Gauss} gives different methods for this.
\clearpage\SourceLeaf{568}\HistoricalHead{169}{R}{THEORETICAL ASTRONOMY. GAUSS'S FIRST METHODS OF ORBIT DETERMINATION.}\HistoricalFoot{XI 2 Abh. 3.}{22}
In the \textit{Handbuch} Bb, as well as in the \textit{Summarische Übersicht}, art. 9, under I., \textsc{Gauss} first mentions his “first method of improvement”, which consists precisely in computing, from the three hypotheses for \(\delta\) and \(\delta''\), three orbits which represent the two outer observed places exactly; then from the three systems of elements one computes the middle observation and from its deviations infers by interpolation those values of the distances, or those values of the elements, which also represent this middle place as exactly as possible; if necessary one repeats the same procedure until the desired accuracy is reached.

To determine the orbit from the various hypotheses one uses the \textit{Rules for computing the elements from two geocentric places, the intervening time, and the corresponding distances} in the posthumous note from the \textit{Handbuch} Bb\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke XI, 1, S. 223.}\endgroup. As in this whole posthumous note, \textsc{Gauss} elsewhere too gives an abundance of formulas for the solution of the problem set, from which the computer can pick out those that seem most convenient to him. As already said above, the \textit{diary} entry no. 121 of October 1801 is probably connected with this. Unfortunately nothing has been preserved in the posthumous papers from that time that could give us information about the origin of these formulas; and among the many numerical computations present in the \textit{Schedae} Ag and Ah there is none that starts from hypothetical values of the distances \(\delta\) and \(\delta''\). Only in the later \textit{Scheda} Ai (1802), on p. 14 and apparently also pp. 20\,f., is a fragment of such a computation for Ceres preserved. Likewise several of the orbit determinations for Pallas, of which, however, the very first are also not preserved in the posthumous papers, rest on this method (\textit{Schedae} Ak at the beginning and especially Al).

On the other hand, the oldest preserved computations relating to Ceres, and some relating to Pallas, start from hypothetical values for the inclination \(i\) and the longitude of the node \(\AscNode\)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. ibid., S. 232\,f. and 241\,f.}\endgroup. Perhaps \textsc{Gauss} is here still influenced by the old methods formerly customary for the major planets, which go back to \textsc{Kepler}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Cf. F. \textsc{Th. Schubert}, \textit{Theoretische Astronomie,} St. Petersburg 1798, Part II, §\,101; also \textsc{Kepler}, \textit{De stella Marte,} Cap. XII.}\endgroup, and in which, to be sure, the period of revolution
\clearpage\SourceLeaf{569}\HistoricalHead{170}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent was known. For if the observations during the time of opposition lie near the node, one could first find an approximate value for the longitude of the node, and from this not only the inclination but also the heliocentric coordinates and the coordinates in the orbit. Now \textsc{Piazzi}'s observations of Ceres give the geocentric latitude on 1 January as \(-3^0\,7'\) and on 11 February as \(-0^0\,36'\), so that the planet was in fact shortly before its passage through the ascending node, and the method mentioned, with a hypothesis about the period of revolution, could very well lead to the goal. Such a hypothesis was given at once, because one saw in Ceres the planet long suspected between Mars and Jupiter. On the other hand, an observation of the planet in the ecliptic (\(\beta=0\)) yields two simple equations for \(\delta\), \(r\) and the longitude. It is possible that \textsc{Gauss} had these two ways in mind, which he very soon refined by his “very many formulas”. \textsc{Gauss}'s classical method, too, begins with approximate values of the quantities \(P\) and \(Q\), from which \(i\), \(\AscNode\) and the heliocentric places are found. In his numerical computations \textsc{Gauss} now mostly solves the problem in such a way that he puts hypothetical values of \(i\) and \(\AscNode\) at the head, from them computes as the first task the radius vectors and the longitudes in the orbit for all three observations, then determines the orbit from the two outer places in the orbit, and finally from the orbital elements found computes the middle place (likewise in the orbit) and establishes its deviation from the observation. By carrying this out for three hypotheses, say: 1. \(i\), \(\AscNode\); 2. \(i+\varepsilon_1\), \(\AscNode\); 3. \(i\), \(\AscNode+\varepsilon_2\), he obtains from the deviations mentioned the necessary data to interpolate improved values of \(i\) and \(\AscNode\), with which he repeats the same computation\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{See Werke XI, 1, S. 241 f.; cf. also ibid. S. 229.}\endgroup.

The method starting from hypothetical values of \(i\) and \(\AscNode\) is called by \textsc{Gauss}, both in the posthumous note and in the \textit{Summarische Übersicht}, his “Second method of correction”. In it the problem to be solved is: \textls[120]{To compute the orbit from two geocentric places, the inclination and the longitude of the node}, and this problem splits into two separate problems, First: \textls[120]{From a geocentric place, the inclination and}
\clearpage\SourceLeaf{570}\HistoricalHead{171}{R}{THEORETICAL ASTRONOMY. GAUSS' FIRST METHODS OF ORBIT DETERMINATION.}\HistoricalFoot{}{22*}\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent\textls[120]{the longitude of the node, to find the heliocentric longitude in the orbit and the distance from the sun,} which problem is to be solved for each of the two outer observations, and Second: \textls[120]{From two heliocentric longitudes in the orbit and the corresponding distances from the sun, to find the orbital elements.}

The solution of the first separate problem we find in its simplest form in the \textit{Handbuch} Bb\footnote{Werke XI, 1, S. 228.}. \textsc{Gauss}, however, apparently occupied himself with it many times. In the \textit{Scheda} Ag, p. 5\footnote{Ibid., S. 232 f.}, it is solved with examples in the same way as in the passage just mentioned; further, however, we find in the \textit{Scheda} Ag, p. 56, and in the \textit{Handbuch} Bb, p. 15, a further elaboration of the same problem for the purpose of making its solution more pliant for logarithmic computation, and finally \textsc{Gauss} published this latter solution in the Monatl. Corr., June 1802\footnote{Werke VI, S. 87.}.

The second separate problem offers more attractive details. Nor can the solution be carried out explicitly. When the orbital elements are still completely unknown, \textsc{Gauss} starts from an approximate value of the parameter of the orbit \(p\), and the device by which he obtains this approximate value deserves to be particularly emphasized. It is found indicated in the \textit{Handbuch} Bb, set out in more detail in the \textit{Summarische Übersicht}\footnote{Ibid., S. 161.}, and consists at bottom of a mechanical quadrature:

The sector \(g'\) between the two outer observations is, if one neglects the mass of the planet,
\[
g'=\frac{k}{2}\sqrt{p}\,(t''-t),
\]
\noindent where \(k\) denotes the \textsc{Gauss}ian constant. If one takes the radius of the earth's orbit as unit, hence the mean motion of the earth equal to \(k\), then
\[
g'=\frac{\sqrt{p}}{2}\,(U''-U),
\]
\noindent if \(U\), \(U''\) are the mean longitudes of the sun; hence
\clearpage\SourceLeaf{571}\HistoricalHead{172}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\[
\sqrt{p}=\frac{2g'}{U''-U}.
\]
\noindent But if \(v\) and \(v''\) denote the true longitudes in the first and third place and \(w\) a variable of integration, then
\[
2g'=\int_{v}^{v''}r^2\,dw=\int_{v}^{v''}\varphi(w)\,dw,
\]
\noindent in place of which one may put approximately, by the formula of \textsc{Cotes},
\[
2g'=\tfrac{1}{2}(\varphi(v)+\varphi(v''))(v''-v)
\]
\noindent or more exactly
\[
2g'=\left(\frac{1}{6}\varphi(v)+\frac{2}{3}\varphi\left(\frac{v+v''}{2}\right)+\frac{1}{6}\varphi(v'')\right)(v''-v).
\]
\noindent Thus for the first rough approximation
\[
2g'=\tfrac{1}{2}(r^2+r''^2)(v''-v)
\]
\noindent and hence

\noindent\hspace*{1.5em}25)\hfill\(\displaystyle\sqrt{p}=\frac{r^2+r''^2}{2}\cdot\frac{v''-v}{U''-U}\)\hfill\hspace*{3.5em}\par
\noindent and more exactly
\[
2g'=\frac{r^2+r''^2+4\mathfrak{R}}{6}(v''-v),
\]
\noindent if \(\mathfrak{R}\) is the radius vector of the planet belonging to the longitude \(\frac{v+v''}{2}\), hence

\noindent\hspace*{1.5em}26)\hfill\(\displaystyle\sqrt{p}=\frac{r^2+r''^2+4\mathfrak{R}}{6}\cdot\frac{v''-v}{U''-U}.\)\hfill\hspace*{3.5em}\par
\noindent For \(\mathfrak{R}\) one derives from the equations
\[
\begin{aligned}
\frac{p}{r}-1&=e\cos\,(v-\pi)\\
\frac{p}{r''}-1&=e\cos\,(v''-\pi)\\
\frac{p}{\mathfrak{R}}-1&=e\cos\left(\frac{v+v''}{2}-\pi\right)
\end{aligned}
\]
\noindent by elimination of \(e\) and \(\pi\) the value

\noindent\hspace*{1.5em}27)\hfill\(\displaystyle\frac{1}{\mathfrak{R}}=\frac{\frac{1}{2}\left(\frac{1}{r}+\frac{1}{r''}\right)}{\cos\frac{v''-v}{2}}-\frac{2\sin^2\frac{v''-v}{4}}{p\cos\frac{v''-v}{2}}\)\hfill\hspace*{3.5em}
\clearpage\SourceLeaf{572}\HistoricalHead{173}{R}{THEORETICAL ASTRONOMY. GA\SourceUncertain{U}{Ü}SS’ FIRST METHODS OF ORBIT DETERMINATION.}
\noindent After one has found \(p\) approximately from formula 25), \(\mathfrak{R}\) results, and with it, from 26), also a more exact value of \(p\).

\textsc{Gauss} applies this method of determining \(p\) in a numerical orbit determination of Ceres printed in Werke XI, 1, S. 243. From the assumed value of \(p\) the whole orbit then follows easily.

In the \textit{Theoria motus}, art. 86, too, he mentions this method, without its finding practical use there. In the letter to \textsc{Olbers} of 21 September 1802 \textsc{Gauss} writes the value for the parameter in a still more convenient form, which is also found in the posthumous papers in the \textit{Scheda} Ag, p. 3.

Instead of carrying out the orbit determination with an assumed value of \(p\), one can also start from approximate values of the eccentricity or of the longitude of the perihelion, as \textsc{Gauss} shows in the \textit{Handbuch} Bb\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Werke XI, 1, S. 226.}\endgroup{} and in the \textit{Summarische Übersicht}\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Cf. also art. 80---81 of the \textit{Theoria motus}.}\endgroup; this, however, is feasible only if one already knows these quantities approximately.

In the \textit{Handbuch} Bb \textsc{Ga\SourceUncertain{u}{ü}ss} gives in addition a \textit{Third method of correction}, which starts from hypothetical values of \(i\) and \AscNode{}, together with an example\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{Werke XI, 1, S. 229.}\endgroup.

\bigskip\Needspace{6\baselineskip}
\begin{center}8. \textls[120]{Correction of the orbit by the older methods.}\end{center}

If one has now found, by solving both individual problems, the approximate orbits which, under the hypotheses made for \(i\) and \AscNode{} or for \(\delta\) and \(\delta''\), represent the two outer observations exactly, then, as already mentioned, one computes the middle place from the orbital elements and determines its deviation from the observed one. Here \textsc{Gauss}, in his computations for orbit determination preserved in the posthumous papers, uses the middle heliocentric place, whereas in the \textit{Handbuch} Bb he recommends the geocentric one for this purpose; the former is the more convenient.

After the corresponding errors of the middle place have been found for the three hypotheses on \(i\) and \AscNode{}, \textsc{Ga\SourceUncertain{u}{ü}ss} determines the true values of these quantities by interpolation; the numerical execution is evident from an example printed in Werke XI, 1, S. 248. In the posthumous papers there are no further
\clearpage\SourceLeaf{573}\HistoricalHead{174}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent records on this; in the \textit{Theoria motus} art. 120---122 deal with it.

In art. 8 of the \textit{Summarischen Übersicht} \textsc{Gauss} mentions yet another method of improvement, which he »only hit upon on the occasion of Pallas« and which he applied there »with the happiest success«\begingroup\GaussNewcommand{\thefootnote}{1}\footnote{Werke VI, S. 163.}\endgroup). It consists in improving an orbit that has been found, which represents the outer observations exactly and the middle one with certain errors, by doing the whole computation anew from the determination of \(\delta\) and \(\delta''\) onward, taking for this the outer observations at their true value, but the middle one in such a way that the errors found are applied to it with opposite signs.

\bigskip\Needspace{6\baselineskip}
\begin{center}9. \textls[120]{History of \textsc{Gauss}'s orbit determinations.}\end{center}
The earlier computations for the determination of the orbit of Ceres are found, so far as they are preserved, in the \textit{Schedae} Ag and Ah and date from November 1801; the very first ones, from October and perhaps even from September, are not preserved. \textsc{Gauss} numbered the systems of elements that he found in the course of further improvement of the orbit. The systems of elements I---III are computed from \textsc{Piazzi}'s observations published in the September 1801 issue of the Monatl. Corr.; the computation of the elements designated as I\begingroup\GaussNewcommand{\thefootnote}{2}\footnote{Cf. Werke XI, 1, S. 232 f.}\endgroup) was done by the »third method of improvement«, of which he later says in the \textit{Theoria motus}, art. 82 (cf. also art. 126), that it »will never admit great precision in deriving the dimensions of the orbit, unless the three heliocentric places are separated from one another by considerable intervals«.

It is noteworthy here that in this case too one starts from a hypothesis on \(i\) and \(\AscNode\), without its being evident from the posthumous papers how the initial values (\(\AscNode=81^0\,27'\,4\overset{\prime\prime}{,}62\); \(\log\operatorname{tg}i=9{,}2621790\)) were obtained\begingroup\GaussNewcommand{\thefootnote}{3}\footnote{Cf. above S. 169.}\endgroup). It is also striking that \textsc{Gauss} does not assume round initial values for them, but, e.\,g., in \(\AscNode\) sets the seconds at \(4\overset{\prime\prime}{,}62\). That he sets them down to hundredths of a second at all is less surprising, because
\clearpage\SourceLeaf{574}\HistoricalHead{175}{R}{THEORETICAL ASTRONOMY.\quad HISTORY OF GAUSS'S ORBIT DETERMINATIONS.}
\noindent he did indeed intend the most exact possible representation of \textsc{Piazzi}'s observations, even if this precision may be superfluous in the first orbit determination and in view of the fact that the observations themselves are not correspondingly precise. But \textsc{Gauss}, as is well known, liked to compute with an exaggerated number of places, even where, unlike here, no justification for it can be found\textsuperscript{1})\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Cf. \textsc{Ph. Maennchen}, \textit{Gauss als Zahlenrechner}, Werke X, 2, Abh. 6.}\endgroup. Probably, however, the derivation of the elements I is not the first orbit determination of Ceres that \textsc{Gauss} carried out; in any case the computations that precede the \textit{Scheda} Ag have been lost\textsuperscript{2})\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{\textsc{Gauss} says in the introduction to the \textit{Theoria motus} (Werke VII, 1906, S. 8) that he made the first orbit determination of Ceres in October 1801.}\endgroup, as is certainly also the case with the development of the formulas from September and October, which we find assembled in finished form in the pieces Bb, Ag and in other places of the posthumous papers.

The preserved part of the computation of the elements I\textsuperscript{3})\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{Werke XI, 1, S. 232 f.}\endgroup{} refers only to the orbit determination from the first hypothesis on \(i\) and \AscNode{} and closes with the computation of the intervals of time between the three observations; there is then found only the remark: »By interpolation one then found the following elements, which represent the two outer observations exactly, and the middle one with an error of \(+\,1\overset{\prime\prime}{,}84\) in longitude and \(-\,2\overset{\prime\prime}{,}36\) in latitude\textsuperscript{4})\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotetext{Werke VI, S. 200. --- \textsc{Brdl.}}\endgroup{}«, whereupon the values of the elements I follow, given in no particular order, without its being stated how this interpolation was carried out.

It seems, moreover, that the \textit{Scheda} Ag originally consisted of loose sheets which were bound only after they had been used, so that the occurrence of gaps is explicable. Of the computation of the elements II hardly anything is preserved.

After \textsc{Gauss} had derived these as well and had seen that both systems of elements I and II represented \textsc{Piazzi}'s observations well, he sent both to v. \textsc{Zach}, as appears from a letter of v. \textsc{Zach} present in the \textsc{Gauss} archive. Since the latter had meanwhile received \textsc{Piazzi}'s small treatise with the improved observations, he at once communicated these to \textsc{Gauss}, who, however, was already nearly finished with the computation of his elements III. These, as well as the elements IV, computed on the basis of \textsc{Piazzi}'s improved observations,
\clearpage\SourceLeaf{575}\HistoricalHead{176}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent he now also communicated to v.~\textsc{Zach}, adding an ephemeris that extended from 25 November to 31 December.\ \ v.~\textsc{Zach} published all the results of \textsc{Gauss} obtained so far in the December 1801 issue of the Monatl. Corr.\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Werke VI, S.~199.}\endgroup.\ \ After v.~\textsc{Zach} and many others had searched in vain for Ceres in December, also with \textsc{Gauss}'s ephemeris, in mostly unfavorable weather, v.~\textsc{Zach} was at last able to report in the February 1802 issue the happy rediscovery of the planet.\ \ He had communicated it to \textsc{Gauss} by letter on 17 January 1802.\ \ In the night of 31 December to 1 January, namely, v.~\textsc{Zach} was able to establish that a suspicious star observed by him on 7 December was Ceres.\ \ On 1 January \textsc{Olbers} also found the planet again; its place agreed very exactly with \textsc{Gauss}'s ephemeris.\ \ \textsc{Gauss} seems to have heard of the rediscovery of Ceres by \textsc{Olbers} first from the newspapers, and on 18 January he addressed a letter to him in order to obtain \textsc{Olbers}' observations; with this letter begins the correspondence between the two men, from which one can gather, just as from v.~\textsc{Zach}'s continued communications on the observations and computations of Ceres in the Monatl. Corr.\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Ibid., from S.~199 on.}\endgroup{}, how the time that followed was now almost entirely filled for \textsc{Gauss} with new improvements of the orbit of Ceres.

After the rediscovery of Ceres, up to which \textsc{Gauss} had computed one more system of elements V, he at once set about comparing the new observations of \textsc{Zach} with it, and v.~\textsc{Zach} says in the Monatl. Corr. of March 1802\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{Ibid., S.~206.}\endgroup: »When I had communicated to Dr. \textsc{Gauss} the news of the happy finding of the so ardently awaited Ceres, and my first three observations of it, the first thing he did after receiving them was to compute them at once by his elements V indicated above.\ \ He found the error in the first observation of 7 December in AR \(+24'\,8''\); in the second of 11 January \(+30'\,53''\); in the third of 16 January \(+31'53''\).\ \ According to his (improved) elements IV they deviate \textperiodcentered, by a rough estimate, in the following order: \(+14\tfrac{1}{2}\) minutes, \(+19\tfrac{3}{4}\) minutes, \(+20\tfrac{1}{2}\) minutes.\ \ That these
\clearpage\SourceLeaf{576}\HistoricalHead{177}{R}{THEORETICAL ASTRONOMY. HISTORY OF GAUSS’S ORBIT DETERMINATIONS.}\HistoricalFoot{XI\,2 Abh.\ 3.}{23}
\noindent elements IV come somewhat closer to the truth than the V, Dr.\ \textsc{Gauss} considers chance; but perhaps it is also partly a consequence of the effect of the planetary perturbations in \textsc{Piazzi}'s observations, especially on the latitudes.«

In the period that followed, a large part of \textsc{Gauss}'s time was taken up by the improvement of orbits and by computations, also of Pallas (April 1802), Juno (September 1804) and Vesta (March 1807), which had been discovered in the meantime. \textsc{Gauss} computed the first orbit for Vesta in only 10 hours\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Cf. Werke VI, S. 285---286.}\endgroup). Since, moreover, he was probably worried about his future, since further the calls to Petersburg (from 1802 on) and to Landshut (1802), as well as the prospect of the call to Göttingen, fell in that period, and since he also stayed for a longer time at the Seeberg observatory (1803), not only did the interruption of his mathematical investigations continue, but the further polishing of his methods of orbit determination and the preparation of the \textit{Theoria motus} were also left undone, until he finally took them up again in the year 1806. In the year 1805 he had begun to develop the perturbations of Ceres; but here too there was much to compute, and that in the end he himself felt the discomfort of this continual mechanical occupation is shown by a letter to \textsc{Olbers} of 10 May 1805 in which he says: “I have, after all, given up again the method by which I had begun to compute the Ceres perturbations. The all too much mechanical, dead computing that I saw before me in it deterred me.” No.\ 122 of the \textit{diary}\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{Werke XI, 1, S. 563.}\endgroup) also gives expression to this. In the years 1806---1807 the refined methods of the \textit{Theoria motus} then finally came into being.

\bigskip\Needspace{8\baselineskip}
\begin{center}\textls[200]{10. Survey of the various methods}\\
\textls[200]{of orbit determination from hypothetical values of} \(\delta\) \textls[200]{and} \(\delta''\)\\
\textls[200]{or of} \(i\) \textls[200]{and} \(\AscNode\).\end{center}

A more detailed description of the various methods of orbit determination that come into consideration is given by \textsc{Gauss} in the \textit{Theoria motus}, art.\ 124---129. He discusses there ten different methods, of which the first five start from hypothetical values of \(\delta\), \(\delta''\) or, what comes to
\clearpage\SourceLeaf{577}\HistoricalHead{178}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent the same thing, of $r$, $r''$, and the last five in a similar way start from hypothetical values for $i$ and \AscNode{}.

In the first method one computes from $\delta$ and $\delta''$ the radius vector, heliocentric longitude and latitude in the first and third place, and from these $i$, \AscNode{} and the longitudes in the orbit $v$ and $v''$, as in the note [3.] from the \textit{Handbuch} Bb printed in Werke XI, 1, S. 223; from these one finds the elements as in the note [4.] loc.\,cit., S. 224, and from these the middle geocentric place, as in the notes [5.] and [6.] ibid., S. 227 and 228. The comparison with the observed middle place yields the two data (errors in longitude and latitude) for the interpolation of the improved initial values\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{See Werke XI, 1, S. 248.}\endgroup.

In the second method one computes as far as the elements as in the preceding one; but then one now derives the heliocentric place for the middle observation; the latter one computes in addition from the observed geocentric place and the values found for $i$ and \AscNode{}. The comparison of the two heliocentric values furnishes the two data (errors in $r$ and $v$) for the interpolation.

In the third method one computes as far as the determination of $i$, \AscNode, $v$, $v''$, as in the first, then from $i$, \AscNode{} and the middle observed geocentric place the quantities $r'$ and $v'$; thereupon from the three heliocentric places, that is from $r$, $r'$, $r''$, $v$, $v'$ $v''$, the elements, and from the elements the two intervals of time between the first and second and between the second and third place; the comparison between these computed intervals of time and the true ones here gives the data for the interpolation.

The fourth method agrees with the third as far as the finding of $r$, $r'$, $r''$, $v$, $v'$, $v''$; thereupon, however, one computes the elements once from $r$, $r'$, $v$, $v'$ and secondly from $r'$, $r''$, $v'$, $v''$. For each element one thus obtains a difference between the two systems. As data for the interpolation one selects two of these elements.

The fifth method, finally, proceeds like the fourth; however, one carries the computation not as far as the determination of the elements, but only as far as the quantities $\eta$ and $\eta''$, which express the ratio between sector and triangle\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. below S. 180.}\endgroup{} and uses their difference for the interpolation.
\clearpage\SourceLeaf{578}\HistoricalHead{179}{R}{THEORETICAL ASTRONOMY. SURVEY OF GAUSS' METHODS OF ORBIT DETERMINATION.}\HistoricalFoot{}{23*}
The five remaining methods differ from the preceding ones only in that one starts from hypothetical values of \(i\) and \(\AscendingNode\); in the sixth and seventh method one computes from \(i\), \(\AscendingNode\) and the two outer observed places the quantities \(r\), \(r''\), \(v\), \(v''\) and then proceeds further as in the first and second method.

In the eighth to tenth method one derives from \(i\), \(\AscendingNode\) and all three observed places the quantities \(r\), \(r'\), \(r''\), \(v\), \(v'\), \(v''\) and then proceeds further as in the third to fifth. For the seventh method the prescriptions of the note [7.] from the \textit{Handbuch} Bb hold, and for the eighth those of the note [8.] ibid.\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke XI, 1, S.~228---229.}\endgroup.

\bigskip\Needspace{4\baselineskip}
\begin{center}11.\ \textls[200]{Perfected method of the} \textit{\textls[200]{Theoria motus}}.\end{center}
In describing these methods \textsc{Gauss} holds to the point of view that one carries out the entire computation for three assumed pairs of values, and examples are found for the seventh method in the note [III.] from the \textit{Scheda} Ah\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke XI, 1, S.~241.}\endgroup{} and for the eighth in the note [II.] from Ag\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Ibid., S.~232.}\endgroup. What is concerned here is the procedure designated above (S.~158) as the “pure trial method”.

Holding fast to this may appear striking here, since after all the more perfect method actually carried out in the \textit{Theoria motus} puts, in place of the interpolation from three pairs of values, the method of successive approximation\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Cf. \textit{Theoria motus}, art.~135.}\endgroup, which is to be discussed presently.

It has been described above how \textsc{Gauss} in the \textit{Theoria motus}, with a certain echo of his oldest methods, obtains an approximate value for the distance \(r'\) of the heavenly body at the middle place of observation\begingroup\GaussNewcommand{\thefootnote}{5)}\footnote{Cf. the equations \SourceUncertain{20}{26}) and 21).}\endgroup. Here the two quantities \(P\) and \(Q\) form the starting point of the approximations, similarly as \(\delta\) and \(\delta''\) or \(i\) and \(\AscendingNode\) had done earlier, and in the first approximation one has
\begin{flalign*}
\text{28)}&&P=\frac{\theta''}{\theta},\quad Q=\theta\theta''.&&
\end{flalign*}
\clearpage\SourceLeaf{579}\HistoricalHead{180}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
If, in full analogy with the older methods of computation, one were to take hypothetical values of \(P\) and \(Q\) as the basis, one would proceed by computing, with three hypotheses, say:
\begin{gather*}
1.\ \ P_0=\frac{\theta''}{\theta},\quad Q_0=\theta\theta'';\qquad 2.\ \ P_1=P_0+\varepsilon_1,\quad Q_1=Q_0;\\
3.\ \ P_2=P_0,\quad Q_2=Q_0+\varepsilon_2,
\end{gather*}
\noindent three orbits which represent the two outer observations exactly, and then interpolating improved values of \(P\) and \(Q\) from the deviations of the middle observation. One sees that the disadvantage of the older methods lies in the fact that in all three hypotheses one must carry the computation as far as the determination of the elements.

The new method of the \textit{Theoria motus} abandons the path of the tentative, interpolatory improvement of the initial values, in that, first, it computes with only \textls[120]{one} hypothesis \(P_0\) and \(Q_0\) and with the orbit found from it improves these hypothetical values directly, and in that, second, even in the computation of this first approximate orbit it need not be carried as far as the determination of the elements.

The rigorous values of \(P\) and \(Q\) (equation 19) can be written\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Here \(\eta\) and \(\eta''\) denote the ratio of the sector to the triangle between two places in each case, \(f, f''\) half the difference of the true anomalies: \(f=\frac{1}{2}(v''-v')\), \(f''=\frac{1}{2}(v'-v)\).}\endgroup
\begin{flalign*}
\text{29)} && P=\frac{\theta''}{\theta}\cdot\frac{\eta}{\eta''},\quad Q=\frac{r'^2}{rr''\eta\eta''\cos f\cos f'\cos f''}\,\theta\theta'' &&
\end{flalign*}
\noindent and the method of approximation consists in finding, by the shortest possible route, from the approximate values of \(P\) and \(Q\) the quantities \(\eta\), \(\eta''\), \(r\), \(r'\), \(r''\), \(f\), \(f'\), \(f''\), in order to improve the former with them until everything agrees. Only when the final values of these quantities have been found are the elements computed. From equations 24) and the preceding ones it can be seen how \(r\), \(r'\), \(r''\) and \(f'\) are found; here the quantities \(\theta\) and \(\theta''\) can also be corrected for aberration at once. There then follows the determination of \(f\) and \(f''\) from the equations of art. 144:
\begin{flalign*}
\text{30)} && \begin{aligned}
\sin 2f\phantom{''} &= r\phantom{''}\,\sin 2f'\cdot\frac{n}{n'r'}\\
\sin 2f'' &= r''\sin 2f'\cdot\frac{n''}{n'r'},
\end{aligned} &&
\end{flalign*}
\noindent and now \(\eta\) and \(\eta''\) are to be determined.
\clearpage\SourceLeaf{580}\HistoricalHead{181}{R}{THEORETICAL ASTRONOMY.\quad METHOD OF THE THEORIA MOTUS.}
The determination of these quantities is treated in art. 88---94 of the \textit{Theoria motus}. The course of the calculation, which is outwardly quite complicated, can be made clear by the following formulas\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\(g=\frac{1}{2}(E''-E')\) denotes half the difference of the eccentric anomalies at the second and third places; likewise one puts \(g''=\frac{1}{2}(E'-E)\).}\endgroup:
\[
\begin{array}{@{}l@{\hspace{4em}}c@{}}
\text{31)} & \displaystyle m=\frac{\theta}{\sqrt{8\cos^3 f\,.\,(rr')^{\frac{3}{2}}}},\quad 2l=\frac{\sqrt{\frac{r'}{r}}+\sqrt{\frac{r}{r'}}}{2\cos f}-1,\quad x=\sin^2\tfrac{g}{2}\\[3ex]
\text{32)} & \displaystyle \sqrt{l+x}+(l+x)^{\frac{3}{2}}\,\frac{2g-\sin 2g}{\sin^3 g}=m\\[3ex]
\text{33)} & \displaystyle \eta=\frac{m}{\sqrt{l+x}}.
\end{array}
\]
From equation 32) \(g\) or \(x\) is to be determined. For this purpose \textsc{Gauss} expands the quantity \(\mathrm{X}=\frac{2g-\sin 2g}{\sin^3 g}\) in a power series in \(x\) and converts this into a continued fraction. He then puts
\[
\mathrm{X}=\frac{\frac{4}{3}}{1-\frac{6}{5}(x-\xi)}
\]
\noindent and obtains by elementary means the first of the two\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Werke VII, 1906, S. 117.}\endgroup{} continued fractions given for \(\xi\); of the second he says that he will give its derivation elsewhere, since it rests on less elementary principles. This was done in the \textit{Disquisitiones generales circa seriem infinitam} \(1+\frac{\alpha\,.\,\beta}{1\,.\,\gamma}x+\cdots\), art. 14\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Werke III, S. 137.}\endgroup{}, where he puts the relations between the contiguous functions, and in particular the general formula for the continued-fraction expansion of
\[
\frac{F(\alpha,\beta+1,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)}
\]
\noindent to use. The preliminary studies for this are found, like those for this chapter of the \textit{Theoria motus} in general, in \textit{Handbuch} Bd (October 1805) and are partly printed in Werke X, 1, S. 326\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{Compare also the remarks of \textsc{Schlesinger} ibid., S. 330.}\endgroup. \textsc{Gauss} designs an auxiliary table which gives \(\xi\) as a function of \(x\), and by the use of which the determination of \(x\), and from this that of \(\eta\), becomes very simple.

In the same way \(g''\) or \(x''\), and from it \(\eta''\), is determined, and thus by 29) one finds more accurate values for \(P\) and \(Q\), with which the calculation
\clearpage\SourceLeaf{581}\HistoricalHead{182}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent (second hypothesis) is repeated until one has definitive values for \(\eta\) and \(\eta''\) and for \(g\) and \(g''\); from these (\textit{Theoria motus}, art. 95, 96) the elements are obtained in a simple manner.

In \textit{Handbuch} Bb, S. 24---34 there are preliminary studies for art. 88---96, which, according to the \textit{diary} entry\footnotemark[1]) Nr. 125 »We have discovered a new, most perfect method of determining the elements of a body moving around the sun from two of its heliocentric places«, appear to date from January 1806; likewise in \textit{Handbuch} Bd, S. 37---47, to which the \textit{diary} entry\footnotemark[1]) Nr. 126: »We have raised the method of determining the orbit of a planet from three of its geocentric places to the highest degree of perfection«, of May 1806, presumably refers.\footnotetext[1]{Werke X, 1, S. 564.}

\bigskip
\begin{center}12. \textls[120]{Special cases of orbit determination.}\end{center}
The orbit determination of a planet from the first observations made after its discovery is characterized by the fact that the part of its orbit traversed by the planet, and hence the angles \(2f\), \(2f'\), \(2f''\) between the radius vectors, are small.

While on the one hand an orbit determination from a small arc is naturally subject to greater uncertainty, on the other hand in this case the method of \textsc{Gauss} leads to the goal very quickly, so that as a rule the second hypothesis on \(P\) and \(Q\) already leads to sufficiently accurate elements\footnotemark[2]); but it is also usable when the observations lie farther apart; only, if the convergence of the hypotheses leaves something to be desired, one will, as soon as one has carried the calculation with the third hypothesis for \(P\) and \(Q\) through to the determination of the fourth pair of values of these quantities, not continue calculating with this fourth pair of values, but set up a better approximate value by interpolation from the first three hypotheses\footnotemark[3]), similarly as with the older methods. From the outset \textsc{Gauss} attached importance to giving his methods general validity, and the \textit{Theoria motus} contains examples which illuminate the various cases that occur. He writes in a letter, printed in the Monatl. Corr.\footnotemark[4]),\footnotetext[2]{Cf. the numerical examples, art. 150---157 of the \textit{Theoria motus}.}\footnotetext[3]{Cf. the example art. 158---161 of the \textit{Theoria motus}.}\footnotetext[4]{Werke VI, S. 275.}
\clearpage\SourceLeaf{582}\HistoricalHead{183}{R}{THEORETICAL ASTRONOMY.\quad SPECIAL CASES OF ORBIT DETERMINATION.}
\noindent to v.~\textsc{Zach} of 8~July 1806: »I am, by the way, exceedingly glad that I did not already in 1802 make known my method, the way I had calculated the orbits of Ceres and Pallas, however many requests to do so reached me. For since then I have continually been working on the perfection of the method itself, especially during the past winter, and its present form hardly resembles its first one at all any more. To give a sample of this, I will mention only one circumstance. Since the problem is so very complicated, it is, by the nature of the case, not possible otherwise than that in the very first approximation some assumptions must be made which are only approximately correct (as, e.g., in Dr.~\textsc{Olbers}' method, the assumption that the chords for the earth and the comet are cut by the middle radius vectors in the ratio of the intervals of time). Assumptions of this kind therefore also underlie the first approximation in my method, and indeed such as deviate the less from the truth, the smaller the intervals of time are. One must therefore not take the observations on which one bases the first approximation too far apart from one another, because otherwise, by virtue of the approximately true assumption, one would in the first calculation fall short of the truth by far too much, and would therefore have to make too many and laborious repetitions of the methods of correction. Yet, with my method as it was in 1802, I could at once use observations of Pallas that were 27 days apart; but I should not have liked to go much further. Now, on the other hand, my method is so constituted that recently, when I wanted to use \textsc{Oriani}'s observations of 1805, most kindly communicated to me by you, for an example intended for my work, and therefore had to treat them as if I knew nothing at all yet of the orbit of Pallas, I could at once, and indeed with the happiest success, take as a basis the extreme observations, 71 days apart from one another\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Cf. \textit{Theoria motus}, art. 156. --- \textsc{Brdl}.}\endgroup), and there is no doubt whatever that I could have gone considerably further in this.«

In art. 159 of the \textit{Theoria motus} \textsc{Gauss} gives an example of the orbit determination of Ceres in which the observations lie 260 days apart.

However, the following is to be noted on this point: in equation 12), \(\frac{b}{a}\),
\clearpage\SourceLeaf{583}\HistoricalHead{184}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent\(\frac{c}{a}\), \(\frac{d}{a}\) are, in first orbit determinations with short intervals, large numbers of the second order, namely \(b\) is positive, \(c\) and \(d\) negative. On the other hand, \textsc{Gauss} assumes the quantities \(\frac{\vartheta}{r'^{3/2}}\), \(\frac{\vartheta''}{r'^{3/2}}\), their sum \(\frac{\vartheta'}{r'^{3/2}}\) and \(e\) to be small quantities of the first order.

In the Juno example one has, in round numbers,
\[
\frac{b}{a}=78{,}0,\quad\frac{c}{a}=-38{,}4,\quad\frac{d}{a}=-108{,}5,\quad e=0{,}25.
\]
\noindent In the Ceres example, on the other hand, the circumstances are different; here one has:
\[
\frac{b}{a}=1{,}10,\quad\frac{c}{a}=+3{,}11,\quad\frac{d}{a}=-2{,}04,\quad e=0{,}08
\]
\noindent and
\[
\frac{\vartheta}{r'^{3/2}}=0{,}52,\quad\frac{\vartheta''}{r'^{3/2}}=0{,}55,\quad\frac{\vartheta'}{r'^{3/2}}=1{,}07.
\]
\noindent If one takes the latter to be small of the first order, then
\[
\frac{\vartheta''}{r'^{3/2}}-\frac{\vartheta}{r'^{3/2}}=0{,}03
\]
\noindent becomes small of at least the second order.

\(\delta'\) thus does not appear as the difference of two large numbers of the second order, as in the Juno example and similar ones, in which errors in \(\frac{n}{n'}\) and \(\frac{n''}{n'}\) have a great influence; although these errors are larger here in themselves because of the large intervals of time, they are nevertheless not noticeably enlarged by the smaller factors \(\frac{c}{a}\) and \(\frac{d}{a}\)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{For this remark on the Ceres example I am indebted to a communication from \textsc{Joh. Frischauf}.}\endgroup.

If the intervals of time are exceptionally large, an approximate orbit will also always already be known from the first observations, and one will then not start from the approximate values 28) for \(P\) and \(Q\), but will at once apply more accurate values for the first hypothesis according to 29) (art. 163).

\bigskip
As is well known, there are a number of cases in which the method of orbit determination from three observations fails. In art. 160---162 \textsc{Gauss} discusses the cases in which the three geocentric places are chosen in such a way that the orbit can be determined either not at all or only very inaccurately,
\clearpage\SourceLeaf{584}\HistoricalHead{185}{R}{THEORETICAL ASTRONOMY. ELLIPSES AND HYPERBOLAS NEAR THE PARABOLA.}\HistoricalFoot{XI2 Abh.\ 3.}{24}
\noindent namely 1. when the three celestial bodies Sun, Earth, planet lie exactly or nearly in a straight line at one of the observations, or 2. when the first and third geocentric places coincide exactly or nearly, or finally 3. when the three geocentric places of the planet and the heliocentric place of the Earth at the middle observation lie exactly or nearly in a great circle. These cases must be avoided by a different choice of the observations used.

The case in which two entirely different orbits satisfy the three observations is discussed by \textsc{Gauss} in art. 142; the decision as to in which of the two the celestial body moves can only be furnished by a fourth, more distant observation.

Finally, to the case in which the inclination of the orbit is zero or very small, the method of orbit determination from four observations\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textit{Theoria motus}, art. 164---171.}\endgroup{} is adapted, which rests essentially on the same principles as that from three. \textsc{Gauss} at first intended to give here an orbit determination of Uranus as an example, but could not gather together the observations needed for it\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. the correspondence between \textsc{Gauss} and \textsc{Olbers} of 27 and 31 January, 12 March 1807.}\endgroup; he then used for this purpose Vesta, which was discovered immediately afterwards.

\bigskip\Needspace{6\baselineskip}
\begin{center}\textls[120]{13. Computation for ellipses and hyperbolas near the parabola.}\\\textls[120]{Hyperbolic, parabolic and circular orbit determination.}\end{center}

In the \textit{Diary} we find in April 1806 the note\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Werke X, 1, S. 565.}\endgroup{} No. 127: »A new method of reducing the ellipse and the hyperbola to the parabola«. This refers to art. 30---46 of the \textit{Theoria motus}, in which the computation of the true anomaly from the time, and conversely, is treated for ellipses and hyperbolas near the parabola; corresponding preliminary work for this is found in the \textit{Handbuch} Bd, S. 52f. and 91. Remarkable here are the rigorous investigations of art. 30---32 on the accuracy with which the true anomaly is obtained from the mean anomaly; since this accuracy leaves something to be desired when \(e\) is nearly equal to one, there arose the developments for the reduction of ellipses and
\clearpage\SourceLeaf{585}\HistoricalHead{186}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent hyperbolas near the parabola to the parabola. According to art. 30 it seems as though \textsc{Gauss} intended to expatiate further elsewhere on the accuracy of logarithmic computations in general.

For the determination of a hyperbolic orbit \textsc{Gauss} applies methods similar to those for the determination of an elliptic orbit. In the \textit{Theoria motus}, however, he gives a numerical example only for the computation of the elements from two radius vectors, the included angle and the interval of time (art. 105).

\bigskip
That \textsc{Gauss} does not go into the determination of a parabolic orbit in the \textit{Theoria motus} may, as already said above, have its reason in the fact that this problem had already been solved by \textsc{Olbers} in a usable form. He began to occupy himself with it only later, when he himself computed the orbits of some comets. In a letter to \textsc{Olbers} of 3 January 1806 he specifies more precisely the case, not yet clearly worked out by \textsc{Olbers} in \S\ 37 of his treatise, in which \textsc{Olbers}'s method is not applicable. This probably prompted \textsc{Olbers} to his communication of June 1806 in the Berliner astronomisches Jahrbuch for 1809\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{W. \textsc{Olbers}, \textit{Sein Leben und seine Werke}, Bd. I, S. 76.}\endgroup.

In the year 1813, on the occasion of his work on the comet 1813 II, \textsc{Gauss} found a considerable improvement of \textsc{Olbers}'s method. In that method, namely, in frequently occurring cases the computation of the radius vectors of the two outer observations and of the chord from the hypothetical distance from the Earth at the middle place cannot be carried out with sufficient precision. \textsc{Gauss} gives other formulas for this, which form the main content of the treatise \textit{Observationes Cometae secundi a. 1813}\ .\ .\ .\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Werke VI, S. 25.}\endgroup{} and are also found in his letter to \textsc{Olbers} of 25 July 1813.

Finally, in the year 1815 he occupied himself more thoroughly with parabolic orbit determination; he not only gives \textsc{Lambert}'s equation a different form, but also develops a number of other important relations. He began the draft of a note \textit{Allgemeine Theorie der Berechnung der Kometenbahnen}, to which he adds a model example mentioned in the letter to \textsc{Olbers} of 13 January 1815. The corresponding fragments from the posthumous papers are printed in Werke VII, 1906, S. 323---374; to these there also be-
\clearpage\SourceLeaf{586}\HistoricalHead{187}{R}{THEORETICAL ASTRONOMY.\quad HYPERBOLIC AND PARABOLIC ORBITS.}\HistoricalFoot{}{24*}
\noindent longs a table for the computation of the true anomaly, which is more complete than \textsc{Barker}'s. He writes about it to \textsc{Olbers} on 29 May 1815: »I would indeed have some inclination to make known at some time in the future my theoretical investigations on the computation of comet orbits in general in a separate work, as a supplement to my \textit{Th. M. C. C.} It might perhaps amount to 6---8 sheets, and I would then also add a table for parabolic motion of a new arrangement, whose use is somewhat more convenient still than that of \textsc{Barker}'s. This might amount to a further 3 sheets. The foundation for it has already been laid, in which Mr. \textsc{Encke} has also helped me« and to \textsc{Schumacher} on 5 January 1845: »The supplementary chapter which I once had in mind to add to the \textit{Th. M. C. C.} would have concerned the computation of the purely parabolic orbit. Nothing on it has ever actually been worked out; but individual parts are written down in such a way that I could probably restore it later from them. However, my next works will in any case relate to the continuation of my geodetic (theoretical) investigations.«

\textsc{Gauss} may have passed over the problem of the circular orbit because the computation of such an orbit is advisable only in special cases, e.g. when the observations do not suffice for the determination of an ellipse, and this »work can be dispatched by a very easy and simple computation«\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{Introduction to the \textit{Theoria motus}, Werke VII, 1906, S. 6.}\endgroup); in the case of Ceres the unsuitability of computing a circular orbit had shown itself in full measure. However, in the well-known textbook of \textsc{Klinkerfues}\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{See footnote, S. 165.}\endgroup) there is found a method of circular orbit determination which originates from \textsc{Gauss} and is printed in Werke XI, 1, S. 253.

\bigskip\Needspace{6\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-586b}{}\HistoricalHead{187}{R}{THEORETICAL ASTRONOMY.\quad HYPERBOLIC AND PARABOLIC ORBITS.}
\begin{center}\textbf{III.\quad Orbit correction from a larger series of observations.}\end{center}
\begin{center}1.\ \textls[120]{Introductory remarks}.\end{center}
\textsc{Gauss}'s methods for correcting a planetary orbit from a larger series of observations confront us in many scattered places in his publications and his posthumous papers, and therefore a compilation may be welcome. In the third section of the \textit{Theoria}
\clearpage\SourceLeaf{587}\HistoricalHead{188}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent\textit{motus} we find first and foremost the foundation of the method of least squares that is applied, whereas in the \textit{Disquisitio de elementis ellipticis Palladis} we find the astronomical formulas proper.

\textsc{Gauss} speaks of the formation of the normal places in art. 173---174 of the \textit{Theoria motus}; in his practical computations he usually places the normal places at the moment of opposition in longitude, whereby the computation is simplified as much as possible. The time of opposition results from the equality of the heliocentric longitude of the Earth and the geocentric longitude of the planet that follows from the observations; the heliocentric longitude of the planet is then also equal to both, and this, together with the geocentric latitude that follows from the observations, provides the basis for the orbit correction. This method is of course applicable only when observations are available in sufficient number near the opposition\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Compare on this also the notes Werke VII, 1906, S. 310.}\endgroup.

\bigskip
\begin{center}2. \textls[120]{Orbit correction from four oppositions.}\end{center}

In the \textit{Disquisitio de elementis ellipticis Palladis} \textsc{Gauss} uses two different procedures for the orbit correction; the first (art. 5---8), which is also applied in a similar way in his perturbation computations (cf. S. 192), shall be described here as it is used in the \textit{Disquisitio}, namely with only four oppositions being used; for the second see page 193. In the first, the method of least squares is applied only in part; it can be described as follows:

Since the inclination and the longitude of the node are usually already known fairly accurately, so is the reduction to the ecliptic, and therefore the longitudes in the orbit can be computed affected only by a very small error\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{For this the direct formula
\[
\mathrm{tg}\,(v-\AscNode)=\frac{\mathrm{tg}\,(\alpha-\AscNode)}{\cos i}
\]
\noindent can be used; one computes more precisely by the formula (cf. \textit{Theoria motus,} art. 50)
\[
\sin\,(v-\alpha)=2\sin^2\frac{i}{2}\sin\,(v-\AscNode)\cos\,(\alpha-\AscNode)
\]
\noindent using for \(v-\AscNode\) the value computed from the former, whereby one obtains a check at the same time.\par
\hspace*{\parindent}Here denote: \begin{tabular}[t]{@{}l@{}}\(v\) the true longitude in the orbit,\\ \(\alpha\) the heliocentric longitude.\end{tabular}}\endgroup. One thereby gains the advantage that one can carry out the correction
\clearpage\SourceLeaf{588}\HistoricalHead{189}{R}{THEORETICAL ASTRONOMY. ORBIT CORRECTION FROM FOUR OPPOSITIONS.}
\noindent of the elements separately, on the one hand for the longitude of the perihelion, the eccentricity, the mean daily motion and the longitude at the epoch, and on the other hand for the inclination and the longitude of the node; thus one has to operate with only four unknowns, of which one more, the correction of the longitude at the epoch, can be eliminated at once.

From the longitudes in the orbit \(v\), \textsc{Gauss} computes, with the approximate values of \(\pi\) and \(\varphi\), the mean anomaly \(M\) and its derivatives\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{\(\begin{array}[t]{@{}r@{\;=\;}l@{}}M&\text{mean anomaly,}\\(M)&\text{computed approximate value of the mean anomaly}\\\mu&\text{mean motion,}\\\varepsilon&\text{mean longitude at the epoch,}\\t,\,t'\ \ldots&\text{time elapsed since the perihelion passage,}\\w&v-\pi=\text{true anomaly,}\\\varphi&\text{angle of eccentricity; }e=\sin\varphi.\end{array}\)}\endgroup

\medskip\noindent\hspace*{2em}34)\hfill\(\displaystyle\frac{\partial M}{\partial\pi}=-\frac{\cos^3\varphi}{(1+e\cos w)^2}=m\)\hfill\null\par
\noindent and\par
\noindent\hspace*{2em}35)\hfill\(\displaystyle\frac{\partial M}{\partial\varphi}=m\,\frac{(2+e\cos w)\sin w}{\cos\varphi}=n\)\hfill\null\par
\noindent and thus obtains for each normal place a relation of the form\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup

\medskip\noindent\hspace*{2em}36)\hfill\(\displaystyle M=(M)+m\Delta\pi+n\Delta\varphi,\)\hfill\null\par\medskip
\noindent hence, with four oppositions, four such equations for \(M\), \(M'\), \(M''\), \(M'''\).\quad Since
\[
\begin{gathered}
\begin{aligned}
M\;&=\varepsilon-\pi+\mu t\\
M'&=\varepsilon-\pi+\mu t'
\end{aligned}\\
\text{etc.}
\end{gathered}
\]
\noindent elimination of \(\varepsilon-\pi\) yields three equations

\medskip\noindent\hspace*{2em}37)\hfill\(\displaystyle\begin{aligned}
\mu(t'-t)\;\;&=(M')-(M)+(m'-m)\,\Delta\pi+(n'-n)\,\Delta\varphi\\
\mu(t''-t')\;&=(M'')-(M')+(m''-m')\,\Delta\pi+(n''-n')\,\Delta\varphi\\
\mu(t'''-t'')&=(M''')-(M'')+(m'''-m'')\,\Delta\pi+(n'''-n'')\,\Delta\varphi.
\end{aligned}\)\hfill\null\par\medskip
\noindent From these \(\mu\) can also be eliminated at once, and therefore \(\Delta\pi\) and \(\Delta\varphi\) can be determined by a short computation, whereupon \(\mu\) and \(\varepsilon\) are also found immediately.

The values of \(\mu\), \(\varepsilon\), \(\pi\) and \(\varphi\) found in this way are still affected by the error of the assumed values of \(i\) and \AscNode{}, but only insofar as this enters through the reduction to the ecliptic, hence by a very small amount. From them one computes the radii vectores in the
\clearpage\SourceLeaf{589}\HistoricalHead{190}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent four observations and from these obtains the heliocentric latitudes \(\gamma\) by the formula\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{\begin{tabular}[t]{@{}r@{\ }l@{}}\(\varbeta={}\) & geocentric latitude,\\ \(\gamma={}\) & heliocentric latitude,\\ \(r={}\) & radius vector,\\ \(R={}\) & radius vector of the Earth.\end{tabular}}\endgroup):

\noindent\hspace*{2.5em}38)\hfill\(\displaystyle\sin\,(\varbeta-\gamma)=\frac{R\sin\varbeta}{r}.\)\hfill\hspace*{5em}\par

In order to take into account the influence of the errors in \(i\) and \(\Node\), \textsc{Gauss} sets

\noindent\hspace*{2.5em}39)\hfill\(\displaystyle\gamma=(\gamma)+\left(\frac{d\gamma}{d\Node}\right)\Delta\Node+\left(\frac{d\gamma}{di}\right)\Delta i=(\gamma)+a\Delta\,\Node+b\Delta i,\)\hfill\hspace*{2em}\par

\noindent where \((\gamma)\) is the computed value of the heliocentric latitude. Concerning the derivatives \(\left(\frac{d\gamma}{d\Node}\right)\) and \(\left(\frac{d\gamma}{di}\right)\), \textsc{Gauss} says that he wishes to determine them not analytically but numerically. The reason for this is perhaps that the former mode of determination, if carried out rigorously, is somewhat involved; for \(\left(\frac{d\gamma}{d\,\Node}\right)\) and \(\left(\frac{d\gamma}{di}\right)\) are not equal to the partial derivatives of \(\gamma\) in the ordinary sense, because \(\gamma\) is derived not from the elements alone but from the observed \(\varbeta\), and the errors \(\Delta i\) and \(\Delta\,\Node\) enter here only in the reduction to the ecliptic and thereby implicitly into the elements \(\pi\) and \(\varphi\), as well as into \(r\). \textsc{Gauss} determines \(\left(\frac{d\gamma}{d\,\Node}\right)\) and \(\left(\frac{d\gamma}{di}\right)\) by repeating the entire preceding computation on the assumption of somewhat altered initial values of \(i\) and \(\Node\), so that he obtains three determinations in all; thus with him, e.g., for the opposition of Pallas\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\GaussNewcommand{\thefootnote}{2)}\footnotetext{Werke VI, S. 12--13.}\endgroup) of 1805
\begin{center}
\begin{tabular}{c|c|c|c}
Hypothesis & \(\Node\) & \(i\) & \((\gamma)\)\\
I & \(172^0\,28'\,46\overset{\prime\prime}{,}8\) & \(34^0\,37'\,31\overset{\prime\prime}{,}5\) & \(-33^0\,39'\,48\overset{\prime\prime}{,}15\)\\
II & \(172\quad 29\;\;46{,}8\) & \(34\quad 37\;\;31{,}5\) & \(-33\quad 39\;\;51{,}10\)\\
III & \(172\quad 28\;\;46{,}8\) & \(34\quad 38\;\;31{,}5\) & \(-33\quad 39\;\;35{,}63\)
\end{tabular}
\end{center}
\noindent and from this
\[
\gamma=-33^0\,39'\,48\overset{\prime\prime}{,}15-0{,}0492\,\Delta\Node+0{,}2087\,\Delta i
\]
\noindent He thus applies the procedure that we already came to know in his first orbit deter-
\clearpage\SourceLeaf{590}\HistoricalHead{191}{R}{THEORETICAL ASTRONOMY. ORBIT CORRECTION FROM FOUR OPPOSITIONS.}\providecommand{\Knoten}{\text{\GaussSignCode{260A}}}
\noindent minations and that we today call numerical differentiation, although here, to be sure, only the first differences are taken into account.

Three further similar equations result for the remaining oppositions.

Whereas the values of the heliocentric latitudes just found follow from the observed geocentric latitudes, \textsc{Gauss} on the other hand computes the heliocentric latitudes from the observed longitudes, with the values of \(i\) and \(\Knoten\) assumed (in Hypothesis I), by the formula\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Here denote:\\\hspace*{1.5em}\((\delta)\) the heliocentric latitude, computed by formula 40),\\\hspace*{1.5em}\(\delta\)\enspace the true value of the heliocentric latitude\\\hspace*{1.5em}\(\alpha\)\enspace the heliocentric longitude.}\endgroup

\noindent\hspace*{2em}40)\hfill\(\mathrm{tang}\,\delta=\mathrm{tang}\,i\,.\,\sin\,(\alpha-\Knoten),\)\hfill\null\par
\noindent and one has\par
\noindent\hspace*{2em}41)\hfill\(\displaystyle\delta=(\delta)+\tfrac{\partial\delta}{\partial\Knoten}\,\Delta\Knoten+\tfrac{\partial\delta}{\partial i}\,\Delta i=c\,\Delta\Knoten+f\Delta i,\)\hfill\null\par
\noindent where\par
\noindent\hfill\(c=-\tfrac{1}{2}\sin 2\,\delta\,.\,\mathrm{cotang}\,(\alpha-\Knoten)\)\hfill\null\par
\noindent\hspace*{2em}42)\hfill\(\displaystyle f=\tfrac{\sin 2\delta}{\sin 2i}.\)\hfill\null\par

For the opposition of 1805, for example, \textsc{Gauss} finds
\[
\delta=-33^0\,40'\,50\overset{\prime\prime}{,}63+0{,}1252\,\Delta\Knoten-0{,}9870\,\Delta i.
\]
\noindent Since \(\delta=\gamma\) must hold, the opposition of 1805 yields the equation\par
\noindent\hspace*{2em}43)\hfill\(62\overset{\prime\prime}{,}48-0{,}1744\,\Delta\Knoten+1{,}1957\,\Delta i=0.\)\hfill\null\par
\noindent In addition, the three remaining oppositions yield three further similar equations, and since \(\Delta i\) and \(\Delta\,\Knoten\) are thereby overdetermined, \textsc{Gauss} derives their values by the method of least squares.

Now, in order finally to improve further the four remaining elements found above as well, by eliminating the influence of \(\Delta i\) and \(\Delta\,\Knoten\), one can either determine their exact values by interpolation from the three hypotheses for \(i\) and \(\Knoten\), or, which is more reliable, repeat the determination with the precise values of \(i\) and \(\Knoten\)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. \textit{Disquisitio de elementis Palladis}, art. 8, Werke VI, S. 14---15.}\endgroup.
\clearpage\SourceLeaf{591}\HistoricalHead{192}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\begin{center}\textbf{3. \textls[120]{Orbit improvement from several oppositions and with consideration of the perturbations.}}\end{center}

If more than four oppositions are taken as the basis of the improvement of the elements, one obtains more than four equations of the form 37) and can solve these, like the equations 43), by the method of least squares. If one also takes the perturbations into account, the computation is essentially the same, only one must use the perturbed values of the elements. The procedure that \textsc{Gauss} usually applied here follows on from the one mentioned above. It too shall be set forth here\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup):

Let \(i_0\), \(\AscNode_0\), \(\pi_0\), \(\varphi_0\) etc. be the true and \((i_0)\), \((\AscNode_0)\), \((\pi_0)\), \((\varphi_0)\) etc. approximate values of the mean or normal elements, as \textsc{Gauss} calls them.

By adding the perturbations to \((i_0)\), \((\AscNode_0)\), \((\pi_0)\), \((\varphi_0)\), one obtains the approximate values for the perturbed (osculating) elements, which may be denoted by \((i)\), \((\AscNode)\), \((\pi)\), \((\varphi)\). With the latter one computes, as in the foregoing (equation 36), the mean anomaly \((M)\) and from this the mean longitude \((L)=(M)+(\pi)\), so that, in accordance with equation 36), the true value of the perturbed mean longitude is
\par\noindent\hspace*{\parindent}44)\hfill\(L=(L)+(m+1)\Delta\pi+n\Delta\varphi.\)\hfill\null\par
For the mean longitude the following expression holds here
\par\noindent\hspace*{\parindent}45)\hfill\(L=\varepsilon+\int\mu\,dt.\)\hfill\null\par
\noindent If the perturbations of this quantity are combined as perturbations of the mean longitude, by setting\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup)
\[
\delta L=\delta\varepsilon+\delta\int\mu\,dt,
\]
\noindent then one has
\par\noindent\hspace*{\parindent}46)\hfill\(L=\varepsilon_0+\mu_0t+\delta L=\varepsilon_0+(\mu_0)t+\delta L+t\,.\,\Delta\mu.\)\hfill\null\par
\noindent If, therefore, one subtracts from \((L)\) the perturbations \(\delta L\) and the mean motion since the epoch \(t=0\) that follows from the approximate value of \(\mu\), where one may put
\par\noindent\hspace*{\parindent}47)\hfill\((\varepsilon_0)=(L)-\delta L-(\mu_0)t,\)\hfill\null\par
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Compare on this Werke VII, 1906, S. 479—482, 486—488, 561—564.}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{According to Werke VII, 1906, page 480.}\endgroup
\clearpage\SourceLeaf{592}\HistoricalHead{193}{R}{THEORETICAL ASTRONOMY. DIRECT PROCEDURE FOR ORBIT IMPROVEMENT.}\HistoricalFoot{XI\,2 Abh.~3.}{25}
\noindent then one obtains for each opposition an equation of the form
\begin{alignat*}{2}
&\text{48)}\qquad\qquad & \varepsilon_0&=(\varepsilon_0)+(m+1)\,\Delta\pi+n\,\Delta\varphi-t\,\Delta\mu.
\end{alignat*}
\noindent From these equations, whose number may be $s$, \textsc{Gauss} first eliminates the epoch $\varepsilon_0$ by taking the mean:
\begin{alignat*}{2}
&\text{49)}\qquad\qquad & \varepsilon_0&=\frac{1}{s}\{\Sigma(\varepsilon_0)+\Delta\pi\,.\,\Sigma(m+1)+\Delta\varphi\,.\,\Sigma n-\Delta\mu\,.\,\Sigma t\}
\end{alignat*}
\noindent and subtracting this from each of the $s$ equations; he then solves the resulting $s$ equations for $\Delta\pi$, $\Delta\varphi$ and $\Delta\mu$ by the method of least squares.

The further course of the computation for improving the values of $i$ and $\Node$ is the same as in the foregoing (S. 190); the coefficients $a$ and $b$ can as a rule be omitted here on account of their smallness, whereby the computation is considerably simplified\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. Werke VII, 1906, S. 482.}\endgroup.

\bigskip
In contrast to the procedure just discussed, which \textsc{Gauss} applies in his perturbation computations, stands the second direct procedure for orbit improvement from a larger series of oppositions, which is found in the \textit{Disquisitio de elementis ellipticis Palladis}, art. 10—14. Here \textsc{Gauss} sets up the generally valid equations for the differential changes of the heliocentric longitude and of the geocentric latitude; namely\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{$l\ =$ heliocentric longitude,\newline $\beta\ =$ geocentric latitude,\newline $(l)$ and $(\beta)$ approximate values of the aforementioned quantities,\newline $b\ =$ heliocentric latitude.}\endgroup
\begin{alignat*}{2}
&\text{50)}\quad & l&=(l)+\frac{a^2\cos\varphi\cos i}{r^2\cos^2 b}\,\Delta L+\frac{t\,a^2\cos\varphi\cos i}{r^2\cos^2 b}\,\Delta n+\left(\frac{\cos i}{\cos^2 b}-\frac{a^2\cos\varphi\cos i}{r^2\cos^2 b}\right)\Delta\pi\\
&& &\quad+\frac{a^2\cos i}{r^2\cos^2 b}(2-e\cos E-e^2)\sin E\,\Delta\varphi\\
&& &\quad+\left(1-\frac{\cos i}{\cos^2 b}\right)\Delta\,\Node-\mathrm{tg}\,b\cos(l-\Node)\,\Delta i,\\[1ex]
&\text{51)}\quad & \beta&=(\beta)-\frac{a\sin\beta\sin(\beta-b)\,\mathrm{tg}\,\varphi\sin w}{r\sin b}\,\Delta L\\
&& &\quad+\left\{\frac{2\sin\beta\sin(\beta-b)}{3\,\mu\sin b}-\frac{at\sin\beta\sin(\beta-b)\,\mathrm{tg}\,\varphi\sin w}{r\sin b}\right\}\Delta\mu\\
&& &\quad+\frac{a\sin\beta\sin(\beta-b)\,\mathrm{tg}\,\varphi\sin w}{r\sin b}\,\Delta\pi+\frac{a\sin\beta\sin(\beta-b)\cos\varphi\cos w}{r\sin b}\,\Delta\varphi\\
&& &\quad+\frac{2\sin\beta\cos(\beta-b)\cos b}{\sin 2i}\,\Delta i-\sin\beta\cos(\beta-b)\cos b\,\mathrm{ctg}\,(l-\Node)\,\Delta\,\Node.
\end{alignat*}
\clearpage\SourceLeaf{593}\HistoricalHead{194}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
Since oppositions are concerned, one can take the geocentric longitude everywhere in place of \(l\) and therefore solve the equations with six unknowns directly by the method of least squares. In the \textit{Disquisitio} \textsc{Gauss} makes use of the method of elimination, which he describes there in detail.

A more convenient form for the foregoing equations is found in the \textit{Handbuch} Be, S. 49; this is printed in Werke VII, 1906, S. 311---312.

\bigskip\Needspace{4\baselineskip}
\begin{center}4. \textls[120]{General formulas for orbit improvement.}\end{center}
General formulas for orbit improvement, in which it is not presupposed that the observations relate to oppositions, \textsc{Gauss} probably applied only in his first orbit determinations; here the computation turns out less simple. \textsc{Gauss} describes two different methods that come into consideration for this in broad outline in the \textit{Theoria motus}, art. 187---189, and, with consideration of the perturbations, in the same place, art. 190---192. He gives the corresponding differential formulas in art. 76---77 of the \textit{Theoria motus} and in the \textit{Handbuch} Be, pages 56---57\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Werke VII, 1906, S. 296---297.}\endgroup; \textsc{Gauss}, however, seems to have made hardly any use of them.

On the detailed justification of the method of least squares, which \textsc{Gauss} gives in the \textit{Theoria motus} art. 175---186, a report has been given elsewhere\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{A. \textsc{Galle}, \textit{Über die geodätischen Arbeiten von Gauss,} Werke XI, 2, Abh. 1, S. 4---15.}\endgroup.

\bigskip\bigskip\Needspace{6\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-593b}{}\HistoricalHead{194}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\begin{center}\textbf{IV.\quad General Remarks on Gauss’s Works in Perturbation Theory.}\end{center}
\begin{center}1. \textls[120]{Introductory.}\end{center}
For the planets Ceres and Pallas \textsc{Gauss} computed perturbations, which have been published to a considerable extent in Werke VII, 1906. While he carried the Pallas perturbations almost to completion by a method that he perfected more and more, the computations of the Ceres perturbations must be described as preliminary attempts; for the methods applied there were still little developed, so that --- especially in the case of Pallas --- a more thorough determination of the perturbations would have required almost insurmountably long computa-
\clearpage\SourceLeaf{594}\HistoricalHead{195}{R}{THEORETICAL ASTRONOMY. PERTURBATION COMPUTATIONS. INTRODUCTORY.}\HistoricalFoot{}{25*}
\noindent tions. While \textsc{Gauss} uses perturbations of the coordinates for Ceres, for Pallas, after long hesitation as to which he should decide on, he finally went over entirely to perturbations of the elements.

In this work he found occasion to apply his mathematical investigations, namely on the one hand those on the arithmetic-geometric mean and the hypergeometric series, on the other hand his theory of interpolation. He is thereby led to two fundamentally different methods. The first rests on the analytic expansion of the perturbing function, as it had already been applied by \textsc{Laplace}: it gives the general analytic expressions for the perturbations as functions of the elements, so that the formulas are applicable to all planets when the corresponding numerical values are substituted; \textsc{Gauss} used this procedure in the first computation of the Ceres perturbations, in which he restricts himself to the first powers of the eccentricity and computes perturbations of the coordinates. When the computations were carried further, this method proved not to be practicable. The second method rests on the interpolatory expansion of the perturbing function according to the \textit{Theoria Interpolationis}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke III, S. 265.}\endgroup; it is the only one that is practicable in more difficult cases, such as Pallas, e.\,g., presents. One does not thereby obtain the general analytic expressions valid for every planet; rather, the expansion is carried out with numerical values corresponding to the elements of a particular planet, and holds only for that planet. \textsc{Gauss} used this method for Pallas. For the second computation of the Ceres perturbations\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke VII, 1906, S. 401 f.}\endgroup{} \textsc{Gauss} makes use of a mixed procedure, carrying out the expansions partly analytically, partly by interpolation. He had probably recognized the advantages of the interpolatory procedure by then, but perhaps hesitated to abandon the analytic procedure entirely, because he attached a certain value to the application of his investigations on the arithmetic-geometric mean, which drops out entirely in the purely interpolatory procedure.

\bigskip
\begin{center}2. \textls[120]{Historical Account of Gauss’s Perturbation Computations.}\end{center}

In a letter of 25 June 1802 \textsc{Gauss} expresses himself to \textsc{Olbers} to the effect that he did indeed intend to determine the perturbations of the two discovered planets by calcu-
\clearpage\SourceLeaf{595}\HistoricalHead{196}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent lation, but that he considered it premature to take up already now the perturbations of Pallas, discovered in March 1802, before it had been observed over a longer period of time; he writes in this letter: »Moreover, to take the perturbations into account before Pallas has described a far greater arc seems to me rather superfluous. An ellipse fitted exactly to the observations without regard to them already includes them and must include them for a considerable time. It therefore seems to me not merely an unnecessary but even an awkward task first to subtract, from quantities whose small differences, and still smaller differences of the differences, must be the source of our knowledge, very large quantities (as the perturbation equations must certainly be in the case of Pallas), which moreover cannot by any means be determined very exactly in the present state of perturbation theory, only to have to add them back afterwards. If I should acquire the inclination and the leisure to investigate the influence of Jupiter this year, I would take another route and regard the elements themselves as variable; I even suspect that this will in general be preferable for Pallas in the future as well; for if, as is otherwise customary, one wants to correct the place computed from mean elements by equations, I think these will be so large and numerous that at least my patience would hardly suffice to compute a large number of places in this way. I almost think it will always be easier to compute a place from elements without tables than to compute with tables perhaps 30 or 40 equations for longitude, latitude and radius vector, and it therefore seems to me that it will perhaps be best if in the tables, at least for the time being, one gives the variable osculating purely elliptic elements from about 3 months to 3 months. Perhaps this would not be without use even for Ceres. --- Moreover, I also believe that Pallas, after a few revolutions, will be the best means of determining the mass of Jupiter.«

Already in this letter \textsc{Gauss} indicates that the computation of the perturbations of the elements presumably deserves preference over that of the perturbations of the coordinates; but later he seems to have been undecided on this question\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. the following letter and S. 203.}\endgroup, which finds its explanation in the fact that which mode of computation is preferable depends essentially on the me-
\clearpage\SourceLeaf{596}\HistoricalHead{197}{R}{THEORETICAL ASTRONOMY. PERTURBATION COMPUTATIONS. HISTORICAL ACCOUNT.}
\noindent thod applied. In his purely interpolatory method, applied last for Pallas, the form of perturbations of the elements did in fact prove to be the more advantageous.

On 12 October 1802 he writes to \textsc{Olbers}: »But should you still find \Pallas{} in the \textit{Hist. Cél.}, I shall hardly be able to resist the desire to make use of it as well. Yet even in that case I am still undecided whether I would regard the elements as variable, or compute by quadratures the perturbations to be applied to the places computed as purely elliptic. Mr. \textsc{Burckhardt}, as I see from the Monatl. Corr., has computed the perturbations only according to the first powers of the eccentricity and inclination; this procedure, which for \Ceres{} will be entirely sufficient for several years for the time being, seems to me to help for \Pallas{} little more than if one abstracts from the perturbations altogether. In general, the computation of the perturbations of \Pallas{} will in future still be a real torment for the analysts. To help oneself along from one year to the next by quadratures has, to be sure, all the precision one could demand; but one will also wish, and the dignity of science demands, that in future, once one has sufficient observations, one should determine the place for any more remote time. But if one wants to express the perturbations in the usual way by series, these will converge extremely slowly, and I believe that, if one wants to compute the place each time accurately to \(1''\), one will perhaps need several hundred equations for longitude, latitude and radius vector.« He further says in this letter that he has computed the perturbations for Ceres according to the elements VII, »but as yet taken into consideration only the first power of the eccentricity«.

The last words refer to the first computation of the Ceres perturbations printed in Werke VII, 1906, S. 377f., which he carried out very quickly and whose results were already published in December 1802\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Monatl. Corr., Bd. VI; Werke VI, S. 227.}\endgroup. It rests essentially on the same expansions as \textsc{Laplace}'s investigations. He brought the results obtained, in a form very convenient for application, into tables, which have likewise (Bd. VI, S. 235) been pub-
\clearpage\SourceLeaf{597}\HistoricalHead{198}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent lished. The computation as well as the tables are discussed in more detail in what follows (page 214\,ff.).

\textsc{Gauss} contented himself with these results for the time being. He only derived for himself, as he writes to \textsc{Olbers} in April 1803, the differential equations for the perturbations of the elements, which he intended to apply later; corresponding formulas are found in the \textit{Scheda} Al, page 5.

In June 1804 the Paris Academy set a prize question on the computation of the perturbations of the small planets, which it announced in the »Gazette nationale ou le Moniteur universel« No. 281, Samedi 11 messidor an 12 de la Republique (30 June 1804), S. 1276 in the following words:

\begin{center}Subject of the prize in Mathematics.\\
»To give the theory of the perturbations of the planet Pallas, discovered by\\
Mr. \textsc{Olbers}.\end{center}
Geometers have given the theory of perturbations with a scope and an exactness sufficient for all the old known planets, and for all those that may still be discovered, so long as they are confined within the same zodiac and have only a slight eccentricity. Mercury was until our day the most eccentric of all the planets, and at the same time the one that had the greatest inclination; but its small mass and its position at one of the limits of the planetary system make it ill suited to cause very sensible alterations in the motions of the other planets. Uranus, discovered twenty-three years ago by Mr. \textsc{Herschell}, is placed at the other limit of the system. With little mass and a moderate eccentricity, it also has the smallest of all known inclinations; so that the formulas that had served for Jupiter and Saturn have been more than sufficient for this modern planet. Ceres, discovered four years ago by Mr. \textsc{Piazzi}, having, with a rather considerable eccentricity, an inclination of \(10^0\,38'\), must be subject to strong and numerous inequalities. It appears, however, that all the astronomers who have worked at determining them have contented themselves with the known formulas, whose development does not go beyond the product of three dimensions of the inclinations and the eccentricities. Those of five dimensions were employed in the \textit{Mécanique céleste} for a particular case, after a formula of Mr. \textsc{Burck}-
\clearpage\SourceLeaf{598}\HistoricalHead{199}{R}{THEORETICAL ASTRONOMY. PERTURBATION CALCULATIONS. HISTORICAL.}
\noindent\textsc{hardt}. The same astronomer has since presented to the National Institute the general and complete development of the third, fourth and fifth orders; but this degree of precision would certainly not suffice for the planet Pallas, whose eccentricity is greater even than that of \SourceUncertain{Mercury,}{Mercury,.} and the inclination of \(34^0\,37'\), that is to say five times greater than that of any other known planet. It is even difficult to conjecture which will be the powers and which the dimensions of the products that it will be permissible to neglect, and the calculations could be of such a length, and the formulas of such a complication, that they could frighten the astronomers most capable of carrying out such a work. This consideration has led the class of mathematical and physical sciences of the National Institute of France to propose this subject for the prize that it is to award at its public session of the first Monday of Messidor, year 14. Accordingly, it invites geometers and astronomers to discuss completely all the inequalities of this theory, and to omit none of them that is not recognized as entirely negligible; and since these inequalities could vary rather sensibly if the elliptic elements were not yet known exactly enough, it is indispensable that the competitors not confine themselves to giving the numerical coefficients of the equations; they must also give the analytical coefficients, so that one may put into them the most exact values of the mean distance, of the eccentricity, of the aphelion and of the inclination, when these elements are better known. Another advantage will result from these analytical coefficients; that the planets Ceres and Pallas, being at distances from the Sun so little different that it is even today very difficult to say which of the two is the nearer or the farther, the formula given for Pallas will be able, without many changes, to serve also for Ceres, as well as for any other planet that might be discovered later, and of which one would in this way have a more complete and more certain theory. The class hopes that the question will appear interesting enough to astronomers for them to devote to it a care proportionate to the difficulty of the subject. The prize will be a gold medal of one kilogram.

The works sent to the competition must be written in French or in Latin, and will be received only until the 1\textsuperscript{st} Germinal, year 14. This deadline is strict.«
\clearpage\SourceLeaf{599}\HistoricalHead{200}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\textsc{Gauss} writes about this to \textsc{Olbers} on 24 July 1804: »That the National Institute in Paris has set a prize on the theory of the \Pallas-perturbations I know only from hearsay, since I am in the habit of reading newspapers only irregularly. If perhaps the program is printed in extenso in the Moniteur or elsewhere, I ask you to indicate the number. Such an extensive work seems to me almost still too premature. If, however, really good meridian observations are made this year and some from last year still become known (without which one can determine the inclination of the orbit and several other things only approximately as yet) — perhaps some by \textsc{Bouvard}, or from the Observat. de l’école militaire, by \textsc{Burckhardt} or \textsc{Le François}, will be found in the Conn. des tems XIV., which I have not yet seen —, then I am, under certain circumstances, quite inclined to take on the work« and on 7 September of the same year: »I recently read the program in the Moniteur concerning the prize. For such a way of treating the perturbations of Pallas as is demanded there, namely with the help of analytical formulas into which one need simply substitute the other elements of another planet, e.g. of \Ceres, in order to find its perturbations, I do not feel my patience equal; but I shall certainly take up the Pallas perturbations after my own manner, although probably the \Ceres-perturbations first. For also in the case of \Ceres{} little seems yet to have been gained by what I have so far taken along of the perturbations. It seems somewhat odd to me that the National Institute itself admits that the analytical formulas, by which it insists on having the problem solved, might well be so intricate that they must deter even the very weightiest astronomer.«

In January 1805 \textsc{Gauss} noticed that his Ceres perturbations, in particular the secular variation of the inclination and of the node, agreed badly with the observations. This was probably the consequence of a computational error; \textsc{Gauss} seems not to have taken the trouble to look for it. Rather, he now began to carry out the expansions for the second powers of the eccentricity as well, by the same method; these investigations of his are found in the \textit{Handbuch} Bc, S. 50—54, and break off entirely on the latter page, since the expansions became too cumbersome; he writes to \textsc{Olbers} on 10 May 1805: »The method by which I had begun to compute the \Ceres-perturbations
\clearpage\SourceLeaf{600}\HistoricalHead{201}{R}{THEORETICAL ASTRONOMY. PERTURBATION CALCULATIONS. HISTORICAL.}\HistoricalFoot{XI2 Abh.\ 3.}{26}
\noindent I have after all given up again. The far too much mechanical, dead calculating that I saw before me in it deterred me; even if all the calculations that I could have entrusted to others had been taken over by Mr. \textsc{Bessel} and Mr. v.~\textsc{Lindenau} (who has likewise most kindly offered to support me in such work), there would still have remained more for me than my patience could have managed.

»Meanwhile I have already devised another method, which can lead just as far as that one, but requires by far less --- though more artful --- work. I have already made a strong start at applying it to Ceres, though for the present only according to a more restricted plan, in that I go only up to the 5th~powers of the eccentricities of \Jupiter{} and \Ceres{}. This method has all the more charm for me since in it I can make a fortunate use of many rather deep investigations, undertaken a long time ago, on peculiar kinds of transcendental functions. I shall later try to give you an idea of it. I also hope that I shall be able to arrange everything so that through outside assistance I obtain a considerable relief, not, to be sure, in my present calculation for \Ceres{} (for precisely in the part where help could be used I have myself already advanced too far), but certainly when I repeat it, which will be necessary, since without doubt the extended perturbation equations will still be connected with considerable changes in the elements themselves --- or also when I one day undertake this work for \Pallas{} and \Juno{}, where it will be considerably more extensive.«

The “other method” mentioned here by \textsc{Gauss}, which he had “devised”, rests on the one hand on his investigations on the theory of interpolation, about which he writes to \textsc{Olbers} on 3~January 1806, and on the other hand on the developments that he sets out in the letter to \textsc{Bessel} of 3~September 1805\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke X, 1, S.~237.}\endgroup{}. It is the mixed method mentioned above (S.~195), by which the second computation of the orbit of Ceres was carried out and which is discussed below S.~227f. By it \textsc{Gauss} computed only the perturbations in latitude, which were the easiest to carry out and which, precisely after the first computation,
\clearpage\SourceLeaf{601}\HistoricalHead{202}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent had not agreed. Later this method too proved impracticable because of its prolixity. He writes to \textsc{Olbers} on 2 July 1805: “Unfortunately I have not yet finished with my computation of the perturbations of \Ceres{}. Partly I have not always worked at it continuously, partly it has also cost me far more trouble than I believed beforehand, here and there probably also more than would have been necessary. But one learns the most expedient way of carrying out a method only in its application. I had begun with the perturbations of latitude. In my first computation I had passed over everything that depended on the eccentricities; \textsc{Oriani} had taken along only one term. Now I have taken along all equations that I found to exceed \(1''\), among which there are also a couple that depend on the product of the eccentricities, and are thus (since the inclination enters into all latitude equations anyway) of order 3. From this work I have now, in a certain sense, already reaped fruits. You remember that I have complained ever since 1803 that the latitudes in the \Opposition{} of 1803 could no longer be reconciled with those of 1801 according to the motion of the \AscNode{} found from theory, and that I was forced to move the \DescNode{} of 1803 forward by \(3'\). Likewise in the \Opposition{} of 1804 the latitude did not agree with that of 1802; the inclination had to be diminished far more than the theory indicated.

“In my newest elements I had to give the \AscNode{} a daily tropical motion of \(0\overset{\prime\prime}{,}241\), and the inclination a daily decrease of \(0\overset{\prime\prime}{,}0243\), in order to reconcile the observations, so that
\begin{center}\begin{tabular}{llllll}
\AscNode & 1801 Jan. 1. & \(80^0\,54'\,46''\) & Inclination & 1802 \Opposition & \(10^0\,38'\;\;1''\)\\
 & 1803 \Opposition & \(80^0\,58'\,28''\) & & 1804 \Opposition & \(10^0\,37'\,38''\).
\end{tabular}\end{center}

“To my great joy this is now no longer necessary, and the observations now agree quite well with the new latitude equations and secular motions.”

The errors in the latitude perturbations were thereby indeed removed. \textsc{Gauss}, however, now seems to have made attempts in all directions to improve the methods of perturbation computations, and above all to shorten the tiring, lengthy developments and computations, after he had convinced himself that \textsc{Laplace}'s method of
\clearpage\SourceLeaf{602}\HistoricalHead{203}{R}{THEORETICAL ASTRONOMY. PERTURBATION COMPUTATIONS. HISTORY.}\HistoricalFoot{}{26*}
\noindent coordinate perturbations, like the one he himself had first applied to Ceres, is not practicable for the minor planets. First he tried to shorten the computation by drawing up tables that were at the same time applicable to the other planets as well.

These tables rest on the expansion of the expression
\[
(a^2+a'^2-2\,aa'\cos\varphi)^{-\frac{1}{2}},
\]
\noindent in which \textsc{Bessel} gave him substantial support (cf. below S. 231); after that, however, his work on perturbation theory rested almost entirely until August 1810. He complains to \textsc{Olbers} about the great deal of mechanical, dead computing, and indeed the lengthy computations that the method he used still required may have deterred him from continuing this work. Other reasons were added to this: his move to Göttingen, which took place in November 1807\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. above S. 41.}\endgroup, the death of his wife and of his son, the printing of the \textit{Theoria motus} and perhaps also the sad political conditions; during this time he also often did not feel well, and he complains to \textsc{Olbers} (in the letter of April 1810) especially about the unhappy winter 1809/10\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. above S. 54.}\endgroup. The continuation of the Ceres perturbations was entirely abandoned. In the year 1810, however, he begins to devote a large part of his time to the perturbations of Pallas.

In accordance with his remarks to \textsc{Olbers} (above S. 196) that the computation of the perturbations would only be worthwhile once Pallas had been observed through a longer series of oppositions, he first investigates, in the first half of the year 1810, probably in early summer, whether an effect of the perturbations can already be demonstrated; the corresponding investigations are contained in the \textit{Disquisitio de elementis ellipticis Palladis} .\ .\ .\ \textit{oppositionibus annorum} 1803, 1804, 1805, 1807, 1808, 1809\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Werke VI, S. 1.}\endgroup\ published by him. The results show the strong effect of the perturbations; the differences in longitude amount to as much as \(3\tfrac{1}{2}'\) and those in latitude to almost \(1\tfrac{1}{2}'\).

Meanwhile the prize on the computation of the perturbations of the planets, already offered by the Paris Académie des Sciences in the year 1804, had been postponed again
\clearpage\SourceLeaf{603}\HistoricalHead{204}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent and again; \textsc{Gauss} writes to \textsc{Olbers} on 24 October 1810: “If I knew that the Institut would prorogue the prize question once more, I would not be disinclined to choose Pallas for it; otherwise Ceres must fairly have precedence, where also, since the eighth \Opposition{} will soon be observed, a greater satisfaction is to be expected. With \PallasSign{} I would surely begin first by regarding the elements as variable and determining their perturbations during 7 years by quadratures, for which I have drawn up formulas that seem to me somewhat more convenient than \textsc{Laplace}'s. If it then succeeds (as is not to be expected otherwise) in reconciling well the 6 oppositions observed so far, which will no longer fit into an ellipse at all, then I would compute, according to my method already drafted 4 or 5 years ago, the perturbations in the otherwise customary form, as periodic perturbations of the longitude, of the latitude and of the radius vector, or better still of its logarithm.”

Accordingly, by way of preparation, he intended first to compute special perturbations, namely for the elements, and then general perturbations for the coordinates. Here too it is evident that he in part still held on to the latter, although he finally went over entirely to perturbations of the elements; for later he also used perturbations of the elements for the general perturbations of Pallas.

On 26 November 1810 he reports to \textsc{Olbers} on his computation of the special perturbations and repeats that he might perhaps also undertake the general theory of the perturbations. He asks whether \textsc{Olbers} could “by a hint of his in Paris bring about a further extension of the prize question”. The computation of the special perturbations mentioned here refers to the first computation printed in Werke VII, 1906, S. 473---482\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. below S. 233, 234.}\endgroup.

On 13 December 1810 \textsc{Gauss} writes to \textsc{Olbers} that he has completed the computation and has “obtained an agreement surpassing his boldest expectation”. Apart from the badly observed latitude of the 5th opposition (1808), which deviates by \(16''\), the largest deviation is \(6''\). On the other hand it turned out that the last ephemeris derived by \textsc{Gauss} on the basis of purely elliptic elements and published in the Monatl. Corr.
\clearpage\SourceLeaf{604}\HistoricalHead{205}{R}{THEORETICAL ASTRONOMY. PERTURBATION COMPUTATIONS. HISTORY.}
\noindent was already more than \(1^0\) wrong. In this letter he also mentions that he had begun to carry out the computation of the special perturbations once more with greater precision (the first computation took into account only the perturbations of the first order); in December he finished this.

This second computation is printed in Werke VII, 1906, S. 483f.; in essence it yielded just as good a representation of the oppositions as the first. Since the results of the first computation were already so satisfactory, an even better agreement could hardly be expected, and the remaining very small errors are to be attributed to the action of the other planets. \textsc{Gauss} reports on these computations of his in the Monatl. Corr., December 1810 and January 1811\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VI, S. 320—324.}\endgroup{} and says there that he repeated the computation also because “in this extensive work errors could have crept in here and there.” Smaller errors can indeed be demonstrated, and from this too it follows that \textsc{Gauss} as a rule dispensed with a careful checking of his individual computations and preferred to repeat even a longer computation entirely anew.

In July or August 1811 \textsc{Gauss} began the computation of the general perturbations of Pallas. He now expresses himself on the advantages offered by the perturbations of the elements in a letter to \textsc{Olbers} of 12 August 1811\SourceUncertain{;}{,} after he had completed the computation for the inclination and the longitude of the node: »The 80 equations for inclination and \AscNode{} could be contracted into 40 for the latitude, but I do not believe that anything is gained, for if one lets the elements themselves be perturbed, one can without hesitation regard the same perturbed elements as valid for several months, and therefore needs to compute the perturbations for 6 elements only once every year (perhaps together about 300—400 equations); whereas, if one applies merely secular changes to the elements and the periodic ones to latitude, longitude and radius vector (together perhaps nearly 200), these would surely have to be computed in one year for at least 6 different places in order to be able to interpolate. But one can do this afterwards as one likes, as long as all the perturbations are first available in some form.«
\clearpage\SourceLeaf{605}\HistoricalHead{206}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
For the general perturbations, too, there are two complete computations, both of which rest entirely on the interpolation method.

The first computation\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. below S. 235 ff.}\endgroup, in which the 5th powers of the eccentricities and the 23rd powers of the ratio of the semi-major axes \(\SourceUncertain{\alpha}{a}=\frac{a}{a'}\) are taken into account, was probably completed in March 1812. \textsc{Gauss} compared the results with the observations (the oppositions) and determined the mean elements. In this determination he seems to have made the remarkable discovery that the mean motions of Jupiter and Pallas are in the ratio 7\,:\,18. He writes about this to \textsc{Bessel} on 5 May 1812: ». . . I have occupied myself chiefly with the perturbations of Pallas by Jupiter. You will have read something about this in \textsc{Nr}. 67 of our Gelehrte Anzeigen. I gladly communicate to you the remarkable result deposited there in a cipher, but with the request that it remain for the time being entirely between the two of us. It consists in this, that the mean motions of \Jupiter{} and \Pallas{} stand in the rational ratio 7\,:\,18, which is always exactly restored by the action of Jupiter, like the rotation period of our Moon. I have already made a start on a second computation of the periodic perturbations . . .«

He made the same communication in a recently discovered letter to \textsc{Olbers}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke XII, S. 243. See also the reply of \textsc{Olbers}, Werke VII, 1906, S. 421.}\endgroup{}; he asks both to keep silent about this discovery for the time being; he deposits it, however, in the Göttingische Gelehrte Anzeigen of 25 April 1812\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Werke VI. S. 350.}\endgroup{} in the cipher
\begin{center}1111000100101001\end{center}
\noindent to which he wanted »to give the key in due time«. The latter has not happened, and given the way in which such ciphers used to be chosen, one may also not hope to find the solution. Since, however, one knows from the correspondence what it means, this is also of no consequence\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{In the dyadic system 111 gives the number 7 and 10010 the number 18.}\endgroup.
\clearpage\SourceLeaf{606}\HistoricalHead{207}{R}{THEORETICAL ASTRONOMY. PERTURBATION COMPUTATIONS. HISTORICAL ACCOUNT.}
In the posthumous papers only isolated, very scanty notes on this discovery could be found; they are printed in Werke VII, 1906, S. 557---559 with the necessary supplements\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. below S. 245.}\endgroup.

From the outset there is no doubt that \textsc{Gauss} means here the phenomenon that \textsc{Laplace} had already discovered in the satellites of Jupiter\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textit{Mécanique céleste}, t. IV, 1805, S. 16 and 64\,f.}\endgroup{} and which also plays a role in the theory of the minor planets. The analogy with the rotation of the Moon, to which \textsc{Gauss} points, is to be sure only a superficial one; but it probably already induced \textsc{Laplace} to use the expression libration for it.

\textsc{Gauss} did not shrink from repeating the whole, enormously extensive computation of the general perturbations\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Cf. below S. 237.}\endgroup{} and computing more precisely in doing so, by taking into account the 11th powers of the eccentricity. He began this work immediately in April (or already at the end of March) 1812.

About the first part of this computation \textsc{Gauss} kept a detailed \textit{diary}, which extends from 5 April to 25 November 1812 and states which computations he had completed on individual days, how many digits he had computed, how many still remained to be computed, and when these would presumably be finished. This \textit{diary} is printed in Werke VII, 1906, S. 605---607; by \textit{preparation of the Jupiter and the Pallas places} \textsc{Gauss} designates the computation of the coordinates of these planets, from which the components \(T\), \(V\), \(W\) of the disturbing function follow further.

In the computation of the coordinates, which stands in the \textit{Handbuch} Bc, S. 97---99, there are also notes according to which \textsc{Gauss} in fact counted the digits that he had to write in computing. A recount of the digits would in itself be an enormous labor.

Almost the entire \textit{diary}, up to 9 July, deals only with the computation and interpolation of the quantities \(T\), \(V\), \(W\).

According to the \textit{diary} this required the writing of 338\,400 digits, whereas the computation of the perturbations of the semi-major axis required 51\,040, and that for node, inclination and eccentricity together about 140\,000. The whole work may therefore well be estimated at 7---800\,000 digits.
\clearpage\SourceLeaf{607}\HistoricalHead{208}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent\textsc{Gauss}'s daily output ranges between 2600 and 4400 digits and amounts on average to 3500. One may well assume that \textsc{Gauss}'s time between 5 April and 25 November 1812 was almost exclusively filled with these computations. At the same time the final perturbation expressions, including the secular perturbations, comprise:
\begin{center}
\begin{tabular}{@{}l@{\quad}r@{\quad}c@{}}
in the node & 105 & perturbation terms\\
in the inclination & 105 & »\\
in the longitude of perihelion & 184 & »\\
in the angle of eccentricity & 124 & »\\
in the logarithm of the semi-major axis & 145 & »\\
in the mean longitude at the epoch & 161 & »
\end{tabular}
\end{center}

\textsc{Gauss} had completed the second computation of the general Jupiter perturbations of Pallas in July 1813; but only in the autumn of 1816 did he begin to bring its results into tables, by which the computation of the amounts of perturbation, which otherwise must be computed individually from the perturbation equations, is extraordinarily facilitated; these tables are completely preserved and printed in Werke VII, 1906, S. 572—577. Their computation was carried out for the greater part by \textsc{Encke}, and they were finished in the late autumn of 1817.

The perturbations of Pallas by Saturn and Mars are not significant; already in the spring of 1813 \textsc{Gauss} thought of taking them into account as well. The computation of the former was undertaken at that time by \textsc{Nicolai}, namely by a method that differs only in inessential points from the one used by \textsc{Gauss} for the Jupiter perturbations. They were completed in July 1815. In \textsc{Gauss}'s posthumous papers are found the letters of \textsc{Nicolai} to \textsc{Gauss} together with \textsc{Nicolai}'s results of computation; the computations themselves are kept at the Heidelberg observatory. Nothing about them in \textsc{Gauss}'s hand is found anywhere.

As \textsc{Gauss} reports to \textsc{Olbers} on various occasions\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\footnote[1]{Letters to \textsc{Olbers} of 15 June 1814, 2 December 1817.}\endgroup, taking the Saturn perturbations into account considerably worsened the otherwise good agreement with the observations, and it has not been possible to clarify whether an error had crept into \textsc{Nicolai}'s computations or whether the
\clearpage\SourceLeaf{608}\HistoricalHead{209}{R}{THEORETICAL ASTRONOMY. PERTURBATION COMPUTATIONS. HISTORICAL ACCOUNT.}\HistoricalFoot{XI 2 Abh. 3.}{27}
\noindent reason is to be sought elsewhere. It would still be of interest today to look through these computations once more and, if possible, to publish them. In the letter to \textsc{Olbers} of 15 June 1814 \textsc{Gauss} says that the agreement becomes better if he gives all perturbations of the epoch the opposite sign. Since according to Werke VII, 1906, S. 587 the same formulas with opposite sign are used for the perturbations by Mars, the suspicion of an error in the sign is indeed close at hand.

According to a letter of \textsc{Gauss} to \textsc{Olbers} of 8 April 1813\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VII, 1906, S. 422.}\endgroup{} the computation of the perturbations of Pallas by Mars was apparently to be undertaken by \textsc{Encke}; however, we see that \textsc{Gauss} himself begins this computation in 1814 and in doing so partly applies a new special method, which again, like the second computation of the Ceres perturbations, can be designated as a mixed analytic and interpolatory one, and in which he investigates the behavior of the function \(r^2+r'^2-2rr'\cos w\) in the complex domain\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. below, S. 249\,ff.}\endgroup.

Already in the summer of 1802 \textsc{Gauss} expresses the view in letters to \textsc{Olbers} that the new planets, and in particular Pallas, will offer an excellent means of determining the mass of Jupiter, and in April 1814 he made the first attempt at this, by introducing this mass too into the equations for the correction of the elements; the corresponding computation is printed in Werke VII, 1906, S. 562\,f. He found here the value \(\frac{1}{1042{,}86}\). According to a later computation, on which he reports in the letter to \textsc{Olbers} of 24 July 1816 and in which the Saturn and Mars perturbations are taken into account, he found the mass of Jupiter equal to \(\frac{1}{1050}\), thus a very accurate value, since according to the best determinations of \textsc{Newcomb} it amounts to \(\frac{1}{1047{,}4}\).

The computation of the perturbations by Mars is the only part of \textsc{Gauss}'s mighty undertaking on Pallas that is not completed, and here the work still to be done was very slight.

The Paris prize question had meanwhile been postponed to the utmost, until the year 1816. \textsc{Olbers} writes to \textsc{Gauss} on 25 January 1815: »I do hope .\ .\ .\ you will communicate your method to the Paris Institute. It is only on your account that the prize has been left open so long.« \textsc{Gauss}, however, did not get to the point of completing the work and sending it in; he writes to \textsc{Olbers}
\clearpage\SourceLeaf{609}\HistoricalHead{210}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent on 8 January 1816: »Should the prize by now have been awarded or withdrawn, I would think of publishing my theory either piecemeal in the Commentationes or else in a separate work«. It seems that it was intended to give \textsc{Gauss} once more the opportunity to compete for the prize; for \textsc{Olbers} writes to him on 7 March 1816: ».\ .\ .\ Now I only hasten to report to you the details concerning the prize problem in Paris, in case you should perhaps not yet have learned of them. The decision on the prize concerning the perturbations of the planets, in particular of Pallas, has again been postponed until the year 1817. But the papers must be sent in before 1 October 1816. The prize question was: »»The theory of the planets whose eccentricity and inclination are too great for us to be able to compute their perturbations accurately by the methods already known««. The class demands no numerical application, but only analytic formulas, yet so arranged that a skilled computer would be able to apply them with certainty either to the planet Pallas or to another of the newly discovered planets or of those still to be discovered. --- Only two treatises had come in, whose authors, however, did not sufficiently take into account the intention of the class expressed in the announcement of the prize. Both (especially the one) have still passed over too many analytic developments, which the mathematicians would first have to carry out in order to put themselves in a position to be able to understand and judge the solution of the problem that they have given. They have too much neglected to descend to the standpoint of the calculator who should now wish to construct tables for Pallas or for any other planet. The supplements that they sent in at various times are far from removing all these difficulties. Since the class has seen from these supplements and from the notes sent in by the anonymous authors that they did not have time to enter into all the necessary developments, and at the same time takes into consideration that perhaps other mathematicians as well, who possess the ability and skill to treat this difficult subject, have been kept by the same cause from appearing as competitors for the prize, it has postponed the award of the prize until January 1817· --- The prize is double, a gold medal worth 6000 francs .\ .\ .\,«
\clearpage\SourceLeaf{610}\HistoricalHead{211}{R}{THEORETICAL ASTRONOMY. PERTURBATION COMPUTATIONS. HISTORICAL.}\HistoricalFoot{}{27*}
In the letter to \textsc{Olbers} of 8 January 1816 mentioned above, \textsc{Gauss} says that he now intends to work out his theory; probably at this time the manuscript printed in Werke VII, 1906, S. 439---472, of which two drafts exist in the posthumous papers, had already in part come into being; in any case one will have to place the second draft in the year 1816, while the first could also have been composed already before this letter, that is, in 1815.

Since the manuscript is written in the French language, it was presumably intended for submission to Paris; but even by the last deadline set by the Paris Academy, 1 October 1816, \textsc{Gauss} was not finished. In the correspondence with \textsc{Olbers} there are no further allusions to this matter; \textsc{Gauss} was at this time very heavily occupied with the furnishing of the new observatory and in April traveled to Munich for consultation with \textsc{Reichenbach} and \textsc{Fraunhofer} about instrumental equipment\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf above S. 85.}\endgroup; from July 1816 to February 1817 the correspondence with \textsc{Olbers} rested entirely. Nevertheless \textsc{Gauss} at first still continued his work on Pallas alongside. To the year 1817 belongs, as mentioned above, the drafting of the tables for the perturbations by Jupiter. In March 1818 he had compared the twelve oppositions from the years 1803---1817 and determined new mean elements from them; he communicates this to \textsc{Encke} in a letter of 25 March 1818 and asks him now also »to undertake the exact comparison of all the meridian observations of Pallas from April and May 1802 with the osculating elements«.

This computation \textsc{Encke} also carried out.

In the period that followed, \textsc{Gauss} did not again get to occupy himself thoroughly with Pallas or with questions of theoretical astronomy at all. Besides the investigations and the observations with the new instruments acquired for the observatory, it was above all, from the year 1820 on, the Hanoverian land survey that claimed him. He writes on 17 March 1822 to \textsc{Schumacher}: ». . . As regards the Pallas tables and the latest elements, all the papers relating to them are so scattered that it is now absolutely impossible for me to work my way back into them at once in such a way that I could give instructions for a reliable computation. Unless something else intervenes that this year suspends or prevents the continuation of my
\clearpage\SourceLeaf{611}\HistoricalHead{212}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\noindent measurements, the astronomers must help themselves this time as well as they can . . .« and on 8 February 1834 to \textsc{Gerling} »In these days (after an interruption of several years) I have begun to observe Pallas, which is near opposition, where \textsc{Encke}'s ephemeris is off by about \(5'\). In this connection it is a painful thought to me that my work on the perturbations of Pallas, done more than 20 years ago, has so far had to remain without continuation, development and publication, and probably, like much else, will one day perish with me. You would not believe how hard it is for me, through such manifold fragmentation of time as well as under the pressure of so many circumstances\footnote{Cf. above S. 141—143. — \textsc{Brdl}.}, to carry through a scientific work . . .« and finally in a letter to \textsc{Bessel} of 21 March 1843: »The first treatise\footnote{What is meant is \textsc{Bessel}'s \textit{Bestimmung der Masse des Jupiter}, Astronomische Untersuchungen II, S. 1. — \textsc{Bessel}'s Werke III, S. 348. — \textsc{Brdl}.} on the mass of Jupiter has awakened in me a memory that is always painful to me, namely of my old work on the perturbations of Pallas. For almost a quarter of a century it has become so foreign to me that it is hard for me to find my way even in the papers that exist . . .«; he adds that »the last thing that is found« among his papers »is the computation and comparison of the 14th opposition of 6 January 1820«.

As is well known, \textsc{Hansen}, in working on the perturbations of \textsc{Encke}'s comet, found a method for computing the perturbations similar to the one applied by \textsc{Gauss}, which he published in 1843; he wrote to \textsc{Gauss} about it and sent him his treatise \textit{Darlegung eines Verfahrens, um die absoluten Störungen der Himmelskörper, welche sich in Bahnen von beliebiger Neigung und elliptischer Excentricität bewegen, zu berechnen}\footnote{Monatsberichte der Kgl. Preussischen Akademie der Wissenschaften, Berlin 1843.}. \textsc{Gauss} answers him on 11 March 1843\footnote{Werke VII, 1906, S. 436.}: »From one week to the next my thanks for the kind sending of the Berlin Monatsbericht (which at about the same time also came before my eyes by the ordinary route) has been postponed, because I hoped to gain some time to be able to go somewhat further into the subject in my reply. Unfortunately this hope has been disappointed, and even in the coming vacation, for which so many arrears
\clearpage\SourceLeaf{612}\HistoricalHead{213}{R}{THEORETICAL ASTRONOMY. PERTURBATION COMPUTATIONS. HISTORICAL.}
\noindent and new hindrances have already accumulated in advance, I may scarcely allow myself any hope of some free leisure.

I therefore confine myself to expressing my pleasure that in the perturbation calculations you proceed in a manner similar to the one I followed more than 30 years ago in my extensive calculations on the perturbations of Pallas, inasmuch as you entirely discard the use of series in the eccentricities and inclinations. To be sure, for the perturbations of comets you have also needed quite special, still other investigations, for which there was no occasion in the case of Pallas, and in general you have taken different paths in many other respects. For the perturbations of Pallas by Jupiter I used the method of variable elements, and did so deliberately, for although one then has 6 elements to treat, whereas in the other procedure there are only half as many, I nevertheless preferred the former for practical use; one needs to do the calculation only once for each year (for one day), for which I constructed a special auxiliary table, by means of which the calculation can be completed in comparatively very short time, although altogether 801 equations (1602, if the sine and cosine terms of the same argument are counted separately; these are absolutely all whose coefficient exceeds \(0\overset{\prime\prime}{,}1\)) have been taken into account\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{It is surely unnecessary to remark that the work of which I am now speaking is entirely different from the calculation by quadrature, likewise carried on by me for the whole period from 1802 to about 1818 or 1820; I call the latter the special calculation, the former the general calculation, and the general one has found in the special one a control that is most necessary in such extensive calculations.}\endgroup). By very simple means one can then make the result serve for the whole observing season without sacrificing anything in precision. The perturbation by Saturn was also calculated, and that by Mars was begun by an essentially different method, but not completed. Other affairs, ever further ramifying, later did not allow me at all to return to those works, and it remains to be seen whether at my age I shall have the leisure and the inclination to work my way back into these matters, since there are so many other things that I would just as unwillingly let perish. You are very fortunate to be in an outward situation in which you need not fritter away your time, and it will in any case be a re-
\clearpage\SourceLeaf{613}\HistoricalHead{214}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent assurance to me that this branch of astronomy is in the best hands with you. Whether in the perturbations by Mars I used anything connected with the mode of integration you have communicated to me, I cannot now determine with certainty, since these matters have been foreign to me for almost 25 years, but I would almost doubt it . . .«

\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-613b}{}\HistoricalHead{214}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\begin{center}\textbf{V.\ Perturbations of Ceres.}\end{center}
\begin{center}1.\ \textls[120]{First Method.}\end{center}

In October (or already in September) 1802 \textsc{Gauss} set about the first computation of the perturbations of Ceres\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup), which he carried out in the form of perturbations of the coordinates, essentially according to the methods given by \textsc{Laplace} and \textsc{Schubert}, by which \textsc{Oriani} had also computed the principal perturbations of Ceres and \textsc{Burckhardt} those of Pallas. He developed his formulas himself, however; the developments are found in the posthumous papers, extraordinarily scattered, in the \textit{Schedae} and the \textit{Handbooks}.\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Werke VII, 1906, S. 377\,ff.}\endgroup

What is his own is above all the expansion of the perturbing function, in which he was able to make use of his investigations on the arithmetic-geometric mean.

The equations for the perturbations\begingroup\GaussNewcommand{\thefootnote}{2}\footnotemark\endgroup) take the following form with him\begingroup\GaussNewcommand{\thefootnote}{3}\footnotemark\endgroup):\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotetext{Ibid., S. 381.}\endgroup\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotetext{\(r,\ r'\) radius vectors of Ceres and Jupiter,\newline \(\delta r\) perturbations of the radius vector,\newline \(\delta v\) perturbations of the longitude in the orbit,\newline \(\theta\) latitude above the unperturbed orbital plane, assumed fixed,\newline \(\mu\) mass of Jupiter,\newline \(a,\ e,\ n\) orbital elements of Ceres,\newline \(V\) true anomaly, for which the true longitude \(v\) may also be put,\newline \(\rho=\delta r\).}\endgroup
\[
\begin{aligned}
&&\delta r&=\frac{\mu a}{\sqrt{1-e^2}}\{\cos V\!\int\! rQ\sin V.n\,dt-\sin V\!\int\! rQ\cos V.n\,dt\}\\
\text{52)}\qquad&&\delta v&=\frac{1}{\sqrt{1-e^2}}\Big\{\frac{2r\,d\rho+\rho\,dr}{a^2n\,dt}+3\mu a\iint\partial R.n\,dt+2\mu a\!\int\! r\Big(\frac{dR}{dr}\Big)n\,dt\Big\}\\
&&\theta&=\frac{\mu a}{\sqrt{1-e^2}}\Big\{\cos V\!\int\! r\Big(\frac{dR}{dz}\Big)\sin V.n\,dt-\sin V\!\int\! r\Big(\frac{dR}{dz}\Big)\cos V.n\,dt\Big\}
\end{aligned}
\]
\clearpage\SourceLeaf{614}\HistoricalHead{215}{R}{THEORETICAL ASTRONOMY.\ \ PERTURBATIONS OF CERES, FIRST METHOD.}
\noindent where\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{\(z=r\theta\) distance of Ceres from the unperturbed orbital plane,\\
\(z'\) distance of Jupiter from the unperturbed orbital plane,\\
\(\mathfrak{R}\) distance between Jupiter and Ceres,\\
\(w\) angle between the radius vectors of Ceres and Jupiter,\\
\(\left(\dfrac{dR}{dr}\right)\) and \(\left(\dfrac{dR}{dz}\right)\) partial derivatives of \(R\),\\
\(\partial R\) result of the differentiation of \(R\) when only the coordinates of Ceres are varied.}\endgroup)

\noindent 53)\hfill\(\displaystyle\begin{aligned}
R&=\frac{r\cos w}{r'^2}-\frac{1}{\mathfrak{R}}\\
\mathfrak{R}&=\sqrt{r^2+r'^2-2rr'\cos w}\\
Q&=2\int\partial R+r\left(\frac{dR}{dr}\right)\\
\left(\frac{dR}{dz}\right)&=z'\left(\frac{1}{r'^3}-\frac{1}{\mathfrak{R}^3}\right).
\end{aligned}\)\hfill\null

What matters is to expand all quantities occurring under the integral signs in multiples of \(nt\) or of the mean longitudes and anomalies of Ceres and Jupiter, so that the integrations can be carried out directly. This requires first the expansion of \(r\), \(r'\), \(w\), \(\sin V\), \(\cos V\), and then that of \(R\) and \(Q\), in multiples of the mean anomalies \(M\) and \(M'\) and thereby also in powers of the eccentricities; \textsc{Gauss} carries out this expansion directly, taking into account only the first powers of the eccentricities.

Namely, if for instance
\[
\frac{1}{\mathfrak{R}}=f(r,r',w)\qquad f_0=f(a,a',D)=(a^2+a'^2-2aa'\cos D)^{-\frac{1}{2}},
\]
\noindent where \(D=M-M'+\mathrm{constans}\), and if one puts
\begin{alignat*}{2}
r\ &=a(1+\Delta r)&\qquad\qquad\Delta r\ &=e\cos M\\
r'&=a'(1+\Delta r')&\qquad\qquad\Delta r'&=e'\cos M'\\
w&=D+\Delta w&\qquad\qquad\Delta w&=-2e\sin M+2e'\sin M',
\end{alignat*}
\noindent where \(\Delta r\), \(\Delta r'\), \(\Delta w\) contain the eccentricities, then
\[
\frac{1}{\mathfrak{R}}=f_0+\frac{\partial f_0}{\partial a}\,a\Delta r+\frac{\partial f_0}{\partial a'}\,a'\Delta r'+\frac{\partial f_0}{\partial D}\,\Delta w.
\]
\noindent But then \(f_0\) and its derivatives must be expanded in multiples of \(D\).
\clearpage\SourceLeaf{615}\HistoricalHead{216}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
For the expansion of \(f_0\) one needs that of the quantity

\noindent\hspace*{\parindent}54)\hfill\(\displaystyle (a^2+a'^2-2aa'\cos D)^{-\frac{1}{2}}=\tfrac{1}{2}P^0+P'\cos D+P''\cos 2D+\cdots\)\hfill\null

\noindent and for the expansion of \(\frac{\partial f_0}{\partial a}\), \(\frac{\partial f_0}{\partial a'}\), \(\frac{\partial f_0}{\partial D}\) that of the quantity

\noindent\hspace*{\parindent}55)\hfill\(\displaystyle (a^2+a'^2-2aa'\cos D)^{-\frac{3}{2}}=\tfrac{1}{2}Q^0+Q'\cos D+\cdots.\)\hfill\null

\noindent In addition one also needs the expansion of
\[
(a^2+a'^2-2aa'\cos D)^{-\frac{5}{2}}
\]
\noindent in order to form the expressions for \(\partial R\) and \(\left(\frac{dR}{dr}\right)\).

Already \textsc{Laplace}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textit{Mécanique céleste}, t. I., S. 267 ff.}\endgroup{} and before him \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textit{Institutiones calculi integralis} I \S\ 279. \textsc{Leonhardi Euleri}, Opera omnia, series I, vol. 11, S. 165 ff.}\endgroup{} showed that all the coefficients of these series can be computed by recursion as soon as one knows \(P^0\) and \(P'\), and \textsc{Gauss} too derives such recursion formulas for himself. They are developed chiefly in the \textit{Handbook} Bb, p. 16, and are also found at other places in the posthumous papers; they are printed in Werke VII, 1906, S. 384. For the computation of \(P^0\) and \(P'\), however, \textsc{Laplace} is forced to use the series, slowly convergent when \(\alpha\) is not very small,

\noindent\hspace*{\parindent}56)\hfill\(\displaystyle\begin{aligned}
\frac{1}{2}a'P^0&=1+\left(\frac{1}{2}\right)^2\alpha^2+\left(\frac{1.1}{2.4}\right)^2\alpha^4+\left(\frac{1.1.3}{2.4.6}\right)^2\alpha^6+\left(\frac{1.1.3.5}{2.4.6.8}\right)^2\alpha^8+\cdots\\
-\frac{a'^2}{a}P'&=1-\frac{1.1}{2.4}\alpha^2+\frac{1}{4}\cdot\frac{1.1.3}{2.4.6}\alpha^4-\frac{1.3}{4.6}\cdot\frac{1.1.3.5}{2.4.6.8}\alpha^6+\cdots
\end{aligned}\)\hfill\null

\noindent where \(\alpha=\frac{a}{a'}\).

As a result of his investigations on the arithmetic-geometric mean, \textsc{Gauss} was in a position to adopt a very rapidly convergent procedure for the computation of these coefficients, since \(P^0\) is nothing other than the reciprocal arithmetic-geometric mean of \(\tfrac{1}{2}(a+a')\) and \(\tfrac{1}{2}(a-a')\), and \(P'\) too can be found in a similar way. At that time (1802) the integral representations
\[
P^{(n)}=\frac{2}{a\pi}\alpha^{n+1}\int_0^\pi\frac{\sin^{2n}\varphi\,d\varphi}{\sqrt{1-\alpha^2\sin^2\varphi}}
\]
\noindent were certainly familiar to him, and likewise the relations of these integrals for \(n=0\) and 1 to the
\clearpage\SourceLeaf{616}\HistoricalHead{217}{R}{THEORETICAL ASTRONOMY. PERTURBATIONS OF CERES, FIRST METHOD.}\HistoricalFoot{XI 2 Abh. 3.}{28}
\noindent arithmetic-geometric mean. In the unfinished manuscript \textit{De origine proprietatibusque generalibus numerorum mediorum arithm.-geometricorum}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke III, S. 361.}\endgroup, in which he refers expressly to the application of his investigations to the expansion of the perturbing function, he follows the following line of thought for the computation of \(P^0\)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. also \textsc{Schlesinger}, \textit{Über Gauss' Arbeiten zur Funktionentheorie,} Materialien, Heft III, S. 53 f.}\endgroup:

Let
\begin{flalign*}
&\text{57)}&&\frac{1}{\sqrt{1-u^2\cos^2\varphi}}=P+2\,Q\cos 2\varphi+2\,R\cos 4\,\varphi+2\,S\cos 6\,\varphi+\cdots&&
\end{flalign*}
\noindent By integrating both sides between the limits \(0\) and \(\pi\), one obtains
\begin{flalign*}
&\text{58)}&&\int_0^\pi\frac{d\varphi}{\sqrt{1-u^2\cos^2\varphi}}=\pi P.&&
\end{flalign*}
\noindent On the other hand, however,
\begin{flalign*}
&\text{59)}&&\begin{aligned}\int_0^\pi\frac{d\varphi}{\sqrt{1-u^2\cos^2\varphi}}&=\int_0^\pi\Bigl\{1+\tfrac{1}{2}\,u^2\cos^2\varphi+\tfrac{1.3}{2.4}\,u^4\cos^4\varphi+\cdots\Bigr\}\,d\varphi\\&=\Bigl\{1+\Bigl(\tfrac{1}{2}\Bigr)^2u^2+\Bigl(\tfrac{1.3}{2.4}\Bigr)^2u^4+\cdots\Bigr\}\,\pi.\end{aligned}&&
\end{flalign*}
\noindent Thus
\begin{flalign*}
&\text{60)}&&P=1+\Bigl(\tfrac{1}{2}\Bigr)^2u^2+\Bigl(\tfrac{1.3}{2.4}\Bigr)^2u^4+\cdots.&&
\end{flalign*}

In the \textit{manuscript} it is now proved that the expansion of the reciprocal arithmetic-geometric mean of \(1+u\) and \(1-u\) in powers of \(u\) likewise yields the series above; thus
\begin{flalign*}
&\text{61)}&&P=\frac{1}{M(1+u,\ 1-u)}=\frac{1}{M(1,\ \sqrt{1-u^2})}.&&
\end{flalign*}
\noindent The expression \((a^2+a'^2-2\,aa'\cos D)^{-\frac{1}{2}}\) can be brought into the form \(\dfrac{1}{c\sqrt{1-u^2\cos^2\varphi}}\) if one puts
\begin{flalign*}
&\text{62)}&&u^2=\frac{4\,aa'}{(a+a')^2},\quad c=a+a',\quad \varphi=\frac{D}{2}.&&
\end{flalign*}
\clearpage\SourceLeaf{617}\HistoricalHead{218}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent Thus
\[
\text{63)}\qquad P^0=\frac{2}{c}\,P=\frac{1}{M\left(\frac{c}{2},\,\frac{c}{2}\sqrt{1-u^2}\right)}=\frac{1}{M\left(\frac{a'+a}{2},\,\frac{a'-a}{2}\right)}.
\]
\noindent For the determination of \(Q\), and thereby also of \(P'=\frac{2}{c}\,Q\), the second part of the \textit{manuscript} offers only the expansion of \(dM(x,\,y)\). Since \textsc{Gauss} here takes a numerical example from the planet Ceres, it is probably to be assumed that the relations for the determination of \(Q\) were also to be derived here. However, the \textit{manuscript} breaks off here. On the other hand, expansions for the computation of \(P\) and \(Q\) are found at other places in the posthumous papers. In the \textit{Scheda} \textls[120]{Ac} there is expanded\footnote{Werke X, 1, S. 188.} by \textsc{Gauss} the expression
\[
(\mu^2-\cos^2\varphi)^{-\frac{1}{2}}=A+2\,B\cos 2\varphi+\cdots.
\]
\noindent and, by putting \(A=F(\mu)\), \(B=G(\mu)\), he obtains the functional equations
\begin{align*}
F\left(\frac{1}{2}\left(\mu+\frac{1}{\mu}\right)\right)&=2\,\mu\,F(\mu^2)\\
G\left(\frac{1}{2}\left(\mu+\frac{1}{\mu}\right)\right)&=\frac{1}{\mu}\,G(\mu^2)+\frac{1}{\mu}\,F(\mu^2).
\end{align*}
\noindent For the quotient \(\frac{G}{F}=\frac{A}{B}\) he then gives the series stated there\footnote{Ibid., equation [28].}, which corresponds to the one derived below under 74).

In the same \textit{Scheda} he expands at another place\footnote{Ibid., S. 198, [6.]} the expression
\[
\frac{1}{\sqrt{1-\mu^2\sin\varphi^2}}=A-2\,A'\cos 2\varphi+\cdots
\]
\noindent and gives the explicit series for \(A\) and \(A'\), with which one can compare the series 64) and 65) derived below\footnote{Cf. on this H. \textsc{Geppert}, \textit{Nachlass zur Theorie des arithmetisch-geometrischen Mittels und der Modulfunktion von C. F. Gauss}, \textsc{Ostwalds} Klassiker der exakten Wissenschaften Nr. 225, 1927, §§ 8---10, in particular S. 46---47.}.

To supplement the expansions given in the said \textit{manuscript}, the following line of reasoning may serve: One has
\[
\frac{\cos 2\varphi}{\sqrt{1-u^2\cos^2\varphi}}=Q+(P+R)\cos 2\varphi+(Q+S)\cos 4\varphi+\cdots
\]
\clearpage\endgroup
\clearpage\SourceLeaf{618}\HistoricalHead{219}{R}{THEORETICAL ASTRONOMY. PERTURBATIONS OF CERES, FIRST METHOD.}\HistoricalFoot{}{28*}
\noindent and from this
\[
\int_0^\pi\frac{\cos 2\varphi d\varphi}{\sqrt{1-u^2\cos^2\varphi}}=\pi Q,
\]
\noindent hence
\begin{flalign*}
\quad\text{64)}&&\int_0^\pi\frac{\cos^2\varphi d\varphi}{\sqrt{1-u^2\cos^2\varphi}}=\frac{\pi}{2}(P+Q).&&&
\end{flalign*}
If one expands this expression in a similar way to expression 59), one obtains
\begin{flalign*}
\quad\text{65)}\qquad\frac{1}{2}(P+Q)=\frac{1}{2}+\left(\frac{1}{2}\right)^2\cdot\frac{3}{4}u^2+\left(\frac{1.3}{2.4}\right)^2\frac{5}{6}u^4+\left(\frac{1.3.5}{2.4.6}\right)^2\cdot\frac{7}{8}u^6+\cdots;&&
\end{flalign*}
\noindent from this and from 60) it follows that
\begin{flalign*}
\quad\text{66)}\qquad\frac{1}{2}(P-Q)=\frac{1}{2}+\left(\frac{1}{2}\right)^2\cdot\frac{1}{4}u^2+\left(\frac{1.3}{2.4}\right)^2\cdot\frac{1}{6}u^4+\left(\frac{1.3.5}{2.4.6}\right)^2\cdot\frac{1}{8}u^6+\cdots.&&
\end{flalign*}
\noindent From the last two expansions one can also construct the one for \(Q\), which, however, we forgo here.

If one differentiates 60) with respect to \(u^2\), one gets
\begin{flalign*}
\quad\text{67)}&&\frac{dP}{du^2}=\left(\frac{1}{2}\right)^2+\left(\frac{1.3}{2.4}\right)^2 2u^2+\left(\frac{1.3.5}{2.4.6}\right)^2 3u^4+\cdots&&&
\end{flalign*}
\noindent and from this one finds
\begin{flalign*}
\quad\text{68)}\qquad(1-u^2)\frac{dP}{du^2}=\frac{1}{4}+\left(\frac{1}{2}\right)^2\frac{1}{8}u^2+\left(\frac{1.3}{2.4}\right)^2\frac{1}{12}u^4+\left(\frac{1.3.5}{2.4.6}\right)^2\frac{1}{16}u^6+\cdots,&&
\end{flalign*}
\noindent hence, by 66),
\[
(1-u^2)\frac{dP}{du^2}=\frac{1}{4}(P-Q)\text{\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\endgroup}
\]
\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Compare on this the remarks of \textsc{Schlesinger}, Werke X, 1, S. 265.}\endgroup
\noindent and
\begin{flalign*}
\quad\text{69)}&&\frac{Q}{P}=1-2\frac{1-u^2}{u}\frac{1}{P}\frac{dP}{du}.&&&
\end{flalign*}
\noindent By 61), however,
\begin{flalign*}
\quad\text{70)}&&\frac{1}{P}\frac{dP}{du}=-\frac{1}{M(1,\sqrt{1-u^2})}\frac{dM(1,\sqrt{1-u^2})}{du}.&&&
\end{flalign*}
At the end of the said manuscript\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke III, S. 373.}\endgroup{} \textsc{Gauss} gives the formula
\begin{flalign*}
\quad\text{71)}\qquad dM(x,y)=\frac{M(x,y)}{2z}\left\{\frac{dx}{x}(z+2z'+4z''+\cdots)+\frac{dy}{y}(z-2z'-4z''\ldots)\right\}&&
\end{flalign*}
\clearpage\SourceLeaf{619}\HistoricalHead{220}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent where

\noindent\hspace*{2em}72)\hfill$\displaystyle\begin{aligned}z\;&=x^2-y^2\\z'&=x'^2-y'^2\\z''&=x''^2-y''^2\\&\hspace{-1.2em}\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\quad\cdot\end{aligned}$\hfill\null

\noindent and
\[
x'=\frac{x+y}{2},\;\;y'=\sqrt{xy},\;\;x''=\frac{x'+y'}{2},\;\;y''=\sqrt{x'y'},
\]
\noindent are the quantities formed according to the algorithm of the arithmetic-geometric mean.\quad From this one has

\noindent\hspace*{2em}73)\hfill$\displaystyle\frac{1}{M(1,\sqrt{1-u^2})}\,\frac{dM(1,\sqrt{1-u^2})}{du}=-\frac{1}{2z}\,\frac{u}{1-u^2}(z-2z'-4z''-\cdots)$\hfill\null

\noindent and therefore, by 69) and 70),

\noindent\hspace*{2em}74)\hfill$\displaystyle\frac{Q}{P}=\frac{2}{z}(z'+2z''+4z'''+\cdots);$\hfill\null

\noindent the quantities $z$, $z'$, $z''$ \dots\ are to be formed according to 72), and indeed, since they may be multiplied by a factor of proportionality, with the values
\[
x=C,\quad y=C\sqrt{1-u^2}.
\]
If we apply formula 74) to the expansion 54), we get, in agreement with the equation\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Werke VII, 1906, S. 385.}\endgroup{} for $P'$,

\noindent\hspace*{2em}75)\hfill$\displaystyle\frac{P'}{P^0}=\frac{2}{z}(z'+2z''+3z'''+\cdots)$\hfill\null

\noindent where by 62)
\[
x=C,\quad y=\frac{a'-a}{a'+a}.
\]
\noindent If one chooses
\[
C=\frac{a'+a}{2},
\]
\noindent one also obtains for $z$, $z'$, $z''$, \dots\ the same values as in Werke VII.

In the letter to \textsc{Bessel} printed in Werke X, 1, page 237, \textsc{Gauss} gives a method of expansion found by him later, concerning which one may compare below, page 231\,ff.\quad A continued-fraction expansion for the quotient $\frac{P'}{P^0}$ is, however, already found from the year 1800 in the \textit{Scheda} Ac\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Printed in Werke X, 1, S. 185; compare the remarks of \textsc{Schlesinger}, ibid., S. 268.}\endgroup.
\clearpage\SourceLeaf{620}\HistoricalHead{221}{R}{THEORETICAL ASTRONOMY. TABLES FOR THE PERTURBATIONS OF CERES.}
The integrations, once the expansions have been carried out, offer nothing special, since only the divisors have to be applied; \textsc{Gauss} converts the secular terms into perturbations of the eccentricity and of the longitude of the aphelion, or respectively of the inclination and of the longitude of the node.

\textsc{Gauss} based his computation on the Ceres elements VII; with the help of the perturbations thus found he improved these elements and computed the perturbations anew, in order finally to derive from them the elements VIII. By the middle of October 1802 he had completed this work, as he informs \textsc{Olbers} in a letter of 12 October of that year; the perturbation equations have appeared in the Monatl. Corresp., Bd. VI, pages 492---498\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VI, S. 227---230.}\endgroup\ in print.

\bigskip
\begin{center}2. \textls[120]{Tables of the Perturbations of Ceres.}\end{center}

For the comparison of the observations with the computation, and for the improvement of the elements based on it, the amount of the perturbations has to be computed from the perturbation equations obtained. This tedious work can be shortened by constructing tables.

\textsc{Gauss} says about this\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Letter to \textsc{Olbers} of 12 October 1802.}\endgroup: »In the time in which I compute the numerical value from the perturbation formulae, I could make more than one orbit determination« and constructs, according to the following principles, a table of the perturbations of Ceres:

The perturbation terms independent of the eccentricities depend only on the argument \(\Ceres-\Jupiter\)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{\Ceres\ mean longitude of Ceres,\newline\hspace*{0pt}\Jupiter\ mean longitude of Jupiter.}\endgroup\ and its multiples, and can therefore be tabulated for this argument. This part of the perturbations \textsc{Gauss} calls the first part, and he tabulates it\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Werke VI, S. 237, cf. also Werke VII, 1906, S. 396\,f.}\endgroup\ in Table I (longitude) and Table III (radius vector). The perturbation terms that contain the first power of the eccentricities are of the form
\[
a_i\genfrac{}{}{0pt}{}{\sin}{\cos}(iD-\Ceres-c_i),
\]
\noindent where \(a_i\) and \(c_i\) are numerically given constants, \(D=\Ceres-\Jupiter\), and \(i\) denotes a
\clearpage\SourceLeaf{621}\HistoricalHead{222}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent positive or negative integer or zero. The sum of all these terms with different \(i\) can be brought into the form\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. Werke VI, S. 236.}\endgroup
\[
A\sin\,(\varphi-\Ceres),
\]
\noindent where \(A\) and \(\varphi\) depend only on \(D\) and can be tabulated for this argument. Here \textsc{Gauss} uses a special device; namely, in place of \(\varphi\) one can in general also introduce a quantity \(B+nD\), where \(B\) can then likewise be tabulated as a function of \(D\), and the form
\[
A\sin\,(B+nD-\Ceres)
\]
\noindent is taken on by the above sum. The advantage of introducing \(B\) lies in the fact that one can choose \(n\) so that \(B\) changes as slowly as possible with time, that is, with \(D\), whereby taking values from the table is considerably facilitated. \textsc{Gauss} chooses \(n=2\) for Ceres, evidently because the principal perturbation term has the argument \(2D-\Ceres-c_2\).

It is striking that \textsc{Gauss} takes into account even the smallest perturbation terms and only incidentally\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Ibid., S. 235.}\endgroup{} speaks of the omission of the smaller ones, »which individually amount to less than \(2''\)«, and that he gives the table values to tenths of seconds, although he has already not taken into account the terms depending on the second powers of the eccentricities.

Here too there appears, as on many other occasions, \textsc{Gauss}'s inclination to carry out the computation with far more places than corresponds to the accuracy of the underlying numbers

\bigskip\Needspace{6\baselineskip}
\begin{center}3.\ \textls[120]{\textsc{Gauss}'s second method for computing the perturbations}\\ \textls[120]{of Ceres.}\quad (\textit{Theoria interpolationis.})\end{center}

Since \textsc{Gauss} was not satisfied with the results of his first method, he took a new path to the expansion of the disturbing function and of the quantities depending on it.

Entirely new points of view were offered to him here by his investigations on the theory of interpolation, as they are set down in his posthumous manuscript \textit{Theoria}
\clearpage\SourceLeaf{622}\HistoricalHead{223}{R}{THEORETICAL ASTRONOMY. PERTURBATIONS OF CERES, SECOND METHOD.}
\noindent\textit{interpolationis methodo nova tractata}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke III, S. 265.}\endgroup. It appears that this manuscript arose in part under the influence of the idea of its application to the computation of perturbations; in particular the investigations of art. 10\,f. come into consideration.

Here the place of the analytic expansion of a periodic function into a series, in which the derivation of the general expressions for the coefficients becomes all too complicated, is taken by the interpolatory, purely numerical expansion\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{This method, as is well known, was also applied by \textsc{Hansen}. Cf. the correspondence between \textsc{Gauss} and him, Werke VII, 1906, S. 433---437.}\endgroup. The numerical value of the function to be expanded is computed for a sequence of values of the argument which are regularly distributed over the whole circumference of \(2\pi\), that is, over the period, and from these the numerical values of the coefficients follow by a simple computation. The more of these coefficients one wishes to compute, the more values of the argument the computation of the function must be carried out for, and thus the more parts the circumference must be divided into.

A similar procedure, as is well known, is nowadays frequently used for the expansion of observed quantities, thus in astronomy for the expansion of the expressions for the graduation errors, or for the errors of a divided circle arising from its mechanical construction, and in meteorology, under the name harmonic analysis, for the representation of any phenomena assumed to be periodic by a trigonometric series, as well as for many other purposes. For a better overview, the foundations of the procedure, as it appears in \textsc{Gauss}, may be set out here:

Let \(S\) be a periodic function of \(x\) with the period \(2\pi\) which by the series
\par\smallskip\noindent\hspace*{2em}76)\hfill\(S=\sum\alpha_m\cos mx+\sum\beta_m\sin mx\)\hfill\null\par\smallskip
\noindent can be represented, and let the numerical values of \(S\) be known for a sequence of values of \(x\) distributed uniformly over the period, namely \(x=0,\ \omega,\ 2\omega\ldots(r-1)\,\omega\). Let these numerical values be \(S_0\), \(S_1\), \(S_2\ldots S_{r-1}\); from them the \(\alpha_m\) and \(\beta_m\) can be computed. Namely, if one puts\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Cf. art. 20 of the \textit{Theoria interpolationis}; Werke III, S. 295.}\endgroup
\clearpage\SourceLeaf{623}\HistoricalHead{224}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\[
\text{77)}\qquad\quad
\begin{array}{l@{\qquad}l}
\alpha_0=\frac{1}{r}\sum\limits_0^{r-1}S_i & \\[1.5ex]
\alpha_1=\frac{2}{r}\sum\limits_0^{r-1}S_i\cos i\omega & \beta_1=\frac{2}{r}\sum\limits_0^{r-1}S_i\sin i\omega\\[1.5ex]
\alpha_2=\frac{2}{r}\sum\limits_0^{r-1}S_i\cos 2i\omega & \beta_2=\frac{2}{r}\sum\limits_0^{r-1}S_i\sin 2i\omega\\[1ex]
\multicolumn{2}{l}{.\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .}\\[1ex]
\alpha_m=\frac{2}{r}\sum\limits_0^{r-1}S_i\cos mi\omega & \beta_m=\frac{2}{r}\sum\limits_0^{r-1}S_i\sin mi\omega\\[1ex]
\multicolumn{2}{l}{.\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .}
\end{array}
\]
\noindent then the following is to be noted, for which \textsc{Gauss} provides the proofs:

If the series 76) breaks off with a certain term \(m=\mu\), the number of coefficients to be determined is equal to \(2\mu+1\); if the number \(r\) of the given values of \(S\), is likewise equal to \(2\mu+1\), then the coefficients are not only uniquely determined, but the representation of \(S\) by 76---77) is also strictly correct; if \(r=2\mu\), thus an even number, then by the above formulas all coefficients \(\alpha\) and \(\beta\), with the exception of the last ones, \(\alpha_\mu\) and \(\beta_\mu\), are strictly determined; the latter two remain undetermined. There exists, however, a relation between them\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{If the division of the circumference is chosen so that the given values of \(S\) include the values for \(x=0\) and \(x=\pi\), then \(\alpha_\mu\) is determined, \(\beta_\mu\) undetermined. If the given values lie symmetrically with respect to \(x=0\) and \(x=\pi\) without including these themselves, then \(\alpha_\mu\) is undetermined, \(\beta_\mu\) determined. The former case usually occurs in numerical application.}\endgroup.

If, however, the number of coefficients is greater than the number of the given values \(S_i\), and thus in particular if the series is an infinite one, then, when \(r=2\mu+1\), the coefficients up to \(\alpha_\mu\), \(\beta_\mu\), and when \(r=2\mu\), up to \(\alpha_{\mu-1}\), \(\beta_{\mu-1}\), are indeed uniquely determined; the representation of the function \(S\) is, however, only an approximate one, and indeed the coefficients \(\alpha\), \(\beta\) are found with an approximation that is given by the neglect of the coefficients following \(\alpha_\mu\), \(\beta_\mu\) or \(\alpha_{\mu-1}\), \(\beta_{\mu-1}\) respectively.

From this the following conclusion results for practical application: if the coefficients \(\alpha\), \(\beta\) proceed according to powers of a quantity \(\varepsilon\), if thus, say, \(\alpha_i=a_i\varepsilon^i\), \(\beta_i=b_i\varepsilon^i\), and if the series is infinite, then the representation 76) holds approximately up to quantities of the order \(\varepsilon^\mu\) inclusive if \(r=2\mu+1\), and exclusive if \(r=2\mu\). The formulas 77) have been, in Werke VII, 1906,
\clearpage\SourceLeaf{624}\HistoricalHead{225}{R}{THEORETICAL ASTRONOMY. PERTURBATIONS OF CERES. THEORIA INTERPOLATIONIS.}\HistoricalFoot{XI2 Abh.\ 3.}{29}
\noindent S. 496f., brought into a simplified form for practical computation for the values \(\mu=48,\ 24,\ 12\), and illustrated by examples printed from the posthumous papers.

\textsc{Gauss} also uses this method to test the correctness of his investigation of the convergence of the expansion of the equation of the center\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\endgroup)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotetext{Werke X, 1, S. 424 (cf. also ibid. S. 432---433 and the \textit{Erläuterungen} S. 442).}\endgroup.

In the perturbation computations it is a matter of the expansion of a function in two variables, the mean longitudes of the perturbing and of the perturbed body; \textsc{Gauss} does not come to speak of this case in the \textit{Theoria interpolationis}, and nowhere in the posthumous papers are there notes on it either, apart from the numerical computations for the perturbations of Ceres and of Pallas. It presents no difficulties, however, to develop the procedure for this case as well:

Let \(S\) be a periodic function with the period \(2\pi\) of two variables \(x\) and \(y\) which in the form:
\begin{flalign*}
\text{78)} && S=\sum\sum\alpha_{m.n}\cos(mx+ny)+\sum\sum\beta_{m.n}\sin(mx+ny) &&
\end{flalign*}
\noindent can be represented.

Further, let the numerical values of \(S\) be known for all pairs of values \(x, y\) that are obtained when the period for \(x\) is divided into \(r\) parts and that for \(y\) into \(s\) parts; let the interval of division for \(x\) be \(\omega=\frac{2\pi}{r}\), that for \(y\) be \(\omega'=\frac{2\pi}{s}\), and let the numerically known values of \(S\), whose number is \(rs\), be
\[
\begin{array}{l@{\quad}l|l@{\quad}l}
S_{0.0} & \text{for } x=0,\ \ y=0 & S_{1.0} & \text{for } x=\omega,\ \ y=0\\
S_{0.1} & \text{for } x=0,\ \ y=\omega' & S_{1.1} & \text{for } x=\omega,\ \ y=\omega'\\
S_{0.2} & \text{for } x=\ \ 0,y=2\,\omega' & S_{1.2} & \text{for } x=\omega,\ \ y=2\,\omega'\\
\multicolumn{2}{l|}{.\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .} & \multicolumn{2}{l}{.\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .\ \ .}\\
S_{0.s-1} & \text{for } x=0,\ \ y=(s-1)\,\omega' & S_{1.s-1} & \text{for } x=\omega,\ \ y=(s-1)\,\omega'
\end{array}
\]
\centerline{etc.}

\noindent Further, let
\[
S_0,\ S_1\ldots S_{r-1}\ \text{be the values of } S \text{ for } x=0,\ \omega,\ 2\,\omega\ldots(r-1)\,\omega;
\]
\noindent then these values are periodic functions of \(y\), and one can set up the expan-
\clearpage\SourceLeaf{625}\HistoricalHead{226}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent sions:
\[
\begin{array}{@{}l@{\qquad\qquad}l@{\;}l@{}l@{}}
 & S_0 & =p_{0.0} & {}+p_{0.1}\cos y+p_{0.2}\cos 2y+\cdots\\
 & & & {}+q_{0.1}\sin y+q_{0.2}\sin 2y+\cdots\\
 & S_1 & =p_{1.0} & {}+p_{1.1}\cos y+p_{1.2}\cos 2y+\cdots\\
\text{79)} & & & {}+q_{1.1}\sin y+q_{1.2}\sin 2y+\cdots\\[1ex]
 & \multicolumn{3}{l}{.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.}\\[1ex]
 & S_{r-1} & =p_{r-1.0} & {}+p_{r-1.1}\cos y+p_{r-1.2}\cos 2y+\cdots\\
 & & & {}+q_{r-1.1}\sin y+q_{r-1.2}\sin 2y+\cdots
\end{array}
\]
\noindent and, by the interpolation method described in the foregoing, compute the coefficients \(p\) and \(q\) in these series numerically, namely
\[
\begin{array}{@{}l@{\qquad}l@{}}
p_{0.0},\ p_{0.1}\ldots; & q_{0.1},\ q_{0.2}\ldots\ \text{from}\ S_{0.0},\ S_{0.1}\ldots S_{0.s-1};\\
p_{1.0},\ p_{1.1}\ldots; & q_{1.1},\ q_{1.2}\ldots\ \text{from}\ S_{1.0},\ S_{1.1}\ldots S_{1.s-1}\ \text{etc.}
\end{array}
\]
\noindent If one further sets
\[
\begin{array}{@{}l@{\qquad\qquad}l@{\;}l@{}l@{}}
\raisebox{-0.6\normalbaselineskip}[0pt][0pt]{80)} & S & =p_0 & {}+p_1\cos y+p_2\cos 2y+\cdots\\
 & & & {}+q_1\sin y+q_2\sin 2y+\cdots,
\end{array}
\]
\noindent then the coefficients \(p\) and \(q\) in this expression are periodic functions of \(x\), and indeed \(p_{0.0},\ p_{1.0}\ldots p_{r-1.0}\) are the numerical values of \(p_0\) for \(x=0\), \(\omega\), \(\ldots\ (r-1)\,\omega\); \(p_{1.0},\ p_{1.1},\ \ldots\ p_{r-1.1}\) the numerical values of \(p_1\) for the same \(x\)-values, etc.\ \ Hence in the series
\[
\begin{array}{@{}l@{\qquad\qquad}l@{\;}l@{}l@{}}
 & p_0 & =\gamma_{0.0} & {}+\gamma_{0.1}\cos x+\gamma_{0.2}\cos 2x+\cdots\\
 & & & {}+\delta_{0.1}\sin x+\delta_{0.2}\sin 2x+\cdots\\
\text{81)} & p_1 & =\gamma_{1.0} & {}+\gamma_{1.1}\cos x+\gamma_{1.2}\cos 2x+\cdots\\
 & & & {}+\delta_{1.1}\sin x+\delta_{1.2}\sin 2x+\cdots\\[1ex]
 & \multicolumn{3}{l}{.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.}
\end{array}
\]
\noindent the coefficients \(\gamma\) and \(\delta\) can again be computed numerically.

It now only remains to substitute the series 81) found for \(p_0\), \(p_1\ldots\) into 80) and to multiply out the products of the cosines and sines, so that one obtains the expansion in the form 78).

In the discussion of the Pallas perturbations we shall come to know further artifices that \textsc{Gauss} used in these expansions of his.

Since the expansion of the functions occurring in the perturbing function into trigonometric series in multiples of the mean longitudes or
\clearpage\SourceLeaf{626}\HistoricalHead{227}{R}{THEORETICAL ASTRONOMY. PERTURBATIONS OF CERES, SECOND METHOD.}\HistoricalFoot{}{29*}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent anomalies proceeds simultaneously in powers of the eccentricities (and inclinations), without, however, being a proper power series, the division of the period into a definite number of parts also means the neglect of a definite power of the eccentricities.

According to a remark of \textsc{Gauss} in a letter to \textsc{Olbers} of 25 March 1805, he planned the expansion up to the 11th powers of the eccentricities, but then, according to a further letter of 10 May of the same year, restricted himself to the 5th powers.

He began his computations with the perturbations in latitude of Ceres; these are printed in Werke VII, 1906, S. 401f. The method applied here, however, by no means yet shows the perfection of the one applied to the perturbations of Pallas. One reason for this may lie in the fact that \textsc{Gauss} at first computed perturbations of the coordinates, in which the perturbations are not found, as in the perturbations of the elements, by simple quadratures.

The equation for the perturbations in latitude is the same as above, namely:
\[
\text{82)}\qquad\theta=\frac{\mu a}{\sqrt{1-e^2}}\left\{\cos V\int r\left(\frac{dR}{dz}\right)\sin V.\,n\,dt-\sin V\int r\left(\frac{dR}{dz}\right)\cos V.\,n\,dt\right\}\text{\footnotemark}.
\]
\footnotetext{Cf. also Werke VII, 1906, S. 402.}

Here the right-hand side cannot be expanded directly according to the \textit{Theoria interpolationis}; rather, the quantities under the integral signs must first be expanded, then the integrations carried out, and then the multiplications by the quantities \(\cos V\) and \(\sin V\), which are likewise to be expanded, carried out.

The quantities under the integral signs are represented by trigonometric series that proceed according to two arguments, the mean longitudes of the perturbing and of the perturbed body.

In order to make clear the somewhat intricate procedure applied here by \textsc{Gauss}, we shall take the term under the first integral sign, namely
\[
\mathrm{X}=r\left(\frac{dR}{dz}\right)\sin V
\]
\noindent into consideration. We have, as above in equation 53)\footnotemark[1],
\[
\left(\frac{dR}{dz}\right)=z'\left(\frac{1}{r'^3}-\frac{1}{\mathfrak{R}^3}\right)
\]
\endgroup
\clearpage\SourceLeaf{627}\HistoricalHead{228}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent and\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{$J$ inclination of the two orbits to each other,\\ $v'$ true longitude of Jupiter,\\ $\Node$ longitude of the node,\\ $\varepsilon'$ \SourceUncertain{equation of the center}{Mittelpunktagleichung} of Jupiter.}\endgroup
\[
z'=r'\sin J\sin\,(v'-\Node)=r'\sin J\sin\,(\Jupiter+\varepsilon'-\Node).
\]
\noindent With this one obtains:

\noindent\hspace*{2.5em}83)\hfill$\begin{aligned}
X\ &=X_1X_2\\
X_1&=rr'\sin J.\sin V.\sin\,(\Jupiter+\varepsilon'-\Node)\\
X_2&=\Bigl(\tfrac{1}{r'^3}-\tfrac{1}{\mathfrak{R}^3}\Bigr).
\end{aligned}$\hfill\hbox{}\par

The quantity $\sin J$ is regarded as constant, since the terms depending on the square of the perturbing mass are not taken into account; the quantities $r$ and $\sin V$ can be expanded in multiples of the mean anomaly $M$ in the form

\noindent\hspace*{2.5em}84)\hfill$\Sigma a_\varkappa\genfrac{}{}{0pt}{}{\cos}{\sin}nM,$\hfill\hbox{}\par

\noindent where the $a_\varkappa$ are of the form

\noindent\hspace*{2.5em}85)\hfill$a_\varkappa=e^\varkappa\Sigma b_ie^i$\hfill\hbox{}\par

\noindent The series in multiples of $M$ thus proceeds in powers of the eccentricity $e$, but in such a way that $a_\varkappa$ is not equal to the product of $e^\varkappa$ into a constant factor, but is itself equal to a power series in $e$ that begins with the term in $e^\varkappa$. Since the analytical expansion on the one hand leads to rather unwieldy expressions (it is best carried out by the use of \textsc{Bessel} functions), and on the other hand, for $e$ not too large, the terms decrease sufficiently rapidly, the interpolatory method is to be recommended here. The same holds for the expansion of the quantity $r'$ and for that of the quantity $\sin\,(\Jupiter+\varepsilon'-\Node)$, which proceed in multiples of the mean anomaly of Jupiter $M'$ and simultaneously in powers of its eccentricity $e'$.

\textsc{Gauss} therefore expands $X_1$ on principle by the interpolatory method and divides the circumference into 10 parts, thus carrying out the computation for the values of $M$ and $M'$ equal to \(18^0\), \(54^0\), \(90^0\), .\ .\ .\ \(342^0\). This simplifies it. For this the formulas 77) require a transformation, which
\clearpage\SourceLeaf{628}\HistoricalHead{229}{R}{THEORETICAL ASTRONOMY. PERTURBATIONS OF CERES, SECOND METHOD.}
\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent is given in Werke VII, 1906, S. 404. According to the above, the division of the circumference into 10 parts corresponds to the neglect of the 5th powers of the eccentricities.

The situation is different for the quantity \(\frac{1}{\mathfrak{R}^3}\); one has
\[
\mathfrak{R}=(r^2+r'^2-2\,rr'\cos w)^{\frac{1}{2}}.
\]
\noindent If for brevity one sets\footnote{\(\SourceUncertain{\alpha}{a}\) equation of the center of Ceres minus reduction to the orbit of Jupiter,\\ \(b\) heliocentric latitude of Ceres.} \(x=\Jupiter-\Ceres+\varepsilon'-\SourceUncertain{\alpha}{a}\), then \(\cos w=\cos b\cos x\) and one can put\footnote{Werke VII, 1906, S. 404.}
\begin{flalign*}
\text{86)}&&\mathfrak{R}^2=\frac{rr'\cos b}{\beta}\,(1+\beta^2-2\,\beta\cos x),&&
\end{flalign*}
\noindent where
\begin{flalign*}
\text{87)}&&\beta=\frac{\sqrt{r^2+r'^2+2rr'\cos b}-\sqrt{r^2+r'^2-2\,rr'\cos b}}{\sqrt{r^2+r'^2+2rr'\cos b}+\sqrt{r^2+r'^2-2\,rr'\cos b}}.&&
\end{flalign*}
\noindent\textsc{Gauss} expands
\begin{flalign*}
\text{88)}&&\frac{2}{\mathfrak{R}^3}=\frac{1}{2}\,Q+Q'\cos x+Q''\cos 2\,x+\cdots&&
\end{flalign*}
\noindent and thereby obtains
\begin{flalign*}
\text{89)}&&-2\,X_2=\frac{2}{\mathfrak{R}^3}-\frac{2}{r'^3}=\frac{1}{2}\,Q^{(0)}+Q'\cos x+\cdots,&&
\end{flalign*}
\noindent where \(Q^{(0)}=Q-\frac{4}{r'^3}\), and where the \(Q\), apart from the factor \(\frac{rr'\cos b}{\beta}\), depend only on \(\beta\). Since \(\cos b\) is nearly equal to one, \(\beta\) is nearly equal to \(\frac{r}{r'}\), since we assume \(r'>r\). Now if the ratio \(\frac{r}{r'}\) does not differ considerably from one, the terms of the series decrease less strongly; for they proceed essentially by powers of \(\beta\). It is desirable to go rather far in the expansion. Herein is presumably to be sought the reason why \textsc{Gauss} expands the factor \(X_2\) analytically. Probably he already used here, at least in part, the method for the computation of the \(Q\) described in the letter to \textsc{Bessel}\footnote{Werke X, 1, S. 238; cf. below here, S. 231.}.

The execution of the whole, somewhat intricate computation proceeds roughly as follows:

If first the expansion 89) of \(X_2\) by the analytic method for every combination of values \(r\), \(r'\), \(\cos b\), that is, for every pair of values \(\boldsymbol{M}\), \(\boldsymbol{M}'\) which
\clearpage\endgroup
\clearpage\SourceLeaf{629}\HistoricalHead{230}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent is needed for the interpolatory method, has been carried out, then the numerical values of the \(Q\) for each of these pairs of values, 100 in number, are thereby known\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Cf. the values of log \(Q''\) in the table Werke VII, 1906, S. 405.}\endgroup. In the first method of the Ceres perturbations (above, equation 55 ff.) this expansion had to be carried out only once, for the constant quantities \(a\) and \(a'\). \textsc{Gauss} computed the \(Q\) here up to the term \(Q^{(10)}\), thus still taking into account the 10th power of \(\frac{r}{r'}\); for \(r'^{3}\,Q^{(n)}\) is of the order of magnitude \(\left(\frac{r}{r'}\right)^{n}\).

If one substitutes the series 89) for \(X_{2}\) into the expression 83) for \(X\), one obtains, e.g., for the part of \(X\) multiplied by \(Q''\)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{Cf. also Werke VII, 1906, S. 403, equation 2).}\endgroup:
\begin{multline*}
90)\qquad\mathrm{pars}\,X=\frac{rr'}{4}\sin J\sin V.\,Q''\{\sin(D-\Ceres+\varepsilon'-2a+\Node)\\
-\sin(3D+\Ceres+3\varepsilon'-2a-\Node)\}.
\end{multline*}

The numerical values of these terms are again computed for every pair of values \(M\), \(M'\), and thereby, through the interpolation by the formulas 77)---81), the expansion of this part of \(X\) is found.

The details of \textsc{Gauss}'s method of computation, which is described here only in broad outline, are set out in Werke VII, 1906, S. 403---406, with the second term of the above expression 90) as an example.

Once the quantity \(X\) has been expanded in multiples of \(M\) and \(M'\), the integration is to be carried out according to 82) by applying the divisors, and the result is then to be multiplied by the expansion of \(\cos V\), likewise obtained by way of interpolation, and by the constant factor \(\frac{\mu a}{\sqrt{1-e^{2}}}\).

As already mentioned, \textsc{Gauss} computed by the method just discussed only the perturbations in latitude, which he communicates in a letter to \textsc{Olbers} of 2\ July 1805\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Ibid., S. 408---409.}\endgroup. These perturbations contain in all 27 terms, and, after combining the terms of equal period, 16 terms.

The computation is simplified by various symmetries that occur, in particular also by that of the two terms in equation 82), of which we have considered above only the first. It is nevertheless extremely laborious. The computation of the perturbations in latitude, despite the space-
\clearpage\SourceLeaf{630}\HistoricalHead{231}{R}{THEORETICAL ASTRONOMY. CERES PERTURBATIONS, SECOND METHOD.}
\noindent saving notation of \SourceUncertain{\textsc{Gauss}}{\textsc{Gaüss}}, in which on average 2000---3000 digits stand on one quarto page of the \textit{Handbuch} Bc, extends over 11 pages.

From his investigations on Ceres \textsc{Gauss} concludes, in the aforementioned letter of 2 July 1805, that »all the equations of longitude, latitude and radius vector that are perceptible for Pallas may easily rise to 500« and »that one may perhaps need several days to compute a single place« and continues: »By similar, but of course far more numerous tables, like my older ones\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. above S. 221. --- \textsc{Brdl}.}\endgroup{} for the Ceres perturbations, the work can however be greatly eased, but the computation of such tables will also cost months, after the formulas have been developed«.

\bigskip\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-630b}{}\HistoricalHead{231}{R}{THEORETICAL ASTRONOMY. PERTURBATIONS OF CERES, SECOND METHOD.}
\begin{center}\textbf{VI.\quad Tables for the expansion of} \((a^2+a'^2-2\,aa'\cos x)^{-\frac{1}{2}}\).\end{center}

\textsc{Gauss} probably intended at first to complete the perturbations of Ceres by the method described in the foregoing, or by a quite similar one, and also to compute those of the other planets (Pallas and Juno, discovered in March 1805). The computation of the perturbations of Ceres in latitude had yielded good results, but it was quite extensive. \textsc{Gauss} therefore sought to shorten the work by drawing up tables, and the most obvious course was to construct such tables for the expansion of expression 88), that is, for the coefficients \(Q\).

\textsc{Bessel} had offered him his help in carrying out numerical computations and had also already given it on another occasion.

According to equations 83) and 86) above, the task was to expand the expression
\[
(1+\beta^2-2\,\beta\cos x)^{-\frac{3}{2}}
\]
\noindent for various values of \(\beta\). Once the coefficients \(Q\) had been tabulated for a series of such values, these tables could also be applied to other planets. In the letter to \textsc{Bessel} of 3 September 1805\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke X, 1, S. 237.}\endgroup{} \textsc{Gauss} asks him to assist him in the computation of the table and explains the method of computation to him in detail.

The instructions that he gives \textsc{Bessel}, however, refer to the
\clearpage\SourceLeaf{631}\HistoricalHead{232}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent expansion of
\[
(1+\beta^2-2\beta\cos x)^{-\frac{1}{2}}
\]
\noindent or respectively
\[
(a^2+a'^2-2\,aa'\cos x)^{-\frac{1}{2}}=\tfrac{1}{2}\,A^{(0)}+A'\cos x+A''\cos 2\,x+\cdots.
\]
\noindent It may well be assumed that \textsc{Gauss} chose this expression because he also needed it elsewhere and because the expansion belonging to the exponents \(-\frac{3}{2}\), \(-\frac{5}{2}\) etc. can easily be derived from the one belonging to \(-\frac{1}{2}\).

The method of expansion that \textsc{Gauss} describes in the letter to \textsc{Bessel} is by far more perfect than the one applied in the first computation of the perturbations of Ceres (S. 215\,f.). It may well be assumed that it was precisely in connection with these investigations that \textsc{Gauss} began to occupy himself with the theory of the general hypergeometric series \(F(\SourceUncertain{\alpha}{a},\beta,\gamma,x)\); for the oldest notes on this theory preserved to us date from the first months of the year 1806; they are printed in Werke X, 1, S. 326\begingroup\GaussNewcommand{\thefootnote}{1)}\footnotemark\footnotetext{Cf. the remarks of \textsc{Schlesinger}, loc.\,cit., S. 331.}\endgroup. In these notes one finds the continued fraction that represents the quotient of two hypergeometric series\begingroup\GaussNewcommand{\thefootnote}{2)}\footnotemark\footnotetext{See loc.\,cit., S. 329, Transformation.}\endgroup, and that contains as a special case the continued fraction given in the letter to \textsc{Bessel} for the quotient of two successive \(Q\). The proof, founded on this, of the expansions communicated to \textsc{Bessel} is given by \textsc{Gauss} in a note composed in the year 1809, \textit{Einiges über die unendliche Reihe} etc.\begingroup\GaussNewcommand{\thefootnote}{3)}\footnotemark\footnotetext{Werke X, 1, S. 338. --- See in particular loc.\,cit., S. 345---349 and the associated remarks of \textsc{Schlesinger}, S. 354.}\endgroup. In the posthumous papers and in publications there are many further passages, also from later times, that deal with the expansion of the above expression; thus in the \textit{Disquisitiones circa seriem infinitam} etc. (1812)\begingroup\GaussNewcommand{\thefootnote}{4)}\footnotemark\footnotetext{Werke III, S. 128, further Werke VIII, S. 84; cf. also the essay of \textsc{Schlesinger} on \textit{Gauss' Arbeiten zur Funktionentheorie}, Materialien Heft III, S. 84, 90---91.}\endgroup. The completely computed table is in the posthumous papers; it gives the quantities \(\pi^{(i)}=\left(\frac{a}{a'}\right)^{i}\sqrt{a'^2-a^2}\,A^{(i)}\) with the argument \(\theta=\mathrm{arc\,tang}\,\frac{a}{a'}\) and extends to \(\pi^{(10)}\). It seems, however, never to have been put to use, since \textsc{Gauss}, when he took up the perturbations of Pallas in the year 1810 after a long interruption, applied the purely interpolatory procedure.
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{632}\HistoricalHead{233}{R}{THEORETICAL ASTRONOMY. PERTURBATIONS OF PALLAS, PREPARATIONS.}\HistoricalFoot{XI2 Abh.\ 3.}{30}
\begin{center}\textbf{VII. Perturbations of Pallas and preparations for them.}\end{center}
\begin{center}1. \textit{\textls[120]{Disquisitio de elementis ellipticis Palladis.}}\end{center}
This treatise is essentially to be regarded as preparatory work for the perturbation calculations.

The methods employed have already been discussed above, S. 188\,f.; following them, \textsc{Gauss} first determines purely elliptic elements of Pallas from the following three groups of oppositions: 1803, 04, 05, 07; 1804, 05, 07, 08; 1805, 07, 08, 09.

On the one hand, comparison with the observations shows that for the interval of four oppositions purely elliptic elements represent the orbit accurately enough to compute the planet in advance for the immediately following period in such a way that recovering it with the telescope presents no difficulty; on the other hand, however, the three systems of elements nonetheless differ from one another so much that taking the perturbations into account must be described as a requirement of science\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\textit{Disqu.} art. 9---10.}\endgroup.

The question now was which system of elements should be taken as the basis of the perturbation calculation, and \textsc{Gauss} chooses the one\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{\textit{Disqu.} art. 11\,f.}\endgroup{} that agrees best with all the observed oppositions. The determination of such a system is already treated in art. 172---189 of the \textit{Theoria motus}, in which \textsc{Gauss} gives a detailed foundation of the method of least squares.

The equations used here for determining the corrections of the elements take on a special form, at least with respect to the longitudes, because oppositions are concerned, so that the heliocentric longitude is used instead of the geocentric; they are printed above, S. 193.

At the end of the \textit{Disquisitiones} \textsc{Gauss} states how the system of elements found represents the six normal places; there appear differences of up to \(3\tfrac{1}{2}\) minutes in longitude and of almost \(1\tfrac{1}{2}\) minutes in latitude.

\bigskip
\begin{center}2. \textls[120]{Special perturbations of Pallas.}\end{center}
\textsc{Gauss} regards the calculation of the special perturbations as preparation for the computation of the general perturbations; the method he applied
\clearpage\SourceLeaf{633}\HistoricalHead{234}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\makeatletter\GaussNewcommand{\@makefntext}[1]{\noindent\hspace*{2.4em}\@thefnmark)\ #1}\makeatother\setcounter{footnote}{0}\GaussNewcommand{\thefootnote}{\arabic{footnote}}
\noindent is today familiar, at least in its main features, to every theoretical astronomer.

\textsc{Gauss} computes the perturbations of the elements: inclination, longitude of the node, mean daily motion, angle of eccentricity, longitude of perihelion and mean longitude at the epoch; the differential equations\footnote{Werke VII, 1906, S. 474.}) do not differ essentially from those given in the posthumous treatise \textit{Exposition d'une nouvelle méthode de calculer les perturbations planétaires}\footnote{Ibid., S. 457.}).

\textsc{Gauss} likewise derives the formulas he used for mechanical quadrature in the said \textit{Exposition}\footnote{Ibid., S. 462.}). Further notes on this in the posthumous papers do not exist, and the numerical calculations, too, are preserved only very incompletely. Mechanical quadrature is, as is well known, connected with the calculus of interpolation. On the former \textsc{Gauss} published a treatise \textit{Methodus nova integralium valores} etc. in 1814\footnote{Werke III, S. 163.}), which, however, bears no close relation to his perturbation calculations; his work on the latter became known only through the treatise printed by \textsc{Schering} from the posthumous papers\footnote{Ibid., S. 265.}), \textit{Theoria interpolationis methodo nova tractata}; in it \textsc{Gauss} does not go into mechanical quadrature, but develops only the foundation for his calculation of the general perturbations. On the other hand, \textsc{Encke}, following lectures of \textsc{Gauss}, gave in the Berliner astronomisches Jahrbuch for 1830, in an essay \textit{Über Interpolation}\footnote{\textsc{Encke} introduces the essay with the remark: »The following essay is taken from the lectures which in the year 1812 I had the good fortune to hear from Court Councilor GAUSS. In the whole course of the development I have followed, as far as memory permitted, the presentation of my esteemed teacher, since it combines the greatest thoroughness with the greatest simplicity and elegance.« --- Cf. also Werke XII, S. 29.}), some things that are found in another form in the \textit{Theoria interpolationis}, and in a second essay \textit{Über mechanische Quadratur} in the Jahrbuch for 1837 set forth the method which \textsc{Gauss} had communicated to him when entrusting him with the calculation of the special perturbations of Pallas in the year 1812\footnote{\textsc{Encke} remarks at the beginning of this essay: »During my stay in Göttingen in the year 1812}). Accordingly it appears that \textsc{Encke} had taken over the continuation of \textsc{Gauss}'s
\clearpage\SourceLeaf{634}\HistoricalHead{235}{R}{THEORETICAL ASTRONOMY. SPECIAL PERTURBATIONS OF PALLAS.}\HistoricalFoot{}{30*}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent Court Councilor \textsc{Gauss} entrusted me with the calculation of the special perturbations of Pallas, and for this purpose derived for me his methods and formulas, which he had been using for a considerable time. He then had the intention of publishing something on this subject himself and reserved this explanation for himself. Now that, unfortunately, the prospect of a work of \textsc{Gauss}'s own seems all but to have vanished because of his many other important investigations, he has permitted me to publish here what I have used from his lectures for the subsequent frequent application to comets and small planets; to which I only take the liberty of adding that the route to the proof of the formulas is not exactly the one which \textsc{Gauss} took with me, because it did not seem advisable to me to mix in too many related considerations. This remark is, as goes without saying, only meant to state in advance that, if perhaps something in the proof should not appear sufficiently definite, the fault must be attributed to me alone.« — Cf. also Werke XII, S. 31.}\endgroup
\noindent calculation of the special perturbations from 1811 on; for the perturbation calculations printed in Werke VII, 1906, which extend to 1811, were carried out by \textsc{Gauss} himself in the year 1810. Of \textsc{Encke}'s calculation apparently nothing has been preserved.

The first calculation of the special perturbations of Pallas rested, throughout the entire interval extending from June 1803 to September 1811, on a constant system of elements, namely the one derived in the \textit{Disquisitio de elementis Palladis}; therefore only the perturbations of the first order are taken into account in it; the corrections of the elements are determined by the method discussed above, S. 192f.

In order to compute still more accurately and to take the perturbations of the second order into account, \textsc{Gauss} repeats the calculation with variable elements, dividing »the whole interval 1803—1811 into eight periods«\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. the letter to \textsc{Olbers} of 13 December 1810 and Werke VII, 1906, S. 464.}\endgroup{} and taking as the basis of each particular elements derived from the first calculation\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke VII, 1906, S. 483.}\endgroup. For more, see above, S. 205.

\bigskip
\begin{center}3.\quad\textls[120]{First calculation of the general perturbations of Pallas.}\end{center}

Here \textsc{Gauss} computes, as with the special perturbations, the perturbations of the elements. The differential equations\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Ibid., S. 490.}\endgroup{} show some not very essential differences from those used earlier in determining the special perturbations; however, \textsc{Gauss} introduces in place of the angle of eccentricity the logarithm of the parameter, and in place of the mean daily motion its
\clearpage\SourceLeaf{635}\HistoricalHead{236}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent hyperbolic logarithm or, respectively, the common logarithm of the semi-major axis.

The expressions for the derivatives of the elements, which can be integrated directly after they have been represented by trigonometric series, are periodic functions of the two arguments \(M\) and \(M'\), i.e. of the mean anomalies of Pallas and Jupiter, if one takes a constant elliptic system of elements as the basis, that is, neglects the perturbations of the second order; in the strict sense the motions of the apsides and of the nodes are added as further arguments.

\textsc{Gauss} restricts himself throughout to determining the perturbations of the first order; on the other hand, he endeavors to take into account the highest possible powers of the eccentricities and of the ratio of the mean distances. He therefore applied the purely interpolatory method discussed above, S. 225\,f. Perhaps he also used the method developed in artt. 25---28 of the \textit{Theoria interpolationis}, in which the period is divided into a number of primary parts, and these in turn are further subdivided secondarily, whereby the scheme of the calculation is simplified.

Since, however, only the numerical calculations for Pallas, without any explanatory word, are present in the posthumous papers, all the formulas which \textsc{Gauss}, according to the evidence of his numerical calculations, used were reconstructed in Werke VII, 1906, pages 491---500.

Concerning the arrangement of \textsc{Gauss}'s calculation and his devices, the following is to be said:

The expressions for the derivatives of the elements are indeed periodic functions of the two arguments \(M\) and \(M'\) and can be expanded by the formulas on S. 225---226; their complete expansion in these arguments, however, is composed of three separate expansions: the coordinates of Pallas are periodic functions of \(M\), and those of Jupiter likewise of \(M'\), but the mutual distance of the two planets is a periodic function of \(M'-M\). The terms in the expansions of the coordinates of Pallas decrease like the powers of the eccentricity of Pallas, and those of the coordinates of Jupiter like those of the eccentricity of Jupiter; since the former is large and the latter small, it follows first of all that in the latter one need not carry the expansion as far as in the former, and so for
\clearpage\SourceLeaf{636}\HistoricalHead{237}{R}{THEORETICAL ASTRONOMY. GENERAL PERTURBATIONS OF PALLAS.}
\noindent the argument \(M\) one will divide the circumference into a greater number of sections than for \(M'\); the expansion in this latter argument recedes into the background altogether.

The expansion of the mutual distance of the two planets in multiples of \(M'-M\) likewise contains the powers of both eccentricities, but in addition its terms decrease with the powers of the quantity \(\alpha\), where \(\alpha=\frac{a}{a'}\) is the \textls[120]{ratio} of the two semimajor axes, and this latter expansion must therefore likewise be continued much further than that in \(M'\). \textsc{Gauss} had already occupied himself with it in particular in his earlier investigations, in connection with his work on the arithmetic-geometric \textls[120]{mean}, as has been discussed above. In the perturbations of Ceres he still carried it out essentially by the analytic method. Thus the expansions in \(M\) and \(M'-M\) are the important ones, and for this reason he probably chose these two arguments; for with this arrangement the largest terms precede the smaller ones. In his first computation of the general perturbations of Pallas \textsc{Gauss} divided the circumference into 12 parts for \(M\) and into 48 for \(M'-M\), whereby on the whole the 5th powers of the eccentricity and the 23rd powers of \(\alpha\) are taken into account. For a survey of the details of the computation, in particular of the combining of the cosine and sine terms into a single term, a reference to Werke VII will suffice; the results for the perturbations are likewise to be found there, as are the \textls[120]{comparison} with the oppositions and the \textls[120]{correction} of the elements; the latter, to be sure, incomplete, since only little about it was found in the posthumous papers.

\bigskip\bigskip
\begin{center}4.\quad\textls[120]{Second computation of the general perturbations of Pallas.}\end{center}

The second computation of the general perturbations is even more extensive than the first, since here \textsc{Gauss} divides the circumference into 24 parts for \(M\), thus taking into account even the 11th powers of \(e\). The differential equations for the elements are not essentially changed. The final expressions for the perturbations differ in form from those of the first computation in that \textsc{Gauss} here introduced everywhere in the arguments the mean longitudes instead of the mean anomalies and chose the constants in the arguments in such a way
\clearpage\SourceLeaf{637}\HistoricalHead{238}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent that all terms receive a positive sign. The differences between the numerical results of the two computations are small, and here a reference to Werke VII and to S. 207—208 above will suffice.

\bigskip\Needspace{4\baselineskip}
\noindent 5. \textls[120]{The largest equations in the perturbations of Pallas. Libration.}

If \(E\) is any one of the osculating orbital elements of the perturbed planet, then, after the expansion of the disturbing function and of the quantities depending on it, one obtains, as is well known, equations of the form:

\par\noindent\hspace*{2em}\makebox[0pt][l]{91)}\hfill\(\displaystyle \frac{dE}{dt}=\sum\limits_{m}\sum\limits_{m'}a_{m\,.\,m'}\sin\,(m'L'-mL+A_{m\,.\,m'}),\)\hfill\null\par

\noindent where, if the perturbations of higher order are neglected, \(a_{m\,.\,m'}\) and \(A_{m\,.\,m'}\) are constants and\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{\begin{tabular}[t]{@{}r@{\;}c@{\;}l@{}}\(L'\) & \(=\) & Mean longitude of Jupiter,\\ \(L\) & \(=\) & Mean longitude of Pallas,\\ \(n'\) & \(=\) & constant mean daily motion of Jupiter,\\ \(n\) & \(=\) & osculating mean daily motion of Pallas.\\ \(\varepsilon',\,\varepsilon\) & \(=\) & Values of \(L'\) and \(L\) for \(t=0\).\end{tabular}}\endgroup

\par\noindent\hspace*{2em}\makebox[0pt][l]{92)}\hfill\(\displaystyle \begin{aligned}L'&=n't+\varepsilon',\\ L&=\int\limits_{0}^{t}n\,dt+\varepsilon\end{aligned}\)\hfill\null\par

\noindent holds. By integration one finds, if one regards \(n\) as constant, which corresponds to neglecting the perturbations of higher order:

\par\noindent\hspace*{2em}\makebox[0pt][l]{93)}\hfill\(\displaystyle \begin{aligned}E&=E_0+\delta E,\\ \delta E&=a_{0.0}\,t-\sum\tfrac{a_{m\cdot m'}}{m'n'-mn}\cos\,(m'L'-mL+A_{m.m'}).\end{aligned}\)\hfill\null\par

\noindent \(E_0\) denotes the mean value of the element and \(\delta E\) its perturbations; \(a_{0.0}\,t\) is the secular perturbation term. The size of the periodic perturbation terms depends on the divisor \(m'n'-mn\), and indeed in the case of Pallas the largest perturbation term that occurs has the argument \(5\,L'-2\,L\); five times the mean motion of Jupiter minus twice that of Pallas \(=5\,n'-2\,n\) amounts to only about \(42''\).

\textsc{Gauss} designates the corresponding terms, together with those depending on the double and triple argument (\(10\,L'-4\,L\) and \(15\,L'-6\,L\)),
\clearpage\SourceLeaf{638}\HistoricalHead{239}{R}{THEORETICAL ASTRONOMY. PERTURBATIONS OF PALLAS. LIBRATION.}
\noindent in the longitude as the \textls[120]{great equation}\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VII, 1906, S. 559.}\endgroup. Although in determining the perturbations themselves he takes into account only the first power of the disturbing mass, for the determination of the amounts of the perturbations for the individual epochs he computes the mean longitude of Pallas including this great equation, and so here takes account of the higher powers of the perturbations; also for the computation of the mean longitude of Jupiter he uses the great equation of that planet according to the tables of \textsc{Bouvard}\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Ibid., S. 559---560.}\endgroup.

But particular attention was aroused by \textsc{Gauss}'s announcement of his discovery that the mean motions of Jupiter and Pallas stood in the rational ratio 7 : 18, »which is always restored \textls[120]{exactly} by the action of Jupiter, like the rotation period of our moon«. So he writes to \textsc{Bessel}\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Ibid., S. 421. --- Cf. also the letter to \textsc{Olbers} of 20 March 1812, Werke XII, S. 236.}\endgroup{} on 5 May 1812, when he had just begun his second computation of the general perturbations\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Cf. above S. 206.}\endgroup.

Records of how \textsc{Gauss} originally made the discovery do not exist; but after a long search two small slips of paper were found in the posthumous papers which date from the time of the completion of the second computation of the general perturbations and on which there are some numerical computations concerning the libration term; these are printed in Werke VII, S. 558---559 with the necessary supplements. In Article [24] of the \textit{Exposition}\begingroup\GaussNewcommand{\thefootnote}{5)}\footnote{Werke VII, S. 468.}\endgroup, which likewise originated later, \textsc{Gauss} speaks of the case of a rational ratio of the mean motions; he says that in this case a term proportional to the square of the time arises in \(\int n\,dt\) (that is, in the mean longitude), which however takes on a periodic form if one takes into account the higher powers of the disturbing mass, and he adds that this case actually occurs with Pallas. The content of the slips mentioned and the detailed execution of the second computation of the general perturbations provide the explanation for this. The following is to be remarked about it:

When \textsc{Gauss} wrote those letters to \textsc{Bessel} and \textsc{Olbers}, he did not yet know the numerical values of the constants of the libration term on which the computation
\clearpage\SourceLeaf{639}\HistoricalHead{240}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent on the slips is based; rather, he found these only from the extended expansion of the disturbing function in the second computation in high summer 1812\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Between 20 July and 10 August, cf. Werke VII, 1906, S. 608.}\endgroup. One must therefore conjectur\textsuperscript{e} that at first he examined only the integration divisors \(m'n'-mn\) numerically.

If \(n_0\) and \(\varepsilon_0\) denote mean values of \(n\) and \(\varepsilon\), then
\[
L=n_0t+\varepsilon_0+\int\delta n\,dt+\delta\varepsilon.
\]
\indent The integral \(\int\delta n\,dt\) contains no term proportional to the time; but in order to determine the secular part of \(\delta\varepsilon\) from the results of the first perturbation computation, one has\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Werke VII, 1906, S. 526, 519, 521.}\endgroup
\[
\begin{array}{@{}l@{}r@{}}
\text{secular part of }\delta\varepsilon-(1-\cos i)\,\delta\Node-(1-\cos\varphi)\{\delta\tilde{\omega}-(1-\cos i)\,\delta\Node\} & {}=-0\overset{\prime\prime}{,}04183\\
\qquad\text{»}\qquad\quad\text{»}\qquad\text{»}\quad\ \delta\Node & {}=-0{,}09645\\
\qquad\text{»}\qquad\quad\text{»}\qquad\text{»}\quad\ \delta\tilde{\omega}-(1-\cos i)\,\delta\Node & {}=-0{,}01310
\end{array}
\]
\noindent and from this there results
\[
\text{secular part of }\delta\varepsilon=-0\overset{\prime\prime}{,}0593.
\]
\noindent Since \(n_0=769\overset{\prime\prime}{,}2443\)\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Ibid., S. 527.}\endgroup{} had been found, the secular part of \(L\) becomes equal to \((769\overset{\prime\prime}{,}2443-0\overset{\prime\prime}{,}0593)\,t\), hence the instantaneous mean motion equal to \(769\overset{\prime\prime}{,}1850\); \textsc{Gauss}\begingroup\GaussNewcommand{\thefootnote}{4)}\footnote{Ibid., S. 508.}\endgroup{} had adopted the tropical mean motion of Jupiter, following \textsc{Laplace}, as \(299\overset{\prime\prime}{,}2650\), and with the value of the daily precession of \(0\overset{\prime\prime}{,}13717\), likewise used by \textsc{Gauss}, there follows from this the sidereal mean motion of Jupiter as \(299\overset{\prime\prime}{,}1278\). In order to find the smallest divisors, one can convert the ratio of the mean motions \(\frac{n'}{n}=\frac{299\overset{\prime\prime}{,}1278}{769\overset{\prime\prime}{,}1850}\) into a continued fraction and obtains it equal to
\[
\cfrac[l]{1}{2+\cfrac[l]{1}{1+\cfrac[l]{1}{1+\cfrac[l]{1}{3+\cfrac[l]{1}{7913+\cdots}}}}}
\]
\noindent The approximate values are
\[
\tfrac{1}{2};\ \tfrac{1}{3};\ \tfrac{2}{5};\ \tfrac{7}{18}\ \text{etc.}
\]
\clearpage\SourceLeaf{640}\HistoricalHead{241}{R}{THEORETICAL ASTRONOMY. PERTURBATIONS OF PALLAS. LIBRATION.}\HistoricalFoot{XI\,2 Abh.\ 3.}{31}
Here, besides the convergent \(\frac{2}{5}\), which gives rise to the so-called great inequality, the next one, of the amount \(\frac{7}{18}\), stands out quite particularly; it represents the fraction almost exactly, since the following term of the continued fraction is unusually large; in fact:
\begin{align*}
\frac{18}{7}\text{ times the motion of Jupiter} &= 769\overset{\prime\prime}{,}1857\\
\text{motion of Pallas} &= 769\overset{\prime\prime}{,}1850.
\end{align*}
The divisor \(18n'-7n\) thus came out vanishingly small, and \textsc{Gauss} may well have carried out the analytical investigation of this case in a way similar to that of \textsc{Laplace} in considering the libration of Jupiter's satellites.

According to Werke VII, 1906, S. 542, in the notation used there,
\[
\frac{dn}{dt}=3n^2aeT\sin(v-\pi)+\frac{3n^2b^2}{r^2}V.
\]
\noindent Let the expansion of the right-hand expression in the form 91) contain the critical term
\par\noindent\hspace*{2em}94)\hfill\(\displaystyle n^2a\sin(m'L'-mL+A_{m.m'})\)\hfill\hphantom{94)}\hspace*{2em}\par
\noindent where in our case \(m'=18\), \(m=7\). \ If one puts
\par\noindent\hspace*{2em}95)\hfill\(\displaystyle u=m'L'-mL+A_{m.m'}\)\hfill\hphantom{95)}\hspace*{2em}\par
\noindent and considers that
\[
\frac{dL}{dt}=n+\frac{d\varepsilon}{dt},\qquad\frac{dL'}{dt}=n',
\]
\noindent then
\par\noindent\hspace*{2em}96)\hfill\(\displaystyle \frac{du}{dt}=m'n'-mn-m\frac{d\varepsilon}{dt}\)\hfill\hphantom{96)}\hspace*{2em}\par
\noindent and
\par\noindent\hspace*{2em}96)\hfill\(\displaystyle \frac{d^2u}{dt^2}=-mn^2a\sin u+P,\)\hfill\hphantom{96)}\hspace*{2em}\par
\noindent where \(P\) contains only less important periodic terms. \ If one neglects \(P\) and assumes the factor \(n^2\) to be constant, the latter equation can be discussed exactly like the pendulum equation, namely under the assumption of an attracting or a repelling gravity, according as \(a\) is positive or negative; one obtains
\par\noindent\hspace*{2em}98)\hfill\(\displaystyle \left(\frac{du}{n\,dt}\right)^2=C+2ma\cos u.\)\hfill\hphantom{98)}\hspace*{2em}\par
The individual cases of the motion of \(u\) may be listed here,
\clearpage\SourceLeaf{641}\HistoricalHead{242}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent since a really complete account can hardly be found in the literature. If
\[
1.\ \ C<-2m|a|,
\]
\noindent then no real motion takes place. If
\[
2.\quad -2m|a|<C<0,
\]
\noindent then \(u\) oscillates periodically with the amplitude \(\pm\,\mathrm{arc\,cos}\,\frac{C}{2m|a|}\), and indeed about the stable position of rest \(u=0\) or \(\pi\), according as \(a\) is positive or negative; the amplitude, taken in absolute value, is smaller than \(\frac{\pi}{2}\). If
\[
3.\quad 0<C<2m|a|,
\]
\noindent then \(u\) oscillates in the same way with the amplitude
\[
\pm\,\mathrm{arc\,cos}\Big(-\frac{C}{2m|a|}\Big),
\]
\noindent which, taken in absolute value, is greater than \(\frac{\pi}{2}\). Finally, if
\[
4.\quad C>2m|a|,
\]
\noindent then \(\frac{du}{dt}\) can never vanish; the case of the pendulum swinging fully around occurs, and indeed in the one or the other direction, according to the sign of the initial value of \(\frac{du}{dt}\).

In addition the following special cases hold:
\[
\mathrm{a.}\quad C=-2m|a|;
\]
\noindent stable position of rest at \(u=0\) or \(\pi\), according as \(a\) is positive or negative.
\[
\mathrm{b.}\quad C=0;
\]
\noindent periodic oscillation of \(u\) with the amplitude \(\pm\frac{\pi}{2}\).
\[
\mathrm{c.}\quad C=2m|a|;
\]
\noindent in this case
\[
\begin{array}{@{}l@{\qquad\qquad}l@{\;}l}
\text{for positive } a\text{:} & \mathrm{tg}\Big(45^0+\dfrac{u}{4}\Big) & =e^{\pm\sqrt{ma}\,.\,n(t-t_0)},\\[2ex]
\text{for negative } a\text{:} & \mathrm{tg}\,\dfrac{u}{4} & =e^{\pm\sqrt{m|a|}\,.\,n(t-t_0)}.
\end{array}
\]
\noindent The motion here is doubly asymptotic; \(u\) approaches the unstable position of rest (\(u=\pi\) if \(a\) is positive, \(u=0\) if \(a\) is negative) for \(t=\pm\infty\), thus without
\clearpage\SourceLeaf{642}\HistoricalHead{243}{R}{THEORETICAL ASTRONOMY. PERTURBATIONS OF PALLAS. LIBRATION.}\HistoricalFoot{}{31*}
\noindent reaching it in a finite time. Here, however, for \(\lim e^{\pm t_0}=0\) the still narrower special case occurs that \(u\) remains permanently in the unstable position of rest.

Since to a very close approximation
\[
\frac{du}{dt}=m'n'-mn,
\]
\noindent it can be concluded from the above continued-fraction expansion that \(\frac{du}{dt}\) does in fact vanish here, that \(u\) is periodic, and that the rational ratio \(\frac{n'}{n}=\frac{m}{m'}\) is restored again and again.

In cases 2. and 3., \(m'\frac{n'}{n}-m\) oscillates between the limits \(\pm\sqrt{C+2m|\alpha|}\); in case 4., on the other hand, either between \(+\sqrt{C\pm2m|\alpha|}\) or between \(-\sqrt{C\pm2m|\alpha|}\). Since \(\alpha\) is extremely small, the changes of \(n\) are also very small.

The discussion of equation 98) rests on various neglects and is therefore not rigorous. The variability of \(n^2\) can, still leaving \(P\) aside, be taken into account without difficulty. One then has the equations
\[
\frac{du}{dt}=m'n'-mn,\qquad\frac{dn}{dt}=n^2\alpha\sin u,
\]
\noindent to be discussed. If one puts
\[
n=\frac{n_0}{1-v}\quad\text{and}\quad mn_0=m'n',
\]
\noindent then
\[
\frac{du}{dt}=-m'n'\frac{v}{1-v},\qquad\frac{dv}{dt}=n_0\alpha\sin u.
\]
\noindent These equations have the canonical form:
\[
\text{99)}\hspace{4em}\begin{aligned}\frac{du}{dt}&=\phantom{-}\frac{\partial H}{\partial v}\\[2pt]\frac{dv}{dt}&=-\frac{\partial H}{\partial u}\end{aligned}\hspace{2em}H=n_0\alpha\cos u+m'n'(v+\log\,(1-v)).
\]
\noindent An integral of these equations is
\[
\text{100)}\hspace{12em}H=c.\hspace{14em}
\]
The quantity \(\frac{du}{dt}\) vanishes only for \(v=0\), i.e.\ according to 100) for \(n_0\alpha\cos u=c\), or for
\[
u=\pm\,\mathrm{arc\,cos}\,\frac{c}{n_0\alpha}.
\]
\clearpage\SourceLeaf{643}\HistoricalHead{244}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent If \(c>n_0|a|\), then \(\frac{du}{dt}\) never vanishes, corresponding to case 4. above. If \(|c|<n_0|a|\), then \(u\) oscillates periodically, as in cases 2. and 3., provided that \(\frac{dv}{dt}\) does not vanish at the same time. \(\frac{du}{dt}\) and \(\frac{dv}{dt}\) can vanish simultaneously only if \(c=\pm n_0|a|\). For this special value of \(c\) the special cases a. and c. occur: if \(u=0\) or \(\pi\), it remains permanently constant (case a.); if \(u\) is not equal to one of these values, the doubly asymptotic case under c. occurs.

This investigation can be extended further insofar as the terms of \(P\) whose arguments are multiples of \(u\) can be taken into account in 97) without difficulty. One would then obtain equations of the form 99) in which
\[
H=n_0\sum\tfrac{a_i}{i}\cos iu+m'n'(v+\log(1-v))=c
\]
\noindent would hold. The investigation would then come down to the determination of the real roots of the equation
\[
n_0\sum\tfrac{a_i}{i}\cos iu-c=0
\]
\noindent If the \(a_i\) converge strongly enough, this equation will have only the roots \(u=0\) and \(\pi\), and the results will be essentially the same as those above. That this case occurs is to be expected for Pallas, where \(m\) and \(m'\) are relatively large numbers. The case may be different if these numbers are small, if the mean motions are, say, in the ratio \(\frac{m}{m'}=\tfrac{1}{2}\), \(\tfrac{1}{3}\) or \(\tfrac{2}{3}\).

If one wished to take into account further terms in \(P\) as well as the fact that the quantities \(a_{m.m'}\) and \(A_{m.m'}\) in the expressions 91) are, strictly speaking, not constant, the investigations become more difficult\begingroup\GaussNewcommand{\thefootnote}{1}\footnotemark\GaussNewcommand{\thefootnote}{1)}\footnotetext{We refer to \textsc{Charlier}, \textit{Mechanik des Himmels,} Leipzig, Vol. II, 1907, Section 11, \S~4---6, second revised edition 1927.}\endgroup).

After \textsc{Gauss} had found, through his second computation of the general perturbations, the numerical values of the coefficients \(a\) and \(A\), he was able to compute the limits between which \(n\) fluctuates, as well as the length of the period, albeit only very uncertainly. On the first of the slips mentioned above there stand, besides the numerical computation for the quantities \(18L'-7L\) and \(C\), the equations:
\clearpage\SourceLeaf{644}\HistoricalHead{245}{R}{THEORETICAL ASTRONOMY. PERTURBATIONS OF PALLAS. LIBRATION.}%
\providecommand{\Pallas}{\text{\GaussSignCode{26B4}}}%
\providecommand{\Jupiter}{\text{\GaussSignCode{2643}}}%
\providecommand{\BarlessRoot}{\left\delimiter"270370}%
\[
\begin{aligned}
\text{»}\frac{d^2\Pallas}{dt^2} &= \quad 0\overset{\prime\prime}{,}02955\sin(18\Jupiter-7\Pallas+198^0\,39'\,8''),\\
\frac{d^2\Pallas}{dt^2} &= \quad 0\overset{\prime\prime}{,}02955\sin u\,[=a\sin u],\\
\frac{d^2u}{dt^2} &= -0\overset{\prime\prime}{,}20685\sin u\,[=-7a\sin u],\\
\left(\frac{du}{dt}\right)^2 &= C+0\overset{\prime\prime}{,}4137\cos u\,[=C+14a\cos u],\\
dt &= \frac{du}{\surd(-0{,}00000159+0{,}00000200\cos u)}\text{«.}
\end{aligned}
\]
On the second slip the notes read (apart from the numerical computations mentioned on the following page):
{\footnotesize \begin{alignat*}{2}
&& \text{»}\frac{d^2\Pallas}{dt^2} &= a\sin(18\Jupiter-7\Pallas+A),\\
\text{101)}\quad && \frac{d^2u}{dt^2} &= -7a\sin u,\qquad \frac{18\,d\Jupiter}{dt}=7+\mu,\\
\text{102)}\quad && \left(\frac{du}{dt}\right)^2 &= C+14a\cos u=(14a+C)\cos^2\psi,\\
\text{103)}\quad && C &= \mu^2-14a\cos U,\\
&& \cos u &= 1-2\sin^2\tfrac{1}{2}u,\\
&& \left(\frac{du}{dt}\right)^2 &= C+14a-28a\sin^2\frac{1}{2}u=(C+14a)\left(1-\frac{28\alpha}{C+14\alpha}\sin^2\frac{1}{2}u\right),\\
&& \BarlessRoot\frac{28\alpha}{C+14\alpha}\right.\cdot\sin\frac{1}{2}u &= \sin\psi,\\
&& \BarlessRoot\frac{7\alpha}{C+14\alpha}\right.\cdot\cos\frac{1}{2}u\,.\,du &= \cos\psi\,.\,d\psi,\\
&& \frac{du}{dt} &= \cos\psi\,.\surd(C+14a),\\
&& \frac{d\psi}{dt} &= \surd7a\,.\BarlessRoot\left(1-\frac{C+14\alpha}{28\alpha}\sin^2\psi\right)\right.,\\
\text{104)}\quad && &\qquad \frac{d\psi}{\BarlessRoot\left(7\alpha-\dfrac{C+14\alpha}{4}\sin^2\psi\right)\right.},\quad \frac{1}{M(\surd7\alpha,\ \surd(7\alpha\cos^2\tfrac{1}{2}U-\tfrac{1}{4}\mu^2))},\\
\text{105)}\quad && \text{Maximum of }\frac{du}{dt} &= \surd(28a\sin^2\tfrac{1}{2}U+\mu^2)\text{.«}
\end{alignat*}}
Equations 101) and 102) correspond to equations 97) and 98); \textsc{Gauss} always writes \(dt\) for short instead of \(n\,dt\). By equation 103) he computes \(C\) on the first slip; \(\mu\) and \(U\) denote the initial values, to be determined from the observations, of \(\frac{du}{n\,dt}-18\frac{n'}{n}-7\) and \(u=18L'-7L+A\).
\clearpage\SourceLeaf{645}\HistoricalHead{246}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
From the values
\[
\begin{aligned}
n'&=299\overset{\prime\prime}{,}12817,\\
n&=769\overset{\prime\prime}{,}16512,
\end{aligned}
\]
\noindent which \textsc{Gauss} took as the basis of his second computation\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VII, 1906, S. 529.}\endgroup, there results
\[
\log\mu=6{,}2936-10,
\]
\noindent where the last place is already uncertain by a few units. The value given by \textsc{Gauss} (6,29314) contains one place more and would correspond exactly to the value \(7n=5384\overset{\prime\prime}{,}15600\) or \(n=769\overset{\prime\prime}{,}165143\).

In the computation of \(U\) \textsc{Gauss} apparently committed an oversight. For according to Werke VII, 1906, S. 557, there follows the critical term
\[
\frac{du}{n^{\SourceUncertain{2}{3}}dt}=+0\overset{\prime\prime}{,}012\cos(18M'-7M)-0\overset{\prime\prime}{,}027\sin(18M'-7M)
\]
\noindent or, combining the two parts:
\[
\frac{du}{n^2dt}=0\overset{\prime\prime}{,}02955\sin(18M'-7M+156^0\,2'\,14'').
\]
\noindent The coefficient \(a=0\overset{\prime\prime}{,}02955\) agrees exactly with \textsc{Gauss}'s value above. But if one sets, likewise with the values of Werke VII, 1906, S. 529,
\[
\begin{aligned}
M'&=L'-\pi'=L'-\phantom{1}11^0\,17'\,\phantom{5}5\overset{\prime\prime}{,}4\\
M&=L\phantom{'}-\pi\phantom{'}=L\phantom{'}-121^0\,\phantom{1}8'\,54\overset{\prime\prime}{,}5
\end{aligned}
\qquad18\pi'-7\pi=75^0\,5'\,16'',
\]
\noindent one obtains
\[
\frac{du}{n^2dt}=0\overset{\prime\prime}{,}02955\sin(18L'-7L+80^0\,56'\,58''),
\]
\noindent incidentally in full agreement with the value computed by \textsc{Gauss}, Werke VII, 1906, S. 557 (term in \(\int ndt\)). Thus \(A=80^0\,56'\,58''\), whereas \textsc{Gauss} on the slips computed with the value \(A=198^0\,39'\,8''\). For the computation of \(U\) he sets \(18L'-7L=125^0\,36'\,49''\), a value that is very uncertain but agrees approximately with the values recomputed for various epochs. With this he finds\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{In Werke VII, 1906, S. 608, there stands by mistake \(\log C=4{,}26300\) instead of \(4{,}20126n\).}\endgroup
\[
U=324^0\,15'\,57'',\qquad\log C=4{,}20126n-10,
\]
\noindent whereas with the correct value of \(A\) one obtains:
\[
U=206^0\,33'\,46'',\qquad\log C=4{,}26300-10.
\]
\clearpage\SourceLeaf{646}\HistoricalHead{247}{R}{THEORETICAL ASTRONOMY. PERTURBATIONS OF PALLAS BY MARS.}
\noindent Thus in any case \(C<14a\) and the change of \(u\) is periodic. Equation 104) gives the period of the libration and equation 105) gives the limits between which \(n\) fluctuates. The computation of both quantities stands on the second slip beside the formulas. One finds the period to be 1894 revolutions of Pallas \(=\) 737 revolutions of Jupiter, whereas \textsc{Gauss}, according to his numbers, gives: 1026,17 revolutions of Pallas \(=\) 399,07 revolutions of Jupiter.

In the computation of expression 105), \(\frac{1}{4}\mu^2\) has been put on the slip by mistake instead of \(\mu^2\), with which \textsc{Gauss} found the limits of \(n\) to be
\[
\frac{18}{7}n'\pm0\overset{\prime\prime}{,}06838
\]
\noindent\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. Werke VII, 1906, S. 559 and 608.}\endgroup. The correct computation gives:
\[
\text{for }n\text{: }\frac{18}{7}n'\pm0\overset{\prime\prime}{,}2153,\qquad\text{for }u\text{: }\pm156^0
\]
\noindent and with \textsc{Gauss}'s numbers:
\[
\text{for }n\text{: }\frac{18}{7}n'\pm0\overset{\prime\prime}{,}0722,\qquad\text{for }u\text{: }\pm37^0\,35'.
\]

\textsc{Gauss} may have made the computation on the slips only cursorily and attached less importance to it, since the foundations are quite uncertain; this probably also explains why he did not check his numbers. The investigation now gave him the basis for his assertion, set forth in the manuscript \textit{Exposition d'une nouvelle méthode} etc.\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Ibid., S. 468.}\endgroup{}, that the secular terms in \(n\) which arise with a rational ratio of \(n\) and \(n'\) take on the periodic form when the higher powers of the perturbing mass are taken into account. For practical computation he recommends retaining the secular term in \(n\), i.e. expanding the libration term in powers of \(t\), and he himself also proceeds accordingly\begingroup\GaussNewcommand{\thefootnote}{3)}\footnote{Ibid., S. 557.}\endgroup.

\bigskip
\begin{center}6.\quad\textls[120]{Tables for the Jupiter perturbations of Pallas.}\end{center}

According to S. 208 the total number of perturbation terms amounts to 824, and in the computation of a single place of Pallas, according to the expressions Werke VII, 1906, S. 543—556, all these terms would have to be computed,
\clearpage\SourceLeaf{647}\HistoricalHead{248}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent whereby the mere formation of the arguments would easily exceed the patience of a single person. \textsc{Gauss} therefore designed the tables printed in Werke VII, 1906, S. 572 to 577, which were found complete, together with the associated computations, in the posthumous papers. He divides the periodic terms according to their arguments into 13 groups and represents each group as a function of the difference \(L'-L\) of the mean longitudes of Pallas and Jupiter. With this quantity as argument, the numbers for computing the sum of an entire such group can be taken directly from the tables. The computation of the tables, in which besides \textsc{Encke} also \textsc{Westphal} took a prominent part, was completed in somewhat more than one year.

\bigskip\bigskip
\begin{center}7.\ \textls[120]{Perturbations of Pallas by Mars.}\end{center}

Of the Mars perturbations \textsc{Gauss} completed the computation only of the perturbations of the semimajor axis, those of the first part \(\delta\!\int n\,dt\) of the epoch, and those of the eccentricity, and in doing so he again used essentially the same method as for the Jupiter and Saturn perturbations. The not considerable work of computing the remaining elements was left undone.

On the other hand, however, notes are found in the posthumous papers according to which \textsc{Gauss} attempted to apply another, novel method for expanding the components of the perturbing forces, which may be described roughly as follows. The expressions \(\frac{x'-x}{\rho^3}\), \(\frac{y'-y}{\rho^3}\), \(\frac{z'-z}{\rho^3}\) are to be expanded in multiples of the mean anomalies \(M\) (Pallas) and \(M'\) (Mars). Since not only the eccentricity of Pallas but also that of Mars is considerable, and since the ratio of the two semimajor axes \(\frac{a'}{a}\) is not small either, the trigonometric series in all three multiples of \(M\), \(M'\), \(M-M'\) and in all three parameters \(\left(e,\ e'\text{ and }\frac{a'}{a}\right)\) converge rather weakly, and one must here renounce the advantage of putting the expansion in \(e'\) in the last place, as was explained above, S. 236--237, on the occasion of the Jupiter perturbations; rather, the expansion in the multiples of all three arguments \(M\), \(M'\) and \(M'-M\) would have to be treated on an equal footing, and for this the purely interpolatory method used for the Jupiter perturbations does not suffice, since it permits only two arguments to be taken into account.
\clearpage\SourceLeaf{648}\HistoricalHead{249}{R}{THEORETICAL ASTRONOMY. PERTURBATIONS OF PALLAS BY MARS.}\HistoricalFoot{XI\,2 Abh.\ 3.}{32}
To take account of this circumstance, \textsc{Gauss} seems to have applied, or at least attempted, a mixed method of expansion, partly interpolatory, partly analytic. He divides the circumference for the argument \(M\) into 24 parts and accordingly carries out the expansion in the argument \(M'\) for the individual values \(M=0,\ 15^0,\ 30^0,\ \ldots\ 345^0\); in this expansion he undertakes the following considerations.

For the distance of Pallas from Mars the formula\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{The similar formula \(\rho^2=(A-a\cos E')^2+(B-b\sin E')^2+C^2\) is used by \textsc{Gauss} in the \textit{Determinatio attractionis} etc., Werke III, S. 334.}\endgroup
\[
\rho^2=A+B\cos(E'-C)+D\cos^2E'
\]
\noindent can be derived, where \(E'\) is the eccentric anomaly of Mars and \(A\), \(B\), \(C\), \(D\) are functions of the eccentric as well as of the mean anomaly of Pallas, and therefore have definite numerical values for each \(M\)-value; the expression for \(\rho^2\) can be decomposed into factors:
\[
\tfrac{\rho^2}{D}=\{\mathrm{M}-\cos(E'-\varphi)\}\{\mathrm{N}-\cos(E'+\varphi)\},
\]
\noindent where M, N, \(\varphi\) are to be computed from \(A\), \(B\), \(C\), \(D\)\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{See Werke VII, 1906, S. 595.}\endgroup. With this one has:
\[
\frac{x'-x}{\rho^3}=\frac{x'-x}{D^{\frac{3}{2}}[\mathrm{M}-\cos(E'-\varphi)]^{\frac{3}{2}}[\mathrm{N}-\cos(E'+\varphi)]^{\frac{3}{2}}}.
\]
\noindent\textsc{Gauss} now considers the roots of the equation \(\rho^2=0\), in particular
\[
\mathrm{M}-\cos(E'-\varphi)=0.
\]
\noindent The roots of this equation there, since \(\mathrm{M}>1\),
\[
E'=\varphi+k\pi+ix,
\]
\noindent where \(k\) denotes a positive or negative integer or zero, and where
\[
e^x=\mathrm{M}\pm\sqrt{\mathrm{M}^2-1}
\]
\noindent holds.

The corresponding value of \(M'\) results from \textsc{Kepler}'s equation
\[
M'=E'-e'\sin E'=E'-e'\sin\varphi\cos(E'-\varphi)-e'\cos\varphi\sin(E'-\varphi)
\]
\noindent or, if
\[
\cos(E'-\varphi)=\mathrm{M}=\tfrac{1}{\sin\zeta},
\]
\noindent and hence
\[
\sin(E'-\varphi)=i\operatorname{ctg}\zeta
\]
\clearpage\SourceLeaf{649}\HistoricalHead{250}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent are put:
\[
M'=E'-\frac{e'\sin\varphi}{\sin\zeta}\SourceUncertain{-}{+}ie'\cos\varphi\,.\,\mathrm{ctg}\,\zeta.
\]
\noindent If one now puts
\[
\varphi'=\varphi-\frac{e'\sin\varphi}{\sin\zeta}
\]
\noindent and for brevity
\[
y=e'\cos\varphi\,.\,\mathrm{ctg}\,\zeta,
\]
\noindent then
\[
M'-\varphi'=E'-\varphi-iy,
\]
\noindent hence
\begin{align*}
\cos(M'-\varphi')&=\tfrac{1}{2}e^{y}\{\cos(E'-\varphi)+i\sin(E'-\varphi)\}\\
&\quad+\tfrac{1}{2}e^{-y}\{\cos(E'-\varphi)-i\sin(E'-\varphi)\}\\
&=\tfrac{1}{2}e^{y}\,\mathrm{tg}\,\tfrac{1}{2}\zeta+\tfrac{1}{2}e^{-y}\,\mathrm{ctg}\,\tfrac{1}{2}\zeta.
\end{align*}
\noindent If one further puts
\[
e^{y}\,\mathrm{tg}\,\tfrac{1}{2}\zeta=\mathrm{tg}\,\tfrac{1}{2}\zeta',
\]
\noindent then finally
\[
\cos(M'-\varphi')=\frac{1}{\sin\zeta'}.
\]
\noindent The two equations
\[
\cos(E'-\varphi)-\mathrm{M}=\cos(E'-\varphi)-\frac{1}{\sin\zeta}=0
\]
\noindent and
\[
\cos(M'-\varphi')-\frac{1}{\sin\zeta'}=0
\]
\noindent are therefore satisfied by the same values of \(M'\). Hence one has
\[
\mathrm{M}-\cos(E'-\varphi)=c\left\{\frac{1}{\sin\zeta'}-\cos(M'-\varphi')\right\},
\]
\noindent and, if
\[
\lambda=\left\{\frac{1}{\sin\zeta'}-\cos(M'-\varphi')\right\}^{\frac{3}{2}}
\]
\noindent is put,
\[
\frac{x'-x}{\rho^{3}}=\frac{x'-x}{c^{\frac{3}{2}}D^{\frac{3}{2}}(\mathrm{N}-\cos(E'+\varphi))^{\frac{3}{2}}}\cdot\frac{1}{\lambda}=\frac{(x'-x)\lambda}{\rho^{3}}\cdot\frac{1}{\lambda}.
\]
This quantity is thus decomposed into two factors, and from the first factor \(\frac{(x'-x)\lambda}{\rho^{3}}\) the unfavorable convergence caused by the quantity \((\mathrm{M}-\cos(E'-\varphi))^{-\frac{3}{2}}\) has disappeared. This first factor can therefore be expanded by the method of interpolation in multiples of \(M'\) without one's needing to compute very many terms, and without one's needing to divide the circumference into all too many parts. In return, it is true, the second factor \(\frac{1}{\lambda}\)
\clearpage\SourceLeaf{650}\HistoricalHead{251}{R}{THEORETICAL ASTRONOMY. PERTURBATIONS OF PALLAS BY MARS.}\HistoricalFoot{}{32*}
\noindent will have to be expanded with a larger number of terms taken into account\SourceUncertain{,}{;} this factor, however, can easily be expanded as far as desired, since it is here nothing other than the expansion, so frequently considered by \textsc{Gauss}, of the expression
\[
(\alpha-\beta\cos\psi)^{-\frac{3}{2}}
\]
\noindent that is in question.

One could probably also factor out the second factor \((\mathrm{N}-\cos\,(E'+\varphi))^{-\frac{3}{2}}\) in the same way; but \textsc{Gauss} did not pursue this second procedure any further at all, because the saving in computational labor does not, after all, seem to be very great. Presumably he chose the factor \((\mathrm{M}-\cos\,(E'-\varphi))^{-\frac{3}{2}}\) because the function \(\mathrm{M}-\cos\,(E'-\varphi)\) has the zero lying nearest to the real axis in the complex \(M'\)-plane. The corresponding root \(M'\) has the smallest imaginary part; its real part is \(\varphi'\), and one may assume that the expansion in \(M'-\varphi'\) is the one on the real axis that converges most weakly.

\textsc{Gauss}'s device thus consists in multiplying a function whose expansion converges weakly by a factor that strengthens the convergence. The product is then expanded by the method of interpolation. The expansion of the reciprocal factor, by which one must afterwards multiply again, will indeed converge weakly; but one can choose the factor in such a way that its expansion can easily be continued far enough.

The procedure can be made clear by the analogous case of a power series expansion:

Let the function
\[
y=\tfrac{1}{f(x)}
\]
\noindent be given, where \(f(x)\) may be a polynomial and the equation
\[
f(x)=0
\]
\noindent has no real root. Let its roots be \(a_1\pm ib_1\), \(a_2\pm ib_2\), etc., so that
\[
f(x)=((x-a_1)^2+b_1^2)\,((x-a_2)^2+b_2^2)\cdots.
\]
\noindent It is required to expand \(y\) at an arbitrary point of the real axis into a power series in such a way that this series can be produced as easily as possible.
\clearpage\SourceLeaf{651}\HistoricalHead{252}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent If $b$ is the smallest of the quantities $b_1$, $b_2$, \dots\ then the convergence of the expansion of $y$, at least at the corresponding point $a$ and in its neighborhood, is limited by the zero $a+ib$. If one takes the factor
\[
\lambda=(x-a)^2+b^2
\]
\noindent out, then the expansion of $\lambda y$ converges more strongly than that of $y$. It can therefore be advantageous to expand the quantities $\lambda y$ and $\frac{1}{\lambda}$, each by itself, and to produce that of $y$ by multiplication of the two expansions. For in the expansion of $\lambda y$ one will need to take into account less high powers of $x$ than in that of $y$ and in that of $\frac{1}{\lambda}$. Now, however, the expansion of
\[
\frac{1}{\lambda}=\frac{1}{b^2}\sum_0^\infty(-1)^n\Bigl(\frac{x-a}{b}\Bigr)^{2n}
\]
\noindent is formally easier to produce than those of $y$ and $\lambda y$; thus an advantage is gained by the decomposition.

It may have been such considerations that \textsc{Gauss} pursued here. In a note of the \textit{Handbuch} 19, Be (S.~76—77)\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Werke VII, 1906, S.~599—600.}\endgroup, \textsc{Gauss} gives another method for finding the factor $\lambda$:

He brings the equation $\rho^2=0$ into the form:
\[
a+b\cos 2E'-\cos(E'+D)=0
\]
\noindent and determines its roots $E'$ in the form $E'=x+y$, where $x$ is to be real and $y$ purely imaginary; he gives the formulas for computing $x$ and $\cos y$; the latter quantity is real and greater than one. Let the corresponding value of $M'$ be $\xi_0+i\eta_0$.

If $\lambda$ is again the factor to be taken out of the expression $\frac{1}{\rho^2}$ for its expansion, then $\frac{1}{\lambda}$ is accordingly to be expanded in a series in multiples of $M'-\xi_0$; one will therefore give $\lambda$ the form:
\[
\lambda=(C-\cos(M'-\xi_0))^{\frac{3}{2}}.
\]
\noindent The constant $C$ is to be determined so that $\lambda$ vanishes simultaneously with $\rho$, hence
\[
C=\cos i\eta_0.
\]

In this connection \textsc{Gauss} also makes the following consideration:
\clearpage\SourceLeaf{652}\HistoricalHead{253}{R}{THEORETICAL ASTRONOMY. SECULAR PERTURBATIONS.}\begingroup\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
If
\[
u=a\cos(n\boldsymbol{M}'+A)\quad\text{and}\quad u'=a'\cos((n+1)\boldsymbol{M}'+A')
\]
\noindent are two successive terms of a convergent series, specifically of the expansion of \(\frac{1}{\lambda}\), then:
\[
\frac{u'}{u}=\frac{a'}{a}\,\frac{e^{i\boldsymbol{M}'-i(A-A')}+e^{-i(2n+1)\boldsymbol{M}'-i(A+A')}}{1+e^{-2in\boldsymbol{M}'-2iA}}.
\]
\noindent If one puts
\[
\boldsymbol{M}'=\xi+i\eta,
\]
\noindent then
\[
\lim_{n\to\infty}\frac{u'}{u}=\lim\frac{a'}{a}\,e^{-\eta}\{\cos(\xi-A+A')+i\sin(\xi-A+A')\}.
\]

If one makes the assumption, not expressly emphasized by \textsc{Gauss}, that \(\lim\frac{u'}{u}\) has a definite value, then this value is at most equal to one, since the series is assumed to be convergent. If one lets \(\boldsymbol{M}'\) pass into \(\boldsymbol{M}_0'=\xi_0+i\eta_0\), and if the series converges for all values of \(\boldsymbol{M}'\) up to \(\boldsymbol{M}_0\) exclusive, then \(\lim\frac{u'}{u}\) must approach one arbitrarily closely at the point \(\boldsymbol{M}_0'\); hence:
\[
\lim\frac{a'}{a}=e^{\eta_0},\quad\lim(A-A')=\xi_0.
\]

\bigskip
\begin{center}8. \textls[120]{Secular Perturbations.}\end{center}

\textsc{Gauss} published his investigations on the secular perturbations in the \textit{Determinatio attractionis} etc.\footnote{Werke III, S. 331. German translation by H. \textsc{Geppert}, \textsc{Ostwalds} Klassiker der exakten Wissenschaften, Nr. 225.}; from certain external features one may conjecture that these investigations were carried out at about the same time (1814) as the computation of the perturbations of Pallas by Mars. For in the \textit{Handbuch} Be, S. 82, where preliminary work for the \textit{Determinatio} is found, not only is the similarity of the equation for \(\rho^2\) to the one used for Pallas striking, but a numerical example is also taken there from Pallas. In the \textit{notice} of the \textit{Determinatio attractionis}\footnote{Werke III, S. 360.} of the year 1818, \textsc{Gauss} says that he »had already found these results many years ago«.

In the same place\footnote{Ibid., S. 357.} it is said: “By virtue of a theorem, perhaps not yet expressly stated by any-
\clearpage\endgroup
\clearpage\SourceLeaf{653}\HistoricalHead{254}{L}{MARTIN BRENDEL, ON THE ASTRONOMICAL WORKS OF GAUSS.}
\noindent one, but easily proved from physical astronomy, the secular variations of a planetary orbit due to the perturbation by another planet are the same whether the perturbing planet actually describes an elliptic orbit according to \textsc{Kepler}'s laws, or its mass is assumed to be distributed over the circumference of the ellipse in such measure that pieces of the ellipse which would otherwise be described in equal times receive equal shares of the whole mass: provided that the periods of revolution of the perturbed and of the perturbing planet do not stand in a rational ratio to each other”\begingroup\GaussNewcommand{\thefootnote}{1)}\footnote{Cf. \textsc{Bessel}'s review, Jenaer Allgemeine Literaturzeitung, 1821, Nr. 58.\ \ F. W. \textsc{Bessel}, \textit{Recensionen}, Leipzig 1878, S. 193.}\endgroup. Here one must make the restriction that \textsc{Gauss}'s method takes into account only the first powers of the perturbing mass, or that one designates only these as secular perturbations, as was probably customary in the older theory of perturbations. However, in the case of the Moon, for example, no sufficient approximation is thereby attained; something similar occurs when the periods of revolution of the two planets stand nearly in a rational ratio of small numbers; in this case the terms that depend on the third powers of the perturbing mass\begingroup\GaussNewcommand{\thefootnote}{2)}\footnote{Cf. M. \textsc{Brendel}, \textit{Theorie der kleinen Planeten}, Part 2, S. 49---51 and elsewhere (Abhandlungen der K. Gesellsch. der Wissensch. zu Göttingen, Math.-phys. Klasse, Neue Folge, Bd. VI, Nr. 4, Berlin 1909).}\endgroup\ and chiefly determine the secular acceleration become appreciable.

\bigskip
\begin{center}9. \textls[120]{Concluding Remark.}\end{center}
With the years 1816---17 \textsc{Gauss}'s work in the field of theoretical astronomy comes to a complete end. His later astronomical investigations belong to the field of observational and spherical astronomy, while the center of gravity of his work in general shifted to related fields; in the years immediately following, geodesy in particular stands in the foreground of his activity. For further details on \SourceUncertain{\textsc{Gauss}}{\textsc{Gaüss}}'s astronomical occupations in this period one may see the first section of this treatise.

\bigskip
\begin{center}\rule{4.5cm}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{654}\NoSourceHead
\begin{center}{\LARGE\textbf{Contents.}}\end{center}
\begin{center}\rule{8em}{0.4pt}\end{center}
\begin{center}FIRST SECTION. --- PRACTICAL AND SPHERICAL ASTRONOMY.\end{center}
\noindent Introduction\dotfill\ Page\makebox[4em][c]{3}\par
\noindent 1.\ \textls[200]{The Braunschweig Period, up to 1807.}\par
\noindent\hspace*{1.5em}Student years\dotfill\makebox[8em][c]{7}\par
\noindent\hspace*{1.5em}Acquaintance with \textsc{Lecoq} and correspondence with \textsc{v. Zach}\dotfill\makebox[8em][c]{9}\par
\noindent\hspace*{1.5em}\textsc{Ulugh Beigh}'s solar tables, method of least squares\dotfill\makebox[8em][c]{11}\par
\noindent\hspace*{1.5em}Observations with the sextant\dotfill\makebox[8em][c]{13, 20, 33}\par
\noindent\hspace*{1.5em}Call to St. Petersburg\dotfill\makebox[8em][c]{16, 20, 27, 32}\par
\noindent\hspace*{1.5em}Orbit determination of Ceres\dotfill\makebox[8em][c]{17}\par
\noindent\hspace*{1.5em}Support from Duke \textsc{Karl Wilhelm Ferdinand}\dotfill\makebox[8em][c]{18, 21, 22}\par
\noindent\hspace*{1.5em}Call to Göttingen\dotfill\makebox[8em][c]{21, 29, 32}\par
\noindent\hspace*{1.5em}Plan of an observatory in Braunschweig\dotfill\makebox[8em][c]{22, 27---32}\par
\noindent\hspace*{1.5em}Gunpowder signals on the Brocken for the determination of longitude\dotfill\makebox[8em][c]{25}\par
\noindent\hspace*{1.5em}Personal acquaintance with \textsc{v. Zach}, stay at the Seeberg observatory\dotfill\makebox[8em][c]{26}\par
\noindent\hspace*{1.5em}\textsc{Harding}'s appointment to Göttingen\dotfill\makebox[8em][c]{29}\par
\noindent\hspace*{1.5em}Death of the Duke\dotfill\makebox[8em][c]{32}\par
\noindent\hspace*{1.5em}Instruments and observations in Braunschweig\dotfill\makebox[8em][c]{33, 39}\par
\noindent\hspace*{1.5em}\textsc{Geffken}'s reflecting telescope\dotfill\makebox[8em][c]{35---39}\par
\medskip
\noindent 2.\ \textls[200]{Second (first Göttingen) Period, 1807---1813.}\par
\noindent\hspace*{1.5em}Move to Göttingen\dotfill\makebox[8em][c]{41}\par
\noindent\hspace*{1.5em}Description of the old Göttingen observatory\dotfill\makebox[8em][c]{41}\par
\noindent\hspace*{1.5em}Instruments of the old Göttingen observatory\dotfill\makebox[8em][c]{43}\par
\noindent\hspace*{1.5em}Diary of the astronomical observations at the observatory in Göttingen\dotfill\makebox[8em][c]{49}\par
\noindent\hspace*{1.5em}\textsc{Harding}'s star charts\dotfill\makebox[8em][c]{50}\par
\noindent\hspace*{1.5em}\textsc{Harding}'s journey to Paris\dotfill\makebox[8em][c]{51}\par
\noindent\hspace*{1.5em}Pupils of \textsc{Gauss}\dotfill\makebox[8em][c]{52}\par
\noindent\hspace*{1.5em}\textsc{Shelton}'s clock\dotfill\makebox[8em][c]{52}\par
\noindent\hspace*{1.5em}Publications\dotfill\makebox[8em][c]{54}\par
\medskip
\noindent 3.\ \textls[200]{Third (second Göttingen) Period, 1813---1816.}\par
\noindent\hspace*{1.5em}\textsc{Borda}'s repeating circle by \textsc{Reichenbach}\dotfill\makebox[8em][c]{55}\par
\noindent\hspace*{1.5em}Determination of the polar altitude of Göttingen\dotfill\makebox[8em][c]{57}\par
\noindent\hspace*{1.5em}Correspondence with \textsc{Bessel}\dotfill\makebox[8em][c]{59}
\clearpage\SourceLeaf{655}\HistoricalHead{256}{L}{CONTENTS.}
\noindent\hspace*{1.2em}Obliquity of the ecliptic and polar altitude\dotfill Page 59\par
\noindent\hspace*{1.2em}\textsc{Bessel}'s appointment to Königsberg\dotfill 61\par
\noindent\hspace*{1.2em}Theory of refraction\dotfill 64\par
\noindent\hspace*{1.2em}Contradictory results for the obliquity of the ecliptic\dotfill 65\par
\noindent\hspace*{1.2em}Heliometer by \textsc{Fraunhofer}\dotfill 71\par
\noindent\hspace*{1.2em}Dioptric investigations\dotfill 78\par
\noindent\hspace*{1.2em}Instruments from Lilienthal\dotfill 79\par
\noindent\hspace*{1.2em}\textsc{Harding}'s star charts completed\dotfill 81, 87\par
\smallskip
\noindent 4. \textls[120]{Fourth (third Göttingen) Period, 1817—1818.}\par
\noindent\hspace*{1.2em}Completion of the new Göttingen observatory\dotfill 81, 83, 87\par
\noindent\hspace*{1.2em}Description of the new observatory\dotfill 82\par
\noindent\hspace*{1.2em}Arrival of the Repsold meridian circle\dotfill 84\par
\noindent\hspace*{1.2em}\textsc{Gauss}'s journey to München and Benediktbeuren\dotfill 85\par
\noindent\hspace*{1.2em}Arrival of \textsc{Reichenbach}'s transit instrument and of the meridian circle\dotfill 86\par
\noindent\hspace*{1.2em}Last entries in the diary of the observatory\dotfill 87\par
\smallskip
\noindent 5. \textls[120]{Fifth Period.} — \textls[120]{The \textsc{Repsold} meridian circle (1818 and later).}\par
\noindent\hspace*{1.2em}Observations with the \textsc{Repsold} circle\dotfill 88\par
\noindent\hspace*{1.2em}Meridian marks\dotfill 92\par
\noindent\hspace*{1.2em}Stability of the circle\dotfill 93\par
\noindent\hspace*{1.2em}Polar altitude\dotfill 96\par
\noindent\hspace*{1.2em}Zenith distances\dotfill 98\par
\noindent\hspace*{1.2em}Correspondence with \textsc{Bessel} and \textsc{Olbers}\dotfill 99\par
\noindent\hspace*{1.2em}Collimation error (equator point)\dotfill 100\par
\noindent\hspace*{1.2em}Probable error of observation\dotfill 102\par
\noindent\hspace*{1.2em}Apparatus for the determination of the graduation errors\dotfill 103\par
\noindent\hspace*{1.2em}Flexure, mercury horizon\dotfill 103\par
\noindent\hspace*{1.2em}Number of observing days\dotfill 105\par
\smallskip
\noindent 6. \textls[120]{Sixth Period.} — \textls[120]{\textsc{Reichenbac}'s instruments.}\par
\noindent\hspace*{1.2em}First observations with the transit instrument\dotfill 109\par
\noindent\hspace*{1.2em}Cross-wires\dotfill 111\par
\noindent\hspace*{1.2em}Diary of the observations with the transit instrument\dotfill 112\par
\noindent\hspace*{1.2em}Determination of differences of longitude by lunar observations\dotfill 113\par
\noindent\hspace*{1.2em}Clocks\dotfill 114\par
\noindent\hspace*{1.2em}The \textsc{Reichenbach} meridian circle\dotfill 119\par
\noindent\hspace*{1.2em}Meridian marks\dotfill 119\par
\noindent\hspace*{1.2em}Circumpolar and fundamental stars\dotfill 122\par
\noindent\hspace*{1.2em}\textsc{Schumacher}'s zenith stars; Danish arc measurement\dotfill 122\par
\noindent\hspace*{1.2em}Observing periods, reversal of the circle\dotfill 123\par
\noindent\hspace*{1.2em}Agreement with \textsc{Bessel}'s observations\dotfill 124\par
\noindent\hspace*{1.2em}Flexure\dotfill 125\par
\noindent\hspace*{1.2em}\textsc{Bessel}'s refraction tables\dotfill 125\par
\noindent\hspace*{1.2em}Mercury horizon\dotfill 125\par
\noindent\hspace*{1.2em}Preparation of the Hanoverian arc measurement\dotfill 126
\clearpage\SourceLeaf{656}\HistoricalHead{257}{R}{CONTENTS.}\HistoricalFoot{XI\,2 Abh.\ 3.}{33}
\tolerance=9999\emergencystretch=6em
\noindent 7. \textls[200]{Seventh} \penalty0 \textls[200]{Period.} \penalty0 \textls[200]{---} \penalty0 \textls[200]{Lesser} \penalty0 \textls[200]{astronomical} \penalty0 \textls[200]{activity.}\par
\noindent\hspace*{1.5em}\textsc{Gauss}'s complaints about the fragmentation of his time\dotfill Page 128, 141\par
\noindent\hspace*{1.5em}Hanoverian land survey\dotfill 128\par
\noindent\hspace*{1.5em}Survey of the observations with the \textsc{Reichenbach} circle\dotfill 130\par
\noindent\hspace*{1.5em}Deflection of the vertical\dotfill 131\par
\noindent\hspace*{1.5em}Observations with the zenith sector, difference of latitude between Göttingen and Altona\dotfill 131\par
\noindent\hspace*{1.5em}Determination of the wire intervals by a collimator\dotfill 132\par
\noindent\hspace*{1.5em}Graduation errors\dotfill 132\par
\noindent\hspace*{1.5em}Nadir observations\dotfill 133\par
\noindent\hspace*{1.5em}Proper motion of the Sun\dotfill 134\par
\noindent\hspace*{1.5em}Hanoverian regulation of measures and weights\dotfill 142\par
\noindent\hspace*{1.5em}Death of \textsc{Harding}\dotfill 143\par
\noindent\hspace*{1.5em}Last observations\dotfill 144\par
\begin{center}\rule{5em}{0.4pt}\end{center}
\noindent\textls[200]{Plate.}\quad Illustration of the old and the new Göttingen observatory.\par
\begin{center}SECOND SECTION. --- THEORETICAL ASTRONOMY.\end{center}
\noindent Introductory remarks\dotfill 145\par
\noindent\hspace*{1em}I. \textls[200]{Theory} \penalty0 \textls[200]{of the} \penalty0 \textls[200]{Moon}\dotfill 147\par
\noindent\hangindent=3em\hspace*{0.6em}II. \textls[200]{Orbit determination} \penalty0 \textls[200]{from} \penalty0 \textls[200]{three} \penalty0 \textls[200]{or} \penalty0 \textls[200]{four} \penalty0 \textls[200]{observations} \penalty0 \textls[200]{(in} \penalty0 \textls[200]{particular} \penalty0 \textls[200]{\textit{Theoria motus}).}\par
\noindent\hangindent=5em\hspace*{3em}1. The discovery of Ceres\dotfill 150\par
\noindent\hangindent=5em\hspace*{3em}2. Introductory remarks on \textsc{Gauss}'s methods of orbit determination\dotfill 155\par
\noindent\hangindent=5em\hspace*{3em}3. Survey of \textsc{Gauss}'s methods for the approximate determination of the distances from the Earth at the first and third place\dotfill 159\par
\noindent\hangindent=5em\hspace*{3em}4. Derivation of \textsc{Gauss}'s principal equation for the approximate determination of \(\delta'\) and connection with the \textit{Theoria motus}\dotfill 162\par
\noindent\hangindent=5em\hspace*{3em}5. Method of the \textit{Theoria motus} for the approximate determination of the distance \(\delta'\) at the middle place\dotfill 165\par
\noindent\hangindent=5em\hspace*{3em}6. Determination of \(\delta\) and \(\delta''\) from \(\delta'\), or respectively of \(r\) and \(r''\) from \(r'\)\dotfill 167\par
\noindent\hangindent=5em\hspace*{3em}7. Determination of an approximate orbit from hypothetical values of \(\delta\) and \(\delta''\) or of \(i\) and \AscendingNode, by the older methods\dotfill 168\par
\noindent\hangindent=5em\hspace*{3em}8. Improvement of the orbit by the older methods\dotfill 173\par
\noindent\hangindent=5em\hspace*{3em}9. Historical remarks on \textsc{Gauss}'s orbit determinations\dotfill 174\par
\noindent\hangindent=5em\hspace*{2.5em}10. Survey of the various methods of orbit determination from hypothetical values of \(\delta\) and \(\delta''\) or of \(i\) and \AscendingNode\dotfill 177\par
\noindent\hangindent=5em\hspace*{2.5em}11. Perfected method of the \textit{Theoria motus}\dotfill 179\par
\noindent\hangindent=5em\hspace*{2.5em}12. Special cases of orbit determination\dotfill 182\par
\noindent\hangindent=5em\hspace*{2.5em}13. Computation for nearly parabolic ellipses and hyperbolas; hyperbolic and circular orbit determination\dotfill 185\par
\noindent III. \textls[200]{Orbit improvement} \penalty0 \textls[200]{from} \penalty0 \textls[200]{a} \penalty0 \textls[200]{larger} \penalty0 \textls[200]{series} \penalty0 \textls[200]{of} \penalty0 \textls[200]{observations.}\par
\noindent\hangindent=5em\hspace*{3em}1. Introductory remarks\dotfill 187\par
\noindent\hangindent=5em\hspace*{3em}2. Orbit improvement from four oppositions\dotfill 188\par
\noindent\hangindent=5em\hspace*{3em}3. Orbit correction from several oppositions and with consideration of the perturbations\dotfill 192\par
\noindent\hangindent=5em\hspace*{3em}4. General formulas for orbit correction\dotfill 194
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{657}\HistoricalHead{258}{L}{TABLE OF CONTENTS.}
\noindent\makebox[2.4em][r]{IV.}\ \textls[120]{General remarks on \textsc{Gauss}'s works on perturbation theory.}\par
\noindent\hspace*{3.2em}1.\ Introductory remarks\ \dotfill\ Page\ 194\par
\noindent\hspace*{3.2em}2.\ Historical account of \textsc{Gauss}'s perturbation computations\ \dotfill\ 195\par
\smallskip
\noindent\makebox[2.4em][r]{V.}\ \textls[120]{Perturbations of Ceres.}\par
\noindent\hspace*{3.2em}1.\ First method\ \dotfill\ 214\par
\noindent\hspace*{3.2em}2.\ Tables of the perturbations of Ceres\ \dotfill\ 221\par
\noindent\hspace*{3.2em}3.\ \textsc{Gauss}'s second method for computing the perturbations of Ceres.\ \textit{Theoria interpolationis}\ \hfill\ 222\par
\smallskip
\noindent\makebox[2.4em][r]{VI.}\ \textls[120]{Tables for the expansion of} \((a^2+a'^2-2\,aa'\cos x)^{-\frac{1}{2}}\)\ \dotfill\ 231\par
\noindent\makebox[2.4em][r]{VII.}\ \textls[120]{Perturbations of Pallas and preparations for them.}\par
\noindent\hspace*{3.2em}1.\ \textit{Disquisitio de elementis ellipticis Palladis}\ \dotfill\ 233\par
\noindent\hspace*{3.2em}2.\ Special perturbations of Pallas\ \dotfill\ 233\par
\noindent\hspace*{3.2em}3.\ First computation of the general perturbations of Pallas\ \dotfill\ 235\par
\noindent\hspace*{3.2em}4.\ Second computation of the general perturbations of Pallas\ \dotfill\ 237\par
\noindent\hspace*{3.2em}5.\ The greatest equations in the perturbations of Pallas.\ \ Libration\ \dotfill\ 238\par
\noindent\hspace*{3.2em}6.\ Tables for the perturbations of Pallas by Jupiter\ \dotfill\ 247\par
\noindent\hspace*{3.2em}7.\ Perturbations of Pallas by Mars.\ \ Strengthening of the convergence\ \dotfill\ 248\par
\noindent\hspace*{3.2em}8.\ Secular perturbations\ \dotfill\ 253\par
\noindent\hspace*{3.2em}9.\ Concluding remark\ \dotfill\ 254\par
\vspace{6\baselineskip}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{REMARKS ON THE SECOND PART OF THE ELEVENTH VOLUME.}{en-div-658-0}\hypertarget{en-div-658-0}{}\zlabel{en-div-658-0}\SourceLeaf{658}\NoSourceHead
\begin{center}{\large\textbf{REMARKS}}\\[2pt]{\large\textbf{ON THE SECOND PART OF THE ELEVENTH VOLUME.}}\end{center}

The long-cherished plan of a scientific biography of \textsc{Gauss} took firm shape around the year 1910, when (cf. the 9th \textit{Bericht über den Stand der Herausgabe von Gauss' Werken,} Nachrichten der K. Gesellschaft der Wissenschaften zu Göttingen, Geschäftliche Mitteilungen 1911, 1. Heft) it was resolved to have »monographic accounts of the scientific life's work of \textsc{Gauss} in the individual fields« (so-called \textls[120]{essays}) written. These were to be arranged »in the order chosen elsewhere as well in the edition of the Works and in the arrangement of the archive: arithmetic, analysis, geometry, geodesy, physics, astronomy«, to be issued through the book trade at first (cf. the 10th \textit{Bericht,} Nachrichten etc. 1913) individually, each upon its completion, but then to be collected in the second parts of Volumes X and XI of the Works, in such a way that Volume X,~2 contains the essays relating to pure mathematics and Volume XI,~2 those relating to the fields of application. --- It lies in the nature of \textsc{Gauss}'s scientific production that a sharp separation of what should belong to X,~2 and what to \SourceUncertain{XI.~2}{XI,~2} is not possible; we have united the essays relating to geodesy, physics (in particular magnetism, electrodynamics and optics) and astronomy (practical and theoretical) in the present Volume XI,~2, and we remark that the essays which treat the fields of the mechanics of solid and fluid bodies and potential theory on the one hand, and numerical computation and chronology on the other, remain reserved for Volume X,~2.

The three essays brought together here are paginated separately and form, especially insofar as they seek to give an account of the investigations recorded only in the posthumous papers and the correspondence, an indispensable supplement to the parts of the posthumous papers, in part very fragmentary, published in Volumes V, VII, IX, XI,~1, and to the associated remarks of the editors. ---

The editing was in the hands of the undersigned.

\hfill M. \textsc{Brendel}.\quad L. \textsc{Schlesinger}.\hspace*{1em}

\vspace{6\baselineskip}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{CONTENTS.}{en-div-659-0}\hypertarget{en-div-659-0}{}\zlabel{en-div-659-0}\SourceLeaf{659}\NoSourceHead
\vspace*{8\baselineskip}
\begin{center}{\LARGE\bfseries\textls[400]{CONTENTS.}}\end{center}
\medskip
\begin{center}{\large\bfseries GAUSS WORKS VOLUME XI2,}\end{center}
\medskip
\begin{center}{\large\bfseries TREATISES\\ ON GAUSS'S SCIENTIFIC ACTIVITY IN THE FIELDS OF GEODESY, PHYSICS AND ASTRONOMY.}\end{center}
\medskip
\noindent Treatise 1: On the geodetic work of \textsc{Gauss}.\quad By A. \textsc{Galle}\ \dotfill\ S. 1---165\par
\noindent Treatise 2: On \textsc{Gauss}'s physical work (magnetism, electrodynamics, optics).\par
\noindent\hphantom{Treatise 2: }By \textsc{Clemens Schaefer}\ \dotfill\ S. 1---217\par
\noindent Treatise 3: On the astronomical work of \textsc{Gauss}.\quad By \textsc{Martin Brendel}\ \dotfill\ S. 1---258\par
\begin{center}\rule{8em}{0.4pt}\end{center}
\noindent Remarks on Volume XI, 2\ \dotfill\ S. 259\par
\vspace{8\baselineskip}
\begin{center}\rule{12em}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{660}\NoSourceHead
\begin{center}
{\Large\bfseries CARL FRIEDRICH GAUSS}\\[2pt]
{\huge\bfseries W\,E\,R\,K\,E}\\[4pt]
{\bfseries PUBLISHED BY THE SOCIETY OF SCIENCES}\\
{\bfseries IN GÖTTINGEN.}\\[4pt]
{\small\bfseries ON COMMISSION WITH JULIUS SPRINGER IN BERLIN.}
\end{center}

\noindent Volume\par
\vspace{-2pt}\noindent\hfill\rule{8em}{0.4pt}\hfill\mbox{}\par

{\small
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{I.}\enspace DISQUISITIONES ARITHMETICAE.\ \ Second printing.\ \ 478 pages.\ \ 1870.\hfill Boards\ RM 48.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{II.}\enspace HIGHER ARITHMETIC.\ \ Second printing.\ \ 528 pages.\ \ 1876.\hfill Boards\ RM 53.---\par
\noindent\hangindent=3.5em\hangafter=1\hspace*{3.5em}SUPPLEMENT to the first printing of the second volume.\ \ Pages 495---528.\ \ 1876.\hfill Boards\ RM \ 3.80\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{III.}\enspace ANALYSIS.\ \ Second printing.\ \ 499 pages.\ \ 1876.\hfill Boards\ RM 50.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{IV.}\enspace CALCULUS OF PROBABILITIES AND GEOMETRY.\ \ Second printing.\ \ 492 pages. 1880.\hfill Boards\ RM 50.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{V.}\enspace MATHEMATICAL PHYSICS.\ \ Second printing.\ \ 642 pages.\ \ 1877.\hfill Boards\ RM 64.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{VI.}\enspace ASTRONOMICAL TREATISES AND ARTICLES. 664 pages.\ \ 1874.\hfill Boards\ RM 69.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{VII.}\enspace THEORIA MOTUS AND THEORETICAL-ASTRONOMICAL POSTHUMOUS PAPERS. (Parabolic motion, perturbations of Ceres and of Pallas, theory of the moon). 650 S.\ \ 1906.\hfill Boards\ RM 65.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{VIII.}\enspace ARITHMETIC, ANALYSIS, CALCULUS OF PROBABILITIES, GEOMETRY. (Supplements to Volumes I---IV.)\ \ 458 pages.\ \ 1900.\hfill Boards\ RM 46.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{IX.}\enspace GEODESY.\ \ (\SourceUncertain{Continuation}{Fortsetznng} of Volume IV.)\ \ 528 pages.\ \ 1903.\hfill Boards\ RM 53.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{X.}\enspace Part 1.\ \ POSTHUMOUS PAPERS AND CORRESPONDENCE ON PURE MATHEMATICS.\ \ (Supplements to Volumes I---IV and VIII.)\ \ DIARY.\ \ 586 pages.\ \ 1917.\hfill Boards\ RM 59.---\par
\noindent\hangindent=3.5em\hangafter=1\hspace*{3.5em}FACSIMILE OF THE DIARY (notebook) 1796---1814.\hfill RM \ 1.20\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{XI.}\enspace Part 1.\ \ SUPPLEMENTS ON PHYSICS, CHRONOLOGY AND ASTRONOMY.\ \ (Supplements to Volumes V---VII.)\ \ 518 pages.\ \ 1927.\hfill Paper\ RM 47.~---.\ \ Boards\ RM 48.---\par
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{XII.}\enspace VARIA AND ATLAS OF TERRESTRIAL MAGNETISM.\ \ 415 pages, 5 numerical tables and 19 maps. 1929.\hfill Paper\ RM 49.---.\ \ Boards\ RM 50.---\par
\vspace{2pt}\noindent\hfill\rule{8em}{0.4pt}\hfill\mbox{}\par\vspace{2pt}
\noindent\hangindent=3.5em\hangafter=1\makebox[3em][r]{X.}\enspace Part 2.\ \ TREATISES ON GAUSS'S SCIENTIFIC ACTIVITY IN THE FIELDS OF PURE MATHEMATICS.\par
\noindent\hangindent=5.5em\hangafter=0 Treatises 1 and 5: ON GAUSS'S NUMBER-THEORETIC WORK.\ \ By \textsc{Paul Bachmann}. --- GAUSS AND THE CALCULUS OF VARIATIONS.\ \ By \textsc{Oscar Bolza}.\ \ 75 + 95 pages.\ \ 1922.\hfill Paper\ RM 17.---\par
\noindent\hangindent=5.5em\hangafter=0 Treatise 4: GAUSS AS GEOMETER.\ \ By \textsc{Paul Staeckel}.\ \ 123 pages.\ \ 1923.\hfill Paper\ RM 12.50\par
\noindent\hangindent=5.5em\hangafter=0 Treatise 6: GAUSS AS NUMERICAL CALCULATOR. By \textsc{Philipp Maennchen}.\ \ About 60 pages. In press.\par
\noindent\hangindent=5.5em\hangafter=0 Treatises 2, 3 and 7 in preparation.\par
\noindent\hangindent=5.5em\hangafter=1\makebox[3em][r]{XI.}\enspace \SourceUncertain{Part}{Abteilnng} 2.\ \ TREATISES ON GAUSS'S SCIENTIFIC ACTIVITY IN THE FIELDS OF GEODESY, PHYSICS AND ASTRONOMY.\ \ 642 pages.\ \ 1929.\par
\vspace{6pt}
\noindent\hspace*{9em}Of these, separately:\par
\noindent\hangindent=5.5em\hangafter=0 \SourceUncertain{Treatise}{Abhandlnng} 1: ON THE GEODETIC WORK OF GAUSS.\ \ By A. \textsc{Galle}. 165 pages.\ \ 1924.\hfill Paper\ RM 17.---\par
\noindent\hangindent=5.5em\hangafter=0 Treatise 2: ON GAUSS'S PHYSICAL WORK.\ \ By \textsc{Clemens Schaefer}. 217 pages.\ \ 1929.\hfill Paper\ RM 24.---\par
\noindent\hangindent=5.5em\hangafter=0 Treatise 3: ON THE ASTRONOMICAL WORK OF GAUSS.\ \ By \textsc{Martin Brendel}.\ \ 260 pages.\ \ 1929.\par
\noindent\hangindent=5.5em\hangafter=0 \hspace*{2em}Volumes X, 2 and XI, 2 consist of individual treatises (essays), which are paginated separately and are also issued individually in the order of their completion. With the last \SourceUncertain{treatise}{Abhandlnng} of each volume the title page and table of contents are supplied.\par
\noindent\hangindent=3.5em\hangafter=1 Supplementary volume.\ \ INDEX.\ \ DESCRIPTION OF THE POSTHUMOUS PAPERS.\ \ BIOGRAPHICAL MATERIAL.\ \ In preparation.\par
}
\vspace{12pt}
\noindent\rule{\linewidth}{0.4pt}\\[-9pt]
\rule{\linewidth}{0.4pt}
\begin{center}
GÖTTINGEN, {\small\textsc{printed in the dieterich university printing office (w. fr. kaestner).}}
\end{center}
\clearpage\endgroup

\clearpage\NoSourceHead\begingroup\sloppy
\pdfbookmark[0]{About this translation}{en-translation-notice}\hypertarget{en-translation-notice}{}\zlabel{en-translation-notice}
\begin{center}\large About this translation\end{center}
\noindent This is an English translation of Carl Friedrich Gauss, \textit{Werke}, Volume XI, Part 2 (Göttingen, 1929). It translates our original-language edition of 9 December 2026 (\nolinkurl{original-language/volume-XI2/edition-20261209} in the repository gauss-collected-works) line for line: every line of every part file of that edition has its line here, and every formula, table, figure and page mark of the source stands as it stands there. The notice of that edition, printed after this one in its own language, names the source scans and the human editors of the historical volume, and says how the transcription was made.
\par\medskip\noindent \textbf{AI-translated, draft translation.} No person translated this text: it was AI-translated, and its typesetting is the AI-produced typesetting of the original-language edition. It is a draft translation, because the transcription it follows has not yet been read a second time against the scans. The translation was checked by script: each translated line has the LaTeX commands, dollar signs, braces, footnote marks and numbers of its source line (a word, a number or a formula may move to the neighbouring line of the same sentence), no line is empty that has words in the source, and no text is replaced by a bracketed note.
\par\medskip\noindent \textbf{Translation.} Anthropic Claude Opus 5.5 translated all 53 part files over the Anthropic Message Batches API on 15 December 2026 (47 at effort high and 6 at effort xhigh; a part translated at effort xhigh is one whose first answer, at effort high, failed a check and was translated again). The page with the notice on the rights at the head of Clemens Schaefer's essay is the project's English rights notice, not a translation. \nolinkurl{TRANSLATED_BY.tsv} beside this file names the model and its setting for every part file.
\par\medskip\noindent \textbf{Rights.} Gauss's texts and those of the historical editors and authors who died in 1955 or earlier and were first published in 1930 or earlier are in the public domain in the European Union and the United States. Our translation and typesetting were produced by AI; where any right of ours exists in them, it is dedicated to the public domain under CC0 1.0.
\par\medskip\noindent \textbf{Texts whose rights are not ours.} This notice concerns Clemens Schaefer's essay \textit{Über Gauss' physikalische Arbeiten (Magnetismus, Elektrodynamik, Optik)}, with its title page, its index and its publisher's notice (part files \nolinkurl{title_II_176} to \nolinkurl{verlagsanzeige_II_395}). The rights in the original work belong to its author or the author's representatives or heirs. Our transcription, translation, corrections and typesetting were produced by AI. They have no human author and, in our understanding, are not protected by copyright; where any right of ours exists nonetheless, it is dedicated to the public domain under CC0 1.0. All of this work reproduces or translates the original work, so nothing here licenses or authorizes any reproduction, translation or other use of that work. This edition is published for educational, non-profit purposes, and we claim no rights we do not hold. If you hold rights in this work and object to its publication here, please open a GitHub issue and we will take it down. A build that sets \texttt{\textbackslash OmitOtherRightstrue} before \texttt{\textbackslash begin\{document\}} leaves these texts out.
\par\endgroup

\clearpage\NoSourceHead
\begin{center}\large Zur digitalen Ausgabe\end{center}
Diese Ausgabe enthält die zweite Abteilung des elften Bandes von Gauss' Werken (Göttingen 1929) vollständig: die Titelblätter mit dem Bildnis; A.~Galle, „Über die geodätischen Arbeiten von Gauss“, mit der Einleitung, den Abschnitten I bis XVII, dem Anhang zur Erfindung des Heliotrops und dem Inhaltsverzeichnis; die Seite über die Gauss-Medaille und die Verlagsanzeige; Clemens Schaefer, „Über Gauss' physikalische Arbeiten (Magnetismus, Elektrodynamik, Optik)“, mit dem Register und der Verlagsanzeige; Martin Brendel, „Über die astronomischen Arbeiten von Gauss“, mit der praktischen und sphärischen Astronomie (Einleitung und sieben Perioden, mit der Tafel der alten und der neuen Göttinger Sternwarte) und der theoretischen Astronomie (Einleitendes und die Abschnitte I bis VII); das Inhaltsverzeichnis, die Bemerkungen zum Bande, das Inhaltsverzeichnis der Abteilungen und die letzte Verlagsanzeige. Wiedergegeben sind die Digitalisatblätter \SourceScope; die übrigen Blätter sind leer.

Text, Formeln, Tabellen und Figuren wurden von einer KI in bearbeitbares LaTeX transkribiert und gesetzt: von Claude Opus 5.5 (Anthropic) mit der Einstellung effort high, über die Message Batches API, mit einer Anfrage je Digitalisatblatt, am 8. Dezember 2026. Grundlage ist das \href{https://gdz.sub.uni-goettingen.de/id/PPN236059505}{Göttinger Digitalisat PPN236059505}. 27 Blätter wurden zweimal gelesen; wo die beiden Lesungen im Inhalt voneinander abweichen, wurde am Digitalisat entschieden, und wo keine der beiden dem Druck entsprach, wurde nach dem Druck berichtigt (READINGS.tsv). Zusammensetzung, Satz und die Prüfung einzelner Blätter am Digitalisat (CHECKED\_PAGES.tsv) besorgte Claude Opus 5.5 mit der Einstellung effort max am 9. Dezember 2026. Die historische Autorschaft von Galle, Schaefer und Brendel bleibt erhalten. Die moderne Schrift und der neue Seitenumbruch bilden keine historische Typenidentität ab. Die Druckseitenzahlen stehen im Kopf, die fortlaufende Seitenzählung dieser Ausgabe unten in der Mitte.

Historische Schreibweise, Zahlen und Angaben sind beibehalten, auch offensichtliche Druckfehler der Vorlage. Eine mathematische oder sachliche Berichtigung des historischen Textes ist nicht Gegenstand dieser Ausgabe.

Unsichere Lesungen sind im Quelltext mit dem Befehl \texttt{\textbackslash SourceUncertain} ausgezeichnet. Der Satz zeigt die wahrscheinlichere Lesung; jede solche Stelle steht mit den anderen Lesungen, die das Digitalisat zulässt, in DOUBTS.tsv neben dieser Datei.

Die Bildnisse auf den Titelblättern, die Gauss-Medaille, die Figuren 3 und 4 zum elektromagnetischen Telegraphen, der Plan der Lage der Sternwarte 1788 und die beiden Ansichten der alten und der neuen Sternwarte auf der Tafel sind als Bilder aus dem Digitalisat in voller Auflösung wiedergegeben (ILLUSTRATIONS.tsv); alle gedruckte Schrift außerhalb dieser Bilder, auch die Bildunterschriften, ist Text. Die übrigen Figuren sind als bearbeitbare Zeichnungen gesetzt.

Hinweis zu den Rechten an Clemens Schaefers Abhandlung „Über Gauss' physikalische Arbeiten“ (mit ihrem Titelblatt, ihrem Register und ihrer Verlagsanzeige; Teildateien title\_II bis verlagsanzeige\_II): Die Rechte am Originalwerk liegen bei seinem Verfasser oder dessen Vertretern oder Erben. Unsere Transkription, Übersetzung, Korrekturen und unser Satz wurden von KI erstellt. Sie haben keinen menschlichen Urheber und sind nach unserem Verständnis nicht urheberrechtlich geschützt; soweit dennoch ein Recht von uns besteht, ist es unter CC0 1.0 der Gemeinfreiheit gewidmet. Diese gesamte Arbeit gibt das Originalwerk wieder oder übersetzt es; nichts hier lizenziert oder gestattet daher eine Vervielfältigung, Übersetzung oder sonstige Nutzung dieses Werkes. Diese Ausgabe wird zu Bildungszwecken und ohne Gewinnabsicht veröffentlicht, und wir beanspruchen keine Rechte, die wir nicht haben. Wenn Sie Rechte an diesem Werk haben und seiner Veröffentlichung hier widersprechen, eröffnen Sie bitte ein Issue auf GitHub; wir nehmen es dann herunter.

\clearpage
\endgroup
\end{document}